\documentclass[11pt]{article}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{authblk}
\usepackage{booktabs}
\usepackage{comment}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{physics}
\usepackage[section]{placeins}
\usepackage[labelformat=simple]{subcaption}
\usepackage[normalem]{ulem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{patterns}

\hypersetup{
  colorlinks,
  linkcolor={red!50!black},
  citecolor={blue!50!black},
  urlcolor={blue!80!black}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\numberwithin{equation}{section}

\usepackage{dsfont}
\newcommand{\eps}{\epsilon}
\newcommand{\indicator}[1]{\mathds{1}_{#1}}
\DeclarePairedDelimiter{\set}{\{}{\}}
\DeclarePairedDelimiter{\bars}{\lvert}{\rvert}
\DeclarePairedDelimiter{\dbars}{\lVert}{\rVert}
\DeclarePairedDelimiter{\brackets}{[}{]}
\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\DeclarePairedDelimiter{\parentheses}{(}{)}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}

\newcommand{\fm}{\mathfrak{m}}

\newcommand{\sF}{\mathscr{F}}

\newcommand{\sV}{\mathscr{V}}
\newcommand{\Cov}{\mathrm{Cov}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\per}{\mathrm{per}}

\newcommand{\rmd}{\mathrm{d}}

\newcommand\rect[2]{\mathrm{R}_{#1,#2}}

\newcommand\es[1]{\overline{#1}}
\newcommand\xre[2]{X_{#1}#2}

\newcommand{\Side}{\mathrm{Side}}
\newcommand{\Ori}[1]{\mathrm{Ori}(#1)}

\let\emptyset\varnothing
\let\vec\mathbf

\allowdisplaybreaks

\newcommand{\poly}{\mathrm{poly}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{\mathcal{H}}

\counterwithin*{section}{part}
\counterwithin*{figure}{part}
\counterwithin*{table}{part}
\makeatletter
\newcommand{\partprefix}{\ifnum\c@part>\z@\thepart.\fi}
\makeatother

\newenvironment{partappendices}{%
  \par
  \setcounter{section}{0}%
  }{\par}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{1.0em \@plus\p@}%
    \setlength\@tempdima{3.6em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil
      \nobreak\hb@xt@\@pnumwidth{\hss #2%
                                 \kern-\p@\kern\p@}\par
    \endgroup
  \fi}
\renewcommand*\l@subsection{\@dottedtocline{2}{3.6em}{4.0em}}
\renewcommand*\l@subsubsection{\@dottedtocline{3}{7.6em}{4.4em}}
\makeatother
\title{Liquid crystalline order in several lattice models of Heilmann and Lieb}
\author{}
\date{}

\begin{document}

\maketitle

\begin{abstract}
    In 1979, Heilmann and Lieb introduced five lattice models of hard-core particles with attractive interactions as simple models for liquid crystals.
    They proved that all five exhibit orientational order at low temperature, but they left open whether this order is accompanied by positional order, and in how many directions.
    In three earlier papers, we showed that Model~III is discotic columnar at low temperature, and that Models~I, II and~V are nematic when the chemical potential lies below a threshold proportional to the strength of the attraction.
    In this paper, we complete the proof of nematic order in Models~I, II and~V and determine the low-temperature phases of Model~IV, in four parts that can be read independently.
    Part~I treats Model~I, in which collinear dimers on $\mathbb{Z}^2$ attract end to end with strength $a>0$, and proves that it is nematic at low temperature for every chemical potential $\mu\ge3a$, which completes the regime $\mu+a>0$.
    Part~II proves the same for Models~II and~V, in which parallel dimers attract when they lie side by side, and for their analogues on $\mathbb{Z}^d$, $d\ge2$, throughout the dense regime $\mu\ge(4d-6)a$, which completes the regime $\mu>-2(d-1)a$.
    Parts~III and~IV turn to Model~IV, in which tetramers on $\mathbb{Z}^3$ attract across every lattice edge joining two coplanar tetramers.
    Part~III treats $-4a<\mu<10a$ and Part~IV treats $\mu\ge10a$, by different methods, and both show that the model then has exactly twelve extremal periodic Gibbs measures at low temperature, in each of which translational symmetry is broken in exactly one direction, as in a discotic smectic liquid crystal.
    Together with our earlier papers, these results determine the periodic Gibbs measures of all five models at low temperature, throughout the regimes in which vacancies are penalized.
\end{abstract}

\tableofcontents

\clearpage
\section{Introduction}
\label{intro:sec}

Liquid crystals are distinguished from ordinary liquids by long-range orientational order, and from crystalline solids by the absence of complete positional order~\cite{degennes1993physics}.
They are commonly classified according to the extent of their positional order.
In the \textbf{nematic} phase, the molecules align along a common direction but have no positional order.
In the \textbf{smectic} phase, they form layers, so that they are positionally ordered in one direction while remaining disordered within each layer.
Finally, in the \textbf{columnar} phase, which is characteristic of disk-shaped, or \textbf{discotic}, molecules, they stack into columns that are themselves arranged in a two-dimensional lattice.
From a mathematical point of view, lattice gases of hard-core particles with attractive interactions offer a simple setting in which such partial orders can be derived directly from microscopic interactions.

In 1979, Heilmann and Lieb~\cite{heilmann1979lattice} proposed five models of this kind, in which dimers or tetramers on $\Z^2$ or $\Z^3$ attract each other in different ways, and they used the chessboard estimate to prove that all five exhibit orientational order at low temperature.
They left open, however, whether this orientational order is accompanied by positional order, and in how many directions.
Early progress on this question concerned variants of the models or extreme values of their parameters.
For instance, in Model~I, whose particles are dimers on $\Z^2$, Alberici~\cite{alberici2016cluster} used the cluster expansion to rule out positional order in a variant in which horizontal and vertical dimers are assigned different chemical potentials.
In the original model, Jauslin and Lieb~\cite{jauslin2018nematic} used Pirogov--Sinai theory~\cite{pirogov1975phase,zahradnik1984alternate} to prove nematic order when the attraction is very strong.
More recently, Hadas and Peled~\cite{hadas2026columnar} introduced the framework of strongly percolating sets to prove columnar order in random packings of $2\times2$ squares.

In three earlier papers, we combined this framework with the chessboard estimate and with either the disagreement percolation method of van den Berg~\cite{van1993uniqueness} or the cluster swapping method of Sheffield~\cite{sheffield2005random}, in order to treat the models themselves.
In this way, we proved nematic order in Model~I~\cite{he2025extended} and in Models~II and~V~\cite{he2026nematic}, in which dimers on $\Z^2$ and $\Z^3$, respectively, attract side by side.
These results hold in part of the regime in which \textbf{vacancies}, the vertices not covered by any particle, are penalized, namely when the chemical potential lies below a threshold proportional to the strength of the attraction.
We also proved that Model~III, whose particles are tetramers on $\Z^3$, exhibits discotic columnar order throughout this regime~\cite{he2026discotic}.

The present paper treats the cases that remain.
In Parts~\ref{part:I} and~\ref{part:II-V}, we prove nematic order in Model~I and in Models~II and~V above the thresholds, which completes the proof of nematic order in these three models.
In Parts~\ref{part:IV-low} and~\ref{part:IV-high}, we turn to Model~IV, a second model of tetramers on $\Z^3$, for which only orientational order was known, and we prove that it is discotic smectic at low temperature.
Together with our three earlier papers, these results determine the periodic Gibbs measures of all five models at low temperature, throughout the regimes in which vacancies are penalized.

\subsection{Models and ground states}
\label{intro:models}

We now describe the five models in a common notation, leaving the precise definitions to the parts and, for Model~III, to~\cite{he2026discotic}.
In each of them, the particles are either \textbf{dimers}, namely edges of $\Z^d$, or \textbf{tetramers}, namely plaquettes of $\Z^3$, and each particle covers the two or four vertices of $\Z^d$ that it contains.
A \textbf{configuration} is a set of pairwise disjoint particles, and its vacancies are the vertices that it leaves uncovered.
Given the chemical potential $\mu\in\R$ and the strength $a>0$ of the attraction, the formal Hamiltonian of a configuration $\sigma$ is
\begin{equation}
    \label{intro:hamiltonian}
    H(\sigma)=-\mu\abs{\sigma}-a\,N(\sigma),
\end{equation}
where $\abs{\sigma}$ is the number of particles of $\sigma$ and $N(\sigma)$ measures the attraction between them.
The five models differ in their particles and in the way in which $N(\sigma)$ counts attracting pairs.
In Model~I, the particles are dimers on $\Z^2$, and $N(\sigma)$ is the number of pairs of collinear dimers whose nearest endpoints are one lattice spacing apart.
In Models~II and~V, the particles are dimers on $\Z^2$ and $\Z^3$, respectively, and $N(\sigma)$ is the number of edges that are perpendicular to two parallel dimers of $\sigma$ and join their endpoints.
Thus, two dimers side by side attract with strength $2a$ when they are aligned and with strength $a$ when they are shifted by one lattice spacing.
Part~\ref{part:II-V} also treats the analogous model on $\Z^d$ for every $d\ge2$.
In Models~III and~IV, the particles are tetramers on $\Z^3$, which are flat and thus play the role of disk-shaped molecules.
In Model~III, $N(\sigma)$ is the number of pairs of coplanar tetramers that share a full side.
In Model~IV, by contrast, it is the number of edges of $\Z^3$ that join two coplanar tetramers of $\sigma$, so that coplanar tetramers side by side attract also when they are shifted by one lattice spacing along their common side.
As usual, the formal Hamiltonian gives rise to Gibbs measures at inverse temperature $\beta>0$ through the Dobrushin--Lanford--Ruelle equations~\cite{georgii2011gibbs,friedli2017statistical}.
A Gibbs measure is \textbf{periodic} if it is invariant under the translations by a full-rank sublattice of $\Z^d$, and \textbf{extremal} if it is not a nontrivial convex combination of two other Gibbs measures.

At low temperature, typical configurations resemble the \textbf{ground states}, that is, the configurations of minimal energy.
Once the chemical potential is large enough, the ground states contain no vacancies; this is the case when $\mu+a>0$ for Model~I, when $\mu+2(d-1)a>0$ for the models of Part~\ref{part:II-V} on $\Z^d$, when $\mu+2a>0$ for Model~III, and when $\mu+4a>0$ for Model~IV.
In these regimes, which we consider throughout, the ground states form highly degenerate families.
In Models~I, II and~V, all dimers of a ground state are parallel, and each line parallel to them is tiled in one of two ways, independently of the other lines.
In Model~III, the tetramers share an orientation and form layers, each of which is a square crystal that may be shifted within its plane independently of the other layers.
In Model~IV, the layers are softer still: each of them is tiled by strips of width two, which slide along their length independently of each other, and the direction and position of the strips are chosen independently in each layer.
In every case, the energy thus selects an orientation but leaves much of the positional structure of the ground states free, and the question is which of their features, if any, survive at low positive temperature.

\subsection{Main results}
\label{intro:results}

Our results determine the periodic Gibbs measures of Models~I, II, IV and~V at low temperature in the regimes that our earlier work left open.

\begin{theorem}
    \label{intro:main}
    Fix $a>0$, and consider one of the following models and ranges of $\mu$.
    \begin{enumerate}[label=(\alph*)]
        \item \label{intro:main I} Model~I with $\mu\ge3a$, and $n\coloneqq2$.
        \item \label{intro:main II-V} The monomer-dimer model with lateral attraction on $\Z^d$, $d\ge2$, which is Model~II for $d=2$ and Model~V for $d=3$, with $\mu\ge(4d-6)a$, and $n\coloneqq d$.
        \item \label{intro:main IV} Model~IV with $\mu>-4a$, and $n\coloneqq12$.
    \end{enumerate}
    There exists $\beta_0>0$, depending on the model, on $\mu$ and on $a$, such that, for all $\beta\ge\beta_0$, the model has exactly $n$ extremal periodic Gibbs measures, and every periodic Gibbs measure is a convex combination of them.
    In cases~\ref{intro:main I} and~\ref{intro:main II-V}, these measures are invariant under all translations.
    In case~\ref{intro:main IV}, each of them has a coordinate $j\in\set{1,2,3}$ such that it is invariant under the translation by $z\in\Z^3$ if and only if $z_j$ is even.
\end{theorem}

Case~\ref{intro:main I} is proved in Part~\ref{part:I} (Theorem~\ref{I:th:phase}), case~\ref{intro:main II-V} in Part~\ref{part:II-V} (Theorem~\ref{II-V:in:main}), and case~\ref{intro:main IV} in Parts~\ref{part:IV-low} and~\ref{part:IV-high}, for $-4a<\mu<10a$ and for $\mu\ge10a$, respectively (Theorems~\ref{IV-low:thm:main} and~\ref{IV-high:th:high}).
These theorems also give more precise information, such as the density of the dominant particles in each phase, the symmetries relating the phases and, for Model~IV, the decay of correlations.

In cases~\ref{intro:main I} and~\ref{intro:main II-V}, one orientation of dimers predominates in each phase, but no translational symmetry is broken, so that Models~I, II and~V are nematic.
Theorem~\ref{intro:main}, combined with our earlier results~\cite{he2025extended,he2026nematic}, which cover $-a<\mu<3a$ for Model~I and $-2(d-1)a<\mu<(4d-6)a$ for the models of Part~\ref{part:II-V}, thus establishes nematic order in these models throughout the regimes in which vacancies are penalized.
In case~\ref{intro:main IV}, by contrast, each phase is discotic smectic.
Indeed, the tetramers share an orientation and, in every layer, occupy strips of width two with a common direction and position, so that translational symmetry is broken in the direction across the strips, while the tetramers remain free to slide along them.
For Model~III, whose layers are rigid square crystals, we showed in~\cite{he2026discotic} that the layers align as well, so that the twelve phases are discotic columnar, with translational symmetry broken in two directions.
Table~\ref{intro:table} summarizes the resulting picture for all five models.

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}llllp{0.37\textwidth}@{}}
        \toprule
        Model & Particles & Regime & Phase & Proof \\
        \midrule
        I & dimers on $\Z^2$ & $\mu>-a$ & nematic & \cite{he2025extended} for $\mu<3a$, Part~\ref{part:I} for $\mu\ge3a$ \\
        II & dimers on $\Z^2$ & $\mu>-2a$ & nematic & \cite{he2026nematic} for $\mu<2a$, Part~\ref{part:II-V} for $\mu\ge2a$ \\
        III & tetramers on $\Z^3$ & $\mu>-2a$ & discotic columnar & \cite{he2026discotic} \\
        IV & tetramers on $\Z^3$ & $\mu>-4a$ & discotic smectic & Part~\ref{part:IV-low} for $\mu<10a$, Part~\ref{part:IV-high} for $\mu\ge10a$ \\
        V & dimers on $\Z^3$ & $\mu>-4a$ & nematic & \cite{he2026nematic} for $\mu<6a$, Part~\ref{part:II-V} for $\mu\ge6a$ \\
        \bottomrule
    \end{tabular}
    \caption{The low-temperature phases of the five models of Heilmann and Lieb in the regimes in which vacancies are penalized, with the places where they are established, either in our earlier papers or in the parts of this paper.}
    \label{intro:table}
\end{table}

The two regimes of Model~IV also differ quantitatively.
For $-4a<\mu<10a$, correlations in each phase decay on scales of order one across the strips and between layers, uniformly in $\beta$ (Theorem~\ref{IV-low:thm:main}\ref{IV-low:itm:main - decay of correlations}).
For $\mu>10a$, in contrast, the correlation length perpendicular to the layers diverges as $\beta\to\infty$, and the correlations between layers approach those of a Fermi sea of free fermions (Theorem~\ref{IV-high:th:xx} and Corollary~\ref{IV-high:cor:mass}).

\subsection{Overview of the proofs}
\label{intro:methods}

The four parts share their starting point but differ in their main arguments.
Each of them begins, as Heilmann and Lieb did, with the chessboard estimate~\cite{frohlich1978phase,biskup2009reflection}, which shows that local regions not covered by particles of a single orientation are rare at low temperature and thus reduces the problem to a single orientational phase.
Within this phase, the particles of the dominant orientation form lines in Models~I, II and~V, and layers in Model~IV.
Since the ground states allow all relative positions of these lines or layers, any selection among these positions at low temperature is an entropic effect, and it remains to understand how the rare excitations couple the lines or layers.

In Parts~\ref{part:I} and~\ref{part:II-V}, we may assume that the dominant dimers are vertical, so that they fill the columns of the lattice.
Two excitations then couple the columns: a vacancy shifts the dimers above it in its column, while a dimer of another orientation shifts the dimers above it in two neighboring columns.
In the regimes of our earlier papers~\cite{he2025extended,he2026nematic}, vacancies are the more frequent of the two, so that each column decorrelates before its neighbors can affect it.
Above the thresholds, dimers of other orientations are at least as frequent as vacancies, and the coupling between columns must then be followed exactly.
Both parts therefore follow the dominant phase along the columns with a transfer matrix, as in Lieb's solution of the dimer problem~\cite{lieb1967solution}.
This transfer matrix acts on one bit per column, and under it, a dimer of another orientation exchanges the bits of two neighboring columns, while a vacancy flips a single bit.
The core of both proofs is a zero-free disk, in the spirit of the circle theorem of Lee and Yang~\cite{lee1952statistical}: the partition functions perturbed by a periodically repeated local observable have no zeros near the origin, uniformly in the volume.
The uniqueness and extremality of each phase then follow by differentiating the pressure with respect to the perturbation~\cite{ruelle1967variational,israel1979convexity}.
To obtain the zero-free disk, both parts approximate the transfer matrix over long slabs by products of local matrices whose associated multiaffine polynomials have no zeros in a polydisk, a property preserved by the contractions of Asano and Ruelle~\cite{asano1970lee,ruelle1971extension}.
The vacancies then provide a margin that absorbs all remaining corrections.
In Part~\ref{part:I}, the columns form a one-dimensional array, and total positivity, through theorems of Purbhoo~\cite{purbhoo2018total} and Br\"and\'en~\cite{branden2007polynomials}, gives the local matrices this property.
In Part~\ref{part:II-V}, the columns form a lattice of dimension $d-1$, where total positivity is no longer available.
Instead, the property follows from an estimate for exchange matrices on finite graphs, combined with a Lie-algebraic argument that builds the approximating products from evolutions with positive durations only.

In Parts~\ref{part:IV-low} and~\ref{part:IV-high}, the layers of Model~IV must choose the direction and position of their strips, and these choices must agree across layers.
Within a layer, the sliding entropy of the strips favors a single direction and position, much as in the hard-square model of Hadas and Peled~\cite{hadas2026columnar}.
Between layers, the cheapest tetramers that cross two adjacent layers fit only where the strips of both layers agree, so that aligned layers admit more of these excitations.
As in our work on Model~III~\cite{he2026discotic}, this entropic advantage aligns all layers, an instance of order by disorder~\cite{villain1980order}.
In Part~\ref{part:IV-low}, where $\mu<10a$, the crossing tetramers are rare on the correlation length of the strips, and the two choices can be treated one after the other.
There, an estimate in the spirit of Hadas and Peled shows that each layer selects its strips, a variational comparison proves that adjacent layers align, and the cluster swapping method of Sheffield~\cite{sheffield2005random} yields uniqueness and the decay of correlations.
In Part~\ref{part:IV-high}, where $\mu\ge10a$, the vacancies are much rarer than the crossing tetramers, and the volume over which the alignment must be followed grows rapidly as the temperature decreases.
The proof therefore rests on an estimate of the logarithm of the partition function of finite tori with an absolute error that tends to zero.
We obtain it by representing the model as an array of quantum XX rings in a transverse field, which reduce to free fermions in the absence of the field~\cite{lieb1961two}, and by proving a spectral gap for each ring.
Reflection positivity then propagates this estimate to all scales and identifies the Gibbs measures.

\subsection{Organization of the paper}
\label{intro:organization}

Part~\ref{part:I} treats Model~I for $\mu\ge3a$, and Part~\ref{part:II-V} treats Models~II and~V, together with their analogues on $\Z^d$, for $\mu\ge(4d-6)a$.
Parts~\ref{part:IV-low} and~\ref{part:IV-high} then treat Model~IV for $-4a<\mu<10a$ and for $\mu\ge10a$, respectively.
The parts are independent of each other, apart from a few remarks comparing their results, and each of them has its own introduction, which states its main result and outlines its proof, and its own notation, summarized in an appendix at its end.
The sections, statements, equations, figures and tables of each part are numbered independently of the other parts, with the number of the part as a prefix; for instance, the main theorem of Part~\ref{part:II-V} is Theorem~\ref{II-V:in:main}, and its appendix is Appendix~\ref{II-V:app:reference}.
The bibliography is common to all parts.

\clearpage
\part{Model~I for \texorpdfstring{$\mu\ge3a$}{mu >= 3a}}
\label{part:I}

\begin{abstract}
    We study Model~I of Heilmann and Lieb (1979), a lattice model for liquid crystals consisting of dimers on the square lattice at chemical potential $\mu$, interacting via a hard-core repulsion and an attraction of strength $a>0$ between collinear dimers whose nearest endpoints are one lattice spacing apart.
    Heilmann and Lieb proved orientational order at low temperature for $\mu+a>0$ and conjectured that the model is then nematic, that is, without translational order in either orientational phase; we previously proved this conjecture under the additional condition $\mu<3a$.
    Here, we prove it for all $\mu\ge3a$, which completes its proof throughout the regime $\mu+a>0$.
    Specifically, we show that, at low temperature, the model has exactly two extremal and periodic Gibbs measures, both invariant under all lattice translations, in which vertical and horizontal dimers predominate, respectively.
    The condition $\mu\ge3a$ means that an isolated misaligned dimer costs at most as much energy as an isolated vacancy.
    Consequently, misaligned dimers couple neighboring columns on the length scale on which vacancies decorrelate them, and the disagreement percolation argument used for $\mu<3a$ no longer applies.
    Instead, we follow the vertical phase row by row with a transfer matrix, under which a vacancy flips the state of one column and a misaligned dimer exchanges the states of two neighboring columns.
    Using total positivity and stable polynomials, we approximate this transfer matrix over slabs of many rows by products of local matrices whose boundary polynomials have no zeros in the unit polydisk, and we deduce that partition functions perturbed by a periodic local observable have no zeros near the origin, uniformly in the volume.
    Differentiating the pressure with respect to the perturbation then identifies the Gibbs measure of each orientation.
\end{abstract}

\section{Introduction}\label{I:sec:intro}

In this part, we complete the proof of nematic order in Model~I of Heilmann and Lieb~\cite{heilmann1979lattice}.
In this model, dimers on the square lattice at chemical potential $\mu$ interact via a hard-core repulsion and an attraction of strength $a>0$ between collinear dimers whose nearest endpoints are one lattice spacing apart.
Heilmann and Lieb proved that, whenever $\mu+a>0$, the model has two distinct phases at low temperature, in which horizontal and vertical dimers predominate, respectively, and they conjectured that both phases are nematic, that is, without positional order.
We proved this conjecture under the additional condition $\mu<3a$ in~\cite{he2025extended}, and we prove it here for all $\mu\ge3a$, which establishes nematic order in Model~I throughout the regime $\mu+a>0$ in which Heilmann and Lieb proved orientational order.

\subsection{Model and main result}\label{I:sec:model}

Let $\mathbb{V}$ be the set of edges of the square lattice $\Z^2$, each identified with its midpoint in $\R^2$.
We refer to the elements of $\mathbb{V}$ as \textbf{dimers}, and we call a dimer \textbf{horizontal} or \textbf{vertical} if it is parallel to $\vec e_1$ or to $\vec e_2$, respectively, where $\vec e_1,\vec e_2$ are the standard basis vectors of $\R^2$.
A \textbf{configuration} is a function $\sigma:\mathbb{V}\to\set{0,1}$ such that $\sigma(e)\sigma(e')=0$ whenever $e,e'\in\mathbb{V}$ are distinct and share a vertex; as usual, we identify $\sigma$ with the set $\sigma^{-1}(\set{1})$ of pairwise disjoint dimers.
Thus, each vertex of $\Z^2$ is covered by at most one dimer of a configuration, and we refer to the uncovered vertices as \textbf{vacancies}.
Let $\Omega$ denote the set of all configurations.

Let $\beta>0$ be the inverse temperature, $\mu\in\R$ be the chemical potential, and $a>0$ be the strength of the attraction.
We say that two dimers $e,e'\in\mathbb{V}$ are \textbf{linked}, and write $e\sim e'$, if they are collinear and their nearest endpoints are one lattice spacing apart, that is, if their midpoints differ by $\pm2\vec e_i$, where $\vec e_i$ is the basis vector parallel to them.
Thus, each dimer can be linked to at most two other dimers, one beyond each of its endpoints.
The formal Hamiltonian of Model~I is
\begin{equation}\label{I:pre:ham}
    H(\sigma)=-\mu\abs{\sigma}-a\sum_{\set{e,e'}\subseteq\sigma}\indicator{e\sim e'},
\end{equation}
where $\abs{\sigma}$ denotes the number of dimers in $\sigma$.
As usual, the formal Hamiltonian~\eqref{I:pre:ham} is adapted to finite volumes and gives rise to Gibbs measures through the Dobrushin--Lanford--Ruelle equations, which we recall in Section~\ref{I:sec:energy}.
A Gibbs measure is \textbf{periodic} if it is invariant under the translations by a full-rank sublattice of $\Z^2$, and \textbf{extremal} if it is not a nontrivial convex combination of two other Gibbs measures.

At low temperature, typical configurations resemble configurations of minimal energy.
When $\mu+a>0$, these are the configurations without vacancies in which every dimer is linked at both of its endpoints.
In such a configuration, either all dimers are vertical and every column of $\Z^2$ is tiled by them in one of two possible ways, independently of the other columns, or the same holds with horizontal dimers and rows (Lemma~\ref{I:pre:ground}).
Energy thus selects an orientation, but it leaves an uncountable family of ground states of each orientation, which differ in the positions of the dimers within individual columns or rows.
The conjecture of Heilmann and Lieb asserts that, at low positive temperature, thermal fluctuations do not single out any of these positions, so that no translational symmetry is broken.
Our main result confirms this for all $\mu\ge3a$.

\begin{theorem}[Nematic order]\label{I:th:phase}
    Fix $a>0$ and $\mu\ge3a$.
    There exist constants $\beta_0,C,c>0$, depending on $\mu$ and $a$, such that, for all $\beta\ge\beta_0$, Model~I admits exactly two extremal and periodic Gibbs measures, $\P_{\mathrm{ver}}$ and $\P_{\mathrm{hor}}$, with the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{I:itm:main - invariance} $\P_{\mathrm{ver}}$ and $\P_{\mathrm{hor}}$ are invariant under all translations of $\Z^2$, and $\varphi\P_{\mathrm{ver}}=\P_{\mathrm{hor}}$, where $\varphi\P$ denotes the push-forward of a measure $\P$ under the reflection $\varphi:(x_1,x_2)\mapsto(x_2,x_1)$.
        \item \label{I:itm:main - density} For every vertex $v\in\Z^2$,
        \begin{equation}
            \P_{\mathrm{ver}}(v\text{ is covered by a vertical dimer})\ge1-Ce^{-c\beta},
        \end{equation}
        and, by~\ref{I:itm:main - invariance}, the same holds for $\P_{\mathrm{hor}}$ and horizontal dimers.
        \item \label{I:itm:main - classification} Every periodic Gibbs measure equals $\theta\P_{\mathrm{ver}}+(1-\theta)\P_{\mathrm{hor}}$ for a unique $\theta\in[0,1]$.
    \end{enumerate}
\end{theorem}

Theorem~\ref{I:th:phase} shows that each orientational phase of Model~I is nematic: the dimers are aligned, but their positions in different columns of the vertical phase, or in different rows of the horizontal phase, do not lock into a periodic pattern.
Together with~\cite[Theorem~1.1]{he2025extended}, which covers $-a<\mu<3a$, it confirms the conjecture of Heilmann and Lieb in the entire regime $\mu+a>0$, at sufficiently low temperature depending on $\mu$ and $a$.
In contrast with~\cite[Theorem~1.1]{he2025extended}, however, Theorem~\ref{I:th:phase} contains no quantitative decay of correlations, since our proof of uniqueness does not rely on disagreement percolation; Section~\ref{I:sec:strategy} describes what replaces it.
Finally, the assumption that $\mu$ is finite cannot be dropped: in the close-packed limit, in which vacancies are forbidden, there are several periodic Gibbs measures in which all dimers are vertical (Section~\ref{I:sec:scales}).

\subsection{Proof strategy}\label{I:sec:strategy}

By the symmetry $\varphi$, it suffices to study the phase in which vertical dimers predominate, which we call the \textbf{vertical phase}.
The proof of Theorem~\ref{I:th:phase} then consists of two parts of a very different nature.
The first part, which is the same as in~\cite{he2025extended}, assigns an orientation to every translation-invariant ergodic Gibbs measure.
The second part, which is new and occupies most of what follows, shows that the vertical phase supports only one translation-invariant Gibbs measure and that this measure is extremal.
We first explain what sets the regime $\mu\ge3a$ apart, and then outline both parts in turn.

\subsubsection{Vacancies and misaligned dimers}\label{I:sec:defects-intro}

To see why the regime $\mu\ge3a$ calls for a new approach, consider the two simplest defects in a vertical ground state, whose energies we compute in Section~\ref{I:sec:energy}.
An isolated vacancy splits its column into two half-columns, which are tiled by vertical dimers independently, so that the positions of the dimers above the vacancy are shifted by one lattice spacing relative to those below it; the vacancy breaks two links and costs the energy $\frac12(\mu+3a)$.
An isolated horizontal dimer, which is misaligned in a vertical ground state, breaks six links and costs the energy $3a$.

In the vertical phase, vacancies decorrelate the columns.
Indeed, along a column, they occur at a rate of order $e^{-\beta(\mu+3a)/2}$ per vertex, so that the positions of the dimers in a column become independent over distances of order $\ell_0\coloneqq e^{\beta(\mu+3a)/2}$, the correlation length of a single column~\cite[Section~3.2]{he2025extended}.
Misaligned dimers, on the other hand, couple neighboring columns, and the expected number of them touching a given column along a stretch of length $\ell_0$ is of order $\ell_0e^{-3\beta a}=e^{\beta(\mu-3a)/2}$.
When $\mu<3a$, this number is small, so that each column decorrelates before it interacts with its neighbors.
This separation of scales underlies the proof in~\cite{he2025extended}, where disagreements between two samples propagate essentially along single columns, over distances of order $\ell_0$, until vacancies stop them.
When $\mu\ge3a$, in contrast, the same number is at least of order one.
Misaligned dimers then transfer information between columns on the very scale on which vacancies are supposed to erase it, and a disagreement can spread sideways before any vacancy stops it.
We therefore treat misaligned dimers exactly rather than as rare perturbations, and this is the main new feature of this part.

\subsubsection{Orientational order}

Heilmann and Lieb derived orientational order from a simple observation: a $2\times2$ square whose vertices are not all covered by dimers of a common orientation contains a vacancy or a broken link, and the chessboard estimate makes such squares unlikely at low temperature.
In~\cite{he2025extended}, we cast this argument in the framework of strongly percolating sets of Hadas and Peled~\cite{hadas2026columnar}, and we use it here in the same form (Proposition~\ref{I:pre:sea}).
For any fixed mesh of square cells and in every translation-invariant ergodic Gibbs measure, the cells whose neighborhoods are entirely covered by dimers of one orientation form an infinite cluster, and long paths avoiding this cluster are exponentially unlikely.
The orientation of the cluster is then the orientation of the measure, and Theorem~\ref{I:th:phase}\ref{I:itm:main - density} follows at once.
In contrast with~\cite{he2025extended}, no mesoscopic refinement of this orientational order is needed: the rest of the argument uses it only through a bound on the density of vertices not covered by vertical dimers and through the existence of thick circuits of vertical cells around every finite region (Corollary~\ref{I:pre:circuits}).

\subsubsection{Transfer matrix of the vertical phase}

Within the vertical phase, we follow a configuration row by row, as in Lieb's transfer matrix solution of the dimer problem~\cite{lieb1967solution}.
At a horizontal line between two rows, we record in which columns a vertical dimer crosses the line, and we complement this record on the odd columns; we call the result the \textbf{crossing pattern} at the line.
A row of vertically covered vertices complements the crossing pattern, so that two such rows leave it unchanged, which reflects the freedom of each column to be tiled in two ways.
Once summed over their two possible positions within a pair of rows, the two simplest defects act on the crossing pattern in an equally simple way, as Figure~\ref{I:fig:rules} illustrates.
An isolated vacancy in column $i$ flips the $i$th entry, and an isolated horizontal dimer on columns $i$ and $i+1$ exchanges the $i$th and $(i+1)$th entries when they differ (Lemma~\ref{I:reg:rules}).
Reading the entries equal to one as particles, we see that horizontal dimers let particles hop between neighboring columns, while vacancies create and annihilate them.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.8,
        vtx/.style={circle,fill=black,inner sep=0pt,minimum size=4pt},
        vac/.style={circle,draw=black,thick,fill=white,inner sep=0pt,minimum size=7.5pt},
        vdimer/.style={line width=7pt,line cap=round,draw=gray!55},
        vstub/.style={line width=7pt,line cap=butt,draw=gray!55},
        hdimer/.style={line width=7pt,line cap=round,draw=black!70},
        cutline/.style={densely dashed,thin}]
        \begin{scope}[shift={(0,0)}]
            \draw[vstub] (0,-1.75) -- (0,-0.92);
            \draw[vdimer] (0,1) -- (0,2);
            \draw[cutline] (-0.8,-0.5) -- (0.8,-0.5) node[right] {\small$0$};
            \draw[cutline] (-0.8,1.5) -- (0.8,1.5) node[right] {\small$1$};
            \foreach \y in {-1,1,2} \node[vtx] at (0,\y) {};
            \node[vac] at (0,0) {};
            \node at (0.2,-2.5) {(a)};
        \end{scope}
        \begin{scope}[shift={(3.4,0)}]
            \draw[vdimer] (0,-1) -- (0,0);
            \draw[vstub] (0,1.92) -- (0,2.75);
            \draw[cutline] (-0.8,-0.5) -- (0.8,-0.5) node[right] {\small$1$};
            \draw[cutline] (-0.8,1.5) -- (0.8,1.5) node[right] {\small$0$};
            \foreach \y in {-1,0,2} \node[vtx] at (0,\y) {};
            \node[vac] at (0,1) {};
            \node at (0.2,-2.5) {(b)};
        \end{scope}
        \begin{scope}[shift={(7.2,0)}]
            \foreach \x in {0,1} {
                \draw[vstub] (\x,-1.75) -- (\x,-0.92);
                \draw[vdimer] (\x,1) -- (\x,2);
            }
            \draw[hdimer] (0,0) -- (1,0);
            \draw[cutline] (-0.8,-0.5) -- (1.8,-0.5) node[right] {\small$00$};
            \draw[cutline] (-0.8,1.5) -- (1.8,1.5) node[right] {\small$11$};
            \foreach \x in {0,1} \foreach \y in {-1,0,1,2} \node[vtx] at (\x,\y) {};
            \node at (0.7,-2.5) {(c)};
        \end{scope}
        \begin{scope}[shift={(12,0)}]
            \foreach \x in {0,1} {
                \draw[vdimer] (\x,-1) -- (\x,0);
                \draw[vstub] (\x,1.92) -- (\x,2.75);
            }
            \draw[hdimer] (0,1) -- (1,1);
            \draw[cutline] (-0.8,-0.5) -- (1.8,-0.5) node[right] {\small$11$};
            \draw[cutline] (-0.8,1.5) -- (1.8,1.5) node[right] {\small$00$};
            \foreach \x in {0,1} \foreach \y in {-1,0,1,2} \node[vtx] at (\x,\y) {};
            \node at (0.7,-2.5) {(d)};
        \end{scope}
    \end{tikzpicture}
    \caption{An isolated vacancy (hollow) and an isolated horizontal dimer (dark) in a pair of rows of the vertical phase, with the horizontal lines below and above the pair dashed.
    The digits at the end of each line indicate, column by column, whether a vertical dimer crosses the line.
    (a)~A vacancy in the lower row and~(b) one in the upper row each reverse the digit of their column, so that, summed over the two positions, a vacancy flips this entry of the crossing pattern.
    (c)~A horizontal dimer in the lower row and~(d) one in the upper row each reverse the digits of both of their columns; after the digits on odd columns are complemented, their sum exchanges two unequal entries of the crossing pattern.}
    \label{I:fig:rules}
\end{figure}

To quantify these effects, we write $t\coloneqq e^{-\beta a}$ and measure energies in units of $a$.
An isolated vacancy then has weight $t^{E_{\mathrm{vac}}}$, where $E_{\mathrm{vac}}\coloneqq(\mu+3a)/(2a)$, and an isolated horizontal dimer has weight $t^3$, so that the assumption $\mu\ge3a$ becomes $E_{\mathrm{vac}}\ge3$.
Over $2n$ rows containing no other defects, the transfer matrix is therefore approximately
\begin{equation}\label{I:eqn:intro-schematic}
    \exp\Bigl(n\,t^3\sum_iA_i+n\,t^{E_{\mathrm{vac}}}\sum_iX_i\Bigr),
\end{equation}
where $A_i$ exchanges the entries $i$ and $i+1$ of the crossing pattern when they differ, and $X_i$ flips the entry $i$.
The first term generates the hopping of particles, which the Jordan--Wigner transformation turns into an evolution of free fermions~\cite{lieb1961two}.
This hopping conserves the number of particles, and with it much of the information on the positions of the dimers in the individual columns.
Only the second term, which is weaker by the factor $t^{E_{\mathrm{vac}}-3}\le1$, erases this information.
The uniqueness of the vertical phase thus amounts to showing that, on long scales, a weak term that breaks a conservation law prevails over a strong term that respects it.

Besides isolated horizontal dimers, every component of horizontal dimers without vacancies whose weight is at least that of a vacancy must be kept exactly, since a crude bound on it would produce errors larger than the second term of~\eqref{I:eqn:intro-schematic}.
These are the components with energy at most $E_{\mathrm{vac}}$.
Up to translation, there are finitely many of them, and new ones appear at each odd integer value $\mu/a=5,7,9,\dots$ (Section~\ref{I:sec:scales}).
We read them row by row with the help of a finite memory, which stores the components that have so far been read only partially.
A spectral projection in the sense of Kato~\cite{kato1976perturbation} then reduces long products of the resulting transfer matrix to the exponential of an effective generator acting on crossing patterns (Section~\ref{I:sec:memory}).
By the linked-cluster argument for effective generators~\cite{bravyi2011schrieffer}, the coefficients of this generator are local, and its leading term is the hopping in~\eqref{I:eqn:intro-schematic} (Proposition~\ref{I:reg:effective}).

\subsubsection{Contours}

All other defects are rarer than vacancies by a positive power of $t$.
They consist of the components of vertices not covered by vertical dimers whose energy exceeds $E_{\mathrm{vac}}$, and is then at least $\floor{E_{\mathrm{vac}}}+1$, and of the regions in which the configuration locally looks horizontal.
We handle them with a contour representation in the spirit of Pirogov--Sinai theory~\cite{pirogov1975phase,zahradnik1984alternate}.
Coarse-graining the lattice into square cells, we call a cell bad if its neighborhood is not covered by dimers of a single orientation, and we group the bad cells into contours.
Each contour separates its exterior from finitely many interior components, and each of these components carries a label, the orientation that the contour faces on that side.
Whenever an interior component is labeled horizontal, we replace its horizontal filling by a vertical one and multiply the weight of the contour by the ratio of the two partition functions, as in~\cite{ioffe2006entropy,jauslin2018nematic}.
The chessboard estimate shows that the partition functions with either boundary orientation have the same pressure up to boundary terms, so that these ratios cost at most a boundary term.
As a result, the modified weights of contours remain smaller than the weight of a vacancy by a fixed positive power of $t$ (Proposition~\ref{I:ph:shell}).
The outcome is an exact representation of the vertical phase in terms of vertically covered vertices, the low-energy defects kept in the transfer matrix, and contours with modified weights, to which the transfer matrix applies (Proposition~\ref{I:ph:code}).

\subsubsection{Absence of zeros}

The core of the proof is a statement about the zeros of partition functions, in the spirit of the circle theorem of Lee and Yang~\cite{lee1952statistical}.
We fix a local function $f$ of the representation above and a lattice of periods, and we multiply the weight of the representation on a large torus by $e^{uf}$ at each translate of $f$ by a period, with a common complex parameter $u$.
We show that the resulting partition function does not vanish for $\abs{u}<u_0$, where the radius $u_0>0$ does not depend on the size of the torus (Proposition~\ref{I:prs:nonzero}).
As in all such statements, positivity drives the argument, but here it comes from the geometry of hopping rather than from ferromagnetism.

To prove this, we group the rows into slabs of $2h$ rows, where $h$ is of order $t^{-3+\epsilon}$ for a small $\epsilon>0$.
Within a slab, the hopping then has total strength $s=ht^3$ of order $t^\epsilon$ at each pair of neighboring columns, and the vacancies have total strength $m=ht^{E_{\mathrm{vac}}}\le s$ at each column, so that both kinds of defects are rare.
In particular, the transfer matrix over a slab without vacancies is close to $e^{sA}$, where $A=\sum_iA_i$.
We approximate it by a product of local matrices, each of which is a positive evolution under hopping on an interval of bounded width, possibly interrupted once by a small correction (Proposition~\ref{I:syn:approx}).
The approximation must be accurate far beyond the size of the hopping itself: its errors must be small compared with $m$, which is much smaller than $s$ when $\mu>3a$.
We meet this requirement with hopping rates that vary in time according to Legendre polynomials, Trotter products~\cite{trotter1959product}, and the Magnus expansion~\cite{magnus1954exponential}, which together match the exact transfer matrix to any prescribed order in $s$ and $t$ (Section~\ref{I:sec:word}).

The local matrices are chosen for their positivity.
The entries of a hopping evolution between two crossing patterns are minors of the evolution of a single particle, as for non-colliding random walks, and they are positive.
By a theorem of Purbhoo~\cite{purbhoo2018total}, the polynomial whose coefficients are these minors, with a variable attached to each entry of the input and output patterns, is therefore real stable, and Br\"and\'en's criterion~\cite{branden2007polynomials} provides a quantitative margin of stability that survives small corrections (Section~\ref{I:sec:margin}).
After a fixed change of basis at each column, real stability becomes the absence of zeros in the open unit polydisk, a property that the multiplication of local matrices preserves, since it amounts to Asano--Ruelle contractions~\cite{asano1970lee,ruelle1971extension}.
The vacancies contribute a factor $1+mX_i$ at each column, which moves the corresponding variable into the disk by a distance of order $m$.
This margin absorbs all remaining corrections, namely the error of the approximation, the contours, and the perturbation $e^{uf}$, once they are written as a gas of local polymers whose size per column is $o(m^\alpha)$ for some $\alpha>1$, up to a term of order $\abs{u}$ (Proposition~\ref{I:prop:seams}).
An estimate on a scale of shrinking domains, as in Nishida's proof of the abstract Cauchy--Kovalevskaya theorem~\cite{nishida1977note}, then turns this comparison into the zero-free disk (Section~\ref{I:sec:pressure}).

\subsubsection{Uniqueness from analyticity}

Since the perturbed partition functions do not vanish, their logarithms divided by the volume are analytic in $u$ and uniformly bounded on a disk, so that, along a subsequence of tori, they converge to an analytic function $F$.
We compare $F$ with an arbitrary translation-invariant Gibbs measure $\P$ in the vertical phase.
After repairing the boundary of a large square into vertical orientation, at a cost proportional to its perimeter, the entropy inequality shows that $F(u)\ge F(0)+u\varrho\,\pi_\P(f)$ for all small real $u$, where $\pi_\P(f)$ is the expectation of $f$ in the representation of $\P$ and $\varrho$ is the density of the lattice of periods; moreover, equality holds at $u=0$ (Lemmas~\ref{I:id:cap} and~\ref{I:id:sew}).
Since $F$ is differentiable at zero, it follows that $\varrho\,\pi_\P(f)=F'(0)$, which does not depend on $\P$.
This is the characterization of Gibbs measures as tangent functionals of the pressure, due to Ruelle~\cite{ruelle1967variational}, applied to a periodic field as in Fr\"ohlich and Rodriguez~\cite{frohlich2012some}.
The representation determines the configuration through a kernel that does not depend on $\P$ (Lemma~\ref{I:id:inverse}), and hence $\P$ is unique (Proposition~\ref{I:id:identify}).
The same argument, applied to pairs of configurations, identifies the relatively independent joining of $\P$ with itself over the tail $\sigma$-algebra with the product measure $\P\otimes\P$, which shows that $\P$ is extremal (Lemma~\ref{I:id:tail}).
Finally, averaging over translations shows that every periodic Gibbs measure is a mixture of the extremal measures of the two orientations (Lemma~\ref{I:id:orbit}).

\subsection{Organization of this part}

Section~\ref{I:sec:prelim} rewrites the Hamiltonian in terms of vacancies and broken links and recalls orientational order.
Section~\ref{I:sec:memory} constructs the transfer matrix in the vertical phase and its effective generator, and Section~\ref{I:sec:contours} sets up the contour representation of the vertical phase and bounds the weights of contours.
Section~\ref{I:sec:margin} constructs local matrices with zero-free boundary polynomials near free hopping, and Section~\ref{I:sec:word} factorizes the evolution over a slab into such matrices.
Section~\ref{I:sec:remainder} compares this factorization with the transfer matrix and writes all remaining corrections as small polymers, and Section~\ref{I:sec:pressure} proves the zero-free disk.
Section~\ref{I:sec:identify} then identifies the Gibbs measures and completes the proof of Theorem~\ref{I:th:phase}.
Finally, Section~\ref{I:sec:scales} discusses how the argument depends on $\mu$, as well as the close-packed limit.
Appendix~\ref{I:appx:notation} lists the parameters of the proof, in the order in which they are chosen, together with the main notation.

\section{Preliminaries}\label{I:sec:prelim}

This section prepares the two inputs on which the rest of this part builds.
Section~\ref{I:sec:energy} rewrites the Hamiltonian so that a configuration is charged only for its vacancies and broken links.
This identifies the ground states and the energies of the defects in the vertical phase, and it fixes the parameters that we use throughout.
Section~\ref{I:sec:orientation} then recalls orientational order in the quantitative form proved in~\cite{he2025extended}.

\subsection{Vacancies and broken links}\label{I:sec:energy}

We first rewrite the energy of a configuration in terms of its defects, namely its vacancies and the ends of its chains of aligned dimers, so that the weights at low temperature become explicit.
Let $\sigma\in\Omega$.
We write $\mathrm{Hor}(\sigma)$ and $\mathrm{Ver}(\sigma)$ for the sets of vertices of $\Z^2$ covered by horizontal and by vertical dimers of $\sigma$, respectively, and $\mathrm{Vac}(\sigma)$ for the set of vacancies of $\sigma$.
Following~\cite{he2025extended}, we call an edge of $\Z^2$ a \textbf{broken link} of $\sigma$ if exactly one of its endpoints is covered by a dimer of $\sigma$ parallel to the edge, and we denote the set of broken links of $\sigma$ by $\mathrm{BL}(\sigma)$.
In other words, if, for a set $S$ of vertices and $i\in\set{1,2}$, we let $\partial_iS$ be the set of edges parallel to $\vec e_i$ with exactly one endpoint in $S$, then
\begin{equation}\label{I:pre:BL}
    \mathrm{BL}(\sigma)=\partial_1\mathrm{Hor}(\sigma)\cup\partial_2\mathrm{Ver}(\sigma).
\end{equation}
A broken link sits beyond an endpoint of a dimer at which the dimer is not linked.
For instance, if a horizontal dimer covers $x$ and $x+\vec e_1$, then the edge joining $x+\vec e_1$ and $x+2\vec e_1$ is a broken link exactly when $x+2\vec e_1$ is not covered by a horizontal dimer, that is, exactly when no dimer is linked to the given one beyond $x+\vec e_1$.
Consequently, every endpoint of a dimer is either linked or the location of exactly one broken link, and every broken link arises in this way from exactly one endpoint of a dimer.

This bookkeeping turns the Hamiltonian into a sum of nonnegative contributions of vacancies and broken links.
To state it rigorously, we let $\Lambda_N\coloneqq(\Z/N\Z)^2$ for an even integer $N\ge6$, and we identify configurations on the torus $\Lambda_N$ with $N\Z^2$-periodic configurations.

\begin{lemma}\label{I:pre:energy}
    Let $N\ge6$ be even, and let $\sigma$ be a configuration on $\Lambda_N$.
    Then,
    \begin{equation}
        H_{\Lambda_N}(\sigma)+\tfrac12(\mu+a)N^2=\tfrac12(\mu+a)\abs{\mathrm{Vac}(\sigma)}+\tfrac12a\abs{\mathrm{BL}(\sigma)},
    \end{equation}
    where $H_{\Lambda_N}$ denotes the Hamiltonian~\eqref{I:pre:ham} on $\Lambda_N$, and the sets of vacancies and broken links are taken in $\Lambda_N$.
\end{lemma}

\begin{proof}
    Since $N\ge6$, distinct linked pairs of dimers on $\Lambda_N$ account for distinct pairs of linked endpoints.
    By the preceding discussion, the number of linked pairs of dimers is therefore $\frac12(2\abs{\sigma}-\abs{\mathrm{BL}(\sigma)})$.
    Moreover, every vertex that is not a vacancy is covered by exactly one dimer, so that $2\abs{\sigma}=N^2-\abs{\mathrm{Vac}(\sigma)}$.
    Substituting both identities into~\eqref{I:pre:ham} gives the claim.
\end{proof}

In view of Lemma~\ref{I:pre:energy}, it is natural to measure energies in units of $a$ and to work with the low-temperature parameter and the energy of an isolated vacancy,
\begin{equation}\label{I:pre:activities}
    t\coloneqq e^{-\beta a}
    \quad\text{and}\quad
    E_{\mathrm{vac}}\coloneqq\frac{\mu+3a}{2a}.
\end{equation}
With this notation, the Gibbs weight of a configuration $\sigma$ on $\Lambda_N$, normalized by the weight of a ground state, is
\begin{equation}\label{I:pre:E}
    w(\sigma)\coloneqq t^{E(\sigma)},
    \quad\text{where}\quad
    E(\sigma)\coloneqq(E_{\mathrm{vac}}-1)\abs{\mathrm{Vac}(\sigma)}+\tfrac12\abs{\mathrm{BL}(\sigma)}.
\end{equation}
Since $E_{\mathrm{vac}}-1=(\mu+a)/(2a)$, every term of $E(\sigma)$ is nonnegative when $\mu+a>0$, and $E(\sigma)=0$ exactly when $\sigma$ has neither vacancies nor broken links.
The following lemma describes these configurations, which we call \textbf{ground states}.

\begin{lemma}\label{I:pre:ground}
    A configuration $\sigma\in\Omega$ has neither vacancies nor broken links if and only if $\mathrm{Ver}(\sigma)=\Z^2$ or $\mathrm{Hor}(\sigma)=\Z^2$.
    If $\mathrm{Ver}(\sigma)=\Z^2$, then the restriction of $\sigma$ to each column of $\Z^2$ is one of the two tilings of the column by vertical dimers, and these tilings can be chosen independently in different columns.
    The same holds with rows in place of columns if $\mathrm{Hor}(\sigma)=\Z^2$.
\end{lemma}

\begin{proof}
    Suppose that $\sigma$ has no broken links, so that every dimer of $\sigma$ is linked at both of its endpoints.
    Then, a vertical dimer forces its entire column to be tiled by vertical dimers, and a horizontal dimer forces its entire row to be tiled by horizontal dimers.
    Since a column and a row share a vertex, which cannot be covered twice, all dimers of $\sigma$ have the same orientation.
    If, in addition, $\sigma$ has no vacancies, then these dimers cover $\Z^2$.
    Conversely, if the vertical dimers of $\sigma$ cover $\Z^2$, then $\sigma$ has no vacancies, and~\eqref{I:pre:BL} shows that it has no broken links, since $\mathrm{Hor}(\sigma)$ is empty and $\mathrm{Ver}(\sigma)=\Z^2$.
    Finally, a configuration of vertical dimers covering $\Z^2$ restricts to a tiling of each column, and any choice of these tilings gives such a configuration.
\end{proof}

Near a vertical ground state, the energy $E$ of~\eqref{I:pre:E} is localized at the defects, and the energies of the simplest ones are easy to read off.
An isolated vacancy, surrounded by vertically covered vertices, contributes $E_{\mathrm{vac}}-1$ for itself and $\frac12$ for each of the two broken links above and below it, hence $E_{\mathrm{vac}}$ in total.
More generally, let $J$ be a finite $\Box$-component of $\Z^2\setminus\mathrm{Ver}(\sigma)$ without vacancies, so that every vertex of $J$ is covered by a horizontal dimer contained in $J$, while every vertex adjacent to $J$ is covered by a vertical dimer.
By~\eqref{I:pre:BL}, the broken links with an endpoint in $J$ are precisely the edges of the edge boundary $\partial J$ of $J$, so that $J$ contributes $\frac12\abs{\partial J}$ to $E$.
In particular, an isolated horizontal dimer contributes $3$, and the assumption $\mu\ge3a$, that is, $E_{\mathrm{vac}}\ge3$, means that an isolated horizontal dimer has at least the weight of an isolated vacancy.

Gibbs measures are defined in terms of these weights by the Dobrushin--Lanford--Ruelle equations for the finite-range potential that assigns $\frac12(\mu+a)$ to each vacancy and $\frac12a$ to each broken link; see~\cite[Section~2.2]{he2025extended} and~\cite[Chapter~2]{georgii2011gibbs}.
Concretely, if two configurations $\sigma,\sigma'\in\Omega$ coincide outside a finite set of dimers, they have the same vacancies and broken links outside a finite set, so that the difference $E(\sigma')-E(\sigma)$ of the formal sums~\eqref{I:pre:E} is a finite sum.
A probability measure $\P$ on $\Omega$ is a \textbf{Gibbs measure} if, for every finite set $\Delta\subseteq\mathbb{V}$ and $\P$-almost every $\sigma$, the conditional distribution under $\P$ of the restriction of the configuration to $\Delta$, given that it coincides with $\sigma$ outside $\Delta$, assigns to each configuration $\sigma'$ that coincides with $\sigma$ outside $\Delta$ a probability proportional to $t^{E(\sigma')-E(\sigma)}$.
We also use the \textbf{pressure}
\begin{equation}\label{I:pre:pressure}
    \psi\coloneqq\lim_{N\to\infty}\frac{1}{N^2}\log Z_N,
    \quad\text{where}\quad
    Z_N\coloneqq\sum_{\sigma}w(\sigma)
\end{equation}
is the partition function on $\Lambda_N$ and the limit runs over even $N$.
The limit exists by the Gibbs variational principle for finite-range potentials on a finite alphabet~\cite[Chapter~15]{georgii2011gibbs}, and it does not depend on the boundary condition: a layer of vacancies along the boundary of a box separates its interior from the exterior, at a cost proportional to the perimeter of the box.
Thus, the same limit arises along boxes with free or periodic boundary conditions.

Most of our estimates concern slabs of $2h$ consecutive rows, where $h$ is chosen so that both of the simplest defects are rare within a slab.
Precisely, we fix a small $\epsilon\in(0,1)$ and choose $h$ comparable to $t^{-3+\epsilon}$, as a multiple of the side length of the cells used in Section~\ref{I:sec:contours}.
Then, within a slab, the total weight of single horizontal dimers on a given pair of neighboring columns and the total weight of isolated vacancies in a given column are of the orders
\begin{equation}\label{I:pre:slab}
    s\coloneqq ht^3\asymp t^\epsilon
    \quad\text{and}\quad
    m\coloneqq ht^{E_{\mathrm{vac}}}\asymp t^{E_{\mathrm{vac}}-3+\epsilon},
\end{equation}
respectively.
Both are small, and $m\le s$ since $E_{\mathrm{vac}}\ge3$.
The exponent $\epsilon$ is chosen only after the finite list of low-energy defects kept in the transfer matrix of Section~\ref{I:sec:memory} and the required accuracy of the approximations in Section~\ref{I:sec:reference} are fixed.
Unless indicated otherwise, constants may depend on $\mu/a$ and on these fixed choices, but not on $t$ or on the size of the volume.

\subsection{Orientational order on a coarse grid}\label{I:sec:orientation}

We now recall orientational order in the form in which we use it, which is formulated on a coarse grid.
As in~\cite{he2025extended,hadas2026columnar}, we use two connectivities on $\Z^2$: the usual one, denoted by $\Box$ and induced by the $1$-norm, and the one denoted by $\boxtimes$ and induced by the sup-norm.
Fix integers $L\ge1$ and $R\ge1$.
For $z\in\Z^2$, we call $Q_z\coloneqq Lz+\set{0,\dots,L-1}^2$ the \textbf{cell} indexed by $z$, and we let $Q_z^R$ be the set of vertices within sup-distance $R$ of $Q_z$.
We write $\cO\coloneqq\set{\mathrm{hor},\mathrm{ver}}$ for the set of orientations and call a dimer \textbf{$o$-oriented} if it is horizontal and $o=\mathrm{hor}$, or vertical and $o=\mathrm{ver}$.
For $o\in\cO$ and $\sigma\in\Omega$, let $\Psi_o(\sigma)$ be the set of $z\in\Z^2$ such that every vertex of $Q_z^R$ is covered by an $o$-oriented dimer of $\sigma$.
Since $R\ge1$, the sets $Q_z^R$ and $Q_{z'}^R$ intersect whenever $z$ and $z'$ are $\boxtimes$-adjacent, so that no element of $\Psi_{\mathrm{hor}}(\sigma)$ is $\boxtimes$-adjacent to an element of $\Psi_{\mathrm{ver}}(\sigma)$.

\begin{proposition}\label{I:pre:sea}
    Fix integers $L,R\ge1$.
    There exist constants $\beta_0,C,c>0$ such that the following holds for all $\beta\ge\beta_0$ and every translation-invariant Gibbs measure $\P$ that is ergodic with respect to the translations of $\Z^2$.
    There is a unique $o\in\cO$ such that $\Psi_o$ has, $\P$-almost surely, a unique infinite $\Box$-component $\Psi_o^\infty$, and, for all $z\in\Z^2$ and $d\ge0$,
    \begin{equation}\label{I:pre:path}
        \P\bigl(\text{some $\boxtimes$-path in $\Z^2\setminus \Psi_o^\infty$ starts at $z$ and reaches sup-distance $d$ from $z$}\bigr)\le(Ct^c)^{d+1}.
    \end{equation}
    Moreover, the other set $\Psi_{o'}$, $o'\ne o$, has only finite $\Box$-components almost surely, and $o$ does not depend on the choice of $L$ and $R$ once $\beta$ exceeds the thresholds $\beta_0$ corresponding to both choices.
\end{proposition}

\begin{proof}
    We begin with the test used by Heilmann and Lieb.
    A configuration passes the test at $x\in\Z^2$ with orientation $o$ if the four vertices of $x+\set{0,1}^2$ are covered by $o$-oriented dimers.
    If it passes the test with neither orientation, then $x+\set{0,1}^2$ contains a vacancy or two adjacent vertices covered by dimers of different orientations, and in the latter case, the edge joining them is a broken link by~\eqref{I:pre:BL}.
    By~\cite[(4.1)]{he2025extended}, the infinite-volume chessboard seminorm of this failure event is at most $C\exp[-\frac12\beta\min\set{\mu+a,a}]=Ct^{1/2}$, where the equality uses $\mu\ge3a$.
    Moreover, two overlapping squares that pass the test do so with the same orientation.
    Hence, the grouping and splitting results of~\cite[Lemmas~2.16 and~2.17, Proposition~4.1]{he2025extended} show that, in every such Gibbs measure $\P$, the squares passing the test with some orientation $o$ form a strongly percolating set in the sense of~\cite[Section~6]{hadas2026columnar}, with a parameter at most $C't^{c'}$; the overlaps between neighboring squares only cost a bounded power, since the squares have a fixed size.

    To pass from squares to enlarged cells, note that $z\in \Psi_o(\sigma)$ if and only if $\sigma$ passes the test with orientation $o$ at each of the finitely many $x$ such that $x+\set{0,1}^2\subseteq Q_z^R$.
    The intersection and grouping inequalities of~\cite[Lemmas~2.15 and~2.16]{he2025extended}, adapted from~\cite[Section~6]{hadas2026columnar}, therefore bound the strong percolation parameter of $\Psi_o$ by a constant times a fixed positive power of the previous one.
    In particular, $\Psi_o$ has a unique infinite $\Box$-component $\Psi_o^\infty$ almost surely, which is strongly percolating with the same parameter, and~\eqref{I:pre:path} follows from the path inequality of~\cite[Lemma~6.4]{hadas2026columnar}.
    By~\eqref{I:pre:path}, the $\boxtimes$-components of $\Z^2\setminus \Psi_o^\infty$ are almost surely finite, and hence so are those of $\Psi_{o'}\subseteq\Z^2\setminus \Psi_o^\infty$, which also shows that $o$ is unique.
    Finally, if two choices of $L$ and $R$ gave different orientations $o\ne o'$, then, by~\eqref{I:pre:path} with $d=0$, a fixed vertex would, with positive probability, lie in a cell of $\Psi_o^\infty$ for the first choice and in a cell of $\Psi_{o'}^\infty$ for the second, so that it would be covered by dimers of both orientations, which is absurd.
\end{proof}

For a translation-invariant ergodic Gibbs measure $\P$, we write $\Ori{\P}$ for the orientation $o$ of Proposition~\ref{I:pre:sea}, and we call $\P$ \textbf{vertical} or \textbf{horizontal} if $\Ori{\P}$ is $\mathrm{ver}$ or $\mathrm{hor}$, respectively.
A translation-invariant Gibbs measure is called vertical if almost all of its ergodic components are vertical.
We record three consequences of Proposition~\ref{I:pre:sea}, which are the only ways in which orientational order enters the rest of this part.

\begin{corollary}\label{I:pre:circuits}
    Let $L,R\ge1$, and let $\beta\ge\beta_0$, with $\beta_0$ as in Proposition~\ref{I:pre:sea}.
    \begin{enumerate}[label=(\alph*)]
        \item \label{I:itm:circuits - existence} There exist translation-invariant ergodic Gibbs measures of both orientations, and $\varphi$ maps those of one orientation to those of the other.
        \item \label{I:itm:circuits - circuits} Let $\P$ be a translation-invariant ergodic Gibbs measure, and let $k\ge0$.
        Then, as $d\to\infty$, the probability that $\Psi_{\Ori{\P}}^\infty$ contains a $\Box$-circuit surrounding $\set{-k,\dots,k}^2$ inside the annulus $\set{z\in\Z^2\mid d\le\dbars{z}_\infty\le2d}$ tends to one.
        \item \label{I:itm:circuits - density} In a vertical Gibbs measure, every vertex is covered by a vertical dimer with probability at least $1-Ct^c$.
    \end{enumerate}
\end{corollary}

\begin{proof}
    For~\ref{I:itm:circuits - existence}, note that the Gibbs measures on the tori $\Lambda_N$ with even $N$ are invariant under the translations of $\Z^2$, so that, by compactness, they have a subsequential limit, which is a translation-invariant Gibbs measure~\cite{georgii2011gibbs}.
    By the ergodic decomposition theorem~\cite[Theorem~(14.17)]{georgii2011gibbs}, almost all of its ergodic components are Gibbs measures, and we pick one of them.
    Its push-forward under $\varphi$ is again a translation-invariant ergodic Gibbs measure, since the model is invariant under $\varphi$, and it has the other orientation, since $\varphi$ maps cells to cells and exchanges the two orientations of dimers.

    For~\ref{I:itm:circuits - circuits}, suppose that $d>k$ and that no such circuit exists.
    By planar duality, some $\boxtimes$-path in $\Z^2\setminus \Psi_{\Ori{\P}}^\infty$ then crosses the annulus, so that it starts at some $z$ with $\dbars{z}_\infty=d$ and reaches sup-distance $d$ from $z$.
    By~\eqref{I:pre:path} and a union bound over the $8d$ possible starting points, the probability of this event is at most $8d(Ct^c)^{d+1}$, which tends to zero as $d\to\infty$ once $Ct^c<1$.

    For~\ref{I:itm:circuits - density}, it suffices to treat ergodic measures, and then~\eqref{I:pre:path} with $d=0$ shows that the cell containing a given vertex belongs to $\Psi_{\mathrm{ver}}^\infty$, and hence the vertex is covered by a vertical dimer, with probability at least $1-Ct^c$.
\end{proof}

From now until Section~\ref{I:sec:identify}, we work in the vertical phase.

\section{Transfer matrix and effective generator}\label{I:sec:memory}

In the vertical phase, a typical configuration consists of vertically covered vertices, interrupted by vacancies, by small components of horizontal dimers, and, far more rarely, by the larger defects that Section~\ref{I:sec:contours} treats with contours.
In this section, we make precise the transfer matrix announced in Section~\ref{I:sec:strategy}, which reads such configurations row by row.
We set it up for configurations without vacancies and without contours: vacancies act within a pair of rows (Lemma~\ref{I:reg:rules}), so that they can be added afterwards, in Section~\ref{I:sec:remainder}.
The main difficulty is that a component of horizontal dimers may extend over several rows, so that the transfer matrix must remember the components that it has started but not yet finished reading.
The main result of this section, Proposition~\ref{I:reg:effective}, shows that this memory disappears from long products of the transfer matrix: up to a correction that vanishes to high order, such a product is the exponential of an effective generator acting on crossing patterns alone, whose coefficients are local and whose leading term is the hopping in~\eqref{I:eqn:intro-schematic}.

Section~\ref{I:sec:crossing} defines crossing patterns and computes how the two simplest defects act on them.
Section~\ref{I:sec:memory-matrix} then builds the transfer matrix with memory for configurations whose components of horizontal dimers are drawn from a finite list, and Section~\ref{I:sec:effective} reduces its long products to the effective generator.

\subsection{Crossing patterns}\label{I:sec:crossing}

Throughout this section, we fix an integer $N\ge2$ and consider $N$ consecutive columns of $\Z^2$, labeled $1,\dots,N$, either with free ends, in which case no dimer crosses the lateral boundary, or, when $N$ is even, closed into a cycle.
Consider a horizontal line separating two consecutive rows.
For each column $i$, let $b_i=1$ if a vertical dimer crosses the line in column $i$, and $b_i=0$ otherwise.
The \textbf{crossing pattern} at the line is the vector $\xi\in\set{0,1}^N$ with entries $\xi_i\coloneqq b_i+i\bmod2$, that is, the vector $b$ with its entries on the odd columns complemented.
We call the entries of $\xi$ equal to one \textbf{particles}, and we write $\mathcal{N}$ for the number of particles, viewed as the diagonal matrix $\mathcal{N}\ket{\xi}=(\sum_i\xi_i)\ket{\xi}$.
Here and below, we identify functions of crossing patterns with vectors in $\R^{\set{0,1}^N}=(\R^2)^{\otimes N}$, with standard basis $(\ket{\xi})_{\xi\in\set{0,1}^N}$.
As usual, matrices act on column vectors, so that the entry $\bra{\xi'}B\ket{\xi}$ of a matrix $B$ describes a transition from the pattern $\xi$ at a lower line to the pattern $\xi'$ at a higher line, and products of transfer matrices are read from right to left, that is, from the bottom up.

A vertex covered by a vertical dimer lies in exactly one of the two vertical edges immediately below and above it.
Hence, a row of vertically covered vertices maps $b$ to $1-b$ entrywise, and therefore maps the crossing pattern $\xi$ to its complement $\cC\xi$, where
\[
    X_i=\begin{pmatrix}0&1\\1&0\end{pmatrix}_i
    \quad\text{and}\quad
    \cC\coloneqq\prod_{i=1}^NX_i,
\]
and the subscript $i$ indicates that a matrix acts on the entry of column $i$, the identity acting on all other entries.
Consequently, two rows of vertically covered vertices leave the crossing pattern unchanged, which reflects the two ways of tiling each column by vertical dimers (Lemma~\ref{I:pre:ground}).
This description of the rows of a dimer configuration by the edges that cross a line goes back to Lieb's transfer matrix solution of the dimer problem~\cite{lieb1967solution}.

Besides $X_i$, we use the Pauli matrix
\[
    Y_i=\begin{pmatrix}0&-\mathrm i\\\mathrm i&0\end{pmatrix}_i
\]
and, for adjacent columns $i$ and $i+1$, the hopping matrix
\begin{equation}\label{I:reg:hop}
    A_i\coloneqq\ket{10}\bra{01}+\ket{01}\bra{10}=\tfrac12\bigl(X_iX_{i+1}+Y_iY_{i+1}\bigr),
\end{equation}
where $\ket{10}\bra{01}$ acts on the entries of columns $i$ and $i+1$.
Thus, $A_i$ moves a particle to the neighboring column when the latter is empty, and it annihilates the patterns in which both or neither of the two columns carry a particle.
In the language of quantum spin chains, $A_i$ is the hopping term of the XX chain, which the Jordan--Wigner transformation maps to free fermions~\cite{lieb1961two}.

The following lemma makes precise how the two simplest defects act on crossing patterns, as illustrated in Figure~\ref{I:fig:rules}.
We call a vacancy or a horizontal dimer \textbf{isolated} if all vertices adjacent to it are covered by vertical dimers, so that its weight is $t^{E_{\mathrm{vac}}}$ or $t^3$, respectively, by Section~\ref{I:sec:energy}.

\begin{lemma}\label{I:reg:rules}
    Consider a pair of consecutive rows, and consider the configurations of the pair in which every vertex is covered by a vertical dimer, except for a single isolated defect at a fixed horizontal position, which may lie in either row of the pair.
    Summed over these two rows, the weights of such configurations, as transitions from the crossing pattern below the pair to the crossing pattern above it, form the matrix $t^{E_{\mathrm{vac}}}X_i$ if the defect is a vacancy in column $i$, and the matrix $t^3A_i$ if it is a horizontal dimer covering columns $i$ and $i+1$.
\end{lemma}

\begin{proof}
    On the columns not touched by the defect, the two rows are covered vertically and leave the crossing pattern unchanged, as explained above.
    Consider first a vacancy in column $i$.
    Since no dimer covers the vacancy, neither of the two vertical edges at the vacancy is occupied.
    If the vacancy lies in the lower row of the pair, then no dimer crosses the line below the pair in column $i$, while the vertex above the vacancy, which is covered by a vertical dimer, is matched upward, so that a dimer crosses the line above the pair.
    In other words, $b_i=0$ below the pair and $b_i=1$ above it.
    If the vacancy lies in the upper row, then, symmetrically, $b_i=1$ below and $b_i=0$ above.
    Since the staggering of column $i$ is the same at both lines, the two positions contribute the two off-diagonal entries of $X_i$, each with the weight $t^{E_{\mathrm{vac}}}$ of an isolated vacancy.

    Consider next a horizontal dimer covering columns $i$ and $i+1$.
    If it lies in the lower row, then $b_i=b_{i+1}=0$ below the pair and $b_i=b_{i+1}=1$ above it, and the reverse holds if it lies in the upper row.
    Exactly one of the columns $i$ and $i+1$ is odd, so that the staggering turns the pairs $00$ and $11$ of entries of $b$ into the two patterns of the entries $(\xi_i,\xi_{i+1})$ with exactly one particle.
    The two positions of the dimer therefore map each of these patterns to the other, which gives the two summands of~\eqref{I:reg:hop}, each with the weight $t^3$ of an isolated horizontal dimer.
\end{proof}

Lemma~\ref{I:reg:rules} describes the defects that fit within a pair of rows.
A component of horizontal dimers that extends over several rows, however, such as two horizontal dimers stacked on top of each other, does not fit within a pair of rows, and the next subsection equips the transfer matrix with a memory that keeps track of such components.

\subsection{A transfer matrix with memory}\label{I:sec:memory-matrix}

We now read configurations without vacancies row by row.
In such a configuration, every vertex is covered by a dimer, so that the vertices not covered by vertical dimers form components of horizontal dimers.
By a \textbf{shape}, we mean a finite $\Box$-connected set of vertices together with a tiling of it by horizontal dimers, considered up to translation.
In accordance with Section~\ref{I:sec:energy}, the \textbf{energy} of a shape is half the size of its edge boundary, which is the energy of a component of this shape surrounded by vertically covered vertices.
Every shape has width at least two and height at least one, and hence energy at least $3$, with equality only for the single horizontal dimer.

We fix a finite list $\mathcal{S}$ of shapes and consider the configurations of the columns $1,\dots,N$ without vacancies in which every component of horizontal dimers is a translate of a shape in $\mathcal{S}$.
Later, in Section~\ref{I:sec:contours}, the list $\mathcal{S}$ will consist of all shapes of energy at most $E_{\mathrm{vac}}$, which include the single horizontal dimer since $E_{\mathrm{vac}}\ge3$.
For a shape $S\in\mathcal{S}$ and a column $i$, we write $p=(S,i)$ for the translates of $S$ whose leftmost column is $i$, we call $p$ a \textbf{placement}, and we call these translates, which differ from one another by vertical shifts, the \textbf{copies} of $p$.
We write $e_p$ for the energy of $S$.

While the transfer matrix reads the rows of a copy, it must remember which of its rows have been read.
To this end, we attach to every placement $p$ a \textbf{reading window} of $d_p$ consecutive rows, which consists of the rows of $S$ together with at least one additional row below and one above them, and which depends only on $S$; see Figure~\ref{I:fig:window}.
The additional rows ensure that two copies whose vertices are adjacent, one above the other, are read at the same time, so that the transfer matrix can detect that they touch.
Larger windows will be convenient in Section~\ref{I:sec:remainder}, where local tests need to inspect vertices near a copy.
At each horizontal line, the \textbf{memory} of column $i$ stores, for every placement $p$ with leftmost column $i$, the set of \textbf{ages} of the copies of $p$ whose windows contain rows both below and above the line, where the age of such a copy is the number of rows of its window below the line, an element of $\set{1,\dots,d_p-1}$.
The \textbf{state} at a line consists of the crossing pattern and the memories of all columns, and we write $\sV$ for the space of functions of states, which is the tensor product over the columns of the spaces of functions of their entries and memories.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.74,
        vtx/.style={circle,fill=black,inner sep=0pt,minimum size=3.5pt},
        vdimer/.style={line width=6pt,line cap=round,draw=gray!55},
        vstub/.style={line width=6pt,line cap=butt,draw=gray!55},
        hdimer/.style={line width=6pt,line cap=round,draw=black!70},
        cutline/.style={densely dashed,thin}]
        \fill[gray!15] (1.55,0.55) rectangle (3.45,4.45);
        \foreach \x in {0,5} {
            \draw[vdimer] (\x,0) -- (\x,1);
            \draw[vdimer] (\x,2) -- (\x,3);
            \draw[vdimer] (\x,4) -- (\x,5);
        }
        \foreach \x in {1,4} {
            \draw[vstub] (\x,-0.75) -- (\x,0.08);
            \draw[vdimer] (\x,1) -- (\x,2);
            \draw[vdimer] (\x,3) -- (\x,4);
            \draw[vstub] (\x,4.92) -- (\x,5.75);
        }
        \foreach \x in {2,3} {
            \draw[vdimer] (\x,0) -- (\x,1);
            \draw[vdimer] (\x,4) -- (\x,5);
        }
        \draw[hdimer] (2,2) -- (3,2);
        \draw[hdimer] (2,3) -- (3,3);
        \foreach \y in {0.5,1.5,2.5,3.5,4.5} \draw[cutline] (-0.7,\y) -- (5.7,\y);
        \node[right] at (5.7,1.5) {\small age $1$};
        \node[right] at (5.7,2.5) {\small age $2$};
        \node[right] at (5.7,3.5) {\small age $3$};
        \foreach \x in {0,...,5} \foreach \y in {0,...,5} \node[vtx] at (\x,\y) {};
    \end{tikzpicture}
    \caption{A component of two horizontal dimers (dark), of energy $4$, in a vertical background, with its reading window of four rows shaded: the two rows of the component and one additional row on each side.
    At each of the three dashed lines inside the window, the memory of the leftmost column of the component stores the age of the window, that is, the number of its rows below the line; at the two outer lines, the window is not recorded.}
    \label{I:fig:window}
\end{figure}

The \textbf{transfer matrix} $T$, which adds a single row, acts on $\sV$ as follows.
Consider a row, with the state $(\xi,\fm)$ at the line below it and the state $(\xi',\fm')$ at the line above it, where $\fm$ and $\fm'$ collect the memories of all columns.
The corresponding entry of $T$ vanishes unless the following three conditions hold.
\begin{enumerate}
    \item The memories $\fm'$ arise from $\fm$ by increasing every age by one, deleting the copies whose windows end with the row, and adding, with age one, copies whose windows begin with the row.
    \item The copies present in $\fm$ or in $\fm'$ have pairwise disjoint and non-adjacent sets of vertices.
    \item At every vertex of the row that one of these copies covers, no vertical dimer crosses the line below or the line above it, whereas at every other vertex of the row, exactly one of these two lines is crossed, that is, $\xi'_i=1-\xi_i$.
\end{enumerate}
If these conditions hold, the entry equals the product of $x_p$ over all copies whose windows contain the row, where $(x_p)_p$ are formal variables, one for each placement.
Thus, a copy of $p$ pays the factor $x_p$ on each row of its window, and $x_p^{d_p}$ in total, so that the substitution
\begin{equation}\label{I:reg:subst}
    x_p=t^{e_p/d_p}
\end{equation}
gives every complete copy its weight $t^{e_p}$.
The following lemma confirms that $T$ is the transfer matrix of the configurations described above and records its two basic symmetries.
In its statement, $\iota_0$ denotes the embedding of crossing patterns into states with empty memories.

\begin{lemma}\label{I:reg:basic}
    \begin{enumerate}[label=(\alph*)]
        \item \label{I:itm:basic - trace} Let $n>\max_p d_p$.
        After the substitution~\eqref{I:reg:subst}, $\tr T^n$ equals the sum, over the configurations of the columns $1,\dots,N$ that are periodic in the vertical direction with period $n$, have no vacancies, and have all their components of horizontal dimers translates of shapes in $\mathcal{S}$, of the product of $t^{e}$ over these components, where $e$ is the energy of the shape of the component.
        \item \label{I:itm:basic - symmetries} We have
        \begin{equation}\label{I:reg:zero}
            T(0)=\iota_0\cC\iota_0^{\mathsf T}
            \quad\text{and}\quad
            T\mathcal{N}=(N-\mathcal{N})T,
        \end{equation}
        where $T(0)$ is the value of $T$ at $x=0$, and $\mathcal{N}$ acts on the crossing pattern alone.
    \end{enumerate}
\end{lemma}

\begin{proof}
    For~\ref{I:itm:basic - trace}, consider a sequence of states around a vertical circle of length $n$ that has nonzero weight.
    Since every window is shorter than the circle, every copy appears in the sequence as a run of consecutive ages $1,2,\dots,d_p-1$, which determines the row at which its window begins.
    By the second and third conditions, the copies present are exactly the components of horizontal dimers of a configuration without vacancies, in which all other vertices are covered by vertical dimers whose crossings are recorded by the crossing patterns.
    Conversely, every configuration of the stated kind determines such a sequence of states.
    Since each copy pays $x_p^{d_p}=t^{e_p}$, the claim follows.

    For~\ref{I:itm:basic - symmetries}, note first that, at $x=0$, every transition involving a copy has weight zero, so that only the transitions between empty memories in which all vertices of the row are covered vertically remain, and these map $\xi$ to $\cC\xi$.
    For the second identity, a vertex covered vertically turns a particle into an empty entry or vice versa, since $\xi'_i=1-\xi_i$.
    The two vertices of a horizontal dimer lie in adjacent columns, exactly one of which is odd, so that the crossing patterns at the lines below and above the dimer carry exactly one particle in these two columns.
    Summing over the row, we see that every transition with nonzero weight maps a pattern with $k$ particles to a pattern with $N-k$ particles.
\end{proof}

Lemma~\ref{I:reg:basic} shows that, when all variables vanish, $T$ complements the crossing pattern and keeps the memory empty, so that $T(0)^2$ is the projection onto states with empty memories.
The next subsection follows this projection as the variables are turned on.

\subsection{The effective generator}\label{I:sec:effective}

Since the entries of $T$ are polynomials in the variables $x_p$, we treat $T$, and all the matrices derived from it below, as formal power series in these variables, with matrix coefficients, on the fixed set of columns $1,\dots,N$.
The \textbf{degree} of a monomial is its total degree, counting multiplicities, and a statement up to a given degree therefore concerns finitely many coefficients.
By~\eqref{I:reg:zero},
\[
    T(0)^2=\iota_0\cC\iota_0^{\mathsf T}\iota_0\cC\iota_0^{\mathsf T}=\Pi_0\coloneqq\iota_0\iota_0^{\mathsf T},
\]
which is the projection onto states with empty memories.
Thus, at $x=0$, the eigenvalues of $T^2$ are $1$, with the states with empty memories as eigenvectors, and $0$.
In the manner of Kato's perturbation theory~\cite[Chapter~II]{kato1976perturbation}, we follow the eigenvalue $1$ as the variables are turned on, and we obtain the following description of long products of $T$, which is the main result of this section.

\begin{proposition}\label{I:reg:effective}
    There exist formal power series $\iota$, $\rho$ and $G$ in the variables $(x_p)_p$, with real matrix coefficients, where $\iota$ maps functions of crossing patterns to functions of states, $\rho$ maps functions of states to functions of crossing patterns, and $G$ acts on functions of crossing patterns, with the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{I:itm:effective - projection} $\rho\iota=1$, $\iota(0)=\iota_0$, $\rho(0)=\iota_0^{\mathsf T}$ and $G(0)=0$; moreover, $\Pi\coloneqq\iota\rho$ is a projection commuting with $T$.
        \item \label{I:itm:effective - slab} For every even $n\ge2$,
        \begin{equation}\label{I:reg:slab}
            T^n=\iota e^{nG}\rho+\bigl((1-\Pi)T\bigr)^n,
        \end{equation}
        where every monomial of the last term has degree at least $n$.
        \item \label{I:itm:effective - symmetries} $G$ commutes with $\mathcal{N}$ and $\cC$.
        \item \label{I:itm:effective - locality} In every monomial of $G$ with a nonzero coefficient, the exponent of each variable $x_p$ is divisible by $d_p$, and the placements whose variables appear in the monomial occupy intervals of columns that, once enlarged by one column on either side, form a family that is connected under intersection.
        The coefficient of the monomial acts on the union of these enlarged intervals, as the identity on the other columns.
        In particular, for a fixed list $\mathcal{S}$ and a fixed degree, these coefficients are, up to translation, finitely many matrices, which do not depend on $N$.
        \item \label{I:itm:effective - leading} If $\mathcal{S}$ contains the single horizontal dimer, then, after the substitution~\eqref{I:reg:subst}, $G$ is a power series in $t$ with matrix coefficients, and
        \begin{equation}\label{I:reg:generator}
            2G=t^3\sum_iA_i+O(t^4),
        \end{equation}
        where the sum runs over the pairs of adjacent columns, and $O(t^4)$ denotes a series whose terms have order at least $t^4$.
    \end{enumerate}
\end{proposition}

In words, once the memory is compressed away, a slab of $n$ rows acts on crossing patterns through $e^{nG}$, where $G$ is a local generator whose leading part is the hopping of Lemma~\ref{I:reg:rules}.
The rest of this subsection proves Proposition~\ref{I:reg:effective}: we construct the spectral projection (Lemma~\ref{I:reg:projection}) and extract the generator (Lemma~\ref{I:reg:reduction}), and we then establish its locality (Lemma~\ref{I:reg:connected}), the completeness of the copies in its monomials (Lemma~\ref{I:reg:whole}), and its leading term (Lemma~\ref{I:reg:leading}).
We begin with the spectral projection.

\begin{lemma}\label{I:reg:projection}
    There exist formal power series $\Pi$, $\iota_1$, $\rho_1$ and $\widehat T$, with real matrix coefficients, where $\Pi$ acts on functions of states, $\iota_1$ and $\rho_1$ map between functions of crossing patterns and functions of states as $\iota_0$ and $\iota_0^{\mathsf T}$ do, and $\widehat T$ acts on functions of crossing patterns, such that $\Pi$ is a projection commuting with $T$ and $\mathcal{N}$, $\rho_1\iota_1=1$, $\iota_1\rho_1=\Pi$, $T\iota_1=\iota_1\widehat T$, $\iota_1(0)=\iota_0$ and $\rho_1(0)=\iota_0^{\mathsf T}$.
    Moreover, $\iota_1$ and $\rho_1$ commute with $\mathcal{N}$.
\end{lemma}

\begin{proof}
    Since $T(0)^2=\Pi_0$ is a projection, the resolvent $(z-T(0)^2)^{-1}=z^{-1}(1-\Pi_0)+(z-1)^{-1}\Pi_0$ is a linear combination of $1$ and $\Pi_0$ with coefficients that are rational in $z$ and have poles only at $0$ and $1$.
    Expanding $(z-T^2)^{-1}$ around $T(0)^2$, we see that each of its coefficients is a rational function of $z$ with poles only at $0$ and $1$, so that, coefficient by coefficient,
    \[
        \Pi\coloneqq\frac{1}{2\pi\mathrm i}\oint_{\abs{z-1}=1/2}(z-T^2)^{-1}\,\rmd z
    \]
    is well defined, with real coefficients, since they are residues of rational functions with real coefficients.
    The resolvent identity shows that $\Pi^2=\Pi$, and clearly $\Pi(0)=\Pi_0$.
    Moreover, $\Pi$ commutes with $T$, and it commutes with $\mathcal{N}$ because $T^2$ does, by~\eqref{I:reg:zero}.

    Next, the series $D\coloneqq\iota_0^{\mathsf T}\Pi\iota_0$ has constant term $1$, so that it is invertible, and we set
    \[
        \iota_1\coloneqq\Pi\iota_0D^{-1},
        \qquad
        \rho_1\coloneqq\iota_0^{\mathsf T}\Pi,
        \qquad
        \widehat T\coloneqq\rho_1T\iota_1.
    \]
    Then, $\rho_1\iota_1=DD^{-1}=1$, so that $\iota_1\rho_1$ is a projection.
    Since $\Pi\iota_1=\iota_1$ and $\rho_1\Pi=\rho_1$, the difference $\Pi-\iota_1\rho_1$ is a projection as well, and its constant term is $\Pi_0-\iota_0\iota_0^{\mathsf T}=0$.
    However, a projection $E$ with vanishing constant term vanishes, since otherwise the lowest degree of the monomials of $E^2=E$ would be at least twice that of $E$.
    Hence, $\Pi=\iota_1\rho_1$, and since $T$ commutes with $\Pi$, we get $T\iota_1=T\Pi\iota_1=\Pi T\iota_1=\iota_1\rho_1T\iota_1=\iota_1\widehat T$.
    Finally, $\iota_1$ and $\rho_1$ commute with $\mathcal{N}$ because $\Pi$, $\iota_0$ and $D$ do.
\end{proof}

By~\eqref{I:reg:zero}, the compressed matrix $\widehat T$ satisfies $\widehat T(0)=\cC$, and, like $T$, it reverses the number of particles, in the sense that $\widehat T\mathcal{N}=(N-\mathcal{N})\widehat T$.
Its square is therefore close to the identity and preserves the number of particles, which allows us to take its logarithm.

\begin{lemma}\label{I:reg:reduction}
    There exist formal power series $\iota$, $\rho$ and $G$ such that $\rho\iota=1$, $\iota\rho=\Pi$, $\iota(0)=\iota_0$, $\rho(0)=\iota_0^{\mathsf T}$, $G(0)=0$, $G$ commutes with $\mathcal{N}$ and $\cC$, and~\eqref{I:reg:slab} holds for every even $n\ge2$, with every monomial of its last term of degree at least $n$.
\end{lemma}

\begin{proof}
    Throughout the proof, all square roots and logarithms are taken through the power series about the identity, which apply to formal power series with constant term $1$.
    Let
    \[
        Y\coloneqq\widehat T(\widehat T^2)^{-1/2},
        \qquad
        S\coloneqq(Y\cC)^{1/2},
        \qquad
        G\coloneqq\tfrac12S^{-1}\log(\widehat T^2)\,S,
        \qquad
        \iota\coloneqq\iota_1S,
        \qquad
        \rho\coloneqq S^{-1}\rho_1.
    \]
    These are well defined since $\widehat T(0)^2=1$ and $Y(0)\cC=\cC^2=1$.
    Since $\widehat T$ commutes with $\widehat T^2$, we have $Y^2=1$, and $Y$, like $\widehat T$, reverses the number of particles.
    Hence, $Y\cC$ preserves the number of particles, and so does $S$.
    Moreover, $\cC(Y\cC)\cC=\cC Y=(Y\cC)^{-1}$, so that $\cC S\cC$ and $S^{-1}$ are two square roots of $(Y\cC)^{-1}$ with constant term $1$.
    By uniqueness of such square roots, $\cC S\cC=S^{-1}$, and hence $S\cC S^{-1}=S^2\cC=Y$.
    Since $\log(\widehat T^2)$ commutes with $Y$ and with $\mathcal{N}$, it follows that $G$ commutes with $S^{-1}YS=\cC$ and with $\mathcal{N}$.

    Next, the definition of $G$ gives $\widehat T^2=Se^{2G}S^{-1}$, so that $\widehat T^n=Se^{nG}S^{-1}$ for every even $n$.
    Together with $T\iota_1=\iota_1\widehat T$, this yields
    \[
        T^n\Pi=T^n\iota_1\rho_1=\iota_1\widehat T^n\rho_1=\iota e^{nG}\rho.
    \]
    On the other hand, $T$ commutes with $\Pi$, so that $T^n(1-\Pi)=((1-\Pi)T)^n$, and adding the two identities gives~\eqref{I:reg:slab}.
    Finally, $(1-\Pi(0))T(0)=(1-\Pi_0)\iota_0\cC\iota_0^{\mathsf T}=0$, so that each factor $(1-\Pi)T$ has vanishing constant term, and the last term of~\eqref{I:reg:slab} has degree at least $n$.
    The remaining identities $\rho\iota=1$, $\iota\rho=\Pi$, $\iota(0)=\iota_0$ and $\rho(0)=\iota_0^{\mathsf T}$ follow from Lemma~\ref{I:reg:projection} and $S(0)=1$.
\end{proof}

With the generator in hand, we turn to its structure.
The first structural property is locality: variables belonging to placements far apart cannot combine into a single monomial of $G$, because the corresponding copies never interact.

\begin{lemma}\label{I:reg:connected}
    For each placement $p$, let $I_p$ be the interval of columns occupied by $p$, enlarged by one column on either side.
    In every monomial of $G$ with a nonzero coefficient, the intervals $I_p$ of the placements $p$ whose variables appear in the monomial form a family that is connected under intersection.
    The coefficient of the monomial acts on the union of these intervals, as the identity on the other columns, and it commutes there with the number of particles and with the complement.
    Moreover, if all variables are set to zero except those of two families of placements with disjoint unions of enlarged intervals, then $\iota$ and $\rho$ factor as tensor products over the two unions and the remaining columns.
\end{lemma}

\begin{proof}
    Fix a monomial and set to zero every variable that does not appear in it, which does not change its coefficient.
    Suppose that the remaining placements split into two families with disjoint unions of enlarged intervals.
    Copies from the two families are never rejected against each other, since their vertices are neither shared nor adjacent, and a copy whose variable vanishes cannot appear in a transition of nonzero weight.
    Hence, $T$ factors as a tensor product of the transfer matrices of the two families, each acting on its own union of columns, and of the transfer matrix of the remaining columns, which read only vertical dimers.
    For such a product, the spectral projection of the square onto the eigenvalues near $1$ is the tensor product of the corresponding projections of the factors, since every other summand of the spectral decomposition of the square contains a factor with vanishing constant term.
    Consequently, $\iota_1$, $\rho_1$ and $\widehat T$ factor, and so do the square roots in the proof of Lemma~\ref{I:reg:reduction}, by uniqueness.
    Thus, $\iota$ and $\rho$ factor, and the logarithm gives $G=G_1\otimes1\otimes1+1\otimes G_2\otimes1+1\otimes1\otimes G_3$, where $G_3=0$ because the compressed transfer matrix of the remaining columns is exactly $\cC$.
    In particular, $G$ contains no monomial with variables from both families, which proves the connectedness, and the coefficient of the monomial acts as the identity outside the union of the intervals.
    The commutation relations follow from Lemma~\ref{I:reg:reduction}, coefficient by coefficient.
    This use of the additivity of the generator to obtain connected coefficients is the linked-cluster argument for effective generators~\cite[Section~4.3]{bravyi2011schrieffer}.
\end{proof}

Since the placements of a monomial of degree $k$ number at most $k$ and have bounded widths, Lemma~\ref{I:reg:connected} shows that the union of their enlarged intervals spans at most $Ck$ columns.
For a fixed list $\mathcal{S}$, the coefficients of $G$ of degree $k$ therefore arise, up to translation, from finitely many computations on intervals of bounded length, and they do not depend on $N$, which is the last assertion of Proposition~\ref{I:reg:effective}\ref{I:itm:effective - locality}.
The second structural property is that the monomials of $G$ consist of complete copies, so that the substitution~\eqref{I:reg:subst} turns them into integer powers of $t$.

\begin{lemma}\label{I:reg:whole}
    In every monomial of $G$, as well as in every monomial of $\iota_0^{\mathsf T}\iota$ and of $\rho\iota_0$, the exponent of each variable $x_p$ is divisible by $d_p$.
\end{lemma}

\begin{proof}
    We expand $(z-T^2)^{-1}$ around $T(0)^2=\Pi_0$, whose resolvent is a linear combination of $1$ and $\Pi_0$, and then the inverse $D^{-1}$, the square roots and the logarithm in the proofs of Lemmas~\ref{I:reg:projection} and~\ref{I:reg:reduction}.
    This expresses every coefficient of $G$, $\iota_0^{\mathsf T}\iota$ and $\rho\iota_0$ through products of matrices of the form $\iota_0^{\mathsf T}T^j\iota_0$ and of matrices that act on crossing patterns alone, because every occurrence of $\Pi_0=\iota_0\iota_0^{\mathsf T}$ splits a product of powers of $T$ into such factors.
    A matrix $\iota_0^{\mathsf T}T^j\iota_0$ sums over the histories of $j$ rows that begin and end with empty memories, so that every copy started within these rows is also completed within them and contributes exactly $d_p$ factors $x_p$.
    Since products preserve the divisibility of exponents by $d_p$, the claim follows.
\end{proof}

Finally, we compute the leading term of $G$, which comes from single horizontal dimers and is determined by Lemma~\ref{I:reg:rules}.

\begin{lemma}\label{I:reg:leading}
    Suppose that $\mathcal{S}$ contains the single horizontal dimer.
    Then, after the substitution~\eqref{I:reg:subst}, the series $G$, $\iota_0^{\mathsf T}\iota$ and $\rho\iota_0$ become power series in $t$, and~\eqref{I:reg:generator} holds.
\end{lemma}

\begin{proof}
    By Lemma~\ref{I:reg:whole}, the substitution~\eqref{I:reg:subst} turns each monomial of the three series into $t$ raised to the sum of the energies of the complete copies that it contains, which is an integer.
    Since every shape has energy at least $3$, with equality only for the single horizontal dimer, the three series have no terms of order $t$ or $t^2$, and their terms of order $t^3$ come from single copies of the horizontal dimer.

    To compute the term of order $t^3$ of $G$, let $n=2l$ be even and large, and sandwich~\eqref{I:reg:slab} between states with empty memories:
    \[
        \iota_0^{\mathsf T}T^n\iota_0=(\iota_0^{\mathsf T}\iota)\,e^{nG}\,(\rho\iota_0)+\iota_0^{\mathsf T}\bigl((1-\Pi)T\bigr)^n\iota_0.
    \]
    The last term has degree at least $n$, and hence, after the substitution, order at least $n\min_p(e_p/d_p)$ in $t$, which exceeds $3$ when $n$ is large.
    The term of order $t^3$ on the right-hand side is therefore $n$ times the term of order $t^3$ of $G$, plus a matrix that does not depend on $n$.
    On the left-hand side, the term of order $t^3$ is the sum, over all positions of a single horizontal dimer whose window lies within the $n$ rows, of the corresponding transfers.
    For a given pair of adjacent columns and either row of a pair of rows, there are $l+O(1)$ such positions, those near the ends being excluded because their windows would leave the $n$ rows.
    As in the proof of Lemma~\ref{I:reg:rules}, the positions in the lower and upper rows of the pairs contribute the two summands of $A_i$, so that the term of order $t^3$ on the left-hand side equals $l\sum_iA_i$ plus a matrix that does not depend on $l$.
    Comparing the coefficients of $l$ gives~\eqref{I:reg:generator}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:reg:effective}]
    Items~\ref{I:itm:effective - projection}--\ref{I:itm:effective - symmetries} follow from Lemmas~\ref{I:reg:projection} and~\ref{I:reg:reduction}, Item~\ref{I:itm:effective - locality} follows from Lemmas~\ref{I:reg:connected} and~\ref{I:reg:whole} and the discussion after Lemma~\ref{I:reg:connected}, and Item~\ref{I:itm:effective - leading} is Lemma~\ref{I:reg:leading}.
\end{proof}

Proposition~\ref{I:reg:effective} describes the part of the vertical phase without vacancies.
Over a slab of $2h$ rows, as in Section~\ref{I:sec:energy}, it gives the evolution $e^{2hG}$, whose leading part is the hopping evolution $e^{sA}$ with $A=\sum_iA_i$ and $s=ht^3$, by~\eqref{I:reg:generator}.
By Lemma~\ref{I:reg:rules}, the vacancies, which we add in Section~\ref{I:sec:remainder}, flip the entries of the crossing pattern with strength $m=ht^{E_{\mathrm{vac}}}$ at each column.
When $\mu=3a$, these two strengths are of the same order.
For larger $\mu$, the vacancies are weaker, and the shapes of energy between $4$ and $E_{\mathrm{vac}}$, which enter $G$ at the orders $t^4,\dots,t^{\floor{E_{\mathrm{vac}}}}$ by Lemma~\ref{I:reg:whole}, are at least as important as the vacancies; for this reason, the list $\mathcal{S}$ contains all of them.
The next section shows that all remaining defects are rarer than vacancies by a fixed positive power of $t$, so that they can be treated as perturbations.

\section{Contour representation of the vertical phase}\label{I:sec:contours}

Section~\ref{I:sec:memory} describes the vertical phase in the absence of vacancies, under the assumption that every component of horizontal dimers is drawn from a finite list of shapes.
A typical configuration of the vertical phase, however, also contains vacancies, components of horizontal dimers of high energy, and regions that locally look horizontal.
This section organizes all these defects into two classes.
The defects whose weight is at least that of an isolated vacancy, which we call low-energy defects, are kept exactly, so that the transfer matrix of Section~\ref{I:sec:memory}, supplemented by the vacancies, describes them.
All other defects are grouped into contours, in the spirit of Pirogov--Sinai theory~\cite{pirogov1975phase,zahradnik1984alternate}, and the interior of a contour that faces the horizontal orientation is replaced by a vertical interior, at the cost of a ratio of partition functions in the weight of the contour.

The outcome consists of two results.
The first, Proposition~\ref{I:ph:code}, is an exact representation of partition functions with vertical boundary condition in terms of contours and low-energy defects in a vertical background.
The second, Proposition~\ref{I:ph:shell}, shows that the total weight of the contours that affect a given column within a slab of $2h$ rows is smaller than the corresponding weight of isolated vacancies by a fixed positive power of $t$.

A simple observation makes this organization possible.
By~\eqref{I:pre:BL} and~\eqref{I:pre:E}, the energy of a configuration depends only on which vertices are vacant, which are covered by horizontal dimers, and which are covered by vertical dimers, and not on the dimers themselves.
In particular, the energy does not change when the vertical dimers covering a fixed set of vertices are rearranged, so that the representation can leave these dimers free and keep track of them only through the crossing patterns of Section~\ref{I:sec:memory}.

The section is organized as follows.
Section~\ref{I:sec:low-energy} identifies the low-energy defects and the energy gap above them.
Section~\ref{I:sec:contour-def} defines contours and their labels, and Section~\ref{I:sec:physical-surface} compares the partition functions with horizontal and vertical boundary conditions.
Section~\ref{I:sec:contour-repr} then proves the exact representation, and Section~\ref{I:sec:contour-weights} bounds the weights of contours.

\subsection{Low-energy defects}\label{I:sec:low-energy}

Throughout this section, we fix $\mu\ge3a$, so that $E_{\mathrm{vac}}\ge3$, and we work in the vertical phase.
We call a vertex \textbf{non-vertical} if it is not covered by a vertical dimer, that is, if it is a vacancy or it is covered by a horizontal dimer, and we call a finite $\Box$-component of non-vertical vertices a \textbf{defect}.
Every vertex adjacent to a defect $J$ is then covered by a vertical dimer, and we now show that the vacancies and broken links that~\eqref{I:pre:E} charges near $J$ can be read off from the runs of $J$.
Here, a \textbf{run} of $J$ is a maximal interval of vertices of $J$ in one row or in one column.
Let $\mathrm{run}_1(J)$ be the number of maximal horizontal intervals of horizontally covered vertices of $J$, and let $\mathrm{run}_2(J)$ be the number of vertical runs of $J$.
Beyond each of the two ends of such a horizontal interval lies a broken link, namely a horizontal edge with exactly one endpoint covered by a horizontal dimer, and beyond each of the two ends of a vertical run of $J$ lies a broken link, namely a vertical edge joining a vertex of $J$ to a vertex covered by a vertical dimer.
Conversely, by~\eqref{I:pre:BL}, every broken link with an endpoint in $J$ arises in this way.
Therefore, the \textbf{energy} of $J$, that is, the total contribution to~\eqref{I:pre:E} of the vacancies of $J$ and of the broken links with an endpoint in $J$, is
\begin{equation}\label{I:ph:run}
    e(J)=(E_{\mathrm{vac}}-1)\abs{J\cap\mathrm{Vac}(\sigma)}+\mathrm{run}_1(J)+\mathrm{run}_2(J).
\end{equation}
Since distinct defects share neither vacancies nor broken links, the energy of a configuration with finitely many non-vertical vertices is the sum of the energies of its defects.
For a defect without vacancies, \eqref{I:ph:run} recovers the energy $\frac12\abs{\partial J}$ of Section~\ref{I:sec:energy}, and for a single vacancy, which has no horizontal run and one vertical run, it gives $E_{\mathrm{vac}}$.

We call a defect a \textbf{low-energy defect} if it is a single vacancy or if it has no vacancies and energy at most $E_{\mathrm{vac}}$.
In the second case, the defect, together with its tiling by horizontal dimers, is a translate of a shape of energy at most $E_{\mathrm{vac}}$ in the sense of Section~\ref{I:sec:memory-matrix}, and from now on, we let $\mathcal{S}$ be the list of all such shapes.
The following lemma shows that all other defects are separated from the low-energy ones by an energy gap.

\begin{lemma}\label{I:ph:gap}
    Let $k_+\coloneqq\floor{E_{\mathrm{vac}}}+1$.
    Every defect that is not a low-energy defect has energy at least $k_+$.
    Moreover, up to translation, there are finitely many low-energy defects, so that the list $\mathcal{S}$ is finite.
\end{lemma}

\begin{proof}
    A defect consisting of at least two vacancies and no horizontally covered vertex has at least one vertical run, and hence energy at least $2(E_{\mathrm{vac}}-1)+1$ by~\eqref{I:ph:run}.
    A defect containing both a vacancy and a horizontally covered vertex pays $E_{\mathrm{vac}}-1$ for the vacancy, contains a horizontal interval of horizontally covered vertices, and meets at least two columns, each of which contains a vertical run, so that its energy is at least $E_{\mathrm{vac}}+2$.
    Both lower bounds are at least $k_+$, since $E_{\mathrm{vac}}\ge3$.
    Finally, a defect without vacancies has energy $\mathrm{run}_1(J)+\mathrm{run}_2(J)$, which is an integer, and which is at least the sum of the width and the height of $J$, since every row and every column that $J$ meets contains a run of $J$.
    Such a defect therefore has energy at least $k_+$ unless its energy is at most $E_{\mathrm{vac}}$, and, up to translation, there are finitely many defects of energy at most $E_{\mathrm{vac}}$, each with finitely many tilings.
\end{proof}

\subsection{Contours and their labels}\label{I:sec:contour-def}

The defects that are not low-energy defects, as well as the regions that locally look horizontal, are rare but may be large, and we group them by coarse-graining.
We fix an even integer $L>2(E_{\mathrm{vac}}+3)+6$ and use the cells $Q_z=Lz+\set{0,\dots,L-1}^2$ of Section~\ref{I:sec:orientation}, which we identify with their indices $z\in\Z^2$.
Distances between cells are measured by the sup-norm of the difference of their indices, and, for a set $A$ of cells and an integer $d\ge0$, we write $A^{(d)}$ for the set of cells within distance $d$ of $A$.
We call a cell \textbf{good} of orientation $o\in\cO$ if every vertex of the $3\times3$ block of cells centered at it is covered by an $o$-oriented dimer, in accordance with Section~\ref{I:sec:orientation} for $R=L$, and \textbf{bad} if it is good of neither orientation.

Next, we fix an integer $r\ge3$, and we join two bad cells if their $r$-neighborhoods intersect.
We call the connected components of the resulting graph on bad cells \textbf{clusters}.
For a finite cluster $K$, its \textbf{support} is $S\coloneqq K^{(r)}$, the finite $\Box$-components of $\Z^2\setminus S$ are its \textbf{interior components}, and the union of $S$ with its interior components is its \textbf{hull}; see Figure~\ref{I:fig:contour}.
We write $n\coloneqq\abs{S}$ for the number of cells of $S$.
The key property of supports is that they are surrounded by good cells of a single orientation on each side.

\begin{lemma}\label{I:ph:faces}
    Let $K$ be a finite cluster with support $S$, and let $I$ be a $\Box$-component of $\Z^2\setminus S$.
    Then, the cells of $S$ that share a side with $I$ are good and have a common orientation, which we call the \textbf{label} of $I$.
\end{lemma}

\begin{proof}
    First, a cell within distance $r$ of two bad cells lies in both of their $r$-neighborhoods, so that these bad cells are joined.
    Consequently, distinct clusters have disjoint supports, and every bad cell of $S$ belongs to $K$, so that its $r$-neighborhood lies in $S$.
    A cell of $S$ sharing a side with $I$ has a neighbor outside $S$, and it is therefore good.
    Next, $S$ is $\Box$-connected, as a union of squares of cells centered at the cells of $K$ that intersect along the cluster.
    After filling all components of $\Z^2\setminus S$ other than $I$, the connectivity of exterior boundaries of planar sets~\cite{timar2013boundary} shows that the cells of $S$ sharing a side with $I$ are connected through steps across sides or corners.
    Two good cells sharing a side or a corner have overlapping $3\times3$ blocks, so that they have the same orientation, which proves the claim.
\end{proof}

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.4]
        \fill[gray!22] (1,1) rectangle (15,12);
        \fill[white] (4,4) rectangle (12,9);
        \fill[gray!70] (2,2) rectangle (14,3);
        \fill[gray!70] (2,10) rectangle (14,11);
        \fill[gray!70] (2,2) rectangle (3,11);
        \fill[gray!70] (13,2) rectangle (14,11);
        \fill[gray!22] (6,2) rectangle (7,3);
        \fill[gray!22] (9,10) rectangle (10,11);
        \fill[gray!22] (13,5) rectangle (14,6);
        \fill[gray!22] (2,7) rectangle (3,8);
        \draw[gray!60,thin] (0,0) grid (16,13);
        \draw[thick] (1,1) rectangle (15,12);
        \draw[thick] (4,4) -- (12,4) -- (12,9) -- (4,9) -- cycle;
        \node[align=center,font=\small] at (8,6.5) {interior\\label $\mathrm{hor}$};
        \node[fill=white,inner sep=1.5pt,font=\small] at (8,0.5) {exterior, label $\mathrm{ver}$};
    \end{tikzpicture}
    \caption{A cluster $K$ of bad cells (dark) and its support $S$ (shaded, with dark cells included), drawn with $r=1$ for legibility, whereas the construction uses $r\ge3$.
    The support separates the exterior from one interior component, which here consists of good cells of horizontal orientation.
    By Lemma~\ref{I:ph:faces}, the cells of $S$ adjacent to each component of the complement of $S$ are good and share the label of that component.}
    \label{I:fig:contour}
\end{figure}

We record three simple facts about supports, which we use repeatedly.
First, at most $4Ln$ edges of $\Z^2$ join the interior components of $S$ to $S$, since each cell of $S$ has four sides of length $L$.
Second, the hull of $S$ has at most $n^2$ cells, since it lies in the smallest rectangle of cells containing $S$.
Third, each interior component $I$ has a $\Box$-connected complement, because $S$ is $\Box$-connected and every other component of $\Z^2\setminus S$ touches $S$.
Consequently, the hull of every support contained in $I$ is contained in $I$ as well, which allows us to treat supports inside interior components by induction.

\subsection{Boundary conditions and pressure}\label{I:sec:physical-surface}

The weight of a contour will involve the partition functions of its interior components with horizontal and with vertical boundary conditions.
This subsection defines these partition functions and shows that both have the pressure $\psi$ of~\eqref{I:pre:pressure}, up to boundary terms (Lemmas~\ref{I:ph:lower} and~\ref{I:ph:upper}), which is why replacing a horizontal interior by a vertical one costs only a boundary term.

Let $D$ be a finite union of cells, let $\abs{D}$ be the number of vertices of $D$, and let $b(D)$ be the number of edges of $\Z^2$ with exactly one endpoint in $D$.
The \textbf{boundary layer} of $D$ consists of the cells of $D$ within distance $r+1$ of $\Z^2\setminus D$.
For $o\in\cO$, a configuration of $D$ with \textbf{$o$-boundary condition} is a configuration of the dimers with both endpoints in $D$, or with one endpoint in $D$ and crossing its boundary in the direction $o$, such that every vertex of the boundary layer is covered by an $o$-oriented dimer.
Such a configuration determines a \textbf{boundary pattern} $\tau$, which records, for each edge parallel to $o$ leaving $D$, whether the dimer covering its inside endpoint crosses the boundary along this edge.
We write $Z_{o,\tau}(D)$ for the sum of $t^E$ over the configurations of $D$ with $o$-boundary condition and boundary pattern $\tau$, where $E$ is the energy~\eqref{I:pre:E} computed as if every vertex outside $D$ were covered by an $o$-oriented dimer, so that no broken link crosses the boundary of $D$.
If there are $k$ edges parallel to $o$ leaving $D$, we set
\begin{equation}\label{I:ph:cap}
    Z_o(D)\coloneqq2^{-k/2}\sum_\tau Z_{o,\tau}(D).
\end{equation}
In other words, each boundary entry is left free, with the two weights $(1,1)/\sqrt2$ of a unit vector.
Since every cell can be tiled by $o$-oriented dimers inside it, $Z_o(D)>0$.
Finally, the reflection $\varphi$ exchanges the two orientations and leaves the pressure $\psi$ unchanged.

\begin{lemma}\label{I:ph:lower}
    For all sufficiently small $t$, both orientations $o\in\cO$, and every finite union of cells $D$,
    \[
        \log Z_o(D)\ge\psi\abs{D}-Cb(D).
    \]
    Here and in the rest of this section, constants may depend on $\mu/a$, $L$ and $r$.
\end{lemma}

\begin{proof}
    By the symmetry $\varphi$, it suffices to treat the vertical orientation.
    We compare $Z_{\mathrm{ver}}(D)$ with the restriction to $D$ of a translation-invariant vertical Gibbs measure $\P$, which exists by Corollary~\ref{I:pre:circuits}, through the Gibbs variational inequality, after repairing the configuration in the boundary layer of $D$.

    Let $h(\P)$ and $e(\P)$ denote the entropy and the energy per vertex of $\P$, where the energy is measured by~\eqref{I:pre:E} and the cost of each broken link is allocated in equal halves to its two endpoints.
    With the same allocation, the expected energy of the restriction of the configuration to $D$ is $e(\P)\abs{D}$, by translation invariance.
    By the Gibbs variational principle for finite-range interactions on a finite alphabet~\cite[Chapter~15]{georgii2011gibbs}, we have $\psi=h(\P)+e(\P)\log t$.
    The principle applies here despite the hard-core constraint, because partition functions of a square of side $\ell$ with different admissible exteriors, or with free or periodic boundary conditions, differ by a factor $e^{O(\ell)}$.
    Indeed, clearing the vertices of an inner boundary layer of the square, removing the dimers that touch them, installing the edges into the square prescribed by an admissible exterior, and leaving the remaining exposed vertices vacant changes only $O(\ell)$ terms of~\eqref{I:pre:E} and forgets only $O(\ell)$ digits of information.
    Moreover, let $X_D$ record, at each vertex of $D$, whether it is vacant or in which direction its partner lies.
    Then, the entropy of $X_D$ under $\P$ is at least $\abs{D}h(\P)$, by the chain rule in lexicographic order, in which each digit is conditioned on a subset of its full past.

    To satisfy the boundary condition, we repair the configuration in the boundary layer as follows.
    The intersection of the boundary layer with a column of $\Z^2$ consists of intervals of even length, since $D$ and its boundary layer are unions of cells of even side.
    We retile by vertical dimers each interval that contains a non-vertical vertex, keep the other intervals, remove the dimers cut by this operation, and leave their partners inside $D$ vacant.
    The partner of a horizontally covered vertex of the boundary layer lies either in an interval that is also retiled or deeper inside $D$, and, in the latter case, it is left vacant.
    Thus, each retiled interval releases at most two vertical partners, one at each end, and each originally non-vertical vertex releases at most one horizontal partner, so that at most $3M$ partners are released when the boundary layer contains $M$ non-vertical vertices.
    Every vertex whose type changes is an originally non-vertical vertex or a released partner, so that, by~\eqref{I:pre:E}, the energy increases by at most $CM$, where we allocate half of the original cost of each edge leaving $D$ to its inside endpoint; moreover, no broken link crosses the boundary after the repair.

    The repair loses little information.
    Recording the original digits of the boundary layer and of its neighborhood of one vertex, which contain at most $Cb(D)$ vertices, recovers the original configuration of $D$, so that the entropy decreases by at most $Cb(D)$, and the normalization $2^{-k/2}$ in~\eqref{I:ph:cap} costs at most $Cb(D)$ as well.
    By Corollary~\ref{I:pre:circuits}\ref{I:itm:circuits - density}, the expected number of non-vertical vertices in the boundary layer satisfies $\E_\P[M]\le Ct^cb(D)$, and $t^c\abs{\log t}$ is bounded.
    Applying the finite Gibbs variational inequality $\log Z_{\mathrm{ver}}(D)\ge H(Q)+\E_Q[E]\log t-Cb(D)$ to the law $Q$ of the repaired configuration now gives the claim.
\end{proof}

For the matching upper bound, we use the chessboard estimate on tori, which we recall from~\cite[Section~2.3]{he2025extended}.
Let $B\ge1$, let $N$ be a multiple of $2B$, and let $\cQ$ be a tiling of the torus $\Lambda_N$ by squares of side $B$, which are images of one another under reflections across the lines separating them.
For each square $Q\in\cQ$, let $A_Q$ be an event that depends only on the dimers in $Q$, and let $\widehat A_Q$ be the event that, for every $Q'\in\cQ$, the image of $A_Q$ under the reflections mapping $Q$ to $Q'$ occurs.
Then, the chessboard estimate asserts that
\begin{equation}\label{I:ph:chess}
    \P_{\Lambda_N}\Bigl(\bigcap_{Q\in\cQ}A_Q\Bigr)\le\prod_{Q\in\cQ}\P_{\Lambda_N}(\widehat A_Q)^{1/\abs{\cQ}},
\end{equation}
where $\P_{\Lambda_N}$ is the Gibbs measure on $\Lambda_N$.
A square on which no event is imposed contributes a factor of one, and the factor of $A_Q$ is its chessboard seminorm.
As in~\cite[Section~4.2.3]{he2025extended}, we translate the tiling when needed, so that the energy terms of interest lie strictly inside the squares.

\begin{lemma}\label{I:ph:mesh}
    There is $C>0$ such that the following holds for all sufficiently large integers $B$.
    Consider a pattern that prescribes, at each of at most $c_1b$ vertices of $\Lambda_N$, whether the vertex is vacant or in which direction its partner lies, and suppose that the pattern forces distinct terms of~\eqref{I:pre:E} with total energy $F$.
    Then, for every $N$ divisible by $2B$,
    \[
        \P_{\Lambda_N}(\text{pattern})\le e^{C_Bb}t^{(1-C/B)F}.
    \]
\end{lemma}

\begin{proof}
    A uniformly random translate of a tiling by squares of side $B$ puts any given vertex or edge, together with the neighboring vertices needed to read the relevant digits, strictly inside a square with probability at least $1-C/B$.
    Hence, some translate keeps strictly inside its squares energy terms of total energy at least $(1-C/B)F$, and we use this translate.
    We complete the prescribed digits on all squares that contain a retained term; since there are at most $Cb$ such squares, there are at most $e^{C_Bb}$ ways to do so.
    For a square with retained energy $f$, the event $\widehat A_Q$ forces the energy $f$ in each of the $\abs{\cQ}$ reflected copies of the square.
    Since all other energy terms are nonnegative, the partition function on $\Lambda_N$ is at least one, and the number of configurations is at most $5^{N^2}$, taking the $\abs{\cQ}$-th root bounds the chessboard seminorm of the square by $e^{C_B}t^f$.
    The chessboard estimate~\eqref{I:ph:chess} and a union bound over the completions give the claim.
\end{proof}

The next lemma glues partition functions with prescribed boundary conditions into a partition function on a torus.

\begin{lemma}\label{I:ph:join}
    Let $B$ be large, let $N$ be divisible by $2B$, and partition $\Lambda_N$ into finite unions of cells with a total interface length $b$, counted once.
    Then, for any assignment of orientations to these domains, the product of their partition functions~\eqref{I:ph:cap} is at most
    \[
        Z_{\Lambda_N}\exp\set[\big]{(C_B+C\abs{\log t}/B)\,b},
    \]
    where $Z_{\Lambda_N}$ is the partition function on $\Lambda_N$.
\end{lemma}

\begin{proof}
    Given configurations of the domains, we clear all vertices within one step of the interfaces, remove the dimers touching a cleared vertex, and leave their exposed partners vacant.
    This gives a configuration on $\Lambda_N$.
    Let $A$ consist of the cleared vertices and their neighborhood of one vertex, which contains every newly exposed partner.
    The original digits in $A$, together with the boundary patterns, recover the configurations of the domains.
    We charge to the new configuration all vacancy terms in $A$ and all terms of broken links incident to $A$; their total energy $F$ satisfies $F\le Cb$, since $\abs{A}=O(b)$.
    All other terms of the energy agree before and after the operation, the dropped terms are nonnegative, and the boundary factors are at most one, so that the product of the weights of the domains is at most $t^{-F}$ times the weight of the new configuration.
    There are $e^{O(b)}$ choices of the recovery digits and of the new digits in the neighborhood of one vertex of $A$ that force the energy $F$.
    Lemma~\ref{I:ph:mesh} bounds the probability of the forced pattern by $e^{C_Bb}t^{(1-C/B)F}$, which cancels the factor $t^{-F}$ up to $t^{-Cb/B}$, and the claim follows.
\end{proof}

\begin{lemma}\label{I:ph:upper}
    For every $\eta>0$, all sufficiently small $t$, both orientations $o\in\cO$, every finite union of cells $D$, and every boundary pattern $\tau$,
    \[
        \log Z_o(D),\ \log Z_{o,\tau}(D)\ \le\ \psi\abs{D}+(C_\eta+\eta\abs{\log t})\,b(D).
    \]
\end{lemma}

\begin{proof}
    Choose $B$ so large that the coefficient $C/B$ in Lemma~\ref{I:ph:join} is smaller than $\eta$.
    Enclose $D$ strictly in a square of side $\ell$ divisible by $2B$ and by $L$, and repeat this square $k\times k$ times on a torus of side $k\ell$, which yields $k^2$ disjoint copies of $D$ and a common complement $D_0$.
    Cutting the torus open along the outer boundary of the square of side $k\ell$, we apply the repair of Lemma~\ref{I:ph:lower} at the $k^2$ inner boundaries, and, along the outer boundary, we clear a layer of whole cells of fixed width, tile it by vertical dimers inside its cells, and leave the exposed partners inside vacant.
    Then, no dimer crosses the outer boundary, so that the configuration can be closed into a configuration on the torus, and this costs $O(k\ell)$ in energy and entropy, where the implied constant may depend on $t$; choosing $\ell$ large enough, we may ensure that this layer avoids the boundary layers of the copies of $D$.
    Hence,
    \[
        \log Z_{\mathrm{ver}}(D_0)\ge\psi\abs{D_0}-Ck^2b(D)-O(k\ell).
    \]
    On the other hand, Lemma~\ref{I:ph:join}, applied to the $k^2$ copies of $D$ with orientation $o$ and to $D_0$ with the vertical orientation, bounds $k^2\log Z_o(D)+\log Z_{\mathrm{ver}}(D_0)$ by $\log Z_{\Lambda_{k\ell}}+(C_B+\eta\abs{\log t})(k^2b(D)+O(k\ell))$.
    Subtracting the two bounds, dividing by $k^2$ and letting $k\to\infty$ with $\ell$ and $B$ fixed, the terms involving $\psi$ cancel, and we obtain the bound for $Z_o(D)$.
    Finally, \eqref{I:ph:cap} bounds every $Z_{o,\tau}(D)$ by $2^{b(D)/2}Z_o(D)$.
\end{proof}

\subsection{Exact contour representation}\label{I:sec:contour-repr}

We can now define contours and their weights, and prove that, together with the low-energy defects, they represent partition functions with vertical boundary condition exactly.

Consider a finite cluster $K$ of bad cells whose support $S$ has the unbounded component of its complement labeled vertical.
We call $K$ the cluster of a \textbf{contour} if at least one of its interior components is labeled horizontal, or if all its interior components are labeled vertical but $S$ contains a defect that is not a low-energy defect.
In the second case, every defect meeting $S$ is contained in $S$, since the cells of $S$ adjacent to the complement of $S$ are good and vertical.
The clusters of bad cells that are not clusters of contours contain only low-energy defects, which are recorded individually.
The \textbf{contour} $\Gamma$ itself specifies $K$, $S$, every vacancy in $S$, every horizontally covered vertex in $S$ together with the direction of its partner, and the labels of the interior components; the other vertices of $S$ are covered by vertical dimers, which $\Gamma$ leaves free.

A proposed contour $\Gamma$ is tested as follows.
We assign to every cell outside $S$ the label of its component of the complement, ignoring the dimers there, and recompute the bad cells and their clusters.
We require that $K$ be a cluster with support $S$, that the labels and the defining property of a contour agree with those specified by $\Gamma$, and that the prescribed partners are consistent with each other.
The \textbf{energy} $E_\Gamma$ of $\Gamma$ is the energy~\eqref{I:pre:E} of the resulting assignment of types to vertices, which is well defined since~\eqref{I:pre:E} depends only on these types.
All its nonzero terms lie in $S$, since the types agree across the boundary of $S$.
Finally, for every interior component $I$ labeled horizontal, $\Gamma$ determines a boundary pattern $\tau_I$ on the horizontal edges entering $I$: an entry is one precisely when the partner of the adjacent vertex of $S$ lies across the edge.

We give a low-energy defect $J$ the weight $t^{e(J)}$ and a contour $\Gamma$ the weight
\begin{equation}\label{I:ph:ratio}
    a_\Gamma\coloneqq t^{E_\Gamma}\prod_{I\text{ labeled horizontal}}\frac{Z_{\mathrm{hor},\tau_I}(I)}{Z_{\mathrm{ver}}(I)},
\end{equation}
where the product runs over the interior components of $\Gamma$ labeled horizontal; in particular, a contour whose numerator vanishes has weight zero.
The ratio replaces the horizontal filling of $I$ by a vertical one, as in the contour representations of Pirogov--Sinai theory~\cite{zahradnik1984alternate}; the corresponding construction for oriented rods appears in~\cite[Eq.~(4.30)]{ioffe2006entropy}, and Jauslin and Lieb bound a related cost of changing the boundary orientation for interacting dimers~\cite[Lemma~5.6]{jauslin2018nematic}.
Lemmas~\ref{I:ph:lower} and~\ref{I:ph:upper} compare both partition functions in~\eqref{I:ph:ratio} with the same pressure, which makes these ratios harmless.

We now specify which families of contours and low-energy defects may coexist.
For a low-energy defect $J$, let $C(J)$ be the set of cells containing vertices of $J$.
A family of contours and low-energy defects is \textbf{compatible} in a finite union of cells $D$ if the supports of the contours are disjoint and contained in $D$; if, for every low-energy defect $J$ of the family, the set $C(J)^{(r+1)}$ is contained in $D$ and disjoint from the supports of the contours; and if distinct low-energy defects have disjoint and non-adjacent sets of vertices.
Distinct sets $C(J)^{(r+1)}$ may intersect, which reflects the fact that the bad cells created by nearby low-energy defects may merge into a single cluster, while the energy remains the sum~\eqref{I:ph:run} over the defects.

Given a compatible family in $D$, we sum over the vertical dimers through their crossings.
At every vertex that is neither in a low-energy defect nor prescribed by a contour to be vacant or horizontally covered, we require exactly one of the two vertical edges at the vertex to be occupied, whereas at every vacant or horizontally covered vertex, we require both vertical edges to be unoccupied.
At a vertical edge joining the support of a contour to an interior component $I$ labeled horizontal, we separate the two endpoints: the endpoint in $S$ sees the edge unoccupied, with coefficient one, while the endpoint in $I$ sees either value, with coefficient $2^{-1/2}$ each, so that $I$ becomes a domain with vertical boundary condition normalized as in~\eqref{I:ph:cap}.
The vertical edges joining $S$ to interior components labeled vertical keep a common occupation on both sides.
The \textbf{auxiliary partition function} $Z^{\mathrm{aux}}(D)$ is the sum, over the compatible families in $D$ and over the occupations of the vertical edges satisfying these constraints, of the products of the coefficients and of the weights of the contours and low-energy defects.
The main result of this subsection asserts that it coincides with the partition function of $D$ with vertical boundary condition.

\begin{proposition}\label{I:ph:code}
    For every finite union of cells $D$ with $\Box$-connected complement, $Z^{\mathrm{aux}}(D)=Z_{\mathrm{ver}}(D)$.
    The same identity holds between the corresponding partition functions with any prescribed boundary pattern on the vertical edges leaving $D$.
\end{proposition}

The proof of Proposition~\ref{I:ph:code} relies on the following lemma, which describes how contours and low-energy defects are read from a configuration.
To state it, consider the interior components of the contours of a configuration, nested inside one another; along each nested sequence, we call the first interior component labeled horizontal, as seen from the exterior, a \textbf{horizontal interior}.

\begin{lemma}\label{I:ph:records}
    Let $D$ be a finite union of cells with $\Box$-connected complement.
    For every configuration of $D$ with vertical boundary condition, the contours and low-energy defects outside its horizontal interiors form a compatible family in $D$, each horizontal interior $I$ carries the boundary pattern $\tau_I$, and the configuration restricted to $I$ has horizontal boundary condition with this boundary pattern.
    Conversely, every compatible family in $D$, together with such configurations of its horizontal interiors, arises in this way from exactly one configuration of $D$.
    The same holds, almost surely, in the infinite cluster of vertical cells of a translation-invariant vertical Gibbs measure.
\end{lemma}

\begin{proof}
    We first consider low-energy defects in a vertical background.
    The bad cells that a low-energy defect $J$ creates are precisely the cells of $C(J)^{(1)}$: a cell whose $3\times3$ block contains a vacancy is bad, and a block of $3\times3$ cells entirely covered by horizontal dimers cannot contain a vertex of $J$, since the component of horizontal dimers containing it would then be wider than $L$, whereas a low-energy defect has width and height at most $E_{\mathrm{vac}}<L$ by Lemma~\ref{I:ph:gap}.
    Taking $r$-neighborhoods gives the sets $C(J)^{(r+1)}$ in the definition of compatibility.
    These sets may intersect and thereby group arbitrarily many low-energy defects into one cluster, but the energy remains the sum~\eqref{I:ph:run}, and no cell adjacent to such a cluster can be good of horizontal orientation.

    Next, consider a contour.
    Every block of $3\times3$ cells centered at a cell of $K$ lies in $S$.
    Every cell outside $S$ within distance $r$ of $S$ is good, with the label of its side, since otherwise its $r$-neighborhood would meet $S$ and it would belong to $K$.
    Hence, the vertices adjacent to $S$ are surrounded by a layer, $r+1$ cells wide, of the labeled orientation, and, conversely, filling each component of the complement with such a layer preserves all the tests of badness across the boundary of $S$.
    At a corner of $S$, the two tests overlap and therefore prescribe the same orientation.
    Other bad cells joining $K$ would have $r$-neighborhoods meeting $S$, and the disjointness required by compatibility excludes exactly such a merger.
    A low-energy defect whose bad cells belong to $K$ has all of $C(J)^{(r+1)}$ inside $S$, so that it is already recorded by the contour.

    Finally, consider a finite union of cells $D$ with connected complement and vertical boundary condition.
    The outermost hulls are disjoint, and their exterior components are labeled vertical: following a path in the exterior from the outer boundary of a hull to the boundary layer of $D$, and bypassing any intervening hull along its boundary of good cells connected through sides and corners (Lemma~\ref{I:ph:faces}), we pass only through good cells, and good cells that touch have the same orientation.
    We repeat this reading in the interior components labeled vertical and stop at every horizontal interior.
    This procedure recovers the contours and leaves precisely the low-energy defects described above, and, conversely, filling the horizontal interiors reproduces the clusters at their boundaries, by the layer test of the previous paragraph.
    In the infinite cluster of vertical cells of a vertical Gibbs measure, we apply the same procedure inside the circuits provided by Corollary~\ref{I:pre:circuits}, using cells enlarged by more than $(2r+4)L$ vertices on each side.
    These circuits are then thick enough to separate both sides, even for the range $2r$ at which bad cells are joined, and arbitrarily large such circuits exist almost surely by~\eqref{I:pre:path}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:ph:code}]
    We proceed by induction on the number of cells of $D$.
    Every hull of a support in $D$ lies in $D$, since every cell outside $D$ can be joined to infinity without crossing the support.
    Each interior component $I$ has a connected complement, by the discussion after Lemma~\ref{I:ph:faces}, and has fewer cells than $D$.
    Fix the contours and low-energy defects that are visible before the horizontal interiors.
    Any other support, or set $C(J)^{(r+1)}$, that enters a horizontal interior lies entirely in it, since it must avoid the enclosing support.
    Thus, the compatible families inside a horizontal interior $I$ are exactly those of $I$ as a domain with vertical boundary condition, and the free boundary entries make the sum over them an independent factor, which equals $Z_{\mathrm{ver}}(I)$ by the induction hypothesis.
    The ratio in~\eqref{I:ph:ratio} replaces this factor by $Z_{\mathrm{hor},\tau_I}(I)$.
    In an interior component labeled vertical, we condition on the common occupations of the boundary edges and continue the reading.
    After these replacements, all boundary occupations match, and the contributions to~\eqref{I:pre:E} are those of the visible low-energy defects, of the supports of the contours, and of the configurations inserted into the horizontal interiors, with no energy across the boundaries between supports and interior components.
    By Lemma~\ref{I:ph:records}, every configuration of $D$ with vertical boundary condition arises exactly once in this way.
    The argument fixes the boundary pattern of $D$ throughout, so that it proves the identity with any prescribed boundary pattern, and summing over the patterns with the normalization~\eqref{I:ph:cap} gives the identity for $Z_{\mathrm{ver}}(D)$.
    Finally, a domain that contains no support of a contour provides the base of the induction, by~\eqref{I:ph:run}.
\end{proof}

On a torus, supports may wind around, and we use the representation only in an upper bound, in which we restrict the size of contours.

\begin{corollary}\label{I:ph:torus}
    Let $j\ge1$, and restrict the auxiliary partition function on $\Lambda_N$ to the contours whose hulls have at most $j$ cells.
    If $N$ is sufficiently large compared with $Lj$, then this restricted auxiliary partition function is at most $Z_{\Lambda_N}$.
\end{corollary}

\begin{proof}
    Each hull of at most $j$ cells is simply connected and embeds in a planar chart of the torus, and two such hulls are either disjoint or nested, one in an interior component of the other.
    Along a nested sequence, we replace the first horizontal interior by means of Proposition~\ref{I:ph:code}; all supports inside this interior automatically satisfy the restriction, since the interior is strictly smaller than the enclosing hull.
    To recover the contours outside the horizontal interiors from the resulting configuration, we form its clusters of bad cells on the torus.
    A winding cluster consists entirely of low-energy defects, and every cluster created by filling a horizontal interior lies strictly inside a hull of a recorded contour, by the layer test in the proof of Lemma~\ref{I:ph:records}.
    Among the contractible clusters, we read the labels on the sides outside their planar hulls, keep the contours up to the horizontal interiors, and read all visible low-energy defects directly.
    This recovers the terms of the restricted auxiliary partition function together with the sums over the fillings of their horizontal interiors, so that the restricted auxiliary partition function is a sum of weights of distinct configurations on $\Lambda_N$, each counted at most once.
\end{proof}

For the observables of Sections~\ref{I:sec:remainder}--\ref{I:sec:identify}, we encode the representation above by a finite amount of information per vertex, which we call the \textbf{auxiliary configuration}.
At each low-energy defect, we record its shape and its position relative to a fixed reference vertex of the shape.
At each cell of the support of a contour, we record the configuration data of the contour in the cell, whether the cell belongs to the cluster, and which neighboring cells belong to the same support; the last piece of information recovers each support as a connected set, even when two supports touch.
Together with the occupations of the vertical edges, these data specify every term of the auxiliary partition function.
Conversely, Proposition~\ref{I:ph:code} recovers a configuration of the model from the auxiliary configuration by drawing, independently in each horizontal interior, a configuration with horizontal boundary condition and the recorded boundary pattern.

\subsection{Weights of contours}\label{I:sec:contour-weights}

We finally bound the weights of contours, which is the second main result of this section.
Let $\kappa\coloneqq(k_+-E_{\mathrm{vac}})/2>0$, with $k_+$ as in Lemma~\ref{I:ph:gap}.
By a slab, we mean $2h$ consecutive rows as in~\eqref{I:pre:slab}, and we say that a contour \textbf{affects} a pair consisting of a column and a slab if its support, or the neighborhood of it that the tests of compatibility inspect, meets that column within that slab.

\begin{proposition}\label{I:ph:shell}
    For all sufficiently small $t$, the sum of the weights $a_\Gamma$ of the contours $\Gamma$ that affect a given pair of a column and a slab is $O(ht^{E_{\mathrm{vac}}+\kappa})=O(mt^\kappa)$.
    The same bound holds after multiplying each weight $a_\Gamma$ by $e^{C'k}$, where $k$ is the number of pairs of a column and a slab that $\Gamma$ affects and $C'>0$ is any fixed constant.
\end{proposition}

In words, contours are rarer than isolated vacancies by the factor $t^\kappa$, even after any fixed exponential cost per affected column and slab, which Section~\ref{I:sec:remainder} will need.
The proof combines two lower bounds on the energy of a contour, one proportional to the size of its support and one above the energy of a vacancy.

\begin{lemma}\label{I:ph:bare}
    There is $c>0$ such that $E_\Gamma\ge cn$ for every contour $\Gamma$ whose support has $n$ cells.
\end{lemma}

\begin{proof}
    The $3\times3$ block of cells centered at a bad cell contains a vacancy, which costs $E_{\mathrm{vac}}-1$, or two adjacent vertices of different types, in which case the edge joining them is a broken link by~\eqref{I:pre:BL}, which costs $\frac12$.
    Each such term of~\eqref{I:pre:E} lies in boundedly many blocks, and $n\le(2r+1)^2\abs{K}$.
    Summing over the bad cells of $K$ gives the claim.
\end{proof}

\begin{lemma}\label{I:ph:above}
    Every contour $\Gamma$ satisfies $E_\Gamma\ge k_+$.
\end{lemma}

\begin{proof}
    If all interior components of $\Gamma$ are labeled vertical, then $S$ contains a defect that is not a low-energy defect, and Lemma~\ref{I:ph:gap} gives the claim.
    Otherwise, the assignment of types used to define $E_\Gamma$ contains an entire cell covered by horizontal dimers, at the boundary of an interior component labeled horizontal.
    Along each of the $L$ rows of this cell, the maximal interval of horizontally covered vertices that contains the row of the cell is bounded on both sides, since the exterior of $S$ is assigned the vertical type.
    Its two ends give two horizontal broken links, which lie in $S$ since the types agree across the boundary of $S$, so that $E_\Gamma\ge L\ge k_+$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:ph:shell}]
    By Lemmas~\ref{I:ph:lower} and~\ref{I:ph:upper}, the terms $\psi\abs{I}$ cancel in each ratio in~\eqref{I:ph:ratio}, and the total boundary of the interior components is at most $4Ln$.
    Hence, each ratio is at most $e^{C_\eta b}t^{-\eta b}$, where $b$ is the boundary of the corresponding interior component.
    Choose $0<\theta<1$ such that $(1-\theta)k_+>E_{\mathrm{vac}}+\kappa$, which is possible since $k_+>E_{\mathrm{vac}}+\kappa$, and then choose $\eta$ with $4L\eta<\theta c/2$, where $c$ is as in Lemma~\ref{I:ph:bare}.
    Applying Lemma~\ref{I:ph:bare} to the fraction $\theta$ of $E_\Gamma$ and Lemma~\ref{I:ph:above} to the fraction $1-\theta$, we get
    \begin{equation}\label{I:ph:small}
        0\le a_\Gamma\le t^{E_{\mathrm{vac}}+\kappa}\bigl(Ct^{\theta c/2}\bigr)^n.
    \end{equation}
    By traversing a spanning tree twice, the number of connected supports of $n$ cells containing a given cell is at most $C^n$, and each cell carries finitely many digits of configuration data, which gives at most $C_L^n$ contours with a given support.
    A contour with $n$ cells affects at most $C_Ln$ pairs of a column and a slab, so that, to affect a given pair, it must be translated so that one of its at most $C_Ln$ cells lies at one of the $h$ rows of the slab next to the given column, which gives at most $C_Lnh$ translations.
    The factor $e^{C'k}$, as well as the local transfer matrices and the factors at the ends of slabs that Section~\ref{I:sec:remainder} attaches to a contour, contribute at most $C_L^n$, since a contour affects at most $C_Ln$ pairs.
    Inserting these bounds into~\eqref{I:ph:small} leaves a convergent geometric series for all sufficiently small $t$, whose sum is $O(ht^{E_{\mathrm{vac}}+\kappa})$.
\end{proof}

\section{Stable polynomials near free hopping}\label{I:sec:margin}

With the exact representation of Section~\ref{I:sec:contours}, the rest of this part turns to the zero-free disk announced in Section~\ref{I:sec:strategy} and its consequences.
The plan is to approximate the transfer matrix over a slab by a product of local matrices whose boundary polynomials have no zeros in the unit polydisk, and then to absorb the remaining corrections with the margin provided by the vacancies.
This section supplies the local matrices.
Its main result, Proposition~\ref{I:marg:main}, shows that every sufficiently small perturbation of the hopping evolution on an interval of columns becomes, after a fixed change of basis at each column, an entrywise nonnegative matrix whose boundary polynomial has no zeros in the unit polydisk.
The key input is total positivity: the entries of the hopping evolution are minors of the evolution of a single particle, as for non-colliding random walks, so that a theorem of Purbhoo~\cite{purbhoo2018total} makes the associated polynomial real stable, and Br\"and\'en's criterion~\cite{branden2007polynomials} turns this into a margin of stability that survives small perturbations.
Sections~\ref{I:sec:word}--\ref{I:sec:identify} then assemble these matrices into the zero-free disk and identify the Gibbs measures.

Section~\ref{I:sec:boundary-polynomials} introduces the relevant polynomials, states Proposition~\ref{I:marg:main}, and explains with an example why single rows of the transfer matrix do not suffice.
Section~\ref{I:sec:rayleigh} proves a quantitative form of Br\"and\'en's criterion for polynomials of positive minors, and Section~\ref{I:sec:free-hopping} applies it to free hopping and completes the proof of Proposition~\ref{I:marg:main}.

\subsection{Boundary polynomials}\label{I:sec:boundary-polynomials}

Throughout this section, we fix an integer $W\ge1$ and consider the interval $[W]\coloneqq\set{1,\dots,W}$ of columns.
We identify a crossing pattern on $[W]$ with its set of particles $I\subseteq[W]$, and, for variables $x=(x_1,\dots,x_W)$, we write $x^I\coloneqq\prod_{i\in I}x_i$.
For a matrix $M$ on patterns that preserves the number of particles, that is, with $M_{I,J}=0$ unless $\abs{I}=\abs{J}$, we consider the polynomial
\begin{equation}\label{I:marg:oldsymbol}
    F_M(x,y)\coloneqq\sum_{\abs{I}=\abs{J}}M_{I,J}\,x^Iy^{[W]\setminus J}
\end{equation}
in the $2W$ variables $x_1,\dots,x_W,y_1,\dots,y_W$, in which the particles of the output pattern and the empty columns of the input pattern carry variables.
Every monomial of $F_M$ has degree $W$, and every variable appears in it with degree at most one, so that $F_M$ can be written as a polynomial in maximal minors (Lemma~\ref{I:marg:neighborhood}).
A polynomial with real coefficients is \textbf{real stable} if it has no zero at which every variable has positive imaginary part.
For polynomials of degree at most one in each variable, real stability has a convenient characterization due to Br\"and\'en~\cite[Theorem~5.6]{branden2007polynomials}: a nonzero such polynomial $f$ in $n$ variables is real stable if and only if its \textbf{Rayleigh differences} are nonnegative, that is,
\begin{equation}\label{I:marg:criterion}
    \Delta_{ij}f(x)\coloneqq\partial_if(x)\,\partial_jf(x)-f(x)\,\partial_i\partial_jf(x)\ge0
    \quad\text{for all }x\in\R^n\text{ and }i\ne j.
\end{equation}

Real stability is a property of the polynomial $F_M$, in which the input pattern enters through its empty columns.
For the multiplication of matrices, however, we need a polynomial in which both patterns enter through their particles, and we need its zeros to avoid a domain that is invariant under the gluing of indices.
For an arbitrary matrix $M$ on patterns, we therefore also consider its \textbf{boundary polynomial}
\begin{equation}\label{I:marg:boundary}
    Q_M(x,y)\coloneqq\sum_{I,J}M_{I,J}\,x^Iy^J,
\end{equation}
and, writing $\mathbb{D}\coloneqq\set{z\in\mathbb{C}\mid\abs{z}<1}$ for the open unit disk, we say that $Q_M$ is \textbf{zero-free in the polydisk} if it has no zero in $\mathbb{D}^{2W}$.
The passage from real stability of $F_M$ to the absence of zeros of a boundary polynomial in the polydisk is effected by a change of basis at each column, with the one-site matrices
\[
    U_0\coloneqq\frac{1}{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix},
    \qquad
    U\coloneqq\begin{pmatrix}1&0\\0&\mathrm i\end{pmatrix}U_0,
    \qquad
    U_W\coloneqq U^{\otimes W}.
\]

The matrices to which we apply these notions are perturbations of the hopping evolution on $[W]$.
Let $A_{[W]}\coloneqq\sum_{i=1}^{W-1}A_i$ be the hopping within $[W]$, with $A_i$ as in~\eqref{I:reg:hop}, let $\cC_{[W]}\coloneqq\prod_{i=1}^WX_i$ be the complement of the entries in $[W]$, and let $d_W\coloneqq\floor{W^2/4}$.
The main result of this section is the following.

\begin{proposition}\label{I:marg:main}
    Let $W\ge2$ and $\theta>0$.
    There exist $c,s_0>0$ such that, for all $0<s<s_0$, every real matrix $M$ on the patterns of $[W]$ that commutes with the number of particles and with $\cC_{[W]}$ and satisfies
    \begin{equation}\label{I:marg:closeness}
        \max_{I,J}\,\bigl|M_{I,J}-(e^{\theta sA_{[W]}})_{I,J}\bigr|\le c\,s^{2Wd_W}
    \end{equation}
    has the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{I:itm:marg - stable} The polynomial $F_M$ is real stable and has positive coefficients.
        \item \label{I:itm:marg - disk} The matrix $\widetilde M\coloneqq U_WMU_W^*$ is real and entrywise nonnegative, its entry between the empty patterns is positive, and its boundary polynomial $Q_{\widetilde M}$ is zero-free in the polydisk.
    \end{enumerate}
    For $W=1$, the matrices commuting with the number of particles and with $X_1$ are the multiples of the identity, and, for a positive multiple $\lambda\cdot1$, we have $\widetilde M=\lambda\cdot1$, with boundary polynomial $\lambda(1+xy)$, which is zero-free in the polydisk.
\end{proposition}

The assertion for $W=1$ is immediate, since $U$ is unitary and $\abs{xy}<1$ in the polydisk.
For $W\ge2$, Proposition~\ref{I:marg:main} concerns evolutions under hopping rather than single rows of the transfer matrix, and the following example shows that this distinction matters.

\begin{example}\label{I:marg:example}
    Consider four consecutive columns and a single row, with no vertical dimer crossing the line below the row, and with vacancies and dimers crossing the lateral ends forbidden.
    If every vertex of the row is covered by a vertical dimer, then the crossing pattern above the row has its particles at the columns $2$ and $4$.
    A horizontal dimer on the columns $1,2$, on the columns $2,3$, or on the columns $3,4$ moves the particles to the columns $\set{1,4}$, $\set{3,4}$ or $\set{2,3}$, respectively, with weight $t^3$, and two linked horizontal dimers covering the whole row move them to the columns $\set{1,3}$, with weight $t^5$.
    With variables $x_1,\dots,x_4$ attached to the particles above the row, the resulting polynomial and its Rayleigh difference are
    \[
        f=x_2x_4+t^3(x_1x_4+x_3x_4+x_2x_3)+t^5x_1x_3,
        \qquad
        \Delta_{12}f=(t^3x_4+t^5x_3)(x_4+t^3x_3).
    \]
    At $x_3=1$ and $-t^2<x_4<-t^3$, the Rayleigh difference is negative, so that, by~\eqref{I:marg:criterion}, $f$ is not real stable, for any $0<t<1$.
\end{example}

Thus, a single row does not lead to a real stable polynomial, whereas the exponential of the hopping does, with Rayleigh differences bounded below in a way that survives small perturbations.
This is why the approximation of Section~\ref{I:sec:word} uses products of short evolutions under hopping rather than products of rows.
The rest of this section proves Proposition~\ref{I:marg:main}.

\subsection{A quantitative Rayleigh criterion}\label{I:sec:rayleigh}

We begin with polynomials whose coefficients are the maximal minors of a matrix.
For a real $r\times n$ matrix with $r\le n$ and a set $I\subseteq[n]$ with $r$ elements, the \textbf{ordered maximal minor} with columns $I$ is the determinant of the $r\times r$ submatrix formed by the columns in $I$, taken in increasing order.
By a theorem of Purbhoo~\cite{purbhoo2018total}, if all ordered maximal minors $p_I$ of a real $r\times n$ matrix are positive, then the polynomial $\sum_{\abs{I}=r}p_Ix^I$ is real stable, so that its Rayleigh differences are nonnegative by~\eqref{I:marg:criterion}.
The following lemma makes this quantitative.
In its statement, $e_d$ denotes the elementary symmetric polynomial of degree $d$, that is, the sum of all squarefree monomials of degree $d$ in its arguments, with $e_0=1$ and $e_d=0$ for a degree $d$ outside the available range.

\begin{lemma}\label{I:marg:rayleigh}
    Let the coefficients of $f=\sum_{\abs{I}=r}p_Ix^I$ be the ordered maximal minors of a real $r\times n$ matrix, and suppose that $0<c_-\le p_I\le c_+$ for all $I$.
    Then, for all distinct $i,j\in[n]$ and all $x\in\R^n$,
    \begin{equation}\label{I:marg:lower}
        \Delta_{ij}f(x)\ge c_-^2\Bigl(\frac{c_-}{4c_+}\Bigr)^{n-2}e_{r-1}\bigl((x_k^2)_{k\notin\set{i,j}}\bigr).
    \end{equation}
\end{lemma}

\begin{proof}
    We proceed by induction on $n$, exploiting the room left by the lower bound $c_-$ on the minors through two elementary operations on adjacent columns.
    If $r=0$ or $r=n$, both sides of~\eqref{I:marg:lower} vanish, and if $n=2$ and $r=1$, the left-hand side equals $p_{\set{1}}p_{\set{2}}$, which is at least $c_-^2$, the right-hand side.

    Suppose now that $n\ge3$ and $0<r<n$.
    After exchanging $i$ and $j$ if necessary, we may assume that $i$ has a neighbor $k\ne j$ in $[n]$, that is, $\abs{i-k}=1$.
    We write $f=A+Bx_i+Cx_k+Dx_ix_k$, where $A$, $B$, $C$ and $D$ do not depend on $x_i$ and $x_k$.
    Adding $\gamma$ times column $k$ to column $i$ changes $f$ to $f+\gamma x_iC$, since the columns $i$ and $k$ are adjacent, so that replacing one by the other in an ordered minor introduces no sign.
    Similarly, adding $\gamma$ times column $i$ to column $k$ changes $f$ to $f+\gamma x_kB$.
    For $\gamma=-c_-/(2c_+)$, each minor changes by at most $c_-/2$, so that both new matrices still have positive maximal minors, and their polynomials are real stable by Purbhoo's theorem.
    A direct computation of the Rayleigh differences of the two new polynomials gives
    \begin{align*}
        \Delta_{ij}(f+\gamma x_iC)&=\Delta_{ij}f+\gamma\,\Delta_{kj}(f|_{x_i=0}),\\
        \Delta_{ij}(f+\gamma x_kB)&=\Delta_{ij}f+\gamma\,x_k^2\,\Delta_{kj}(\partial_if),
    \end{align*}
    and the left-hand sides are nonnegative by~\eqref{I:marg:criterion}.
    Adding the two inequalities and dividing by two, we obtain
    \[
        \Delta_{ij}f\ge\frac{c_-}{4c_+}\Bigl(\Delta_{kj}(f|_{x_i=0})+x_k^2\,\Delta_{kj}(\partial_if)\Bigr).
    \]

    It remains to bound the two differences on the right-hand side by induction.
    Both polynomials in them are again polynomials of maximal minors with values in $[c_-,c_+]$, now in $n-1$ variables.
    Indeed, setting $x_i=0$ deletes column $i$.
    Differentiating in $x_i$ selects the minors containing column $i$; for $r\ge2$, we apply a row operation of determinant one that turns column $i$ into the first unit vector, expand along it, omit its row and column, and change the sign of each remaining column that precedes $i$, to account for its position, and the ordered maximal minors of the resulting $(r-1)\times(n-1)$ matrix are exactly the coefficients of $\partial_if$.
    For $r=1$, the derivative $\partial_if$ is constant, and its Rayleigh differences vanish.
    By the induction hypothesis, the two differences are bounded below by $c_-^2(c_-/4c_+)^{n-3}$ times $e_{r-1}$ and $e_{r-2}$, respectively, of the squares of the variables other than $x_i$, $x_j$ and $x_k$.
    Since the terms of $e_{r-1}((x_m^2)_{m\notin\set{i,j}})$ split according to whether they contain $x_k^2$ or not, into $x_k^2$ times the second sum and the first sum, this proves~\eqref{I:marg:lower}.
\end{proof}

The lower bound~\eqref{I:marg:lower} controls the Rayleigh differences by the same elementary symmetric polynomial that bounds the effect of perturbing the coefficients, which gives the following stability under coefficient errors.

\begin{lemma}\label{I:marg:interior}
    In the setting of Lemma~\ref{I:marg:rayleigh}, suppose that $0<r<n$.
    Then, every real polynomial $g=\sum_{\abs{I}=r}g_Ix^I$ with
    \begin{equation}\label{I:marg:radius}
        \max_I\,\abs{g_I-p_I}\le\min\set[\bigg]{\frac{c_-}{2},\frac{c_-^2}{12\cdot4^nc_+}\Bigl(\frac{c_-}{4c_+}\Bigr)^{n-2}}
    \end{equation}
    has positive coefficients and is real stable.
\end{lemma}

\begin{proof}
    Let $\epsilon'$ denote the left-hand side of~\eqref{I:marg:radius}.
    The bound $\epsilon'\le c_-/2$ ensures that the coefficients of $g$ are positive, and hence that $g\ne0$.
    Next, expanding a polynomial of degree at most one in $x_i$ and $x_j$ as $A+Bx_i+Cx_j+Dx_ix_j$, we see that its Rayleigh difference $\Delta_{ij}$ equals $BC-AD$, which does not depend on $x_i$ and $x_j$.
    For $f$ and $g$, this difference consists of at most $2\cdot4^n$ products of two coefficients, each multiplying a monomial of degree $2r-2$ in the remaining variables, in which every variable has degree at most two.
    Dividing the variables of degree one equally between two factors, and including each variable of degree two in both, we write such a monomial as a product of two squarefree monomials of degree $r-1$; the absolute value of this product is at most the average of their squares, and hence at most $e_{r-1}((x_k^2)_{k\notin\set{i,j}})$.
    Since each product of two coefficients changes by at most $3c_+\epsilon'$, we obtain
    \[
        \Delta_{ij}g\ge\Delta_{ij}f-6\cdot4^nc_+\epsilon'\,e_{r-1}\bigl((x_k^2)_{k\notin\set{i,j}}\bigr)\ge0
    \]
    by Lemma~\ref{I:marg:rayleigh} and~\eqref{I:marg:radius}, and Br\"and\'en's criterion~\eqref{I:marg:criterion} shows that $g$ is real stable.
\end{proof}

\subsection{Free hopping on an interval}\label{I:sec:free-hopping}

We now apply these lemmas to the hopping evolution on $[W]$.
Let $\mathbf{a}$ be the $W\times W$ matrix of the hopping of a single particle within $[W]$, that is, the adjacency matrix of the path $1,2,\dots,W$, and let $\mathcal{K}_s\coloneqq e^{\theta s\mathbf{a}}$, where $\theta>0$ is fixed.
The following lemma identifies the entries of the hopping evolution $e^{\theta sA_{[W]}}$ between patterns with $k$ particles as minors of $\mathcal{K}_s$.
This is the continuous-time analogue of the determinantal formula of Karlin and McGregor for non-colliding particles~\cite{karlin1959coincidence}.

\begin{lemma}\label{I:marg:gaussian}
    Let $W\ge2$ and $0<s\le1$.
    For all patterns $I,J\subseteq[W]$ with $\abs{I}=\abs{J}$, the entry $(e^{\theta sA_{[W]}})_{I,J}$ equals the minor of $\mathcal{K}_s$ with rows $I$ and columns $J$, the empty minor being $1$.
    Moreover, all these entries lie between $c\,s^{d_W}$ and $C$, where $c,C>0$ depend only on $W$ and $\theta$.
\end{lemma}

\begin{proof}
    In the basis of ordered wedge products $e_{i_1}\wedge\dots\wedge e_{i_k}$ with $i_1<\dots<i_k$, the matrix entries of the $k$th exterior power of $\mathcal{K}_s$ are its ordered $k\times k$ minors.
    Differentiating in $\theta s$ shows that the generator of this exterior power moves one particle to an empty neighboring column with coefficient $1$: a move by one column preserves the order of the particles, and a move onto an occupied column produces a repeated index and hence zero.
    This generator is exactly the restriction of $A_{[W]}$ to patterns with $k$ particles, which proves the first claim, and, as in Schwarz's theorem on totally positive differential systems~\cite{schwarz1970totally}, it also yields positivity through paths.

    Indeed, the exponential series of $\theta sA_{[W]}$ has nonnegative entries, so that each entry is at least the contribution of any single sequence of moves.
    For ordered patterns $I=(i_a)$ and $J=(j_a)$ with $k$ particles, let $g_a\coloneqq\max\set{i_a,j_a}$, which is increasing in $a$.
    Moving the particles from $J$ to $(g_a)$, rightmost first, and then from $(g_a)$ to $I$, leftmost first, no particle ever meets another.
    Since $i_a$ and $j_a$ both lie between $a$ and $a+W-k$, this sequence has $D\coloneqq\sum_a\abs{i_a-j_a}\le k(W-k)\le d_W$ moves, and it contributes $(\theta s)^D/D!\ge c\,s^{d_W}$ to the entry.
    The upper bound follows from the norm of the exponential, and the empty pattern gives the empty minor $1$.
\end{proof}

Lemma~\ref{I:marg:gaussian} gives the required positive minors, and it remains to arrange them as maximal minors of a single matrix, so that Lemma~\ref{I:marg:interior} applies.

\begin{lemma}\label{I:marg:neighborhood}
    Let $W\ge2$.
    There exist $c,s_0>0$ such that, for all $0<s<s_0$, every real matrix $M$ on the patterns of $[W]$ that preserves the number of particles and satisfies~\eqref{I:marg:closeness} has a real stable polynomial $F_M$ with positive coefficients on all monomials $x^Iy^{[W]\setminus J}$ with $\abs{I}=\abs{J}$.
\end{lemma}

\begin{proof}
    We realize $F_M$ for the hopping evolution $M=e^{\theta sA_{[W]}}$ as a polynomial of ordered maximal minors of a real $W\times2W$ matrix.
    Its first $W$ columns are the unit vectors $e_1,\dots,e_W$, attached to the variables $y_1,\dots,y_W$ in this order, and its last $W$ columns are the vectors $((-1)^{W-j}(\mathcal{K}_s)_{ij})_{j=1}^W$, attached to the variables $x_i$ in decreasing order of $i$.
    Selecting the unit vectors $e_j$ with $j\notin J$ and the columns attached to the $x_i$ with $i\in I$, where $\abs{I}=\abs{J}=k$, leaves the rows $J$ for the latter columns.
    Moving the rows outside $J$ to the front takes $\sum_{j\in J}(W-j)-\binom{k}{2}$ transpositions, and reversing the order of the selected columns attached to the $x_i$ takes $\binom{k}{2}$ further transpositions.
    Together, these signs cancel the signs $(-1)^{W-j}$ of the rows, so that the ordered maximal minor equals the minor of $\mathcal{K}_s$ with rows $I$ and columns $J$, which is the coefficient of $x^Iy^{[W]\setminus J}$ in $F_M$ by Lemma~\ref{I:marg:gaussian}.
    Every set of $W$ columns arises in this way, since choosing $k$ columns attached to the $x_i$ leaves $W-k$ unit vectors.
    Hence, the ordered maximal minors lie between $c\,s^{d_W}$ and $C$, and Lemma~\ref{I:marg:interior} with $n=2W$, $r=W$, $c_-=c\,s^{d_W}$ and $c_+=C$ applies to every perturbation of $F_M$ whose coefficients change by at most a constant times $s^{2Wd_W}$, which is the order of the right-hand side of~\eqref{I:marg:radius}.
\end{proof}

Next, we pass from real stability to the polydisk.

\begin{lemma}\label{I:marg:disk}
    If $M$ preserves the number of particles and $F_M$ is real stable, then the boundary polynomial of $U_WMU_W^*$ is zero-free in the polydisk.
\end{lemma}

\begin{proof}
    Summing over the two values of the entry at each column, we see that the boundary polynomial of $U_0^{\otimes W}MU_0^{\otimes W}$ equals
    \[
        2^{-W}\prod_{j=1}^W(1+x_j)(1-y_j)\,
        F_M\biggl(\Bigl(\frac{1-x_j}{1+x_j}\Bigr)_{j=1}^W,\Bigl(\frac{1+y_j}{1-y_j}\Bigr)_{j=1}^W\biggr).
    \]
    Both substitutions map the open unit disk to the open right half-plane, and multiplying all arguments of $F_M$ by $\mathrm i$ maps this half-plane to the upper half-plane, which multiplies $F_M$ by the nonzero scalar $\mathrm i^W$, since $F_M$ is homogeneous of degree $W$.
    Since $F_M$ is real stable and the prefactors do not vanish in the disk, this boundary polynomial is zero-free in the polydisk.
    Finally, conjugation by $\operatorname{diag}(1,\mathrm i)$ at each column replaces $(x_j,y_j)$ by $(\mathrm ix_j,-\mathrm iy_j)$, which preserves the polydisk.
\end{proof}

Finally, we show that the change of basis makes the perturbed hopping evolution entrywise nonnegative.
To this end, we use the remaining Pauli matrix $Z_i=\operatorname{diag}(1,-1)_i$, acting on the entry of column $i$.

\begin{lemma}\label{I:marg:positive}
    Let $W\ge2$, and let $M$ be a real matrix on the patterns of $[W]$ that commutes with $\cC_{[W]}$.
    If $\dbars{M-e^{\theta sA_{[W]}}}=o(s^{W-1})$ as $s\to0$, then, for all sufficiently small $s$, the matrix $U_WMU_W^*$ is real and entrywise nonnegative, and its entries between patterns whose numbers of particles have the same parity are positive.
\end{lemma}

\begin{proof}
    On a single column, the identities $\overline{U}=UX$ and $UXU^*=Z$ hold.
    The first shows that the complex conjugate of $U_WMU_W^*$ is $U_W\cC_{[W]}M\cC_{[W]}U_W^*=U_WMU_W^*$, so that this matrix is real.
    The second shows that it commutes with $\prod_{i\in[W]}Z_i$, so that its entries between patterns whose numbers of particles have different parities vanish.
    Under the change of basis, $Y_i$ becomes $X_i$ and $Z_i$ becomes $Y_i$, so that the hopping $A_{[W]}=\frac12\sum_i(X_iX_{i+1}+Y_iY_{i+1})$ becomes
    \[
        \widetilde A\coloneqq U_WA_{[W]}U_W^*=\tfrac12\sum_{i=1}^{W-1}\bigl(Z_iZ_{i+1}+X_iX_{i+1}\bigr).
    \]
    The matrix $\widetilde A+\frac12(W-1)$ is entrywise nonnegative, and its off-diagonal entries flip the entries of any two adjacent columns simultaneously, with weight $\frac12$.
    For two patterns $I$ and $J$ whose numbers of particles have the same parity, flip the pair of columns $j,j+1$ exactly when $I$ and $J$ differ on an odd number of the columns $1,\dots,j$; these flips take $J$ to $I$ in some number $k\le W-1$ of steps.
    Their contribution to the entry of $e^{\theta s\widetilde A}=e^{-\theta s(W-1)/2}e^{\theta s(\widetilde A+(W-1)/2)}$ is at least $e^{-\theta s(W-1)/2}(\theta s/2)^k/k!\ge c\,s^{W-1}$, and all other contributions are nonnegative.
    Since $U_W$ is unitary, the assumption on $M$ changes each entry by $o(s^{W-1})$, so that every entry allowed by parity remains positive for small $s$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:marg:main}]
    Let $W\ge2$, and let $c$ be small enough for Lemma~\ref{I:marg:neighborhood}.
    Item~\ref{I:itm:marg - stable} is Lemma~\ref{I:marg:neighborhood}, and, by Lemma~\ref{I:marg:disk}, it implies that the boundary polynomial of $\widetilde M$ is zero-free in the polydisk.
    Since $2Wd_W>W-1$, the bound~\eqref{I:marg:closeness} implies that $\dbars{M-e^{\theta sA_{[W]}}}=o(s^{W-1})$, so that Lemma~\ref{I:marg:positive} shows that $\widetilde M$ is real and entrywise nonnegative, with a positive entry between the empty patterns.
\end{proof}

\section{Factorization of the slab evolution}\label{I:sec:word}

Proposition~\ref{I:reg:effective} describes the part of the vertical phase without vacancies over a slab of $2h$ rows through the evolution $e^{2hG}$, whose leading part is the hopping evolution $e^{sA}$, with $s=ht^3$.
In this section, we approximate this evolution, to any prescribed order, by a product of local matrices to which Proposition~\ref{I:marg:main} applies.
Two requirements pull in opposite directions.
On the one hand, the approximation must be accurate far beyond the size $s$ of the hopping, since its errors must eventually be small compared with the vacancy strength $m$ (Section~\ref{I:sec:strategy}).
On the other hand, every factor must be a small perturbation of hopping on an interval of bounded width, so that Proposition~\ref{I:marg:main} applies with a fixed $W$.
We meet both requirements in two stages.
First, we reproduce the free evolution $e^{sA}$ to any order in $s$ by a product of positive two-site hopping evolutions with time-dependent rates (Section~\ref{I:sec:free-product}).
Then, we insert the remaining terms of the generator, which are of higher order in $t$, as small corrections sandwiched between short hopping evolutions on bounded intervals (Section~\ref{I:sec:syn-terms}).
The main result is Proposition~\ref{I:syn:approx}, and Corollary~\ref{I:syn:stable} verifies that its factors satisfy the hypotheses of Proposition~\ref{I:marg:main}.

\subsection{Target evolution and main result}\label{I:sec:syn-main}

Throughout this section, we work on a cycle of $N$ columns, where $N$ is a multiple of an even period $N_0$, which is chosen in the proofs.
We call a real matrix acting on an interval $I$ of columns \textbf{particle--hole symmetric} if it preserves the number of particles and commutes with the complement $\cC_I=\prod_{i\in I}X_i$ of the entries in $I$.
For instance, the hopping $A_I\coloneqq\sum_iA_i$ within $I$, where the sum runs over the pairs of adjacent columns of $I$, is particle--hole symmetric, and so are the coefficients of the effective generator $G$, by Proposition~\ref{I:reg:effective}.

By Proposition~\ref{I:reg:effective}, after the substitution~\eqref{I:reg:subst} and a truncation at a fixed order in $t$, the generator has the form $2G=t^3(A+\sum_{k,z}t^kV_{k,z})$, where $A=\sum_iA_i$ is the hopping on the cycle, the integers $k\ge1$ range over a finite set, and, for each $k$, the matrices $V_{k,z}$ are the translates, indexed by $z$, of finitely many particle--hole symmetric matrices acting on intervals of bounded length.
Over a slab of $2h$ rows, with $s=ht^3$, the truncated evolution is therefore the value at $x=t$ of
\begin{equation}\label{I:syn:target}
    \cE(s,x)\coloneqq\exp\Bigl(sA+s\sum_{k,z}x^kV_{k,z}\Bigr),
\end{equation}
where $x$ is a formal variable and the sum runs over all translates on the cycle.
We treat $\cE(s,x)$ as a power series in $s$ and $x$, and, for integers $q_x,q_s\ge1$, we say that two such series \textbf{agree to orders $(q_x,q_s)$} if they agree modulo the ideal generated by $x^{q_x+1}$ and $s^{q_s+1}$.
The main result of this section is the following.

\begin{proposition}\label{I:syn:approx}\label{I:prop:weak}
    Fix $q_x\ge1$ and the matrices $V_{k,z}$ in~\eqref{I:syn:target}.
    There is an integer $W$ such that, for every $q_s\ge1$, there exist an even period $N_0$ and a finite product $\cB=\cB(s,x)$ of local matrices, invariant under translations by $N_0$, that agrees with $\cE(s,x)$ to orders $(q_x,q_s)$ on every cycle whose length is a multiple of $N_0$.
    Each factor of $\cB$ is either a two-site hopping evolution $e^{s\vartheta A_i}$, whose duration $\vartheta=\vartheta(s)$ is real analytic and positive near $s=0$, or a matrix of the form
    \begin{equation}\label{I:syn:packet}
        e^{s\theta_+A_I}\bigl(1+\mathcal{U}(s,x)\bigr)e^{s\theta_-A_I},
    \end{equation}
    where $I$ is an interval of at most $W$ columns, $\theta_\pm>0$, and $\mathcal{U}$ is a particle--hole symmetric matrix on $I$ whose entries are polynomials in $s$ and $x$ divisible by $xs$.
\end{proposition}

The structure of the product $\cB$ is illustrated in Figure~\ref{I:fig:product}.
At the value $x=t$ and on the scale $s\asymp t^\epsilon$ of~\eqref{I:pre:slab}, its factors are small perturbations of hopping evolutions, as the following corollary makes precise.

\begin{corollary}\label{I:syn:stable}
    In the setting of Proposition~\ref{I:syn:approx}, let $x=t$ and $s\asymp t^\epsilon$.
    If $\epsilon>0$ is sufficiently small depending on $W$, then, for all sufficiently small $t$, every factor of $\cB$ satisfies the hypotheses of Proposition~\ref{I:marg:main} on its interval.
    In particular, after the change of basis $U_W$ of Section~\ref{I:sec:margin}, every factor is entrywise nonnegative, has a positive entry between the empty patterns, and has a boundary polynomial that is zero-free in the polydisk.
    The depth of the product, the period $N_0$, the constants in these bounds, and the threshold on $t$ may depend on $q_s$.
\end{corollary}

\begin{proof}
    Consider a factor of the form~\eqref{I:syn:packet} on an interval $I$ with $\abs{I}\ge2$.
    At $x=0$, it equals $e^{s(\theta_++\theta_-)A_I}$, and, at $x=t$, its correction is of order $ts$ for $0<s\le1$, since $\mathcal{U}$ is divisible by $xs$.
    If $\epsilon(2\abs{I}d_{\abs{I}}-1)<1$, then $ts=o(s^{2\abs{I}d_{\abs{I}}})$ as $t\to0$ with $s\asymp t^\epsilon$, so that~\eqref{I:marg:closeness} holds with $\theta=\theta_++\theta_-$ for small $t$, and the factor is particle--hole symmetric.
    The two-site hopping evolutions $e^{s\vartheta A_i}$ satisfy the hypotheses with no correction, and the constants of Proposition~\ref{I:marg:main} are uniform in $\vartheta$, since $\vartheta(s)$ converges to a positive number as $s\to0$ and the bounds in Lemma~\ref{I:marg:gaussian} depend continuously on $\theta$.
    For $\abs{I}=1$, a particle--hole symmetric factor is a multiple of the identity close to $1$, and the columns on which a factor does not act carry the identity; both are covered by the case $W=1$ of Proposition~\ref{I:marg:main}.
\end{proof}

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.52]
        \foreach \x in {0,...,11} \draw[gray!45] (\x,-0.4) -- (\x,10.6);
        \foreach \a in {0,4,8} \draw[fill=gray!22,rounded corners=1pt] (\a-0.3,0) rectangle (\a+3.3,0.9);
        \foreach \a in {0,6} {
            \draw[fill=gray!22,rounded corners=1pt] (\a-0.3,1.2) rectangle (\a+5.3,1.8);
            \draw[fill=black!65,rounded corners=1pt] (\a-0.3,1.95) rectangle (\a+5.3,2.35);
            \draw[fill=gray!22,rounded corners=1pt] (\a-0.3,2.5) rectangle (\a+5.3,3.1);
        }
        \foreach \y in {3.5,5.3,7.1,8.9} \foreach \x in {0,2,...,10} \draw[fill=white,rounded corners=1pt] (\x-0.25,\y) rectangle (\x+1.25,\y+0.65);
        \foreach \y in {4.4,6.2,8.0,9.8} \foreach \x in {1,3,...,9} \draw[fill=white,rounded corners=1pt] (\x-0.25,\y) rectangle (\x+1.25,\y+0.65);
        \draw[->] (12.3,0) -- (12.3,10.4) node[midway,right] {\small time};
    \end{tikzpicture}
    \caption{The structure of the product $\cB$ over a slab, read from bottom to top, with the columns drawn as vertical lines.
    Evolutions under hopping on periodically repeated intervals (light) come first, some of them enclosing a correction $1+\mathcal{U}$ (dark) as in~\eqref{I:syn:packet}.
    They are followed by layers of two-site hopping evolutions on alternating pairs of adjacent columns (white), with durations that vary from layer to layer.
    Every factor is close to a hopping evolution on an interval of bounded width.}
    \label{I:fig:product}
\end{figure}

The rest of this section proves Proposition~\ref{I:syn:approx}.

\subsection{Free hopping with time-dependent rates}\label{I:sec:free-product}

We first produce $e^{sA}$ itself as a product of two-site hopping evolutions.
By the Jordan--Wigner transformation, it suffices to reproduce the evolution of a single particle to the relevant order (Lemma~\ref{I:syn:lift}), and we begin with that.
Consider a cycle of even length $N_0>2q_s$.
On its one-particle space, with basis $e_1,\dots,e_{N_0}$, write $\mathbf{a}_j\coloneqq e_{j+1}e_j^{\mathsf T}+e_je_{j+1}^{\mathsf T}$ for the hopping across the bond between $j$ and $j+1$, with indices modulo $N_0$, and let $\mathbf{a}\coloneqq\sum_j\mathbf{a}_j$.
We give the bond $j$ a rate $\omega_j(v)$ at time $v\in[0,1]$, and we let $\mathcal{K}(v)$ solve
\[
    \mathcal{K}'(v)=s\sum_j\omega_j(v)\,\mathbf{a}_j\,\mathcal{K}(v),
    \qquad
    \mathcal{K}(0)=1,
\]
so that $\mathcal{K}(1)=e^{s\mathbf{a}}$ when all rates equal one.
A clockwise interval $I=(j_1,\dots,j_k)$ of bonds, with $1\le k\le q_s$, determines the unique shortest walk from its first vertex to its last, and successive substitution in the differential equation shows that the coefficient of $s^k$ in the corresponding entry of $\mathcal{K}(1)$ is the iterated integral
\begin{equation}\label{I:syn:moment}
    \mathcal{I}_I(\omega)\coloneqq\int_{0<v_1<\dots<v_k<1}\prod_{\nu=1}^k\omega_{j_\nu}(v_\nu)\,\rmd v_1\cdots\rmd v_k
\end{equation}
in the sense of Chen~\cite{chen1977iterated}.
When all rates equal one, $\mathcal{I}_I(\omega)=1/k!$, which is the corresponding coefficient of $e^{s\mathbf{a}}$.

We now choose rates that keep these integrals exact while leaving room to adjust them.
We order the bonds as $1,\dots,N_0$, choose integers $\nu_j$ with $\nu_j>q_s+\sum_{i<j}(\nu_i+1)$, and set
\begin{equation}\label{I:syn:rates}
    \omega_j(v)\coloneqq1+\tfrac14P_{\nu_j}(2v-1),
    \qquad
    v\in[0,1],
\end{equation}
where $P_\nu$ is the Legendre polynomial of degree $\nu$, normalized by $P_\nu(1)=1$.
These rates lie in $[3/4,5/4]$, and the rapid growth of their degrees makes the iterated integrals insensitive to their nonconstant parts, as follows.

\begin{lemma}\label{I:syn:calibration}
    The rates~\eqref{I:syn:rates} satisfy $\mathcal{I}_I(\omega)=1/\abs{I}!$ for every clockwise interval $I$ of at most $q_s$ bonds.
\end{lemma}

\begin{proof}
    Fix the time $v$ of the bond of $I$ with the largest degree, and integrate all other variables first.
    The factors before and after $v$ give polynomials in $v$, whose total degree is at most the sum of the degrees of the other bonds plus $\abs{I}-1$, and hence smaller than the degree of the selected bond, by the choice of the $\nu_j$.
    By the orthogonality of Legendre polynomials, the nonconstant part of the rate of the selected bond therefore integrates to zero, and we may replace this rate by one.
    Repeating this in decreasing order of degree, we replace all rates by one, the term $q_s$ in the choice of the $\nu_j$ accounting for the integrations over bonds whose rates already equal one, and the remaining integral is the volume $1/\abs{I}!$ of the simplex.
\end{proof}

The same growth of degrees shows that the iterated integrals can be adjusted independently, as the implicit function theorem requires.

\begin{lemma}\label{I:syn:clocks}
    At the rates~\eqref{I:syn:rates}, the differential of the map $\omega\mapsto(\mathcal{I}_I(\omega))_I$, where $I$ ranges over the clockwise intervals of at most $q_s$ bonds, is surjective even when restricted to perturbations of the rates supported in a fixed open interval $\mathcal{J}\subseteq(0,1)$ of times.
\end{lemma}

\begin{proof}
    The derivative of $\mathcal{I}_I$ in the direction of a perturbation $\phi$ of the rate of a bond $j$ is the integral of $\phi$ against a polynomial, which vanishes if $j\notin I$.
    If $j\in I$, this polynomial has exact degree $\sum_{i\in I\setminus\set{j}}(\nu_i+1)$, since integrating the factors before the time of $j$ upward from $0$, and those after it downward from $1$, gives a nonzero leading coefficient at each integration.
    For fixed $j$, this degree determines the set $I\setminus\set{j}$, by the choice of the $\nu_i$, and the set of bonds determines the clockwise interval, since $\abs{I}<N_0/2$.
    Hence, for a fixed $j$, the polynomials associated with the different intervals $I\ni j$ have distinct degrees, and they are linearly independent on $\mathcal{J}$.
    A linear combination of the differentials that vanishes on all perturbations supported in $\mathcal{J}$ must therefore have zero coefficient for every interval containing $j$, and varying $j$ proves surjectivity.
\end{proof}

In particular, we can choose finitely many smooth perturbation profiles supported in $\mathcal{J}$, as many as there are intervals, whose square matrix of derivatives is invertible.
Before building the product, we verify that one-particle agreement suffices.

\begin{lemma}\label{I:syn:lift}
    Consider a product of evolutions, each generated by a single bond or by the sum of the bonds of an interval, with $N_0$-periodic rates that are analytic in $s$, and with durations equal to $s$ times such rates.
    Suppose that its one-particle matrix on the cycle of length $N_0$ agrees with $e^{s\mathbf{a}}$ through order $s^{q_s}$ in every clockwise entry at a distance between $1$ and $q_s$, where $2q_s<N_0$.
    Then, the corresponding product of evolutions on crossing patterns agrees with $e^{sA}$ through order $s^{q_s}$ on every cycle whose length is a multiple of $N_0$.
\end{lemma}

\begin{proof}
    We first show that the two one-particle matrices agree through order $s^{q_s}$ in all entries.
    Let $\Upsilon$ be the diagonal matrix with entries $(-1)^j$.
    Every one-particle generator $\mathbf{g}$ in the product satisfies $\mathbf{g}^{\mathsf T}\Upsilon+\Upsilon\mathbf{g}=0$, since it hops between sites of opposite parities, so that both one-particle matrices preserve the bilinear form $\Upsilon$.
    At their first unequal order $k\le q_s$, the difference $\boldsymbol{\delta}$ therefore satisfies $\boldsymbol{\delta}^{\mathsf T}\Upsilon+\Upsilon\boldsymbol{\delta}=0$, so that its diagonal vanishes and its counterclockwise entries are determined by its clockwise ones.
    The clockwise entries at distances up to $q_s$ agree by assumption, and all entries at distances greater than $k$ vanish at order $k$, so that $\boldsymbol{\delta}=0$, proving the agreement through order $s^{q_s}$.
    Moreover, each walk of length at most $q_s<N_0/2$ lifts uniquely to the line, given its starting vertex and its displacement, so that the same agreement holds on every cycle whose length is a multiple of $N_0$, and for either sign of the hopping across a seam, by summing the lifted kernels with that sign for each winding.

    Finally, we identify the pattern with particles at $i_1<\dots<i_k$ with the wedge product $e_{i_1}\wedge\dots\wedge e_{i_k}$, as in the Jordan--Wigner representation~\cite{lieb1961two}.
    A hop in the interior of the cycle preserves the order of the particles and has sign $+1$, while a hop across the seam passes the $k-1$ other particles, so that the boundary sign $(-1)^{k-1}$ on the one-particle matrix makes that hop positive as well.
    The evolution on patterns with $k$ particles is therefore the $k$th exterior power of the one-particle evolution with this boundary sign, whose entries are minors of the one-particle matrix, and hence agree through order $s^{q_s}$; the empty pattern contributes $1$.
\end{proof}

We can now build the free part of the product.
We allow a prescribed sequence of operations at its start, at which the corrections of Section~\ref{I:sec:syn-terms} will later be inserted.

\begin{lemma}\label{I:syn:free}
    Fix $q_s$ and an even period $N_0>2q_s$.
    Prescribe, in chronological order, a finite sequence of operations at the start of the product, each of which partitions the cycle periodically into intervals $I$ and applies $e^{s\theta A_I}$ to all of them simultaneously, where the numbers $\theta>0$ are fixed and their sum is sufficiently small.
    Then, one can append positive two-site hopping evolutions such that the resulting product agrees with $e^{sA}$ through order $s^{q_s}$ on every cycle whose length is a multiple of $N_0$.
    The durations of the appended evolutions, divided by $s$, are real analytic near $s=0$ and positive there.
\end{lemma}

\begin{proof}
    We realize the rates~\eqref{I:syn:rates}, slightly perturbed, by a product.
    We perturb them along the profiles chosen after Lemma~\ref{I:syn:clocks}, supported in the time interval $(1/2,3/4)$, and denote the amplitudes of the profiles by $\gamma$.
    During an initial portion of time of length equal to the sum of the prescribed $\theta$, we replace the rates by one on the bonds interior to each prescribed interval and by zero on its boundary bonds, which realizes the prescribed operations.
    During the remaining time, we fix a mesh of $n_0$ cells, and, in each cell, we use the Trotter product~\cite{trotter1959product} at the rates of the midpoint of the cell: we apply the two-site evolutions on all even bonds and then on all odd bonds, each with duration $s$ times the length of the cell times the rate of its bond at the midpoint.

    For a clockwise interval of $k$ bonds, we divide the corresponding entry of the one-particle matrix of this product by $s^k$, which gives a function analytic in $(s,\gamma)$ near zero, since every contributing walk needs at least $k$ hops.
    At $s=0$, these normalized entries and their first derivatives in $\gamma$ are arbitrarily close to the iterated integrals~\eqref{I:syn:moment} and their derivatives, uniformly for $\gamma$ in a fixed small neighborhood of $0$, once the sum of the $\theta$ is small and $n_0$ is large.
    Indeed, the part of a simplex meeting the initial portion has volume of the order of this sum, the terms with times in distinct cells of the mesh give Riemann sums, and the terms with two times in one cell have total weight $O(1/n_0)$, also after differentiation in $\gamma$, since the profiles and their derivatives are bounded.
    By Lemmas~\ref{I:syn:calibration} and~\ref{I:syn:clocks}, the exact iterated integrals take the values $1/k!$ at $\gamma=0$, with an invertible derivative, and such a nondegenerate solution persists under small perturbations in $C^1$.
    Hence, the product has, at $s=0$, a small $\gamma$ at which all normalized entries equal $1/k!$, again with an invertible derivative, and the analytic implicit function theorem provides an analytic $\gamma(s)$ for which the normalized entries match those of $e^{s\mathbf{a}}$ for all small $s$.
    All appended rates stay positive, since they are close to the rates~\eqref{I:syn:rates}, and Lemma~\ref{I:syn:lift} transfers the agreement to crossing patterns.
\end{proof}

\subsection{Inserting the other terms}\label{I:sec:syn-terms}

We now add the terms of~\eqref{I:syn:target} beyond $sA$.
These terms are local, but their conjugates by the hopping evolution spread over distances that grow with the order in $s$, whereas the widths of the intervals on which the factors act must remain bounded as $q_s$ grows, since the constant $W$ of Proposition~\ref{I:marg:main} must be fixed before the order of the approximation is chosen.
We therefore express terms spread over long intervals as nested commutators of hopping matrices with terms on bounded intervals, which are generated by the product itself.
In Jordan--Wigner coordinates~\cite{lieb1961two}, we use the letters $c_i^\dagger$ and $(-1)^ic_i$, where $c_i$ is the annihilation operator at the column $i$.
By an antisymmetrized product of letters, we mean the signed average over the permutations of their order; for example, the antisymmetrized product of the two letters at the column $i$ is $(-1)^i(n_i-\frac12)$, where $n_i=c_i^\dagger c_i$.
These products, with each letter used at most once, form a real basis of the matrices on a finite interval.

\begin{lemma}\label{I:syn:transport}
    Let $\mathcal{M}$ be an antisymmetrized product of $k$ letters, let $I$ be an interval, and let $d(\mathcal{M},I)$ be the sum of the distances from the columns of the letters of $\mathcal{M}$ to $I$, counting a column twice when both of its letters occur.
    Then, $\mathcal{M}$ is a linear combination of terms obtained by applying at most $d(\mathcal{M},I)$ successive commutators with matrices $A_j$ to antisymmetrized products whose letters all lie in the interval $I$ enlarged by $k$ columns at each end.
\end{lemma}

\begin{proof}
    By the anticommutation relations and the factor $(-1)^i$ on annihilation operators, the commutator $[A_j,\,\cdot\,]$ maps a single letter at either column of the bond $j$ to the letter of the same species at the other column, with coefficient $+1$, and it acts as a derivation on products.
    Hence, if one column of the bond is empty, a single commutator moves a single letter at the other column to it, and, if both letters occupy one column and the other is empty, then $\frac12[A_j,[A_j,\mathcal{M}']]-\mathcal{M}'$ moves the pair, as follows by applying the derivation twice, once to each letter, in both possible orders.
    We now build $\mathcal{M}$ by moving letters outward.
    On each side of $I$, we start from the columns at distances $1,\dots,m$ from $I$, in the order of the occupied columns of $\mathcal{M}$ on that side, where $m\le k$ is the number of these columns, and we move the letters, starting with the outermost ones, to their actual distances.
    All moves use empty neighboring columns, a single letter requires at most one commutator per step and a pair at most two, and the letters inside $I$ keep their positions, so that the total number of commutators is at most $d(\mathcal{M},I)$.
\end{proof}

The real linear projection onto particle--hole symmetric matrices, which takes the part that preserves the number of particles and averages it with its conjugate under the complement, commutes with every commutator with a matrix $A_j$.
Moreover, an antisymmetrized product that preserves the number of particles contains an even number of letters, so that, as a matrix on crossing patterns, it acts on the interval spanned by its letters, with no Jordan--Wigner string outside it.
Consequently, the terms in Lemma~\ref{I:syn:transport}, once projected, are particle--hole symmetric matrices on the stated enlargement of $I$.

Next, we describe how a correction inserted into a product acts on it.
Number the factors $\Phi_1,\dots,\Phi_n$ of a product in increasing order of time, write $\mathcal{P}_j\coloneqq\Phi_j\cdots\Phi_1$ for the prefixes, with $\mathcal{P}_0=1$, insert a factor $1+\mathcal{U}_j$ just after each $\Phi_j$, and call the resulting product $\widehat{\mathcal{P}}$.
Direct multiplication gives
\begin{equation}\label{I:syn:prefix}
    \mathcal{P}_n^{-1}\widehat{\mathcal{P}}=\prod_{j=n,\dots,1}\bigl(1+\mathcal{P}_j^{-1}\mathcal{U}_j\mathcal{P}_j\bigr),
\end{equation}
so that each insertion acts through its conjugate by the preceding prefix.
For example, after a single evolution $e^{s\theta A_i}$, a correction $sV$ acts through $e^{-s\theta A_i}(sV)e^{s\theta A_i}=sV-s^2\theta[A_i,V]+\cdots$, which explains both the order of the factors below and the signs of the commutators.

Identity~\eqref{I:syn:prefix} shows that the terms available from insertions at a given time are conjugates of local matrices by the prefix.
The following lemma shows that a single sequence of hopping evolutions, with insertion times chosen along it, makes all the required nested commutators available.

\begin{lemma}\label{I:syn:sampling}
    Fix $q_s$, a period $N_0$, and a space $\mathfrak{U}$ of particle--hole symmetric matrices on one interval.
    On a cycle whose length is a multiple of $N_0$, write $\widehat A_j\coloneqq\sum_{i\equiv j\bmod N_0}A_i$.
    Then, modulo $s^{q_s+1}$, the span of all words in the maps $s[\widehat A_j,\,\cdot\,]$ applied to the spaces $s^l\mathfrak{U}$, $1\le l\le q_s$, is spanned by the conjugates $\mathcal{P}_i^{-1}(s^l\mathfrak{U})\mathcal{P}_i$ at finitely many insertion times $i$ along a single sequence of positive evolutions on the periodic sets of bonds.
    This sequence can follow any fixed product of evolutions $\exp(s\sum_j\theta_j\widehat A_j)$ with constant coefficients $\theta_j$, its additional total duration divided by $s$ can be made arbitrarily small, and each insertion time can be placed between two positive evolutions $e^{s\theta A_I}$ on the interval carrying $\mathfrak{U}$ and on its periodic copies.
\end{lemma}

\begin{proof}
    Let $\cA$ be the unital real algebra generated by the maps $s[\widehat A_j,\,\cdot\,]$, and let $\mathfrak{S}\coloneqq\cA\,\mathrm{span}\set{s^l\mathfrak{U}\mid1\le l\le q_s}$, all modulo $s^{q_s+1}$.
    For an ordered word of length $k$ in these maps, its signed value is the coefficient of $\gamma_1\cdots\gamma_k$ in the product of the maps $\exp(-\gamma_is[\widehat A_{j_i},\,\cdot\,])$, which is a polynomial in the $\gamma_i$ after truncation.
    Interpolating on any open interval of positive values, we express this coefficient as a real linear combination of values of the product, so that the actions of the inverses of positive continuations span $\cA$.

    Now, if $\mathcal{P}$ is the current prefix and $\Phi$ a continuation, the new prefix $\Phi\mathcal{P}$ acts on insertions through $V\mapsto\mathcal{P}^{-1}(\Phi^{-1}V\Phi)\mathcal{P}$.
    The outer map $V\mapsto\mathcal{P}^{-1}V\mathcal{P}$ and its inverse belong to $\cA$, since the durations of the fixed product divided by $s$ are constants, so that the span available from the current time is the image of $\mathfrak{S}$ under an invertible element of $\cA$, that is, $\mathfrak{S}$ itself.
    Hence, as long as the conjugates accumulated so far span a proper subspace of $\mathfrak{S}$, some continuation supplies a conjugate outside it.
    Each such continuation needs at most $q_s$ evolutions, by truncation, and the dimension of $\mathfrak{S}$ bounds the number of such steps, so that their total duration can be made as small as prescribed.
    At each chosen insertion time, we finally insert short evolutions on its interval immediately before and after it.
    The new prefixes involve only the same generators, so that their conjugates remain in $\mathfrak{S}$, and a nonzero determinant of $\dim\mathfrak{S}$ coordinates of the accumulated conjugates remains nonzero for short enough durations, by continuity.
    The same construction can be repeated for a finite list of spaces $\mathfrak{U}$, keeping the insertion times chosen earlier.
\end{proof}

With these tools, we can realize a single exponential of a nested commutator inside the product, with insertions on bounded intervals.

\begin{lemma}\label{I:syn:one}
    Let $V$ be a particle--hole symmetric matrix on an interval $I_0$, and fix integers $k\ge1$ and $j\ge0$ and a real number $c$.
    Then, up to orders $(q_x,q_s)$, one can realize the factor
    \begin{equation}\label{I:syn:letter}
        \exp\bigl(c\,x^ks^{j+1}(\operatorname{ad}A)^jV\bigr),
        \qquad
        \operatorname{ad}A\coloneqq[A,\,\cdot\,],
    \end{equation}
    in the product on the right-hand side of~\eqref{I:syn:prefix}, with insertions of the form $1+\mathcal{U}(x,s)$, where $\mathcal{U}$ is a particle--hole symmetric matrix polynomial divisible by $xs$, on intervals whose widths are bounded in terms of $q_x$ and $\abs{I_0}$.
    The same construction realizes~\eqref{I:syn:letter} with $V$ replaced by the sum of its translates by the multiples of a sufficiently large period $N_0$.
\end{lemma}

\begin{proof}
    We choose nested intervals $I_0\subseteq I_1\subseteq\dots\subseteq I_{q_x}$, where $I_l$ is obtained from $I_{l-1}$ by adding $2l\abs{I_{l-1}}$ columns at each end, and we take $N_0>2\abs{I_{q_x}}+4q_s+2$.
    We apply Lemma~\ref{I:syn:sampling} to the spaces of all particle--hole symmetric matrices on each $I_l$, with separate insertion times for each $l$, chosen before the insertions receive their values.
    We work first with a single copy of $V$ on a cycle of length $3N_0$; every coefficient used below through order $q_s$ can then be read on the line, within distance $q_s$ of $I_{q_x}$.

    We construct the insertions by induction on the degree in $x$.
    Suppose that the coefficients of $x^i$ in~\eqref{I:syn:letter} have been matched for $i<l$.
    At degree $l$, each term of the remaining difference is either a product of at most $l$ copies of the exponent in~\eqref{I:syn:letter}, or a product of at most $l$ earlier insertions conjugated as in~\eqref{I:syn:prefix}.
    We expand its coefficient of $s^n$ in the antisymmetrized products $\mathcal{M}$ of Lemma~\ref{I:syn:transport}.
    Each earlier insertion was supported on $I_{l-1}$ and carried at least one power of $s$, and its conjugation by positive hopping evolutions spends one further power of $s$ on each commutator, each of which moves one letter by one column; the target~\eqref{I:syn:letter} obeys the same bound, since its $j$ commutators come with $s^{j+1}$.
    Since multiplying antisymmetrized products keeps their letters or contracts pairs of them, it follows that
    \begin{equation}\label{I:syn:distance}
        d(\mathcal{M},I_{l-1})\le n-1
        \quad\text{and}\quad
        \mathcal{M}\text{ has at most }2l\abs{I_{l-1}}\text{ letters},
    \end{equation}
    and there is no term with $n=0$.
    By Lemma~\ref{I:syn:transport} and~\eqref{I:syn:distance}, a contribution $s^n\mathcal{M}$ is therefore a combination of at most $n-1$ commutators applied to matrices on $I_l$, and we assign the remaining power $s^{n-k}$, for a word of $k$ commutators, to the matrix on $I_l$.
    Projecting onto particle--hole symmetric matrices preserves this representation, since the whole difference is particle--hole symmetric and the projection commutes with the commutators.
    The commutators can be taken with the periodic bond sets $\widehat A_j$, since a word of length at most $q_s$ stays within distance $q_s$ of $I_{q_x}$, where each periodic bond set acts through its single relevant bond.
    Lemma~\ref{I:syn:sampling} now expresses the difference as a sum of conjugates of local matrices divisible by $s$, and we insert these matrices, multiplied by $x^l$, at the chosen times.
    By~\eqref{I:syn:prefix}, their effect at degree $l$ is exactly this sum, and their products with the earlier insertions have higher degree in $x$, which completes the induction.

    For the periodic sum of translates, note that the neighborhoods of width $q_s$ of the translates of $I_{q_x}$ are disjoint.
    Through order $q_s$ in $s$, each conjugated insertion is supported in its own neighborhood, so that insertions on different copies commute in the truncated ring, and the target~\eqref{I:syn:letter} and its exponential factor in the same way.
    Checking one copy therefore gives the agreement on every cycle whose length is a multiple of $N_0$.
\end{proof}

It remains to decide which factors~\eqref{I:syn:letter} to insert.
We fix $N_0$ and split the translates in~\eqref{I:syn:target} according to their residues modulo $N_0$; we now write $V_{k,z}$ for the sum of the translates with residue $z$, which gives a finite list whose size may depend on $N_0$.

\begin{lemma}\label{I:syn:magnus}
    Modulo the ideal generated by $x^{q_x+1}$ and $s^{q_s+1}$, the matrix $e^{-sA}\cE(s,x)$ is a finite ordered product of factors~\eqref{I:syn:letter} for the matrices $V_{k,z}$, with real multipliers $c$ that do not depend on the number of periods of the cycle.
\end{lemma}

\begin{proof}
    Let $\mathcal{F}(v)\coloneqq e^{-vsA}\cE(vs,x)$ for $v\in[0,1]$.
    Differentiating, we obtain
    \[
        \mathcal{F}'(v)=\sum_{k,z}\sum_{j=0}^{q_s-1}\frac{(-v)^j}{j!}\,x^ks^{j+1}(\operatorname{ad}A)^jV_{k,z}\,\mathcal{F}(v),
        \qquad
        \mathcal{F}(0)=1,
    \]
    modulo $s^{q_s+1}$.
    The Magnus expansion~\cite{magnus1954exponential} writes $\log\mathcal{F}(1)$ as a Lie polynomial in the letters $x^ks^{j+1}(\operatorname{ad}A)^jV_{k,z}$; since every letter has positive degree in $x$, commutators of more than $q_x$ letters vanish.
    To factor its exponential, we work in the free Lie algebra generated by formal letters, truncated at total degree $q_x$ in $x$, before substituting the actual matrices.
    There, the elementary form of the generation of Lie groups by one-parameter subgroups~\cite{jurdjevic1972control} applies: by the Baker--Campbell--Hausdorff formula, the commutator of the leading terms $Y$ and $Z$ of two products is the leading term of the logarithm of their group commutator.
    Hence, every nested commutator can be realized to its lowest degree, with any real multiplier by rescaling one letter, and products add terms at the lowest remaining degree.
    Starting with degree one, we multiply by products that correct the difference at the next degree, and continue through degree $q_x$; the only factors used are exponentials of single letters and their inverses.
    Since all multipliers are determined in the formal algebra, the factorization holds on every cycle whose length is a multiple of $N_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:syn:approx}]
    Let $W$ be the largest width of the intervals $I_{q_x}$ obtained in Lemma~\ref{I:syn:one} for the finitely many original intervals of the matrices $V_{k,z}$, and choose a common even period $N_0>2W+4q_s+2$ compatible with the given translates.
    Lemma~\ref{I:syn:magnus} provides an ordered list of factors~\eqref{I:syn:letter}.
    For each of them, in the order in which it acts, we run the construction of Lemma~\ref{I:syn:one}, starting from the free prefix at the current time; all insertion times together fit in an arbitrarily short initial portion of time.
    We then complete the free product by Lemma~\ref{I:syn:free}.
    The appended factors leave the prefixes at the insertion times, and hence the conjugates in~\eqref{I:syn:prefix}, unchanged, and they make the final prefix equal to $e^{sA}$ modulo $s^{q_s+1}$.
    By~\eqref{I:syn:prefix} and Lemma~\ref{I:syn:magnus}, the resulting product agrees with $e^{sA}\,e^{-sA}\cE(s,x)=\cE(s,x)$ to orders $(q_x,q_s)$, and the two evolutions surrounding each insertion give the factors~\eqref{I:syn:packet}.
\end{proof}

\section{Polymer corrections to the reference product}\label{I:sec:remainder}

Sections~\ref{I:sec:memory}--\ref{I:sec:word} provide three descriptions of the vertical phase: the exact contour representation of Proposition~\ref{I:ph:code}, the reduction of the transfer matrix to the effective generator in Proposition~\ref{I:reg:effective}, and the factorization of the resulting evolution over a slab in Proposition~\ref{I:syn:approx}.
In this section, we combine them.
The combination is organized around a \textbf{reference product}, in which each slab contributes the factorized evolution $\cB$ of Section~\ref{I:sec:word}, preceded by a factor $1+mX_i$ at each column that accounts for the vacancies.
Everything else, namely the errors of the factorization and of the truncations, the effect of the memory of the transfer matrix at the ends of the slabs, the vacancies beyond their leading effect, the contours, and the periodic perturbation by a local observable, is written as a gas of small local corrections, or polymers, inserted into the reference product.

The main result, Proposition~\ref{I:prop:seams}, shows that these corrections have a total size per site that is much smaller than the vacancy strength $m$, namely $o(m^\alpha)$ for a fixed $\alpha>1$, up to a term of order $\abs{u}$ due to the perturbation.
This is precisely what Section~\ref{I:sec:pressure} needs: the vacancies push the variables of the reference product into the polydisk by an amount of order $m$, and corrections of size $o(m^\alpha)$ cannot undo this.
Proposition~\ref{I:rem:shifts} finally rewrites the corrections as shifts of local variables of the reference product, which is the form in which Section~\ref{I:sec:pressure} uses them.

The section is organized as follows.
Section~\ref{I:sec:reference} fixes the parameters and the reference product, and Section~\ref{I:sec:polymers} introduces polymers with matrix activities, states the main result, and proves three general lemmas about them.
Section~\ref{I:sec:memory-removal} removes the memory of the transfer matrix, Section~\ref{I:sec:defect-polymers} adds the vacancies, the contours and the perturbation and proves Proposition~\ref{I:prop:seams}, and Section~\ref{I:sec:shifts} proves Proposition~\ref{I:rem:shifts}.

\subsection{Parameters and the reference product}\label{I:sec:reference}

The parameters must be chosen in a definite order, all before the limit $t\to0$.
We fix the accuracy $A_*\coloneqq E_{\mathrm{vac}}+2$ that the comparison must achieve, an integer $E_{\max}>A_*+4$ that limits the energies of the terms of the generator $G$ that we keep, and an integer $q_x>E_{\max}+A_*+1$ that limits the degree in $x$ in~\eqref{I:syn:target}.
Proposition~\ref{I:syn:approx} then provides a width $W$.
Next, we choose a rational $\epsilon\in(0,1)$ small enough for Corollary~\ref{I:syn:stable}, and an integer $q_s$ with $\epsilon(q_s+1)>A_*$, and we let $\cB$ be the product of Proposition~\ref{I:syn:approx} for the orders $(q_x,q_s)$.

As in~\eqref{I:pre:slab}, a slab has $n=2h$ rows, with $s=ht^3\asymp t^\epsilon$ and $m=ht^{E_{\mathrm{vac}}}\asymp t^\chi$, where $\chi\coloneqq E_{\mathrm{vac}}-3+\epsilon<A_*$.
The reference product on a slab is $\cB\mathcal{D}_m$, where
\begin{equation}\label{I:rem:D}
    \mathcal{D}_m\coloneqq\bigotimes_i\bigl(1+mX_i\bigr)
\end{equation}
acts first, at the bottom of the slab, and the tensor product runs over all columns.
By Lemma~\ref{I:reg:rules}, the factor $1+mX_i$ is the leading contribution of the vacancies in column $i$ over the slab, and we shall express the auxiliary partition function of Section~\ref{I:sec:contour-repr} as the contraction of the reference products over all slabs, with local corrections inserted.
These corrections must be smaller than $m$ by a fixed power of $t$, so that a bound of order $s^2$, for instance, would not suffice when $E_{\mathrm{vac}}$ is large; this is why the orders $(q_x,q_s)$ and the accuracy $A_*$ must be chosen large.

\subsection{Polymers with matrix activities}\label{I:sec:polymers}

We now set up the language in which the corrections are expressed.
In this section, a \textbf{site} is a pair consisting of a column and a slab.
Before the final contraction, each site carries an input index, at the line below the slab, and an output index, at the line above it, which range over the entries of the crossing pattern and the memories of the column, so that the objects attached to a site are matrices.
A \textbf{polymer} is a matrix $g_I$ acting on the sites of a connected set $I$ of sites, its \textbf{support}, which contains all sites at which it reads an index or checks a constraint.
For a family $g=(g_I)_I$ of polymers, we set
\begin{equation}\label{I:rem:norm}
    \dbars{g}_\gamma\coloneqq\sup_z\sum_{I\ni z}e^{\gamma\abs{I}}\dbars{g_I}_1,
\end{equation}
where the supremum runs over sites, and polymers with different labels on the same support count separately.
Here, $\dbars{\cdot}_1$ is defined as follows: in local dimension $k$, the $k^2$ products of powers of the two matrices $\ket{j}\mapsto\ket{j+1\bmod k}$ and $\ket{j}\mapsto e^{2\pi\mathrm ij/k}\ket{j}$ form a basis of the matrices, and $\dbars{g_I}_1$ is the sum of the absolute values of the coefficients of $g_I$ in the tensor products of these bases.
This norm is submultiplicative, and it does not change when factors of the identity are adjoined at other sites.
For a family of polymers on a finite torus of sites, we write
\begin{equation}\label{I:rem:gas}
    \cF(g)\coloneqq\sum_{\mathcal{A}}\prod_{I\in\mathcal{A}}g_I,
\end{equation}
where the sum runs over the families $\mathcal{A}$ of pairwise disjoint supports, the product is a tensor product, with the identity at the sites outside all supports, and the empty family contributes the identity.
The same definitions apply to a single periodic row of sites.
In the language of statistical mechanics, $\cF(g)$ is the partition function of a gas of polymers with matrix-valued activities, and $\dbars{g}_\gamma$ is the associated Kotecký--Preiss norm~\cite{kotecky1986cluster}.

The main result of this section is the following representation, in which the contraction glues the output index of each site to the input index of the site above it.
The observable $f$ and the perturbation by $e^{uf}$ are those of Section~\ref{I:sec:strategy}: $f$ is a bounded real function of finitely many entries of the auxiliary configuration of Section~\ref{I:sec:contour-repr}, and $e^{uf}$ is inserted at all translates of its support by a fixed lattice of periods.

\begin{proposition}\label{I:prop:seams}
    For all sufficiently small $t$, the auxiliary partition function on a torus, perturbed by $e^{uf}$, equals the contraction of the reference products $\cB\mathcal{D}_m$ over all slabs with a polymer gas~\eqref{I:rem:gas} inserted at their inputs, whose polymers act on the entries of crossing patterns.
    For every fixed $\gamma$, the norm~\eqref{I:rem:norm} of this gas is $o(m^\alpha)$ at $u=0$, where $\alpha>1$ is fixed in~\eqref{I:rem:alpha} below, and it changes by at most $C_{\beta,f}\abs{u}$ for small $u$.
    The same holds for two independent copies of the auxiliary configuration with a joint local observable $f$.
    All bounds are uniform in the size of the torus and in any cutoff on the sizes of the hulls of the contours.
\end{proposition}

The proof occupies Sections~\ref{I:sec:memory-removal} and~\ref{I:sec:defect-polymers}.
It relies on three general lemmas about polymer gases, which we now prove.
The first groups intersecting corrections into polymers and bounds the result.

\begin{lemma}\label{I:rem:group}
    Consider elementary polymers $g^{\mathrm{el}}_I$ with majorants $w_I\ge0$, and suppose that the sum over families of elementary polymers factors over the connected components of their intersection graph, the matrix of each component having norm $\dbars{\cdot}_1$ at most the product of the majorants of its elementary polymers.
    We sum over discrete families once each, or over labeled $k$-tuples with the factor $1/k!$.
    If $\lambda\coloneqq\sup_z\sum_{I\ni z}w_Ie^{(\gamma+2)\abs{I}}$ is sufficiently small, then the sum over families of elementary polymers has the form~\eqref{I:rem:gas}, with polymers indexed by the connected components, and their norm satisfies $\dbars{g}_\gamma\le C\lambda$.
    The same holds for time-ordered exponentials of local matrices, with the integrated norms as majorants.
\end{lemma}

\begin{proof}
    For each connected component, we let the polymer be its total matrix, supported on the union of the supports of its elementary polymers.
    To bound the sum of the norms of the polymers through a site $z$, we choose one of their elementary polymers containing $z$ as a root and sum over rooted spanning trees of the intersection graph, summing the children of each vertex as an unordered family, with repetitions allowed.
    By induction on the height of the tree, the total weight of the subtrees below a fixed elementary polymer $I$, excluding its own majorant, is at most $e^{\abs{I}}$: indeed, the sum of the possible weights of its children, times the bounds on their subtrees, is at most $\sum_{J\cap I\ne\emptyset}w_Je^{(\gamma+1)\abs{J}}\le\lambda\abs{I}$, and an unordered sum is bounded by its exponential.
    Summing over the root gives the claim.
    For a time-ordered exponential, we use the integral over the $k$ times divided by $k!$ and sort intersecting matrices by time; distinct components commute, and their integrals factor.
    This is the rooted-tree estimate of polymer expansions~\cite{kotecky1986cluster,fernandez2007cluster}.
\end{proof}

The second lemma shows that the logarithmic derivative of a polymer gas is again a gas of local corrections, supported near the polymer that was differentiated.

\begin{lemma}\label{I:rem:heap}
    Let $F(\lambda)=\cF(g(\lambda))$, where the activities are analytic in $\lambda$ and invariant under the translations by a fixed period.
    If $\dbars{g(\lambda)}_{\gamma+5}$ is sufficiently small, then $F(\lambda)$ is invertible, and $F'F^{-1}$ is a sum of local matrices with norm~\eqref{I:rem:norm} at most $C\dbars{g'(\lambda)}_{\gamma+5}$, where $C$ depends on the period and on $\gamma$.
\end{lemma}

\begin{proof}
    Differentiating~\eqref{I:rem:gas} marks one polymer.
    If $F_{\perp I}$ denotes the sum~\eqref{I:rem:gas} restricted to supports disjoint from $I$, this gives
    \[
        F'F^{-1}=\sum_Ig'_IF_{\perp I}F^{-1}.
    \]
    The inversion formula of Cartier and Foata~\cite{cartier1969problemes}, in the language of heaps of pieces of Viennot~\cite{viennot1989heaps}, yields a bound on the support of each term.
    Namely, identify two words in the letters $-g_J$ when they differ by interchanging consecutive letters with disjoint supports; then $F^{-1}$ is the sum of these classes of words.
    Indeed, all possible first letters of a nonempty class have pairwise disjoint supports, and multiplication by $F$ cancels the class by summing $(-1)^{\abs{\mathcal{A}'}}$ over the subsets $\mathcal{A}'$ of those first letters.
    With $F_{\perp I}$ on the left, the classes that survive are exactly those whose possible first letters all intersect $I$, so that every letter of a surviving class can be reached from $I$ through successive intersections.

    It remains to bound this formal identity absolutely.
    We give a letter $J$ the scalar weight $\nu_J\coloneqq e^{(\gamma+1)\abs{J}}\dbars{g_J}_1$, and we let $\mathfrak{Z}(\mathcal{X})$ be the sum~\eqref{I:rem:gas} over a set $\mathcal{X}$ of sites with the scalar activities $-\nu_J$.
    The total weight of the surviving classes is then $\mathfrak{Z}(\mathcal{X}\setminus I)/\mathfrak{Z}(\mathcal{X})$.
    For a site $x\in\mathcal{X}$, we have
    \[
        \mathfrak{Z}(\mathcal{X})=\mathfrak{Z}(\mathcal{X}\setminus x)-\sum_{J\subseteq\mathcal{X}:\,x\in J}\nu_J\,\mathfrak{Z}(\mathcal{X}\setminus J),
    \]
    so that, if $\sup_x\sum_{J\ni x}\nu_Je^{\abs{J}}<1-e^{-1}$, induction gives $1\le\mathfrak{Z}(\mathcal{X}\setminus x)/\mathfrak{Z}(\mathcal{X})\le e$, upon dividing by $\mathfrak{Z}(\mathcal{X}\setminus x)$ and removing the remaining sites of each $J$ one by one.
    Hence, the ratio for all of $I$ is at most $e^{\abs{I}}$, and the same induction with absolute values bounds the ratios when $\nu_J$ is replaced by $z\nu_J$ with $\abs{z}\le1+\eta$, for a fixed small $\eta>0$, so that the corresponding power series converge absolutely at $z=1$.
    The resulting estimate is rooted at the marked polymer $I$; to root it at an arbitrary site of the union of the supports, we sum over one period cell and translate, which costs at most the size of the union times the size of the cell, and this extra factor is paid by the unit of exponential weight reserved in $\nu_J$.
\end{proof}

The third lemma is the engine of the comparison: if a polymer gas, analytic in a parameter, equals the identity to high order at zero, then its value at one is a gas of very small polymers.

\begin{lemma}\label{I:rem:jet}
    Consider~\eqref{I:rem:gas} with activities analytic on the disk $\abs{\lambda}\le R_0$, where $R_0\ge4$, and with $\dbars{g(\lambda)}_{\gamma+12}$ sufficiently small throughout this disk.
    If the full matrix $F(\lambda)$ agrees with the identity through degree $j\ge0$ at $\lambda=0$, then $F(1)$ has a representation~\eqref{I:rem:gas} of norm $O_{\gamma,j}((2/R_0)^{j+1})$, uniformly in the torus.
\end{lemma}

\begin{proof}
    By Cauchy's formula on circles of radius $R_0/4$ centered on the circle $\abs{\lambda}=R_0/2$, the rooted sum of the norms of $g'$ is at most $C/R_0$ on the disk $\abs{\lambda}\le R_0/2$, and Lemma~\ref{I:rem:heap} gives the same bound for $F'F^{-1}$, with a reserve of exponential weight.
    Next, we collect equal basis strings in this operator: we place each string that is not a multiple of the identity on a shortest connected support containing the sites at which it is not the identity, sharing ties equally, and we divide the coefficient of the identity equally over all sites.
    This operation preserves a rooted bound, at the cost of one unit of exponential weight, because an original support of size $k$ that gives rise to a new support through $z$ contains a site within distance $k$ of $z$, there are at most $(2k+1)^2$ such sites, and a term of size $k$ has the reserve $e^k$; the coefficients of the identity are bounded by summing their original rooted norms and dividing by the volume.

    By linear independence of the basis strings, the collected coefficients of $F'F^{-1}$ vanish below degree $j$ in $\lambda$, since $F$ agrees with the identity through degree $j$.
    Cauchy's formula, applied after collecting, therefore bounds their rooted sum on $[0,1]$ by $(C/R_0)(2/R_0)^j$; here the sum of absolute values is taken under the contour integral, where the preceding bound is uniform.
    Finally, we solve $F'=(F'F^{-1})F$ from $0$ to $1$ and apply Lemma~\ref{I:rem:group} to the resulting time-ordered exponential.
\end{proof}

\subsection{Removing the memory}\label{I:sec:memory-removal}

We first treat the slabs without vacancies and contours, where the only discrepancy between the transfer matrix and the reference product comes from the memory of the transfer matrix and from the truncations.
Recall the placements $p$ of Section~\ref{I:sec:memory-matrix}, each with energy $e_p\ge3$ and reading window of $d_p$ rows, where the windows now include the rows that the tests of compatibility of Section~\ref{I:sec:contour-repr} inspect, and recall that each row of a window pays $x_p=t^{e_p/d_p}$; we set $\delta\coloneqq\min_pe_p/d_p>0$.
By~\eqref{I:reg:slab},
\[
    T^n=\iota e^{nG}\rho+\bigl((1-\iota\rho)T\bigr)^n,
\]
where the last term starts at degree $n$ in the variables $x_p$.
To remove the memory from the first term, we change the basis of the full space of states at the two ends of each slab, by a product of local matrices that matches $\iota$ and $\rho$ with the embedding $\iota_0$ and its transpose.

\begin{lemma}\label{I:rem:gauge}
    For every fixed $j$, there is a product $\mathcal{W}$ of a bounded number of layers of invertible local matrices, equal to the identity when all variables vanish, such that $\mathcal{W}\iota_0=\iota$ and $\iota_0^{\mathsf T}\mathcal{W}^{-1}=\rho$ through degree $j$.
\end{lemma}

\begin{proof}
    We proceed by induction on the degree.
    Suppose that the two identities hold below degree $k$, and consider a monomial of degree $k$ in the variables $x_p$.
    Let $\mathfrak{d}_\iota$ and $\mathfrak{d}_\rho$ be the discrepancies of its coefficient in the two identities, namely the target minus the current coefficient, on the right of $\iota_0$ and on the left of $\iota_0^{\mathsf T}$, respectively.
    If the placements in the monomial split into two groups with disjoint enlarged intervals, then $\iota$, $\rho$ and the local matrices chosen so far factor over the groups, by the specialization argument of Lemma~\ref{I:reg:connected}, and the discrepancies vanish by the induction hypothesis.
    For a remaining monomial, let $I$ be the interval spanned by its placements and $\iota_{0,I}$ the embedding with empty memories on $I$.
    The identity $\rho\iota=1$ gives $\iota_{0,I}^{\mathsf T}\mathfrak{d}_\iota+\mathfrak{d}_\rho\iota_{0,I}=0$, and the local matrix
    \[
        \Xi_I\coloneqq\mathfrak{d}_\iota\iota_{0,I}^{\mathsf T}-\iota_{0,I}\mathfrak{d}_\rho-\iota_{0,I}(\iota_{0,I}^{\mathsf T}\mathfrak{d}_\iota)\iota_{0,I}^{\mathsf T}
    \]
    satisfies $\Xi_I\iota_{0,I}=\mathfrak{d}_\iota$ and $\iota_{0,I}^{\mathsf T}\Xi_I=-\mathfrak{d}_\rho$.
    We multiply $\mathcal{W}$ on the left by the exponential of $\Xi_I$ times the monomial.
    For a fixed degree, there are finitely many types of such monomials up to translation, with intervals of bounded length, so that we can color their positions periodically into a bounded number of layers of pairwise disjoint intervals.
    The order of the factors does not matter at degree $k$, and their restrictions still factor when the variables are separated, which completes the induction.
\end{proof}

Let $G^{[j]}$ be the Taylor polynomial of $G$ through degree $j$ in the variables $x_p$.
By Lemma~\ref{I:reg:whole}, every monomial of $G^{[j]}$ is a product of weights of complete copies, each of order at most $t^3$, and, by Lemma~\ref{I:reg:connected}, its coefficient acts on a bounded interval, so that $\dbars{nG^{[j]}}_\gamma=O_j(s)$ for every fixed $\gamma$.
Lemma~\ref{I:rem:gauge} and~\eqref{I:reg:slab} now imply that, for $n>j$, the relative slab matrix
\begin{equation}\label{I:rem:neutral}
    \cR_0\coloneqq\bigl(e^{-nG^{[j]}}\otimes1\bigr)\,\mathcal{W}^{-1}T^n\mathcal{W}
    \quad\text{equals}\quad\Pi_0\quad\text{through degree }j,
\end{equation}
where $e^{-nG^{[j]}}$ acts on the entries of crossing patterns and $1$ on the memories.
The changes of basis $\mathcal{W}$ and $\mathcal{W}^{-1}$ cancel between successive slabs in a periodic contraction, so that we may use $\cR_0$ in place of the slab matrix.
The projection $\Pi_0$ onto empty memories is not the identity, however, and we convert it into the identity by a sitewise change of the matrix algebra, after which Lemma~\ref{I:rem:jet} applies.

\begin{lemma}\label{I:rem:neutral-bound}
    Given $A_*>0$ and $\gamma$, choose $j$ large enough.
    Then, there is a sitewise linear isomorphism $\Theta$ of the matrix algebras, mapping $\Pi_0$ to the identity, for which $\Theta(\cR_0)$ has a representation~\eqref{I:rem:gas} of norm $o(t^{A_*})$.
\end{lemma}

\begin{proof}
    At a single site, let $\Pi_{0,i}$ be the projection onto the empty memory of the column $i$, and let $\theta_i(M)\coloneqq M+\tr(\Pi_{0,i}M)(1-\Pi_{0,i})$ on the matrices of the memory, with the identity map on the matrices of the entry.
    Then, $\theta_i(\Pi_{0,i})=1$, and replacing the plus sign by a minus sign gives the inverse map.
    We let $\Theta\coloneqq\bigotimes_i\theta_i$ act on the product of the matrices of the rows within a slab; on a support of size $k$, either map costs at most $C^k$ in the norm, and $\Theta$ turns $\Pi_0$ in~\eqref{I:rem:neutral} into the identity of~\eqref{I:rem:gas}.

    To apply Lemma~\ref{I:rem:jet}, we multiply every variable $x_p$ by a complex parameter $\lambda$.
    A complete copy of a placement $p$ has $O(n)$ positions through a given site and weight $t^{e_p}\lambda^{d_p}$, while a copy cut by an end of the slab has $O(1)$ positions and weight at most $(t^\delta\abs{\lambda})^l$ for its $l\ge1$ rows within the slab; no copy crosses both ends, since $n>\max_pd_p$, and the memories at the ends specify the cut copies.
    Given a history of the copies, the propagation of the entries in each column is a product of flips, identities and matrix units, so that its norm, and that of the memory matrices at the ends, costs at most a constant per column involved, independently of $n$.
    We assign to each history the sites that its tests of compatibility inspect, and histories on disjoint supports are independent.
    To these, we add the finitely many types of terms of $\mathcal{W}$ and $\mathcal{W}^{-1}$, each local factor minus the identity, and the time-ordered expansion of $e^{-nG^{[j]}}$, whose integrated local norm is controlled by the sum of its monomials of complete copies times $n$.

    Choose $0<\zeta<\min\set{\delta/2,\epsilon/(2\max_pd_p)}$.
    On the disk $\abs{\lambda}\le t^{-\zeta}$, all the resulting rooted sums of weights tend to zero as $t\to0$, even after the fixed exponential cost of $\Theta$, since $nt^3=O(t^\epsilon)$; in particular, a monomial with several copies pays the factor $n$ only once.
    Lemma~\ref{I:rem:group} therefore gives a representation~\eqref{I:rem:gas} on this disk, and, by~\eqref{I:rem:neutral}, its full matrix equals the identity through degree $j$ in $\lambda$.
    Lemma~\ref{I:rem:jet}, with $R_0=t^{-\zeta}$, gives the claim once $\zeta(j+1)>A_*$.
\end{proof}

We keep this representation in the matrix algebra transformed by $\Theta$, in which the empty memory corresponds to the identity, while adding the vacancies and the contours.

\subsection{Vacancies, contours and observables}\label{I:sec:defect-polymers}

Next, we compare the memoryless evolution with the factorized one.
Let $G_<$ consist of the terms of $G$ of energy at most $E_{\max}$, that is, of order at most $t^{E_{\max}}$ after the substitution~\eqref{I:reg:subst}, and choose the degree $j$ of Lemma~\ref{I:rem:neutral-bound} also larger than $E_{\max}/\delta$, so that every such term occurs in $G^{[j]}$.

\begin{lemma}\label{I:rem:bare}
    For every fixed $\gamma$ and on all sufficiently long cycles whose length is a multiple of $N_0$, the matrix $\cB^{-1}e^{nG^{[j]}}$ has a representation~\eqref{I:rem:gas} of norm $o(t^{A_*})$.
\end{lemma}

\begin{proof}
    We first compare $\cB$ with $e^{nG_<}$.
    By Proposition~\ref{I:reg:effective}, the latter is $\cE(s,x)$ at $x=t$, with a finite list of translated local matrices, and, by Proposition~\ref{I:syn:approx}, $\cB$ matches every coefficient of $\cE(s,x)$ through degree $q_x$ in $x$ and $q_s$ in $s$, where $q_x+1>A_*$ and $\epsilon(q_s+1)>A_*$.
    This matching persists after multiplication by $\cB^{-1}$ on the left, in the truncated ring of power series.
    Take an integer $Q$ such that $Q\epsilon$ is an integer, and follow the curve $x=y^Q$, $s=cy^{Q\epsilon}$, where $c=ht^3/t^\epsilon$ stays in a fixed compact interval.
    Along this curve, the full matrix $\cB^{-1}e^{nG_<}$ equals the identity through degree $\floor{QA_*}$ in $y$, once the cycle contains the finite supports needed at those degrees.
    All local factors of $\cB^{-1}$ are analytic at zero with constant term the identity, and we expand each of them as the identity plus a polymer, and $e^{nG_<}$ as a time-ordered exponential.
    Lemma~\ref{I:rem:group} gives a small norm on a fixed disk $\abs{y}\le y_0$, uniformly in the cycle and in $c$, and Lemma~\ref{I:rem:jet}, applied to $y=\lambda t^{1/Q}$ on the disk $\abs{\lambda}\le y_0t^{-1/Q}$, gives a representation of norm $O(t^{(\floor{QA_*}+1)/Q})=o(t^{A_*})$.

    For the remaining factor, let $\ell_\Delta\coloneqq\dbars{n(G^{[j]}-G_<)}_{\gamma+20}$.
    By the completeness of the copies and the integrality of the energies, $\ell_\Delta=O_j(nt^{E_{\max}+1})=o(t^{A_*})$.
    The two exponential factors of $e^{-nG_<}\exp(nG_<+\lambda n(G^{[j]}-G_<))$ have small weights for $\abs{\lambda}\le c_0/\ell_\Delta$, with $c_0$ small, and their product equals the identity at $\lambda=0$, so that Lemma~\ref{I:rem:jet} with degree zero gives a norm $O(\ell_\Delta)$ for $e^{-nG_<}e^{nG^{[j]}}$ (if $\ell_\Delta=0$, the two factors cancel).
    Multiplying the two representations in their order and grouping intersecting supports by Lemma~\ref{I:rem:group} gives the claim; the weights in both estimates may be increased by any fixed amount.
\end{proof}

We now turn to the vacancies.
A vacancy carries no memory, and its weight $t^{E_{\mathrm{vac}}}$ is attached to its row.
A vacancy in a row at the end of a slab must, however, check the adjacent row of the next slab for an adjacent non-vertical vertex, so we include the neighboring site in its support and test the copies present there before summing over the indices at the end of the slab; for example, two vacancies facing each other across the line between two slabs are rejected.
At a site of the support at which a polymer reads no index, it acts as the identity.

\begin{lemma}\label{I:rem:vac}
    Once the factor $\mathcal{D}_m$ of~\eqref{I:rem:D} is extracted on the left of $e^{-nG^{[j]}}$, the additional norm of the polymers due to the vacancies is $O(m(s+t^\delta+m))$.
\end{lemma}

\begin{proof}
    For a given history of the rows, we first multiply the actual matrices of the rows within each slab in chronological order and then apply the map $\Theta$ of Lemma~\ref{I:rem:neutral-bound} to the result, imposing the rejections just described when we group the histories.
    On disjoint groups, $\Theta$ preserves tensor products, and all subsequent derivatives and products stay in its image.
    In the absence of horizontal dimers, a single vacancy in a column produces each of the two directed flips of the entry on $n/2$ possible rows, by the rules of Lemma~\ref{I:reg:rules}, and summing over its positions gives $mX_i$, with the identity at all other sites.
    The term of $(1+mX_i)^{-1}$ linear in $m$ is $-mX_i$, so that the two contributions cancel exactly, also at the ends of the slab.

    To exploit this cancellation, let $\tilde s\coloneqq s+t^\delta$, multiply the weight of every elementary polymer of Lemma~\ref{I:rem:neutral-bound} by $\lambda_1/\tilde s$, and the weight of every vacancy by $\lambda_2/m$, using $(1+\lambda_2X_i)^{-1}$ for the inverse vacancy factor.
    The resulting gas $F(\lambda_1,\lambda_2)$ has uniformly small polymer weights on $\abs{\lambda_1},\abs{\lambda_2}\le c_0$, by Lemma~\ref{I:rem:group}, since the polymers of Lemma~\ref{I:rem:neutral-bound} have total weight $O(\tilde s)$ and the vacancies total weight $O(nt^{E_{\mathrm{vac}}})=O(m)$.
    Lemma~\ref{I:rem:heap} and Cauchy's formula bound the norm of $(\partial_{\lambda_2}F)F^{-1}$ on a smaller fixed bidisk, and we collect its basis strings as in the proof of Lemma~\ref{I:rem:jet}.
    The constant coefficients of the collected terms at $(0,0)$ vanish by the cancellation above, so that Cauchy's formula in the two variables gives a bound $O(\tilde s+m)$ on the segment $\lambda_1=\tilde s$, $0\le\lambda_2\le m$.
    Integrating over this segment and applying Lemma~\ref{I:rem:group} gives $O(m(\tilde s+m))$, and, at the start of the segment, the gas is exactly that of Lemma~\ref{I:rem:neutral-bound}.
\end{proof}

The contours and the observable are rare or weak, and their polymers are bounded directly.

\begin{lemma}\label{I:rem:rare}
    Adding the contours of Section~\ref{I:sec:contour-repr} changes the norm of the polymer gas by $O(mt^\kappa)$.
    For a bounded real function $f$ of finitely many entries of the auxiliary configuration, inserting the factor $e^{uf}$ at each translate of its support by a fixed lattice of periods adds $O_{\beta,f}(\abs{u})$.
    These estimates are uniform in the size of the torus and in any cutoff on the sizes of the hulls of the contours.
\end{lemma}

\begin{proof}
    We keep each contour, with its prescribed boundary indices, as a single polymer in every slab that it meets; its support is the set of sites met by its support of cells and its boundary layer, which has size $O(k)$ for a support of $k$ cells, irrespective of the sizes of its interior components.
    Its matrices, the entries it prescribes and its tests of compatibility cost at most $C^k$, which~\eqref{I:ph:small} pays, and Proposition~\ref{I:ph:shell} counts the positions through a given site, so that the resulting sum is $O(mt^\kappa)$.
    The compatibility of a contour is tested at every vertex it prescribes against every other polymer that meets it, and an entry prescribed at the line between two slabs is assigned to the lower slab, the contraction identifying it with the same entry of the next slab.

    At each translate of the support of $f$, we insert $1+(e^{uf}-1)$, whose second term has norm $O_f(\abs{u})$ on the finite support that $f$ reads.
    The entries of the auxiliary configuration determine the value of $f$; we include the queried sites in the support of the observable and evaluate $f$ after the adjacent polymers have specified their entries.
    In a region without defects, the entry of a column at any given row is determined by the entry entering the slab, so that a test there is a matrix on the same column of the slab.
    Summing over the positions through a site may cost a factor that depends on $\beta$ and on the lattice of periods.
    To bound either kind of polymer, we turn its activity on linearly, and differentiation of the grouped expansion marks one polymer of that kind; the rooted sum of Lemma~\ref{I:rem:group}, rooted at the marked polymer, is at most a constant times its weight, and Lemma~\ref{I:rem:heap} and an integration give the same bound on the resulting change.
    We interpolate the contours first, so that only the term of the observable carries a constant depending on the lattice of periods.
\end{proof}

We can now fix the exponent $\alpha$.
We choose $\alpha>1$ such that
\begin{equation}\label{I:rem:alpha}
    \chi(\alpha-1)<\min\set{\epsilon,\delta,\kappa,\chi}
    \quad\text{and}\quad
    \chi\alpha<A_*,
\end{equation}
which is possible since $\chi<A_*$.
Then, the bounds $o(t^{A_*})$, $O(m(s+t^\delta+m))$ and $O(mt^\kappa)$ of Lemmas~\ref{I:rem:neutral-bound}, \ref{I:rem:bare}, \ref{I:rem:vac} and~\ref{I:rem:rare} are all $o(m^\alpha)$, since $m\asymp t^\chi$, $s\asymp t^\epsilon$ and $\alpha<2$.
In a slab transformed by $\mathcal{W}$, we place $\mathcal{D}_m^{-1}e^{-nG^{[j]}}$ on the left and restore it as $e^{nG^{[j]}}\mathcal{D}_m$; in comparison with the reference product, this gives
\begin{equation}\label{I:rem:order}
    (\cB\mathcal{D}_m)^{-1}e^{nG^{[j]}}\mathcal{D}_m=\mathcal{D}_m^{-1}\bigl(\cB^{-1}e^{nG^{[j]}}\bigr)\mathcal{D}_m,
\end{equation}
and the conjugation by the factors of $\mathcal{D}_m$, which act on single columns, costs at most a bounded factor per site of a support.

\begin{proof}[Proof of Proposition~\ref{I:prop:seams}]
    The comparisons for the part without vacancies, for the vacancies, and for the contours and the observable, in Lemmas~\ref{I:rem:neutral-bound}, \ref{I:rem:vac} and~\ref{I:rem:rare}, are products in the matrix algebra transformed by $\Theta$, in which the empty memory is the identity.
    The matrix of Lemma~\ref{I:rem:bare}, which acts on the entries of crossing patterns, enters on the left according to~\eqref{I:rem:order}; indeed, $\Theta$ acts only on the memories, so that $\Theta((C\otimes1)M)=(C\otimes1)\Theta(M)$ for every matrix $C$ on the entries.
    We multiply the overlapping polymers in the prescribed order, group their supports by Lemma~\ref{I:rem:group}, and then apply $\Theta^{-1}$.
    The result factors over the disjoint components of a family: on each component, we apply the inverse map to the entire product there, and at every site outside the components, we obtain the projection onto the empty memory, so that a column without polymers contributes a trace of one over its memory, since this projection has rank one.
    If two polymers in successive slabs meet at a memory index, we sum over this index inside their union; equivalently, we enlarge the supports by the neighboring slabs at each site and group intersecting supports once more.
    A sum over internal memory indices costs at most $C^{\sum\abs{I}}$ and leaves a matrix acting on the entries of the crossing patterns at the inputs and outputs of the component, and all these exponential costs are allowed in~\eqref{I:rem:norm}.
    By~\eqref{I:rem:alpha}, the total norm is $o(m^\alpha)$ at $u=0$, with the change $C_{\beta,f}\abs{u}$ due to the observable.
    For two copies, we apply the same construction to the tensor product of the two spaces at each site, and a joint observable reads the auxiliary configurations of both copies.
\end{proof}

\subsection{Corrections as shifts of local variables}\label{I:sec:shifts}

Section~\ref{I:sec:pressure} works with the polynomial of the reference product in local variables, and it needs the corrections of Proposition~\ref{I:prop:seams} in the form of shifts of these variables.
After the change of basis $U_W$ of Section~\ref{I:sec:margin}, a factor $1+mX_i$ of~\eqref{I:rem:D} becomes $(1+m)\operatorname{diag}(1,b_m)$, where $b_m\coloneqq(1-m)/(1+m)$.
We keep the scalar $1+m$, write $\operatorname{diag}(1,b_m)$ as the product of four copies of $\operatorname{diag}(1,b_m^{1/4})$, and perturb each copy by a rank-one matrix with its own variable.
Precisely, we fix $\varpi>0$, index the four copies by the pairs $(\xi,\xi')\in\set{0,\varpi}^2$, and use at the copy with this index the matrix
\begin{equation}\label{I:rem:slots}
    \operatorname{diag}(1,b_m^{1/4})+v_{\xi\xi'}R_{\xi\xi'},
    \qquad
    R_{\xi\xi'}\coloneqq(1,\xi)^{\mathsf T}(1,\xi').
\end{equation}
Each site has its own four variables $v_{\xi\xi'}$, and an additional scalar factor $1+y$ with its own variable $y$.
For two copies, each entry receives its own four variables, with one variable $y$ per site.
We write $\mathcal{Z}_0$ for the resulting partition function, a polynomial of degree at most one in each of these variables, which we collectively denote by $v$; at $v=0$, it is the contraction of the reference products.

\begin{proposition}\label{I:rem:shifts}
    Fix $\varpi>0$ and $M\ge1$.
    There is a sum $\mathfrak{L}=\sum_{\mathbf{k},\ell}c_{\mathbf{k}}\mathcal{T}_{\mathbf{k}+\ell}$ of shifts of the variables, invariant under the translations by the lattice of periods, such that the auxiliary partition function of Proposition~\ref{I:prop:seams} equals $[e^{\mathfrak{L}}\mathcal{Z}_0]_{v=0}$.
    Here, $\mathbf{k}$ is a multiset of variables, $\mathcal{T}_{\mathbf{k}}$ increases each variable by its multiplicity in $\mathbf{k}$, each type of term has an anchor in one period cell, the sum over $\ell$ runs over all translations $\mathbf{k}+\ell$ of the term by the lattice of periods, also when $\mathbf{k}$ is empty, and different types may give the same shift.
    Moreover, the coefficients per period cell satisfy
    \begin{equation}\label{I:rem:shift-norm}
        \sum_{\mathbf{k}}\abs{c_{\mathbf{k}}}M^{\abs{\mathbf{k}}}(1+\abs{\mathbf{k}})^3\le o(m^\alpha)+C_{\beta,f}\abs{u},
    \end{equation}
    where the homogeneous term on the right-hand side is measured in the period cell of the reference product, and the terms involving $u$ in the period cell of the observable.
\end{proposition}

\begin{proof}
    At $m=0$, the four matrices $R_{\xi\xi'}$ form a basis of the $2\times2$ matrices, since the vectors $(1,0)$ and $(1,\varpi)$ are linearly independent.
    For small $m$, the four derivatives of the product of the four matrices~\eqref{I:rem:slots} with respect to their variables are these matrices multiplied by powers of $\operatorname{diag}(1,b_m^{1/4})$ on the left and on the right, and they still form a basis, with an inverse bounded uniformly in $m$ for fixed $\varpi$; the scalar $1+m$ is uniformly invertible.
    Tensoring these changes of basis, we can realize any prescribed matrix on the entries at the sites of a support $I$, with a cost $C_\varpi^{\abs{I}}$ in the coefficients.
    For a correction that multiplies the input of the reference product as in~\eqref{I:rem:order}, we first multiply it by the vacancy factor to obtain the actual matrix at the site; for two copies, we use the tensor product of the bases of the two copies.

    For each polymer, we choose the resulting linear combination of products of derivatives with respect to the variables $v_{\xi\xi'}$, and we multiply it by $\prod_{i\in I}\partial_{y_i}$; we call this differential operator $\mathfrak{D}_I$.
    In the expansion of $\exp(\sum_I\mathfrak{D}_I)\mathcal{Z}_0$, two polymers whose supports share a site differentiate the corresponding variable $y_i$ twice, which gives zero, whereas a family with disjoint supports contributes its prescribed product with coefficient one, the factorial of the exponential cancelling the orderings.
    Hence, this polynomial at $v=0$ is the partition function of Proposition~\ref{I:prop:seams}.
    On polynomials of degree at most one in each variable, every derivative $\partial_{v}$ equals the forward difference $\mathcal{T}_v-1$, also after other differences have been applied, and expanding all products of these differences gives $\mathfrak{L}$.
    The weighted sum of the coefficients for a support $I$ increases by at most $C_{\varpi,M}^{\abs{I}}$ times a polynomial in $\abs{I}$, which we pay by increasing $\gamma$ in~\eqref{I:rem:norm}.
    We distribute each term equally among the sites of its original support and keep the chosen site as its anchor when expanding the differences, so that even a constant term keeps the correct multiplicity under translations.
    Summing the anchors over a period cell costs its size.
    The terms at $u=0$ only use the period cell of the reference product, and all terms using the larger period cell of the observable vanish at $u=0$.
\end{proof}

\section{A zero-free disk}\label{I:sec:pressure}

We can now prove the statement on zeros announced in Section~\ref{I:sec:strategy}.
Fix a bounded real function $f$ of finitely many entries of the auxiliary configuration of Section~\ref{I:sec:contour-repr}, and a lattice of periods.
On a torus, we multiply the weight of the auxiliary partition function by the factor $e^{uf}$ at each translate of the support of $f$ by the lattice of periods, with a common complex parameter $u$, and we write $Z(u)$ for the resulting partition function.
We consider either one copy of the auxiliary configuration or two independent copies, in which case $f$ may depend on the entries of both, and we allow any cutoff on the sizes of the hulls of the contours.
The main result of this section is the following.

\begin{proposition}\label{I:prs:nonzero}
    For all sufficiently small $t$, depending only on $\mu/a$ and on the choices of Section~\ref{I:sec:reference}, and for every observable $f$ and lattice of periods as above, there is $u_0=u_0(\beta,f)>0$ such that $Z(u)\ne0$ for all $\abs{u}<u_0$, uniformly in the size of the torus and in the cutoff on the sizes of the hulls of the contours.
\end{proposition}

The proof starts from the representation of Proposition~\ref{I:rem:shifts}, in which $Z(u)$ is obtained from the polynomial $\mathcal{Z}_0$ of the reference product by the shifts $e^{\mathfrak{L}}$, and it has two parts.
First, in Section~\ref{I:sec:reference-polynomial}, we show that $\mathcal{Z}_0$ has no zeros in a domain of its local variables, which the vacancies make thick on the scale $m^\alpha$, and that it changes by at most a bounded factor per unit shift of a variable (Lemma~\ref{I:prs:onewire}).
The mechanism is the contraction of local polynomials without zeros in the polydisk, due to Asano and Ruelle~\cite{asano1970lee,ruelle1971extension}.
Then, in Section~\ref{I:sec:nishida}, we show that the shifts, whose total size is $o(m^\alpha)$ by~\eqref{I:rem:shift-norm}, cannot create zeros, by an estimate on a scale of shrinking domains, in the spirit of Nishida's proof of the abstract Cauchy--Kovalevskaya theorem~\cite{nishida1977note}.

\subsection{The polynomial of the reference product}\label{I:sec:reference-polynomial}

After the change of basis $U_W$ of Section~\ref{I:sec:margin} at each column, the reference product is a contraction of local matrices, in which the output index of each factor is glued to the input index of the next one at the same column.
By Corollary~\ref{I:syn:stable}, the factors of $\cB$ have nonnegative entries, a positive entry between the empty patterns, and boundary polynomials without zeros in the polydisk.
The vacancy factors, which we split in Section~\ref{I:sec:shifts} into four one-column factors with variables, have the boundary polynomials
\[
    1+bxy+v_{\xi\xi'}(1+\xi x)(1+\xi'y),
    \qquad
    \xi,\xi'\in\set{0,\varpi},
\]
where $b\coloneqq b_m^{1/4}$ satisfies $c_0m\le1-b\le C_0m$, and where $\varpi>0$ is a fixed constant, which we choose sufficiently small below.
Indeed, the boundary polynomials of $\operatorname{diag}(1,b)$ and of $R_{\xi\xi'}$ are $1+bxy$ and $(1+\xi x)(1+\xi'y)$, respectively.
Together with the scalar factors $1+y$ of Section~\ref{I:sec:shifts}, these factors make up the polynomial $\mathcal{Z}_0$ of the variables $v$.
By Proposition~\ref{I:rem:shifts}, up to a nonvanishing scalar factor,
\begin{equation}\label{I:prs:norm}
    Z(u)=\bigl[e^{\mathfrak{L}}\mathcal{Z}_0\bigr]_{v=0},
    \qquad
    \sum_{\mathbf{k}}\abs{c_{\mathbf{k}}}M^{\abs{\mathbf{k}}}(1+\abs{\mathbf{k}})^3\le C_M\bigl(\eta_0(t)+C_{\beta,f,M}\abs{u}\bigr)\eqqcolon\varepsilon_{\mathfrak{L}},
\end{equation}
where $\eta_0(t)=o(m^\alpha)$ as $t\to0$, the sum runs over the types of terms of $\mathfrak{L}$ in one period cell, and the bound holds for every fixed $M$.
The terms of $\mathfrak{L}$ without shifts contribute scalar multiples of the identity, and only the terms involving $u$ use the lattice of periods of $f$.
We now choose $M$, and the first step is a bound on the coefficients of the contracted polynomial.

\begin{lemma}\label{I:prs:cut}
    Remove some of the one-column factors with variables from the reference product, leaving their indices exposed, and replace each of the remaining ones by an arbitrary one-column factor whose boundary polynomial is $1+w_1x+w_2y+w_3xy$ with $\abs{w_1}+\abs{w_2}+\abs{w_3}<1$.
    Write the contraction as a polynomial in variables attached to the exposed indices, whose exponents record the entries at these indices, and let $c_J$ be its coefficient for the set $J$ of exposed indices with entry one.
    Then, $c_\emptyset\ne0$ and $\abs{c_J/c_\emptyset}\le1$ for every $J$.
\end{lemma}

\begin{proof}
    We use the version for the polydisk of the contraction of Asano and Ruelle~\cite{asano1970lee,ruelle1971extension}.
    Gluing an output index to an input index identifies their entries, so that it maps a polynomial $a_0+a_1x+a_2y+a_3xy$, where the coefficients depend on the other variables, to $a_0+a_3$.
    If the polynomial has no zero in the bidisk, then setting $x=y$ and comparing with the product of the roots gives $\abs{a_3/a_0}\le1$ (also when $a_3=0$), so that $a_0+\lambda a_3\ne0$ for $0\le\lambda<1$.
    By Hurwitz's theorem, applied as $\lambda\uparrow1$ on the joint domain of all other variables and of the coefficients of the remaining factors, nonvanishing persists at $\lambda=1$, unless the limit vanishes identically.
    It does not: when all free variables and all coefficients $w_i$ vanish, the configuration in which every entry is zero contributes a positive term, by Corollary~\ref{I:syn:stable}, and all other contributions are nonnegative.
    Applying this argument at each gluing shows that the contraction has no zero in the polydisk of the exposed variables, including at zero, so that $c_\emptyset\ne0$.
    Finally, we set the variables outside $J$ to zero and those in $J$ to a common value $z$; the constant coefficient and the coefficient of $z^{\abs{J}}$ of this polynomial without zeros in the disk are $c_\emptyset$ and $c_J$, and the same comparison with the product of the roots gives $\abs{c_J/c_\emptyset}\le1$.
\end{proof}

To exploit the margin provided by the vacancies, we parametrize each variable $v$ by a variable $w$ in the right half-plane.
Let
\[
    v=\mathfrak{h}(w)-c_*m,
    \qquad
    \mathfrak{h}(w)\coloneqq w+w^{1/\alpha}
    \quad(\operatorname{Re}w>0),
\]
with the principal power and a fixed $0<c_*<c_0/4$, and, for $\vartheta\ge0$, let $\mathbb{H}_\vartheta$ be the product of the half-planes $\operatorname{Re}w>\vartheta m^\alpha$, one for each variable.
For all small $m$, the point $v=0$ corresponds to a point of $\mathbb{H}_{\vartheta_*}$ for a fixed $\vartheta_*>0$, since the positive solution of $\mathfrak{h}(w)=c_*m$ is asymptotic to $(c_*m)^\alpha$.
Thus, the shifts of $\mathfrak{L}$, which have total size $o(m^\alpha)$, stay well inside a domain of width of order $m^\alpha$ in the variables $w$; the power $1/\alpha$ turns the margin of order $m$ in $v$ into a margin of order $m^\alpha$ in $w$.
The following lemma collects the properties of this change of variables.

\begin{lemma}\label{I:prs:chart}
    On $\mathbb{H}_0$, we have $\abs{1+v}-b\ge c(1-b+\abs{v})$.
    Moreover, increasing $v$ by $\varsigma\ge0$ moves $w$ by an increment $\Delta$ with $\abs{\Delta}\le\varsigma$ and $\operatorname{Re}\Delta\ge\kappa_\alpha\abs{\Delta}$, where $\kappa_\alpha\coloneqq\cos((1-1/\alpha)\pi/2)>0$.
\end{lemma}

\begin{proof}
    When $\abs{\mathfrak{h}(w)}\le1$, the angle between $w$ and $w^{1/\alpha}$ is acute, so that $\abs{w}\le1$ and $\abs{\mathfrak{h}(w)}\le2\abs{w}^{1/\alpha}$; we then use the bound $\operatorname{Re}w^{1/\alpha}\ge\cos(\pi/(2\alpha))\,\abs{w}^{1/\alpha}$.
    When $\abs{\mathfrak{h}(w)}\ge1$, we use $\abs{1+\mathfrak{h}(w)}\ge\sqrt{1+\abs{\mathfrak{h}(w)}^2}$.
    Both bounds give $\abs{1+\mathfrak{h}(w)}-1\ge c_1\abs{\mathfrak{h}(w)}$, and subtracting $c_*m<(1-b)/4$ gives the first claim.
    For the second claim, solve $\dot w=(1+\alpha^{-1}w^{1/\alpha-1})^{-1}$ for a time $\varsigma$: the right-hand side has modulus at most one and argument of modulus at most $(1-1/\alpha)\pi/2$, so that the solution stays in its initial half-plane and exists for the whole time, during which $\mathfrak{h}(w)$ increases by $\varsigma$.
    Integrating gives the estimates, and $\mathfrak{h}$ is one-to-one on the half-plane, since its derivative has positive real part there.
\end{proof}

With this chart, the vacancies keep the polynomial of the reference product away from zero, uniformly in the size of the torus, and unit shifts of the variables change it by bounded factors.

\begin{lemma}\label{I:prs:onewire}
    For all sufficiently small fixed $\varpi$, the polynomial $\mathcal{Z}_0$ has no zero in $\mathbb{H}_0$.
    Moreover, there is a constant $M$, independent of the torus and of small $m$, such that, for every multiset $\mathbf{k}$ of variables,
    \begin{equation}\label{I:prs:start}
        \sup_{\mathbb{H}_0}\bars[\big]{\mathcal{T}_{\mathbf{k}}\mathcal{Z}_0/\mathcal{Z}_0}\le M^{\abs{\mathbf{k}}}.
    \end{equation}
\end{lemma}

\begin{proof}
    Dividing the boundary polynomial of a one-column factor with a variable by $1+v$, we see that its nonconstant coefficients, of $x$, $y$ and $xy$, are $(0,0,\hat b)+\hat{\mathbf{e}}$, where $\hat b\coloneqq b/(1+v)$ and $\hat{\mathbf{e}}\coloneqq v(\xi,\xi',\xi\xi')/(1+v)$.
    By Lemma~\ref{I:prs:chart},
    \[
        \dbars{\hat{\mathbf{e}}}_1\le\epsilon_\varpi(1-\abs{\hat b}),
        \qquad
        \bars[\big]{\hat b-\abs{\hat b}}\le C(1-\abs{\hat b}),
    \]
    where $\epsilon_\varpi\to0$ as $\varpi\to0$, and, for the second inequality, we use $\abs{1+v-\abs{1+v}}\le2\abs{v}$.
    All normalized factors thus lie in the open unit ball of Lemma~\ref{I:prs:cut}, which shows that $\mathcal{Z}_0\ne0$.

    For~\eqref{I:prs:start}, it suffices to bound the effect of increasing a single variable by one, and we remove the corresponding factor, exposing its indices.
    Let $\omega_J\coloneqq c_J/c_\emptyset$ be the normalized coefficients of Lemma~\ref{I:prs:cut}; we need a lower bound on $\operatorname{Re}\omega_J$ that does not depend on the number of remaining factors.
    When the coefficients of the remaining factors are the real arrays $(0,0,\abs{\hat b_i})$, the normalized coefficients lie in $[0,1]$.
    For points $z,z'$ of the unit disk, let $\mathrm{d}_{\mathbb{D}}(z,z')\coloneqq\abs{(z-z')/(1-\overline{z'}z)}$ be the pseudohyperbolic distance.
    Since $\abs{1-\abs{\hat b_i}\hat b_i}^2=\abs{\hat b_i-\abs{\hat b_i}}^2+(1-\abs{\hat b_i}^2)^2$, the bound on $\abs{\hat b_i-\abs{\hat b_i}}$ gives $\mathrm{d}_{\mathbb{D}}(\hat b_i,\abs{\hat b_i})\le k_1<1$, uniformly in $i$.
    Hence, an automorphism of the disk, followed by a rescaling of its argument, joins $\abs{\hat b_i}$, at the argument zero, to $\hat b_i$, at the argument $k_1$, simultaneously for all $i$, and a second disk, $(0,0,\hat b_i)+z\hat{\mathbf{e}}_i/(2\epsilon_\varpi)$, reaches the actual coefficients at the argument $2\epsilon_\varpi$.
    By Lemma~\ref{I:prs:cut}, the normalized coefficient is a holomorphic function bounded by one on both disks, so that the Schwarz--Pick lemma bounds its pseudohyperbolic distance from its initial real value by $k_2\coloneqq(k_1+1/4)/(1+k_1/4)<1$ when $2\epsilon_\varpi\le1/4$.
    A disk of pseudohyperbolic radius $k_2$ about a point of $[0,1)$ lies to the right of $-k_2$, and, if the normalized coefficient reaches modulus one, it is constant along both interpolations and equal to one; in either case, $\operatorname{Re}\omega_J\ge-k_2$.

    Restoring the removed factor multiplies $c_\emptyset$ by $(1+v)(1+\hat b\,\omega_{11}+E_1)$, where $\abs{E_1}\le\dbars{\hat{\mathbf{e}}}_1$ and $\omega_{11}$ is the normalized coefficient for both exposed indices.
    If $\abs{\hat b}\le1-\delta_1$, then $\abs{1+\hat b\,\omega_{11}}\ge\delta_1$, and otherwise $\abs{1-\hat b}\le(C+1)\delta_1$, so that $\operatorname{Re}(1+\hat b\,\omega_{11})\ge1-k_2-(C+1)\delta_1$.
    Choosing first $\delta_1$ and then $\varpi$ small enough, we obtain a positive lower bound on $\abs{1+\hat b\,\omega_{11}+E_1}$.
    Installing the rank-one matrix $R_{\xi\xi'}$ instead has modulus at most $(1+\varpi)^2\abs{c_\emptyset}$, so that, by affinity in $v$, increasing $v$ by one multiplies the polynomial by a ratio bounded by $1+C'/\abs{1+v}$, and the scalar factors $1+y$ obey the same bound.
    Since $\abs{1+v}\ge1-c_*m$ and Lemma~\ref{I:prs:chart} allows successive shifts inside $\mathbb{H}_0$, multiplying these bounds gives~\eqref{I:prs:start}.
\end{proof}

\subsection{Shifts on a scale of domains}\label{I:sec:nishida}

It remains to show that the shifts $e^{\mathfrak{L}}$ do not create zeros.
Each shift moves the variables by bounded amounts, and Lemma~\ref{I:prs:chart} converts this into a displacement of the variables $w$ that points into the half-plane; the following lemma bounds the resulting differences on a slightly smaller domain, with a loss inversely proportional to the width of the domain that is given up.

\begin{lemma}\label{I:prs:translate}
    For $\vartheta'>\vartheta\ge0$ and a bounded holomorphic function $g$ on $\mathbb{H}_\vartheta$, write $\dbars{g}_\vartheta\coloneqq\sup_{\mathbb{H}_\vartheta}\abs{g}$.
    If $\mathbf{k}$ is a nonempty multiset of variables with $j_0$ distinct elements and largest multiplicity $k_0$, then
    \begin{equation}\label{I:prs:difference}
        \sup_{\mathbb{H}_{\vartheta'}}\sum_\ell\bars[\big]{(\mathcal{T}_{\mathbf{k}+\ell}-1)g}\le\frac{(j_0^2+1)k_0}{2\kappa_\alpha(\vartheta'-\vartheta)m^\alpha}\dbars{g}_\vartheta,
    \end{equation}
    where the sum runs over the translates $\mathbf{k}+\ell$ of $\mathbf{k}$ by the lattice of periods.
\end{lemma}

\begin{proof}
    The translates of $\mathbf{k}$ can be colored with $j_0^2+1$ colors so that translates of the same color have disjoint sets of variables, since an overlap fixes one of at most $j_0^2$ differences of positions.
    Fix a point of $\mathbb{H}_{\vartheta'}$ and a variable shifted by some translate, and let $a\coloneqq\operatorname{Re}w-\vartheta m^\alpha\ge\delta_2\coloneqq(\vartheta'-\vartheta)m^\alpha$.
    By the formula for the pseudohyperbolic distance in a half-plane and Lemma~\ref{I:prs:chart}, the distance between the original and the shifted value of this variable is
    \[
        \frac{\abs{\Delta}}{\abs{2a+\Delta}}\le\frac{k_0}{k_0+2\kappa_\alpha\delta_2}\eqqcolon r_0,
    \]
    since $\abs{2a+\Delta}\ge\abs{\Delta}+2\kappa_\alpha a$.
    For a fixed color, we introduce a separate disk variable $z_i$ for each translate, and, in each of its variables, a map from the disk to the half-plane sending $0$ to the original value and $r_0$ to the shifted value.
    Inserting these maps into $g$ gives a function $F$ on the polydisk with $\dbars{F}_\infty\le\dbars{g}_\vartheta$.
    For $n\ge1$, the sum of the moduli of its pure coefficients $[z_i^n]F$ is at most $\dbars{F}_\infty$: choosing phases $\xi_i$ that align the numbers $\xi_i^n[z_i^n]F$, extracting the coefficient of degree $n$ along the diagonal $z_i=z\xi_i\omega_i$, and averaging over independent uniform $n$th roots of unity $\omega_i$ eliminates every mixed monomial of degree $n$, and the Cauchy bound in one variable gives the claim.
    Since $(\mathcal{T}_{\mathbf{k}+\ell}-1)g$ at the given point is $F$ at $z_i=r_0$, minus $F$ at zero, summing these bounds with the weights $r_0^n$ gives $r_0/(1-r_0)=k_0/(2\kappa_\alpha\delta_2)$ for each color, and hence~\eqref{I:prs:difference}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:prs:nonzero}]
    We deform the polynomial by $\mathcal{Z}_\lambda\coloneqq\exp(\lambda\mathfrak{L})\mathcal{Z}_0$ and, near $\lambda=0$, we consider the ratios $\mathfrak{q}_{\mathbf{k}}\coloneqq(\mathcal{T}_{\mathbf{k}}\mathcal{Z}_\lambda)/\mathcal{Z}_\lambda$.
    Since the shifts commute, differentiating the quotient gives
    \[
        \mathfrak{q}'_{\mathbf{k}}=\mathfrak{B}(\mathfrak{q},\mathfrak{q})_{\mathbf{k}},
        \qquad
        \mathfrak{B}(F,F')_{\mathbf{k}}\coloneqq\sum_{\mathbf{k}',\ell}c_{\mathbf{k}'}F_{\mathbf{k}'+\ell}\bigl(\mathcal{T}_{\mathbf{k}'+\ell}F'_{\mathbf{k}}-F'_{\mathbf{k}}\bigr).
    \]
    We equip families of functions with the norms $\dbars{F}_\vartheta\coloneqq\sup_{\mathbf{k}}M^{-\abs{\mathbf{k}}}\sup_{\mathbb{H}_\vartheta}\abs{F_{\mathbf{k}}}$.
    By~\eqref{I:prs:start}, the initial family has norm at most one, and, by~\eqref{I:prs:norm} and~\eqref{I:prs:difference},
    \[
        \dbars{\mathfrak{B}(F,F')}_{\vartheta'}\le\frac{C\varepsilon_{\mathfrak{L}}}{(\vartheta'-\vartheta)m^\alpha}\dbars{F}_\vartheta\dbars{F'}_\vartheta.
    \]
    We bound the power series $\mathfrak{q}=\sum_{l\ge0}\lambda^l\mathfrak{q}_l$ on these nested domains, following the method of Nishida~\cite{nishida1977note}.
    The recursion reads $l\mathfrak{q}_l=\sum_{i+j=l-1}\mathfrak{B}(\mathfrak{q}_i,\mathfrak{q}_j)$, and induction on $l$ gives, for $0<\vartheta\le\vartheta_*$,
    \[
        \dbars{\mathfrak{q}_l}_\vartheta\le(l+1)^{-2}\Bigl(\frac{C_1\varepsilon_{\mathfrak{L}}}{\vartheta m^\alpha}\Bigr)^l.
    \]
    For $l=1$, we use the initial bound at $\vartheta=0$, and, for $l\ge2$, we evaluate the lower coefficients at $\vartheta(1-1/l)$: the factor $l$ from the smaller domain cancels the factor $1/l$ of the recursion, $(1-1/l)^{1-l}\le e$, and $\sum_{i+j=l-1}(i+1)^{-2}(j+1)^{-2}\le C'/(l+1)^2$.
    These identities between coefficients apply to the analytic germ at each point of the domain.

    At the point corresponding to $v=0$, we take $\vartheta=\vartheta_*$.
    In~\eqref{I:prs:norm}, we first choose $t$ so small that $C_1C_M\eta_0(t)<\vartheta_*m^\alpha/2$, and then restrict $u$ so that $C_1\varepsilon_{\mathfrak{L}}<\vartheta_*m^\alpha$; the choice of $t$ depends only on the unperturbed model.
    The series then converges beyond $\lambda=1$.
    Near $\lambda=0$, the logarithmic derivative of $\mathcal{Z}_\lambda$ at $v=0$ is $\sum_{\mathbf{k},\ell}c_{\mathbf{k}}\mathfrak{q}_{\mathbf{k}+\ell}$ at $v=0$, and its extended series is holomorphic through $\lambda=1$.
    Its integral, exponentiated and multiplied by $\mathcal{Z}_0$ at $v=0$, agrees with $\mathcal{Z}_\lambda$ at $v=0$ near zero, hence throughout the disk of convergence, and in particular at $\lambda=1$, where it does not vanish.
    By~\eqref{I:prs:norm}, this proves the claim.
\end{proof}

\section{Identification of the Gibbs measures}\label{I:sec:identify}

In this final part of the proof, we deduce Theorem~\ref{I:th:phase} from the zero-free disk of Proposition~\ref{I:prs:nonzero}.
The argument follows Ruelle's characterization of Gibbs measures as tangent functionals of the pressure~\cite{ruelle1967variational}, applied to a periodic field as in Fr\"ohlich and Rodriguez~\cite[Section~3]{frohlich2012some}.
Since the perturbed partition functions do not vanish, their logarithms per site are analytic in the perturbation, and their derivative at zero is the same for all candidate Gibbs measures; on the other hand, an entropy inequality shows that this derivative equals the expectation of the observable in each candidate.
This identifies the law of the auxiliary configuration, and hence the Gibbs measure itself.

To treat uniqueness and extremality together, we consider one configuration or a pair of configurations.
For pairs, we use the \textbf{product specification}, under which, given the configurations of both copies outside a finite set, the two conditional fillings of the set are independent, each with the Gibbs weights of Section~\ref{I:sec:energy}; its Gibbs measures are laws of pairs $(\sigma,\sigma')$ whose two copies need not be independent.
We write $k\in\set{1,2}$ for the number of copies and call a translation-invariant Gibbs measure of the product specification vertical if both of its marginals are vertical.
The main result of this section is the following.

\begin{proposition}\label{I:id:identify}
    For all sufficiently small $t$, there is at most one translation-invariant vertical Gibbs measure, and all translation-invariant vertical Gibbs measures of the product specification coincide.
\end{proposition}

Proposition~\ref{I:id:identify} for $k=1$ gives uniqueness, and, for $k=2$, it gives extremality through a joining argument (Lemma~\ref{I:id:tail}).
Section~\ref{I:sec:reconstruction} shows that a Gibbs measure is determined by the law of its auxiliary configuration, Section~\ref{I:sec:lower-bound} bounds the perturbed partition functions from below in terms of each candidate Gibbs measure, and Section~\ref{I:sec:derivative} proves Proposition~\ref{I:id:identify}.
Finally, Section~\ref{I:sec:proof-main} proves extremality, classifies the periodic Gibbs measures, and completes the proof of Theorem~\ref{I:th:phase}.

\subsection{Reconstruction from the auxiliary configuration}\label{I:sec:reconstruction}

We first show that a candidate Gibbs measure is determined by the law of its auxiliary configuration, so that it suffices to identify this law.
Let $\P$ be a translation-invariant vertical Gibbs measure, for one copy or for the product specification, and write $\psi$ for the pressure~\eqref{I:pre:pressure}.
The constants of Proposition~\ref{I:pre:sea} are uniform over the ergodic components of each marginal of $\P$, so that, by integration, the circuits of Corollary~\ref{I:pre:circuits} exist with the same bounds under $\P$.
Proposition~\ref{I:ph:code} describes a random substitution, which turns a configuration into an auxiliary configuration.
Moving inward from the exterior, we traverse the regions surrounded by vertical good cells and stop at every horizontal interior, in the sense of Section~\ref{I:sec:contour-repr}.
We keep the configuration outside the horizontal interiors, the positions of these interiors and their boundary patterns, and we replace the configuration inside each horizontal interior, independently, by a sample of the auxiliary configuration of the interior with vertical boundary condition and free boundary pattern, normalized as in~\eqref{I:ph:cap}.

In a square $D$, we write $\Sigma_D$ for this substitution, $\P_D^{\mathrm{ver}}$ for the Gibbs measure of $D$ with vertical boundary condition and free boundary pattern, and $\P_D^{\mathrm{aux}}$ for the law of the auxiliary configuration of $D$, whose weights are the terms of the auxiliary partition function.
Then, $\P_D^{\mathrm{ver}}\Sigma_D=\P_D^{\mathrm{aux}}$ by Proposition~\ref{I:ph:code}, also for pairs of configurations, and all weights involved are those of the unperturbed model; the factor $e^{uf}$ acts on the auxiliary configuration.
The following lemma extends the substitution to the infinite volume and shows that it loses no information on the Gibbs measure.

\begin{lemma}\label{I:id:inverse}
    The substitution defines a kernel $\Sigma$ on the configurations of the support of $\P$, and there is a kernel $\mathcal{J}$, which does not depend on $\P$, such that $(\P\Sigma)\mathcal{J}=\P$.
\end{lemma}

\begin{proof}
    By Corollary~\ref{I:pre:circuits}, every fixed finite set is almost surely surrounded, arbitrarily far away, by circuits of vertical good cells connected to the infinite cluster of such cells.
    We use cells enlarged by more than the range of the tests of compatibility of Lemma~\ref{I:ph:records}, so that each circuit has a vertical neighborhood too wide for the support of any contour to cross.
    A horizontal interior cannot contain such a circuit, since the connection of the circuit to infinity would have to cross a horizontal cell.
    Hence, whether an interior component near a fixed vertex is a horizontal interior is decided inside a finite circuit, the horizontal interiors are finite and pairwise disjoint, and we can draw their fillings independently; for pairs, we do so in each copy.

    By Proposition~\ref{I:ph:code}, the contours and low-energy defects outside the horizontal interiors, which the auxiliary configuration records, identify these interiors after the substitution.
    We let $\mathcal{J}$ keep the configuration outside them and install, independently in each of them, a sample of the Gibbs measure with horizontal boundary condition and the recorded boundary pattern.
    To check that $(\P\Sigma)\mathcal{J}=\P$, prescribe finitely many horizontal interiors, their boundary patterns, and the horizontal orientation of their boundary layers.
    Given the configuration outside, these conditions preserve the enclosing supports, the tests of the cells at their boundaries, and the positions of the first horizontal interiors along each nested sequence, by Lemma~\ref{I:ph:records}.
    Applying the Dobrushin--Lanford--Ruelle equations to the union of the interiors and conditioning on the orientations of their boundary layers, we see that the conditional law of the configuration inside is the product of the Gibbs measures with horizontal boundary condition and the prescribed boundary patterns, the partners of the vertices of the boundary layers being drawn together with the rest.
    For pairs, we apply the product specification to a common finite box and condition further on the coordinates of each copy that are not used.
    Summing over the countably many choices of the recorded data, and over cylinder events in the other interiors, gives the same product conditionally on all recorded data, so that resampling these conditional laws recovers $\P$.
\end{proof}

\subsection{Lower bound by boundary repair}\label{I:sec:lower-bound}

We now bound the perturbed auxiliary partition function of a square from below in terms of the law $\pi_\P\coloneqq\P\Sigma$ of the auxiliary configuration under a candidate Gibbs measure $\P$.
Fix a square $D$ of side $d$, aligned with the cells, so that $\abs{D}=d^2$ and $b(D)$ is the number of edges leaving $D$.
We repair a configuration into one with vertical boundary condition by tiling every cell of the boundary layer of $D$ by vertical dimers inside the cell, removing the dimers that touch the boundary layer, leaving their released partners inside $D$ vacant, and setting the boundary pattern to zero, while keeping the rest of the configuration in $D$.
We write $\P_D^{\mathrm{rep}}$ for the law of the repaired configuration under $\P$, the repair being applied to each copy separately.

\begin{lemma}\label{I:id:repair}
    The relative entropy of the repaired law after the substitution satisfies
    \[
        D_{\mathrm{KL}}\bigl(\P_D^{\mathrm{rep}}\Sigma_D\,\big\Vert\,\P_D^{\mathrm{aux}}\bigr)\le C_\beta\,b(D).
    \]
\end{lemma}

\begin{proof}
    Fix an admissible configuration $\omega$ outside $D$, and recall the boundary comparison in the proof of Lemma~\ref{I:ph:lower}.
    Any configuration of $D$ with vertical boundary condition can be turned into a configuration compatible with $\omega$ by clearing its boundary layer, removing the dimers that touch it, installing the edges into $D$ that $\omega$ prescribes, and leaving every released partner and every other vertex of the boundary layer vacant.
    This changes only $O(b(D))$ digits and terms of the energy~\eqref{I:pre:E}, at most $e^{Cb(D)}$ inputs lead to a given output, and the factor $2^{-k/2}$ in~\eqref{I:ph:cap} contributes $O(b(D))$ to the logarithm.
    Summing over the inputs gives $Z_D^\omega\ge e^{-C_\beta b(D)}Z_{\mathrm{ver}}(D)$ for the partition function of $D$ with the exterior $\omega$, computed with the same convention for the bulk energy.
    In the opposite direction, the repair that defines $\P_D^{\mathrm{rep}}$ also changes only $O(b(D))$ digits, with the same bound on multiplicities, so that, dividing the two weights by their respective partition functions, we obtain that the repaired conditional law is pointwise at most $e^{C'_\beta b(D)}$ times $\P_D^{\mathrm{ver}}$.
    For pairs, we multiply the bounds conditionally on the two exteriors.
    Averaging over the exteriors and applying the positive kernel $\Sigma_D$, for which $\P_D^{\mathrm{ver}}\Sigma_D=\P_D^{\mathrm{aux}}$, the same bound holds for the laws of the auxiliary configurations, and the expectation of the logarithm of this density ratio gives the claim.
\end{proof}

Next, let $\cL$ be a lattice of periods common to the cells, to the reference product of Section~\ref{I:sec:remainder} and to the observable $f$, and let $\varrho$ be its density, that is, the number of its points per vertex.
For a local real function $f$ of the auxiliary configuration, let $f_D$ be the sum of its translates by the points of $\cL$ whose supports lie inside $D$ and outside the boundary layer.
The law $\pi_\P$ is invariant under the translations by $\cL$, and the repair does not change the averages of $f$ in the bulk.

\begin{lemma}\label{I:id:means}
    Along squares $D$ aligned with the cells whose sides $d$ are multiples of the period,
    \[
        \frac{1}{\abs{D}}\,\bigl(\P_D^{\mathrm{rep}}\Sigma_D\bigr)(f_D)\longrightarrow\varrho\,\pi_\P(f).
    \]
\end{lemma}

\begin{proof}
    Fix $R_1$ and a translate of the support of $f$ at distance greater than $R_1$, plus the range of the tests of compatibility, from the boundary layer.
    By Corollary~\ref{I:pre:circuits}, with probability tending to one as $R_1\to\infty$, uniformly over the translates, the $R_1$-neighborhood of this translate contains a thick circuit of vertical good cells surrounding it and connected to the infinite cluster of the original configuration; for a joint observable, we require this in both copies.
    The original and the repaired configurations agree on and inside such a circuit, and no support of a contour crosses it.
    To decide which interior components inside the circuit are horizontal interiors, we must also rule out an enclosing horizontal interior created by the repair.
    To this end, we extend the repaired square by vertical cells; since the repair creates no horizontally covered vertex, an original vertical path from the circuit to infinity avoids every cell of the boundary of any horizontal interior of the repaired configuration, and hence does not cross it, so that no such interior encloses the circuit.
    The two substitutions therefore see the same recorded data inside the circuit and can use the same random fillings there, so that the values of the observable differ by at most $2\dbars{f}_\infty$ only on the exceptional event.
    For fixed $R_1$, the fraction of translates too close to the boundary tends to zero as $d\to\infty$, and we then let $R_1\to\infty$.
\end{proof}

Let $Z_D^{\mathrm{aux}}(u)$ be the auxiliary partition function of $D$ with the multiplier $e^{uf_D}$, for real $u$.
The following lower bound is the finite-volume form of the tangent inequality for the pressure.

\begin{lemma}\label{I:id:cap}
    For every real $u$,
    \[
        k\psi+u\varrho\,\pi_\P(f)\le\liminf_{d\to\infty}\frac{1}{d^2}\log Z_D^{\mathrm{aux}}(u).
    \]
\end{lemma}

\begin{proof}
    At $u=0$, the auxiliary partition function is $Z_{\mathrm{ver}}(D)^k$, by Proposition~\ref{I:ph:code}, and Lemmas~\ref{I:ph:lower} and~\ref{I:ph:upper}, together with the sum over boundary patterns in~\eqref{I:ph:cap}, give $d^{-2}\log Z_D^{\mathrm{aux}}(0)\to k\psi$.
    For general $u$, we have $Z_D^{\mathrm{aux}}(u)=Z_D^{\mathrm{aux}}(0)\,\P_D^{\mathrm{aux}}(e^{uf_D})$, and the entropy inequality $\log\P_D^{\mathrm{aux}}(e^g)\ge Q(g)-D_{\mathrm{KL}}(Q\Vert\P_D^{\mathrm{aux}})$, which follows from Jensen's inequality applied under $Q$ to the density ratio, with $Q=\P_D^{\mathrm{rep}}\Sigma_D$ and $g=uf_D$, gives the claim after division by $d^2$, by Lemmas~\ref{I:id:repair} and~\ref{I:id:means}.
\end{proof}

\subsection{Identification by a derivative}\label{I:sec:derivative}

We now compare the lower bound of Lemma~\ref{I:id:cap} with the analytic pressure provided by Proposition~\ref{I:prs:nonzero}.
Let $\Lambda_N$ be square tori whose sides $N$ are factorial multiples of the period of $\cL$, and impose a cutoff $j_N$ on the number of cells of the hull of each contour, with $j_N\to\infty$ and $j_N=o(N)$, so that every allowed hull lies in a planar chart of the torus.
Let $Z_N(u)$ be the corresponding perturbed auxiliary partition function on $\Lambda_N$, with all translates of $f$ by $\cL$ included.
To compare $Z_N(u)$ with the partition functions of squares, we embed independent squares into the torus.

\begin{lemma}\label{I:id:sew}
    For every fixed bounded real $u$, there is a width $B$, independent of $d$, such that
    \[
        \liminf_{N\to\infty}\frac{1}{\abs{\Lambda_N}}\log Z_N(u)\ge\frac{\log Z_D^{\mathrm{aux}}(u)-C_{\beta,f,u,B}(d+1)}{(d+B)^2}.
    \]
\end{lemma}

\begin{proof}
    We place a copy of the square $D$ in every square of side $d+B$ of a tiling of the torus, where $B$ is even and divisible by the period.
    In the new columns between the squares, we use vertical dimers with a fixed choice of the tiling of each column.
    In an old column, between two successive squares, the crossings entering and leaving the intermediate strip are prescribed, and each vertically covered vertex turns an incoming crossing indicator into the opposite one.
    A strip covered vertically therefore realizes one of the two possible final indicators, and, for the other one, we insert a single vacancy, whose incoming and outgoing indicators both vanish, which changes the parity; of any two consecutive rows, one has incoming indicator zero and can receive the vacancy.

    To keep every inserted vacancy an isolated vacancy, and hence a low-energy defect, we choose an even integer $N_1$ exceeding twice the width of the tests of compatibility of a vacancy, assign to each residue of the columns modulo $N_1$ a distinct band of two rows in the horizontal strip, and separate these bands from each other and from the squares by more than twice that width; we choose $B$ large enough for these bands, and $N$ divisible by $N_1$, so that the spacing persists across the seam of the torus.
    The inserted vacancies and the regions their tests inspect are then separated from each other and from the contours and defects of the squares, and the restriction to the old squares recovers their configurations, so that the construction is injective.
    For pairs, we apply it in each copy.

    The new strips contain $O_B(d+1)$ vertices per square, so that the logarithm of the weight changes by at most $C_{\beta,B}(d+1)$ per square, including the factors of the boundary patterns in~\eqref{I:ph:cap}, and the number of additional translates of $f$ that meet a strip or a boundary layer is $O_{f,B}(d+1)$.
    For fixed $d$, eventually $d+B$ divides $N$, and all hulls in the squares have at most $j_N$ cells, so that summing over the independent choices in the squares proves the inequality.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{I:id:identify}]
    By Proposition~\ref{I:prs:nonzero}, we may take the holomorphic logarithm $F_N(u)\coloneqq\abs{\Lambda_N}^{-1}\log Z_N(u)$ on the disk $\abs{u}<u_0$, real at $u=0$.
    Corollary~\ref{I:ph:torus} gives $\limsup_NF_N(0)\le k\psi$, a configuration covered by vertical dimers bounds $F_N(0)$ from below, and the positivity of the unperturbed weights gives $\operatorname{Re}(F_N(u)-F_N(0))\le\abs{u}\dbars{f}_\infty$.
    By the Borel--Carath\'eodory inequality and Montel's theorem, a subsequence of $(F_N)$ converges on a smaller disk to a holomorphic function $F$.

    For each fixed $d$, the sides of these tori are eventually divisible by $d+B$, so that Lemma~\ref{I:id:sew} applies along the subsequence.
    Letting $d\to\infty$ and using Lemma~\ref{I:id:cap}, we obtain
    \[
        F(u)\ge k\psi+u\varrho\,\pi_\P(f)
        \quad\text{for all small real }u,
    \]
    with equality at $u=0$ by the upper bound on $F_N(0)$.
    Since $F$ is differentiable at zero, dividing by $u$ of either sign gives $\varrho\,\pi_\P(f)=F'(0)$.
    The subsequence depends only on the partition functions $Z_N$, and not on $\P$, so that $\pi_\P(f)$ is the same for every candidate Gibbs measure $\P$.
    Taking $f$ to range over the indicators of cylinder events of the auxiliary configuration, we conclude that $\pi_\P$ does not depend on $\P$, and hence, by Lemma~\ref{I:id:inverse}, neither does $\P=\pi_\P\mathcal{J}$.
\end{proof}

\subsection{Extremality and periodic Gibbs measures}\label{I:sec:proof-main}

It remains to deduce extremality and the classification of periodic Gibbs measures.
By Corollary~\ref{I:pre:circuits} and Proposition~\ref{I:id:identify}, there is exactly one translation-invariant vertical Gibbs measure, which we denote by $\P_{\mathrm{ver}}$, and we set $\P_{\mathrm{hor}}\coloneqq\varphi\P_{\mathrm{ver}}$, which is, by symmetry, the unique translation-invariant horizontal Gibbs measure.

\begin{lemma}\label{I:id:tail}
    The Gibbs measures $\P_{\mathrm{ver}}$ and $\P_{\mathrm{hor}}$ are extremal among all Gibbs measures.
\end{lemma}

\begin{proof}
    Disintegrate $\P_{\mathrm{ver}}=\int\P_\omega\,\kappa_{\mathrm{tail}}(\rmd\omega)$ over its tail $\sigma$-algebra, so that almost every $\P_\omega$ is an extremal Gibbs measure~\cite[Chapter~7]{georgii2011gibbs}.
    We compare two laws of pairs of configurations: the independent coupling $\P_{\mathrm{ver}}\otimes\P_{\mathrm{ver}}$, and the relatively independent joining over the tail~\cite{delarue2006introduction}, $\int\P_\omega\otimes\P_\omega\,\kappa_{\mathrm{tail}}(\rmd\omega)$, which first samples a tail component and then two independent configurations from it.
    Both are Gibbs measures of the product specification, both have the marginals $\P_{\mathrm{ver}}$, and both are translation invariant, the second because translations map the tail decomposition to itself.
    By Proposition~\ref{I:id:identify}, they coincide.
    Testing them with $g\otimes g$ for a real cylinder function $g$ shows that the variance of $\P_\omega(g)$ under $\kappa_{\mathrm{tail}}$ vanishes, and, since there are countably many cylinder events, $\P_\omega=\P_{\mathrm{ver}}$ for almost every $\omega$.
    Thus, $\P_{\mathrm{ver}}$ is extremal, and so is $\P_{\mathrm{hor}}=\varphi\P_{\mathrm{ver}}$.
\end{proof}

\begin{lemma}\label{I:id:orbit}
    Every periodic Gibbs measure is a convex combination of $\P_{\mathrm{ver}}$ and $\P_{\mathrm{hor}}$.
\end{lemma}

\begin{proof}
    We use the argument of~\cite[Proposition~5.1]{he2025extended}.
    Let $\P$ be invariant under a full-rank sublattice of $\Z^2$.
    The average of $\P$ over its finite orbit under the translations of $\Z^2$ is a translation-invariant Gibbs measure, and its ergodic components are translation-invariant ergodic Gibbs measures~\cite[Chapter~14]{georgii2011gibbs}.
    By Proposition~\ref{I:pre:sea}, each of them is vertical or horizontal, and, by Proposition~\ref{I:id:identify}, it is $\P_{\mathrm{ver}}$ or $\P_{\mathrm{hor}}$.
    Both are extremal by Lemma~\ref{I:id:tail}, so that the uniqueness of the extremal decomposition of Gibbs measures~\cite[Chapter~7]{georgii2011gibbs} puts the extremal decomposition of every positive summand of the orbit average, and in particular of $\P$, on these two measures.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:th:phase}]
    By Corollary~\ref{I:pre:circuits}, there are translation-invariant Gibbs measures of both orientations, and, by Proposition~\ref{I:id:identify} and the symmetry $\varphi$, there is exactly one of each, $\P_{\mathrm{ver}}$ and $\P_{\mathrm{hor}}=\varphi\P_{\mathrm{ver}}$, which gives Item~\ref{I:itm:main - invariance}.
    Item~\ref{I:itm:main - density} is Corollary~\ref{I:pre:circuits}\ref{I:itm:circuits - density}, since $t^c=e^{-c\beta a}$.
    By Lemma~\ref{I:id:tail}, both measures are extremal, and, by Lemma~\ref{I:id:orbit}, every periodic Gibbs measure is a convex combination of them, with a unique coefficient $\theta$, since the two measures give different probabilities to the event that a given vertex is covered by a vertical dimer; this gives Item~\ref{I:itm:main - classification}.
    In particular, an extremal periodic Gibbs measure is one of the two, so that they are the only extremal and periodic Gibbs measures.
\end{proof}

\section{Dependence on the chemical potential}\label{I:sec:scales}

We conclude with two remarks on the role of the chemical potential.
The first explains how the argument changes as $\mu$ increases, and the second shows that the assumption that $\mu$ is finite cannot be dropped.

\subsection{Growth of the list of shapes}\label{I:sec:scales-list}

The first remark concerns the size of the list $\mathcal{S}$ of shapes that the transfer matrix must keep exactly.
In units of $a$, an isolated horizontal dimer has energy $3$ and an isolated vacancy has energy $E_{\mathrm{vac}}$, so that the ratio of their weights is
\[
    t^{3-E_{\mathrm{vac}}}=\exp\Bigl(\frac{\beta}{2}(\mu-3a)\Bigr).
\]
When $\mu<3a$, this ratio is small, and the proof in~\cite{he2025extended} uses vertical stretches that are long enough to contain vacancies but on which horizontal dimers are rare.
At $\mu=3a$, a vacancy and an isolated horizontal dimer contribute at the same order, and Lemma~\ref{I:reg:rules} shows that they act on crossing patterns in two different ways, both of which the transfer matrix of Section~\ref{I:sec:memory} keeps.

As $\mu$ increases beyond $3a$, the list $\mathcal{S}$ of shapes kept in the transfer matrix grows.
A shape of energy $k$ enters the list when $E_{\mathrm{vac}}=k$, that is, when $\mu=(2k-3)a$.
For instance, two horizontal dimers stacked into a $2\times2$ square have energy $4$ and enter at $\mu=5a$, while two horizontal dimers covering a row of four vertices have energy $5$ and enter at $\mu=7a$.
At each of these values, the new shape has exactly the weight of an isolated vacancy, and it belongs to the list.
Between these values, as well as at them, the argument is the same; only the finite list $\mathcal{S}$ and the constants, which are all chosen after $\mu/a$ is fixed, change.

\subsection{Close-packed limit}\label{I:sec:scales-close}

Forbidding vacancies changes the Gibbs specification, and the uniqueness of the vertical phase then fails.
To see this, color the vertices of $\Z^2$ black and white in a checkerboard fashion, and match every black vertex to the white vertex immediately above it.
This is a brick-wall matching in which all dimers are vertical~\cite[Section~4.1]{kenyon2006dimers}, and it is frozen: no other perfect matching coincides with it outside a finite region.
Indeed, two such perfect matchings would differ on a finite cycle whose edges alternate between them.
If we traverse the cycle so that every edge of the brick-wall matching goes from a black vertex to a white one, then each of these steps goes up, and the step that follows it cannot go down, since the edge below a white vertex belongs to the brick-wall matching.
The cycle would then have a positive total vertical displacement, which is absurd.
Thus, given the exterior, every finite region admits only its original filling, so that the point mass at the brick-wall matching is a periodic Gibbs measure of the model without vacancies, and matching every black vertex to the white vertex below it gives another one, again with all dimers vertical.
At finite $\mu$, in contrast, an isolated vacancy has the positive weight $t^{E_{\mathrm{vac}}}$, so that deleting a dimer is an allowed local change, and Theorem~\ref{I:th:phase} applies.

\begin{partappendices}

\section{Parameters and notation}\label{I:appx:notation}

For reference, Table~\ref{I:tab:parameters} lists the parameters of the proof in the order in which they are chosen, and Table~\ref{I:tab:notation} lists the main notation, with pointers to the places where it is defined.
All parameters are chosen before the limit $t\to0$, that is, $\beta\to\infty$, and the radius $u_0$ of the zero-free disk is chosen last, for each observable.

\begin{table}[t]
    \centering
    \small
    \renewcommand{\arraystretch}{1.15}
    \begin{tabular}{@{}lp{0.44\textwidth}l@{}}
        \toprule
        Symbol & Meaning & Defined in \\
        \midrule
        $E_{\mathrm{vac}}\ge3$ & energy of an isolated vacancy in units of $a$, fixed by $\mu/a$ & \eqref{I:pre:activities} \\
        $L$, $r$ & side of the cells, even and larger than $2(E_{\mathrm{vac}}+3)+6$; range at which bad cells are joined, $r\ge3$ & Section~\ref{I:sec:contour-def} \\
        $\mathcal{S}$, $k_+$, $\kappa$ & shapes of energy at most $E_{\mathrm{vac}}$; $k_+=\floor{E_{\mathrm{vac}}}+1$ and $\kappa=(k_+-E_{\mathrm{vac}})/2$ & Lemma~\ref{I:ph:gap}, Section~\ref{I:sec:contour-weights} \\
        $A_*$, $E_{\max}$ & accuracy $E_{\mathrm{vac}}+2$ of the comparison; energy cutoff $E_{\max}>A_*+4$ & Section~\ref{I:sec:reference} \\
        $q_x$ & degree in $x$, with $q_x>E_{\max}+A_*+1$ & Section~\ref{I:sec:reference} \\
        $W$ & largest width of the local factors of $\cB$ & Proposition~\ref{I:syn:approx} \\
        $\epsilon$ & rational slab exponent, small depending on $W$ & Corollary~\ref{I:syn:stable} \\
        $q_s$, $N_0$ & order in $s$, with $\epsilon(q_s+1)>A_*$; period of $\cB$ & Proposition~\ref{I:syn:approx} \\
        $j$, $\zeta$ & degree of the Taylor polynomial $G^{[j]}$, large; auxiliary exponent & Lemmas~\ref{I:rem:neutral-bound} and~\ref{I:rem:bare} \\
        $\alpha$ & exponent of the size $o(m^\alpha)$ of the corrections & \eqref{I:rem:alpha} \\
        $\varpi$, $M$ & parameter of the one-column factors, small; constant of~\eqref{I:prs:start} & Lemma~\ref{I:prs:onewire} \\
        $t=e^{-\beta a}$ & small enough for all preceding choices & Proposition~\ref{I:prs:nonzero} \\
        $u_0$ & radius of the zero-free disk, depending on $\beta$ and $f$ & Proposition~\ref{I:prs:nonzero} \\
        \bottomrule
    \end{tabular}
    \caption{The parameters of the proof, in the order in which they are chosen.
    The slab scale is then fixed by $h\asymp t^{-3+\epsilon}$, which gives $s=ht^3\asymp t^\epsilon$ and $m=ht^{E_{\mathrm{vac}}}\asymp t^\chi$, with $\chi=E_{\mathrm{vac}}-3+\epsilon$.}
    \label{I:tab:parameters}
\end{table}

\begin{table}[t]
    \centering
    \small
    \renewcommand{\arraystretch}{1.15}
    \begin{tabular}{@{}lp{0.44\textwidth}l@{}}
        \toprule
        Symbol & Meaning & Defined in \\
        \midrule
        $E(\sigma)$, $w(\sigma)$ & energy in units of $a$ and weight $t^{E(\sigma)}$ & \eqref{I:pre:E} \\
        $\mathrm{Hor}$, $\mathrm{Ver}$, $\mathrm{Vac}$, $\mathrm{BL}$ & vertices covered horizontally or vertically, vacancies, broken links & Section~\ref{I:sec:energy} \\
        $\psi$ & pressure & \eqref{I:pre:pressure} \\
        $\cO$, $\Ori{\P}$, $\Psi_o$ & orientations, orientation of a Gibbs measure, good cells & Section~\ref{I:sec:orientation} \\
        $h$, $s$, $m$ & half-height of a slab, strengths of hopping and of vacancies & \eqref{I:pre:slab} \\
        $\xi$, $\mathcal{N}$, $\cC$ & crossing pattern, number of particles, complement & Section~\ref{I:sec:crossing} \\
        $X_i$, $Y_i$, $Z_i$, $A_i$ & Pauli matrices and hopping between adjacent columns & \eqref{I:reg:hop}, Lemma~\ref{I:marg:positive} \\
        $p$, $d_p$, $e_p$, $x_p$ & placement of a shape, its reading window, energy and variable & Section~\ref{I:sec:memory-matrix} \\
        $T$, $\iota_0$, $\Pi_0$ & transfer matrix with memory, embedding, projection onto empty memories & Section~\ref{I:sec:memory-matrix} \\
        $\Pi$, $\iota$, $\rho$, $G$ & spectral projection, intertwiners, effective generator & Proposition~\ref{I:reg:effective} \\
        $K$, $S$, $\Gamma$ & cluster of bad cells, its support, contour & Sections~\ref{I:sec:contour-def} and~\ref{I:sec:contour-repr} \\
        $E_\Gamma$, $a_\Gamma$ & energy and weight of a contour & \eqref{I:ph:ratio} \\
        $Z_o(D)$, $Z_{o,\tau}(D)$ & partition functions with $o$-boundary condition & \eqref{I:ph:cap} \\
        $Z^{\mathrm{aux}}(D)$ & auxiliary partition function & Proposition~\ref{I:ph:code} \\
        $F_M$, $Q_M$, $U_W$ & polynomials of a matrix $M$, change of basis & Section~\ref{I:sec:boundary-polynomials} \\
        $\cE(s,x)$, $\cB$ & evolution over a slab and its factorization & \eqref{I:syn:target}, Proposition~\ref{I:syn:approx} \\
        $\mathcal{D}_m$ & factor of the vacancies in the reference product & \eqref{I:rem:D} \\
        $\cF(g)$, $\dbars{g}_\gamma$ & gas of polymers and its norm & \eqref{I:rem:gas}, \eqref{I:rem:norm} \\
        $\mathcal{Z}_0$, $\mathfrak{L}$ & polynomial of the reference product, sum of shifts & Proposition~\ref{I:rem:shifts} \\
        $u$, $f$, $Z(u)$ & perturbation parameter, observable, perturbed partition function & Section~\ref{I:sec:pressure} \\
        $\cL$, $\varrho$, $\pi_\P$ & lattice of periods, its density, law of the auxiliary configuration & Section~\ref{I:sec:lower-bound} \\
        \bottomrule
    \end{tabular}
    \caption{Main notation, with the places where it is defined.}
    \label{I:tab:notation}
\end{table}

\end{partappendices}

\clearpage
\part{Models~II and~V for \texorpdfstring{$\mu\ge(4d-6)a$}{mu >= (4d-6)a}}
\label{part:II-V}

\begin{abstract}
    We study Models~II and~V of Heilmann and Lieb (1979), monomer-dimer models with lateral attraction on $\Z^2$ and $\Z^3$, together with their analogues on $\Z^d$ for every $d\ge2$.
    In these models, dimers at chemical potential $\mu$ interact through a hard-core repulsion and an attraction of strength $a>0$ between parallel dimers lying side by side.
    In previous work, we proved that these models exhibit nematic order at low temperature when $-2(d-1)a<\mu<(4d-6)a$, a regime in which vacancies are more frequent than dimers transverse to the dominant orientation.
    Here, we prove the same throughout the complementary dense regime $\mu\ge(4d-6)a$: at sufficiently low temperature, there are exactly $d$ extremal periodic Gibbs measures, each of which is invariant under all translations and has a dominant dimer orientation.
    In this regime, the columns of dominant dimers, which slide freely at zero temperature, are coupled by transverse dimers many times before a vacancy decorrelates them.
    We encode this coupling in a transfer matrix acting on one bit per column, whose leading term exchanges unequal bits on neighboring columns, and we show that such exchange matrices, together with their small local corrections, have stable symbols.
    A Lie-algebraic argument then approximates the transfer across long slabs, to any prescribed order, by products of local stable matrices with positive durations.
    Finally, the vacancies provide a zero-free disk for periodic perturbations of the partition function, which yields the uniqueness and extremality of each phase.
\end{abstract}

\section{Introduction}
\label{II-V:in:intro}

This part concerns Models~II and~V of Heilmann and Lieb~\cite{heilmann1979lattice}, in which the particles are dimers on $\Z^2$ and $\Z^3$, respectively, and two dimers attract each other when they are parallel and lie side by side.
In previous work~\cite{he2026nematic}, we showed that the analogous models on $\Z^d$, $d\ge2$, are nematic at low temperature in the regime $-2(d-1)a<\mu<(4d-6)a$, where $\mu$ is the chemical potential of the dimers and $a>0$ is the strength of the attraction.
In other words, the orientational order proved by Heilmann and Lieb is not accompanied by any positional order in this regime.

The two bounds on $\mu$ play very different roles.
The lower bound ensures that vacancies are penalized at low temperature, which drives the system toward densely packed configurations.
The upper bound, on the other hand, was imposed by our method: it guarantees that, in a phase where most dimers share one orientation, vacancies are more frequent than dimers of other orientations, so that the lines of dominant dimers decorrelate before the rarer dimers of other orientations can couple them.
In this part, we remove the upper bound and thereby establish nematic order at low temperature for every $\mu>-2(d-1)a$.
The main difficulty is that, once $\mu\ge(4d-6)a$, dimers of other orientations couple the lines of dominant dimers many times before a vacancy appears, so that this coupling can no longer be treated as a perturbation.

\subsection{Model and main result}
\label{II-V:in:model}

We work on $\Z^d$ for a fixed dimension $d\ge2$, and denote by $\vec{e}_1,\dots,\vec{e}_d$ the standard basis vectors of $\R^d$.
A \textbf{bond} is a pair of sites of $\Z^d$ at distance one, and a \textbf{dimer} is a bond viewed as a particle that covers its two endpoints; its \textbf{orientation} is the index $i\in\set{1,\dots,d}$ such that the dimer is parallel to $\vec{e}_i$.
A \textbf{configuration} is a set $\sigma$ of pairwise disjoint dimers, that is, a matching of $\Z^d$, and we denote by $\Omega$ the set of all configurations.
The sites not covered by any dimer of a configuration are its \textbf{vacancies} (or \textbf{monomers}).

Next, we describe the attraction, which is most conveniently expressed in terms of bonds rather than pairs of dimers.
We say that a bond $e$ is a \textbf{link} of a configuration $\sigma$ if its two endpoints are covered by dimers of $\sigma$ that are parallel to each other and perpendicular to $e$.
Thus, two parallel dimers joined by a bond perpendicular to both share two links if they are aligned, and one link if they are shifted relative to each other by one lattice spacing; see Figure~\ref{II-V:in:fig excitations}\subref{II-V:in:fig links}.
Let $\beta>0$ be the inverse temperature, $\mu\in\R$ be the chemical potential, and $a>0$ be the strength of the attraction.
The formal Hamiltonian of the \textbf{monomer-dimer model with lateral attraction} is
\begin{equation}
    \label{II-V:in:hamiltonian}
    H(\sigma)=-\mu\abs{\sigma}-a\sum_e\indicator{e\text{ is a link of }\sigma},
\end{equation}
where $\abs{\sigma}$ denotes the number of dimers in $\sigma$ and the sum runs over all bonds $e$.
In the notation of Heilmann and Lieb~\cite{heilmann1979lattice}, this is Model~II when $d=2$ and Model~V when $d=3$.
The formal Hamiltonian~\eqref{II-V:in:hamiltonian} is adapted to finite volumes in the usual way and gives rise to finite-volume Gibbs measures, as well as infinite-volume ones via the Dobrushin--Lanford--Ruelle formalism~\cite{georgii2011gibbs,friedli2017statistical}.
We say that a Gibbs measure is \textbf{translation-invariant} if it is invariant under all translations of $\Z^d$, \textbf{periodic} if it is invariant under the translations by a full-rank sublattice of $\Z^d$, and \textbf{extremal} if it is not a nontrivial convex combination of two Gibbs measures.

To see which configurations the Hamiltonian favors, consider a configuration in which every site is covered by a dimer of orientation $i$.
Every bond perpendicular to $\vec{e}_i$ is then a link, however the dimers in neighboring lines parallel to $\vec{e}_i$ are positioned relative to each other.
Consequently, all such configurations have the same energy, even though each line parallel to $\vec{e}_i$ can be covered in two ways independently of the others; moreover, when $\mu>-2(d-1)a$, these configurations minimize the energy, as the identity~\eqref{II-V:ph:energy} below shows.
Starting from such a configuration, it costs energy to introduce a vacancy or a dimer of another orientation.
Measured in units of $a$, the cost of an isolated vacancy is $p$, and that of an isolated dimer of another orientation is $q$ (see Lemma~\ref{II-V:ph:gap}), where
\begin{equation}
    \label{II-V:in:exponents}
    p\coloneqq\frac{\mu}{2a}+2(d-1)
    \qquad\text{and}\qquad
    q\coloneqq4d-5.
\end{equation}
The regime $-2(d-1)a<\mu<(4d-6)a$ treated in~\cite{he2026nematic} corresponds to $d-1<p<q$, in which vacancies are more frequent than dimers of other orientations at low temperature.
Here, we treat the complementary regime $p\ge q$, that is, $\mu\ge(4d-6)a$.
Our main result is as follows.

\begin{theorem}[Nematic order]
    \label{II-V:in:main}
    Fix $d\ge2$, $a>0$, and $\mu\in\R$ such that $\mu\ge(4d-6)a$.
    There exist constants $\beta_0,C,c>0$ such that, for all $\beta\ge\beta_0$, the monomer-dimer model with lateral attraction admits Gibbs measures $\P_1,\dots,\P_d$ with the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{II-V:in:main invariance} Each $\P_i$ is translation-invariant and extremal.
        \item \label{II-V:in:main density} For each $i\in\set{1,\dots,d}$, the origin is covered by a dimer of orientation $i$ with $\P_i$-probability at least $1-Ce^{-c\beta a}$.
        \item \label{II-V:in:main symmetry} For every permutation $\pi$ of $\set{1,\dots,d}$, let $\varphi_\pi:\Z^d\to\Z^d$ be the linear map with $\varphi_\pi(\vec{e}_j)=\vec{e}_{\pi(j)}$ for all $j$.
        Then, $\varphi_\pi\P_i=\P_{\pi(i)}$ for all $i$.
        \item \label{II-V:in:main classification} Every periodic Gibbs measure is a convex combination of $\P_1,\dots,\P_d$.
    \end{enumerate}
\end{theorem}

Theorem~\ref{II-V:in:main} establishes nematic order at low temperature throughout the regime $\mu\ge(4d-6)a$.
Indeed, each $\P_i$ breaks the rotational symmetry of the model, since dimers of orientation $i$ predominate, but it preserves all translational symmetries, so that there is no positional order.
In particular, the two bonds of orientation $i$ containing the origin are occupied with the same $\P_i$-probability, which tends to $1/2$ as $\beta\to\infty$.
Combined with~\cite{he2026nematic}, Theorem~\ref{II-V:in:main} therefore yields nematic order at low temperature for every fixed $\mu>-2(d-1)a$.
The threshold $\beta_0$ depends on $\mu$, however, and the fully packed limit $\mu=\infty$, in which vacancies are forbidden, lies outside the scope of our argument, since the argument relies on vacancies to decorrelate the lines of dominant dimers.

\subsection{Proof strategy}
\label{II-V:in:strategy}

We now outline the proof of Theorem~\ref{II-V:in:main}.
By symmetry, we may focus on the phase in which most dimers are parallel to $\vec{e}_d$; we call such dimers \textbf{vertical}, write the sites of $\Z^d$ as $(x,r)\in\Z^{d-1}\times\Z$, and call $r$ the \textbf{height} of $(x,r)$.
We begin with the mechanism that sets the present regime apart from that of~\cite{he2026nematic}, namely the coupling of vertical lines by dimers of other orientations, and then describe the steps of the proof in turn.

\subsubsection{Columns and their bits}
\label{II-V:in:columns}

For each $x\in\Z^{d-1}$, we call the vertical line $\set{x}\times\Z$ a \textbf{column}.
A column covered entirely by vertical dimers is covered in one of two ways, and we record which one by a \textbf{bit} at each \textbf{cut} between two consecutive heights $r$ and $r+1$: the bit is $1$ if the vertical bond of the column crossing the cut is occupied, and $0$ otherwise.
Since a link does not distinguish aligned dimers from shifted ones, the energy is insensitive to these bits, so that all configurations in which every site is covered by a vertical dimer have the same energy, whatever the bits of their columns.

At positive temperature, two kinds of local excitations change the bits; see Figure~\ref{II-V:in:fig excitations}.
First, a vacancy flips the bit of its column, at the energetic cost $ap$.
Second, a \textbf{horizontal} dimer, that is, a dimer that is not vertical, joins two neighboring columns and flips both of their bits, at the energetic cost $aq$; it fits only where the bits of the two columns agree.
Since two neighboring columns lie in opposite sublattices of $\Z^{d-1}$, complementing the bits of all columns in one sublattice turns the equal bits of two neighboring columns into unequal ones.
After this change, a horizontal dimer exchanges the bits $01$ and $10$ of two neighboring columns, while a vacancy still flips a single bit; we refer to the bits obtained in this way as \textbf{staggered bits}.

Reading a configuration from bottom to top, we may thus think of the staggered bits as a system of spins evolving in the vertical direction, much as a transfer matrix turns a $d$-dimensional classical system into a $(d-1)$-dimensional quantum system in imaginary time.
To compare the two kinds of excitations quantitatively, write $t\coloneqq e^{-\beta a}$.
Over a height $h$, two neighboring columns are then joined by about $s=ht^q$ horizontal dimers, while a single column contains about $m=ht^p$ vacancies.
Since the exchanges conserve the number of ones among the staggered bits, only vacancies can change this number, and the vacancies ultimately decorrelate the columns.
When $p<q$, as in~\cite{he2026nematic}, this happens over heights $h$ of order $t^{-p}$, on which horizontal dimers are still rare since $s$ is then of order $t^{q-p}\ll1$; this separation of scales allows one to treat the horizontal dimers as a small perturbation.
When $p\ge q$, on the other hand, neighboring columns exchange their bits many times before a vacancy appears, and the exchanges form a genuinely many-body evolution that is not small on the relevant scales.
For $d=3$, for instance, this evolution takes place on a square lattice of columns, where the one-dimensional reduction to ordered minors used for Model~I in Part~\ref{part:I} is unavailable.
Our approach is to show that the evolution, although not small, has a robust analytic property, namely the absence of zeros of suitable polynomials whose variables lie in products of half-planes, and that this property survives the addition of the vacancies and of all remaining corrections.

\begin{figure}[t]
    \centering
    \begin{subfigure}[t]{0.32\textwidth}
        \centering
        \begin{tikzpicture}[scale=0.7]
            \foreach \x in {0,...,4} \foreach \y in {0,...,5} \fill[black!30] (\x,\y) circle (1.8pt);
            \draw[red!75!black, very thick, dashed] (0,3) -- (1,3);
            \draw[red!75!black, very thick, dashed] (0,4) -- (1,4);
            \draw[red!75!black, very thick, dashed] (3,2) -- (4,2);
            \foreach \a/\b in {0/3, 1/3, 3/1, 4/2}
                \draw[line width=4.5pt, line cap=round, black!55] (\a,\b) -- (\a,\b+1);
        \end{tikzpicture}
        \caption{}
        \label{II-V:in:fig links}
    \end{subfigure}~
    \begin{subfigure}[t]{0.32\textwidth}
        \centering
        \begin{tikzpicture}[scale=0.7]
            \begin{scope}
                \clip (-0.5,-0.5) rectangle (2.5,5.5);
                \foreach \x in {0,1,2} \foreach \y in {0,...,5} \fill[black!30] (\x,\y) circle (1.8pt);
                \foreach \x in {0,1} \foreach \y in {0,3,5}
                    \draw[line width=4.5pt, line cap=round, black!55] (\x,\y) -- (\x,\y+1);
                \foreach \y in {0,2,4}
                    \draw[line width=4.5pt, line cap=round, black!55] (2,\y) -- (2,\y+1);
                \draw[line width=4.5pt, line cap=round, orange!85!black] (0,2) -- (1,2);
            \end{scope}
        \end{tikzpicture}
        \caption{}
        \label{II-V:in:fig transverse}
    \end{subfigure}~
    \begin{subfigure}[t]{0.32\textwidth}
        \centering
        \begin{tikzpicture}[scale=0.7]
            \begin{scope}
                \clip (-0.5,-0.5) rectangle (1.5,5.5);
                \foreach \x in {0,1} \foreach \y in {0,...,5} \fill[black!30] (\x,\y) circle (1.8pt);
                \foreach \y in {0,3,5}
                    \draw[line width=4.5pt, line cap=round, black!55] (0,\y) -- (0,\y+1);
                \foreach \y in {0,2,4}
                    \draw[line width=4.5pt, line cap=round, black!55] (1,\y) -- (1,\y+1);
                \draw[thick, black!80] (0,2) circle (0.2);
            \end{scope}
        \end{tikzpicture}
        \caption{}
        \label{II-V:in:fig vacancy}
    \end{subfigure}
    \caption{Links, and the two local excitations that change the bits of the columns, in a planar section containing the vertical direction.
    Vertical dimers are drawn in gray, a horizontal dimer in orange, and a vacancy as a circle.
    \subref{II-V:in:fig links}~Links, dashed, between parallel dimers: aligned dimers share two links, and dimers shifted by one lattice spacing share one.
    \subref{II-V:in:fig transverse}~A horizontal dimer joining two neighboring columns shifts the vertical dimers above it in both columns, relative to the third column.
    \subref{II-V:in:fig vacancy}~A vacancy shifts the vertical dimers above it in its column, relative to the neighboring column.}
    \label{II-V:in:fig excitations}
\end{figure}

\subsubsection{Reduction to the vertical phase}
\label{II-V:in:reduction}

The first step of the proof, carried out in Sections~\ref{II-V:ph:order}--\ref{II-V:ph:identification}, isolates the vertical phase.
Following Heilmann and Lieb~\cite{heilmann1979lattice} and our previous work~\cite{he2026nematic}, the chessboard estimate shows that every translation-ergodic Gibbs measure has a dominant orientation, and that the regions of sites not covered by dimers of this orientation form only finite islands (Lemma~\ref{II-V:ph:sea}).
Within the vertical phase, we then sum over the configurations inside the regions of other orientations, in the spirit of Pirogov--Sinai theory~\cite{pirogov1975phase,zahradnik1984alternate}.
This yields a positive auxiliary model in which the vertical background contains only two kinds of defects: \textbf{ordinary components}, namely isolated vacancies and finite clusters of horizontal dimers whose energy does not exceed that of a vacancy, and \textbf{exceptional contours}, which are rarer than a vacancy by a factor $t^\kappa$ for some $\kappa>0$ (Proposition~\ref{II-V:ph:exact} and Lemma~\ref{II-V:ph:small}).
In Section~\ref{II-V:ph:identification}, we show that the uniqueness and extremality of the vertical phase follow from a zero-free disk: it suffices that the partition function of the auxiliary model on a torus, perturbed by a periodically repeated local observable with a complex coefficient $u$, has no zero when $\abs{u}$ is smaller than a constant independent of the size of the torus (Proposition~\ref{II-V:ph:criterion}).
This is a version of the classical principle that differentiability of the pressure implies the uniqueness of the translation-invariant equilibrium state~\cite[Chapter~II]{israel1979convexity}, and applying it to two independent copies of the model also yields extremality.

\subsubsection{Transfer matrix on column bits}
\label{II-V:in:transfer}

To analyze the auxiliary model, we read it layer by layer with a transfer matrix acting on one staggered bit per column; up to the staggering, these are the bits of the transfer matrix with which Lieb~\cite{lieb1967solution} solved the dimer problem.
Clusters of horizontal dimers that span several layers require more information, and we track them with a bounded memory at each column.
In Section~\ref{II-V:sl:transfer}, we eliminate the memory by a spectral projection~\cite{kato1976perturbation} and obtain a generator $\mathcal{H}$ acting on the bits alone, in terms of which the transfer across $n$ layers is essentially $e^{n\mathcal{H}}$, and which satisfies
\begin{equation}
    \label{II-V:in:generator}
    2\mathcal{H}=t^qA+O(t^{q+1}),
    \qquad
    A=\sum_eA_e.
\end{equation}
Here, $e$ ranges over the nearest-neighbor bonds of the lattice $\Z^{d-1}$ of columns, and $A_e$ exchanges the bits $01$ and $10$ of the two columns joined by $e$ and annihilates the patterns $00$ and $11$.
Moreover, $\mathcal{H}$ is local, in that each of its terms acts on a connected set of columns, in analogy with the locality of effective Hamiltonians obtained by Schrieffer--Wolff transformations~\cite{bravyi2011schrieffer}.

\subsubsection{Stable local matrices}
\label{II-V:in:stability}

The first new ingredient, developed in Section~\ref{II-V:wm:sec}, is an analytic property of the exchange evolution $e^{sA_G}$ on a finite connected graph $G$, where $A_G$ is the sum of the exchange matrices over the edges of $G$.
We encode a matrix $B$ acting on bit patterns by its \textbf{symbol}, the multiaffine polynomial
\begin{equation}
    \label{II-V:in:symbol}
    F_B(x,y)=\sum_{I,J}B_{I,J}\,x^Iy^{J^c}
\end{equation}
in one variable $x_i$ for each output bit and one variable $y_i$ for each input bit, where $I$ and $J$ range over the sets of sites carrying a one in the output and the input, respectively, and $x^I\coloneqq\prod_{i\in I}x_i$.
The symbol is \textbf{stable} if it has no zero when all of its variables lie in the open upper half-plane; by a theorem of Borcea and Br\"and\'en~\cite{borcea2009lee}, a matrix with a stable symbol, viewed as a linear operator on multiaffine polynomials, preserves stability, and the converse holds apart from degenerate cases.
We show that the symbol of $e^{sA_G}$ is stable, a fact related to the theorem of Borcea, Br\"and\'en and Liggett~\cite{borcea2009negative} that the symmetric exclusion process preserves real stability.
More importantly, the stability persists under small local corrections.
Namely, let $M$ be a matrix that maps one bit pattern on a connected set of sites to another, maps their complements to each other, and annihilates all other patterns.
Then, the symbol of $(I+\delta s^nM)e^{sA_G}$ remains stable for small real $\delta$ and small $s>0$, where $n$ is the \textbf{cost} of a flow that transports the ones of the input pattern to those of the output pattern (Proposition~\ref{II-V:fl:gate}).
The proof combines the criterion of Br\"and\'en~\cite{branden2007polynomials} for the stability of multiaffine polynomials, in terms of their Rayleigh differences, with an expansion of these differences in paths through two copies of the evolution, reminiscent of the alternating paths in the monomer-dimer theory of Heilmann and Lieb~\cite{heilmann1972theory}.

\subsubsection{Products with positive durations}
\label{II-V:in:durations}

Stability is available only for positive durations $s$, whereas the transfer across a slab of $n$ layers is a single exponential $e^{n\mathcal{H}}$ of a sum of local terms.
To approximate such an exponential by a product of local factors, one would ordinarily use a product formula of Trotter--Suzuki type, but such formulas necessarily involve negative durations as soon as their order exceeds two~\cite{sheng1989solving,suzuki1991general}.
We avoid negative durations by adjusting the generators of the local factors by small terms of higher cost.
The costs define a filtration, compatible with commutators, of the matrices that commute with the simultaneous complement of all bits (Lemma~\ref{II-V:fl:bracket}), and the associated graded Lie algebra has a basis of elements $U$ satisfying $[U,[U,\mathcal{A}]]=0$, where $\mathcal{A}$ is the class of the exchange generator.
This identity removes the one-sided second-order error that the exchange generator would otherwise produce, a bad bracket in the sense of geometric control theory~\cite{sussmann1987general}, and an argument in the spirit of that theory, carried out in Section~\ref{II-V:ctrl:sec}, then cancels the remaining errors of both signs using positive durations only.
The outcome is a product of local factors with stable symbols, with a fixed spatial period and a bounded number of layers, that agrees with the vacancy-free transfer across a slab to any prescribed order in $s$ (Proposition~\ref{II-V:ki:synthesis}).

\subsubsection{Zero-free disk for periodic perturbations}
\label{II-V:in:zero-free}

It remains to compare the auxiliary model with a reference built from these products, and to show that the comparison creates no zeros.
In Section~\ref{II-V:sl:comparison}, we divide the torus into horizontal slabs of height $2h$, where $h$ is of order $t^{-q+\epsilon}$ for a small $\epsilon>0$.
Then, $s=ht^q$ is small, while the vacancy weight $m=ht^p$ per column and slab is smaller still, or of the same order when $p=q$.
In each slab, the reference transfer is $BD$, where $B$ is the product of local stable factors approximating the vacancy-free transfer, and $D=\bigotimes_x(1+mX_x)$ accounts for the vacancies, with $X_x$ flipping the bit of the column $x$.
After a Hadamard-type rotation of each bit, every factor of $B$ has nonnegative entries and a symbol without zeros in a polydisk, while each factor of $D$ becomes, up to a scalar, the strict contraction $\operatorname{diag}(1,z)$ with $z=(1-m)/(1+m)$.
By the contraction principle of Asano and Ruelle~\cite{asano1970lee,ruelle1971extension}, the polynomial of the whole reference product is therefore free of zeros, and the vacancies give it a margin of order $m$.
All remaining contributions, namely the error in the approximation of the vacancy-free transfer, the clusters of higher energy, the interaction of the vacancies with the vacancy-free transfer, the exceptional contours, and the periodic perturbation, are then written as local insertions whose total weight per column and slab is $o(m^\alpha)+O(\abs{u})$ for some $\alpha>1$ (Proposition~\ref{II-V:sl:seams}).
Here, we rely on estimates from the theory of cluster expansions~\cite{kotecky1986cluster,fernandez2007cluster} and on the inversion formula of Cartier and Foata~\cite{cartier1969problemes,viennot1989heaps}, which we collect in Section~\ref{II-V:sl:norms}.
Finally, in Section~\ref{II-V:sl:pressure}, we show that insertions of this size cannot create zeros, by an analytic argument on a scale of nested domains in the spirit of Nirenberg and Nishida~\cite{nirenberg1972abstract,nishida1977note} (Proposition~\ref{II-V:sl:prs-nonzero}).
This verifies the criterion of Section~\ref{II-V:ph:identification} and completes the proof of Theorem~\ref{II-V:in:main}.

\subsection{Organization of this part}
\label{II-V:in:organization}

Section~\ref{II-V:ph:order} collects the low-temperature input, namely the orientational order of the model and the energies of finite defects in the vertical phase.
Section~\ref{II-V:ph:reduction} reduces the model, inside the vertical phase, to the auxiliary model, and Section~\ref{II-V:ph:identification} shows that a zero-free disk for periodic perturbations of the auxiliary partition function implies the uniqueness and extremality of each phase.
Sections~\ref{II-V:wm:sec}--\ref{II-V:ki:sec} are independent of the model: Section~\ref{II-V:wm:sec} proves the stability of exchange matrices and their local corrections on finite graphs, Section~\ref{II-V:ctrl:sec} develops the argument with positive durations in a finite graded Lie algebra, and Section~\ref{II-V:ki:sec} combines the two into products of local stable factors on the lattice of columns.
Section~\ref{II-V:sl:transfer} then returns to the model and constructs the transfer matrix on the column bits together with its generator.
After Section~\ref{II-V:sl:norms} introduces a local norm for the corrections and proves the estimates in the style of cluster expansions that we need, Section~\ref{II-V:sl:comparison} compares the auxiliary model with the reference products on long slabs, and Section~\ref{II-V:sl:pressure} proves the zero-free disk.
Finally, Section~\ref{II-V:cl:sec} completes the proof of Theorem~\ref{II-V:in:main} and explains how the same argument, with simplifications, also applies in the regime $d-1<p<q$ treated in~\cite{he2026nematic}.
For the reader's convenience, Appendix~\ref{II-V:app:reference} collects the parameters of the proof and the terms introduced along the way.

\section{Preliminaries}
\label{II-V:ph:order}

In this section, we collect the low-temperature input of the proof.
We first express the energy of a configuration in terms of the orientations of the dimers covering the sites, normalized so that configurations in which all dimers are parallel have zero energy (Lemma~\ref{II-V:ph:energy lemma}).
Following Heilmann and Lieb~\cite{heilmann1979lattice} and our previous work~\cite{he2026nematic}, we then recall how the chessboard estimate yields orientational order on every fixed scale (Lemma~\ref{II-V:ph:sea}).
Finally, we classify the finite clusters of horizontal dimers and vacancies in a vertical background according to their energies (Lemma~\ref{II-V:ph:gap}).
The second result provides the vertical background in which the rest of the proof takes place, while the third singles out the local defects that the proof must follow exactly, namely isolated vacancies and the clusters of horizontal dimers whose energy does not exceed that of a vacancy.

Throughout this part, except in Section~\ref{II-V:cl:sec} where we return to the regime of~\cite{he2026nematic}, we assume that $p\ge q$, with $p$ and $q$ as in~\eqref{II-V:in:exponents}.
In particular, $p-d+1\ge q-d+1=3d-4>0$.
Recall also that $t=e^{-\beta a}$.

\subsection{Energy in terms of types}
\label{II-V:ph:types}

The energy of a configuration depends only on which sites are covered by dimers of which orientation, and it is convenient to record this information directly.
The \textbf{type} of a site is the orientation of the dimer covering it, or $0$ if the site is a vacancy.
For $i\in\set{0,\dots,d}$, denote by $\mathcal{T}_i=\mathcal{T}_i(\sigma)$ the set of sites of type $i$, so that $\mathcal{T}_0$ is the set of vacancies.
For a set $D$ of sites and $j\in\set{1,\dots,d}$, denote by $\partial_jD$ the set of bonds parallel to $\vec{e}_j$ with exactly one endpoint in $D$, and write $\abs{\partial D}\coloneqq\sum_{j=1}^d\abs{\partial_jD}$.
Finally, a \textbf{torus} is a box of $\Z^d$ with periodic boundary conditions, and it is \textbf{even} if all of its side lengths are even.

\begin{lemma}
    \label{II-V:ph:energy lemma}
    Let $T$ be an even torus, let $\sigma$ be a configuration on $T$, and let $\sigma_0$ be a configuration on $T$ in which every site is covered by a dimer of a common orientation.
    Then, the Hamiltonian $H_T$ on $T$ satisfies $H_T(\sigma)-H_T(\sigma_0)=a\,E(\sigma)$, where
    \begin{equation}
        \label{II-V:ph:energy}
        E(\sigma)\coloneqq(p-d+1)\abs{\mathcal{T}_0}+\frac12\sum_{i=1}^d\sum_{j\ne i}\abs{\partial_j\mathcal{T}_i}.
    \end{equation}
    The same identity holds for the energy difference between two configurations of $\Z^d$ that differ at finitely many sites, with both sides of~\eqref{II-V:ph:energy} replaced by the corresponding differences.
\end{lemma}

\begin{proof}
    Let $i\in\set{1,\dots,d}$ and $x\in\mathcal{T}_i$.
    Each of the $2(d-1)$ bonds that contain $x$ and are perpendicular to $\vec{e}_i$ is either a link, in which case its other endpoint also has type $i$, or an element of $\partial_j\mathcal{T}_i$, where $j$ is the direction of the bond.
    Conversely, every link parallel to $\vec{e}_j$ joins two sites of a common type $i\ne j$.
    Summing over $x$ and $i$, we therefore count every link twice, once from each endpoint, and every bond of $\partial_j\mathcal{T}_i$ once, so that
    \begin{equation}
        2(d-1)\parentheses[\big]{\abs{T}-\abs{\mathcal{T}_0}}=2N_{\mathrm{link}}(\sigma)+\sum_{i=1}^d\sum_{j\ne i}\abs{\partial_j\mathcal{T}_i},
    \end{equation}
    where $N_{\mathrm{link}}(\sigma)$ is the number of links of $\sigma$.
    On the other hand, $\sigma$ has $(\abs{T}-\abs{\mathcal{T}_0})/2$ dimers, while $\sigma_0$ has $\abs{T}/2$ dimers and $(d-1)\abs{T}$ links.
    Substituting these counts into~\eqref{II-V:in:hamiltonian}, we obtain
    \begin{equation}
        H_T(\sigma)-H_T(\sigma_0)=\frac{\mu}{2}\abs{\mathcal{T}_0}+a(d-1)\abs{\mathcal{T}_0}+\frac{a}{2}\sum_{i=1}^d\sum_{j\ne i}\abs{\partial_j\mathcal{T}_i},
    \end{equation}
    which equals $a\,E(\sigma)$ since $\mu/(2a)+d-1=p-d+1$.
    For two configurations of $\Z^d$ that differ at finitely many sites, the same counting applies to the differences of the quantities above, all of which are finite.
\end{proof}

Since $p-d+1>0$, every term of~\eqref{II-V:ph:energy} is nonnegative.
Moreover, $E(\sigma)=0$ precisely when $\sigma$ has no vacancies and all of its sites have a common type.
Indeed, if $\partial_j\mathcal{T}_i=\emptyset$ for all $j\ne i$, then $\mathcal{T}_i$ is invariant under the translations by $\vec{e}_j$, $j\ne i$, and two such sets of different types would intersect unless one of them were empty.
Thus, on an even torus, the Gibbs weight of a configuration $\sigma$ becomes $t^{E(\sigma)}$ after the normalization of Lemma~\ref{II-V:ph:energy lemma}, and it depends only on the types of the sites once the matching constraint is satisfied.
We denote by $\psi$ the pressure per site in this normalization, that is, the limit of $\abs{T}^{-1}\log\sum_\sigma t^{E(\sigma)}$ along even tori $T$.

\subsection{Orientational order}
\label{II-V:ph:orientational order}

Next, we recall that the chessboard estimate forces long-range orientational order at low temperature, in a form adapted to a fixed scale.
As usual, we use two notions of adjacency on $\Z^d$: two points are \textbf{$\Box$-adjacent} if they are at distance one in the $1$-norm, and \textbf{$\boxtimes$-adjacent} if they are distinct and at distance one in the sup-norm.
Connected sets and components are defined accordingly.
Fix an even integer $L\ge2$, and partition $\Z^d$ into \textbf{cells}, the translates of $\set{0,\dots,L-1}^d$ by $L\Z^d$; we identify each cell with its index in $\Z^d$ and use the two adjacencies on these indices.
For a set $K$ of cells and an integer $k\ge0$, denote by $\mathcal{N}_k(K)$ the set of cells at sup-distance at most $k$ from $K$, measured in cell units, and write $\mathcal{N}_k(c)\coloneqq\mathcal{N}_k(\set{c})$.
For $k\ge1$, we say that a cell $c$ is \textbf{$k$-correct} of type $i\in\set{1,\dots,d}$ if all sites of the cells in $\mathcal{N}_k(c)$ have type $i$.

\begin{lemma}
    \label{II-V:ph:sea}
    Fix an even integer $L\ge2$ and an integer $k\ge1$.
    There exist $t_0,C,c_0>0$ such that, for all $t\in(0,t_0)$ and every translation-ergodic Gibbs measure $\P$, there are $i\in\set{1,\dots,d}$, called the \textbf{dominant orientation} of $\P$, and a random set $\mathcal{G}$ of cells with the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{II-V:ph:sea infinite} Almost surely, $\mathcal{G}$ is infinite and $\Box$-connected, and every cell of $\mathcal{G}$ is $k$-correct of type $i$.
        \item \label{II-V:ph:sea finite} Almost surely, every $\boxtimes$-component of the complement of $\mathcal{G}$ is finite.
        \item \label{II-V:ph:sea density} For every cell $c$, $\P(c\notin\mathcal{G})\le Ct^{c_0}$.
    \end{enumerate}
    The dominant orientation is uniquely determined by $\P$.
    Moreover, for each $i\in\set{1,\dots,d}$, there exists a translation-ergodic Gibbs measure with dominant orientation $i$.
\end{lemma}

\begin{proof}
    We follow the chessboard and Peierls arguments of~\cite[Sections~2.3--2.4 and~4.1]{he2026nematic}, which are based on the framework of strongly percolating sets of Hadas and Peled~\cite[Section~6]{hadas2026columnar}, and we only describe the change of scale.
    First, if a cell $c$ is not $k$-correct of any type, then the cells of $\mathcal{N}_k(c)$ contain either a vacancy or two adjacent sites of different nonzero types.
    In either case, the energy~\eqref{II-V:ph:energy} contains a term of size at least $1/2$ involving a site of $\mathcal{N}_k(c)$: a vacancy contributes $p-d+1\ge1/2$, while a bond parallel to $\vec{e}_j$ joining sites of types $i\ne i'$ belongs to $\partial_j\mathcal{T}_i$ or to $\partial_j\mathcal{T}_{i'}$, since $j$ differs from at least one of $i$ and $i'$.

    Next, we fix a mesh of cubes so large that each set $\mathcal{N}_k(c)$, together with the neighboring sites needed to read the orientations of the dimers covering its sites, lies strictly inside one cube of the mesh.
    By the pigeonhole principle, among any $n$ cells, at least $c_1n$ of them have their enlarged neighborhoods inside distinct cubes of a single translate of the mesh, where $c_1>0$ depends only on $d$, $k$, and the mesh.
    For each such cube, reflecting the event that the corresponding cell is not $k$-correct to all cubes of a torus produces at least $1/2$ of energy in every cube.
    Since a torus $T$ admits at most $(2d+1)^{\abs{T}}$ configurations, each site recording either the direction of its partner or its vacancy, and since the partition function of an even torus is at least one by Lemma~\ref{II-V:ph:energy lemma}, the chessboard seminorm of this event is at most $Ct^{1/2}$.
    Consequently, the chessboard estimate shows that any $n$ given cells fail to be $k$-correct simultaneously with probability at most $(Ct^{1/2})^{c_1n}$.
    We note that this use of reflection positivity, unlike the remainder of~\cite{he2026nematic}, does not rely on any upper bound on $\mu$.

    By the Peierls argument of~\cite[Section~6]{hadas2026columnar}, in the form quoted in~\cite{he2026nematic}, this bound yields Properties~\ref{II-V:ph:sea infinite}--\ref{II-V:ph:sea density} for the unique infinite $\Box$-component $\mathcal{G}$ of the $k$-correct cells.
    All cells of $\mathcal{G}$ are correct of the same type, since the neighborhoods $\mathcal{N}_k(c)$ and $\mathcal{N}_k(c')$ of adjacent cells overlap.
    Moreover, the union of these neighborhoods contains an infinite connected set of cubes of side two in which all sites have type $i$, so that $i$ coincides with the orientation label of~\cite[Section~4.1]{he2026nematic}.
    The latter label is translation-invariant, and hence almost surely constant since $\P$ is translation-ergodic; alternatively, the uniqueness of $i$ follows from the same failure estimate applied to all translates of the cubes of side two.
    Finally, a measure with dominant orientation $i$ is obtained by taking a translation-ergodic component of a limit of Gibbs measures on even tori and permuting the axes.
\end{proof}

\subsection{Energies of finite defects}
\label{II-V:ph:defects}

We now specialize to the vertical phase and classify the finite defects that it contains.
We call a site a \textbf{minority site} if its type differs from $d$, that is, if it is a vacancy or it is covered by a horizontal dimer, and we call a $\Box$-component of the set of minority sites a \textbf{minority component}.
Let $J$ be a finite minority component.
Every bond leaving $J$ joins it to a site of type $d$, so that distinct minority components have disjoint sets of boundary bonds.
Consequently, the energy~\eqref{II-V:ph:energy} of a configuration that differs from a vertical one at finitely many sites is the sum of the contributions
\begin{equation}
    \label{II-V:ph:component}
    e(J)\coloneqq(p-d+1)\abs{J\cap\mathcal{T}_0}
    +\frac12\sum_{j\ne d}\abs{\partial_jJ}
    +\frac12\sum_{i\ne d}\sum_{j\ne i}\abs{\partial_j(J\cap\mathcal{T}_i)}
\end{equation}
of its minority components, where the second term accounts for the boundary of the set of vertical sites.
Here and below, sums over types $i\ne d$ run over $i\in\set{1,\dots,d-1}$.
We call $e(J)$ the \textbf{energy} of $J$.

A few kinds of minority components will be followed explicitly throughout the proof.
We call a minority component $J$ \textbf{ordinary} if either it consists of a single vacancy, or it contains no vacancy and $e(J)\le p$; in the latter case, we regard the dimers covering $J$ as part of the component.
We also set $p_+\coloneqq\floor{p}+1$.

\begin{lemma}
    \label{II-V:ph:gap}
    The following statements hold.
    \begin{enumerate}[label=(\alph*)]
        \item \label{II-V:ph:gap finite} Up to translation, there are finitely many ordinary components.
        \item \label{II-V:ph:gap vacancy} A single vacancy has energy $p$.
        \item \label{II-V:ph:gap transverse} Every minority component containing a horizontal dimer has energy at least $q$, with equality if and only if it consists of a single horizontal dimer.
        \item \label{II-V:ph:gap rest} Every minority component that is not ordinary has energy at least $p_+$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    The proof rests on a simple count.
    For a finite set $D$ of sites and a direction $j$, every line parallel to $\vec{e}_j$ that meets $D$ contains two bonds of $\partial_jD$ at the ends of each maximal interval of $D$ on the line.
    Hence, $\frac12\abs{\partial_jD}$ is an integer, and it is at least the number of lines parallel to $\vec{e}_j$ that meet $D$.
    In particular, every term of~\eqref{II-V:ph:component} is a multiple of $1/2$, and $e(J)$ is an integer when $J$ contains no vacancy.

    We begin with~\ref{II-V:ph:gap transverse}.
    Let $J$ be a minority component containing a horizontal dimer $\set{x,x+\vec{e}_i}$, $i\ne d$.
    By the count above, the second term of~\eqref{II-V:ph:component} is at least $1+2(d-2)=2d-3$, since one line parallel to $\vec{e}_i$ and two lines parallel to each $\vec{e}_j$ with $j\notin\set{i,d}$ meet the dimer.
    Similarly, the third term is at least $2(d-1)$, since two lines parallel to each $\vec{e}_j$ with $j\ne i$ meet $J\cap\mathcal{T}_i$.
    Thus, $e(J)\ge4d-5=q$.
    If $J$ also contains a site of another type, the energy exceeds $q$: a vacancy adds at least $p-d+1$ to the first term, and a site of type $i'\notin\set{0,i,d}$ adds a positive contribution to the third.
    If all sites of $J$ have type $i$, then equality in the counts above requires that every projection of $J$ obtained by dropping one coordinate coincide with the corresponding projection of the dimer, which leaves no room for another site in $J$.
    Conversely, a single horizontal dimer attains these bounds, so that its energy is $q$.

    Next, consider a minority component $J$ consisting only of vacancies.
    The second term of~\eqref{II-V:ph:component} is then at least $d-1$, with equality for a single vacancy, while the third term vanishes, so that
    \begin{equation}
        e(J)\ge(p-d+1)\abs{J}+d-1,
    \end{equation}
    again with equality for a single vacancy.
    This proves~\ref{II-V:ph:gap vacancy}, and shows that $e(J)\ge2p-d+1\ge p+2$ when $\abs{J}\ge2$, since $p-d+1\ge3d-4\ge2$.
    Similarly, a minority component containing both a vacancy and a horizontal dimer has energy at least $q+p-d+1\ge p+2$ by the proof of~\ref{II-V:ph:gap transverse}.

    We now prove~\ref{II-V:ph:gap rest}.
    A minority component that is not ordinary either contains a vacancy without being a single vacancy, in which case its energy is at least $p+2\ge p_+$ by the previous paragraph, or contains no vacancy and has energy $e(J)>p$, in which case $e(J)\ge p_+$ since $e(J)$ is an integer.

    Finally, we prove~\ref{II-V:ph:gap finite}.
    Let $J$ be an ordinary component without vacancies.
    Every bond leaving $J$ is then charged $1/2$ in~\eqref{II-V:ph:component}: a horizontal bond contributes to the second term, while a vertical bond contributes to the third, since its endpoint in $J$ has a horizontal type.
    Hence, $\abs{\partial J}\le2e(J)\le2p$.
    Moreover, since $J$ is $\Box$-connected, its projection onto each coordinate axis is an interval, and each point of this interval is the coordinate of a distinct line parallel to another axis that meets $J$.
    By the count above, each of these intervals therefore contains at most $\frac12\abs{\partial J}\le p$ points.
    Consequently, $J$ lies in a box of side at most $p$, and there are finitely many such components, together with their dimers, up to translation.
\end{proof}

\section{Auxiliary model in the vertical phase}
\label{II-V:ph:reduction}

By Lemma~\ref{II-V:ph:sea}, the regions of other orientations in the vertical phase are finite, but they can be arbitrarily large, whereas the analysis of the later sections, which is based on transfer matrices, requires a model in which the vertical background contains only local defects.
In this section, we construct such an auxiliary model by summing over the configurations inside the regions of other orientations, in the spirit of Pirogov--Sinai theory~\cite{pirogov1975phase,zahradnik1984alternate}.
The auxiliary model keeps the ordinary components of Section~\ref{II-V:ph:defects} as they are, and groups every other defect, together with its surroundings, into an exceptional contour, whose weight accounts for the regions of other orientations that the contour encloses.
The main results are Proposition~\ref{II-V:ph:exact}, which shows that the auxiliary model has the same partition function as the original model in every finite domain with vertical boundary condition, and Lemma~\ref{II-V:ph:small}, which shows that exceptional contours are rarer than vacancies by a factor $t^\kappa$ for some $\kappa>0$.
The latter relies on the surface estimates of Section~\ref{II-V:ph:surface section}, which compare partition functions with different boundary conditions.

Throughout, we fix an even integer $L>2p_++8$, which is the side of the cells of Section~\ref{II-V:ph:orientational order}, and an integer $R\ge3$, which is the range over which incorrect cells will be grouped into contours.
Sizes of supports and hulls count cells, while $\abs{D}$ and $\abs{\partial D}$ count sites and bonds of $\Z^d$, as in Section~\ref{II-V:ph:types}.

\subsection{Boundary conditions and surface estimates}
\label{II-V:ph:surface section}

We begin with the partition functions of domains surrounded by a single type, which will later measure the regions enclosed by contours.
Let $D$ be a finite union of cells, and let $i\in\set{1,\dots,d}$.
The \textbf{collar} of $D$ is the set of cells of $D$ at sup-distance at most $R+1$ from the complement of $D$, and a configuration in $D$ satisfies the \textbf{$i$-boundary condition} if all sites of the collar have type $i$; we also speak of the \textbf{vertical boundary condition} when $i=d$.
Under this condition, a dimer crossing the boundary of $D$ is parallel to $\vec{e}_i$, so that it occupies one of the $b_i(D)$ bonds parallel to $\vec{e}_i$ with exactly one endpoint in $D$.
A \textbf{crossing pattern} is an assignment $\tau$ of a bit to each of these bonds, which indicates whether the bond is occupied.
We denote by $Z_{i,\tau}(D)$ the partition function of the configurations in $D$ that satisfy the $i$-boundary condition and occupy the crossing bonds as prescribed by $\tau$, with weights $t^E$ computed from~\eqref{II-V:ph:energy} as if all sites outside $D$ had type $i$; in particular, no energy is charged on the crossing bonds.
We also use the normalized sum
\begin{equation}
    \label{II-V:ph:cap}
    Z_i^+(D)\coloneqq2^{-b_i(D)/2}\sum_\tau Z_{i,\tau}(D),
\end{equation}
which gives each crossing bit the weight $2^{-1/2}$ for either of its values, and we call $Z_i^+(D)$ the partition function of $D$ with \textbf{free crossings}.
This normalization matches the weight that the auxiliary model of Section~\ref{II-V:ph:auxiliary} assigns to the free ends of cut vertical bonds.
Moreover, $Z_i^+(D)>0$, since the term with no occupied crossing bond contains the configuration that covers $D$ by dimers of orientation $i$, which exists because the cells have even side.

\begin{lemma}
    \label{II-V:ph:surface}
    For every $\eta>0$, there exist $t_0,C,C_\eta>0$ such that, for all $t\in(0,t_0)$, all finite unions $D$ of cells, all $i\in\set{1,\dots,d}$, and all crossing patterns $\tau$,
    \begin{align}
        \psi\abs{D}-C\abs{\partial D}
        &\le\log Z_i^+(D),
        \label{II-V:ph:surface lower}\\
        \max\set[\big]{\log Z_i^+(D),\log Z_{i,\tau}(D)}
        &\le\psi\abs{D}+\parentheses[\big]{C_\eta+\eta\abs{\log t}}\abs{\partial D}.
        \label{II-V:ph:surface upper}
    \end{align}
\end{lemma}

In words, every boundary condition yields the pressure $\psi$ up to surface terms.
The upper bound is weaker by $\eta\abs{\log t}$ per boundary bond, a loss that comes from the chessboard estimate in its proof.
This loss is harmless for our purposes, since the weight of an exceptional contour gains a positive power of $t$ per cell of its support (Lemma~\ref{II-V:ph:small}).

The lower bound follows from the variational principle together with a local repair of the boundary.
In both bounds, we describe a configuration by the \textbf{digit} of each site, which records the direction of its partner or its vacancy, so that configurations become assignments of digits subject to a nearest-neighbor consistency constraint.

\begin{proof}[Proof of the lower bound~\eqref{II-V:ph:surface lower}]
    We compare $Z_i^+(D)$ with a translation-invariant Gibbs measure $\P$ of dominant orientation $i$, which exists by Lemma~\ref{II-V:ph:sea}.
    By the variational principle~\cite[Chapter~4]{ruelle2004thermodynamic}, which applies to our system of digits since allowed patterns on two regions can be combined by leaving a layer of sites between them vacant, the entropy density of $\P$, plus $\log t$ times its mean energy per site in the normalization~\eqref{II-V:ph:energy}, equals $\psi$.
    Two standard facts about the constrained system of digits enter here.
    First, the pressure is the same along even tori and along boxes with prescribed boundary digits, since one can pass from one to the other by clearing a layer of sites along the boundary, installing the prescribed crossing dimers and leaving the released partners vacant, which changes only $O(\abs{\partial D})$ digits and energy terms.
    Second, by the chain rule for entropy in the lexicographic order, the entropy of the restriction of $\P$ to a finite set $D$ is at least $\abs{D}$ times the entropy density, since conditioning on the entire lexicographic past can only decrease entropy.

    Next, we repair a sample of $\P$ inside $D$ so that it satisfies the $i$-boundary condition.
    The intersections of the collar with the lines parallel to $\vec{e}_i$ consist of intervals of even length, since the collar is a union of cells of even side.
    We cover by dimers of orientation $i$ every such interval that contains a site of another type, leave the other intervals unchanged, delete the dimers cut by this retiling, and leave their partners inside $D$ vacant.
    If the collar contained $u$ sites of types other than $i$, then at most $2u$ partners along $\vec{e}_i$ and at most $u$ partners of transverse dimers are released in this way, since both endpoints of a transverse dimer in the collar lie in retiled intervals.
    Consequently, only $O(u)$ sites change type and no energy is created on the bonds leaving $D$, so that, allocating the old energy of each charged bond equally to its endpoints, the energy increases by at most $C_pu$.
    By Lemma~\ref{II-V:ph:sea}\ref{II-V:ph:sea density}, the mean of $u$ is at most $Ct^{c_0}\abs{\partial D}$.
    Moreover, the repaired configuration, together with the old digits in the collar and in its neighborhood of radius one, determines the original configuration, so that the repair decreases the entropy by at most $C\abs{\partial D}$; the normalization in~\eqref{II-V:ph:cap} costs at most $C\abs{\partial D}$ as well.
    The finite-volume variational inequality, applied to the law of the repaired configuration, now gives~\eqref{II-V:ph:surface lower} with an error of at most $C(1+t^{c_0}\abs{\log t})\abs{\partial D}$, which is of order $\abs{\partial D}$ since $t^{c_0}\abs{\log t}$ is bounded.
\end{proof}

For the upper bound, we need a chessboard estimate for configurations that realize a prescribed local pattern of digits.
We say that a pattern of digits \textbf{forces} a set of terms of~\eqref{II-V:ph:energy} if these terms are nonzero for every configuration that agrees with the pattern.

\begin{lemma}
    \label{II-V:ph:mesh lemma}
    There exists $C>0$, and for every integer $B\ge1$ a constant $C_B>0$, such that the following holds.
    Let $T$ be an even torus whose side lengths are divisible by $2B$, and let $\P_T$ be the Gibbs measure on $T$.
    If a pattern $\pi$ of digits on at most $n$ sites of $T$ forces distinct terms of~\eqref{II-V:ph:energy} with total energy $F$, then
    \begin{equation}
        \label{II-V:ph:mesh}
        \P_T(\pi)\le\exp(C_Bn)\,t^{(1-C/B)F}.
    \end{equation}
\end{lemma}

\begin{proof}
    Consider the partition of $T$ into cubes of side $B$ and its translates.
    Averaging over the translates, we find one that places terms of total energy at least $(1-C/B)F$ strictly inside its cubes, together with the neighboring sites needed to read the digits involved.
    For a cube in which these retained terms have total energy $f$, reflecting the prescribed digits to all copies of the cube in $T$ forces energy $f$ in each copy.
    Since $T$ admits at most $(2d+1)^{\abs{T}}$ configurations and its partition function is at least one, the chessboard seminorm of this event is at most $\exp(CB^d)\,t^f$.
    As at most $n$ cubes contain retained terms, the chessboard estimate yields~\eqref{II-V:ph:mesh}.
\end{proof}

\begin{proof}[Proof of the upper bound~\eqref{II-V:ph:surface upper}]
    We first compare a product of partition functions with free crossings to the partition function of a torus.
    Let $T$ be an even torus whose side lengths are divisible by $2B$, partitioned into finite unions of cells $D_1,\dots,D_k$ with prescribed types $i_1,\dots,i_k$, and let $n$ be the number of bonds joining different sets $D_l$.
    We claim that
    \begin{equation}
        \label{II-V:ph:product}
        \prod_{l=1}^kZ_{i_l}^+(D_l)\le Z_T\exp\set[\big]{\parentheses[\big]{C_B+C'\abs{\log t}/B}n},
    \end{equation}
    where $Z_T$ is the partition function of $T$ and $C'$ depends only on $d$ and $p$.
    Indeed, given configurations in $D_1,\dots,D_k$, we clear all sites within distance one of the interfaces, deleting the incident dimers and leaving the released partners vacant, which produces a configuration on $T$.
    The new energy terms in the changed region and on the bonds incident to it sum to some $F\le C'n$, and dropping the old nonnegative terms shows that the product of the weights is at most $t^{-F}$ times the new weight.
    Moreover, the old and new digits in a fixed neighborhood of the interfaces determine the input configurations and the charged terms, and they take at most $\exp(Cn)$ values.
    Applying Lemma~\ref{II-V:ph:mesh lemma} to each new pattern, and noting that $t^{-F}t^{(1-C/B)F}\le\exp(CC'n\abs{\log t}/B)$, we obtain~\eqref{II-V:ph:product}.

    Now, let $D$ be a finite union of cells and $i$ a type.
    We place $D$ strictly inside a cube of side $A$, divisible by $L$ and $2B$, far from the boundary of the cube, and we repeat this cube $N$ times along each axis to obtain a torus $T_N$.
    We partition $T_N$ into the $N^d$ copies of $D$, with the $i$-boundary condition, and their complement $D'_N$, with the vertical boundary condition.
    By the lower bound, applied after cutting $T_N$ along a seam,
    \begin{equation}
        \log Z_d^+(D'_N)\ge\psi\abs{D'_N}-CN^d\abs{\partial D}-O_{t,A}(N^{d-1});
    \end{equation}
    here, the repair of the previous proof is applied at the boundaries of the copies of $D$, while at the seam, we tile a fixed strip internally and vacate the released partners, at an additional cost $O_{t,A}(N^{d-1})$.
    We combine this bound with~\eqref{II-V:ph:product}, divide by $N^d$, and let $N\to\infty$.
    Since $\abs{T_N}^{-1}\log Z_{T_N}\to\psi$, the volume of $D'_N$ cancels, and we obtain
    \begin{equation}
        \log Z_i^+(D)\le\psi\abs{D}+\parentheses[\big]{C+C_B+CC'\abs{\log t}/B}\abs{\partial D}.
    \end{equation}
    Choosing $B\ge CC'/\eta$ proves~\eqref{II-V:ph:surface upper} for $Z_i^+(D)$, and the bound for $Z_{i,\tau}(D)$ follows from $Z_{i,\tau}(D)\le2^{b_i(D)/2}Z_i^+(D)$, since $b_i(D)\le\abs{\partial D}$.
\end{proof}

\subsection{Contours and their interiors}
\label{II-V:ph:contours}

We now group the defects of a configuration into contours, in the manner of Pirogov--Sinai theory.
We call a cell \textbf{correct} if it is $1$-correct of some type, in the sense of Section~\ref{II-V:ph:orientational order}, and \textbf{incorrect} otherwise; thus, a cell is incorrect when the block of $3^d$ cells around it contains a vacancy or sites of two different types.
Two incorrect cells are \textbf{close} if their $R$-neighborhoods intersect, and the equivalence classes of incorrect cells under the transitive closure of this relation are called \textbf{groups}.
For a finite group $K$, the set $S\coloneqq\mathcal{N}_R(K)$ is $\Box$-connected, and we call it the \textbf{support} of $K$.
The supports of distinct groups are disjoint, since a common cell would make two of their incorrect cells close.
The finite $\Box$-components of the complement of $S$ are the \textbf{holes} of $S$, the infinite component is its \textbf{exterior}, and the union of $S$ and its holes is its \textbf{hull}; see Figure~\ref{II-V:ph:fig contour}.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.3]
        \fill[black!16] (1,1) rectangle (23,14);
        \fill[orange!22] (4,4) rectangle (10,11);
        \fill[white] (13,4) rectangle (20,11);
        \fill[black!16] (15,6) rectangle (18,9);
        \foreach \x in {2,11,21} \fill[black!55] (\x,2) rectangle (\x+1,13);
        \foreach \y in {2,12} \fill[black!55] (2,\y) rectangle (22,\y+1);
        \fill[black!55] (16,7) rectangle (17,8);
        \draw[black!25, very thin] (0,0) grid (24,15);
        \draw[thick] (1,1) rectangle (23,14);
        \draw[thick] (4,4) rectangle (10,11);
        \draw[thick] (13,4) rectangle (20,11);
        \draw[thick] (15,6) rectangle (18,9);
        \node at (7,7.5) {$I_1$};
        \node at (14.5,10) {$I_2$};
        \node at (16.5,5) {$S'$};
        \node at (1.5,7.5) {$S$};
    \end{tikzpicture}
    \caption{A support $S$ (light gray) of a group $K$ of incorrect cells (dark gray), drawn with $R=1$ for simplicity; the grid shows the cells.
    The hull of $S$ consists of $S$ and its holes $I_1$ and $I_2$.
    The hole $I_1$ faces a horizontal type and is shaded; in the auxiliary model, its interior is replaced by a vertical region.
    The hole $I_2$ faces the vertical type, and the support $S'$ of another group inside it is read as well.}
    \label{II-V:ph:fig contour}
\end{figure}

The next lemma shows that each component of the complement of a support is surrounded by correct cells of a single type, and that this type extends some distance into the component.

\begin{lemma}
    \label{II-V:ph:faces}
    Let $S$ be the support of a finite group $K$, and let $I$ be a $\Box$-component of the complement of $S$.
    Then, all cells of $S$ sharing a face with $I$ are correct of a common type, which we call the type \textbf{facing} $I$ and denote by $i(I)$.
    Moreover, all sites of the cells of $I$ at sup-distance at most $R+1$ from $S$ have type $i(I)$.
\end{lemma}

\begin{proof}
    We first show that the cells of $S$ sharing a face with $I$ form a $\boxtimes$-connected set.
    Both $I$ and its complement are $\Box$-connected, the latter because every other component of the complement of $S$ touches the $\Box$-connected set $S$.
    Hence, the faces between $I$ and its complement form a minimal cut between two connected sets, and by a result of Timár~\cite[Lemma~1]{timar2013boundary}, such a cut is connected when two faces are declared adjacent if they belong to a common unit square of cells.
    The argument is short: if a proper nonempty class of faces were not adjacent to the remaining ones, then it would meet every unit square an even number of times, as the whole cut does, and since every closed walk on the lattice of cells is a sum of unit squares modulo two, this class would by itself separate the two sides, contradicting minimality.
    Consequently, the cells of $S$ on these faces form a $\boxtimes$-connected set.

    Each of these cells is correct.
    Indeed, an incorrect cell of $S$ lies within distance $R$ of $K$ and therefore belongs to $K$, and the $R$-neighborhood of each cell of $K$ lies in $S$, whereas a cell of $S$ sharing a face with $I$ has a neighbor outside $S$.
    Since two $\boxtimes$-adjacent correct cells have overlapping blocks of $3^d$ cells, they are correct of the same type, which proves the first assertion.

    For the second assertion, note first that every cell of $I$ at distance at most $R$ from $S$ is correct, since an incorrect cell there would be close to a cell of $K$ and would therefore belong to $K$.
    Given such a cell, we follow a path that is monotone in each coordinate towards a nearest cell of $S$, stopping at the first cell of $S$.
    All cells before it lie in $I$ within distance $R$ of $S$, so that the type is constant along the path, and the last of them shares a face with a cell of $S$ facing $I$; hence, the type is $i(I)$.
    Finally, for a cell $c$ of $I$ at distance exactly $R+1$ from $S$, we take one step in the sup-norm towards a nearest cell of $S$.
    This step stays in $I$, since the block of $3^d$ cells around $c$ misses $S$, and the block around the new cell, which is correct of type $i(I)$, contains $c$.
\end{proof}

Supports of distinct groups are disjoint, and their hulls are either disjoint or nested, as one expects from contours.

\begin{lemma}
    \label{II-V:ph:nesting}
    Let $S$ and $S'$ be the supports of two distinct finite groups.
    If $S'$ lies in a hole $I$ of $S$, then the hull of $S'$ is contained in $I$; otherwise, the hulls of $S$ and $S'$ are disjoint or the hull of $S$ lies in a hole of $S'$.
    Moreover, if $S$ consists of $n$ cells, then its hull contains at most $n^d$ cells, and at most $2dL^{d-1}n$ bonds of $\Z^d$ join the holes of $S$ to $S$.
\end{lemma}

\begin{proof}
    Since $S'$ is $\Box$-connected and disjoint from $S$, it lies either in a hole of $S$ or in its exterior, and the same holds with the roles of $S$ and $S'$ exchanged.
    Suppose first that $S'$ lies in a hole $I$ of $S$.
    As shown in the proof of Lemma~\ref{II-V:ph:faces}, the complement of $I$ is $\Box$-connected; being infinite and disjoint from $S'$, it lies in the exterior of $S'$.
    Hence, every hole of $S'$ is contained in $I$, and so is the hull of $S'$.
    Suppose next that each of $S$ and $S'$ lies in the exterior of the other, and that some hole $I$ of $S$ meets the hull of $S'$.
    Since $I$ is $\Box$-connected and disjoint from $S'$, it is then contained in a hole $I'$ of $S'$.
    The cells of $S$ sharing a face with $I$ are also disjoint from $S'$ and adjacent to $I$, so that they lie in $I'$ as well; hence, the $\Box$-connected set $S$, which is disjoint from $S'$, lies in $I'$, contrary to our assumption.
    By symmetry, the hulls of $S$ and $S'$ are disjoint in this case.

    Finally, the hull of $S$ is contained in the smallest box containing $S$, whose side is at most $n$ since $S$ is $\Box$-connected, and each of the $n$ cells of $S$ has $2d$ faces, each consisting of $L^{d-1}$ bonds of $\Z^d$.
\end{proof}

In a domain with vertical boundary condition, contours can be read from the outside in.
We describe this reading first in a finite domain and then in the vertical phase in infinite volume, where the set $\mathcal{G}$ of Lemma~\ref{II-V:ph:sea} plays the role of the exterior.
Let $D$ be a finite union of cells with $\Box$-connected complement, and consider a configuration in $D$ that satisfies the vertical boundary condition.
We extend its types to $\Z^d$ by declaring all sites outside $D$ vertical, so that all groups are finite, and we call a support \textbf{outermost} if it is not contained in the hull of another support.
A hole is \textbf{vertical} if the type facing it is $d$, and \textbf{horizontal} otherwise.
The \textbf{visible} supports are defined recursively: the outermost supports are visible, and so are the outermost supports among those contained in a vertical hole of a visible support.
Thus, the reading continues inside vertical holes and stops at horizontal holes, whose contents are not examined.

\begin{lemma}
    \label{II-V:ph:reading}
    In the setting above, every visible support faces the vertical type on its exterior.
    Moreover, let $\P$ be a translation-invariant Gibbs measure of dominant orientation $d$, and let $\mathcal{G}$ be the random set of Lemma~\ref{II-V:ph:sea} with $k=2R+5$.
    Then, $\P$-almost surely, every group is finite, its hull is disjoint from $\mathcal{G}$, and the first assertion holds within each finite $\boxtimes$-component of the complement of $\mathcal{G}$, with $\mathcal{G}$ in place of the complement of $D$.
\end{lemma}

\begin{proof}
    Let $S$ be an outermost support.
    Starting from a cell of its exterior that shares a face with $S$, consider a path of cells to the complement of $D$ that avoids the hull of $S$.
    Whenever this path enters the hull of another outermost support, we replace the corresponding portion by a detour along the $\boxtimes$-connected set of cells of that support facing its exterior, provided by Lemma~\ref{II-V:ph:faces}; these hulls are disjoint by Lemma~\ref{II-V:ph:nesting}.
    The resulting $\boxtimes$-path consists of correct cells, since every incorrect cell lies in the support of its group, and two $\boxtimes$-adjacent correct cells have the same type.
    As the path ends outside $D$, where all sites are vertical, all its cells are correct of type $d$, and in particular, $S$ faces the vertical type on its exterior.
    The same argument applies inside a vertical hole $I$ of a visible support, with the cells of the enclosing support facing $I$ in place of the complement of $D$.

    In the vertical phase, every cell of $\mathcal{G}$ is $(2R+5)$-correct of type $d$, so that all cells within distance $2R+4$ of $\mathcal{G}$ are correct of type $d$.
    Consequently, incorrect cells lie at distance at least $2R+5$ from $\mathcal{G}$, and two close incorrect cells, which are at distance at most $2R$ from each other, lie in the same component of the complement of $\mathcal{G}$.
    Since these components are finite by Lemma~\ref{II-V:ph:sea}\ref{II-V:ph:sea finite}, every group is finite, and its support, which lies within distance $R$ of the group, is disjoint from $\mathcal{G}$.
    Moreover, every cell of $\mathcal{G}$ is joined to infinity by a path in $\mathcal{G}$, so that it lies in the exterior of every support; hence, hulls are disjoint from $\mathcal{G}$, and the reading above applies within each finite component of the complement of $\mathcal{G}$, using paths to $\mathcal{G}$.
\end{proof}

We now single out the contours that the auxiliary model must keep track of.
We call a visible group $K$ with support $S$ \textbf{exceptional} if some hole of $S$ is horizontal, or if $S$ contains a minority component that is not ordinary.
When all holes of $S$ are vertical, every minority component meeting $S$ is contained in $S$ by Lemma~\ref{II-V:ph:faces}, so that this condition can be checked on $S$ alone.
The \textbf{exceptional contour} $\Gamma$ of an exceptional group consists of $K$, $S$, the types of the sites of $S$, the partners of the sites of horizontal type in $S$, and the types facing the components of the complement of $S$; the positions of the vertical dimers in $S$ are not part of $\Gamma$.

Conversely, consider a collection $\Gamma$ of such data.
We extend its types to $\Z^d$ by the constant type $i(I)$ on each component $I$ of the complement of $S$, with type $d$ on the exterior, and we call $\Gamma$ \textbf{admissible} if, for this extended type field, the set of incorrect cells is exactly $K$, the facing types are those recorded in $\Gamma$, $K$ is exceptional, and the recorded partners form a matching of the sites of horizontal type in $S$.
For each horizontal hole $I$, the recorded partners determine a crossing pattern $\tau_I$ on the bonds parallel to $\vec{e}_{i(I)}$ that leave $I$, namely the pattern of dimers joining $S$ to $I$.
We denote by $E_\Gamma$ the energy~\eqref{II-V:ph:energy} of the extended type field, all of whose nonzero terms involve sites of $S$.

\subsection{Auxiliary partition functions}
\label{II-V:ph:auxiliary}

We can now define the auxiliary model.
Its guiding principle is that every horizontal hole of an exceptional contour is filled with a vertical region, and the contour carries the ratio of partition functions that undoes this replacement.
For an ordinary component $J$, denote by $\hat J$ the set of cells that meet $J$, and for an admissible exceptional contour $\Gamma$, define its \textbf{weight}
\begin{equation}
    \label{II-V:ph:ratio}
    w(\Gamma)\coloneqq t^{E_\Gamma}\prod_{I}\frac{Z_{i(I),\tau_I}(I)}{Z_d^+(I)},
\end{equation}
where the product runs over the horizontal holes $I$ of $\Gamma$; contours of weight zero are discarded.

\begin{definition}
    \label{II-V:ph:auxiliary definition}
    Let $D$ be a finite union of cells, or an even torus.
    An \textbf{auxiliary configuration} in $D$ consists of the following data.
    \begin{enumerate}
        \item A family of admissible exceptional contours whose supports are contained in $D$ and pairwise disjoint.
        \item A family of ordinary components such that, for each of them, the set $\mathcal{N}_{R+1}(\hat J)$ is contained in $D$ and disjoint from the supports of the contours; distinct ordinary components are disjoint, and no site of one is adjacent to a site of another.
        \item An assignment of bits to the vertical bonds, where every site that lies neither in a support nor in an ordinary component has type $d$, subject to the following rule.
        At a site of type $d$, the bits of its two vertical bonds sum to one, and at a minority site, both are zero.
        A vertical bond joining a support to one of its horizontal holes is split into two ends, the end at the support carrying the bit zero and the end in the hole carrying a free bit.
        Every other vertical bond in $D$ carries a single bit, and the vertical bonds leaving $D$ carry either a prescribed crossing pattern or free bits.
    \end{enumerate}
    The weight of an auxiliary configuration is the product of $t^{e(J)}$ over its ordinary components $J$, of $w(\Gamma)$ over its exceptional contours $\Gamma$, and of $2^{-1/2}$ over its free bits, and the \textbf{auxiliary partition function} of $D$ is the sum of these weights.
\end{definition}

In particular, the sites in a horizontal hole of an exceptional contour have type $d$ in the auxiliary model, except for the ordinary components and contours placed inside the hole, and the free bits at the cut bonds make the hole a domain with free crossings.
The following proposition is the main result of this section.

\begin{proposition}
    \label{II-V:ph:exact}
    Let $D$ be a finite union of cells with $\Box$-connected complement, equipped with the vertical boundary condition and either a prescribed crossing pattern $\tau$ or free crossings.
    Then, the auxiliary partition function of $D$ equals $Z_{d,\tau}(D)$ or $Z_d^+(D)$, respectively.
    Moreover, let $T$ be an even torus of side $N$, and let $\bar n$ be an integer with $10L\bar n<N$.
    If the exceptional contours on $T$ are restricted to translates of admissible contours of $\Z^d$ whose hulls contain at most $\bar n$ cells, then the auxiliary partition function of $T$ is at most the partition function of the original model on $T$.
\end{proposition}

\begin{proof}
    We first check that the placement rules of Definition~\ref{II-V:ph:auxiliary definition} reflect the groups of the original model.
    In a vertical region, the incorrect cells generated by ordinary components alone are precisely the cells of $\bigcup_J\mathcal{N}_1(\hat J)$.
    Indeed, a block of $3^d$ cells containing a minority site cannot be filled with a single horizontal type, since the minority component would then contain a whole cell, which is impossible for an ordinary component by the proof of Lemma~\ref{II-V:ph:gap}\ref{II-V:ph:gap finite}.
    The $R$-neighborhoods of these incorrect cells are exactly the sets $\mathcal{N}_{R+1}(\hat J)$ of the placement rule.
    We note that a group generated by ordinary components alone may contain arbitrarily many of them; such a group is not exceptional, and the auxiliary model keeps its ordinary components individually.

    Next, we show that a visible contour is determined by its own data.
    For a group of the original configuration, all blocks around the cells of $K$ lie inside $S$.
    Replacing the types on each component of the complement of $S$ by the facing type deletes the other groups and preserves this one, by Lemma~\ref{II-V:ph:faces}.
    Here, if two different components of the complement touch at a corner, then the shortest coordinate path between the touching cells inside their unit box meets $S$, so that the two cells lie in the block of a correct cell of $S$ and have the same facing type.
    Conversely, any filling of the components of the complement that satisfies the collar conditions leaves all blocks of cells of $S$ unchanged and creates no incorrect cell within distance $R$ of $S$, since the block of such a cell is covered by the collars and by $S$; this is precisely the condition that no new group joins $K$.
    These verifications also apply when two supports touch.
    Consequently, the visible contours and the visible ordinary components are recovered uniquely from the original configuration by recomputing the groups.
    Finally, a vertical boundary condition for $D$ amounts to requiring that the $R$-neighborhood of every incorrect cell lie inside $D$, when the configuration is extended vertically outside $D$: a first minority cell in the collar would produce an incorrect cell one step closer to the complement of $D$, or in the complement.

    We now sum over the contents of each horizontal hole $I$ of a visible exceptional contour.
    Every support or neighborhood $\mathcal{N}_{R+1}(\hat J)$ that meets $I$ is contained in $I$, since it is disjoint from the enclosing support.
    With the free bits at its cut vertical bonds, the auxiliary model inside $I$ is therefore the auxiliary model of the domain $I$ with free crossings, and since the complement of $I$ is $\Box$-connected, induction on the size of the domain shows that its partition function is $Z_d^+(I)$.
    The factor in~\eqref{II-V:ph:ratio} turns it into the partition function $Z_{i(I),\tau_I}(I)$ of the original model in $I$, with the crossing pattern prescribed by the contour.
    The bits on the vertical bonds into vertical holes are shared by the two sides and may be conditioned on throughout, and no energy is charged across the faces of a support.
    Together with the verification above, this shows that every configuration of the original model in $D$ is counted exactly once, with the same weight, which proves the identity in $D$.

    On the torus, each allowed hull, together with any hull meeting it, lifts to a box of $\Z^d$ by the restriction $10L\bar n<N$, so that nesting and disjointness are unchanged; moreover, contours inside a horizontal hole automatically satisfy the restriction, their hulls being smaller.
    After summing over the horizontal holes as above, it remains to check that the visible data can be read back from the original configuration.
    To do so, we recompute the original groups: groups inside the replaced holes are hidden by their enclosing contour, every group outside these holes that consists of ordinary components alone is read microscopically, even if it winds around the torus, and every other visible group has its recorded lift, whose exterior is the side outside its finite lifted hull.
    Thus, the visible data are recovered uniquely, and the auxiliary partition function of $T$ is a sum over a subset of the configurations on $T$, with their original weights.
\end{proof}

\subsection{Weights of exceptional contours}
\label{II-V:ph:weights}

It remains to show that exceptional contours are rare compared to vacancies.
Recall that $p_+=\floor{p}+1>p$, and set $\kappa\coloneqq(p_+-p)/2>0$.
The second assertion of the next lemma is the form in which it enters the comparison of Section~\ref{II-V:sl:comparison}, where the lattice is cut into horizontal \textbf{slabs}, the sets of sites whose heights lie in an interval of length $2h$.

\begin{lemma}
    \label{II-V:ph:small}
    There exist $t_0,C,c>0$ such that, for all $t\in(0,t_0)$, every admissible exceptional contour $\Gamma$ whose support consists of $n$ cells satisfies
    \begin{equation}
        0\le w(\Gamma)\le t^{p+\kappa}(Ct^c)^n.
    \end{equation}
    Consequently, for every column and every slab of height $2h$, the total weight of the exceptional contours that act on, or test compatibility at, the intersection of the column with the slab is $O(ht^{p+\kappa})=O(mt^\kappa)$, where $m\coloneqq ht^p$.
    The same bound holds if the weight of each contour is multiplied by $e^{C'N(\Gamma)}$, for any fixed $C'$, where $N(\Gamma)$ is the number of intersections of columns with slabs used by $\Gamma$.
\end{lemma}

\begin{proof}
    We bound the energy $E_\Gamma$ from below in two ways.
    On the one hand, the block around each cell of $K$ contains a term of~\eqref{II-V:ph:energy} of size at least $1/2$, as in the proof of Lemma~\ref{II-V:ph:sea}, each term lies in boundedly many blocks, and $n\le(2R+1)^d\abs{K}$; hence, $E_\Gamma\ge c_1n$ for some $c_1>0$.
    On the other hand, $E_\Gamma\ge p_+$.
    Indeed, if all holes of $\Gamma$ are vertical, then its support contains a minority component that is not ordinary, whose energy is at least $p_+$ by Lemma~\ref{II-V:ph:gap}\ref{II-V:ph:gap rest}.
    Otherwise, the extended type field contains a whole cell of some horizontal type $i$, and each of the $L^{d-1}$ lines through this cell parallel to a fixed direction $j\ne i$ leaves the region of type $i$ at least twice, since the exterior is vertical; hence, $E_\Gamma\ge L^{d-1}\ge L>p_+$.

    Next, we choose $\theta\in(0,1)$ so small that $(1-\theta)p_+>p+\kappa$, which is possible since $p_+=p+2\kappa$, and we use the fraction $1-\theta$ of $E_\Gamma$ for the bound $E_\Gamma\ge p_+$ and the fraction $\theta$ for the bound $E_\Gamma\ge c_1n$.
    In the ratios of~\eqref{II-V:ph:ratio}, the volume terms of Lemma~\ref{II-V:ph:surface} cancel, and the remaining surface terms are at most $C_\eta+C+\eta\abs{\log t}$ per bond joining a horizontal hole to $S$, of which there are at most $2dL^{d-1}n$ by Lemma~\ref{II-V:ph:nesting}.
    Choosing $\eta$ with $2dL^{d-1}\eta<\theta c_1/2$, we absorb the factor $t^{-2dL^{d-1}\eta n}$ into $t^{\theta c_1n}$, which proves the bound on $w(\Gamma)$ with $c=\theta c_1/2$.

    For the second assertion, we count contours.
    There are at most $C^n$ supports of $n$ cells containing a given cell, together with their data, as one sees by traversing a spanning tree of the support twice and recording the finitely many possible digits of each cell.
    A support, together with the neighborhood on which its compatibility is tested, uses $O(n)$ intersections of columns with slabs, and at most $Cnh$ of its translates meet a given intersection.
    Summing the resulting geometric series, whose ratio is of order $t^c$, proves the second assertion, and a factor $e^{C'N(\Gamma)}$ only changes the constant $C$ in the first.
\end{proof}

We close this section with a remark that allows us to speak of local functions of the auxiliary model in the next section.
The auxiliary configurations can be encoded by a finite alphabet at each site.
It suffices to record the ordinary components, with their shapes and offsets, and, at each cell of an exceptional support, the types of its sites, the partners of its horizontal sites, whether it belongs to $K$, the facing types, and links to the neighboring cells of the same support, which distinguish touching supports; the vertical bits are recorded as well, with separate ends on cut bonds.
From this encoding, one can read off the exceptional contours and identify their horizontal holes without knowing the original configuration inside them.

\section{Uniqueness from a zero-free disk}
\label{II-V:ph:identification}

In this section, we show that the uniqueness and extremality of the vertical phase follow from a zero-free disk for the partition function of the auxiliary model, perturbed by a periodically repeated local observable (Proposition~\ref{II-V:ph:criterion}).
This is the only place in the proof where Gibbs measures appear: from Section~\ref{II-V:wm:sec} on, we work exclusively with partition functions on finite tori.
The underlying principle is classical~\cite[Chapter~II]{israel1979convexity}.
A translation-invariant Gibbs measure provides a lower bound on the pressure of the perturbed model that is linear in the strength of the perturbation and tangent to the pressure at zero, and if the pressure is differentiable, then this tangent, and hence the mean of the observable, is determined by the pressure alone.
We apply this principle to the auxiliary model, whose partition function we will be able to analyze, and return to the original model through a kernel that undoes the replacement of Section~\ref{II-V:ph:reduction}.
To prove extremality, we also apply it to two copies of the model: a Gibbs measure for two copies need not be a product measure, and its uniqueness rules out nontrivial tail decompositions.

Let $k\in\set{1,2}$, and consider $k$ independent copies of the auxiliary model.
We call a function $f$ of $k$ auxiliary configurations \textbf{local} if it is a bounded real function of the letters, in the finite alphabet of Section~\ref{II-V:ph:weights}, at finitely many sites of the copies.
Fix a positive multiple $\ell$ of $L$, which will serve as the period of the perturbation, and let $N$ be a multiple of $\ell$.
On the even torus $T_N$ of side $N$, we multiply the weights of $k$ auxiliary configurations by
\begin{equation}
    \label{II-V:ph:perturbation}
    \exp\parentheses[\Big]{u\sum_{z\in\ell\Z^d\cap T_N}f_z},
\end{equation}
where $u\in\mathbb{C}$ and $f_z$ denotes the translate of $f$ by $z$.
We also restrict the hulls of exceptional contours to at most $\bar n_N$ cells, as in Proposition~\ref{II-V:ph:exact}, for a sequence $\bar n_N\to\infty$ with $\bar n_N=o(N)$.
We denote the resulting partition function by $Z_N(u)$.

A \textbf{Gibbs measure for $k$ copies} of the model is a measure on $k$-tuples of configurations whose conditional distributions in finite volumes are the products of those of the model; for $k=2$, it need not be a product measure.
We say that such a measure, if translation-invariant, has \textbf{dominant orientation} $i$ if almost every translation-ergodic component of each of its marginals has dominant orientation $i$ in the sense of Lemma~\ref{II-V:ph:sea}.

\begin{proposition}
    \label{II-V:ph:criterion}
    Let $t$ be small enough for the results of Sections~\ref{II-V:ph:order} and~\ref{II-V:ph:reduction} to hold.
    Suppose that, for $k\in\set{1,2}$ and every local function $f$ of $k$ auxiliary configurations, there exist a period $\ell$, a sequence $(\bar n_N)$ as above, and $r_f>0$ such that $Z_N(u)\ne0$ whenever $\abs{u}<r_f$ and $N=n!$ with $n$ sufficiently large.
    Then, for each $i\in\set{1,\dots,d}$, the model admits exactly one translation-invariant Gibbs measure $\P_i$ of dominant orientation $i$.
    Moreover, $\P_i$ is extremal, and every periodic Gibbs measure is a convex combination of $\P_1,\dots,\P_d$.
\end{proposition}

The rest of this section proves Proposition~\ref{II-V:ph:criterion}.
By symmetry, it suffices to treat the vertical orientation, and throughout, $\P$ denotes a translation-invariant Gibbs measure for $k$ copies with dominant orientation $d$.
Applying Lemma~\ref{II-V:ph:sea} to the translation-ergodic components of its marginals, we see that each copy $\P$-almost surely contains the set $\mathcal{G}$ of Lemma~\ref{II-V:ph:reading}.
The proof has three ingredients: kernels that pass between the original and auxiliary models (Section~\ref{II-V:ph:kernel section}), a lower bound on the perturbed pressure in terms of $\P$ (Section~\ref{II-V:ph:pressure section}), and a differentiation argument (Section~\ref{II-V:ph:differentiation section}).

\subsection{Passing between the two models}
\label{II-V:ph:kernel section}

We first relate the laws of the original and auxiliary models by kernels that replace the contents of horizontal holes.
In a finite union $D$ of cells with $\Box$-connected complement, denote by $\P_D$ and $\P_D^{\mathrm{aux}}$ the laws of $k$ independent copies of the original model and of the auxiliary model in $D$, respectively, with the vertical boundary condition and free crossings.
Let $\mathcal{K}_D$ be the kernel that, given $k$ configurations of the original model in $D$, keeps their \textbf{visible data}, namely the visible exceptional contours, the visible ordinary components, and the vertical bits outside the horizontal holes of visible contours, and replaces the configuration inside each such hole $I$ by an independent sample of the auxiliary model in $I$ with free crossings, separately in each copy.
Since the weights of the two models agree by Proposition~\ref{II-V:ph:exact}, and the auxiliary model inside $I$ has partition function $Z_d^+(I)$,
\begin{equation}
    \label{II-V:ph:kernel finite}
    \P_D\mathcal{K}_D=\P_D^{\mathrm{aux}}.
\end{equation}

In infinite volume, the same replacement defines a kernel $\mathcal{K}$, which can be inverted by a kernel that does not depend on $\P$.

\begin{lemma}
    \label{II-V:ph:kernels}
    The replacement described above defines a kernel $\mathcal{K}$ on a set of full $\P$-measure.
    Moreover, let $\mathcal{J}$ be the kernel that keeps the visible data of $k$ auxiliary configurations and fills each horizontal hole $I$ of a visible contour independently, in each copy, with a sample of the original model in $I$ with the $i(I)$-boundary condition and the crossing pattern $\tau_I$.
    Then,
    \begin{equation}
        \label{II-V:ph:reverse}
        (\P\mathcal{K})\mathcal{J}=\P.
    \end{equation}
\end{lemma}

\begin{proof}
    By Lemma~\ref{II-V:ph:reading}, applied in each copy, every support lies, together with its holes, in a finite component of the complement of $\mathcal{G}$, so that the visible data and the replacement are defined $\P$-almost surely.
    For~\eqref{II-V:ph:reverse}, it suffices to show that, under $\P$, the conditional law of the contents of the horizontal holes of visible contours, given the visible data, is the product of the laws of the original model in these holes with the indicated boundary conditions.
    Indeed, replacing these contents by auxiliary samples and then resampling them from this conditional law returns $\P$.

    To this end, fix finitely many horizontal holes, together with their facing types and crossing patterns.
    Given the configuration outside these holes, the condition on the inside of each hole is precisely its collar condition, together with agreement with its crossing bits.
    By Lemma~\ref{II-V:ph:faces} and the verification in the proof of Proposition~\ref{II-V:ph:exact}, changes inside the holes that preserve these conditions alter neither the enclosing groups nor the visible data.
    Therefore, the DLR equations in the union of the holes give the product of the laws of the original model in the holes.
    Here, distinct horizontal holes share no bond, since different holes of one support are different components of its complement, and distinct outermost supports separate their own holes.
    For two copies, we use a common finite box and condition on the unused part of each copy.
    Summing over the countably many choices of the holes, and conditioning on cylinder events in all other holes, we obtain the claimed conditional law, which proves~\eqref{II-V:ph:reverse}.
\end{proof}

\subsection{Lower bound on the pressure}
\label{II-V:ph:pressure section}

Next, we show that $\P$ yields a lower bound on the perturbed pressure of the auxiliary model that is linear in the strength of the perturbation.

\begin{lemma}
    \label{II-V:ph:tangent lemma}
    Let $f$ be a local function of $k$ auxiliary configurations, with period $\ell$ and cutoffs $\bar n_N$ as in Proposition~\ref{II-V:ph:criterion}.
    Then, for every real $u$,
    \begin{equation}
        \label{II-V:ph:tangent}
        \liminf_{n\to\infty}N^{-d}\log Z_N(u)\ge k\psi+u\ell^{-d}(\P\mathcal{K})(f),
        \qquad N=n!.
    \end{equation}
\end{lemma}

\begin{proof}
    We first prove the analogous bound for a cube and then pass to tori.
    Let $D$ be a cube of side $j\ell$, where $j$ is a large integer.
    We repair a sample of $\P$ inside $D$ by covering every cell of the collar of $D$ with vertical dimers, with no occupied crossing bond, deleting the old dimers incident to the collar and leaving their partners inside $D$ vacant.
    Let $\mathbb{Q}_D$ be the law of the repaired configurations in $D$.
    We claim that
    \begin{equation}
        \label{II-V:ph:entropy}
        D_{\mathrm{KL}}\parentheses[\big]{\mathbb{Q}_D\mathcal{K}_D\,\Vert\,\P_D^{\mathrm{aux}}}\le C_t\abs{\partial D}.
    \end{equation}
    Indeed, given any configuration outside $D$, the repair changes at most $C\abs{\partial D}$ digits and energy terms, and at most $\exp(C\abs{\partial D})$ configurations are mapped to the same repaired one.
    Conversely, any configuration in $D$ with the vertical boundary condition can be made compatible with a given exterior by clearing the collar, installing the required crossing dimers, and leaving all other cleared sites and released partners vacant; this gives the reverse comparison of the normalizing constants, with an error of the same order, including the normalization in~\eqref{II-V:ph:cap}.
    Thus, the conditional law of the repaired configuration given the exterior is at most $\exp(C_t\abs{\partial D})$ times $\P_D$, pointwise.
    Averaging over the exterior and applying $\mathcal{K}_D$, we obtain~\eqref{II-V:ph:entropy} from~\eqref{II-V:ph:kernel finite}.

    Next, let $f_D$ be the sum of the translates $f_z$, $z\in\ell\Z^d$, whose supports lie in $D$ and do not meet the collar.
    We claim that
    \begin{equation}
        \label{II-V:ph:mean}
        \lim_{j\to\infty}\abs{D}^{-1}(\mathbb{Q}_D\mathcal{K}_D)(f_D)=\ell^{-d}(\P\mathcal{K})(f).
    \end{equation}
    To compare the two sides locally, consider the finitely many cells on which a translate $f_z$ depends, together with the components of the complement of $\mathcal{G}$ that meet them, in each copy.
    As $A\to\infty$, the probability that these components, together with a fixed buffer, lie within distance $A$ of the support of $f_z$ tends to one, uniformly in $z$ by translation invariance.
    Away from the repair, these components and the neighboring cells of $\mathcal{G}$ are unchanged, and no support of the repaired configuration can cross these neighboring cells, since their neighborhoods are vertical.
    Moreover, the repair adds no horizontal dimers, so that, after the repaired cube is extended vertically, every path in the original set $\mathcal{G}$ to infinity still avoids the cells filled with horizontal types; hence, no horizontal hole of the repaired configuration contains a cell of the original set $\mathcal{G}$, even when the repair creates vacancies on such a path.
    It follows that the visible data near the support of $f_z$ are the same in the original and repaired configurations, and the same samples can be used for the replacement there.
    Since, for fixed $A$, the fraction of translates within distance $A$ of the collar tends to zero, we obtain~\eqref{II-V:ph:mean}.

    Now, let $Z_D(u)$ be the partition function of $k$ copies of the auxiliary model in $D$ with free crossings, with weights multiplied by $\exp(uf_D)$, so that $Z_D(0)=Z_d^+(D)^k$ by Proposition~\ref{II-V:ph:exact}.
    For real $u$, the entropy inequality $\log\P_D^{\mathrm{aux}}(e^g)\ge\mathbb{Q}(g)-D_{\mathrm{KL}}(\mathbb{Q}\Vert\P_D^{\mathrm{aux}})$, applied with $g=uf_D$ and $\mathbb{Q}=\mathbb{Q}_D\mathcal{K}_D$, together with~\eqref{II-V:ph:entropy},~\eqref{II-V:ph:mean}, and the lower bound~\eqref{II-V:ph:surface lower}, gives
    \begin{equation}
        \label{II-V:ph:cube tangent}
        \liminf_{j\to\infty}(j\ell)^{-d}\log Z_D(u)\ge k\psi+u\ell^{-d}(\P\mathcal{K})(f).
    \end{equation}

    It remains to pass from cubes to tori.
    We choose an even gap width $B$ divisible by $\ell$ and tile $T_N$ by cubes of side $j\ell+B$, each containing a copy of $D$.
    In the columns outside the horizontal projections of the copies of $D$, we use a fixed covering by vertical dimers.
    In every other column, the bits at the two ends of each gap are prescribed by the adjacent copies of $D$.
    A column without defects alternates its bit from one cut to the next, and to realize the other parity at the end of a gap, we insert a single vacancy at a site whose incoming bit is zero; one of any two consecutive sites has this property.
    To keep these vacancies apart, we fix an even $W$ larger than twice the range of the placement rules of a vacancy, assign to each of the $W^{d-1}$ residue classes of columns modulo $W$ a different pair of consecutive heights in the gap, and separate these pairs from one another and from the copies of $D$ by more than twice this range, taking $B$ large enough.
    For all large $n$, the side $N=n!$ is divisible by $W$ and by $j\ell+B$, and the cutoff $\bar n_N$ admits every hull contained in a copy of $D$.

    This construction is injective, since the configuration in each copy of $D$, including the bits on the bonds leaving it, can be read off by restriction.
    Moreover, at most $C_B(j\ell+1)^{d-1}$ sites per cube are added, and their costs, the removed normalizations of the free crossings, and the additional translates of $f$ change the logarithm of the weight by at most $C_{t,f,u,B}(j\ell+1)^{d-1}$ per cube.
    Consequently,
    \begin{equation}
        \liminf_{n\to\infty}N^{-d}\log Z_N(u)\ge\frac{\log Z_D(u)-C_{t,f,u,B}(j\ell+1)^{d-1}}{(j\ell+B)^d},
    \end{equation}
    and letting $j\to\infty$ and using~\eqref{II-V:ph:cube tangent} proves~\eqref{II-V:ph:tangent}.
\end{proof}

\subsection{Differentiation and extremality}
\label{II-V:ph:differentiation section}

We now combine the lower bound of Lemma~\ref{II-V:ph:tangent lemma} with the assumed zero-free disk.

\begin{proof}[Proof of Proposition~\ref{II-V:ph:criterion}]
    Fix $k$, $f$, $\ell$, $(\bar n_N)$, and $r_f$ as in the assumption, and let $N=n!$ with $n$ large.
    Since $Z_N$ does not vanish on the disk $\abs{u}<r_f$, we may define $F_N\coloneqq N^{-d}\log Z_N$ there, with the branch of the logarithm that is real at $u=0$.
    On the one hand, the configuration in which every site is covered by a vertical dimer shows that $Z_N(0)\ge1$, while Proposition~\ref{II-V:ph:exact} bounds $Z_N(0)$ by the $k$-th power of the partition function of the original model on $T_N$; hence,
    \begin{equation}
        0\le\liminf_{n\to\infty}F_N(0)\le\limsup_{n\to\infty}F_N(0)\le k\psi.
    \end{equation}
    On the other hand, since the weights at $u=0$ are positive and there are $(N/\ell)^d$ translates of $f$, we have $\Re\parentheses[\big]{F_N(u)-F_N(0)}\le\abs{u}\dbars{f}_\infty$.
    By the Borel--Carath\'eodory theorem, the functions $F_N$ are therefore uniformly bounded on every smaller disk, and by Montel's theorem, a subsequence converges uniformly on a smaller disk to a holomorphic function $F$.
    By Lemma~\ref{II-V:ph:tangent lemma}, $F(u)\ge k\psi+u\ell^{-d}(\P\mathcal{K})(f)$ for all small real $u$, with equality at $u=0$ by the upper bound above.
    Since a differentiable function that lies above a line and touches it at a point is tangent to it there, we conclude that $(\P\mathcal{K})(f)=\ell^dF'(0)$.
    The subsequence and $F$ depend only on the partition functions $Z_N$, and not on $\P$, so that $(\P\mathcal{K})(f)$ is the same for all measures $\P$ as above.
    Applying this to the indicators of cylinder events, we find that $\P\mathcal{K}$ does not depend on $\P$, and by~\eqref{II-V:ph:reverse}, neither does $\P=(\P\mathcal{K})\mathcal{J}$.

    For $k=1$, this shows that there is at most one translation-invariant Gibbs measure $\P_d$ of dominant orientation $d$, and one exists by Lemma~\ref{II-V:ph:sea}.
    For $k=2$, it shows that $\P_d\otimes\P_d$ is the only translation-invariant Gibbs measure for two copies whose marginals have dominant orientation $d$.
    We now deduce that $\P_d$ is extremal.
    Let $\P_d=\int\P_\xi\,\lambda(\rmd\xi)$ be the decomposition of $\P_d$ into extremal Gibbs measures~\cite[Chapter~7]{georgii2011gibbs}.
    Both $\P_d\otimes\P_d$ and $\int\P_\xi\otimes\P_\xi\,\lambda(\rmd\xi)$ are Gibbs measures for two copies with marginals $\P_d$, and both are translation-invariant, since translations preserve the extremal decomposition.
    By the uniqueness just proved, they coincide, and testing them against $g\otimes g$ for the indicator $g$ of a cylinder event gives $\operatorname{Var}_\lambda\parentheses[\big]{\P_\xi(g)}=0$.
    Hence, $\P_\xi=\P_d$ for $\lambda$-almost every $\xi$, that is, $\P_d$ is extremal.
    Permuting the axes, we obtain the measures $\P_1,\dots,\P_{d-1}$ with the same properties.

    Finally, let $\P'$ be a periodic Gibbs measure, and let $\overline{\P}'$ be the average of its translates over a period cell, which is translation-invariant.
    The translation-ergodic components of $\overline{\P}'$ are Gibbs measures~\cite[Theorem~(14.17)]{georgii2011gibbs}, each of which has a dominant orientation by Lemma~\ref{II-V:ph:sea}, so that they are among $\P_1,\dots,\P_d$.
    Since these measures are extremal and the decomposition of a Gibbs measure into extremal ones is unique, every translate of $\P'$, being a summand of $\overline{\P}'$, is a convex combination of $\P_1,\dots,\P_d$, as in~\cite[Section~5]{he2026nematic}.
\end{proof}

\section{Stable exchange matrices on finite graphs}
\label{II-V:wm:sec}

This section and the next two are independent of the model.
Here, we study matrices acting on the bit patterns of a finite graph, and we show that the exchange evolution and its small local corrections have stable symbols.
In Section~\ref{II-V:sl:transfer}, the graph will be a periodic section of the lattice of columns, and such matrices will describe the transfer of the staggered bits across a slab.
The main results are Proposition~\ref{II-V:fl:gate}, which shows that adding to the exchange generator a local matrix of the right order in $s$ preserves stability, together with the positivity of the matrix entries after a suitable rotation, and Corollary~\ref{II-V:wm:filter}, which extends this to exponentials of the exchange generator corrected by many such terms at once.
The admissible orders are governed by a cost that we attach to each local matrix in Section~\ref{II-V:fl:sec}, and the cost also defines the filtration of Section~\ref{II-V:fl:filtration}, which organizes the commutators of the next two sections.

Throughout this section, $G=(V,E)$ is a finite connected simple graph with $\abs{V}\ge2$, and all constants may depend on $G$.
We index the bit patterns on $V$ by the subsets of $V$ carrying a one, or equivalently by their occupation vectors in $\set{0,1}^V$, and we call the sites carrying a one \textbf{occupied}.
For an edge $e=\set{i,j}$, let $A_e$ be the matrix that exchanges the patterns $01$ and $10$ on the two sites of $e$, annihilates the patterns $00$ and $11$ there, and acts as the identity on the other sites.
The \textbf{exchange generator} and the \textbf{exchange evolution} are
\begin{equation}
    \label{II-V:wm:exchange}
    A_G\coloneqq\sum_{e\in E}A_e
    \qquad\text{and}\qquad
    K\coloneqq e^{sA_G},\quad0<s\le1.
\end{equation}
For a matrix $B$ that preserves the number of occupied sites, its \textbf{symbol} is the polynomial
\begin{equation}
    \label{II-V:wm:symbol}
    F_B(x,y)\coloneqq\sum_{I,J\subseteq V}B_{I,J}\,x^Iy^{V\setminus J}
\end{equation}
in the output variables $x=(x_i)_{i\in V}$ and the input variables $y=(y_i)_{i\in V}$, where $x^I\coloneqq\prod_{i\in I}x_i$.
The symbol is multiaffine, and since $B$ preserves the number of occupied sites, it is homogeneous of degree $\abs{V}$, its coefficient of $x^Iy^{V\setminus J}$ with $\abs{I}=\abs{J}$ being $B_{I,J}$.
A real polynomial is \textbf{stable} if it has no zero when all of its variables lie in the open upper half-plane.
In the terminology of Borcea and Br\"and\'en~\cite{borcea2009lee}, $F_B$ is the symbol of the linear operator $x^J\mapsto\sum_IB_{I,J}x^I$ on multiaffine polynomials, and a stable symbol implies that this operator preserves stability; this interpretation explains the name, although we shall not need it.
Finally, for two variables $i$ and $j$ of a multiaffine polynomial $f$, the \textbf{Rayleigh difference} is
\begin{equation}
    \Delta_{ij}f\coloneqq\partial_if\,\partial_jf-f\,\partial_{ij}f.
\end{equation}

\subsection{Local matrices and their cost}
\label{II-V:fl:sec}

The corrections that we add to the exchange generator act on bounded connected sets of sites, and their admissible size is measured by a cost.
Let $(U,D)$ be a connected subgraph of $G$, and let $\vec{a},\vec{b}\in\set{0,1}^U$ be two bit patterns on $U$ with the same number of ones, neither of which is constant.
Denote their complements by $\bar{\vec{a}}$ and $\bar{\vec{b}}$, and consider the matrix
\begin{equation}
    \label{II-V:fl:unit}
    M=\ket{\vec{b}}\bra{\vec{a}}+\ket{\bar{\vec{b}}}\bra{\bar{\vec{a}}}
\end{equation}
on $U$, tensored with the identity on $V\setminus U$.
Thus, $M$ maps $\vec{a}$ to $\vec{b}$ and $\bar{\vec{a}}$ to $\bar{\vec{b}}$, annihilates all other patterns on $U$, and commutes with the simultaneous complement of all bits.
A \textbf{flow} for $M$ is an integer-valued flow $\phi$ on $D$, that is, an assignment of integers to the edges of $D$ relative to arbitrary reference orientations, whose net inflow at each site $i\in U$ is $b_i-a_i$.
We call $M$, together with $(U,D)$ and $\phi$, a \textbf{local matrix}, and we define its \textbf{cost} as
\begin{equation}
    \label{II-V:fl:cost}
    n\coloneqq\sum_{e\in D}\max\set{1,\abs{\phi_e}}.
\end{equation}
The flow is part of the data: it need not minimize the cost, and complementing both patterns reverses it.

Products of exchanges are the basic examples.
A \textbf{word} is a finite sequence $W=(e_1,\dots,e_{\abs{W}})$ of edges whose union is connected, and it defines the matrix $M(W)\coloneqq A_{e_{\abs{W}}}\cdots A_{e_1}$.
Unless it vanishes, $M(W)$ is a local matrix with a flow of cost at most $\abs{W}$.
Indeed, let us follow the labels of the sites through the successive transpositions; at each step, the two labels involved must carry opposite initial bits.
The graph of these requirements is connected on the sites of the word, since after every prefix of the word, its components coincide with those of the edges used so far, the earlier transpositions preserving these components.
Hence, a single bit determines all initial bits, the two allowed transitions are complements of each other, and the motion of the particles provides a flow.
In particular, the cost counts only once an edge that is used to connect two parts of the support without any net flow.

\begin{example}
    \label{II-V:fl:star}
    Let $G$ be the star with center $2$ and leaves $1$, $3$, and $4$, and let $M=A_{23}A_{12}$, where the subscripts denote edges.
    On the sites $1,2,3$, the matrix $M$ maps $100$ to $001$ and $011$ to $110$, and it annihilates all other patterns.
    In particular, on the sites $1,2,3,4$,
    \begin{equation}
        MA_{24}M=\ket{1100}\bra{1001}+\ket{0011}\bra{0110},
    \end{equation}
    which exchanges the bits on the edge $\set{2,4}$, subject to a condition on the leaves $1$ and $3$.
    A word realizing this matrix must use both of these leaves, each an even number of times since their bits are unchanged, so that the shortest such word has length five.
    By contrast, the cost~\eqref{II-V:fl:cost} of this matrix is only three, with a unit flow from $4$ to $2$ and zero flow on the edges $\set{1,2}$ and $\set{2,3}$.
    This distinction matters for the term $MA_{24}M$ of the double commutator $[M,[M,A_G]]$ in Lemma~\ref{II-V:fl:bracket}.
\end{example}

We can now state the main result of this section.

\begin{proposition}
    \label{II-V:fl:gate}
    Let $M$ be a local matrix of cost $n$.
    There exists $c>0$ such that, for all real $\delta$ with $\abs{\delta}\le c$ and all sufficiently small $s>0$, the matrix $(I+\delta s^nM)K$ has the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{II-V:fl:gate stable} Its symbol is stable, and its entries between patterns with the same number of occupied sites are positive.
        \item \label{II-V:fl:gate rotation} After conjugation by $U_*^{\otimes V}$, where
        \begin{equation}
            \label{II-V:fl:rotation}
            U_*\coloneqq2^{-1/2}\begin{pmatrix}1&0\\0&\mathrm{i}\end{pmatrix}\begin{pmatrix}1&1\\1&-1\end{pmatrix},
        \end{equation}
        its entries are positive between patterns whose numbers of occupied sites have the same parity, and zero between patterns of different parities.
    \end{enumerate}
\end{proposition}

In particular, the case $\delta=0$ shows that the symbol of the exchange evolution $K$ is stable.
We prove Proposition~\ref{II-V:fl:gate} in Section~\ref{II-V:fl:proof}, after three preparatory results.
The first is a criterion for stability that requires only a connected family of Rayleigh inequalities (Lemma~\ref{II-V:wm:criterion}).
The second bounds the Rayleigh differences of the symbol of $K$ from below by squares of polynomials, obtained from paths through two copies of the exchange evolution (Lemma~\ref{II-V:wm:path}), and the third produces the sequences of moves that these paths require (Lemma~\ref{II-V:wm:order}).
The correction $\delta s^nM$ is then dominated by these squares.

\subsection{A criterion for stability}
\label{II-V:wm:criterion section}

By the criterion of Br\"and\'en~\cite[Theorem~5.6]{branden2007polynomials}, a multiaffine real polynomial is stable if and only if all of its Rayleigh differences are nonnegative on real arguments.
For the symbols considered here, it suffices to check these inequalities along the edges of a connected graph on the output variables.

\begin{lemma}
    \label{II-V:wm:criterion}
    Let $F(x,y)$ be a multiaffine polynomial in $\abs{V}$ output variables $x_i$ and $\abs{V}$ input variables $y_i$, homogeneous of degree $\abs{V}$, all of whose coefficients of multiaffine monomials of degree $\abs{V}$ are positive.
    If $\Delta_{ij}F\ge0$ on real arguments for all edges $\set{i,j}$ of some connected graph on the output variables, then $F$ is stable.
\end{lemma}

\begin{proof}
    We first fix generic real values of the input variables and show that $f(x)\coloneqq F(x,y)$ is stable.
    For any two distinct output variables $i$ and $j$, the polynomial $\Delta_{ij}f$ is not identically zero.
    Indeed, when $y$ is a coordinate vector, $f$ has no terms of output degree $\abs{V}-2$, and the coefficient of $\prod_{k\ne i,j}x_k^2$ in $\Delta_{ij}f$ is the product of the coefficients of $x^{V\setminus\set{i}}$ and $x^{V\setminus\set{j}}$ in $f$, both of which are positive.
    Now, fix $i$, and solve $f=0$ for $x_i$ at generic real values of the other output variables, which is possible since $\partial_if$ does not vanish there.
    At such a root, $\partial_if\,\partial_jf=\Delta_{ij}f$ for every $j\ne i$, and the right-hand side is independent of $x_i$ and nonzero at generic points; hence, all the derivatives $\partial_jf$ are nonzero at the root.
    The assumed inequalities along the edges of the connected graph give these derivatives a common sign, so that $\Delta_{ij}f\ge0$ at the root for all $j\ne i$.
    Since $\Delta_{ij}f$ does not depend on $x_i$, this inequality holds at generic real points, and hence at all real points by continuity.
    Varying $i$, and letting $y$ tend to arbitrary real values, we obtain all Rayleigh inequalities in the output variables, so that $f$ is stable for every real $y$ by the criterion of Br\"and\'en.

    Next, we consider pairs consisting of an output and an input variable.
    Fix all input variables except $y_k$ at real values, and write $F=f_0+y_kf_1$.
    On a line $x=x^0+\theta\vec{d}$ with $x^0$ real and all entries of $\vec{d}$ positive, the polynomials $g_0(\theta)\coloneqq f_0(x^0+\theta\vec{d})$ and $g_1(\theta)\coloneqq f_1(x^0+\theta\vec{d})$ have degrees $\abs{V}$ and $\abs{V}-1$ and positive leading coefficients.
    By the previous paragraph, every $g_0+vg_1$ with $v$ real is real-rooted, and so is $g_1$, by a limit.
    Hence, the rational function $g_0/g_1$ takes no real values in the upper half-plane, and its behavior at $+\mathrm{i}\infty$ shows that it maps this half-plane into itself.
    Approaching the real axis vertically, we find that its derivative is nonnegative on the real axis away from the poles, that is, $g_0'g_1-g_0g_1'\ge0$ on the real line.
    Setting $\theta=0$ and letting $\vec{d}$ tend to a coordinate vector yields $\Delta_{x_i,y_k}F\ge0$.

    The pairs tested so far form a connected graph on all variables.
    The argument of the first paragraph, applied at a generic real root, therefore gives the remaining Rayleigh inequalities, provided that no Rayleigh difference is identically zero.
    For pairs of input variables, this follows from the coefficient test of the first paragraph with the roles of $x$ and $y$ exchanged, and for a mixed pair, setting exactly $\abs{V}-1$ other variables to one and all others to zero gives a strictly positive difference.
    The criterion of Br\"and\'en completes the proof.
\end{proof}

\subsection{Path expansion of Rayleigh differences}
\label{II-V:wm:paths}

We now bound the Rayleigh differences of the symbol of $K$ from below.
The idea, reminiscent of the alternating paths in the monomer-dimer theory of Heilmann and Lieb~\cite{heilmann1972theory}, is to expand two copies of the exchange evolution in time and to follow the places where they differ, which form paths and cycles: exchanging the two copies beyond a path cancels the negative contributions, and the remaining ones are squares.
We write
\begin{equation}
    F_K(x,y)=\sum_{\vec{a}}x^{\vec{a}}g_{\vec{a}}(y),
    \qquad
    g_{\vec{a}}(y)\coloneqq\sum_JK_{\vec{a},J}\,y^{V\setminus J},
\end{equation}
where $\vec{a}$ ranges over the output patterns.

The paths are described by sequences of moves on occupation numbers with values in $\set{0,1,2}$, which should be thought of as the sums of the occupations in two copies.
Initially, the occupation is $2\vec{a}$ for a bit pattern $\vec{a}$.
A \textbf{move} transfers one unit along an edge, from a site with positive occupation to a site with occupation less than two.
At the end, the occupations of two prescribed sites $i$ and $j$ equal one, and the occupation of every other site $r$ equals $2b_r$ for a prescribed bit $b_r$.
At each site, we join the first move incident to it to the second, the third to the fourth, and so on, and we join a last unpaired move to the final time; thus, a joining segment at a site is exactly a time interval during which its occupation equals one.
Together with the moves, these segments form a path between $i$ and $j$ and possibly cycles, and we only use sequences of moves that produce the path alone.

\begin{lemma}
    \label{II-V:wm:path}
    Let $U\subseteq V$ contain $i$ and $j$, and let $\mathcal{M}$ be a sequence of moves as above that uses only edges of $U$, visits every site of $U$, and produces a path without cycles; only the initial and final occupations on $U$ are prescribed, and we denote the initial bits on $U$ by $\vec{a}$.
    Then, for all real $x$ and $y$,
    \begin{equation}
        \label{II-V:wm:pathbound}
        \Delta_{ij}F_K\ge cs^{\abs{\mathcal{M}}}\parentheses[\bigg]{\prod_{r\in U\setminus\set{i,j}}x_r^{b_r}\sum_{\vec{z}\in\set{0,1}^{V\setminus U}}x^{\vec{z}}g_{\vec{a}\cup\vec{z}}(y)}^2,
    \end{equation}
    where $\abs{\mathcal{M}}$ is the number of moves, $\vec{a}\cup\vec{z}$ is the pattern equal to $\vec{a}$ on $U$ and to $\vec{z}$ on $V\setminus U$, and $c>0$ depends on $G$ and $\mathcal{M}$.
\end{lemma}

\begin{proof}
    For a directed edge $u\to v$, let $A_{u\to v}$ be the matrix that moves a particle from $u$ to $v$ when $u$ is occupied and $v$ is empty and gives zero otherwise, so that $A_e=A_{u\to v}+A_{v\to u}$ for $e=\set{u,v}$.
    For a large integer $\nu$, let $K_\nu$ be the product, over $\nu$ time steps, of the factors $I+(s/\nu)A_{u\to v}$ for all directed edges in a fixed order; then $K_\nu\to K$ as $\nu\to\infty$ by the product formula.
    We represent each factor graphically, which also fixes our conventions for tracing paths.
    The factor $I+(s/\nu)A_{u\to v}$ carries a bit $\chi$ on the directed edge $u\to v$, with weight $(s/\nu)^\chi$, and it imposes the constraints $o_u^{\mathrm{in}}=o_u^{\mathrm{out}}+\chi$ and $o_v^{\mathrm{out}}=o_v^{\mathrm{in}}+\chi$ on the occupations of the time lines of $u$ and $v$ before and after the factor.
    Each of these constraints is a vertex with three incident bits, and the other time lines continue unchanged.

    Consider now two copies of this expansion.
    At every internal vertex, the edges on which the bits of the two copies differ have degree zero or two, so that they form paths and cycles.
    We give each input and output variable the difference of its exponents in the two copies, so that inputs receive the sign opposite to their occupation difference; conservation then implies that the two differences at the ends of each open path are opposite.
    In the expression
    \begin{equation}
        \Delta_{ij}F_{K_\nu}=F_{10}F_{01}-F_{11}F_{00},
    \end{equation}
    where $F_{00},F_{10},F_{01},F_{11}$ are the coefficients of $F_{K_\nu}$ as a polynomial in $x_i$ and $x_j$, exchanging the two copies on the path ending at $j$ cancels the terms in which $i$ and $j$ lie on different paths.
    On a path joining $i$ and $j$, only the positive term remains.
    Fix the edges of such a path and the difference at $i$.
    The differences along the path are then forced, and at each vertex visited by the path, the third bit is common to the two copies and uniquely determined by the constraints.
    In particular, a straight passage along a time line forces $\chi=0$, and a passage along a directed edge uses $\chi=1$ in one copy and $\chi=0$ in the other.
    The two residual networks are independent and identical, with all forced common bits fixed, and their product is the square of the polynomial of a single copy in the remaining variables.
    Thus, each such path contributes a nonnegative term, even for signed real values of the input and output variables.

    Next, we select only the paths specified by the sequence $\mathcal{M}$, assigning its moves to arbitrary strictly increasing time steps.
    The direction of a move specifies the directed factor to use, and the intervals of occupation one specify the time segments of the path.
    At an endpoint of a move, the bit on the side of the move with even occupation is that occupation divided by two.
    These prescriptions are compatible with both constraints: a decrease by one takes $2$ to $1$ or $1$ to $0$ at the tail of a move, and an increase takes $0$ to $1$ or $1$ to $2$ at its head.
    Either choice of the copy carrying a move determines the two differences, and propagating from $i$ fixes this choice everywhere, since there is just one path.
    On time intervals outside the path, the occupation numbers of $\mathcal{M}$ prescribe only the bits at their ends, and the free parts are summed independently in each copy.
    Each selected path therefore contributes $(s/\nu)^{\abs{\mathcal{M}}}$ times a square.

    In the limit $\nu\to\infty$, writing the times of the moves as fractions $\theta_1<\dots<\theta_{\abs{\mathcal{M}}}$ of the total time, we obtain
    \begin{equation}
        \Delta_{ij}F_K\ge s^{\abs{\mathcal{M}}}\int_{0<\theta_1<\dots<\theta_{\abs{\mathcal{M}}}<1}\mathcal{R}_s(\theta_1,\dots,\theta_{\abs{\mathcal{M}}})^2\,\rmd\theta_1\cdots\rmd\theta_{\abs{\mathcal{M}}},
    \end{equation}
    where $\mathcal{R}_s$ is the residual polynomial of a single copy.
    Between two consecutive moves, the time lines removed by the path form a fixed set $D'$, and the evolution on the remaining ones is $\exp\parentheses{s(\theta_{k+1}-\theta_k)A_{G[V\setminus D']}}$, with $\theta_0=0$ and $\theta_{\abs{\mathcal{M}}+1}=1$; at a move, one fixes the indicated bits on the lines entering or leaving the removed set.
    This description follows from the product formula, uniformly over the choice of the move times, since the error over at most $\nu$ whole steps is $O(1/\nu)$ on the fixed graph, and the partial steps at the moves contribute $O(\abs{\mathcal{M}}/\nu)$ for fixed terminal values.
    The integral inequality thus follows by Riemann sums.

    Finally, we bound the value of $\mathcal{R}_s$ at $\theta_1=\dots=\theta_{\abs{\mathcal{M}}}=1$ by its $L^2$ norm.
    Diagonalizing the finitely many real symmetric generators on the intervening intervals, we see that, as a function of any one $\theta_k$ with the others fixed, $\mathcal{R}_s$ is a linear combination of at most $M_0$ exponentials with real exponents in $[-L_0,L_0]$, for fixed $M_0$ and $L_0$.
    On any fixed nondegenerate subinterval of $[0,1]$, the $L^2$ norm of such a combination controls its value at $1$ with a uniform constant.
    Indeed, the combination solves a monic linear differential equation of order $M_0$ with constant coefficients, whose characteristic roots are the exponents, padded with zeros.
    Normalizing the vector of its derivatives of orders $0,\dots,M_0-1$ at zero to have Euclidean norm one, the roots and the initial data range over a compact set, on which the solutions depend continuously; hence, the $L^2$ norm on the subinterval has a positive minimum by uniqueness, while the value at one is bounded.
    Since the expression of $\mathcal{R}_s$ in terms of matrix exponentials extends analytically outside the simplex, we may apply this estimate successively, from the last time backwards, on a product of $\abs{\mathcal{M}}$ disjoint ordered nondegenerate intervals inside the simplex.
    At the resulting common final time, all of the evolution precedes the path: the initial bits on $U$ are fixed to $\vec{a}$, the final bits on $U\setminus\set{i,j}$ to $\vec{b}$, and the other time lines pass through unchanged.
    This gives exactly the polynomial in parentheses in~\eqref{II-V:wm:pathbound}.
\end{proof}

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=1.0, >=stealth]
        \draw[->] (-0.9,0) -- (-0.9,4.2) node[midway, left] {time};
        \foreach \x in {0,1.5,3,4.5}
        {
            \draw[black!35, thick] (\x,0) -- (\x,4);
            \fill[black!60] (\x,0) circle (2pt);
            \fill[black!60] (\x,4) circle (2pt);
        }
        \draw[orange!85!black, line width=2.4pt, line join=round] (0,4) -- (0,1.2) -- (1.5,1.2) -- (1.5,2.0) -- (3,2.0) -- (3,2.8) -- (4.5,2.8) -- (4.5,4);
        \draw[->, thick] (0,1.2) -- (1.45,1.2);
        \draw[->, thick] (1.5,2.0) -- (2.95,2.0);
        \draw[->, thick] (3,2.8) -- (4.45,2.8);
        \node[below] at (0,-0.05) {$i$};
        \node[below] at (4.5,-0.05) {$j$};
        \node[above] at (0,4.05) {$x_i$};
        \node[above] at (4.5,4.05) {$x_j$};
    \end{tikzpicture}
    \caption{The sequence of moves used in the proof of Lemma~\ref{II-V:wm:coefficient}, in the representation by time lines of the proof of Lemma~\ref{II-V:wm:path}, for a path from $i$ to $j$ with two interior sites of bit zero.
    Time runs upward, each arrow is a move transferring one unit along an edge, and the highlighted path, along which the two copies differ, runs through the intervals of occupation one and joins the output variables $x_i$ and $x_j$.}
    \label{II-V:wm:fig path}
\end{figure}

The simplest sequences of moves follow a single path in $G$, and they give a lower bound on the Rayleigh difference in terms of two coefficients of the symbol.

\begin{lemma}
    \label{II-V:wm:coefficient}
    Let $\mathcal{P}$ be a simple path in $G$ from $i$ to $j$ with $\abs{\mathcal{P}}$ edges, and write $F_K=F_{00}+F_{10}x_i+F_{01}x_j+F_{11}x_ix_j$.
    Then, for all sufficiently small $s$ and all real arguments,
    \begin{equation}
        \Delta_{ij}F_K\ge cs^{\abs{\mathcal{P}}}\parentheses[\big]{F_{10}^2+F_{01}^2},
    \end{equation}
    where $c>0$ depends on $G$ and $\mathcal{P}$.
\end{lemma}

\begin{proof}
    Take the sites of $\mathcal{P}$ as $U$, with initial bits one at $i$, zero at $j$, and arbitrary bits at the interior sites, and send one unit along each edge of $\mathcal{P}$ towards $j$; see Figure~\ref{II-V:wm:fig path}.
    At an interior site with bit one, the outgoing move must precede the incoming one, and at an interior site with bit zero, the incoming move must precede the outgoing one; these conditions can be met, since they orient a path on the set of moves.
    The final interior bits then agree with the initial ones, and the only strand is the chosen path.
    Summing the expressions inside the square in~\eqref{II-V:wm:pathbound} over the interior bits gives $F_{10}$, so that the Cauchy--Schwarz inequality yields the required bound for $F_{10}^2$.
    Reversing the path gives the bound for $F_{01}^2$.
\end{proof}

\subsection{Ordering the moves}
\label{II-V:wm:ordering}

To apply Lemma~\ref{II-V:wm:path} in general, we need to turn a prescribed collection of moves into a legal sequence that produces a single path.

\begin{lemma}
    \label{II-V:wm:order}
    Consider a directed multigraph of moves that is connected after ignoring directions, with initial occupations in $\set{0,2}$ and prescribed final occupations in $\set{0,1,2}$ that are odd at exactly two distinct sites $i$ and $j$.
    Assume that the net inflow of moves at each site equals its final minus its initial occupation.
    Then, after possibly deleting some pairs of opposite moves, the moves can be ordered into a legal sequence that produces a single path, as in Lemma~\ref{II-V:wm:path}, and still visits every site.
\end{lemma}

\begin{proof}
    We first find a legal order.
    To this end, we execute legal moves among the remaining ones until none is possible.
    If some moves remain, then all remaining moves out of full sites, that is, sites of occupation two, end at full sites.
    Summed over the full sites, the remaining net inflow is nonpositive by the prescribed final occupations, so that no remaining move enters this set from outside, and every full site is balanced.
    Exchanging the roles of particles and holes, the same holds for the empty sites, and no moves remain between sites of occupation one.
    Thus, every remaining component with edges is balanced, and either entirely full or entirely empty.
    Since the initial and final occupations differ, at least one move has been executed, and by connectedness, each remaining component was touched by an executed move.
    Immediately before its last such touch, all of its sites except the touched one were already at their present occupations, and the touched site had occupation one.
    At that time, we insert an Euler circuit of the remaining component, starting at the touched site, which carries one particle if the component is empty, and is traversed backwards by a hole if it is full.
    This executes the remaining moves of the component and returns to the same occupations, and such insertions for all components give a legal order.

    Next, we reduce the number of strands, that is, of components of the union of the moves and the joining segments, to one.
    If there is more than one, we choose a pair of moves in different strands that share a site and are closest in the order; such a pair exists by connectedness.
    The two moves can be made consecutive by commuting moves on disjoint sites.
    Indeed, the partial order generated by the chronological order at each site has no element strictly between them, since a chain through such an element would contain a closer pair in distinct strands, and a covering pair of a finite partial order can be placed consecutively in a linear extension.
    These commutations preserve every pairing at a site.
    At a shared site, the first move ends an interval of occupation one and the second begins the next one, since the moves belong to different strands; thus, the occupation goes from one to zero or two and back to one.
    If the two moves share only one site, interchanging their order is legal and joins the two strands by switching their pairings there.
    If they share both sites, the moves are opposite, and we delete both, continuing the intervals of occupation one through the two sites; this again joins the strands, because the two cut strands are connected to one another at both ends of the deleted edge.
    Neither site is lost, since its occupation before the pair is one while the initial occupations are even, and the remaining moves are still connected after ignoring directions, as the joined strands show.
    Iterating, we reduce the number of strands to one.
\end{proof}

\subsection{Proof of the stability estimate}
\label{II-V:fl:proof}

We now prove Proposition~\ref{II-V:fl:gate}.

\begin{proof}[Proof of Proposition~\ref{II-V:fl:gate}]
    We begin with the symbol of $K$ itself.
    The path expansion in the proof of Lemma~\ref{II-V:wm:path} gives all Rayleigh inequalities for $F_K$ in the output variables by passage to the limit.
    Moreover, all entries of $K$ between patterns with the same number of occupied sites are positive, as one sees by expanding the exponential, since the transpositions along the edges of a connected graph generate all permutations, and transpositions of equal bits can be omitted.
    Hence, $F_K$ is stable by Lemma~\ref{II-V:wm:criterion}.

    Next, we select the Rayleigh inequalities to be tested for the perturbed symbol.
    We orient every edge of $D$ with nonzero flow in the direction of the flow, and we include both orientations of every edge with zero flow.
    We test the pairs $(i,j)$ with $b_i=0$ and $b_j=1$ such that there is a directed path from $i$ to $j$; these pairs connect $U$.
    Indeed, in the directed graph of strongly connected components, each source contains a site with $b_i=0$ and each sink a site with $b_j=1$.
    This is clear from the nonconstancy of $\vec{b}$ if there is a single component, and otherwise, a source has negative and a sink positive total net inflow, since no edge with zero flow joins two components.
    For an arrow $u\to v$, a directed walk from such a zero site through the arrow to such a one site has ends forming a tested pair, and each of $u$ and $v$ is joined to the end with the opposite bit, which proves connectedness.

    For a tested pair $(i,j)$, we choose a simple directed path $\mathcal{P}$ from $i$ to $j$.
    We place $2\abs{\phi_e}$ arrows in the direction of the flow on each edge $e$ with nonzero flow and one arrow in each direction on each edge with zero flow, so that there are $2n$ arrows, and we remove one arrow along every step of $\mathcal{P}$.
    The remaining multigraph still contains every edge of $D$, and its net inflows take the occupations $2\vec{a}$ to $2\vec{b}$, with the occupations at $i$ and $j$ replaced by one.
    Lemma~\ref{II-V:wm:order} therefore provides a sequence of moves as in Lemma~\ref{II-V:wm:path}, with at most $2n-\abs{\mathcal{P}}$ moves, and Lemma~\ref{II-V:wm:path} yields
    \begin{equation}
        \abs{\mathcal{Q}_{\vec{b}}}\le Cs^{-n+\abs{\mathcal{P}}/2}\sqrt{\Delta_{ij}F_K},
        \qquad
        \mathcal{Q}_{\vec{b}}\coloneqq\prod_{r\in U\setminus\set{i,j}}x_r^{b_r}\sum_{\vec{z}}x^{\vec{z}}g_{\vec{a}\cup\vec{z}}(y),
    \end{equation}
    where $\vec{z}$ ranges over the bit patterns outside $U$.
    Complementing the occupations and reversing all arrows gives the same bound for the polynomial $\mathcal{Q}_{\bar{\vec{b}}}$ defined with $\bar{\vec{a}}$ and $\bar{\vec{b}}$.
    Since $b_i=0$ and $b_j=1$, the symbol of the perturbed matrix is
    \begin{equation}
        F'\coloneqq F_{(I+\delta s^nM)K}=F_K+\delta s^n\parentheses[\big]{x_j\mathcal{Q}_{\vec{b}}+x_i\mathcal{Q}_{\bar{\vec{b}}}},
    \end{equation}
    so that its Rayleigh difference for the pair $(i,j)$ differs from that of $F_K$ by
    \begin{equation}
        \delta s^n\parentheses[\big]{F_{10}\mathcal{Q}_{\vec{b}}+F_{01}\mathcal{Q}_{\bar{\vec{b}}}}+\delta^2s^{2n}\mathcal{Q}_{\vec{b}}\mathcal{Q}_{\bar{\vec{b}}}.
    \end{equation}
    By Lemma~\ref{II-V:wm:coefficient} and the bound above, the absolute value of this change is at most $C(\abs{\delta}+\delta^2)\Delta_{ij}F_K$, so that all tested Rayleigh differences remain nonnegative for small $\abs{\delta}$.

    We now check that the entries of the perturbed matrix between patterns with the same number of occupied sites remain positive.
    For this, we need a sequence of at most $n$ legal exchanges that takes $\vec{a}$ to $\vec{b}$.
    We delete the directed cycles of the flow, keeping the multiplicities of the remaining arrows, and execute legal exchanges along the arrows until none is possible.
    At that point, all remaining arrows out of occupied sites end at occupied sites; the required net inflow there is nonpositive, so that no arrow enters the occupied sites from outside, and every occupied site is balanced, so that, by acyclicity, no arrows remain among the occupied sites.
    The same conclusion holds for the empty sites, so that no arrows remain at all, which proves the claim.
    Now, every nonzero entry of $MK$ is an entry of $K$, and if $k$ exchanges are needed to realize it, then it is $O(s^k)$.
    Appending the sequence just constructed realizes the corresponding entry of $(I+\delta s^nM)K$ with at most $k+n$ exchanges, so that the entry of $K$ there is at least $cs^{k+n}$.
    Therefore, all the required entries remain positive for small $\abs{\delta}$, and when $U=V$, Lemma~\ref{II-V:wm:criterion} proves stability.

    Suppose now that $U\ne V$.
    We fix real values of all variables other than the output variables of $U$.
    The argument at a generic root in the proof of Lemma~\ref{II-V:wm:criterion} again gives all Rayleigh inequalities within $U$ for $F'$.
    To see that the Rayleigh differences do not vanish identically for generic values of the other variables, we set exactly $\abs{V}-1$ variables other than the tested pair to one and all others to zero; the coefficients of the two variables of the tested pair are then positive, and the constant term is zero.
    Hence, by taking limits, $F'$ is stable, or identically zero, as a polynomial in the output variables of $U$, for every such specialization.

    Let $\zeta$ be a variable other than the output variables of $U$, fix all remaining variables generically, and write $F_K=f_0+\zeta f_1$ and $F'=f'_0+\zeta f'_1$.
    For the polynomials $f_k$ in the output variables of $U$, denote by $\lambda_k$ the coefficient of $x^U$ and by $\lambda_{k,r}$ the coefficient of $x^{U\setminus\set{r}}$, and similarly for $f'_k$.
    The vector with entries $w_r\coloneqq\lambda_0\lambda_{1,r}-\lambda_1\lambda_{0,r}$ is nonnegative, by the mixed Rayleigh inequalities for $F_K$ applied to the coefficient of $\prod_{u\in U\setminus\set{r}}x_u^2$.
    It is also nonzero for generic values of the remaining variables: setting exactly $\abs{V}-\abs{U}$ of them to one and the others to zero, the coefficients $\lambda_0$ and $\lambda_{1,r}$ are positive, while $\lambda_{0,r}=0$ by homogeneity.
    The perturbation leaves $\lambda_0$ and $\lambda_1$ unchanged and acts on this vector by $I+\delta s^nM$ in the sector of $U$ with one empty site, so that $\sum_rw'_r>0$ for small $\abs{\delta}$, since $M$ is a partial permutation.
    On the lines $x_U=x^0+\theta\vec{d}$ with $\vec{d}$ positive and sufficiently close to the all-ones vector, this means that the leading coefficient of the Wronskian of $f'_0$ and $f'_1$ is positive; indeed, for $\vec{d}$ equal to the all-ones vector, its coefficient of degree $2\abs{U}-2$ equals $\lambda_0\sum_r\lambda'_{1,r}-\lambda_1\sum_r\lambda'_{0,r}=\sum_rw'_r$, since the contributions of degree $\abs{U}-1$ from the base point cancel in this expression.
    By the argument with rational functions in the proof of Lemma~\ref{II-V:wm:criterion}, the imaginary part of $f'_0/f'_1$ has a constant sign throughout the product of upper half-planes in the output variables of $U$, and the Wronskian just computed shows that this sign is positive; here, $f'_1$ is stable by a limit, and no real combination $f'_0+vf'_1$ vanishes identically since $\sum_rw'_r>0$.
    Taking real boundary values along lines with arbitrary positive directions, we obtain the mixed Rayleigh inequalities, and the argument at a generic root then gives all Rayleigh inequalities for $F'$, and hence its stability.

    Finally, we turn to the rotation.
    Denote by $X$, $Y$, and $Z$ the Pauli matrices.
    Conjugation by $U_*$ maps $X$, $Y$, and $Z$ to $Z$, $X$, and $Y$, respectively, so that the exchange on an edge $\set{i,j}$ becomes $(Z_iZ_j+X_iX_j)/2$.
    Adding $\abs{E}I/2$ to the rotated generator makes it entrywise nonnegative, and its off-diagonal terms flip the two bits on an edge, which connects each parity sector, as one sees by eliminating the leaves of a spanning tree.
    The rotated matrix $M$ is real and preserves parity, since $\overline{U_*}=U_*X$ and $M$ commutes with the simultaneous complement.
    Every nonzero entry of this rotated matrix changes the bits on a subset of $U$ of even size, and it can thus be realized by at most $\abs{U}-1\le n$ such flips along a spanning tree of $D$.
    By the exponential series, the entries of the rotated $K$ within a parity sector are of order $s^k$, where $k$ is the minimal number of flips connecting the two patterns.
    Therefore, the entries of the rotated $s^nMK$ are bounded by a constant times the corresponding entries of the rotated $K$, and decreasing $c$ proves the proposition.
\end{proof}

\subsection{Filtration by cost}
\label{II-V:fl:filtration}

We close this section by organizing local matrices according to their cost, which prepares the Lie-algebraic arguments of the next two sections.
Let $\mathcal{F}_0\coloneqq\set{0}$, and for $k\ge1$, let $\mathcal{F}_k$ be the real span of the matrices of the form~\eqref{II-V:fl:unit} that admit a flow of cost at most $k$.
A single exchange $A_e$ belongs to $\mathcal{F}_1$.
On a connected finite graph, the union of the spaces $\mathcal{F}_k$, together with the scalar matrices, spans all real matrices that preserve the number of occupied sites and commute with the simultaneous complement of all bits.
Indeed, with $U=V$, any two patterns with the same number of ones admit an integer flow on a spanning tree; hence, after subtracting the common entry on the two constant patterns, all entries of such a matrix are accounted for by matrices of the form~\eqref{II-V:fl:unit}.

The next lemma shows that the filtration is compatible with products and commutators, and that the double commutators of a local matrix with the exchange generator have a lower cost than general products would suggest.

\begin{lemma}
    \label{II-V:fl:bracket}
    If two matrices of the form~\eqref{II-V:fl:unit}, with flows of costs $n$ and $n'$, have intersecting supports, then their product lies in $\mathcal{F}_{n+n'}$.
    Consequently, $[\mathcal{F}_n,\mathcal{F}_{n'}]\subseteq\mathcal{F}_{n+n'}$, and $M^k\in\mathcal{F}_{kn}$ for a local matrix $M$ of cost $n$.
    Moreover, such a matrix satisfies
    \begin{equation}
        \label{II-V:fl:drop}
        M^2\in\mathcal{F}_n
        \qquad\text{and}\qquad
        [M,[M,A_G]]\in\mathcal{F}_{2n}.
    \end{equation}
\end{lemma}

\begin{proof}
    For a product of two such matrices with intersecting supports, the choice of the transition of the first factor determines which of the two complementary transitions of the second factor can apply, by agreement at a common site.
    If the choices are consistent on the intersection, the product is a single pair of complementary transitions on the union of the supports, whose input and output are nonconstant, since they restrict to the input of the first factor and the output of the second, respectively.
    Adding the two flows, with one of them reversed if the complementary transition is used, gives a flow on the connected union of cost at most $n+n'$ by~\eqref{II-V:fl:cost}.
    Inconsistent choices give zero, and matrices with disjoint supports commute.
    This proves the assertions about products, commutators, and powers.

    We now prove~\eqref{II-V:fl:drop}.
    Write $M$ as in~\eqref{II-V:fl:unit}.
    Its square vanishes unless $\vec{b}=\vec{a}$ or $\vec{b}=\bar{\vec{a}}$, in which cases it is the projection onto the patterns $\vec{a}$ and $\bar{\vec{a}}$.
    This projection has a zero flow on a spanning tree of $U$, of cost $\abs{U}-1\le n$, so that $M^2\in\mathcal{F}_n$; moreover, for an edge $e$ meeting $U$, the products $M^2A_e$ and $A_eM^2$ have cost at most $n+1$.
    Next, consider $MA_eM$ acting on the pattern $\vec{a}$ on $U$.
    If $e$ lies within $U$, the exchange must map $\vec{b}$ to $\vec{a}$ or to $\bar{\vec{a}}$ for the last factor to act.
    In the former case, the product equals $M$.
    In the latter case, it maps $\vec{a}$ to $\bar{\vec{b}}$, and $\bar{\vec{a}}$ to $\vec{b}$, where $\bar{\vec{b}}$ is obtained from $\vec{a}$ by the same exchange; this transition has cost at most $\abs{U}-1$ on a spanning tree containing $e$, with unit flow on $e$ and zero flow elsewhere.
    If $e$ has exactly one endpoint in $U$, the exchange changes the number of occupied sites in $U$, so that it cannot map $\vec{b}$ to $\vec{a}$ and must map it to $\bar{\vec{a}}$.
    The input at the endpoint outside $U$ is then forced, and the resulting transition on the enlarged support is again the exchange across $e$ with prescribed bits at the other sites, together with its complement; its cost is at most $\abs{U}\le n+1$, by adding $e$ to a spanning tree.
    All remaining cases give zero.
    Since $n+1\le2n$ and the edges that do not meet $U$ commute with $M$, expanding the double commutator proves~\eqref{II-V:fl:drop}.
\end{proof}

The filtration allows us to exponentiate the exchange generator together with many corrections at once.

\begin{corollary}
    \label{II-V:wm:filter}
    Let $\mathcal{F}\coloneqq\bigcup_k\mathcal{F}_k$, and choose a basis $(M_l)$ of $\mathcal{F}$ consisting of matrices of the form~\eqref{II-V:fl:unit}, adapted to the filtration, in which each $M_l$ comes with a flow of cost $n_l$ equal to the level at which it enters the filtration.
    There exist $s_0,c>0$ such that, for all $s\in(0,s_0)$ and all real $v_l$ with $\abs{v_l}<c$, the matrix
    \begin{equation}
        \label{II-V:wm:multi}
        \exp\parentheses[\Big]{sA_G+\sum_lv_ls^{n_l}M_l}
    \end{equation}
    is a product of matrices of the form $(I+\delta s'^nM')e^{s'A_G}$ as in Proposition~\ref{II-V:fl:gate}, so that its symbol is stable and it has the positivity properties of that proposition.
    Moreover, $\mathcal{F}+\R I$ consists of all real matrices that preserve the number of occupied sites and commute with the simultaneous complement of all bits.
\end{corollary}

\begin{proof}
    The last assertion was shown before Lemma~\ref{II-V:fl:bracket}.
    For the first, we form the product
    \begin{equation}
        P(s,u)\coloneqq\prod_{l=1}^{N_{\mathcal{F}}}\parentheses[\big]{I+u_ls^{n_l}M_l}e^{sA_G/N_{\mathcal{F}}},
        \qquad N_{\mathcal{F}}\coloneqq\dim\mathcal{F},
    \end{equation}
    in a fixed order.
    For $u$ in a fixed small real ball, every factor is of the form in Proposition~\ref{II-V:fl:gate}, with $s'=s/N_{\mathcal{F}}$ and $\delta=N_{\mathcal{F}}^{n_l}u_l$.
    The logarithm of $P(s,u)$ near $s=0$ has a convergent power series, and by the Baker--Campbell--Hausdorff formula and Lemma~\ref{II-V:fl:bracket}, which gives $M_l^r\in\mathcal{F}_{rn_l}$, the coefficient of $s^k$ in this series belongs to $\mathcal{F}_k$.
    Thus,
    \begin{equation}
        \log P(s,u)-sA_G=\sum_ls^{n_l}\Psi_l(s,u)M_l,
    \end{equation}
    with $\Psi$ analytic, even at $s=0$, and vanishing for $u=0$.
    At $u=0$, the derivative of the left-hand side with respect to $u_l$ is $s^{n_l}M_l+O(s^{n_l+1})$, so that the Jacobian matrix of $\Psi$ in $u$ at the origin, ordered by increasing cost, is triangular with identity diagonal blocks.
    The analytic inverse function theorem therefore solves $\Psi(s,u)=v$ with $u$ in the prescribed ball, for all small $s$ and $v$.

    It remains to check that stability and positivity are preserved under composition.
    In the symbol of a product, a pair consisting of an output variable of one factor and the corresponding input variable of the next is contracted by identifying both with a new variable and retaining only the coefficient of its first power; the two allowed assignments of bits are complementary in the convention~\eqref{II-V:wm:symbol}.
    Identification of variables, differentiation, and specialization to zero preserve stability or produce the zero polynomial~\cite{wagner2011multivariate}, and the latter is excluded by the positivity of the coefficients of all outputs.
    Both positivity properties follow by multiplication.
\end{proof}

\section{Positive durations in graded Lie algebras}
\label{II-V:ctrl:sec}

To use the stability estimates of Section~\ref{II-V:wm:sec}, we must approximate an evolution on a large torus by a product of local evolutions.
Successive factors on overlapping sets produce commutators, and canceling a commutator by reversing an evolution would require a negative duration, for which Section~\ref{II-V:wm:sec} provides no stability estimate.
This obstruction is not an artifact of our method: product formulas of Trotter--Suzuki type of order higher than two necessarily involve negative durations~\cite{sheng1989solving,suzuki1991general}.
In this section, which is purely algebraic, we show how to cancel errors of either sign by varying the generators slightly over many factors of positive duration, in a finite-dimensional graded setting that abstracts the situation of Section~\ref{II-V:ki:sec}.
The main result is Proposition~\ref{II-V:ctrl:main}.
Its proof borrows the point of view of geometric control theory: the generators of the factors play the role of controls, a fixed leading term plays the role of a drift, and the logarithm of a product plays the role of the endpoint of a controlled trajectory.

\subsection{Setting and main result}
\label{II-V:ctrl:setting}

Let $\mathfrak{r}\ge2$ be an integer, and let $\mathfrak{g}=\bigoplus_{k=1}^{\mathfrak{r}}\mathfrak{g}_k$ be a finite-dimensional real graded Lie algebra, truncated after degree $\mathfrak{r}$, that is, $[\mathfrak{g}_k,\mathfrak{g}_l]\subseteq\mathfrak{g}_{k+l}$, where $\mathfrak{g}_{k+l}=\set{0}$ if $k+l>\mathfrak{r}$.
Such an algebra is nilpotent, and all groups below are the simply connected nilpotent groups with the indicated Lie algebras, in which the Baker--Campbell--Hausdorff formula is a finite sum.
We take products in chronological order from left to right; reversing the order gives the convention for operators acting on column vectors.
We fix a \textbf{drift} $\mathcal{A}\in\mathfrak{g}_1$, and for $1\le i\le\mathfrak{r}$, we set
\begin{equation}
    \mathfrak{d}_i\coloneqq\bigoplus_{k\ge i}\mathfrak{g}_k,
    \qquad
    \mathfrak{d}_i^-\coloneqq\bigoplus_{i\le k<\mathfrak{r}}\mathfrak{g}_k,
    \qquad
    \mathfrak{j}_{i-1}\coloneqq[\mathcal{A},\mathfrak{d}_i]+[\mathfrak{d}_i,\mathfrak{d}_i],
\end{equation}
where brackets of subspaces denote linear spans; note that $\mathfrak{j}_{i-1}\subseteq\mathfrak{d}_{i+1}$.
Our standing assumption is that, for each $i<\mathfrak{r}$, the space $\mathfrak{g}_i$ has a basis of elements $U$ satisfying
\begin{equation}
    \label{II-V:ctrl:null}
    [U,[U,\mathcal{A}]]=0.
\end{equation}

Fix $1\le i\le\mathfrak{r}$, a duration $\theta_0>0$, an element $\mathcal{B}\in\mathfrak{j}_{i-1}$, and an open neighborhood $\mathcal{O}$ of zero in $\mathfrak{d}_i^-$.
An \textbf{elementary factor} is an element $\exp\parentheses{\theta_0(\mathcal{A}+\mathcal{B}+u)}$ of the group with $u\in\mathcal{O}$, and we call $u$ its \textbf{control}.
For a finite product of elementary factors, with total duration $\Theta$, the \textbf{normalized logarithm} is its logarithm divided by $\Theta$.

\begin{proposition}
    \label{II-V:ctrl:main}
    For every $\zeta\in\mathfrak{j}_{i-1}\cap\mathfrak{g}_{\mathfrak{r}}$, there is a finite product of elementary factors whose normalized logarithm equals $\mathcal{A}+\zeta$, and at which the differential of the normalized logarithm with respect to the controls is onto
    \begin{equation}
        \label{II-V:ctrl:directions}
        \mathfrak{d}_i^-+\parentheses{\mathfrak{j}_{i-1}\cap\mathfrak{g}_{\mathfrak{r}}}.
    \end{equation}
    In particular, the controls can be chosen to depend real-analytically on the target in a neighborhood of $\mathcal{A}+\zeta$ in the affine space $\mathcal{A}+\mathfrak{d}_i^-+(\mathfrak{j}_{i-1}\cap\mathfrak{g}_{\mathfrak{r}})$.
    Moreover, if each elementary factor carries an additional term $\mathcal{E}(u)\in\mathfrak{g}_{\mathfrak{r}}$ in its exponent, then the same controls change the normalized logarithm only by the average of $\mathcal{E}(u)$ over the factors of the product.
\end{proposition}

The main difficulty is a one-sided error produced by the drift.
If one moves a distance $x$ along a control direction $U$, waits, and returns, then during the wait the drift is conjugated to
\begin{equation}
    e^{x\operatorname{ad}_U}\mathcal{A}=\mathcal{A}+x[U,\mathcal{A}]+\frac{x^2}{2}[U,[U,\mathcal{A}]]+\cdots,
\end{equation}
and the quadratic term has the same sign for the two choices $\pm x$, so that it cannot be averaged out.
In the language of geometric control theory, a bracket such as $[U,[U,\mathcal{A}]]$, which contains the drift once and a control an even number of times, is a bad bracket in the sense of Sussmann~\cite{sussmann1987general}, a potential obstruction to steering in all directions.
Condition~\eqref{II-V:ctrl:null} removes these brackets along the chosen basis directions, and in the quotient used below, the remaining terms involving the drift are squarefree in the coordinates of an excursion and can be averaged to zero.

We prove Proposition~\ref{II-V:ctrl:main} by descending induction on $i$.
First, since $\mathfrak{g}_{\mathfrak{r}}$ is central, terms of degree $\mathfrak{r}$ in the exponents add exactly, which proves the last assertion; for the same reason, we may ignore $\mathcal{E}$ and replace $\mathcal{B}$ by $\mathcal{B}-\zeta$, which reduces the proposition to the case $\zeta=0$.
When $i=\mathfrak{r}$, we have $\mathfrak{j}_{\mathfrak{r}-1}=\set{0}$ and $\mathfrak{d}_{\mathfrak{r}}^-=\set{0}$, and there is nothing to prove.
For the induction step, we first construct a product whose differential is onto the required space (Lemma~\ref{II-V:ctrl:surjective}).
We then pass to a quotient in which the normalized logarithms of products along closed loops of the controls of degree $i$ commute, and show that the drift lies in the relative interior of the convex hull of these logarithms (Lemma~\ref{II-V:ctrl:interior}).
Combining the two, we reach the drift exactly in the quotient, and the induction hypothesis at $i+1$ takes care of the rest.

\subsection{A product with surjective differential}
\label{II-V:ctrl:surjective section}

Throughout the induction step, we write $\mathfrak{d}\coloneqq\mathfrak{d}_i$, $\mathfrak{d}^-\coloneqq\mathfrak{d}_i^-$, and $\mathfrak{s}\coloneqq\mathfrak{d}^-+\mathfrak{j}_{i-1}$, which coincides with the space~\eqref{II-V:ctrl:directions} since the components of $\mathfrak{j}_{i-1}$ of degree below $\mathfrak{r}$ lie in $\mathfrak{d}^-$.

\begin{lemma}
    \label{II-V:ctrl:surjective}
    The logarithm of every product of elementary factors with total duration $\Theta$ lies in $\Theta\mathcal{A}+\mathfrak{s}$.
    Moreover, there is a product $\Pi_0$ of elementary factors, with arbitrarily small controls whose components of degree $i$ sum to zero, at which the differential of the logarithm with respect to the controls is onto $\mathfrak{s}$; this remains true after appending any fixed product of elementary factors.
\end{lemma}

\begin{proof}
    The first assertion follows from the Baker--Campbell--Hausdorff formula, since $\mathcal{B}+u\in\mathfrak{s}$ for every control $u$, and $[\mathcal{A},\mathfrak{s}]$ and $[\mathfrak{s},\mathfrak{s}]$ are contained in $[\mathcal{A},\mathfrak{d}]+[\mathfrak{d},\mathfrak{d}]\subseteq\mathfrak{s}$.

    For the second assertion, fix $\mathcal{X}\coloneqq\theta_0(\mathcal{A}+\mathcal{B}+u)$, take $\mathfrak{r}$ identical elementary factors $e^{\mathcal{X}}$, and vary the control of each of them independently.
    Translating the differential to the identity by right multiplication with the inverse of the product, we obtain, by differentiating the exponential series, the span of the spaces
    \begin{equation}
        e^{k\operatorname{ad}_{\mathcal{X}}}\,\frac{e^{\operatorname{ad}_{\mathcal{X}}}-1}{\operatorname{ad}_{\mathcal{X}}}\,\mathfrak{d}^-,
        \qquad0\le k<\mathfrak{r}.
    \end{equation}
    This span equals the span of the spaces $(\operatorname{ad}_{\mathcal{X}})^k\mathfrak{d}^-$, $0\le k<\mathfrak{r}$, since the power series $(e^z-1)^k(e^z-1)/z$, $0\le k<\mathfrak{r}$, span the same space as $e^{kz}(e^z-1)/z$ and have leading terms $z^k$ modulo $z^{\mathfrak{r}}$.
    In particular, the range contains $\mathfrak{d}^-$ and $[\mathcal{X},\mathfrak{d}]$, as degree $\mathfrak{r}$ is central.

    Next, we concatenate one such product for $u=0$ and one for each element of a small multiple of a basis of $\mathfrak{d}^-$.
    Concatenation keeps all of these directions, since for each new product, the preceding adjoint transformation changes a vector of $\mathfrak{d}$ by a sum of vectors in the preceding spaces $[\mathcal{X},\mathfrak{d}]$, which are already in the range.
    Varying $u$ then gives $[\mathfrak{d},\mathfrak{d}]$, and hence also $[\mathcal{A},\mathfrak{d}]$, since $\mathcal{B}\in\mathfrak{d}$.
    Consequently, the range is $\mathfrak{s}$, and since $\mathfrak{s}$ is invariant under the adjoint actions involved, the logarithm has an invertible differential that preserves this range.
    Finally, taking all initial choices small enough, we may append elementary factors that cancel the sum of the components of degree $i$ of the controls, and the surjectivity persists under any fixed continuation.
    We call the resulting product $\Pi_0$.
\end{proof}

\subsection{Closed products modulo an ideal}
\label{II-V:ctrl:closed}

We now pass to a quotient in which the contributions of the controls of degree $i$ can be computed explicitly.
Write $\mathfrak{u}\coloneqq\mathfrak{g}_i$, $\mathfrak{f}\coloneqq\mathfrak{d}_{i+1}$, and $\mathfrak{f}^-\coloneqq\mathfrak{d}_{i+1}^-$.
In the Lie algebra generated by $\mathcal{A}$ and $\mathfrak{d}$, the subspace $\mathfrak{j}_i=[\mathcal{A},\mathfrak{f}]+[\mathfrak{f},\mathfrak{f}]$ is an ideal; for instance, for $u\in\mathfrak{u}$ and $v\in\mathfrak{f}$, both terms of the Jacobi identity
\begin{equation}
    [u,[\mathcal{A},v]]=[[u,\mathcal{A}],v]+[\mathcal{A},[u,v]]
\end{equation}
lie in $\mathfrak{j}_i$.
We work in the quotient by $\mathfrak{j}_i$ and use the same symbols for images.
There, $\mathfrak{f}$ is abelian and commutes with $\mathcal{A}$, and the operators $\Phi_x\coloneqq\operatorname{ad}_x|_{\mathfrak{f}}$, $x\in\mathfrak{u}$, commute with each other.
We fix a basis $U_1,\dots,U_{\dim\mathfrak{u}}$ of $\mathfrak{u}$ as in~\eqref{II-V:ctrl:null}, write $\Phi_j\coloneqq\Phi_{U_j}$, and identify $\mathfrak{u}$ with $\R^{\dim\mathfrak{u}}$ through this basis.
If $\dim\mathfrak{u}=0$, then $\mathfrak{d}_i=\mathfrak{d}_{i+1}$, and the induction step is trivial, so we assume that $\dim\mathfrak{u}>0$.

We consider products of elementary factors whose controls have the form $\dot x(\theta)+v(\theta)$, where $x:[0,\Theta]\to\mathfrak{u}$ is a continuous path with $x(0)=x(\Theta)=0$ and $v(\theta)\in\mathfrak{f}^-$, and where $\dot x$ and $v$ are constant on the successive intervals of length $\theta_0$.
We call such products \textbf{closed}.
In the quotient, their normalized logarithms lie in $\mathcal{A}+\mathfrak{f}$, so that they commute with each other; hence, concatenating closed products averages their normalized logarithms, with weights proportional to their durations.

\begin{lemma}
    \label{II-V:ctrl:interior}
    In the quotient by $\mathfrak{j}_i$, the drift $\mathcal{A}$ lies in the relative interior of the closed convex hull of the normalized logarithms of closed products with $\int_0^\Theta v(\theta)\,\rmd\theta=0$, within the affine space
    \begin{equation}
        \label{II-V:ctrl:affine}
        \mathcal{A}+[\mathcal{A},\mathfrak{u}]+[\mathfrak{u},\mathfrak{u}]+[\mathfrak{u},\mathfrak{f}]=\mathcal{A}+\mathfrak{j}_{i-1}
        \qquad\text{modulo }\mathfrak{j}_i.
    \end{equation}
\end{lemma}

The proof rests on an explicit formula for the normalized logarithm of a closed product.
We write the path in the group as $e^{\Psi(\theta)}e^{x(\theta)}$, with $\Psi(\theta)$ in the abelian space $\R\mathcal{A}+\mathfrak{f}$ and $\Psi(0)=0$.
For the path $g(\theta)$ in the group with $g'=g\cdot(\mathcal{A}+\mathcal{B}+\dot x+v)$, we then obtain
\begin{equation}
    \label{II-V:ctrl:ode}
    \rmd\Psi=\parentheses[\big]{e^{\operatorname{ad}_x}\mathcal{A}+e^{\Phi_x}(\mathcal{B}+v)}\,\rmd\theta+\Upsilon(x)\,\rmd x,
    \qquad
    \Upsilon(x)\,\rmd x\coloneqq\sum_{k\ge0}\frac{\Phi_x^k[x,\rmd x]}{(k+2)\,k!},
\end{equation}
since the coefficient of $\dot x$ that remains after differentiating $e^x$ is $e^{\operatorname{ad}_x}-(e^{\operatorname{ad}_x}-1)/\operatorname{ad}_x$.
As $x(\Theta)=0$, the logarithm of the product is $\Psi(\Theta)$.
Moreover, the exterior derivative of the one-form $\Upsilon$ is
\begin{equation}
    \label{II-V:ctrl:curvature}
    \rmd\Upsilon(x)(U_j,U_k)=e^{\Phi_x}[U_j,U_k],
\end{equation}
as one checks term by term using the identity $\Phi_j[x,U_k]-\Phi_k[x,U_j]=\Phi_x[U_j,U_k]$ and the commutation of the operators $\Phi_j$; all series here are finite.

Next, we reduce the formula~\eqref{II-V:ctrl:ode} to a finite list of moments.
Let $\lambda$ be a large positive number, and set $z\coloneqq x/\lambda$.
For a multi-index $\alpha$, write $z^\alpha\coloneqq\prod_jz_j^{\alpha_j}$ and $\Phi^\alpha\coloneqq\prod_j\Phi_j^{\alpha_j}$, and for $\abs{\alpha}\le\mathfrak{r}$, consider the \textbf{occupation moments} and \textbf{control moments}
\begin{equation}
    o_\alpha\coloneqq\frac1\Theta\int_0^\Theta z^\alpha\,\rmd\theta
    \qquad\text{and}\qquad
    \nu_\alpha\coloneqq\frac1\Theta\int_0^\Theta z^\alpha v(\theta)\,\rmd\theta,
\end{equation}
so that $o_0=1$; we restrict to controls with $\nu_0=0$.
We use paths made of \textbf{excursions}, each of which goes along a path to a point, possibly dwells there or runs around a rectangular circuit there several times, and returns along the reverse path; excursions can be concatenated, see Figure~\ref{II-V:ctrl:fig excursions}.
\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=1.9, >=stealth]
        \draw[->, black!60] (-1.4,0) -- (1.5,0) node[right] {$z_j$};
        \draw[->, black!60] (0,-1.3) -- (0,1.5) node[above] {$z_k$};
        \foreach \x in {-1,-0.3333,0.3333,1} \foreach \y in {-1,-0.3333,0.3333,1}
            \fill[black!40] (\x,\y) circle (1.3pt);
        \draw[thick, <->] (0.05,0.02) -- (0.95,0.32);
        \fill[orange!85!black] (1,0.3333) circle (2.6pt);
        \node[right] at (1.05,0.3333) {dwell};
        \draw[thick, <->] (-0.02,0.06) -- (-0.32,0.95);
        \draw[orange!85!black, thick] (-0.3333,1) rectangle (-0.0833,1.25);
        \draw[orange!85!black, thick, ->] (-0.3333,1) -- (-0.18,1);
        \node[right] at (-0.05,1.2) {circuit};
    \end{tikzpicture}
    \caption{Two excursions in the scaled coordinates $z$ of two controls, over a product grid.
    The first travels to a point of the grid, dwells there, and returns along the same path; the second runs around a small square at a point of the grid many times before returning.
    Reversing the orientation of the square reverses its contribution to the area moments and preserves its occupation moments.}
    \label{II-V:ctrl:fig excursions}
\end{figure}

For $j<k$, we also consider the \textbf{area moments}
\begin{equation}
    S^{jk}_\alpha\coloneqq\frac{1}{\lambda\Theta}\sum_{\text{circuits in the $(j,k)$-plane}}\int z^\alpha\,\rmd x_j\wedge\rmd x_k,
\end{equation}
with oriented areas.
The out-and-back parts of the excursions contribute nothing to the integral of the one-form $\Upsilon$, and by~\eqref{II-V:ctrl:curvature} and Stokes' formula, the contribution of the circuits to $\Psi(\Theta)/\Theta$ is
\begin{equation}
    \label{II-V:ctrl:area}
    \lambda\sum_{j<k}\sum_\alpha\frac{\lambda^{\abs{\alpha}}}{\alpha!}S^{jk}_\alpha\,\Phi^\alpha[U_j,U_k].
\end{equation}
Expanding also the first term of~\eqref{II-V:ctrl:ode} in powers of $z$, we see that the normalized logarithm of a closed product is an affine function of its moments.

We now describe the moments that closed products can achieve.
Fix a symmetric product grid in $[-1,1]^{\dim\mathfrak{u}}$ with at least $\mathfrak{r}+1$ distinct nodes in each coordinate, give its points equal positive weights, and denote by $o^*$ the resulting occupation moments.
By successive univariate interpolation, the monomials $z^\alpha$ with $\abs{\alpha}\le\mathfrak{r}$ are linearly independent as functions on the grid.
We claim that the closed convex hull of the moments of closed products contains a neighborhood of $(o^*,0,0)$, within the affine space $\set{o_0=1,\nu_0=0}$, whose size does not depend on $\lambda$ for large $\lambda$.

To see this, we first let the path dwell at the points of the grid, in the coordinates $z$.
We travel to and from each point at a sufficiently small speed, rounding the travel durations up to multiples of $\theta_0$ and adjusting the speeds accordingly, and we let the dwelling durations tend to infinity.
Varying the proportions of these dwells realizes a neighborhood of $o^*$, by the linear independence just noted.
Similarly, small independent choices of $v$ at the points of the grid realize all small control moments with $\nu_0=0$: we assign to each point a small vector mass, with total mass zero, and divide it by the positive time fraction of the point to obtain its control; for integer numbers of dwells, we approximate the desired proportions and divide by the actual fractions, so that the average of $v$ remains exactly zero.
This proves the claim when all area moments vanish.

For the area moments, we take, for each coordinate plane and each point of the grid, a small square of side $\eta$ in the coordinates $z$ with a corner at the point.
As $\eta\downarrow0$, the normalized averages of the monomials over the area of the square tend to their values at the point, so that we may fix $\eta>0$ so small that these vectors still span the space of moments.
We run around the corresponding squares in the coordinates $x$ at a fixed small speed, again rounding each side duration up to a multiple of $\theta_0$, and we repeat each circuit many times before returning, with $v=0$.
In the limit, the contribution of such a circuit to the area moments in its plane is the vector of area averages times a scalar whose absolute value is bounded below uniformly in large $\lambda$, since the area of the square is $\eta^2\lambda^2$ and its period is of order $\lambda$.
Reversing the circuit reverses this contribution and preserves all of its occupation moments.
Allocating a small fixed positive weight to each pair of opposite circuits and varying the difference of their weights, we obtain a neighborhood of zero in all area coordinates.
The occupation moments displaced by these fixed weights are absorbed by the dwells at the grid, since the moments of the circuits are uniformly bounded and the weights may be chosen small enough.
This proves the claim.

\begin{proof}[Proof of Lemma~\ref{II-V:ctrl:interior}]
    In the quotient, we write
    \begin{equation}
        \mathcal{B}=[\mathcal{A},\xi]+\sum_{j<k}b_{jk}[U_j,U_k]+\sum_j\Phi_jy_j,
        \qquad\xi=\sum_j\xi_jU_j\in\mathfrak{u},\quad y_j\in\mathfrak{f},
    \end{equation}
    which is possible by~\eqref{II-V:ctrl:affine}.
    Whenever an element of $\mathfrak{f}$ used as a control is subsequently acted on by at least one operator $\Phi_j$, we may project it to degrees below $\mathfrak{r}$, since the component of degree $\mathfrak{r}$ is central.

    We choose the occupation moments of the grid, with its weights multiplied by
    \begin{equation}
        1+\sum_j\frac{\xi_jz_j}{\lambda\,\E_*[z_j^2]},
    \end{equation}
    where $\E_*$ denotes the uniform average over the grid.
    For large $\lambda$, these are positive weights with sum one; the mean of $x$ is $\xi$, and all squarefree moments of degree at least two vanish.
    The multilinear map $(u_1,\dots,u_k)\mapsto\operatorname{ad}_{u_1}\cdots\operatorname{ad}_{u_k}\mathcal{A}$ on $\mathfrak{u}$ is symmetric, since $[\mathfrak{u},\mathfrak{u}]\subseteq\mathfrak{f}$ commutes with $\mathcal{A}$ and with $\mathfrak{f}$ in the quotient, and by~\eqref{II-V:ctrl:null}, it vanishes on tuples of basis vectors with a repeated index.
    Therefore, the average of $e^{\operatorname{ad}_x}\mathcal{A}$ is $\mathcal{A}+[\xi,\mathcal{A}]$, which cancels the first term of $\mathcal{B}$, and for the same reason, the average of $e^{\Phi_x}[\mathcal{A},\xi]$ is $[\mathcal{A},\xi]+\Phi_\xi[\mathcal{A},\xi]$.

    Next, we choose the area moments $S^{jk}_\alpha\coloneqq-b_{jk}o_\alpha/\lambda$, which by~\eqref{II-V:ctrl:area} cancel the entire contribution of the second term of $\mathcal{B}$.
    Starting from zero, we then update the control moments according to the rules
    \begin{align}
        \nu_{\alpha+\vec{e}_j}&\leftarrow\nu_{\alpha+\vec{e}_j}-(\alpha_j+1)\,o_\alpha y_j/\lambda
        &&(\abs{\alpha}<\mathfrak{r},\ 1\le j\le\dim\mathfrak{u}),\\
        \nu_{\vec{e}_j}&\leftarrow\nu_{\vec{e}_j}-\xi_j[\mathcal{A},\xi]/\lambda
        &&(1\le j\le\dim\mathfrak{u}),
    \end{align}
    using only the components of degree below $\mathfrak{r}$ of these vector moments.
    In the sum $\sum_\alpha\lambda^{\abs{\alpha}}\Phi^\alpha\nu_\alpha/\alpha!$, the first additions cancel the average of $\sum_je^{\Phi_x}\Phi_jy_j$, and the second cancel the remaining term $\Phi_\xi[\mathcal{A},\xi]$.
    Therefore, the normalized logarithm equals $\mathcal{A}$, and every chosen moment differs from the center $(o^*,0,0)$ of the available neighborhood by $O(1/\lambda)$.

    Finally, the linear part of the map from moments to normalized logarithms given by~\eqref{II-V:ctrl:ode} spans the directions of the affine space~\eqref{II-V:ctrl:affine}: the first control moments give $[\mathfrak{u},\mathfrak{f}]$, the zeroth area moments give $[\mathfrak{u},\mathfrak{u}]$, and the first occupation moments give $[\mathfrak{u},\mathcal{A}]$ modulo $[\mathfrak{u},\mathfrak{f}]$.
    Since the chosen moments lie well inside the available neighborhood for large $\lambda$, this shows that $\mathcal{A}$ lies in the relative interior of the set described in the lemma.
\end{proof}

\subsection{Completion of the induction}
\label{II-V:ctrl:completion}

We now combine Lemmas~\ref{II-V:ctrl:surjective} and~\ref{II-V:ctrl:interior} to complete the induction step.

\begin{proof}[Proof of Proposition~\ref{II-V:ctrl:main}]
    Let $\mathcal{L}_0$ be the normalized logarithm of the product $\Pi_0$ of Lemma~\ref{II-V:ctrl:surjective} in the quotient by $\mathfrak{j}_i$.
    Choosing the appended factors of that lemma so that they also cancel the sum of the components of the controls in $\mathfrak{f}^-$, we see that $\mathcal{L}_0$ lies in the affine space~\eqref{II-V:ctrl:affine}.
    By the surjectivity in Lemma~\ref{II-V:ctrl:surjective}, varying $\Pi_0$ among products whose controls of degree $i$ sum to zero attains every nearby value in~\eqref{II-V:ctrl:affine}; to see this, we first vary the full logarithm and then impose the fixed coordinate of degree $i$, the controls of higher degree being allowed to have a nonzero average in this step.

    For a small fraction $\rho\in(0,1)$, the element $(\mathcal{A}-\rho\mathcal{L}_0)/(1-\rho)$ lies in the relative interior of Lemma~\ref{II-V:ctrl:interior}, so that it can be approximated by finite convex combinations of normalized logarithms of closed products.
    Concatenating integer numbers of copies of these products, we realize arbitrarily close duration fractions, and we use a fraction close to $\rho$ for copies of $\Pi_0$.
    We then adjust all copies of $\Pi_0$ identically by a small amount to reach $\mathcal{A}$ exactly in the quotient; this is possible because the normalized logarithms of closed products commute there and the reserved fraction is bounded away from zero.
    Varying one reserved copy independently keeps the full differential onto $\mathfrak{s}$.

    The resulting product has normalized logarithm $\mathcal{A}+\mathcal{B}'$ with $\mathcal{B}'\in\mathfrak{j}_i$.
    Using a local analytic right inverse of its differential, we can realize $\mathcal{A}+\mathcal{B}'+u'$ for every sufficiently small $u'\in\mathfrak{d}_{i+1}^-$, including any prescribed coordinate of degree $\mathfrak{r}$.
    We now regard this entire product as a new elementary factor, of its own fixed duration, and apply the induction hypothesis at $i+1$, which yields the normalized logarithm $\mathcal{A}$.
    Finally, varying the original controls of one constituent product independently preserves the surjectivity onto $\mathfrak{s}$, since translations and the logarithm have invertible differentials in these directions and the right inverse was taken in the open set where the differential is onto.
    This completes the induction and proves Proposition~\ref{II-V:ctrl:main}.
\end{proof}

\section{Products of local stable matrices}
\label{II-V:ki:sec}

We now combine the stability estimates of Section~\ref{II-V:wm:sec} with the algebraic result of Section~\ref{II-V:ctrl:sec}.
The outcome is an approximation of the exponential of the exchange generator on a torus of columns, corrected by words of higher order, by a product of local matrices with stable symbols and positive durations, to any prescribed order (Proposition~\ref{II-V:ki:synthesis}).
In Section~\ref{II-V:sl:comparison}, this product will serve as the reference for the vacancy-free transfer across a slab.
The order of approximation is arbitrary but fixed, so that the size of the ordinary components can be chosen first and the order of approximation afterwards.

Throughout this section, $V$ is a torus of $\Z^{d-1}$, the lattice of columns, and $A\coloneqq\sum_eA_e$ is the exchange generator of Section~\ref{II-V:wm:sec}, the sum running over the nearest-neighbor edges of $V$.
Words and the matrices $M(W)$ are as in Section~\ref{II-V:fl:sec}.

\begin{proposition}
    \label{II-V:ki:synthesis}
    Let $\mathfrak{r}\ge1$ be an integer, and consider
    \begin{equation}
        \label{II-V:ki:target}
        \exp\parentheses[\Big]{sA+\sum_Ws^{\abs{W}}v_WM(W)},
    \end{equation}
    where $W$ ranges over the words with connected supports and lengths at most $\mathfrak{r}$, and the real coefficients $v_W$ are invariant under the translations by a fixed period.
    For all sufficiently small $v_W$, there is a product of local matrices whose Taylor coefficients in $s$ at $s=0$ agree with those of~\eqref{II-V:ki:target} through order $\mathfrak{r}$.
    This product has a fixed finite period, a bounded number of layers of factors with disjoint supports, and factors of bounded support, independently of the size of $V$, and the same product works on all sufficiently large tori compatible with its period.
    Every factor is analytic in $(s,v)$ near $(0,0)$ and equals the identity at $s=0$, and for small $s>0$, it has a stable symbol and nonnegative entries after the rotation of Proposition~\ref{II-V:fl:gate}, with a positive entry between the two patterns without occupied sites.
\end{proposition}

The proof has three steps.
We first set up a graded Lie algebra on a single torus of fixed size, in which the classes of local matrices satisfy the condition~\eqref{II-V:ctrl:null} of Section~\ref{II-V:ctrl:sec} (Section~\ref{II-V:ki:grading}).
We then show, by induction on the degree, that the exponential of the exchange generator is attained by products of local factors with positive durations in a regular way (Section~\ref{II-V:ki:induction}).
Finally, we pass from the graded algebra to actual matrices and from the fixed torus to larger ones (Section~\ref{II-V:ki:repetition}).

\subsection{A graded Lie algebra on a fixed torus}
\label{II-V:ki:grading}

For now, all computations take place on a single torus of columns whose side $Q$ is even, larger than $10(\mathfrak{r}+1)$, and divisible by the period of the coefficients $v_W$ in every direction.
On this torus, we use the spaces $\mathcal{F}_j$ of Section~\ref{II-V:fl:filtration}, with $\mathcal{F}_0=\set{0}$, and for each $j$, we complete a basis of $\mathcal{F}_{j-1}$ to a basis of $\mathcal{F}_j$ by matrices of the form~\eqref{II-V:fl:unit} with flows of cost $j$.
We set
\begin{equation}
    \mathfrak{g}\coloneqq\bigoplus_{j=1}^{\mathfrak{r}}\mathfrak{g}_j,
    \qquad
    \mathfrak{g}_j\coloneqq\mathcal{F}_j/\mathcal{F}_{j-1},
\end{equation}
with the bracket given by the commutator of matrices followed by passage to the quotient in the sum of the degrees, degrees above $\mathfrak{r}$ being set to zero.
By Lemma~\ref{II-V:fl:bracket}, this is a graded nilpotent Lie algebra.
Let $\mathcal{A}$ be the class of $A$ in degree one.
Since $[M,[M,A]]\in\mathcal{F}_{2n}$ by~\eqref{II-V:fl:drop} for a local matrix $M$ of cost $n$, its class in degree $2n+1$ vanishes, so that the selected basis elements $U$ of every degree satisfy
\begin{equation}
    \label{II-V:ki:double}
    [U,[U,\mathcal{A}]]=0
\end{equation}
in $\mathfrak{g}$; since this identity fails for the matrices themselves, we work in the graded algebra.

On a connected set $E'$ of at most $\mathfrak{r}$ edges, we allow as \textbf{elementary factors} the exponentials of
\begin{equation}
    \label{II-V:ki:allowed}
    \theta\mathcal{A}_{E'}+\sum_{j=1}^{\mathfrak{r}}\sum_U\theta^ju_UU,
    \qquad\theta>0,
\end{equation}
where $\mathcal{A}_{E'}$ is the sum of the classes of the exchanges on the edges of $E'$, $U$ ranges over the classes of the matrices of cost $j$ constructed on $E'$, and the real parameters $u_U$ vary in an open neighborhood of zero.
The corresponding actual matrices have the chosen representatives in their exponents, with $\theta$ replaced by $s\theta$.
By Corollary~\ref{II-V:wm:filter}, applied on $E'$, these matrices have the properties required in Proposition~\ref{II-V:ki:synthesis}; when a representative has a lower cost on $E'$ than its degree, its coefficient in the lower degree is still small, as one sees by expanding in a basis adapted to the filtration on $E'$, as in that corollary.

We work in the simply connected group of $\mathfrak{g}$, in exponential coordinates, where the multiplication is given by the finite Baker--Campbell--Hausdorff formula.
We say that an element of the group is \textbf{attained regularly} if it is a finite product of elementary factors at interior values of the parameters, at which the differential of the logarithm of the product with respect to the parameters is onto.
Such an element has an analytic family of realizations on a neighborhood, obtained by fixing all but a nonsingular set of parameters.
The products under consideration are preserved by the dilations $\operatorname{dil}_c$, $c>0$, which act by multiplication by $c^j$ in degree $j$, since $\operatorname{dil}_c$ maps the elementary factor~\eqref{II-V:ki:allowed} with duration $\theta$ to the one with duration $c\theta$ and the same parameters.

\subsection{Induction on the degree}
\label{II-V:ki:induction}

We now show that $\exp(\mathcal{A})$ is attained regularly, by induction on $r\in\set{1,\dots,\mathfrak{r}}$, in the quotients of $\mathfrak{g}$ retaining the degrees $1,\dots,r$.
For $r=1$, we take one factor per edge, with $\theta=1$ and the parameters of degree one in~\eqref{II-V:ki:allowed}, which include the spanning elements of degree one.
Suppose now that the assertion holds up to degree $r-1$, and denote by $\mathfrak{z}$ the central space of degree $r$ and by $\mathfrak{j}\coloneqq\mathfrak{z}\cap[\mathfrak{g},\mathfrak{g}]$ the part generated by brackets, the algebra being truncated at degree $r$.
Lifting a regular product of the lower quotient, with all parameters of degree $r$ equal to zero, we obtain, for $u$ small in the sum of the lower degrees, an analytic family of products with logarithm
\begin{equation}
    \label{II-V:ki:lift}
    \mathcal{A}+u+\mathcal{E}(u),\qquad\mathcal{E}(u)\in\mathfrak{j},
\end{equation}
since the only terms of degree $r$ come from brackets.
On a smaller ball of parameters, $\dbars{\mathcal{E}}\le C$ for some finite $C$.

Next, we show that the directions of $\mathfrak{j}$ can be reached as well.
For $\zeta\in\mathfrak{j}$, Proposition~\ref{II-V:ctrl:main}, applied with $i=1$, $\theta_0=1$, $\mathcal{B}=0$, and the smaller ball of parameters, provides a string of $N'$ factors $\exp(\mathcal{A}+u_l)$ with normalized logarithm $\mathcal{A}+\zeta$.
Replacing each of these factors by the product~\eqref{II-V:ki:lift} gives, by centrality, a product with logarithm
\begin{equation}
    N'\mathcal{A}+N'(\zeta+\bar{\mathcal{E}}),
    \qquad
    \bar{\mathcal{E}}\coloneqq\frac{1}{N'}\sum_l\mathcal{E}(u_l),\quad\dbars{\bar{\mathcal{E}}}\le C,
\end{equation}
which remains regular after projection to the degrees below $r$, since a single constituent product already has this property.
Applying $\operatorname{dil}_{1/N'}$, we obtain the logarithm $\mathcal{A}+y$ with $y\coloneqq N'^{1-r}(\zeta+\bar{\mathcal{E}})$.
If $\mathfrak{j}\ne\set{0}$, we take for $\zeta$ both signs of a sufficiently large multiple of each element of an orthonormal basis of $\mathfrak{j}$.
Then, every linear functional of norm one on $\mathfrak{j}$ takes both signs on the resulting vectors $y_l$, so that these vectors span $\mathfrak{j}$ and their convex hull contains zero in its relative interior.
We choose positive numbers $c_l$ with $\sum_lc_l^ry_l=0$ and $\sum_lc_l=1$, by taking $r$-th roots of positive convex weights and normalizing, and concatenate the products after the respective dilations $\operatorname{dil}_{c_l}$.
Their logarithms $c_l\mathcal{A}+c_l^ry_l$ commute, so that the concatenation has logarithm $\mathcal{A}$.
If $\mathfrak{j}=\set{0}$, we simply use~\eqref{II-V:ki:lift} at $u=0$.

The concatenation is also regular in the directions of $\mathfrak{j}$.
Indeed, the differentials obtained by varying the numbers $c_l$ with $\sum_lc_l$ fixed span $\mathfrak{j}$: otherwise, a nonzero functional would take a common value on the vectors $c_l^{r-1}y_l$, and averaging with the weights $c_l$ would show that this common value is zero, contradicting the fact that the vectors $y_l$ span $\mathfrak{j}$.
These variations have no components of lower degree, so that, together with the regularity in the lower degrees, they give a submersion onto the sum of the lower degrees and $\mathfrak{j}$, using only factors without explicit terms of degree $r$.

Finally, we append one factor of small positive duration $\theta$ on the support of each basis element of $\mathfrak{z}$, with all of its parameters initially zero.
With these parameters equal to zero, the combined logarithm still lies in the sum of the lower degrees and $\mathfrak{j}$, and it is close to $\mathcal{A}$, so that we can retune the preceding submersion to return it to $\mathcal{A}$.
The newly available parameters of degree $r$ then supply $\theta^r$ times each basis element of $\mathfrak{z}$ independently.
This proves regularity through degree $r$ and completes the induction.

\subsection{Actual matrices and periodic repetition}
\label{II-V:ki:repetition}

It remains to pass from the graded algebra to actual matrices, and from the torus of side $Q$ to larger tori.

\begin{proof}[Proof of Proposition~\ref{II-V:ki:synthesis}]
    For the finite product of actual matrices corresponding to the regular product of Section~\ref{II-V:ki:induction}, we take the logarithm near $s=0$ and expand it in powers of $s$ up to degree $\mathfrak{r}$, and we do the same for the target~\eqref{II-V:ki:target}.
    In either case, the coefficient of $s^j$ belongs to $\mathcal{F}_j$, since all exponents have this property and the commutator expansion preserves it by Lemma~\ref{II-V:fl:bracket}.
    In the chosen basis of $\mathcal{F}_{\mathfrak{r}}$, we divide each coordinate of the truncated logarithm by $s^k$ if the basis element has cost $k$, and the resulting functions are analytic through $s=0$.
    At $s=0$, the map from the parameters of the product to these normalized coordinates is exactly the graded logarithm of Section~\ref{II-V:ki:induction}, since only the leading coordinate of each cost remains, and the normalized coordinates of the target at $s=0$ and $v=0$ are those of $\mathcal{A}$.
    Since $\exp(\mathcal{A})$ is attained regularly, the analytic implicit function theorem matches these normalized coordinates for all small $s$ and $v$, by varying an independent set of parameters of the product.
    In particular, the logarithms, and hence the products themselves, have the same Taylor coefficients through order $\mathfrak{r}$, and the choices of the positive durations and of the neighborhoods in Corollary~\ref{II-V:wm:filter} remain valid by continuity.

    To pass to a larger torus compatible with the period $Q$, we repeat each factor on all of its translates by $Q$; these translates have disjoint supports at each step.
    To check the Taylor identity, we expand the logarithms again.
    A nonzero nested commutator requires the supports to meet at each bracket, so that a term of order $j$ is carried by a connected union of at most $j$ edges, also after substitution of the analytic parameters.
    Every such term lifts from the torus of side $Q$, uniquely up to translations by $Q$, and the expansion on the larger torus sums over precisely these lifts.
    To see that cancellations lift as well, we expand the local matrices in tensor products of the identity and three traceless one-site matrices.
    A nonconstant tensor product of diameter at most $\mathfrak{r}$ has a unique lift up to translations by $Q$ once one of its sites is chosen, while constant terms are multiplied by the number of translates of the fundamental domain.
    Consequently, an identity between these sums on the torus of side $Q$ remains an identity on every larger compatible torus, which proves Proposition~\ref{II-V:ki:synthesis}.
\end{proof}

\section{Transfer matrix on column bits}
\label{II-V:sl:transfer}

We now return to the model and read the auxiliary model of Section~\ref{II-V:ph:reduction} layer by layer.
In this section, we keep only the ordinary components without vacancies, and we call the resulting transfer the \textbf{vacancy-free transfer}; vacancies and exceptional contours are added in Section~\ref{II-V:sl:comparison}.
The vacancy-free transfer includes all ordinary components without vacancies, also those that are more frequent than a single vacancy.
The main results are Lemma~\ref{II-V:sl:reduction}, which shows that the vacancy-free transfer across an even number $n$ of layers is essentially $e^{n\mathcal{H}}$ for a generator $\mathcal{H}$ acting on the column bits alone, Lemma~\ref{II-V:sl:connected}, which shows that $\mathcal{H}$ is local, and Lemma~\ref{II-V:sl:generator lemma}, which identifies its leading term: $2\mathcal{H}=t^qA+O(t^{q+1})$, where $A$ is the exchange generator of Section~\ref{II-V:wm:sec} on the lattice of columns.
Throughout, we use the weights of the auxiliary model of Proposition~\ref{II-V:ph:exact}, the axis $d$ is vertical, and the columns form an even torus $V$ of dimension $d-1$.

\subsection{Bits and memories at a cut}
\label{II-V:sl:bits}

At each horizontal cut, we record the occupation $b_x$ of the vertical bond of column $x\in V$ that crosses the cut by the staggered bit
\begin{equation}
    u_x\coloneqq b_x\oplus(x_1+\dots+x_{d-1}\bmod2),
\end{equation}
where $\oplus$ denotes addition modulo two, as in Section~\ref{II-V:in:columns}.
Up to the staggering, these are the bits of the transfer matrix with which Lieb~\cite{lieb1967solution} solved the dimer problem.
We denote by $X_x$ the matrix that complements $u_x$, set $X\coloneqq\prod_{x\in V}X_x$, and denote by $\mathcal{N}$ the number operator, $\mathcal{N}\ket{u}\coloneqq(\sum_xu_x)\ket{u}$.

A site of type $d$ is covered by exactly one of its two vertical bonds, so that its incoming and outgoing bits are complementary.
Consequently, a complete vertical layer acts on the staggered bits as $X$, and two such layers act as the identity.
The two kinds of excitations of Section~\ref{II-V:in:columns} then act as follows; see Figure~\ref{II-V:in:fig excitations}.
At a vacancy, both physical bits vanish, so that a single vacancy in a pair of otherwise vertical layers sends the physical input zero to the output one if it lies in the first layer, and the input one to the output zero if it lies in the second; summing over the two possible heights gives $t^pX_x$.
Similarly, for a horizontal dimer on an edge $e=\set{x,y}$ of $V$, the two inputs that allow it have equal physical bits, and hence opposite staggered bits, and summing over its two possible heights gives $t^qA_e$, with $A_e$ as in Section~\ref{II-V:wm:sec}.
These identities concern a single isolated object in two otherwise vertical layers.

Ordinary components that span several layers require a memory.
We label a vacancy-free ordinary component by its shape, its horizontal dimers, and its position in $V$, denoted together by $\gamma$, and we fix a reference column of its shape.
We associate with $\gamma$ a set of $d_\gamma$ consecutive layers, namely the layers met by the shape together with one additional \textbf{padding} layer at each end.
We attach to $\gamma$ a variable $x_\gamma$, which is paid on each of these $d_\gamma$ layers, so that $x_\gamma^{d_\gamma}=t^{e_\gamma}$ at the actual weights, where $e_\gamma$ is the energy~\eqref{II-V:ph:component} of the component; the variable is the same for all starting heights.
At each cut, the \textbf{memory} at the reference column stores, for each $\gamma$, the set of ages in $\set{1,\dots,d_\gamma-1}$ of the copies of $\gamma$ in progress, the age being the number of layers read so far.
Each layer starts any new components, advances the old ones, and removes those that end there.
Configurations in which the minority sites of two distinct components intersect or are nearest neighbors are rejected.
On reading a layer, we test its sites against each other and against the preceding layer; every component with a site in the preceding layer is still known at this point, even at the boundary of a slab, thanks to its final padding layer.
Two components may overlap in their padding.
At a site of horizontal type, both vertical bits are zero, and the complementary rule applies elsewhere.
In particular, the dimension of the memory at each column is bounded.

Let $\mathbb{T}$ be the resulting one-layer transfer matrix, acting on the column bits together with the memories, let $\iota$ be the embedding of the column bits with empty memories, and let $\Pi_\emptyset\coloneqq\iota\iota^{\mathsf{T}}$.
On a vertical circle longer than every $d_\gamma$, the lists of ages determine all starting heights, so that $\operatorname{tr}\mathbb{T}^n$ is exactly the sum over vacancy-free configurations of height $n$.
On the full space,
\begin{equation}
    \label{II-V:sl:zero}
    \mathbb{T}(0)=\iota X\iota^{\mathsf{T}}
    \qquad\text{and}\qquad
    \mathbb{T}\mathcal{N}=(\abs{V}-\mathcal{N})\mathbb{T},
\end{equation}
where $\mathbb{T}(0)$ denotes $\mathbb{T}$ at vanishing variables.
Indeed, every component in progress costs a variable, and the two sites of a horizontal dimer carry one occupied bit on each side of the layer; the number operator ignores the memories.

\subsection{Generator on the column bits}
\label{II-V:sl:generator section}

Next, we eliminate the memories.
We work with formal power series in the variables $x_\gamma$ on the finite torus, and a statement through degree $j$ concerns the terms of total degree at most $j$.
By~\eqref{II-V:sl:zero}, $\mathbb{T}(0)^2=\Pi_\emptyset$, and we separate the spectral subspace of $\mathbb{T}^2$ that issues from the eigenvalue $1$, following the perturbation theory of Kato~\cite[Chapter~II]{kato1976perturbation}.

\begin{lemma}
    \label{II-V:sl:projection}
    There are real formal maps $\mathcal{W}_+$ and $\mathcal{W}_-$, and a matrix $\mathbb{T}_{\mathrm{b}}$ acting on the column bits, such that $\mathcal{W}_-\mathcal{W}_+=1$, the matrix $\Pi\coloneqq\mathcal{W}_+\mathcal{W}_-$ is a projection commuting with $\mathbb{T}$, and $\mathbb{T}\mathcal{W}_+=\mathcal{W}_+\mathbb{T}_{\mathrm{b}}$.
    Moreover, $\mathcal{W}_+(0)=\iota$ and $\mathcal{W}_-(0)=\iota^{\mathsf{T}}$.
\end{lemma}

\begin{proof}
    We take the coefficientwise integral of the resolvent of $\mathbb{T}^2$,
    \begin{equation}
        \Pi\coloneqq\frac{1}{2\pi\mathrm{i}}\oint_{\abs{z-1}=1/2}(z-\mathbb{T}^2)^{-1}\,\rmd z,
        \qquad\mathcal{D}\coloneqq\iota^{\mathsf{T}}\Pi\iota.
    \end{equation}
    The resolvent identity gives $\Pi^2=\Pi$ and $\Pi(0)=\Pi_\emptyset$, and $\Pi$ commutes with $\mathbb{T}$ and, by~\eqref{II-V:sl:zero}, with $\mathcal{N}$; its coefficients are real, being residues.
    We set $\mathcal{W}_+\coloneqq\Pi\iota\mathcal{D}^{-1}$, $\mathcal{W}_-\coloneqq\iota^{\mathsf{T}}\Pi$, and $\mathbb{T}_{\mathrm{b}}\coloneqq\mathcal{W}_-\mathbb{T}\mathcal{W}_+$, where the inverse exists since $\mathcal{D}(0)=1$, and $\mathcal{W}_-\mathcal{W}_+=1$ by direct multiplication.
    The difference $\Pi-\mathcal{W}_+\mathcal{W}_-$ is an idempotent with vanishing constant term, and its first nonzero coefficient would have a strictly smaller degree than every term of its square; hence, $\Pi=\mathcal{W}_+\mathcal{W}_-$, and the relation $\mathbb{T}\Pi=\Pi\mathbb{T}$ gives $\mathbb{T}\mathcal{W}_+=\mathcal{W}_+\mathbb{T}_{\mathrm{b}}$.
    Both maps preserve the number of occupied bits.
\end{proof}

The matrix $\mathbb{T}_{\mathrm{b}}$ still reverses the number of occupied bits, as $\mathbb{T}$ does by~\eqref{II-V:sl:zero}; taking a square root of its square, we obtain a generator that preserves this number.

\begin{lemma}
    \label{II-V:sl:reduction}
    There are real formal maps $\iota_+$ and $\iota_-$, and a real matrix $\mathcal{H}$ acting on the column bits, such that $\iota_+(0)=\iota$, $\iota_-(0)=\iota^{\mathsf{T}}$, $\mathcal{H}(0)=0$, $\iota_-\iota_+=1$, and $\iota_+\iota_-=\Pi$.
    The generator $\mathcal{H}$ commutes with $\mathcal{N}$ and with $X$, and for every even $n\ge2$,
    \begin{equation}
        \label{II-V:sl:slab}
        \mathbb{T}^n=\iota_+e^{n\mathcal{H}}\iota_-+\brackets[\big]{(1-\Pi)\mathbb{T}}^n,
    \end{equation}
    where the last term has total degree at least $n$, for all memories at the two ends.
\end{lemma}

\begin{proof}
    By~\eqref{II-V:sl:zero} and Lemma~\ref{II-V:sl:projection}, $\mathbb{T}_{\mathrm{b}}(0)=X$, and $\mathbb{T}_{\mathrm{b}}$ reverses the number of occupied bits.
    We set
    \begin{equation}
        \mathcal{Y}\coloneqq\mathbb{T}_{\mathrm{b}}(\mathbb{T}_{\mathrm{b}}^2)^{-1/2},
        \quad
        \mathcal{Q}\coloneqq(\mathcal{Y}X)^{1/2},
        \quad
        \mathcal{H}\coloneqq\frac12\mathcal{Q}^{-1}\log(\mathbb{T}_{\mathrm{b}}^2)\,\mathcal{Q},
        \quad
        \iota_+\coloneqq\mathcal{W}_+\mathcal{Q},
        \quad
        \iota_-\coloneqq\mathcal{Q}^{-1}\mathcal{W}_-,
    \end{equation}
    where each power and logarithm is defined by its series about the identity.
    The involution $\mathcal{Y}$ reverses the number of occupied bits, so that $\mathcal{Y}X$ and $\mathcal{Q}$ preserve it.
    Moreover, $X(\mathcal{Y}X)X=(\mathcal{Y}X)^{-1}$, so that $X\mathcal{Q}X=\mathcal{Q}^{-1}$ and $\mathcal{Q}X\mathcal{Q}^{-1}=\mathcal{Y}$.
    Since $\mathbb{T}_{\mathrm{b}}^2$ commutes with $\mathcal{Y}$ and with $\mathcal{N}$, conjugation gives $[\mathcal{H},X]=[\mathcal{H},\mathcal{N}]=0$.
    On the range of $\Pi$, the even power $\mathbb{T}^n$ is represented by $(\mathbb{T}_{\mathrm{b}}^2)^{n/2}$, which gives the first term of~\eqref{II-V:sl:slab}, while on the complementary subspace, the power has the indicated form, whose degree is at least $n$ since $(1-\Pi(0))\mathbb{T}(0)=0$ by~\eqref{II-V:sl:zero}.
\end{proof}

The generator $\mathcal{H}$ is local, in the following sense.
We give each label $\gamma$ the support consisting of the projection of its shape to $V$ and all columns within horizontal distance one.

\begin{lemma}
    \label{II-V:sl:connected}
    The supports of the variables in a nonzero monomial of $\mathcal{H}$ form a connected family under intersection, and the coefficient of the monomial acts only on the union of these supports, where it commutes with the number operator and with the simultaneous complement of all bits.
    The maps $\iota_\pm$ factor across separated families of supports.
    Moreover, every exponent of $x_\gamma$ in $\mathcal{H}$ is divisible by $d_\gamma$.
\end{lemma}

\begin{proof}
    For a given monomial, we set to zero all variables that do not occur in it.
    A vanishing variable forces the corresponding memories to be empty in every nonzero transition, so that the remaining one-layer matrix is a tensor product over separated families of supports, with an independent vertical transfer on the unused columns.
    For two such factors, the spectral projection of the squared transfer about $1$ is $\Pi_1\otimes\Pi_2$, since on every other summand, at least one of the squared factors has vanishing constant term.
    It follows that $\mathcal{W}_\pm$ and $\mathbb{T}_{\mathrm{b}}$ factor, and so do the roots about the identity.
    Thus, $\iota_\pm$ factor, and the logarithm gives $\mathcal{H}_1\otimes1+1\otimes\mathcal{H}_2$.
    This is the connectedness argument for effective Hamiltonians of Bravyi--DiVincenzo--Loss~\cite[Section~4.3]{bravyi2011schrieffer}.
    The commutation relations hold coefficientwise by Lemma~\ref{II-V:sl:reduction}.

    For the divisibility, note that, for each $z$, the resolvent $(z-\Pi_\emptyset)^{-1}$ of the constant term $\mathbb{T}(0)^2=\Pi_\emptyset$ is a linear combination of $1$ and $\Pi_\emptyset$.
    Expanding the resolvent in the proof of Lemma~\ref{II-V:sl:projection}, and then the inverses, roots, and logarithm on the column bits, we express each coefficient through products of the matrices $\iota^{\mathsf{T}}\mathbb{T}^j\iota$ and of constant matrices on the column bits, since each occurrence of $\Pi_\emptyset$ splits a product at $\iota\iota^{\mathsf{T}}$.
    Between two consecutive cuts with empty memories, a configuration contains only complete copies of each label, and each complete copy of $\gamma$ contributes $d_\gamma$ factors $x_\gamma$.
    Multiplication preserves this divisibility.
\end{proof}

For a fixed degree $j$, the coefficients of $\mathcal{H}$ therefore come from finitely many computations on sets of at most $Cj$ columns, up to translation, and the same argument with complete copies applies to $\iota^{\mathsf{T}}\iota_+$ and $\iota_-\iota$.
Finally, we identify the leading term of $\mathcal{H}$ at the actual weights $x_\gamma=t^{e_\gamma/d_\gamma}$.

\begin{lemma}
    \label{II-V:sl:generator lemma}
    At the actual weights, coefficientwise,
    \begin{equation}
        \label{II-V:sl:generator}
        2\mathcal{H}=t^qA+O(t^{q+1}),
        \qquad
        A=\sum_eA_e,
    \end{equation}
    where the sum runs over the nearest-neighbor edges $e$ of $V$.
\end{lemma}

\begin{proof}
    We sandwich~\eqref{II-V:sl:slab} between empty memories at an even separation $n=2l$.
    At order $q$, only a single horizontal dimer contributes, by Lemma~\ref{II-V:ph:gap}\ref{II-V:ph:gap transverse} and since the energies of vacancy-free components are integers.
    For large $l$, the last term of~\eqref{II-V:sl:slab} does not contribute at this order, and the coefficient of $t^q$ on the right-hand side is $2l$ times that of $\mathcal{H}$, plus a matrix independent of $l$.
    On the left-hand side, a fixed edge admits $l+O(1)$ placements of a horizontal dimer at each parity of the height, accounting for the padding, and the rule for two layers above shows that the coefficient of $t^q$ grows like $l$ times $A$.
    Comparing the slopes in $l$ proves~\eqref{II-V:sl:generator}.
\end{proof}

\section{Local norms of insertions}
\label{II-V:sl:norms}

The comparison of the auxiliary model with the reference products in Section~\ref{II-V:sl:comparison} is carried out in terms of local corrections, which we call insertions.
In this section, which is independent of the model, we introduce a norm for families of insertions and prove three estimates for it in the style of cluster expansions.
First, sums over products of insertions can be regrouped along their intersections, with a norm controlled by that of the individual insertions (Lemma~\ref{II-V:sl:rem-group}).
Second, the logarithmic derivative of a sum over disjoint insertions is again a sum of local terms (Lemma~\ref{II-V:sl:rem-heap}).
Third, and most importantly for the comparison, a sum over disjoint insertions that agrees with the identity to high order in an auxiliary parameter is small in the norm, uniformly in the size of the torus (Lemma~\ref{II-V:sl:rem-jet}).

\subsection{Insertions and their norm}
\label{II-V:sl:norm definition}

We consider a torus of sites, each of which carries a finite-dimensional space of states; in Section~\ref{II-V:sl:comparison}, a site represents a column within a slab, and its states are those of the column bits and memories.
Before the final contraction, each site has an incoming and an outgoing index, so that local operators are matrices.
An \textbf{insertion} is a matrix acting on a $\Box$-connected set $I$ of sites, called its \textbf{support}, which includes all sites at which the insertion checks a constraint; insertions with different labels may have the same support, see Figure~\ref{II-V:sl:fig insertions}.
\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.45]
        \foreach \x in {0,...,15} \foreach \y in {0,...,5} \draw[black!22] (\x,\y) rectangle (\x+1,\y+1);
        \fill[orange!35] (1,1) rectangle (4,2); \draw[thick] (1,1) rectangle (4,2);
        \fill[orange!35] (3,4) rectangle (4,5); \draw[thick] (3,4) rectangle (4,5);
        \fill[orange!35] (6,2) rectangle (7,4); \fill[orange!35] (7,3) rectangle (9,4);
        \draw[thick] (6,2) -- (7,2) -- (7,3) -- (9,3) -- (9,4) -- (6,4) -- cycle;
        \fill[black!30] (11,0) rectangle (14,3); \fill[black!30] (12,3) rectangle (13,5);
        \draw[thick] (11,0) -- (14,0) -- (14,3) -- (13,3) -- (13,5) -- (12,5) -- (12,3) -- (11,3) -- cycle;
        \node at (8,-0.8) {columns};
        \node[rotate=90] at (-0.8,3) {slabs};
    \end{tikzpicture}
    \caption{Sites of the lattice on which the insertions of the comparison live, one for each column within each slab, drawn for $d=2$, and the supports of a family of insertions with pairwise disjoint supports (shaded).
    A support may extend over several columns and several slabs, for instance for an insertion at the cut between two slabs or for an exceptional contour (dark).}
    \label{II-V:sl:fig insertions}
\end{figure}

To measure the size of a matrix $B$ acting on a set of sites, we expand it as follows.
In a local state space of dimension $k$, the $k^2$ products of the shift $\ket{j}\mapsto\ket{j+1\bmod k}$ and the clock $\ket{j}\mapsto e^{2\pi\mathrm{i}j/k}\ket{j}$, with exponents between $0$ and $k-1$, form a basis of the matrices, and for several sites, we use the tensor products of these bases.
We denote by $\dbars{B}_1$ the sum of the absolute values of the coefficients of $B$ in this basis; this norm is submultiplicative, and tensoring with identities preserves it.
For a family $g=(g_I)$ of insertions and $\rho>0$, we set
\begin{equation}
    \label{II-V:sl:rem-norm}
    \dbars{g}_\rho\coloneqq\sup_z\sum_{I\ni z}e^{\rho\abs{I}}\dbars{g_I}_1,
\end{equation}
where the supremum runs over all sites, and insertions with different labels on the same support count separately.
Finally, for a family $g$ of insertions on a finite torus, we consider the sum over families of insertions with pairwise disjoint supports,
\begin{equation}
    \label{II-V:sl:rem-gas}
    \mathscr{F}(g)\coloneqq\sum_{\mathcal{I}\text{ disjoint}}\ \prod_{I\in\mathcal{I}}g_I,
\end{equation}
in which the empty family contributes the identity.
These definitions apply equally to a single periodic row of sites.

\subsection{Regrouping products of insertions}
\label{II-V:sl:regrouping}

In applications, insertions arise as products of elementary pieces, such as the factors of the reference product or the local terms of an ordered exponential, and the pieces that intersect must be grouped together.
The following lemma, which is the estimate by rooted trees familiar from polymer expansions~\cite{kotecky1986cluster,fernandez2007cluster}, shows that this grouping is compatible with the norm~\eqref{II-V:sl:rem-norm}.

\begin{lemma}
    \label{II-V:sl:rem-group}
    Suppose that elementary insertions with supports $I$ have majorants $\lambda_I\ge0$, that the weight of a family of elementary insertions factors over the connected components of its intersection graph, and that the norm of the weight of each component is at most the product of the majorants of its elementary insertions.
    Sum discrete families once each, or integrate labeled $k$-tuples with the factor $1/k!$.
    If
    \begin{equation}
        \lambda\coloneqq\sup_z\sum_{I\ni z}\lambda_Ie^{(\rho+2)\abs{I}}
    \end{equation}
    is sufficiently small, then the sum over families of elementary insertions has the form~\eqref{II-V:sl:rem-gas} with $\dbars{g}_\rho\le C\lambda$.
    The same estimate holds for time-ordered exponentials of local matrices, with the integrated norms as majorants.
\end{lemma}

\begin{proof}
    For each connected component, we use the union of the supports of its elementary insertions as the support of the corresponding insertion.
    To bound the sum of the norms of the insertions whose supports contain a site $z$, we choose one of the elementary insertions containing $z$ as a root and sum over rooted spanning trees of the intersection graph, summing the children of each vertex as an unordered family with repetitions allowed.
    By induction on the height of the tree, the sum over the subtrees below a fixed elementary insertion $I$, omitting the weight of $I$ itself, is at most $e^{\abs{I}}$.
    Indeed, the sum of the weights of the possible children, times their bounds on subtrees, is at most
    \begin{equation}
        \sum_{J\cap I\ne\emptyset}\lambda_Je^{(\rho+1)\abs{J}}\le\lambda\abs{I},
    \end{equation}
    and the unordered sum is bounded by the exponential of this quantity.
    Summing over the root proves the claim.
    For a time-ordered exponential, we use the integral over all $k$ times divided by $k!$ and sort the intersecting matrices by time; matrices in distinct components commute, and their integrals factor.
\end{proof}

\subsection{Logarithmic derivatives}
\label{II-V:sl:logarithmic derivatives}

Next, we show that the logarithmic derivative of a sum over disjoint insertions is local.
The key tool is the inversion formula of Cartier and Foata~\cite{cartier1969problemes} for the monoid of words in which letters with disjoint supports commute, in the language of heaps of pieces of Viennot~\cite{viennot1989heaps}.

\begin{lemma}
    \label{II-V:sl:rem-heap}
    Let $F(w)\coloneqq\mathscr{F}(g(w))$, where the insertions $g_I(w)$ depend analytically on a complex parameter $w$ and are invariant under the translations by a fixed finite period.
    If $\dbars{g(w)}_{\rho+5}$ is sufficiently small, then $F(w)$ is invertible, and $F'(w)F(w)^{-1}$ is a sum of insertions whose norm~\eqref{II-V:sl:rem-norm} is at most $C\dbars{g'(w)}_{\rho+5}$, where $C$ depends only on the period and on $\rho$.
\end{lemma}

\begin{proof}
    Differentiating~\eqref{II-V:sl:rem-gas} marks one insertion.
    Denoting by $F_{\perp I}$ the sum~\eqref{II-V:sl:rem-gas} restricted to insertions whose supports are disjoint from $I$, we obtain
    \begin{equation}
        F'F^{-1}=\sum_Ig'_IF_{\perp I}F^{-1}.
    \end{equation}
    The Cartier--Foata inversion formula gives a direct bound on the supports of the terms of this sum.
    Namely, consider words in the letters $-g_J$, and identify two words when they differ by interchanging consecutive letters with disjoint supports.
    The sum over the resulting classes of words is $F^{-1}$: the possible first letters of a nonempty class have pairwise disjoint supports, and multiplication by $F$ cancels the class, as one sees by summing $(-1)^{\abs{\mathcal{I}}}$ over the subsets $\mathcal{I}$ of these first letters.
    With $F_{\perp I}$ on the left, the surviving classes are exactly those whose possible first letters all intersect $I$, so that every letter of such a class can be reached from $I$ through a chain of intersecting supports.

    It remains to bound this formal identity absolutely.
    We give each letter the scalar activity $c_J\coloneqq e^{(\rho+1)\abs{J}}\dbars{g_J}_1$, and for a set $Y$ of sites, we denote by $\Xi(Y)$ the sum~\eqref{II-V:sl:rem-gas} on $Y$ with the scalar activities $-c_J$.
    The total weight of the surviving classes, with letters replaced by their activities, is then $\Xi(Y\setminus I)/\Xi(Y)$, where $Y$ is the whole torus.
    For a site $z\in Y$,
    \begin{equation}
        \Xi(Y)=\Xi(Y\setminus\set{z})-\sum_{J\subseteq Y:\,z\in J}c_J\,\Xi(Y\setminus J).
    \end{equation}
    If $\sup_z\sum_{J\ni z}c_Je^{\abs{J}}<1-e^{-1}$, then dividing by $\Xi(Y\setminus\set{z})$ and deleting the remaining sites of each $J$ one by one, we find by induction that $1\le\Xi(Y\setminus\set{z})/\Xi(Y)\le e$.
    Thus, the ratio for the whole of $I$ is at most $e^{\abs{I}}$.
    The same induction, with absolute values, bounds these ratios when each $c_J$ is replaced by $\zeta c_J$ with $\abs{\zeta}\le1+\eta$, for a fixed small $\eta>0$, under our smallness assumption, so that the corresponding power series converge absolutely at $\zeta=1$.

    The resulting estimate roots the sum at the marked insertion $I$.
    To root it at an arbitrary site of the union of the supports, we sum over one cell of the period and translate.
    Compared with counting each term at a site of $I$, this counts it at most as many times as the size of its union times the size of the cell, and the extra factor is covered by the unit reserve of exponential weight in the activities $c_J$.
\end{proof}

\subsection{Taylor cancellation in the local norm}
\label{II-V:sl:taylor}

Finally, we show that agreement with the identity to high order in a parameter yields a small norm.
This is the mechanism by which the agreement of Taylor coefficients in Proposition~\ref{II-V:ki:synthesis} turns into quantitative bounds in Section~\ref{II-V:sl:comparison}.

\begin{lemma}
    \label{II-V:sl:rem-jet}
    Let $b\ge4$, and consider~\eqref{II-V:sl:rem-gas} with insertions that depend analytically on $w$ in the disk $\abs{w}\le b$ and are invariant under the translations by a fixed period, such that $\dbars{g(w)}_{\rho+12}$ is small throughout the disk.
    If the full matrix $F(w)$ agrees with the identity through degree $j\ge0$ at $w=0$, then $F(1)$ has a representation~\eqref{II-V:sl:rem-gas} of norm $O_{\rho,j}\parentheses[\big]{(2/b)^{j+1}}$, uniformly in the size of the torus.
\end{lemma}

\begin{proof}
    By Cauchy's formula on circles of radius $b/4$ centered on the circle $\abs{w}=b/2$, the sum of the norms of the derivatives $g'_I(w)$, rooted at a site, is at most $C/b$ there.
    By Lemma~\ref{II-V:sl:rem-heap}, the same bound holds for $F'F^{-1}$, with a reserve of exponential weight.
    In this operator, we collect equal basis strings and place each nonscalar string on a shortest connected support containing its sites with nonidentity factors, sharing ties equally, while we divide the scalar coefficient equally among all sites.
    This operation preserves a rooted bound at the cost of one unit of exponential weight.
    Indeed, an original support of size $k$ that produces a new support through a site $z$ contains a site within distance $k$ of $z$, there are at most $(2k+1)^d$ such sites, and a term of size $k$ has the reserve $e^k$.
    Scalar terms, in turn, are bounded by summing their original rooted norms and dividing by the volume.

    Since $F$ agrees with the identity through degree $j$, the collected coefficients of $F'F^{-1}$ vanish below degree $j$ by linear independence.
    Applying Cauchy's formula after collecting them, we therefore bound their rooted sum on the interval $[0,1]$ by $(C/b)(2/b)^j$, the sum of absolute values being taken under the contour integral, where the previous bound is uniform.
    Finally, we solve $F'=(F'F^{-1})F$ from $0$ to $1$, with $F(0)=1$, and apply Lemma~\ref{II-V:sl:rem-group} to the resulting ordered exponential.
\end{proof}

\section{Comparison on long slabs}
\label{II-V:sl:comparison}

We now compare the auxiliary model on a torus, perturbed as in Section~\ref{II-V:ph:identification}, with a reference product built from the local stable matrices of Section~\ref{II-V:ki:sec} and the vacancies.
The torus is cut into horizontal slabs whose height is chosen so that, within a slab, the exchanges between columns are weak, while the vacancy weight per column and slab is at most of the same order.
The main result is Proposition~\ref{II-V:sl:seams}: the partition function of the auxiliary model is the contraction of the reference product with a sum over disjoint insertions at its input bits, whose norm is smaller than the vacancy weight by a fixed power, up to a term of order $\abs{u}$ due to the perturbation.
Lemma~\ref{II-V:sl:rem-shifts} then rewrites these insertions as shifts of local variables in a multiaffine polynomial, which is the form used in Section~\ref{II-V:sl:pressure}.

\subsection{Scales and the reference product}
\label{II-V:sl:scales section}

We begin by fixing the scales and the reference product.
Fix $A_*\coloneqq p+2$ and an integer $E_{\mathrm{c}}>A_*+q+1$, which serves as an energy cutoff, and let $\mathcal{H}_<$ retain the monomials of $\mathcal{H}$ whose vacancy-free components have total energy at most $E_{\mathrm{c}}$, after substitution of the actual weights.
By Lemma~\ref{II-V:sl:connected}, these monomials form a finite list up to translation, and each coefficient is a real matrix on a bounded connected set of columns that preserves the number of occupied bits and commutes with the simultaneous complement.
After subtracting its common scalar on the two constant patterns, such a coefficient is a finite linear combination of matrices $M(W)$ of connected words.
Indeed, every pair of complementary matrix units on a connected support is of this form.
Starting from the prescribed input, we arrange unlike bits across each edge in turn, exchange them, and undo the arrangement before proceeding to the next edge, and finally we move to the prescribed output.
Each arrangement is possible since the sectors with a fixed number of occupied sites are connected, and by Section~\ref{II-V:fl:sec}, the resulting word allows only the chosen input and its complement.
A matrix on a single column is already scalar.
We let $k_0\ge1$ bound the lengths of the words required for this finite list.

Next, we choose $0<\epsilon<1/(k_0+1)$, and we let $h$ be a multiple of the side $L$ of the cells with
\begin{equation}
    \label{II-V:sl:scales}
    n=2h,
    \qquad
    h\asymp t^{-q+\epsilon},
    \qquad
    s\coloneqq ht^q,
    \qquad
    m\coloneqq ht^p\asymp t^\omega,
    \qquad
    \omega\coloneqq p-q+\epsilon>0.
\end{equation}
A \textbf{slab} consists of $n$ consecutive layers, and the periods of all tori below are multiples of the height of the slabs and of the fixed horizontal periods used in the constructions.
On a torus $V$ of columns, Lemma~\ref{II-V:sl:generator lemma} gives the leading term of
\begin{equation}
    \label{II-V:sl:scaled}
    n\mathcal{H}_<=c_{\mathrm{sc}}\,1+sA+\sum_Ws^{\abs{W}}v_WM(W),
    \qquad
    v_W=O\parentheses[\big]{ts^{1-\abs{W}}}=o(1),
\end{equation}
where the sum includes all translates of the words, and $c_{\mathrm{sc}}$ is the sum of the scalar terms, which are of order $st$ per column.
The coefficients $v_W$ tend to zero since $\abs{W}\le k_0$ and $\epsilon k_0<1$.

We now choose a finite order $\mathfrak{r}\ge k_0$ with $\epsilon(\mathfrak{r}+1)>A_*$, apply Proposition~\ref{II-V:ki:synthesis} to~\eqref{II-V:sl:scaled} without the scalar term, and restore the exponential of the scalar term as positive factors on the respective columns.
We denote the resulting product by $B$.
In the Taylor comparison in $s$, we hold $v_W$ and $c_{\mathrm{sc}}/s$ fixed, the latter being distributed over the columns.
The actual values lie in a compact subset of the allowed neighborhood of parameters for all small $t$, so the analytic factors, their inverses near the identity, and the finite pattern of the product can be used with uniform bounds.
The \textbf{reference transfer} across one slab is
\begin{equation}
    \label{II-V:sl:D}
    BD,
    \qquad
    D\coloneqq\bigotimes_{x\in V}(1+mX_x),
\end{equation}
where the vacancy field $D$ acts at the input of $B$.
We will compare the auxiliary model with this reference by insertions whose total weight through each site is smaller than $m$ by a fixed power; this includes the case $p=q$, in which $m=s$.
In this section, the insertions and the norm~\eqref{II-V:sl:rem-norm} of Section~\ref{II-V:sl:norms} refer to the lattice whose \textbf{sites} are the intersections of columns with slabs.

\subsection{Memories at slab boundaries}
\label{II-V:sl:memory section}

By Lemma~\ref{II-V:sl:reduction}, the vacancy-free transfer across a slab is $\iota_+e^{n\mathcal{H}}\iota_-$, up to a term that contributes only from degree $n$ on.
To compare it with the reference product, which acts on the column bits alone, we must remove the memories at the two boundaries of each slab.
We write $\delta\coloneqq\min_\gamma e_\gamma/d_\gamma>0$ for the smallest energy per layer of a vacancy-free ordinary component, and recall that $\Pi_\emptyset=\iota\iota^{\mathsf{T}}$ is the projection onto empty memories.
The first step is to realize the maps $\iota_\pm$ by local invertible factors.

\begin{lemma}
    \label{II-V:sl:rem-gauge}
    For every fixed $j$, there is a product $\mathcal{U}$ of a bounded number of layers of invertible local factors, each equal to the identity at vanishing variables, such that $\mathcal{U}\iota=\iota_+$ and $\iota^{\mathsf{T}}\mathcal{U}^{-1}=\iota_-$ through degree $j$.
\end{lemma}

\begin{proof}
    Suppose that the two identities hold below degree $k$, and consider a monomial of degree $k$ in the variables.
    Denote by $\Delta_{\mathrm{r}}$ and $\Delta_{\mathrm{l}}$ the discrepancies in the two identities at this monomial, measured as the target minus the current coefficient.
    If the supports of the variables of the monomial split into separated groups, then the restrictions of $\iota_\pm$ and of the local factors constructed so far factor over these groups, by the argument in the proof of Lemma~\ref{II-V:sl:connected}, and the discrepancies vanish by the induction hypothesis.
    For a remaining monomial, let $I$ be the union of the supports of its variables and $\iota_I$ the embedding with empty memories on $I$.
    The identity $\iota_-\iota_+=1$ gives $\iota_I^{\mathsf{T}}\Delta_{\mathrm{r}}+\Delta_{\mathrm{l}}\iota_I=0$, so that the local matrix
    \begin{equation}
        \mathcal{K}_I\coloneqq\Delta_{\mathrm{r}}\iota_I^{\mathsf{T}}-\iota_I\Delta_{\mathrm{l}}-\iota_I(\iota_I^{\mathsf{T}}\Delta_{\mathrm{r}})\iota_I^{\mathsf{T}}
    \end{equation}
    satisfies $\mathcal{K}_I\iota_I=\Delta_{\mathrm{r}}$ and $\iota_I^{\mathsf{T}}\mathcal{K}_I=-\Delta_{\mathrm{l}}$.
    We multiply $\mathcal{U}$ on the left by the exponential of $\mathcal{K}_I$ times this monomial, acting as the identity on the memories not named in the monomial.
    For fixed $k$, there are finitely many types of monomials up to translation, with bounded sets of columns, and we color their placements periodically into finitely many layers of disjoint factors.
    The order of these factors has no effect at degree $k$, and their restrictions still factor when the variables are separated, which proves the induction step.
\end{proof}

Let $\mathcal{H}^{[j]}$ be the Taylor polynomial of $\mathcal{H}$ through degree $j$ in the variables $x_\gamma$, and set $\mathcal{V}_j\coloneqq\exp(n\mathcal{H}^{[j]})$.
By Lemma~\ref{II-V:sl:connected}, every monomial of $\mathcal{H}^{[j]}$ is a product of weights of complete components, each of which is $O(t^q)$, with a coefficient supported on a bounded connected set; consequently, $\dbars{n\mathcal{H}^{[j]}}_\rho=O_j(s)$ for every fixed $\rho$.
By Lemma~\ref{II-V:sl:rem-gauge} and~\eqref{II-V:sl:slab}, for $n>j$,
\begin{equation}
    \label{II-V:sl:rem-neutral}
    \mathbb{V}\coloneqq(\mathcal{V}_j^{-1}\otimes1)\,\mathcal{U}^{-1}\mathbb{T}^n\mathcal{U}=\Pi_\emptyset
    \qquad\text{through degree }j,
\end{equation}
and the factors $\mathcal{U}$ and $\mathcal{U}^{-1}$ cancel between successive slabs in a periodic contraction.
The next lemma turns~\eqref{II-V:sl:rem-neutral} into a quantitative bound.

\begin{lemma}
    \label{II-V:sl:rem-neutral-bound}
    Given a fixed weight $\rho$, let $j$ be large enough.
    There is a linear isomorphism $\Phi$, acting site by site and mapping $\Pi_\emptyset$ to the identity, such that $\Phi(\mathbb{V})$ has a representation~\eqref{II-V:sl:rem-gas} of norm $o(t^{A_*})$.
\end{lemma}

\begin{proof}
    At a single site, let $\pi_0\coloneqq\ket{0}\bra{0}$ be the projection onto the empty memory, and let $\phi(C)\coloneqq C+\operatorname{tr}(\pi_0C)(1-\pi_0)$ on the matrices acting on the memory, with the identity map on the matrices acting on the column bit.
    Then, $\phi(\pi_0)=1$, and changing the plus sign to a minus sign gives the inverse of $\phi$.
    We apply $\Phi\coloneqq\bigotimes_x\phi_x$ after multiplying the actual one-layer matrices inside a slab; on a support of size $k$, both $\Phi$ and its inverse cost at most $C^k$ in the norm, and $\Phi$ turns the projection $\Pi_\emptyset$ in~\eqref{II-V:sl:rem-neutral} into the identity of~\eqref{II-V:sl:rem-gas}.

    Next, we multiply the weight of every vacancy-free component per layer by a complex parameter $w$.
    A complete component with label $\gamma$ has $O(n)$ placements through a given site and costs $t^{e_\gamma}w^{d_\gamma}$.
    A component cut by an end of the slab has $O(1)$ placements and costs at most $(t^\delta\abs{w})^l$ for its $l\ge1$ recorded layers, and no component meets both ends when $n>\max_\gamma d_\gamma$.
    The ages at the boundary specify the fragment, including a fragment that consists only of padding, and the ages at the two ends of the slab are open matrix indices.
    At the contraction, equal lists of ages at a common cut join the fragments uniquely, and no new start is chosen across a cut for a continuing component.
    In a specified configuration, the propagation of the bit in each column is a product of flips, identities, and matrix units, and its norm, together with that of the matrices at the memories of its ends, costs at most a constant per affected column, independently of $n$.
    We assign to each configuration its actual exclusion sites, so that configurations with disjoint supports are independent.

    To these terms we add the finitely many types of terms from $\mathcal{U}$ and $\mathcal{U}^{-1}$, one for each local factor minus the identity, and the time-ordered expansion of $\mathcal{V}_j^{-1}$, whose local integrated norm is controlled by $n$ times the sum of the weights of its monomials of complete components.
    We choose
    \begin{equation}
        0<\zeta<\min\set[\Big]{\frac\delta2,\ \frac{\epsilon}{2\max_\gamma d_\gamma}}.
    \end{equation}
    On the disk $\abs{w}\le t^{-\zeta}$, all of the resulting rooted sums of elementary weights tend to zero, since $nt^q=O(t^\epsilon)$, even after the fixed exponential cost of $\Phi$; in particular, a monomial with several components pays the factor $n$ only once.
    Lemma~\ref{II-V:sl:rem-group} therefore gives a representation~\eqref{II-V:sl:rem-gas} in this disk, whose full matrix equals the identity through degree $j$ by~\eqref{II-V:sl:rem-neutral}.
    Lemma~\ref{II-V:sl:rem-jet} proves the claim once $\zeta(j+1)>A_*$.
    We keep this representation, in the algebra where the empty memory is the identity, while adding vacancies and exceptional contours.
\end{proof}

\subsection{Vacancies and exceptional contours}
\label{II-V:sl:defects section}

We now compare the vacancy-free transfer with the reference product, and add the vacancies, the exceptional contours, and the perturbation.
We choose the degree $j$ of the previous subsection also larger than $E_{\mathrm{c}}/\delta$, so that $\mathcal{H}^{[j]}$ contains every monomial of $\mathcal{H}_<$, and we set $\mathcal{V}_<\coloneqq\exp(n\mathcal{H}_<)$.

\begin{lemma}
    \label{II-V:sl:rem-bare}
    For each fixed $\rho$, the matrix $B^{-1}\mathcal{V}_j$ on the column bits has a representation~\eqref{II-V:sl:rem-gas} of norm $o(t^{A_*})$, on all sufficiently large compatible tori.
\end{lemma}

\begin{proof}
    We first treat $B^{-1}\mathcal{V}_<$.
    We multiply the expansion parameter $s$ by a complex parameter $w$, holding the coefficients in~\eqref{II-V:sl:scaled} fixed; by Proposition~\ref{II-V:ki:synthesis}, the resulting product agrees with the identity through degree $\mathfrak{r}$ in $w$.
    On the disk $\abs{w}\le c_0/s$, the local factors of $B^{-1}$ minus the identity have small norms if $c_0$ is small, by analyticity and the bounded number of layers, and the same holds for the local terms in the exponent of $\mathcal{V}_<$.
    Expanding the product and the ordered exponential, and applying Lemma~\ref{II-V:sl:rem-group} and then Lemma~\ref{II-V:sl:rem-jet}, we obtain a norm $O(s^{\mathfrak{r}+1})=o(t^{A_*})$ at $w=1$.

    For the second factor, set $\mathcal{H}_>\coloneqq\mathcal{H}^{[j]}-\mathcal{H}_<$ and $\eta_>\coloneqq\dbars{n\mathcal{H}_>}_{\rho+20}$.
    By the property of complete components in Lemma~\ref{II-V:sl:connected} and the integrality of the energies, $\eta_>=O_j(nt^{E_{\mathrm{c}}+1})=o(t^{A_*})$.
    The two exponential factors of $\mathcal{V}_<^{-1}\exp(n\mathcal{H}_<+wn\mathcal{H}_>)$ have small elementary weights for $\abs{w}\le c_0/\eta_>$, if $c_0$ is small enough.
    If $\eta_>=0$, they cancel; otherwise, we apply Lemma~\ref{II-V:sl:rem-jet} with $j=0$, since their product equals the identity at $w=0$, which gives an insertion norm $O(\eta_>)$ for $\mathcal{V}_<^{-1}\mathcal{V}_j$.
    Finally, we multiply the two representations in their given order and group their intersecting supports by Lemma~\ref{II-V:sl:rem-group}; the weights of the inputs may be enlarged by any fixed amount in both estimates.
\end{proof}

Vacancies carry no memory that continues across layers, and the weight $t^p$ of a vacancy is attached to its actual layer.
A vacancy in a layer at the boundary of a slab must check the adjacent layer of the next slab for a touching minority site.
We therefore include the neighboring site in its support and test the chosen components before summing over the open indices at the boundary; for instance, two vacancies directly facing each other across a cut are rejected.
An additional site of a support carries the empty memory whenever the insertion reads no index there.

\begin{lemma}
    \label{II-V:sl:rem-vac}
    With the vacancy field $D$ of~\eqref{II-V:sl:D} extracted to the left of $\mathcal{V}_j^{-1}$, the additional norm of the insertions due to vacancies is $O\parentheses[\big]{m(s+t^\delta+m)}$.
\end{lemma}

\begin{proof}
    For a given configuration, we first multiply its actual matrices in chronological order inside each slab, and we apply the map $\Phi$ of Lemma~\ref{II-V:sl:rem-neutral-bound} to the resulting open tensor, imposing the exclusions just described when forming groups of intersecting insertions.
    On disjoint groups, $\Phi$ preserves tensor products, and all subsequent derivatives and products in the interpolation below take place in its image.
    At vanishing vacancy-free weights, a single vacancy in a column produces each of the two directed flip matrices at $n/2$ possible layers, by the rule for two layers in Section~\ref{II-V:sl:bits}, and summing over its positions gives $mX_x$, with all other factors equal to the identity.
    Since the term of $(1+mX_x)^{-1}$ linear in $m$ is $-mX_x$, the sum of the two vanishes as a tensor, also at a cut.

    We now interpolate.
    Set $\hat s\coloneqq s+t^\delta$, multiply every elementary vacancy-free insertion of Lemma~\ref{II-V:sl:rem-neutral-bound} at the actual weights by $z_1/\hat s$, multiply every vacancy by $z_2/m$, and use $(1+z_2X_x)^{-1}$ for the inverse vacancy field.
    By Lemma~\ref{II-V:sl:rem-group}, the associated open tensor $F(z_1,z_2)$ has uniformly small weights of insertions for $\abs{z_1},\abs{z_2}\le c_0$, since the unscaled vacancy-free sum is $O(\hat s)$ and the vacancy sum is $O(nt^p)=O(m)$.
    By Lemma~\ref{II-V:sl:rem-heap} and Cauchy's formula, the local norm of $(\partial_{z_2}F)F^{-1}$ is bounded on a smaller fixed bidisk.
    We collect the basis strings as in the proof of Lemma~\ref{II-V:sl:rem-jet}; their constant coefficients at $(0,0)$ vanish by the identity for a single vacancy shown above.
    Cauchy's formula in the two variables therefore gives the bound $O(\hat s+m)$ for this sum at $z_1=\hat s$ and $0\le z_2\le m$, and integrating over this segment and applying Lemma~\ref{II-V:sl:rem-group}, we obtain $O(m(\hat s+m))$.
    At the start of the segment, the tensor is exactly that of Lemma~\ref{II-V:sl:rem-neutral-bound}.
\end{proof}

\begin{lemma}
    \label{II-V:sl:rem-rare}
    Adding the exceptional contours of Section~\ref{II-V:ph:reduction} changes the norm of the insertions by $O(mt^\kappa)$, with $\kappa$ as in Lemma~\ref{II-V:ph:small}.
    Moreover, for a local function $f$ of the auxiliary configuration, inserting the factor $e^{uf}$ at each of its translates by the period of the perturbation~\eqref{II-V:ph:perturbation} changes this norm by $O_{\beta,f}(\abs{u})$.
    These estimates are uniform in the size of the torus and in the cutoff on the size of the hulls of exceptional contours.
\end{lemma}

\begin{proof}
    We use a single label for an entire exceptional contour, across all slabs that it meets, including its prescribed indices at the boundaries of slabs.
    For a contour with support $S$, we take as the support of the insertion the set of sites met by the projection of $\mathcal{N}_{R+1}(S)$, with $R$ as in Section~\ref{II-V:ph:reduction}.
    For a support of $k$ cells, this set has size $O(k)$, irrespective of the volume of the holes, and the matrices, fixed bits, and compatibility tests cost at most $C^k$.
    Lemma~\ref{II-V:ph:small} pays for this additional factor, and its estimate already counts the placements through a given site, so that the resulting sum is $O(mt^\kappa)$.

    The compatibility tests are as follows.
    Distinct exceptional supports must be disjoint, and a vacancy or a fragment of an ordinary component is rejected if one of its minority sites lies in a cell of $\mathcal{N}_{R+1}(S)$; over all fragments of an ordinary component $J$, this is exactly the test $\mathcal{N}_{R+1}(\hat J)\cap S=\emptyset$ of Definition~\ref{II-V:ph:auxiliary definition}.
    For a vertical bond split at the cut between two slabs, we place the corresponding matrix on the lower side of the cut.
    In the physical bits, this matrix is $2^{-1/2}(\ket{0}+\ket{1})\bra{0}$ if $S$ lies below the bond, and its transpose if $S$ lies above, while the ordinary contraction passes the upper bit to the next slab.
    Tests of either bit are made at this matrix, tests at other bonds are assigned to the outgoing index of the lower slab, and all tests precede the change of basis at the cut.
    In particular, a test involving two slabs acts on their joint open tensor, and the maps $\mathcal{U}^{-1}$ and $\mathcal{U}$ at its output and input indices cancel under contraction, also for such terms.

    For the perturbation, we insert $1+(e^{uf}-1)$ at each translate, the second term having norm $O_f(\abs{u})$ on the finite set read by $f$.
    The letters of the auxiliary configuration, as encoded at the end of Section~\ref{II-V:ph:reduction}, determine the answers to the tests of $f$; we include the queried sites, together with connecting paths, in the support of the insertion, and evaluate $f$ after the adjacent components and contours have specified their letters.
    In a region without defects, the physical bit at any specified layer is determined by the incoming bit, so that a test there is a matrix on the same column of the open slab; summing the placements through a site may cost a factor depending on $\beta$ and on the period of the perturbation.
    To bound either kind of insertion, we turn on its activity linearly: differentiating the grouped expansion marks one elementary insertion of that kind, and the sum over rooted trees in the proof of Lemma~\ref{II-V:sl:rem-group}, rooted at this insertion, is bounded by a constant times its estimated weight.
    Lemma~\ref{II-V:sl:rem-heap} and integration then give the same local bound for the resulting change.
    We interpolate the exceptional contours first, so that only the term of the perturbation carries a constant depending on its period.
\end{proof}

It remains to choose the power by which the insertions are smaller than the vacancy weight.
We fix $\alpha>1$ such that
\begin{equation}
    \label{II-V:sl:rem-alpha}
    \omega(\alpha-1)<\min\set{\epsilon,\delta,\kappa,\omega}
    \qquad\text{and}\qquad
    \omega\alpha<A_*,
\end{equation}
so that the bounds of Lemmas~\ref{II-V:sl:rem-neutral-bound}--\ref{II-V:sl:rem-rare} are all $o(m^\alpha)$ at $u=0$, by~\eqref{II-V:sl:scales}.
We place $D^{-1}\mathcal{V}_j^{-1}$ on the left of the slab transfer modified by $\mathcal{U}$, so that restoring it gives $\mathcal{V}_jD$, and compare with the reference transfer through
\begin{equation}
    \label{II-V:sl:rem-order}
    (BD)^{-1}\mathcal{V}_jD=D^{-1}(B^{-1}\mathcal{V}_j)D;
\end{equation}
conjugation by the one-site factors of $D$ costs a uniformly bounded factor per site of a support.

\begin{proposition}
    \label{II-V:sl:seams}
    The partition function of the auxiliary model on a torus equals the contraction of the reference products $BD$ across the slabs with a sum over disjoint insertions at their input bits.
    For every fixed $\rho$, the norm~\eqref{II-V:sl:rem-norm} of these insertions is $o(m^\alpha)$ at $u=0$, and the perturbation $uf$ changes it by at most $C_{\beta,f}\abs{u}$ for $u$ near zero.
    The same holds for two copies of the model with a perturbation depending on both.
\end{proposition}

\begin{proof}
    The comparisons for the vacancy-free transfer, the vacancies, and the exceptional contours in Lemmas~\ref{II-V:sl:rem-neutral-bound},~\ref{II-V:sl:rem-vac}, and~\ref{II-V:sl:rem-rare} are products in the algebra where the empty memory is the identity.
    The matrix on the column bits from Lemma~\ref{II-V:sl:rem-bare} enters on the left according to~\eqref{II-V:sl:rem-order}, since $\Phi$ acts only on the memories, so that $\Phi\parentheses{(C\otimes1)A'}=(C\otimes1)\Phi(A')$ for every matrix $C$ on the column bits and every $A'$.
    We multiply the overlapping insertions in the prescribed order and group their supports by Lemma~\ref{II-V:sl:rem-group}, and then apply $\Phi^{-1}$ to the resulting tensor.
    The modified tensor factors over its disjoint components: on each component of a given family, we apply the inverse to the entire product there, and on every unused site, we obtain the projection onto the empty memory.
    A column without insertion therefore contributes a trace of one over the memories, since this projection has rank one.
    If two insertions in successive slabs meet at a memory index, we sum this index inside their union, or equivalently, we enlarge the supports of the components by the neighboring slabs at each site and group the intersections once more.
    A sum over internal memory indices costs at most $C^{\sum\abs{I}}$ and leaves a matrix on the input and output column bits of the component, and all of these exponential costs are allowed in~\eqref{II-V:sl:rem-norm}.
    The choice~\eqref{II-V:sl:rem-alpha} gives the stated powers.
    For two copies, we take the tensor product of the two spaces at each site and apply the same construction, a perturbation reading the letters of both copies.
\end{proof}

\subsection{Insertions as shifts of local variables}
\label{II-V:sl:shifts section}

Finally, we rewrite the insertions of Proposition~\ref{II-V:sl:seams} as shifts of local variables in a multiaffine polynomial, in preparation for the analytic argument of Section~\ref{II-V:sl:pressure}.
We use the rotation of Proposition~\ref{II-V:fl:gate}, namely the normalized Hadamard matrix followed by $\operatorname{diag}(1,\mathrm{i})$.
For a local factor of $B$ acting on $w'$ columns, the generating polynomial of its entries after the Hadamard conjugation, with one variable for each output index and one for each input index, equals
\begin{equation}
    2^{-w'}\prod_{i=1}^{w'}(1+x_i)(1-y_i)\,F\parentheses[\bigg]{\parentheses[\Big]{\frac{1-x_i}{1+x_i}}_i,\parentheses[\Big]{\frac{1+y_i}{1-y_i}}_i},
\end{equation}
where $F$ is the symbol of the factor, as one sees by summing over the two values of each index.
Both arguments lie in the right half-plane when the variables lie in the unit disk.
Homogeneity and a simultaneous rotation by $\mathrm{i}$ therefore show, by the stability of the symbol, that this polynomial has no zeros when all variables lie in the unit disk, and the final diagonal conjugation only changes the phases of the variables.
This rotation maps the Pauli matrices $X$, $Y$, and $Z$ to $Z$, $X$, and $Y$, respectively, the factors of $B$ have nonnegative entries in this basis, and their entries between the patterns without occupied sites are positive.

After the rotation, a factor of~\eqref{II-V:sl:D} equals $(1+m)\operatorname{diag}(1,z)$ with $z\coloneqq(1-m)/(1+m)$.
We keep the scalar $1+m$ and write $\operatorname{diag}(1,z)=D_0^4$ with $D_0\coloneqq\operatorname{diag}(1,z^{1/4})$.
Fix $r>0$, and index four consecutive copies of $D_0$ by $(\xi,\eta)\in\set{0,r}^2$.
At the copy with index $(\xi,\eta)$, we use
\begin{equation}
    \label{II-V:sl:rem-slots}
    D_0+\chi_{\xi\eta}C_{\xi\eta},
    \qquad
    C_{\xi\eta}\coloneqq(1,\xi)^{\mathsf{T}}(1,\eta),
\end{equation}
so that each site carries its own four variables $\chi_{\xi\eta}$, together with an additional scalar factor $1+\chi_0$ with its own variable $\chi_0$.
For two copies of the model, each bit receives its own four variables, and each site of a support a single variable $\chi_0$.
We denote the resulting multiaffine polynomial, the contraction of the reference products with these modified vacancy factors, by $P_0$, and all of its site variables collectively by $\chi$; the actual partition function of the reference is obtained at $\chi=0$.

\begin{lemma}
    \label{II-V:sl:rem-shifts}
    Fix $r>0$ and $K\ge1$.
    There is a sum $\mathcal{L}=\sum_{U,x}c_U\mathbb{S}_{U+x}$ of shifts of the site variables, invariant under translations by the period, such that the partition function of the auxiliary model equals $[e^{\mathcal{L}}P_0]_{\chi=0}$.
    Here, $U$ ranges over types of finite multisets of variables, each with an anchor in one cell of the period, $x$ ranges over all translations of the anchor, also when $U$ is empty, and $\mathbb{S}_U$ increases each variable in $U$ by its multiplicity; different types may induce the same shift.
    The coefficients per cell of the period satisfy
    \begin{equation}
        \label{II-V:sl:rem-shift-norm}
        \sum_U\abs{c_U}K^{\abs{U}}(1+\abs{U})^3\le o(m^\alpha)+C_{\beta,f}\abs{u},
    \end{equation}
    where the homogeneous term on the right-hand side is measured in the cell of the period of the reference product, and the terms involving $u$ in the cell of the period of the perturbation.
\end{lemma}

\begin{proof}
    At $m=0$, the four matrices $C_{\xi\eta}$ form a basis of the $2\times2$ matrices, since the column vectors $(1,0)^{\mathsf{T}}$ and $(1,r)^{\mathsf{T}}$ are linearly independent, as are the corresponding row vectors.
    For small $m$, the four derivatives of the product of the four factors~\eqref{II-V:sl:rem-slots} with respect to their variables are these matrices multiplied by powers of $D_0$ on both sides, so that they remain a basis, with a uniformly bounded inverse for fixed $r$, and the scalar $1+m$ is uniformly invertible.
    Taking tensor products of these changes of basis, we realize any prescribed matrix on the bits of the sites of a support $I$ at a coefficient cost of at most $C_r^{\abs{I}}$.
    For an insertion relative to the input as in~\eqref{II-V:sl:rem-order}, we first multiply by the actual one-site vacancy field to obtain the desired absolute matrix, and for two copies, we use the tensor product basis on the two bits.

    For each insertion, we choose the resulting linear combination of products of derivatives with respect to the variables $\chi_{\xi\eta}$, and multiply it by $\prod_{i\in I}\partial_{\chi_0(i)}$; we call the resulting differential operator $\mathcal{D}_I$.
    In the expansion of $\exp(\sum_I\mathcal{D}_I)P_0$, a pair of supports sharing a site differentiates some $\chi_0$ twice and gives zero, while a disjoint family contributes its prescribed tensor with coefficient one, the factorial of the exponential canceling the number of orderings.
    Thus, this polynomial at $\chi=0$ is the partition function of Proposition~\ref{II-V:sl:seams}.
    On multiaffine polynomials, each derivative $\partial_{\chi}$ equals the unit forward difference $\mathbb{S}_\chi-1$, also after other differences have been applied, and expanding all products of these differences gives $\mathcal{L}$.
    The weighted sum of the coefficients for a support $I$ increases by at most $C_{r,K}^{\abs{I}}$ times a polynomial in $\abs{I}$, which we pay with a larger $\rho$ in~\eqref{II-V:sl:rem-norm}.
    We distribute each term equally among the sites of its original support and keep the chosen site as its anchor when expanding the differences, so that even a constant term retains the correct multiplicity of translations.
    Summing the anchors over a cell of the period costs the size of the cell; the terms at $u=0$ use only the cell of the reference product, and all terms using the larger cell of the perturbation vanish at $u=0$.
\end{proof}

\section{Zero-free disk for periodic perturbations}
\label{II-V:sl:pressure}

We now prove the zero-free disk required by Proposition~\ref{II-V:ph:criterion}.
Fix a local function $f$ of the auxiliary configuration, as in Section~\ref{II-V:ph:identification}, such as an indicator of prescribed letters at finitely many sites, and put the factor $\exp(uf)$ at each translate of its support by a fixed lattice of periods, with the same complex variable $u$ at every translate.
We use either one copy of the model or two copies, in which case $f$ may depend on both.
Denote by $Z(u)$ the resulting partition function on a periodic box.
The main result of this section is Proposition~\ref{II-V:sl:prs-nonzero}, which provides a disk around zero, independent of the size of the box and of the cutoff on the size of the hulls, on which $Z(u)\ne0$.

The strategy is as follows.
By Lemma~\ref{II-V:sl:rem-shifts}, $Z(u)$ is obtained from the polynomial $P_0$ of the reference product by applying $e^{\mathcal{L}}$, where $\mathcal{L}$ is a sum of shifts of the local variables with small coefficients.
The polynomial $P_0$ has no zeros in a suitable product of domains, with a margin of order $m$ provided by the vacancies (Lemmas~\ref{II-V:sl:prs-cut}--\ref{II-V:sl:prs-onewire}), and we follow the ratios of shifted polynomials along the deformation $e^{\lambda\mathcal{L}}P_0$, $0\le\lambda\le1$, on a scale of nested domains, in the spirit of the abstract Cauchy--Kovalevskaya theorem of Nirenberg and Nishida~\cite{nirenberg1972abstract,nishida1977note}.

\subsection{The reference polynomial}
\label{II-V:sl:reference polynomial}

We first describe $P_0$ in the language of Asano contractions~\cite{asano1970lee,ruelle1971extension}.
After the rotation of Section~\ref{II-V:sl:shifts section}, every local factor of the reference product contributes a polynomial in one variable for each of its input and output indices, with real nonnegative coefficients, a nonzero constant term, and no zeros when all of its variables have modulus less than one.
Each index takes two values, and the exponent of its variable records the value, zero for the first and one for the second.
Contracting an output index of one factor with an input index of the next identifies their values, and we call such a pair of indices a \textbf{connection}.
Each of the four copies of $D_0$ at a site in~\eqref{II-V:sl:rem-slots} is a \textbf{modified connection}, whose polynomial in the variables $x$ and $y$ of its two indices is
\begin{equation}
    1+\vartheta xy+\chi_{\xi\eta}(1+\xi x)(1+\eta y),
    \qquad\vartheta\coloneqq z^{1/4},
    \quad\xi,\eta\in\set{0,r}.
\end{equation}
Here, $c_0m\le1-\vartheta\le C_0m$, and $r>0$ is a sufficiently small fixed constant.
The polynomial $P_0(\chi)$ also includes the scalar factors $1+\chi_0$, which exclude overlapping insertions.
By Lemma~\ref{II-V:sl:rem-shifts}, up to a nonvanishing scalar factor, $Z(u)=[\exp(\mathcal{L})P_0](0)$, where
\begin{equation}
    \label{II-V:sl:prs-norm}
    \mathcal{L}=\sum_{U,x}c_U\mathbb{S}_{U+x},
    \qquad
    \sum_U\abs{c_U}K^{\abs{U}}(1+\abs{U})^3\le C_K\parentheses[\big]{\eta(t)+C_{\beta,f,K}\abs{u}}\eqqcolon\varepsilon_{\mathcal{L}}.
\end{equation}
Here, $x$ runs over the positions of the anchor of each type of insertion, also when the multiset $U$ is empty, in which case every position contributes the same scalar multiple of the identity.
The homogeneous types use the period of the reference product, and only the types depending on $u$ use the period of $f$.
The bound~\eqref{II-V:sl:prs-norm} holds for every fixed $K$, with $\eta(t)=o(m^\alpha)$ for the exponent $\alpha>1$ of~\eqref{II-V:sl:rem-alpha}, and we now choose $K$.

The basic tool is the following consequence of the Asano--Ruelle contraction, in its version for the unit disk.

\begin{lemma}
    \label{II-V:sl:prs-cut}
    Remove some of the modified connections from the reference product and expose their indices, and at each remaining connection, allow an arbitrary polynomial $1+b_1x+b_2y+b_3xy$ with $\abs{b_1}+\abs{b_2}+\abs{b_3}<1$.
    Let $\pi_J$ denote the coefficient of the monomial in the exposed variables corresponding to the set $J$ of exposed indices with value one.
    Then, $\pi_\emptyset\ne0$ and $\abs{\pi_J/\pi_\emptyset}\le1$ for all $J$.
\end{lemma}

\begin{proof}
    Contracting two indices identifies their values, which maps a polynomial $\theta_{00}+\theta_{10}x+\theta_{01}y+\theta_{11}xy$ to $\theta_{00}+\theta_{11}$.
    If the polynomial has no zero in the bidisk, then setting $x=y$ and comparing the product of the roots gives $\abs{\theta_{11}/\theta_{00}}\le1$, also when $\theta_{11}=0$, so that $\theta_{00}+\varsigma\theta_{11}\ne0$ for $0\le\varsigma<1$.
    By Hurwitz's theorem, applied as $\varsigma\uparrow1$ on the joint domain of all other variables and coefficients of the connections, nonvanishing is preserved unless the result vanishes identically.
    Setting all free variables and all coefficients of the connections to zero, the configuration in which every index takes the value zero gives a positive contribution, and all other contributions are nonnegative, so that the result does not vanish identically.
    Applying this argument at each contraction proves that $\pi_\emptyset\ne0$, as well as nonvanishing in the open unit polydisk of the exposed variables.
    Finally, we set the variables outside $J$ to zero and those in $J$ to a common variable; the constant coefficient and the coefficient of degree $\abs{J}$ of the resulting polynomial in one variable, which has no zeros in the unit disk, are $\pi_\emptyset$ and $\pi_J$, and the same comparison of roots gives the bound.
\end{proof}

We shall move the variables $\chi$ over nested domains, which we parametrize as follows.
Choose $0<c_*<c_0/4$ and set
\begin{equation}
    \chi=\phi(w)-c_*m,
    \qquad
    \phi(w)\coloneqq w+w^{1/\alpha}
    \quad(\Re w>0),
\end{equation}
with the principal power, for each variable.
For $\tau\ge0$, let $\mathbb{H}_\tau$ be the product of the half-planes $\Re w>\tau m^\alpha$, one for each variable.
For all small $m$, the point $\chi=0$ belongs to $\mathbb{H}_{\tau_*}$ for a fixed $\tau_*>0$, since the positive solution of $\phi(w)=c_*m$ is asymptotic to $(c_*m)^\alpha$.

\begin{lemma}
    \label{II-V:sl:prs-chart}
    On $\mathbb{H}_0$, we have $\abs{1+\chi}-\vartheta\ge c(1-\vartheta+\abs{\chi})$.
    Moreover, increasing $\chi$ by $k\ge0$ moves $w$ by an increment $\Delta$ with $\abs{\Delta}\le k$ and $\Re\Delta\ge k_\alpha\abs{\Delta}$, where $k_\alpha\coloneqq\cos\parentheses[\big]{(1-1/\alpha)\pi/2}>0$.
\end{lemma}

\begin{proof}
    When $\abs{\phi}\le1$, the angle between $w$ and $w^{1/\alpha}$ is acute, so that $\abs{w}\le1$ and $\abs{\phi}\le2\abs{w}^{1/\alpha}$, and we use $\Re w^{1/\alpha}\ge\cos(\pi/(2\alpha))\abs{w}^{1/\alpha}$; when $\abs{\phi}\ge1$, we use $\abs{1+\phi}\ge\sqrt{1+\abs{\phi}^2}$.
    Both bounds give $\abs{1+\phi}-1\ge c_1\abs{\phi}$, and subtracting $c_*m<(1-\vartheta)/4$ gives the first assertion.
    For the second assertion, we solve $\dot w=(1+\alpha^{-1}w^{1/\alpha-1})^{-1}$ for a time $k$.
    The right-hand side has modulus at most one and argument of modulus at most $(1-1/\alpha)\pi/2$, so that the solution stays in its initial half-plane and exists for the whole time interval, during which $\phi$ increases by $k$; integrating gives the estimates.
    The map $\phi$ is holomorphic and one-to-one, since $\Re\phi'>0$ on the convex half-plane.
\end{proof}

\begin{lemma}
    \label{II-V:sl:prs-onewire}
    For $r$ small enough, $P_0$ has no zero in $\mathbb{H}_0$, and there is a constant $K$, independent of the size of the box and of small $m$, such that
    \begin{equation}
        \label{II-V:sl:prs-start}
        \sup_{\mathbb{H}_0}\bars[\bigg]{\frac{\mathbb{S}_AP_0}{P_0}}\le K^{\abs{A}}
    \end{equation}
    for every multiset $A$ of variables.
\end{lemma}

\begin{proof}
    We divide the polynomial of a modified connection by $1+\chi$, where $\chi=\chi_{\xi\eta}$.
    Its three nonconstant coefficients become $(0,0,\nu)+\mathbf{r}$, with $\nu\coloneqq\vartheta/(1+\chi)$ and $\mathbf{r}\coloneqq\chi(\xi,\eta,\xi\eta)/(1+\chi)$, and Lemma~\ref{II-V:sl:prs-chart} gives
    \begin{equation}
        \dbars{\mathbf{r}}_1\le\varepsilon_r(1-\abs{\nu}),
        \qquad
        \bars[\big]{\nu-\abs{\nu}}\le C(1-\abs{\nu}),
        \qquad\varepsilon_r\to0\text{ as }r\to0,
    \end{equation}
    where the second inequality uses $\bars[\big]{1+\chi-\abs{1+\chi}}\le2\abs{\chi}$.
    Thus, all normalized connections lie in the open unit ball of Lemma~\ref{II-V:sl:prs-cut}, which gives the nonvanishing of $P_0$.

    Next, we remove one modified connection and write $\hat\pi_J\coloneqq\pi_J/\pi_\emptyset$ for the ratios of the coefficients of its exposed variables.
    We need a lower bound on $\Re\hat\pi_J$ that does not depend on the number of the remaining connections.
    When the coefficients of the remaining modified connections are the real arrays $(0,0,\abs{\nu_i})$, the ratios lie in $[0,1]$.
    For $z,z'$ in the unit disk, denote by $\operatorname{d_{ph}}(z,z')\coloneqq\abs{(z-z')/(1-\overline{z'}z)}$ their pseudohyperbolic distance.
    Since
    \begin{equation}
        \bars[\big]{1-\abs{\nu_i}\nu_i}^2=\bars[\big]{\nu_i-\abs{\nu_i}}^2+\parentheses[\big]{1-\abs{\nu_i}^2}^2,
    \end{equation}
    the bound on $\abs{\nu_i-\abs{\nu_i}}$ gives $\operatorname{d_{ph}}(\nu_i,\abs{\nu_i})\le k_1<1$ uniformly in $i$.
    Hence, a disk automorphism followed by a rescaling of its argument joins $\abs{\nu_i}$, at the argument zero, to $\nu_i$, at the argument $k_1$, simultaneously for all $i$.
    A second disk, $(0,0,\nu_i)+\zeta\mathbf{r}_i/(2\varepsilon_r)$, reaches the actual coefficients at the argument $\zeta=2\varepsilon_r$.
    By Lemma~\ref{II-V:sl:prs-cut}, the ratio is a holomorphic function bounded by one on both disks, so that the Schwarz--Pick lemma bounds its pseudohyperbolic distance from the initial real value by $k\coloneqq(k_1+1/4)/(1+k_1/4)<1$ when $2\varepsilon_r\le1/4$.
    A disk of pseudohyperbolic radius $k$ about a point of $[0,1)$ lies to the right of $-k$, and if the ratio reaches modulus one, it is constant along both interpolations and equals one.
    In either case, $\Re\hat\pi_J\ge-k$.

    Restoring the removed connection multiplies $\pi_\emptyset$ by $(1+\chi)(1+\nu\hat\pi_{11}+E')$, with $\abs{E'}\le\dbars{\mathbf{r}}_1$.
    If $\abs{\nu}\le1-\delta'$, then $\abs{1+\nu\hat\pi_{11}}\ge\delta'$; otherwise, $\abs{1-\nu}\le(C+1)\delta'$, so that $\Re(1+\nu\hat\pi_{11})\ge1-k-(C+1)\delta'$.
    Choosing first $\delta'$ and then $r$ small enough, we find that $\abs{1+\nu\hat\pi_{11}+E'}$ is bounded below by a positive constant.
    Installing $(1+\xi x)(1+\eta y)$ at the removed connection has modulus at most $(1+r)^2\abs{\pi_\emptyset}$, so that, by affineness, increasing $\chi$ by one changes the polynomial by a ratio bounded by $1+C'/\abs{1+\chi}$.
    The scalar factors $1+\chi_0$ satisfy the same estimate.
    Since $\abs{1+\chi}\ge1-c_*m$ and Lemma~\ref{II-V:sl:prs-chart} permits successive shifts inside $\mathbb{H}_0$, multiplying these bounds gives~\eqref{II-V:sl:prs-start}.
\end{proof}

\begin{lemma}
    \label{II-V:sl:prs-translate}
    For $\tau'>\tau\ge0$ and a bounded holomorphic function $g$ on $\mathbb{H}_\tau$, write $\dbars{g}_\tau\coloneqq\sup_{\mathbb{H}_\tau}\abs{g}$.
    If $U$ is a nonempty multiset with $j_U$ distinct variables and largest multiplicity $k_U$, then
    \begin{equation}
        \label{II-V:sl:prs-difference}
        \sup_{\mathbb{H}_{\tau'}}\sum_x\bars[\big]{(\mathbb{S}_{U+x}-1)g}
        \le\frac{(j_U^2+1)k_U}{2k_\alpha(\tau'-\tau)m^\alpha}\dbars{g}_\tau.
    \end{equation}
\end{lemma}

\begin{proof}
    The translates of $U$ can be colored with $j_U^2+1$ colors so that translates of the same color involve disjoint variables, since an overlap fixes one of at most $j_U^2$ differences of positions.
    Fix a point of $\mathbb{H}_{\tau'}$, and for each variable, let $\varsigma\coloneqq\Re w-\tau m^\alpha\ge\delta_0\coloneqq(\tau'-\tau)m^\alpha$.
    By the formula for the pseudohyperbolic distance in a half-plane and Lemma~\ref{II-V:sl:prs-chart}, the distance from the point to its shift is at most
    \begin{equation}
        \frac{\abs{\Delta}}{\abs{2\varsigma+\Delta}}\le\frac{k_U}{k_U+2k_\alpha\delta_0}\eqqcolon r_0,
    \end{equation}
    since $\abs{2\varsigma+\Delta}\ge\abs{\Delta}+2k_\alpha\varsigma$.
    For a fixed color, we use a separate disk variable $\zeta_l$ for each translate; in each of its variables, a conformal map of the disk onto the half-plane sends zero to the original point and $r_0$ to the shifted one.
    Inserting these maps into $g$ gives a function $F$ on the polydisk with $\dbars{F}_\infty\le\dbars{g}_\tau$.

    For $k\ge1$, the sum of the moduli of the pure coefficients $[\zeta_l^k]F$ is at most $\dbars{F}_\infty$.
    To see this, we choose unimodular numbers $\upsilon_l$ that align the numbers $\upsilon_l^k[\zeta_l^k]F$, extract the coefficient of degree $k$ on the diagonal $\zeta_l=\zeta\upsilon_l\varrho_l$, and average over independent uniform $k$-th roots of unity $\varrho_l$; every mixed monomial of degree $k$ then vanishes, and the Cauchy bound in one variable gives the claim.
    Summing these bounds with the weights $r_0^k$ gives $r_0/(1-r_0)=k_U/(2k_\alpha\delta_0)$ for each color, and hence~\eqref{II-V:sl:prs-difference}.
\end{proof}

\subsection{Deformation on nested domains}
\label{II-V:sl:deformation}

We can now prove the main result of this section.

\begin{proposition}
    \label{II-V:sl:prs-nonzero}
    For all sufficiently small $t$, depending only on the unperturbed model, the following holds.
    Let $f$ be a local function, repeated with a period $\ell$ compatible with the cells, the slabs, and the reference product.
    Then, there is a disk $\abs{u}<r_{\beta,f}$ on which the partition function $Z(u)$ of one or two copies on the torus does not vanish, uniformly in the size of the torus and in the cutoff on the size of the hulls.
\end{proposition}

\begin{proof}
    We deform the polynomial through $P_\lambda\coloneqq\exp(\lambda\mathcal{L})P_0$, and near $\lambda=0$, we define the ratios $Q_A\coloneqq(\mathbb{S}_AP_\lambda)/P_\lambda$ for multisets $A$ of variables.
    Since the shifts commute, differentiating the quotient gives
    \begin{equation}
        Q'_A=\mathcal{B}(Q,Q)_A,
        \qquad
        \mathcal{B}(F,G)_A\coloneqq\sum_{U,x}c_UF_{U+x}\parentheses[\big]{\mathbb{S}_{U+x}G_A-G_A}.
    \end{equation}
    We equip families $F=(F_A)$ of functions with the norms $\dbars{F}_\tau\coloneqq\sup_AK^{-\abs{A}}\sup_{\mathbb{H}_\tau}\abs{F_A}$.
    By~\eqref{II-V:sl:prs-start}, the initial family has norm at most one, and by~\eqref{II-V:sl:prs-norm} and~\eqref{II-V:sl:prs-difference},
    \begin{equation}
        \dbars{\mathcal{B}(F,G)}_{\tau'}\le\frac{C\varepsilon_{\mathcal{L}}}{(\tau'-\tau)m^\alpha}\dbars{F}_\tau\dbars{G}_\tau.
    \end{equation}

    We now estimate the power series of $Q$ in $\lambda$ on these nested domains, following the method of scales of Banach spaces of Nirenberg and Nishida~\cite{nirenberg1972abstract,nishida1977note}.
    Writing $Q=\sum_{l\ge0}\lambda^lQ_l$, the equation becomes the recursion $lQ_l=\sum_{i+i'=l-1}\mathcal{B}(Q_i,Q_{i'})$, and induction on $l$ yields, for $0<\tau\le\tau_*$,
    \begin{equation}
        \dbars{Q_l}_\tau\le(l+1)^{-2}\parentheses[\bigg]{\frac{K'\varepsilon_{\mathcal{L}}}{\tau m^\alpha}}^l.
    \end{equation}
    Indeed, for $l=1$, we use the initial bound at $\tau=0$, and for $l\ge2$, we evaluate the lower coefficients at $\tau(1-1/l)$: the factor $l$ from the smaller domain cancels the factor $1/l$ in the recursion, $(1-1/l)^{1-l}\le e$, and $\sum_{i+i'=l-1}(i+1)^{-2}(i'+1)^{-2}\le C''(l+1)^{-2}$.
    These identities between coefficients apply to the analytic germ at each individual point of the domain.

    At $\chi=0$, we take $\tau=\tau_*$.
    In~\eqref{II-V:sl:prs-norm}, we first choose $t$ so small that $K'C_K\eta(t)<\tau_*m^\alpha/2$, and then restrict $u$ so that $K'\varepsilon_{\mathcal{L}}<\tau_*m^\alpha$.
    The series then converges beyond $\lambda=1$.
    Near $\lambda=0$, the logarithmic derivative of $P_\lambda(0)$ is $\sum_{U,x}c_UQ_{U+x}(0)$, whose series extends holomorphically through $\lambda=1$; its integral, exponentiated and multiplied by $P_0(0)$, agrees with $P_\lambda(0)$ near zero, and hence throughout this disk, so that $P_1(0)\ne0$.
    Finally, we choose the period of $f$ as a common multiple of the periods specified above and take the sides of the tori through factorials divisible by it; for instance, the cutoff $\bar n_N\coloneqq\floor{\sqrt N}$ on the size of the hulls works for all sufficiently large $N$.
    Thus, the hypothesis of Proposition~\ref{II-V:ph:criterion} holds.
\end{proof}

\section{Proof of the main theorem}
\label{II-V:cl:sec}

We now assemble the results of the previous sections.

\begin{proof}[Proof of Theorem~\ref{II-V:in:main}]
    Fix $p\ge q$, and fix the finite list of ordinary components of Lemma~\ref{II-V:ph:gap}.
    After the energy cutoff of Section~\ref{II-V:sl:scales section}, the costs of all local matrices are bounded by the fixed integer $k_0$, and the choice~\eqref{II-V:sl:scales} makes every coefficient $v_W$ in~\eqref{II-V:sl:scaled} tend to zero.
    Therefore, Proposition~\ref{II-V:ki:synthesis} applies with a fixed order $\mathfrak{r}$, irrespective of the difference between $p$ and $q$, and the constants and the period of the resulting product can be fixed before $t$ tends to zero.
    Proposition~\ref{II-V:sl:prs-nonzero} then supplies the hypothesis of Proposition~\ref{II-V:ph:criterion}, which yields the measures $\P_1,\dots,\P_d$, their translation invariance and extremality, and the classification of periodic Gibbs measures, that is, Items~\ref{II-V:in:main invariance} and~\ref{II-V:in:main classification} of Theorem~\ref{II-V:in:main}.
    Item~\ref{II-V:in:main density} follows from Lemma~\ref{II-V:ph:sea}\ref{II-V:ph:sea density}, since the origin is covered by a dimer of orientation $i$ whenever its cell belongs to $\mathcal{G}$, and $t^{c_0}=e^{-c_0\beta a}$.
    Finally, permutations of the axes preserve the specification and permute the dominant orientations, so that they permute the unique measures $\P_i$ as stated in Item~\ref{II-V:in:main symmetry}.
\end{proof}

\subsection{Lower range of chemical potentials}
\label{II-V:cl:lower}

The argument of this part also gives the qualitative conclusion of Theorem~\ref{II-V:in:main} in the regime $d-1<p<q$, which is covered, with quantitative estimates, by~\cite{he2026nematic}; we briefly describe the changes, which are all simplifications.
In this regime, the single vacancy is the only ordinary component, since every vacancy-free minority component contains a horizontal dimer and thus has energy at least $q>p$.
Set
\begin{equation}
    \Delta_0\coloneqq\min\set{q-p,\ p-d+1}>0
    \qquad\text{and}\qquad
    \kappa\coloneqq\Delta_0/2.
\end{equation}
By the same counts of lines as in the proof of Lemma~\ref{II-V:ph:gap}, every other finite minority component has energy at least $p+\Delta_0$, and we use $p+\Delta_0$ in place of $p_+$ when choosing $L$ and proving Lemma~\ref{II-V:ph:small}.
An incorrect cell now forces an energy of at least $\min\set{1/2,\,p-d+1}>0$, and the surface estimates and the arguments of Section~\ref{II-V:ph:identification} use only this positivity, the positive gap $\Delta_0$, and the same chessboard estimate.

Since there are no vacancy-free ordinary components, there is no memory and no generator to construct.
We choose $h\asymp t^{-p+\epsilon}$ with $0<\epsilon<p$, rounded to a multiple of $L$.
The vacancy-free transfer across an empty slab is then the identity, and the reference transfer is just $D$, with $m=ht^p\asymp t^\epsilon$; no change of the memories at the boundaries of the slabs is needed.
After multiplication by $D^{-1}$, the cancellation of the terms of a single vacancy leaves a norm $O(m^2)$, by the grouping estimate of Lemma~\ref{II-V:sl:rem-group}, since every remaining connected term contains at least two powers of $m$, while the exceptional contours contribute $O(mt^\kappa)$.
Choosing $1<\alpha<\min\set{2,1+\kappa/\epsilon}$, both errors are $o(m^\alpha)$, and the argument from Proposition~\ref{II-V:sl:seams} on applies without further changes.

\begin{partappendices}

\section{Parameters and terms}
\label{II-V:app:reference}

For the reader's convenience, this appendix collects the parameters of the proof in Table~\ref{II-V:app:parameters} and the terms introduced along the way in Tables~\ref{II-V:app:glossary one} and~\ref{II-V:app:glossary two}, each with the place where it is defined.

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{0.56\textwidth}l@{}}
        \toprule
        Symbol & Meaning & Defined in \\
        \midrule
        $d$, $\beta$, $\mu$, $a$ & dimension, inverse temperature, chemical potential, strength of the attraction & Section~\ref{II-V:in:model} \\
        $t$ & $e^{-\beta a}$, the weight of one unit of energy & Section~\ref{II-V:in:columns} \\
        $p$, $q$ & costs of a vacancy and of a horizontal dimer, in units of $a$ & \eqref{II-V:in:exponents} \\
        $p_+$, $\kappa$ & $\floor{p}+1$ and $(p_+-p)/2$ & Sections~\ref{II-V:ph:defects}, \ref{II-V:ph:weights} \\
        $L$ & side of the cells, even, larger than $2p_++8$ & Sections~\ref{II-V:ph:orientational order}, \ref{II-V:ph:reduction} \\
        $R$ & range over which incorrect cells are grouped into contours & Section~\ref{II-V:ph:reduction} \\
        $\bar n$, $\bar n_N$ & cutoff on the number of cells in the hull of an exceptional contour & Proposition~\ref{II-V:ph:exact}, Section~\ref{II-V:ph:identification} \\
        $k$, $\ell$ & number of copies and period of the perturbation & Section~\ref{II-V:ph:identification} \\
        $\mathfrak{r}$ & order of approximation of the vacancy-free transfer & Sections~\ref{II-V:ki:sec}, \ref{II-V:sl:scales section} \\
        $E_{\mathrm{c}}$, $A_*$ & energy cutoff and target power, $A_*=p+2$ & Section~\ref{II-V:sl:scales section} \\
        $k_0$ & bound on the lengths of the words in the truncated generator & Section~\ref{II-V:sl:scales section} \\
        $h$, $n$ & half-height and height of the slabs, $n=2h\asymp t^{-q+\epsilon}$ & \eqref{II-V:sl:scales} \\
        $s$, $m$ & $ht^q$ and $ht^p$, the weights of exchanges and vacancies per slab & \eqref{II-V:sl:scales} \\
        $\epsilon$, $\omega$ & $0<\epsilon<1/(k_0+1)$ and $\omega=p-q+\epsilon$, so that $m\asymp t^\omega$ & \eqref{II-V:sl:scales} \\
        $\delta$, $\zeta$ & smallest energy per layer of a vacancy-free component, and an auxiliary exponent & Section~\ref{II-V:sl:memory section} \\
        $\alpha$ & exponent $>1$ with insertions of norm $o(m^\alpha)$ & \eqref{II-V:sl:rem-alpha} \\
        $z$, $\vartheta$ & $(1-m)/(1+m)$ and $z^{1/4}$ & Sections~\ref{II-V:sl:shifts section}, \ref{II-V:sl:reference polynomial} \\
        $r$, $K$ & small constant of the modified vacancy factors, and constant of the shift norm & Lemma~\ref{II-V:sl:rem-shifts} \\
        $c_*$, $\tau_*$, $k_\alpha$ & constants of the nested domains & Section~\ref{II-V:sl:reference polynomial} \\
        \bottomrule
    \end{tabular}
    \caption{Parameters of the proof, in the order of their first appearance.}
    \label{II-V:app:parameters}
\end{table}

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{0.50\textwidth}l@{}}
        \toprule
        Term & Meaning & Defined in \\
        \midrule
        link & bond whose endpoints are covered by parallel dimers perpendicular to it & Section~\ref{II-V:in:model} \\
        column, cut, bit & vertical line; place between two heights; occupation of the vertical bond crossing a cut & Section~\ref{II-V:in:columns} \\
        staggered bits & bits complemented on one sublattice of columns & Section~\ref{II-V:in:columns} \\
        type & orientation of the dimer covering a site, or $0$ at a vacancy & Section~\ref{II-V:ph:types} \\
        $k$-correct cell & cell whose neighborhood of radius $k$ has a single nonzero type & Section~\ref{II-V:ph:orientational order} \\
        minority component & connected set of sites of type other than $d$ & Section~\ref{II-V:ph:defects} \\
        ordinary component & single vacancy, or vacancy-free minority component of energy at most $p$ & Section~\ref{II-V:ph:defects} \\
        collar & cells of a domain within distance $R+1$ of its complement & Section~\ref{II-V:ph:surface section} \\
        crossing pattern, free crossings & occupations of the bonds leaving a domain, and the normalized sum over them & Section~\ref{II-V:ph:surface section} \\
        group, support & class of incorrect cells grouped at range $R$, and its $R$-neighborhood & Section~\ref{II-V:ph:contours} \\
        hole, hull, facing type & finite component of the complement of a support, the support with its holes, and the type around a component & Section~\ref{II-V:ph:contours} \\
        visible, horizontal hole & read from the outside in, and hole facing a horizontal type & Section~\ref{II-V:ph:contours} \\
        exceptional contour & data of a visible group with a horizontal hole or a component that is not ordinary & Section~\ref{II-V:ph:contours} \\
        auxiliary configuration & exceptional contours, ordinary components, and vertical bits & Definition~\ref{II-V:ph:auxiliary definition} \\
        visible data & part of a configuration kept by the kernels between the two models & Section~\ref{II-V:ph:kernel section} \\
        \bottomrule
    \end{tabular}
    \caption{Terms introduced in Sections~\ref{II-V:in:intro}--\ref{II-V:ph:identification}.}
    \label{II-V:app:glossary one}
\end{table}

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{0.50\textwidth}l@{}}
        \toprule
        Term & Meaning & Defined in \\
        \midrule
        exchange generator & sum of the matrices exchanging the bits $01$ and $10$ on the edges & Section~\ref{II-V:wm:sec} \\
        symbol, stable & multiaffine polynomial of the entries of a matrix, and nonvanishing on the upper half-plane & Section~\ref{II-V:wm:sec} \\
        local matrix, cost & paired matrix unit on a connected set with a flow, and the size of the flow & Section~\ref{II-V:fl:sec} \\
        word & sequence of edges with connected union & Section~\ref{II-V:fl:sec} \\
        drift, elementary factor & fixed leading term, and exponential of the drift plus a small control & Section~\ref{II-V:ctrl:setting} \\
        normalized logarithm & logarithm of a product divided by its total duration & Section~\ref{II-V:ctrl:setting} \\
        closed product & product along a closed loop of the controls of lowest degree & Section~\ref{II-V:ctrl:closed} \\
        attained regularly & realized by a product at which the logarithm is a submersion & Section~\ref{II-V:ki:grading} \\
        vacancy-free transfer & transfer matrix with the vacancy-free ordinary components only & Section~\ref{II-V:sl:transfer} \\
        memory, padding & ages of the components in progress, and the extra layers at their ends & Section~\ref{II-V:sl:bits} \\
        insertion & local matrix on a connected set of sites, its support & Section~\ref{II-V:sl:norm definition} \\
        slab, reference transfer & $n$ consecutive layers, and the product $BD$ & Section~\ref{II-V:sl:scales section} \\
        connection & pair of contracted indices of the reference product & Section~\ref{II-V:sl:reference polynomial} \\
        \bottomrule
    \end{tabular}
    \caption{Terms introduced in Sections~\ref{II-V:wm:sec}--\ref{II-V:sl:pressure}.}
    \label{II-V:app:glossary two}
\end{table}

\end{partappendices}

\clearpage
\part{Model~IV for \texorpdfstring{$-4a<\mu<10a$}{-4a < mu < 10a}}
\label{part:IV-low}

\begin{abstract}
    We study Model~IV of Heilmann and Lieb (1979), a lattice model for liquid crystals in which tetramers (plaquettes of the cubic lattice) at chemical potential $\mu$ interact through a hard-core repulsion and an attraction of strength $a>0$ across every lattice edge that joins two coplanar tetramers.
    We prove that, at low temperature and for $-4a<\mu<10a$, the model has exactly twelve extremal and periodic Gibbs measures, and that every periodic Gibbs measure is a mixture of them.
    In each of these phases, most tetramers share one of three orientations and, in every layer parallel to them, occupy strips of width two that run in one of the two directions of the layer; moreover, the direction and the position of the strips are the same in all layers.
    Translational symmetry is thus broken in a single direction, as in a discotic smectic liquid crystal.
    This order is invisible at zero temperature, where each layer chooses its strips independently of the others and the strips of a layer slide independently of each other.
    Thermal fluctuations lift this degeneracy in two stages.
    Within each layer, the sliding entropy of the strips selects their direction and position, much as in the hard-square model of Hadas and Peled, provided that tetramers crossing between layers are rare on the correlation length of the strips, as they are when $\mu<10a$.
    Between layers, these crossing tetramers, although rare, are more abundant when adjacent layers have the same strips, and this entropic advantage aligns all layers.
    We also prove that correlations decay exponentially, over distances of order $e^{\beta(\mu/2+5a)}$ along the strips and of order one in the other two directions.
\end{abstract}

\section{Introduction}
\label{IV-low:sec: introduction}

In this part, we turn to Model~IV of Heilmann and Lieb~\cite{heilmann1979lattice}.
It differs from their Model~III, which we treated in~\cite{he2026discotic}, only in the attraction between coplanar tetramers.
In Model~III, two coplanar tetramers attract only when they sit side by side in perfect alignment, which locks the tetramers of each layer into a square crystal.
In Model~IV, they also attract, with half the strength, when they sit side by side but are shifted by one lattice spacing along their common side.
As a result, the layers become much softer: a layer may be tiled by strips of width two that slide freely against each other, as in the fully packed configurations of the hard-square model studied by Hadas and Peled~\cite{hadas2026columnar}.
We show that the tetramers then no longer stack into columns at low temperature, but form a discotic smectic phase in which translational symmetry is broken in a single direction.
The proof rests on a competition between the sliding entropy of the strips within each layer and the rare tetramers that cross between layers, and we treat the regime of chemical potentials in which a crossing tetramer costs more energy than the cheapest excitation of a strip.

\subsection{Model and main result}
\label{IV-low:sec: model and main result}

We now define Model~IV precisely and state our main result, following the conventions of~\cite{he2026discotic} for Model~III wherever possible.
Let $\F$ be the set of plaquettes of the cubic lattice $\Z^3$, each identified with its geometric center in $\R^3$.
As in~\cite{he2026discotic}, we refer to the elements of $\F$ as \textbf{tetramers}, since each of them covers four vertices of $\Z^3$.
A \textbf{configuration} is a function $\sigma:\F\to\set{0,1}$ such that $\sigma(t)\sigma(t')=0$ whenever $t,t'\in\F$ are distinct and intersecting, and we identify each configuration $\sigma$ with the set $\sigma^{-1}(\set{1})$ of its tetramers, which are pairwise disjoint.
Thus, each vertex of $\Z^3$ is covered by at most one tetramer of $\sigma$, and the uncovered vertices are the \textbf{vacancies} (or \textbf{monomers}) of $\sigma$.
We denote the set of all configurations by $\Omega$.

Next, we interpret indices of coordinate directions as elements of $\Z/3\Z$, denote by $\vec{e}_1,\vec{e}_2,\vec{e}_3$ the standard basis vectors of $\R^3$, and write $\cO\coloneqq\set{x_1x_2,x_2x_3,x_3x_1}$.
A tetramer is \textbf{$x_ix_{i+1}$-oriented} if it is parallel to the $x_ix_{i+1}$-plane, and two tetramers are \textbf{coplanar} if they lie in a common plane.
Let $\beta>0$ be the inverse temperature, $\mu\in\R$ the chemical potential, and $a>0$ the strength of the attraction.
The formal Hamiltonian of Model~IV of Heilmann and Lieb~\cite{heilmann1979lattice} is
\begin{equation}
    \label{IV-low:eqn: formal Hamiltonian}
    H(\sigma)=-\mu\abs{\sigma}-a N(\sigma),
\end{equation}
where $\abs{\sigma}$ is the number of tetramers of $\sigma$ and $N(\sigma)$ is the number of edges $\set{x,y}$ of $\Z^3$ such that $x$ and $y$ are covered by two distinct coplanar tetramers of $\sigma$.
This attraction is perhaps best understood by enlarging each tetramer $t$, viewed as a closed unit square in $\R^3$, to the $2\times2\times1$ \textbf{plate} $t+[-1/2,1/2]^3$, as in~\cite{he2026discotic}.
In this picture, the hard-core constraint requires the plates of a configuration to have pairwise disjoint interiors, and two coplanar plates attract in proportion to the length along which their sides touch: with energy $2a$ when they share a full side, and with energy $a$ when they share half of one (Figure~\ref{IV-low:fig: model - contacts}).
By contrast, in Model~III, only plates that share a full side attract.

\begin{figure}[t]
    \centering
    \begin{subfigure}[b]{0.3\textwidth}
        \centering
        \begin{tikzpicture}[scale=0.42]
            \foreach \x/\y in {0/0,2/0,5/0,7/1}{
                \filldraw[fill=blue!15,draw=blue!55!black,rounded corners=1.5pt] (\x-0.42,\y-0.42) rectangle (\x+1.42,\y+1.42);
                \foreach \dx in {0,1}{
                    \foreach \dy in {0,1}{
                        \fill (\x+\dx,\y+\dy) circle (2.6pt);
                    }
                }
            }
            \draw[red!75!black,line width=1.4pt] (1,0)--(2,0) (1,1)--(2,1) (6,1)--(7,1);
            \node[below] at (1.5,-0.55) {$2a$};
            \node[below] at (6.5,-0.55) {$a$};
        \end{tikzpicture}
        \caption{}
        \label{IV-low:fig: model - contacts}
    \end{subfigure}\hfill
    \begin{subfigure}[b]{0.27\textwidth}
        \centering
        \begin{tikzpicture}[scale=0.3]
            \begin{scope}
                \clip (-0.5,-0.5) rectangle (9.5,9.5);
                \foreach \x/\y/\c in {0/0/blue!15,0/2/blue!15,0/4/blue!15,0/6/blue!15,0/8/blue!15,
                    2/-1/blue!40,2/1/blue!40,2/3/blue!40,2/5/blue!40,2/7/blue!40,2/9/blue!40,
                    4/0/blue!15,4/2/blue!15,4/5/blue!40,4/7/blue!40,4/9/blue!40,
                    6/0/blue!15,6/2/blue!15,6/4/blue!15,6/6/blue!15,6/8/blue!15,
                    8/-1/blue!40,8/1/blue!40,8/3/blue!40,8/5/blue!40,8/7/blue!40,8/9/blue!40}{
                    \filldraw[fill=\c,draw=blue!55!black,rounded corners=1pt] (\x-0.42,\y-0.42) rectangle (\x+1.42,\y+1.42);
                }
            \end{scope}
            \draw[gray] (-0.5,-0.5) rectangle (9.5,9.5);
            \foreach \x in {4,5}{
                \draw[thick,fill=white] (\x,4) circle (0.24);
            }
        \end{tikzpicture}
        \caption{}
        \label{IV-low:fig: model - layer}
    \end{subfigure}\hfill
    \begin{subfigure}[b]{0.38\textwidth}
        \centering
        \begin{tikzpicture}[scale=0.38]
            \foreach \a/\b in {0/1,2/3,5/6,7/8,9/10,11/12}{
                \draw[blue!55!black,line width=2pt] (\a,0)--(\b,0);
            }
            \foreach \a/\b in {0/1,2/3,5/6,7/8,10/11}{
                \draw[blue!55!black,line width=2pt] (\a,1.8)--(\b,1.8);
            }
            \draw[blue!55!black,line width=2pt] (12,1.8)--(12.6,1.8);
            \draw[red!75!black,line width=2pt] (4,0)--(4,1.8);
            \foreach \x in {0,...,12}{
                \fill (\x,0) circle (3pt);
            }
            \foreach \x in {0,1,2,3,4,5,6,7,8,10,11,12}{
                \fill (\x,1.8) circle (3pt);
            }
            \draw[thick,fill=white] (9,1.8) circle (4pt);
            \node[left] at (-0.4,0) {\scriptsize $h$};
            \node[left] at (-0.4,1.8) {\scriptsize $h+1$};
        \end{tikzpicture}
        \caption{}
        \label{IV-low:fig: model - transverse}
    \end{subfigure}
    \caption{\subref{IV-low:fig: model - contacts}~Two pairs of coplanar tetramers, drawn as plates together with the four vertices that each of them covers.
    The aligned pair is joined by two edges of $\Z^3$ (red) and attracts with energy $2a$, while the shifted pair is joined by one edge and attracts with energy $a$.
    \subref{IV-low:fig: model - layer}~A portion of a layer of a ground state, tiled by strips of width two that run vertically.
    The two shades indicate the parity of the vertical coordinate of each tetramer, which varies from strip to strip because the strips slide independently.
    One strip contains an empty rung (hollow dots), across which its tetramers are shifted by one lattice spacing.
    \subref{IV-low:fig: model - transverse}~One strip in the two layers at heights $h$ and $h+1$, viewed from the side.
    Each dot is a rung, each horizontal segment is a tetramer of the layer that covers two consecutive rungs, and the vertical segment is a transverse tetramer that occupies the same rung in both layers.
    The hollow dot is an empty rung.}
    \label{IV-low:fig: model}
\end{figure}

Throughout, we assume that $\mu>-4a$.
Under this condition, the ground states of the model, that is, the configurations of minimal energy in the sense made precise in Section~\ref{IV-low:sec: ground states}, are exactly the configurations in which every vertex is covered and all tetramers are parallel (Proposition~\ref{IV-low:prop: ground states}).
In such a configuration, each layer of tetramers tiles a plane by $2\times2$ plates, and such a tiling consists of strips of width two, all running in the same direction, whose plates may be shifted by one lattice spacing along the strip independently of the other strips (Lemma~\ref{IV-low:lem: tilings of the plane} and Figure~\ref{IV-low:fig: model - layer}).
A ground state is therefore specified by a common orientation of its tetramers and, independently in every layer, by the direction and the position of the strips and by the sliding offsets of all of them.
In particular, different layers do not interact at all, and it is a priori unclear which features of these uncountably many ground states, if any, survive at low positive temperature.

To state our main result, we fix some notation, which is used throughout this part.
The two coordinates parallel to an orientation $o\in\cO$ are the \textbf{coordinates} of $o$, and we write $j\in o$ if $x_j$ is one of them; for instance, $j\in x_1x_2$ means that $j\in\set{1,2}$.
For an $o$-oriented tetramer $t$ and $j\in o$, the \textbf{$x_j$-parity} of $t$ is $t_j-1/2\bmod 2\in\Z/2\Z$, where $(t_1,t_2,t_3)$ is the center of $t$; in other words, it is the parity of the smaller $x_j$-coordinate of the vertices of $t$.
A \textbf{phase label} is a triple $\pi=(o,j,p)$ of an orientation $o\in\cO$, an index $j\in o$, and a parity $p\in\Z/2\Z$; we denote the set of the twelve phase labels by $\mathcal{S}$.
Given $\pi=(o,j,p)\in\mathcal{S}$, we let $k$ be the index of the other coordinate of $o$ and $i$ the index of the coordinate normal to $o$, so that $\set{i,j,k}=\set{1,2,3}$, and we say that a tetramer is \textbf{of type $\pi$} if it is $o$-oriented and has $x_j$-parity $p$.
Finally, for $z\in\Z^3$, we let $\eta_z:\R^3\to\R^3$ be the translation $v\mapsto v+z$, and, for an isometry $\varphi$ of $\R^3$ that preserves $\Z^3$ and a measure $\P$ on $\Omega$, we denote by $\varphi\P$ the push-forward of $\P$ under the induced map $\sigma\mapsto\set{\varphi(t)\mid t\in\sigma}$.
A Gibbs measure is \textbf{periodic} if it is invariant under the translations by a full-rank sublattice of $\Z^3$; the Gibbs measures themselves are defined in Section~\ref{IV-low:sec: hamiltonian}.

\begin{theorem}[Discotic smectic order]
    \label{IV-low:thm:main}
    Fix $\mu\in\R$ and $a>0$ such that $-4a<\mu<10a$, and let $q\coloneqq e^{-\beta(\mu/2+5a)}$.
    There exist constants $\beta_0,C,c>0$ such that, for all $\beta\ge\beta_0$ and all $\pi=(o,j,p)\in\mathcal{S}$, the model admits a unique Gibbs measure $\P_\pi$ with the following properties, where $i$ and $k$ are the indices associated with $\pi$.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-low:itm:main - invariance and extremality} $\P_\pi$ is extremal and invariant under the translations by $\Gamma_j\coloneqq\set{v\in\Z^3\mid v_j\in2\Z}=2\Z\vec{e}_j\oplus\Z\vec{e}_k\oplus\Z\vec{e}_i$.
        \item \label{IV-low:itm:main - tetramer probabilities} For all $t\in\F$,
        \begin{equation}
            \P_\pi(\sigma(t)=1)\in
            \begin{cases}
                \brackets[\big]{\tfrac{1}{2}-Ce^{-\beta a/2},\,\tfrac{1}{2}} & \text{if $t$ is of type $\pi$},\\
                \brackets[\big]{0,\,Ce^{-\beta a/2}} & \text{otherwise}.
            \end{cases}
        \end{equation}
        \item \label{IV-low:itm:main - decay of correlations} Let $A,B\subseteq\F$, and let $f,g:\Omega\to[-1,1]$ be measurable functions such that $f$ depends only on the restriction of $\sigma$ to $A$ and $g$ only on the restriction of $\sigma$ to $B$.
        Then,
        \begin{equation}
            \label{IV-low:eqn: main - covariance}
            \abs{\Cov_{\P_\pi}(f,g)}\le C\sum_{s\in A}\sup_{t\in B}\exp\set[\big]{-c\parentheses[\big]{\abs{s_i-t_i}+\abs{s_j-t_j}+q\abs{s_k-t_k}}},
        \end{equation}
        with the convention that the supremum over the empty set is zero.
    \end{enumerate}
    Furthermore, the following statements hold.
    \begin{enumerate}[label=(\alph*)]
        \setcounter{enumi}{3}
        \item \label{IV-low:itm:main - transformation} Let $z\in\Z^3$, and let $\varphi:\R^3\to\R^3$ be the coordinate permutation with $\varphi(\vec{e}_h)=\vec{e}_{\theta(h)}$ for a permutation $\theta$ of $\set{1,2,3}$.
        Then, $\varphi\eta_z\P_{o,j,p}=\P_{\varphi(o),\,\theta(j),\,p+z_j}$, where $\varphi(o)\in\cO$ is the orientation of the images under $\varphi$ of $o$-oriented tetramers.
        Moreover, $\eta_z\P_\pi=\P_\pi$ if and only if $z\in\Gamma_j$.
        \item \label{IV-low:itm:main - classification of periodic Gibbs measures} Every periodic Gibbs measure of the model is a convex combination of the twelve measures $\P_\pi$, $\pi\in\mathcal{S}$.
    \end{enumerate}
\end{theorem}

Theorem~\ref{IV-low:thm:main} establishes discotic smectic order in Model~IV at low temperature throughout the regime $-4a<\mu<10a$.
In the phase $\P_\pi$, with $\pi=(o,j,p)$, most tetramers are of type $\pi$.
Thus, they are $o$-oriented, and in every layer parallel to $o$, they occupy the strips $\set{2n+p\le x_j\le 2n+p+1}$, $n\in\Z$, which have width two and run along $\vec{e}_k$, and within which the tetramers slide freely.
Accordingly, the measure $\P_\pi$ is invariant under all translations along $\vec{e}_i$ and $\vec{e}_k$, but only under even translations along $\vec{e}_j$ (Theorem~\ref{IV-low:thm:main}\ref{IV-low:itm:main - invariance and extremality} and~\ref{IV-low:itm:main - transformation}).
The tetramers therefore form slabs of thickness two perpendicular to $\vec{e}_j$, with no positional order within each slab, and positional order in exactly one direction is the defining feature of a smectic phase.
Theorem~\ref{IV-low:thm:main}\ref{IV-low:itm:main - tetramer probabilities} quantifies this picture at the level of single tetramers.
There, the value one half reflects the sliding: a tetramer of type $\pi$ overlaps its translate by $\vec{e}_k$, and the invariance of $\P_\pi$ under this translation forces the two to be equally likely.
Theorem~\ref{IV-low:thm:main}\ref{IV-low:itm:main - decay of correlations} shows, in turn, that correlations decay exponentially in all directions, but on very different scales: on scales of order one across the strips and between layers, and on the scale $q^{-1}=e^{\beta(\mu/2+5a)}$ along the strips, which is the correlation length of a single strip (see Section~\ref{IV-low:sec: energy scales}).

It is instructive to compare Theorem~\ref{IV-low:thm:main} with its counterpart for Model~III~\cite{he2026discotic}.
There, the tetramers also form parallel layers, but each layer is a rigid square crystal, and the layers align so that the tetramers stack into columns; translational symmetry is then broken in two directions.
Allowing coplanar tetramers to attract when they are shifted against each other thus frees the layers to slide, and reduces the number of directions with broken translational symmetry from two to one.
The upper bound $\mu<10a$ in Theorem~\ref{IV-low:thm:main} has a transparent meaning, which we explain in Section~\ref{IV-low:sec: energy scales}, while the regime $\mu\ge 10a$, which the argument of this part does not cover, is treated by a different method in Part~\ref{part:IV-high}.

\subsection{Proof strategy}
\label{IV-low:sec: proof strategy}

The proof of Theorem~\ref{IV-low:thm:main} follows the degeneracy of the ground states through the successive choices that a low-temperature configuration must make: first the orientation of the tetramers, then the direction and the position of the strips in each layer, and finally the agreement of these choices across layers.
We begin with the two excitations that set the relevant length scales.

\subsubsection{Two energy scales}
\label{IV-low:sec: energy scales}

It is convenient to measure energies with the shifted Hamiltonian of Section~\ref{IV-low:sec: hamiltonian}.
Under it, a configuration pays $(\mu+4a)/4$ for each vacancy and $a/2$ for each \textbf{broken link}, that is, for each edge of $\Z^3$ that leaves a tetramer within its plane and does not lead to a coplanar tetramer; each tetramer has eight such edges, two across each of its sides.
The lower bound $\mu>-4a$ makes vacancies costly, and the ground states are exactly the configurations with neither vacancies nor broken links.

Consider, then, a ground state in which all tetramers are $x_1x_2$-oriented and the strips of the layer at height $h$ run along $\vec{e}_2$.
Each strip $\set{2n,2n+1}\times\Z\times\set{h}$ of this layer is a ladder, whose \textbf{rungs} are the pairs of vertices $\set{(2n,y,h),(2n+1,y,h)}$, $y\in\Z$, and each tetramer of the strip covers two consecutive rungs.
The cheapest way to excite the layer is to leave a rung empty, with the tetramers of the strip on one side of the rung shifted by one lattice spacing (Figure~\ref{IV-low:fig: model - layer}).
This creates two vacancies and six broken links, at an energy cost of
\begin{equation}
    \label{IV-low:eqn: empty rung energy}
    \alpha\coloneqq 2\cdot\frac{\mu+4a}{4}+6\cdot\frac{a}{2}=\frac{\mu}{2}+5a,
    \qquad\text{and we write}\qquad
    q\coloneqq e^{-\beta\alpha},
\end{equation}
in agreement with Theorem~\ref{IV-low:thm:main}.
A strip with empty rungs is thus a one-dimensional monomer-dimer system on its rungs, in which the tetramers play the role of dimers and the empty rungs that of monomers of activity $q$.
Its correlation length is of order $q^{-1}$ (Lemma~\ref{IV-low:lem: one-dimensional systems}).
Hence, over stretches much shorter than $q^{-1}$, a strip is typically rigid, fully packed with tetramers of a common $x_2$-parity, whereas over longer stretches its tetramers slide freely.

The second excitation couples adjacent layers.
A tetramer that is not $x_1x_2$-oriented meets two adjacent layers, and the cheapest such \textbf{transverse} tetramer occupies the same rung in both (Figure~\ref{IV-low:fig: model - transverse}).
It creates no vacancy, but it has eight broken links of its own, and each of its two rungs is surrounded by six broken links of the tetramers of its layer; its energy cost is therefore $10a$.

These two energies explain the regime of Theorem~\ref{IV-low:thm:main}.
The sliding entropy that selects the direction and the position of the strips within a layer, which we discuss next, becomes effective only on scales of order $q^{-1}$, and our argument requires the layer to be free of transverse tetramers on regions of that length.
A square of side $q^{-1}$ in a layer meets about $q^{-2}e^{-10\beta a}=e^{\beta\mu}$ transverse tetramers on average, which is large when $\mu>0$.
A rectangle of width $w$ and length $q^{-1}$, however, meets only about $wq^{-1}e^{-10\beta a}=we^{-\beta(10a-\mu)/2}$ of them, which is small precisely when $\mu<10a$.
Long, narrow rectangles therefore play a central role in our analysis.
The condition $\mu<10a$ is the counterpart of the condition $\mu<3a$ in our work on Model~I~\cite{he2025extended}, where it ensures that misaligned dimers are rare on the correlation length of the one-dimensional reference system; in both models, the threshold is exactly where the two elementary excitations have the same energy.

\subsubsection{Orientation and strips}
\label{IV-low:sec: overview - orientation and strips}

Orientational order is energetic, and we obtain it as Heilmann and Lieb did~\cite{heilmann1979lattice}.
A $2\times2\times2$ cube of vertices that are not all covered by tetramers of a single orientation contains a vacancy or a broken link, so the chessboard estimate makes such cubes rare; the remaining cubes then form a unique infinite component, whose common orientation labels the phase (Section~\ref{IV-low:sec: orientation}).
In the same section, we also bound the probability of local defects of a prescribed energy, a bound that is used in all later sections.

Within a layer, by contrast, the selection of a direction and a position for the strips is entropic, and we adapt the approach of Hadas and Peled to the hard-square model~\cite{hadas2026columnar}.
Following them, we note that the boundaries between the tetramers of a layer with different parities form straight segments, called \textbf{sticks}, and that sticks of different directions cannot meet.
A rectangle is \textbf{properly divided} if a stick crosses both the rectangle and a slightly smaller concentric one.
Hadas and Peled showed that mesoscopic squares in a dense packing of hard squares are typically properly divided, because a square that is not forfeits the sliding entropy of its columns.
We prove the analogous estimate for rectangles in a layer that meet no transverse tetramer, with the activity $q$ of empty rungs as the small parameter: such a rectangle $R$ fails to be properly divided with probability at most of order $e^{-cq\abs{R}}$ (Lemma~\ref{IV-low:lem:hp}).
For this bound to be useful, the area of $R$ must be large compared with $q^{-1}$, while, as explained above, $R$ must be narrow enough to avoid transverse tetramers; rectangles of width $w$ and length of order $q^{-1}$, with $w$ a large constant, meet both requirements.
Since perpendicular sticks cannot cross, properly divided rectangles that overlap enough are divided in the same direction.
By connecting such a narrow rectangle to its transpose through a chain of rectangles of comparable area, we show that a typical layer is divided in a single direction, and then by sticks of a single parity (Section~\ref{IV-low:sec: strips}).
This assigns to every layer a label $(j,p)$, and we deduce two estimates at prescribed locations (Section~\ref{IV-low:sec: pointwise}).
On the one hand, a prescribed vertex fails to be covered by a tetramer of the corresponding type with probability at most of order $e^{-\beta(\alpha-\delta)}$, for any $\delta>0$.
On the other hand, a transverse tetramer that is \textbf{incompatible} with a layer, in the sense that it does not occupy a rung of the strips of that layer, costs at least $W\coloneqq\min\set{16a,\mu/2+12a}$, which exceeds the cost $10a$ of the transverse tetramer in Figure~\ref{IV-low:fig: model - transverse}.

\subsubsection{Synchronization of adjacent layers}
\label{IV-low:sec: overview - synchronization}

It remains to show that all layers carry the same label.
Since parallel tetramers in different layers do not interact, the labels of adjacent layers can only be coupled through transverse tetramers, and, as for Model~III~\cite{he2026discotic}, the coupling is entropic.
Indeed, a transverse tetramer can occupy a rung in both of the layers it meets only if their strips share this rung, which happens for every rung when the two layers have the same label and for no rung otherwise.
Hence, between layers with different labels, every transverse tetramer is incompatible with one of them and costs at least $W>10a$, and such layers admit far fewer transverse tetramers of low energy than layers with the same label.

To turn this into a proof, we compare a sample of the model, through the Gibbs variational principle, with a modified configuration in which the layers are synchronized (Section~\ref{IV-low:sec: synchronization}).
The modification first deletes the transverse tetramers between adjacent layers with different labels, which costs little because they are rare, and then applies to each maximal run of layers with a common label an isometry of the plane that maps this label to a fixed one.
Along each interface where the labels used to differ, it finally inserts transverse tetramers, as follows.
On a window of length $L$ along a strip, in which the strips of both layers are fully packed, an insertion replaces the tetramers by one transverse tetramer at some rung $u$, one empty rung in each layer, and shifted tetramers in between (Figure~\ref{IV-low:fig:switch}).
Such an insertion costs at most $10a+2\alpha$, and a window admits of order $L^3$ of them, since $u$ and the two empty rungs may be chosen almost independently.
We take $L=e^{\beta(\alpha-\eta)}$ for a small $\eta>0$, slightly below the correlation length of the strips, so that most windows are fully packed.
Since $\alpha<10a$, we have $L^3e^{-\beta(10a+2\alpha)}=e^{-\beta(10a-\alpha+3\eta)}\ll 1$, and the insertions yield a gain of entropy, net of their energy cost, per unit area of order
\begin{equation}
    \frac{1}{L}\log\parentheses[\big]{1+L^3e^{-\beta(10a+2\alpha)}}\approx L^2e^{-\beta(10a+2\alpha)}=e^{-\beta(10a+2\eta)}.
\end{equation}
This gain exceeds the cost of deleting the transverse tetramers at mismatched interfaces, which is of order $e^{-\beta(W-\delta)}$ up to factors of $\beta$, as soon as $\eta$ and $\delta$ are small, because $W>10a$.
Consequently, interfaces between layers with different labels have zero density, and all layers share the same label (Proposition~\ref{IV-low:prop:sync}).

\subsubsection{Uniqueness and decay of correlations}
\label{IV-low:sec: overview - uniqueness}

Finally, we show that each label determines a unique Gibbs measure, with the decay of correlations asserted in Theorem~\ref{IV-low:thm:main}\ref{IV-low:itm:main - decay of correlations} (Section~\ref{IV-low:sec: uniqueness}).
For Model~III, we used the disagreement percolation method of van den Berg~\cite{van1993uniqueness}.
Here, as for Models~II and~V~\cite{he2026nematic}, we rely instead on the cluster swapping method of Sheffield~\cite{sheffield2005random}, which allows a vacancy in one of two samples to interrupt the propagation of their differences along a strip.
Given independent samples from two periodic Gibbs measures with the same label, we build a graph on the vertices at which they differ, whose components, the \textbf{swappable clusters}, can be swapped between the two samples without changing their joint weight; uniqueness then follows once these clusters are shown to be finite.
Within a strip in which both samples consist of tetramers of the same type, the samples differ only by sliding, and a swappable cluster can follow the strip for as long as both samples remain fully packed.
An empty rung in either sample stops it, however, and empty rungs occur about once every $q^{-1}$ rungs along each strip.
We therefore equip cells of width of order one and length of order $q^{-1}$ along the strips with barriers: bands along the sides of the cell, in which every row meets a tetramer of the type of the phase in both samples, and empty rungs of one of the samples near both ends of every strip of the cell.
A cell with such barriers is \textbf{sealed}, and a swappable cluster that meets a sealed cell stays within a bounded number of cells from it (Lemma~\ref{IV-low:lem:trap}).
A Peierls argument for the cells that are not sealed then shows that swappable clusters are exponentially unlikely to be large, at the anisotropic rates of Theorem~\ref{IV-low:thm:main}\ref{IV-low:itm:main - decay of correlations}.
Uniqueness, extremality, and the classification of periodic Gibbs measures then follow by standard arguments.

\subsection{Organization of this part}
\label{IV-low:sec: organization}

Section~\ref{IV-low:sec: preliminaries} collects the definitions and tools used throughout this part: the shifted Hamiltonian, the ground states, the chessboard estimate, and the Peierls argument for rare sets.
Section~\ref{IV-low:sec: orientation} establishes orientational order and bounds the probability of local defects of a prescribed energy.
Section~\ref{IV-low:sec: strips} shows that each layer selects a direction and a position for its strips, and Section~\ref{IV-low:sec: pointwise} turns this selection into estimates at prescribed vertices and tetramers.
Section~\ref{IV-low:sec: synchronization} proves that adjacent layers are synchronized, and Section~\ref{IV-low:sec: uniqueness} completes the proof of Theorem~\ref{IV-low:thm:main} by cluster swapping.
Finally, Appendix~\ref{IV-low:appx: parameters} lists the parameters and terms used in this part.

\section{Preliminaries}
\label{IV-low:sec: preliminaries}

This section fixes the notation and collects the tools on which the rest of this part relies.
We first rewrite the Hamiltonian as a sum of nonnegative local terms, which identifies the ground states of the model and the energy cost of every local defect.
We then recall two tools from earlier work: the chessboard estimate, which converts energy costs into bounds on probabilities, and the Peierls argument for rare sets, which turns bounds on local events into information about the large-scale geometry of typical configurations.

\subsection{Basic definitions}
\label{IV-low:sec: basic definitions}

We begin with the conventions used throughout this part, most of which agree with those of~\cite{he2026discotic}.
Recall that we identify each plaquette of $\Z^3$ with its geometric center, so that
\begin{equation}
    \label{IV-low:eqn: identification of plaquettes with centers}
    \F\equiv
    \brackets[\big]{\parentheses[\big]{\tfrac12+\Z}\times\parentheses[\big]{\tfrac12+\Z}\times\Z}
    \cup \brackets[\big]{\Z\times\parentheses[\big]{\tfrac12+\Z}\times\parentheses[\big]{\tfrac12+\Z}}
    \cup \brackets[\big]{\parentheses[\big]{\tfrac12+\Z}\times\Z\times\parentheses[\big]{\tfrac12+\Z}}.
\end{equation}
Each $t\in\F$ is a closed unit square with four vertices in $\Z^3$, and two tetramers intersect if and only if they share a vertex.
A vertex $x\in\Z^3$ is \textbf{covered} by a configuration $\sigma$ if it is a vertex of a tetramer of $\sigma$, which is then unique.

The coordinate that is not among the coordinates of an orientation $o\in\cO$, and the corresponding basis vector, are \textbf{normal} to $o$.
Thus, if $x_i$ is normal to $o$, then all $o$-oriented tetramers have an integer $x_i$-coordinate, and, for $h\in\Z$, we refer to $\set{x\in\Z^3\mid x_i=h}$ as the \textbf{layer} of orientation $o$ at height $h$.
An $o$-oriented tetramer lies in a single such layer, whereas a tetramer of any other orientation meets two adjacent layers of orientation $o$, in two vertices each.
We identify each layer with $\Z^2$ whenever this is convenient.

On $\Z^d$, $d\in\set{2,3}$, we use two notions of adjacency: two vertices are \textbf{$\Box$-adjacent} if their $\ell^1$-distance is one, and \textbf{$\boxtimes$-adjacent} if their $\ell^\infty$-distance is one.
Paths, connected sets, and components are understood with respect to $\Box$-adjacency unless $\boxtimes$-adjacency is specified.
The \textbf{edges} of $\Z^3$ are the pairs of $\Box$-adjacent vertices, and an edge $\set{x,y}$ is \textbf{parallel} to $o\in\cO$ if $y-x=\pm\vec{e}_j$ for some $j\in o$.
For $A\subseteq\Z^d$, we write $\diam_\infty(A)\coloneqq\max_{u,v\in A}\norm{u-v}_\infty$.

Next, a \textbf{box} is a closed, axis-aligned rectangular region in $\R^3$ with corners at the centers of the unit cubes of $\Z^3$: for $v=(v_1,v_2,v_3)\in(1/2+\Z)^3$ and $L_1,L_2,L_3\in\Z_{>0}$, we write
\begin{equation}
    \rect{L_1\times L_2\times L_3}{v}\coloneqq[v_1,v_1+L_1]\times[v_2,v_2+L_2]\times[v_3,v_3+L_3],
\end{equation}
and we abbreviate $\mathrm{R}_{L_1\times L_2\times L_3}\coloneqq\rect{L_1\times L_2\times L_3}{(-1/2,-1/2,-1/2)}$.
A box is \textbf{even} if its side lengths are all even, and $\abs{R}$ denotes the volume of a box $R$, which is also the number of vertices of $\Z^3$ that it contains.
For $n\ge1$, we write $\Lambda_n\coloneqq\mathrm{R}_{n!\times n!\times n!}$.

Finally, we equip $\Omega$ with the subspace topology inherited from the product topology on $\set{0,1}^\F$ and with the corresponding Borel $\sigma$-algebra, which we denote by $\sF$.
Given a bounded region $\Lambda\subseteq\R^3$ and $\rho\in\Omega$, the set of configurations in $\Lambda$ with \textbf{$\rho$-boundary condition} is
\begin{equation}
    \label{IV-low:eqn: prescribed boundary condition}
    \Omega^\rho_\Lambda\coloneqq\set{\sigma\in\Omega\mid\sigma(t)=\rho(t)\text{ for all }t\in\F\setminus\Lambda},
\end{equation}
and, if $\Lambda$ is a box, the set of \textbf{$\Lambda$-periodic} configurations is
\begin{equation}
    \Omega^\per_\Lambda\coloneqq\set[\big]{\sigma\in\Omega\mid\sigma(t)=\sigma(t+\Side_i(\Lambda)\vec{e}_i)\text{ for all }t\in\F\text{ and }i\in\set{1,2,3}},
\end{equation}
where $\Side_i(\Lambda)$ is the $i$th side length of $\Lambda$.
Given $A\subseteq\R^3$, a measurable function $f:\Omega\to\R$ is \textbf{$A$-local} if $f(\sigma)$ depends only on the restriction of $\sigma$ to $A\cap\F$.

\subsection{Hamiltonian and Gibbs measures}
\label{IV-low:sec: hamiltonian}

From now on, we fix $\mu\in\R$ and $a>0$ such that $-4a<\mu<10a$, and we suppress them from the notation.
The lower bound is used immediately below, whereas the upper bound is first used in Section~\ref{IV-low:sec: strips}.

Since the formal Hamiltonian~\eqref{IV-low:eqn: formal Hamiltonian} rewards every contact between coplanar tetramers, energies are best measured relative to fully packed configurations, in which all possible contacts are realized.
To this end, given $\sigma\in\Omega$, $o\in\cO$, and $x\in\Z^3$, let $D_o(x)=D_o^\sigma(x)\in\set{0,1}$ indicate that $x$ is covered by an $o$-oriented tetramer of $\sigma$.
Thus, $x$ is a vacancy of $\sigma$ if and only if $\sum_{o\in\cO}D_o(x)=0$.
Every tetramer $t$ is incident to eight edges that are parallel to its orientation and have exactly one endpoint in $t$, two across each of its sides.
A \textbf{broken link} of $\sigma$ is a pair $(t,e)$ of a tetramer $t\in\sigma$ and one of these eight edges $e$ whose other endpoint is not covered by a tetramer coplanar with $t$.
Since a tetramer that covers a vertex in the plane of an $o$-oriented tetramer is coplanar with it if and only if it is $o$-oriented, the broken links of $o$-oriented tetramers correspond exactly to the edges $\set{x,y}$ parallel to $o$ such that $D_o(x)\ne D_o(y)$.
With these definitions, the Hamiltonian~\eqref{IV-low:eqn: formal Hamiltonian} can be rewritten, formally, as
\begin{equation}
    \label{IV-low:eqn: shifted Hamiltonian}
    \frac{\mu+4a}{4}\abs{\Z^3}+H(\sigma)
    =\frac{\mu+4a}{4}\sum_{x\in\Z^3}\parentheses[\bigg]{1-\sum_{o\in\cO}D_o(x)}
    +\frac{a}{2}\sum_{o\in\cO}\sum_{\substack{\set{x,y}\text{ edge}\\\text{parallel to }o}}\abs{D_o(x)-D_o(y)}.
\end{equation}
Here, the first sum on the right-hand side counts the vacancies of $\sigma$, and, by the above, the double sum counts its broken links.

To verify~\eqref{IV-low:eqn: shifted Hamiltonian}, fix $o\in\cO$, and write $\sigma_o$ for the set of $o$-oriented tetramers of $\sigma$ and $N_o(\sigma)$ for the number of edges that join two distinct tetramers of $\sigma_o$; these tetramers are necessarily coplanar, since the edge joining them is parallel to $o$.
The edges parallel to $o$ whose endpoints are both covered by $\sigma_o$ are the four edges of each tetramer of $\sigma_o$ and the $N_o(\sigma)$ edges joining distinct ones.
Since every vertex is incident to four edges parallel to $o$, it follows that
\begin{align}
    \sum_{\substack{\set{x,y}\text{ edge}\\\text{parallel to }o}}\abs{D_o(x)-D_o(y)}
    &=\sum_{\substack{\set{x,y}\text{ edge}\\\text{parallel to }o}}\parentheses[\big]{D_o(x)+D_o(y)-2D_o(x)D_o(y)}
    \nonumber\\
    &=16\abs{\sigma_o}-2\parentheses[\big]{4\abs{\sigma_o}+N_o(\sigma)}
    =8\abs{\sigma_o}-2N_o(\sigma).
\end{align}
Summing over $o\in\cO$, and noting that $\sigma$ has $\abs{\Z^3}-4\abs{\sigma}$ vacancies and that each edge joining two distinct coplanar tetramers is counted in exactly one of the numbers $N_o(\sigma)$, we obtain~\eqref{IV-low:eqn: shifted Hamiltonian} from~\eqref{IV-low:eqn: formal Hamiltonian}.

For clarity, we recast~\eqref{IV-low:eqn: shifted Hamiltonian} using the standard notion of potentials (see~\cite[Section~6.3.2]{friedli2017statistical} or~\cite[(2.2)]{georgii2011gibbs}).
Let $B\subseteq\F$ be bounded, which we write as $B\Subset\F$.
\begin{enumerate}
    \item If $B$ is the set of the twelve plaquettes containing a vertex $v\in\Z^3$, let $\Phi_B(\sigma)\coloneqq\frac{1}{4}(\mu+4a)\indicator{\set{v\text{ is a vacancy of }\sigma}}$.
    \item If $B$ is the set of the six $o$-oriented plaquettes containing $x$ or $y$, for some $o\in\cO$ and some edge $\set{x,y}$ parallel to $o$, let $\Phi_B(\sigma)\coloneqq\frac{1}{2}a\abs{D_o(x)-D_o(y)}$.
    \item Otherwise, let $\Phi_B(\sigma)\coloneqq0$.
\end{enumerate}
The shifted formal Hamiltonian is then $\sum_{B\Subset\F}\Phi_B(\sigma)$, and its adaptation to finite volumes is standard (see~\cite[(6.24)]{friedli2017statistical} or~\cite[(2.3)]{georgii2011gibbs}).
Namely, if $\Lambda\subseteq\R^3$ is bounded and $\#$ denotes a boundary condition on $\Lambda$, then the finite-volume Hamiltonian for configurations in $\Lambda$ with $\#$-boundary condition is
\begin{equation}
    \label{IV-low:eqn: finite-volume Hamiltonian}
    H^\#_{\Lambda}(\sigma)\coloneqq\sum_{\substack{B\Subset\F\\ B\cap\Lambda\ne\emptyset}}\Phi_B(\sigma),
\end{equation}
except that, for the periodic boundary condition, the sum runs instead over a complete set of representatives of the classes of sets $B\Subset\F$ under the translations by $\set{\Side_i(\Lambda)\vec{e}_i\mid i\in\set{1,2,3}}$.
All terms of~\eqref{IV-low:eqn: shifted Hamiltonian} are nonnegative, and each depends on the configuration near a single vertex or edge.
Consequently, if two configurations differ only inside a bounded region, then the difference between their energies is the difference between the finitely many terms that are affected, and we use this observation repeatedly to compute the energy cost of local modifications.

We now define the Gibbs measures.
Let $\Lambda\subseteq\R^3$ be bounded, and let $\#$ denote a boundary condition on $\Lambda$.
The weight of a configuration $\sigma\in\Omega^\#_\Lambda$ is $w^\#_{\Lambda;\beta}(\sigma)\coloneqq e^{-\beta H^\#_{\Lambda}(\sigma)}$, so that each vacancy carries a penalty factor of $e^{-\beta(\mu+4a)/4}$ and each broken link a penalty factor of $e^{-\beta a/2}$.
The finite-volume Gibbs measure on $\Lambda$ with $\#$-boundary condition is
\begin{equation}
    \P^\#_{\Lambda;\beta}(\sigma)\coloneqq\frac{w^\#_{\Lambda;\beta}(\sigma)}{Z^\#_{\Lambda;\beta}}\quad\text{for }\sigma\in\Omega^\#_\Lambda,
    \qquad\text{where}\qquad
    Z^\#_{\Lambda;\beta}\coloneqq\sum_{\sigma\in\Omega^\#_\Lambda}w^\#_{\Lambda;\beta}(\sigma)
\end{equation}
is the partition function, and, for $E\subseteq\Omega$, we write
\begin{equation}
    \label{IV-low:eqn: constrained partition function}
    Z^\#_{\Lambda;\beta}(E)\coloneqq\sum_{\sigma\in\Omega^\#_\Lambda\cap E}w^\#_{\Lambda;\beta}(\sigma)
\end{equation}
for the $E$-constrained partition function.
Infinite-volume Gibbs measures are then defined through the standard Dobrushin--Lanford--Ruelle formalism; see~\cite[Section~6.2.1]{friedli2017statistical} or~\cite[(2.9)]{georgii2011gibbs}.

\subsection{Ground states}
\label{IV-low:sec: ground states}

We now describe the ground states of the model, whose large degeneracy is the starting point of the whole analysis.
A \textbf{ground state} is a configuration with neither vacancies nor broken links, that is, a configuration at which every term on the right-hand side of~\eqref{IV-low:eqn: shifted Hamiltonian} vanishes.
Since all these terms are nonnegative, every ground state is also a ground state in the sense of Georgii~\cite[Definition~(6.18)]{georgii2011gibbs}.
The ground states are built from tilings of the plane by $2\times2$ squares, and we start with the structure of these tilings.
In the statement below, a plaquette of $\Z^2$ is a closed unit square with its four vertices in $\Z^2$, and its $x_j$-parity, $j\in\set{1,2}$, is the parity of the smaller $x_j$-coordinate of its vertices.

\begin{lemma}
    \label{IV-low:lem: tilings of the plane}
    Let $T$ be a set of plaquettes of $\Z^2$ such that every vertex of $\Z^2$ is a vertex of exactly one plaquette of $T$.
    Then, there exist $j\in\set{1,2}$ and $p\in\Z/2\Z$ such that every plaquette of $T$ has $x_j$-parity $p$.
    In that case, for each $n\in\Z$, the plaquettes of $T$ within the strip $\set{x\in\Z^2\mid x_j\in\set{2n+p,2n+p+1}}$ tile it, and they all have the same parity of their other coordinate.
\end{lemma}

In other words, a tiling of the plane by $2\times2$ squares consists of parallel strips of width two, each of which is a stack of squares that may be shifted along the strip independently of the others (Figure~\ref{IV-low:fig: model - layer}).
This fact is classical (cf.~\cite[Section~1]{hadas2026columnar}), and we include a short proof, which uses the observation of Hadas and Peled that boundaries between misaligned squares propagate along straight lines.

\begin{proof}
    We identify each plaquette with its corner, the pair $(c_1,c_2)\in\Z^2$ of the smaller coordinates of its vertices.
    Two plaquettes of $T$ are horizontally adjacent if one contains a vertex $(x_1,x_2)$ and the other contains $(x_1+1,x_2)$; their corners then have the form $(c_1,c_2)$ and $(c_1+2,c_2')$ with $\abs{c_2-c_2'}\le1$.
    Vertical adjacency is defined analogously.

    Suppose first that two horizontally adjacent plaquettes of $T$ have corners $(c_1,c_2)$ and $(c_1+2,c_2+1)$.
    The vertex $(c_1+1,c_2+2)$ cannot belong to a plaquette with corner $(c_1,c_2+1)$, $(c_1+1,c_2+1)$, or $(c_1+1,c_2+2)$, since each of these plaquettes would intersect one of the two given ones.
    Hence, it belongs to the plaquette with corner $(c_1,c_2+2)$.
    This plaquette and the one with corner $(c_1+2,c_2+1)$ are again horizontally adjacent and offset, now with the right one lower, and the mirror image of the same argument shows that the vertex $(c_1+2,c_2+3)$ belongs to the plaquette with corner $(c_1+2,c_2+3)$.
    Iterating upward, and by symmetry downward, we find that $T$ contains all plaquettes with corners in $\set{c_1}\times(c_2+2\Z)$ and in $\set{c_1+2}\times(c_2+1+2\Z)$.
    The case of corners $(c_1,c_2)$ and $(c_1+2,c_2-1)$ follows by reflection in a horizontal line.
    Thus, as soon as two horizontally adjacent plaquettes are offset, the column $\set{c_1,c_1+1}\times\Z$ containing the left one is tiled by a vertical stack of plaquettes with corners in $\set{c_1}\times\Z$.

    In that case, no two vertically adjacent plaquettes of $T$ are offset.
    Otherwise, by the symmetric argument, there would be a row $\Z\times\set{d,d+1}$ tiled by plaquettes with corners in $(d_1+2\Z)\times\set{d}$, such that the plaquettes directly above the row have corners in $(d_1'+2\Z)\times\set{d+2}$ with $d_1'-d_1$ odd.
    However, the vertices $(c_1,d)$ and $(c_1,d+2)$ both belong to plaquettes of the stack in the column $\set{c_1,c_1+1}\times\Z$, whose corners have first coordinate $c_1$, which forces $c_1\equiv d_1\equiv d_1'\pmod 2$, a contradiction.
    As a result, all vertically adjacent plaquettes are aligned, and the vertex directly above the top row of any plaquette with corner $(c_1',c_2')$ is covered by the plaquette with corner $(c_1',c_2'+2)$, since the plaquettes with corners $(c_1'-1,c_2'+1)$ and $(c_1',c_2'+1)$ would intersect the given one, and the plaquette with corner $(c_1'-1,c_2'+2)$ would be offset from it.
    Therefore, every column $\set{c_1',c_1'+1}\times\Z$ containing the corner of a plaquette of $T$ is tiled by a vertical stack, and, since these columns partition $\Z^2$, their first coordinates $c_1'$ all have the same parity $p$.
    This proves the lemma with $j=1$.

    By symmetry, the lemma holds with $j=2$ if two vertically adjacent plaquettes are offset.
    Finally, if no two adjacent plaquettes are offset, then all plaquettes have corners in $(p_1,p_2)+2\Z^2$ for some $p_1,p_2\in\Z/2\Z$, and the lemma holds with either value of $j$.
\end{proof}

\begin{proposition}
    \label{IV-low:prop: ground states}
    A configuration $\omega$ is a ground state if and only if there exists $o\in\cO$ such that every vertex of $\Z^3$ is covered by an $o$-oriented tetramer of $\omega$.
    In that case, the $o$-oriented tetramers in each layer of orientation $o$ tile it as described in Lemma~\ref{IV-low:lem: tilings of the plane}.
\end{proposition}

\begin{proof}
    Suppose that $\omega$ is a ground state.
    Since $\omega$ has no broken links, the function $D_o$ is constant along every edge parallel to $o$, so it depends only on the coordinate normal to $o$, for each $o\in\cO$.
    Since $\omega$ has no vacancies, moreover, $\sum_{o\in\cO}D_o\equiv1$.
    Hence, the three functions $D_{x_1x_2}$, $D_{x_2x_3}$, and $D_{x_3x_1}$, which depend only on $x_3$, $x_1$, and $x_2$, respectively, sum to one, and each of them must therefore be constant.
    Indeed, if $D_{x_1x_2}$ took different values at two vertices that differ only in their $x_3$-coordinates, then so would $D_{x_2x_3}+D_{x_3x_1}$, which does not depend on $x_3$; the other two functions are treated in the same way.
    Thus, exactly one of them is identically one, which proves the forward direction, and the description of each layer follows from Lemma~\ref{IV-low:lem: tilings of the plane}.
    Conversely, if every vertex is covered by an $o$-oriented tetramer of $\omega$, then $\omega$ has no vacancies, $D_o\equiv1$, and $D_{o'}\equiv0$ for $o'\ne o$, so $\omega$ has no broken links.
\end{proof}

Proposition~\ref{IV-low:prop: ground states} shows that the ground states are highly degenerate: once the orientation $o$ is chosen, each layer of orientation $o$ independently chooses the direction and the position of its strips, and then the sliding offset of each of them.
We record the terminology for this structure.
Given a phase label $\pi=(o,j,p)$ and a layer of orientation $o$, the \textbf{strips} of $\pi$ in the layer are the sets of vertices of the layer whose $x_j$-coordinates lie in $\set{2n+p,2n+p+1}$, for some $n\in\Z$.
Each strip has width two and runs along $\vec{e}_k$, where $k$ is the index associated with $\pi$, and it is partitioned into its \textbf{rungs}, the pairs $\set{x,x+\vec{e}_j}$ of its vertices with $x_j\equiv p\pmod 2$.
The tetramers of type $\pi$ in the layer are exactly the $o$-oriented tetramers that cover two consecutive rungs of one of these strips.
By Lemma~\ref{IV-low:lem: tilings of the plane}, the layers of a ground state are tiled by tetramers of type $\pi$ for some $\pi$, which may depend on the layer.

When a layer consists of tetramers of type $\pi$ and of vacancies, and every vacancy belongs to an empty rung, each strip of $\pi$ is a one-dimensional monomer-dimer system on its rungs, with the tetramers as dimers and the empty rungs as monomers (Figure~\ref{IV-low:fig: model - transverse}).
By~\eqref{IV-low:eqn: empty rung energy}, an isolated empty rung in such a layer costs $\alpha$, and adjacent empty rungs cost less, since their boundaries overlap; thus, the monomers have activity at least $q=e^{-\beta\alpha}$.
The following elementary lemma records the partition functions of these systems, which we use in Sections~\ref{IV-low:sec: strips} and~\ref{IV-low:sec: uniqueness}.

\begin{lemma}
    \label{IV-low:lem: one-dimensional systems}
    Let $0<q\le1$ and $\rho\coloneqq(q+\sqrt{q^2+4})/2$.
    For $m\ge0$, let $Z_m$ be the sum of $q^{\#\text{monomers}}$ over the monomer-dimer coverings of a path with $m$ vertices, and, for $m\ge3$, let $Z^{\mathrm{cyc}}_m$ be the analogous sum for a cycle with $m$ vertices.
    Then,
    \begin{equation}
        Z_m=\frac{\rho^{m+1}-(-\rho^{-1})^{m+1}}{\rho+\rho^{-1}}
        \qquad\text{and}\qquad
        Z^{\mathrm{cyc}}_m=\rho^m+(-\rho^{-1})^m.
    \end{equation}
    In particular, if $m$ is even, then $Z_m\ge\frac{1}{2}e^{qm/3}$ and $Z^{\mathrm{cyc}}_m\ge e^{qm/3}$.
\end{lemma}

\begin{proof}
    The numbers $\rho$ and $-\rho^{-1}$ are the eigenvalues of the transfer matrix $\begin{psmallmatrix}q&1\\1&0\end{psmallmatrix}$, whose trace is $q$ and whose determinant is $-1$.
    Classifying the coverings of a path by the status of its last vertex yields the recursion $Z_m=qZ_{m-1}+Z_{m-2}$ with $Z_0=1$ and $Z_1=q$, and the formula for $Z_m$ follows by induction, since $\rho$ and $-\rho^{-1}$ are the roots of $x^2=qx+1$.
    Similarly, $Z^{\mathrm{cyc}}_m$ is the trace of the $m$th power of the transfer matrix.
    For even $m$, the formulas give $Z_m\ge\rho^{m+1}/(\rho+\rho^{-1})\ge\rho^m/2$ and $Z^{\mathrm{cyc}}_m\ge\rho^m$, since $\rho\ge1$.
    It remains to note that $\rho\ge1+q/2\ge e^{q/3}$ for $0<q\le1$.
\end{proof}

The ratio of the absolute values of the two eigenvalues is $\rho^{-2}=1-q+\order{q^2}$, so correlations in such a system decay on the scale $q^{-1}$; this is the correlation length of a strip referred to in Section~\ref{IV-low:sec: energy scales}.

\subsection{Reflection positivity and the chessboard estimate}
\label{IV-low:sec: chessboard}

The chessboard estimate converts the energy cost of a local event into a bound on its probability.
We formulate it as in~\cite[Section~2.3]{he2026discotic}, which builds on~\cite[Section~3]{hadas2026columnar} and~\cite[Section~2.3]{he2025extended}, and we only explain why reflection positivity holds for Model~IV.

We begin with some notation.
Let $R=\rect{L_1\times L_2\times L_3}{z}$ be a box.
The \textbf{grid} of $R$ is $G^R\coloneqq(z_1+L_1\Z)\times(z_2+L_2\Z)\times(z_3+L_3\Z)$, and we write $\cL^R\coloneqq L_1\Z\times L_2\Z\times L_3\Z$ for the corresponding lattice of translations.
Let $T^R$ be the group generated by the reflections in the planes perpendicular to the coordinate axes that pass through points of $G^R$.
These planes bisect edges of $\Z^3$, so the reflections in them map $\F$ onto itself and preserve all terms of~\eqref{IV-low:eqn: shifted Hamiltonian}.
For each $v\in G^R$, there is a unique $\tau_{R,v}\in T^R$ that maps $R$ onto $\rect{L_1\times L_2\times L_3}{v}$.
Given $f:\Omega\to\R$ and $\tau\in T^R$, we define $(\tau f)(\sigma)\coloneqq f(\sigma\circ\tau)$.

\begin{lemma}
    \label{IV-low:lem: reflection positivity}
    Let $R=\rect{L_1\times L_2\times L_3}{z}$ be a box and $f:\Omega\to\R$ be $R$-local.
    If
    \begin{equation}
        (\Lambda,\tau)\in\set[\big]{
            (\mathrm{R}_{2L_1\times L_2\times L_3},\tau_{R,z+L_1\vec{e}_1}),
            (\mathrm{R}_{L_1\times 2L_2\times L_3},\tau_{R,z+L_2\vec{e}_2}),
            (\mathrm{R}_{L_1\times L_2\times 2L_3},\tau_{R,z+L_3\vec{e}_3})
        },
    \end{equation}
    then $\P_{\Lambda;\beta}^\per(f\cdot\tau f)\ge 0$.
\end{lemma}

\begin{proof}
    We sketch the argument of Heilmann and Lieb~\cite[Section~3]{heilmann1979lattice} in our notation; see~\cite[Proof of Lemma~2.2]{he2025extended} for the details in the case of a monomer-dimer model.
    Consider the first case, the others being analogous, and regard $\Lambda$ as a torus, which the two reflection planes of $\tau$ divide into $R$ and $\tau R$.
    Condition on the set of tetramers that cross these planes, each of which is mapped to itself by $\tau$.
    Given this set, the remaining tetramers on the two sides are subject to separate hard-core constraints, and the terms of~\eqref{IV-low:eqn: shifted Hamiltonian} split into terms that depend on one side only and the terms that belong to the edges crossing the planes, which concern broken links.
    Each of the latter has the form $\frac{a}{2}\abs{s-s'}$, where $s,s'\in\set{0,1}$ are the values of some $D_o$ at the two endpoints of the edge, which $\tau$ maps to each other.
    Since the matrix $(e^{-\beta a\abs{s-s'}/2})_{s,s'\in\set{0,1}}$ is positive semidefinite, each factor $e^{-\beta a\abs{s-s'}/2}$ can be written as $\sum_{l=1}^{2}\lambda_l\phi_l(s)\phi_l(s')$ with $\lambda_1,\lambda_2\ge0$.
    Expanding the product of these factors writes the unnormalized expectation of $f\cdot\tau f$ as a sum of terms of the form $\lambda X^2$, where $\lambda\ge0$ and $X$ is a sum over the configurations on one side of the planes; since $\tau$ maps one side onto the other, the sum over the other side, with $f$ replaced by $\tau f$, is the same number $X$.
    The expectation is therefore nonnegative.
\end{proof}

If $\Lambda$ is a box such that $2\Side_i(R)$ divides $\Side_i(\Lambda)$ for all $i\in\set{1,2,3}$, then $R$ is a \textbf{block} of $\Lambda$, and we set $T^R_\Lambda\coloneqq T^R/\cL^\Lambda$.
Given an $R$-local function $f:\Omega\to\R$, its \textbf{$(R,\Lambda)$-chessboard seminorm} is
\begin{equation}
    \label{IV-low:eqn: finite-volume chessboard seminorm}
    \norm{f}_{R\mid\Lambda}\coloneqq\P_{\Lambda;\beta}^\per\parentheses[\Bigg]{\prod_{\tau\in T_\Lambda^R}\tau f}^{1/\abs{T_\Lambda^R}},
\end{equation}
and the name is justified by the fact that $\norm{\cdot}_{R\mid\Lambda}$ has the standard properties of a seminorm~\cite[Proposition~3.3]{hadas2026columnar}.
The product inside the expectation is the \textbf{disseminated} version of $f$: it asks for $f$, or its reflection, to hold in every block of $\Lambda$ simultaneously.
More generally, for $m\ge1$, we regard an element $(\sigma_l)_{l=1}^m\in\Omega^m$ as a joint configuration, that is, as the map $t\mapsto(\sigma_l(t))_{l=1}^m$ on $\F$, so that locality and the action of $T^R$ extend to functions on $\Omega^m$; we equip $\Omega^m$ with the product $\sigma$-algebra $\sF^{\otimes m}$.
For an $R$-local function $f:\Omega^m\to\R$, we define $\norm{f}_{R\mid\Lambda}$ as in~\eqref{IV-low:eqn: finite-volume chessboard seminorm}, with $\P^\per_{\Lambda;\beta}$ replaced by the product measure $\otimes_{l=1}^m\P^\per_{\Lambda;\beta}$, which is reflection-positive as well.
Passing to infinite volume, the \textbf{$R$-chessboard seminorm} of $f$ is
\begin{equation}
    \label{IV-low:eqn: infinite-volume chessboard seminorm}
    \norm{f}_R\coloneqq\limsup_{n\to\infty}\norm{f}_{R\mid\Lambda_n},
\end{equation}
and, for an event $E$, we write $\norm{E}_R\coloneqq\norm{\indicator{E}}_R$.

The chessboard estimate bounds the probability of a product of local functions by the product of their chessboard seminorms.
In its original form, it applies to the torus measures $\P^\per_{\Lambda;\beta}$; Hadas and Peled~\cite[Proposition~3.8]{hadas2026columnar} extended it to all periodic Gibbs measures, and their proof applies verbatim here, as in~\cite{he2025extended,he2026discotic}.
We state the two versions that we use.

\begin{proposition}
    \label{IV-low:prop: infinite-volume chessboard estimate}
    Let $R$ be a box, $A\subseteq T^R$ be finite, and $(f_\tau)_{\tau\in A}$ be $R$-local functions from $\Omega^m$ to $\R$.
    Then, for all periodic Gibbs measures $(\P_l)_{l=1}^m$,
    \begin{equation}
        \label{IV-low:eqn: chessboard estimate}
        (\otimes_{l=1}^m \P_l)\parentheses[\Bigg]{\prod_{\tau\in A}\tau f_\tau}\le\prod_{\tau\in A}\norm{f_\tau}_R.
    \end{equation}
\end{proposition}

\begin{proposition}
    \label{IV-low:prop: infinite-volume recursive chessboard estimate}
    Let $R$ and $S$ be boxes such that the corners of $S$ belong to $G^R$.
    Let $A\subseteq T^R$ be such that $\bigcup_{\tau\in A}\tau R\subseteq S$, and let $(f_\tau)_{\tau\in A}$ be $R$-local functions.
    Then,
    \begin{equation}
        \norm{\prod_{\tau\in A}\tau f_\tau}_{S}\le\prod_{\tau\in A}\norm{f_\tau}_{R}.
    \end{equation}
\end{proposition}

We close the subsection with the two basic bounds that all of our energy estimates build on.
For a box $Q$ and $\sigma\in\Omega$, let $W_Q(\sigma)$ be the sum of the terms on the right-hand side of~\eqref{IV-low:eqn: shifted Hamiltonian} that belong to the vertices of $Q$ and to the edges with both endpoints in $Q$; we refer to $W_Q(\sigma)$ as the energy of $\sigma$ inside $Q$.

\begin{corollary}
    \label{IV-low:cor: elementary chessboard bounds}
    If $\Lambda$ is an even box, then $Z^\per_{\Lambda;\beta}\ge1$.
    Moreover, the following statements hold.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-low:itm: elementary bounds - vacancy} For every vertex $v\in\Z^3$, with $R_v$ the $1\times1\times1$ box centered at $v$, we have $\norm{v\text{ is a vacancy}}_{R_v}\le e^{-\beta(\mu+4a)/4}$.
        \item \label{IV-low:itm: elementary bounds - energy} For every box $Q$ and $u\ge0$, the function $W_Q$ is $Q$-local, and $\norm{W_Q\ge u}_Q\le 2^{12\abs{Q}}e^{-\beta u}$.
    \end{enumerate}
\end{corollary}

\begin{proof}
    The configuration in which every layer of orientation $x_1x_2$ is tiled by the tetramers with corners in $2\Z\times2\Z$ is a ground state by Proposition~\ref{IV-low:prop: ground states}, and it is $\Lambda$-periodic because $\Lambda$ is even; since its weight is one, $Z^\per_{\Lambda;\beta}\ge1$.
    For~\ref{IV-low:itm: elementary bounds - vacancy}, note that the event that $v$ is a vacancy is $R_v$-local and that its disseminated version on $\Lambda_n$ consists of the empty configuration alone, whose weight is $e^{-\beta(\mu+4a)\abs{\Lambda_n}/4}$.

    For~\ref{IV-low:itm: elementary bounds - energy}, note first that every plaquette containing a vertex of $Q$ has its center in $Q$, because the faces of $Q$ lie at half-integer coordinates; hence, the coverage of the vertices of $Q$, and with it $W_Q$, is $Q$-local.
    On the disseminated version of $\set{W_Q\ge u}$ on $\Lambda_n$, the energy inside each block is at least $u$, and these energies involve disjoint sets of terms of~\eqref{IV-low:eqn: shifted Hamiltonian}, so every configuration in the event has weight at most $e^{-\beta u\abs{T^Q_{\Lambda_n}}}$.
    On the other hand, at most $12\abs{Q}$ plaquettes have their centers in $Q$, so the event contains at most $2^{12\abs{Q}\abs{T^Q_{\Lambda_n}}}$ configurations.
    Dividing by $Z^\per_{\Lambda_n;\beta}\ge1$, taking the $\abs{T^Q_{\Lambda_n}}$th root, and letting $n\to\infty$ proves~\ref{IV-low:itm: elementary bounds - energy}.
\end{proof}

\subsection{Rare sets and the Peierls argument}
\label{IV-low:sec: rare sets}

Most of our arguments follow a common pattern: we show that the failure of a desirable local property is rare, in the sense defined below, and conclude that the property holds on an infinite connected set of locations, outside of which only small islands remain.
The facts collected in this subsection are standard consequences of the Peierls argument, and we follow~\cite[Section~6]{hadas2026columnar}.

Let $d\in\set{2,3}$ and $\eps\ge0$.
A random set $B\subseteq\Z^d$ on a probability space $(\Omega',\sF',\P)$ is \textbf{$\eps$-rare} if $\P(A\subseteq B)\le\eps^{\abs{A}}$ for every finite set $A\subseteq\Z^d$.
We apply this notion to random sets of points of rescaled grids, defined from one configuration or from a pair of independent configurations, as follows.
Given an event $E\subseteq\Omega^m$, $m\in\set{1,2}$, consider the random set $\es{E}(\sigma)\coloneqq\set{z\in\Z^3\mid\sigma\in\eta_zE}$ of locations at which $E$ occurs, where pairs of configurations are translated coordinatewise, and, for $L_1,L_2,L_3\in\Z_{>0}$, the random set
\begin{equation}
    \xre{L_1\times L_2\times L_3}{\es{E}}\coloneqq\set{z\in\Z^3\mid(L_1z_1,L_2z_2,L_3z_3)\in\es{E}},
\end{equation}
which records, in rescaled coordinates, the points of the grid $L_1\Z\times L_2\Z\times L_3\Z$ at which $E$ occurs.
If a random set $B\subseteq\Z^3$ is $\eps$-rare, then so is its intersection with each plane $\Z^2\times\set{h}$, viewed as a subset of $\Z^2$; this allows us to combine estimates in different layers.

\begin{lemma}
    \label{IV-low:lem: Peierls argument}
    For $d\in\set{2,3}$, there exist constants $\eps_d>0$ and $C_d\ge1$ such that the following holds.
    If $B\subseteq\Z^d$ is $\eps$-rare with $\eps\le\eps_d$, then, almost surely, $\Z^d\setminus B$ has a unique infinite component $I(B)$, and every $\boxtimes$-component of $\Z^d\setminus I(B)$ is finite.
    Moreover, for all $u\in\Z^d$ and $r\ge0$,
    \begin{equation}
        \label{IV-low:eqn: contour bound}
        \P\parentheses[\big]{u\text{ belongs to a component of }\Z^d\setminus I(B)\text{ of }\ell^\infty\text{-diameter at least }r}\le(C_d\eps)^{r+1}.
    \end{equation}
\end{lemma}

\begin{proof}
    The first assertion is~\cite[Lemma~6.2]{hadas2026columnar} for $d=2$, and its proof applies verbatim for $d=3$ (see also~\cite[Lemma~A.1]{he2026discotic}).
    For the second assertion, suppose that $u$ belongs to a finite component $H$ of $\Z^d\setminus I(B)$, and let $\delta H$ be the set of vertices of $H$ that are adjacent to $I(B)$.
    Every vertex of $\delta H$ belongs to $B$, since a vertex outside $B$ that is adjacent to $I(B)$ belongs to $I(B)$.
    Moreover, $\delta H$ is $\boxtimes$-connected by~\cite[Lemma~2]{timar2013boundary}, because the cycle space of $\Z^d$ is generated by the boundaries of unit squares, whose vertices are pairwise $\boxtimes$-adjacent.
    In addition, $\abs{\delta H}\ge1+\diam_\infty(H)$.
    Indeed, every hyperplane perpendicular to a coordinate axis that meets $H$ also meets $\delta H$: starting from a vertex of $H$ in the hyperplane and moving along a line within it, the last vertex of $H$ before the line leaves $H$ is adjacent to a vertex outside $H$, which must belong to $I(B)$ because $H$ is a component of $\Z^d\setminus I(B)$.
    Consequently, if $\diam_\infty(H)\ge r$, then $B$ contains a $\boxtimes$-connected set of $s\ge r+1$ vertices within $\ell^\infty$-distance $s$ of $u$.
    Since the number of $\boxtimes$-connected sets of $s$ vertices that contain a given vertex is at most $K_d^s$ for a constant $K_d$, the rarity of $B$ bounds the probability in~\eqref{IV-low:eqn: contour bound} by $\sum_{s\ge r+1}(2s+1)^dK_d^s\eps^s$, which is at most $(C_d\eps)^{r+1}$ for suitable $C_d$ and all $\eps\le\eps_d$.
\end{proof}

Rare sets are stable under the natural operations of taking unions and passing to a single color class of a periodic coloring (cf.~\cite[Lemma~6.6]{hadas2026columnar}).

\begin{lemma}
    \label{IV-low:lem: operations on rare sets}
    Let $d\in\set{2,3}$.
    \begin{enumerate}[label=(\roman*)]
        \item \label{IV-low:itm: rare sets - unions} If $B_1,\dots,B_m\subseteq\Z^d$ are random sets on a common probability space and $B_h$ is $\eps_h$-rare for each $h$, then $\bigcup_{h=1}^mB_h$ is $\parentheses[\big]{\sum_{h=1}^m\eps_h^{1/m}}$-rare.
        \item \label{IV-low:itm: rare sets - colors} Let $\Z^d=\bigsqcup_{h=1}^KA_h$ be a partition, and let $B\subseteq\Z^d$ be a random set such that $\P(A\subseteq B)\le\eps^{\abs{A}}$ for every finite set $A$ contained in one of the classes $A_h$.
        Then, $B$ is $\eps^{1/K}$-rare.
    \end{enumerate}
\end{lemma}

\begin{proof}
    For~\ref{IV-low:itm: rare sets - unions}, let $A\subseteq\Z^d$ be finite.
    If $A\subseteq\bigcup_hB_h$, then there is a partition $A=\bigsqcup_hA_h$ with $A_h\subseteq B_h$ for all $h$.
    For a fixed partition, H\"older's inequality bounds the probability of this event by $\prod_h\P(A_h\subseteq B_h)^{1/m}\le\prod_h\eps_h^{\abs{A_h}/m}$, and summing over the partitions gives $\parentheses[\big]{\sum_h\eps_h^{1/m}}^{\abs{A}}$ by the multinomial theorem.
    For~\ref{IV-low:itm: rare sets - colors}, note that some class contains at least $\abs{A}/K$ points of a finite set $A$, so $\P(A\subseteq B)\le\eps^{\abs{A}/K}$.
\end{proof}

Rarity also survives conditioning on events that are invariant under translations.
This matters because several of our labels, such as the orientation of the phase or the label of a layer, are random, and we need rarity bounds given their values.
In the following lemma, $\Gamma'$ is a group of translations of the form $L'\Z\times L'\Z\times\set{0}$ or $L'\Z^3$ for some integer $L'\ge1$, and $\mathcal{I}_{\Gamma'}$ denotes the $\sigma$-algebra of $\Gamma'$-invariant events.

\begin{lemma}
    \label{IV-low:lem: conditioning on invariant events}
    Let $\P$ be a $\Gamma'$-invariant probability measure on $\Omega^m$, $m\in\set{1,2}$, and let $E\subseteq\Omega^m$ be an event.
    Suppose that there exist $w\ge0$ and $r_0>0$ such that $\P\parentheses[\big]{\bigcap_{l=1}^M\eta_{\gamma_l}E}\le w^M$ for all $M\ge1$ and all $\gamma_1,\dots,\gamma_M\in\Gamma'$ at pairwise $\ell^\infty$-distance at least $r_0$.
    Then, $\P(E\mid\mathcal{I}_{\Gamma'})\le w$ almost surely.
    In particular, if a random set $B\subseteq\Z^3$ satisfies $B(\eta_\gamma\sigma)=\gamma+B(\sigma)$ for all $\gamma\in\Gamma'$ and is $\eps$-rare under $\P$, then it is also $\eps$-rare under $\P(\,\cdot\mid G)$ for every $\Gamma'$-invariant event $G$ with $\P(G)>0$.
\end{lemma}

\begin{proof}
    Let $Q_N$ be the set of points of $\Gamma'$ in a cube of side $N$ centered at the origin, and let $Y_N\coloneqq\abs{Q_N}^{-1}\sum_{\gamma\in Q_N}\indicator{\eta_\gamma E}$.
    By the mean ergodic theorem, $Y_N$ converges to $Y\coloneqq\P(E\mid\mathcal{I}_{\Gamma'})$ in $L^1(\P)$, and hence in every $L^M(\P)$, since $0\le Y_N\le1$.
    On the other hand, let $F_N$ be the fraction of tuples $(\gamma_l)_{l=1}^M\in Q_N^M$ in which two of the points are at $\ell^\infty$-distance less than $r_0$, which tends to zero as $N\to\infty$.
    Expanding the $M$th power then gives
    \begin{equation}
        \E[Y_N^M]=\frac{1}{\abs{Q_N}^M}\sum_{\gamma_1,\dots,\gamma_M\in Q_N}\P\parentheses[\Bigg]{\bigcap_{l=1}^M\eta_{\gamma_l}E}\le w^M+F_N.
    \end{equation}
    Therefore, $\E[Y^M]\le w^M$ for every $M$, and Markov's inequality gives $\P(Y>w(1+\delta))\le(1+\delta)^{-M}$ for all $\delta>0$ and $M\ge1$, whence $Y\le w$ almost surely.
    For the second assertion, fix a finite set $A\subseteq\Z^3$ and apply the first to $E=\set{A\subseteq B}$: the events $\eta_{\gamma_l}E=\set{A+\gamma_l\subseteq B}$ concern disjoint sets of sites once $r_0>\diam_\infty(A)$, so their intersection has probability at most $\eps^{M\abs{A}}$.
    Hence, $\P(A\subseteq B\mid\mathcal{I}_{\Gamma'})\le\eps^{\abs{A}}$ almost surely, and integrating over $G$ completes the proof.
\end{proof}

\section{Orientational order and local defects}
\label{IV-low:sec: orientation}

We now begin the proof of Theorem~\ref{IV-low:thm:main} with its first and simplest step, the choice of a common orientation by the tetramers.
As Heilmann and Lieb observed~\cite[Section~5]{heilmann1979lattice}, this step is driven by energy alone: a small cube of vertices that are not all covered by parallel tetramers contains a vacancy or a broken link, and the chessboard estimate makes such cubes rare at low temperature.
In Section~\ref{IV-low:sec: three orientations}, we cast this observation in the framework of rare sets, as in~\cite[Section~4.1]{he2026discotic}, and obtain an orientation for almost every configuration sampled from a periodic Gibbs measure (Proposition~\ref{IV-low:prop: three orientations}).
The same mechanism controls every local defect of a prescribed energy, such as a vacancy or a transverse tetramer at a prescribed place.
Sections~\ref{IV-low:sec: energy of local defects} and~\ref{IV-low:sec: probability of local defects} develop this into the two bounds on which all later sections rely.
The first bounds the probability of a single defect at a prescribed place (Proposition~\ref{IV-low:prop: pointwise defect bound}).
The second concerns a grid of rectangles in each of which many placements of a defect are tested at once, and shows that the rectangles containing such a defect form a rare set (Proposition~\ref{IV-low:prop: defects in a grid}).

\subsection{Three orientations}
\label{IV-low:sec: three orientations}

We first make precise the argument of Heilmann and Lieb outlined above, whose basic objects are small cubes of vertices.
For $x\in\Z^3$, the \textbf{cube} at $x$ is the set $x+\set{0,1}^3$ of eight vertices, and we identify it with its smallest vertex $x$.
We also write $Q_x\coloneqq\rect{2\times2\times2}{x-(1/2,1/2,1/2)}$ for the box that contains exactly these eight vertices.
Given a configuration $\sigma$, the cube at $x$ is \textbf{good} if all its vertices are covered by tetramers of $\sigma$ of a common orientation, and \textbf{bad} otherwise.
For a pair of configurations, a cube is bad if it is bad for at least one of them.
We denote by $B\subseteq\Z^3$ the random set of bad cubes, whether it is defined from one configuration or from a pair.

Bad cubes are costly because a cube without vacancies or broken links is a small piece of a ground state.

\begin{lemma}
    \label{IV-low:lem: bad cubes cost energy}
    If the cube at $x\in\Z^3$ is bad for $\sigma$, then $W_{Q_x}(\sigma)\ge\frac14\min\set{\mu+4a,2a}$.
\end{lemma}

\begin{proof}
    Every nonzero term of~\eqref{IV-low:eqn: shifted Hamiltonian} is at least $\frac14\min\set{\mu+4a,2a}$, so it suffices to show that the cube is good if none of its vertices is a vacancy and none of its edges carries a broken link.
    In that case, for each $o\in\cO$, the function $D_o$ is constant along the edges of the cube parallel to $o$, so that, on the cube, it depends only on the coordinate normal to $o$.
    Since $\sum_{o\in\cO}D_o=1$ on the cube, the argument in the proof of Proposition~\ref{IV-low:prop: ground states} shows that each $D_o$ is constant on the cube, and hence that the cube is good.
\end{proof}

\begin{proposition}
    \label{IV-low:prop: three orientations}
    There exist constants $d,\beta_0>0$ such that the following statements hold for all $\beta\ge\beta_0$ and all periodic Gibbs measures $\P$ and $\P'$.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-low:itm: three orientations - rarity} The set $B$ of bad cubes is $e^{-d\beta}$-rare under $\P$ and under $\P\otimes\P'$.
        \item \label{IV-low:itm: three orientations - label} Under $\P$, almost surely, $\Z^3\setminus B$ has a unique infinite component $I$, and all cubes of $I$ are good and have a common orientation $O(\sigma)\in\cO$.
        The random variable $O$ is invariant under translations, and it does not change when $\sigma$ is modified at finitely many tetramers.
        \item \label{IV-low:itm: three orientations - conditioning} For every $o\in\cO$ with $\P(O=o)>0$, the measure $\P(\,\cdot\mid O=o)$ is a periodic Gibbs measure.
        Under it, or under the product $\P(\,\cdot\mid O=o)\otimes\P'(\,\cdot\mid O=o)$, almost surely, no vertex $x$ with $D_o(x)=0$ in one of the samples belongs to the unique infinite component $I$ of $\Z^3\setminus B$, when $x$ is viewed as a cube.
        In particular, every component of the set of such vertices is finite.
    \end{enumerate}
\end{proposition}

\begin{proof}
    For~\ref{IV-low:itm: three orientations - rarity}, fix $x_0\in\set{0,1}^3$ and a finite set $A\subseteq x_0+2\Z^3$.
    The boxes $Q_x$, $x\in A$, are distinct images of $Q_{x_0}$ under the reflections in $T^{Q_{x_0}}$, and these reflections map bad cubes to bad cubes.
    Hence, by Proposition~\ref{IV-low:prop: infinite-volume chessboard estimate}, Lemma~\ref{IV-low:lem: bad cubes cost energy}, and Corollary~\ref{IV-low:cor: elementary chessboard bounds}\ref{IV-low:itm: elementary bounds - energy},
    \begin{equation}
        \P(A\subseteq B)\le\prod_{x\in A}\norm{W_{Q_x}\ge\tfrac14\min\set{\mu+4a,2a}}_{Q_x}\le\parentheses[\big]{2^{96}e^{-\beta\min\set{\mu+4a,2a}/4}}^{\abs{A}}.
    \end{equation}
    Since the eight classes $x_0+2\Z^3$ partition $\Z^3$, Lemma~\ref{IV-low:lem: operations on rare sets}\ref{IV-low:itm: rare sets - colors} shows that $B$ is $\eps_1$-rare under $\P$, where $\eps_1\coloneqq2^{12}e^{-\beta\min\set{\mu+4a,2a}/32}$ is the eighth root of the last base.
    For a pair of samples, $B$ is the union of the sets of bad cubes of the two samples, and Lemma~\ref{IV-low:lem: operations on rare sets}\ref{IV-low:itm: rare sets - unions} shows that it is $2\eps_1^{1/2}$-rare.
    Choosing $d<\frac{1}{64}\min\set{\mu+4a,2a}$ and $\beta_0$ large proves~\ref{IV-low:itm: three orientations - rarity}.

    For~\ref{IV-low:itm: three orientations - label}, increase $\beta_0$ so that $e^{-d\beta_0}\le\eps_3$; then, $I$ exists and is unique by Lemma~\ref{IV-low:lem: Peierls argument}.
    Two adjacent good cubes share four vertices, so they have the same orientation, and, since $I$ is connected, all cubes of $I$ share an orientation $O(\sigma)$.
    This construction commutes with translations, so $O$ is invariant under them.
    Moreover, a modification of $\sigma$ at finitely many tetramers changes the status of only finitely many cubes.
    Removing them from $I$ leaves an infinite connected set of cubes that remain good, with the same orientation, and this set is contained in the infinite component of the modified configuration, which is unique almost surely.
    Hence, $O$ does not change.

    For~\ref{IV-low:itm: three orientations - conditioning}, the event $\set{O=o}$ is invariant under translations, so $\P(\,\cdot\mid O=o)$ is periodic.
    Since $O$ does not depend on the configuration in any bounded region, the event $\set{O=o}$ agrees, up to a $\P$-null set, with an event that depends only on the configuration outside any given bounded region; conditioning on such an event preserves the Dobrushin--Lanford--Ruelle equations, so $\P(\,\cdot\mid O=o)$ is a Gibbs measure.
    Finally, if $D_o(x)=0$ in one of the samples, then $x$ is not covered by an $o$-oriented tetramer of that sample, so the cube at $x$ is not a good cube of orientation $o$ for it.
    Under the product measure, the cubes of $I$ are good for both samples and connected, so they belong to the infinite component of good cubes of each sample, whose orientation is $o$ almost surely.
    In either case, $x\notin I$, and the last assertion follows because every component of $\Z^3\setminus I$ is finite.
\end{proof}

The label $O(\sigma)$ is the \textbf{orientation} of $\sigma$.
By Proposition~\ref{IV-low:prop: three orientations}\ref{IV-low:itm: three orientations - conditioning}, every periodic Gibbs measure is a convex combination of the periodic Gibbs measures $\P(\,\cdot\mid O=o)$, $o\in\cO$, and these are related to each other by coordinate permutations.
We therefore restrict attention to the orientation $x_1x_2$ from now on.
Accordingly, in the rest of this part, a tetramer is \textbf{transverse} if it is not $x_1x_2$-oriented, we write $D\coloneqq D_{x_1x_2}$, and a layer is a layer of orientation $x_1x_2$, that is, a set of the form $\set{x\in\Z^3\mid x_3=h}$ with $h\in\Z$.
The other orientations are obtained by applying the coordinate permutations of Theorem~\ref{IV-low:thm:main}\ref{IV-low:itm:main - transformation}.

\subsection{Energy of local defects}
\label{IV-low:sec: energy of local defects}

With the orientation fixed, the basic objects in the rest of this part are vacancies and transverse tetramers at prescribed places, which we group into five types.
Given a configuration, or a pair of configurations, a \textbf{local defect} is one of the following events, in which the vertices and tetramers are prescribed:
\begin{enumerate}[label=(\alph*)]
    \item \label{IV-low:itm: defect - pair} two adjacent vertices of a layer are vacancies of the same sample;
    \item \label{IV-low:itm: defect - four vacancies} four distinct vertices of a layer are each a vacancy of at least one sample;
    \item \label{IV-low:itm: defect - transverse} a transverse tetramer belongs to one of the samples;
    \item \label{IV-low:itm: defect - two transverse} two distinct transverse tetramers belong to the same sample;
    \item \label{IV-low:itm: defect - transverse and vacancies} a transverse tetramer belongs to one of the samples, and two vertices that it does not cover are vacancies of one of the samples.
\end{enumerate}
The \textbf{sites} of a local defect are its prescribed vertices together with the vertices of its prescribed tetramers, and its \textbf{energy} is, respectively,
\begin{equation}
    \label{IV-low:eqn: energies of local defects}
    \alpha=\frac{\mu}{2}+5a,\qquad
    \mu+8a,\qquad
    10a,\qquad
    16a,\qquad
    \text{or}\qquad
    \frac{\mu}{2}+12a.
\end{equation}
The following lemma justifies this terminology; after its proof, we explain where each type of defect is used.

\begin{lemma}
    \label{IV-low:lem: energy of local defects}
    \label{IV-low:lem:costs}
    Consider a configuration, or a pair of configurations, in which, for each sample $\sigma_l$, every component of the set $\set{D^{\sigma_l}=0}$ of vertices not covered by $x_1x_2$-oriented tetramers of $\sigma_l$ is finite.
    If a local defect of energy $E$ occurs, then the terms of~\eqref{IV-low:eqn: shifted Hamiltonian} that belong, for some sample $\sigma_l$, to the vertices of a component of $\set{D^{\sigma_l}=0}$ containing a site of the defect or to the edges incident to such a component add up, over all samples, to at least $E$.
\end{lemma}

\begin{proof}
    The proof rests on a simple count along lines.
    Fix a sample $\sigma_l$ and a line $\ell\subseteq\Z^3$ parallel to $\vec{e}_1$ or $\vec{e}_2$, and suppose that $\ell$ contains a vertex $v$ with $D^{\sigma_l}(v)=0$.
    The maximal interval of $\ell\cap\set{D^{\sigma_l}=0}$ that contains $v$ is finite by assumption, and each of the two edges of $\ell$ that leave it joins a vertex with $D^{\sigma_l}=0$ to a vertex with $D^{\sigma_l}=1$.
    Each of these two edges therefore carries a broken link of an $x_1x_2$-oriented tetramer, which contributes $a/2$ to~\eqref{IV-low:eqn: shifted Hamiltonian} and lies on an edge incident to the component of $v$.
    Thus,
    \begin{equation}
        \label{IV-low:eqn: line count}
        \parbox{0.85\textwidth}{every horizontal line through a vertex with $D^{\sigma_l}=0$ contributes $a$ to the energy of $\sigma_l$, and distinct lines contribute distinct terms.}
    \end{equation}
    We now consider the five types of defects in turn.

    For~\ref{IV-low:itm: defect - pair}, the two adjacent vertices lie on three horizontal lines, one containing both of them and two perpendicular to it, which contribute $3a$ by~\eqref{IV-low:eqn: line count}.
    The vacancy terms of the two vertices contribute $(\mu+4a)/2$ more, for a total of $\alpha$.
    For~\ref{IV-low:itm: defect - four vacancies}, we assign each of the four vertices to a sample in which it is a vacancy, and we let $m_l$ be the number of vertices assigned to $\sigma_l$.
    If $r_l$ lines parallel to $\vec{e}_1$ and $c_l$ lines parallel to $\vec{e}_2$ meet the vertices assigned to $\sigma_l$, then $r_lc_l\ge m_l$, so $r_l+c_l\ge2\sqrt{m_l}$, and therefore $\sum_l(r_l+c_l)\ge2\sum_l\sqrt{m_l}\ge2\sqrt{4}=4$.
    By~\eqref{IV-low:eqn: line count}, these lines contribute at least $4a$, and the four vacancy terms contribute $\mu+4a$ more, for a total of $\mu+8a$.

    For~\ref{IV-low:itm: defect - transverse}, let $t$ be the transverse tetramer, say of orientation $o'$, which is parallel to $\vec{e}_3$ and to $\vec{e}_j$ for some $j\in\set{1,2}$.
    It meets two adjacent layers, in two vertices each, which are adjacent along $\vec{e}_j$; as in~\ref{IV-low:itm: defect - pair}, the two vertices in each layer lie on three horizontal lines, so~\eqref{IV-low:eqn: line count} yields $6a$.
    In addition, the four vertices of $t$ lie on four lines of its own plane, two parallel to $\vec{e}_j$ and two parallel to $\vec{e}_3$.
    On each of them, the maximal interval of vertices covered by $o'$-oriented tetramers that contains the vertices of $t$ is finite, because these vertices have $D^{\sigma_l}=0$, and the two edges leaving it carry broken links of $o'$-oriented tetramers.
    These eight broken links contribute $4a$, and they are distinct from the previous ones because they involve $D_{o'}$ rather than $D$; moreover, they lie on edges incident to the component of $\set{D^{\sigma_l}=0}$ containing the vertices of $t$.
    In total, we obtain $10a$.

    For~\ref{IV-low:itm: defect - two transverse}, let $t$ and $t'$ be the two transverse tetramers.
    Suppose first that they do not lie in a common plane.
    Then, the sixteen broken links of their own orientations found in~\ref{IV-low:itm: defect - transverse} are distinct, since they lie on lines in different planes or involve different functions $D_{o'}$, and they contribute $8a$.
    Moreover, the eight vertices of $t$ and $t'$ are distinct and lie in at least two layers.
    If they lie in exactly two layers, each of these contains four of them, which meet at least four horizontal lines; otherwise, each of the at least three layers contains two adjacent vertices of $t$ or $t'$, which meet three horizontal lines.
    In either case,~\eqref{IV-low:eqn: line count} yields at least $8a$, and the total is $16a$.
    Suppose next that $t$ and $t'$ lie in a common plane, parallel to $\vec{e}_3$ and $\vec{e}_j$ and normal to $\vec{e}_{j'}$, where $\set{j,j'}=\set{1,2}$.
    Their eight vertices meet at least six lines of this plane, since $rc\ge8$ forces $r+c\ge6$ for integers $r,c\ge1$, so they have at least twelve broken links of their own orientation, contributing $6a$.
    Moreover, their eight vertices lie on eight distinct horizontal lines parallel to $\vec{e}_{j'}$ and on at least two horizontal lines parallel to $\vec{e}_j$, one in each layer they meet, and~\eqref{IV-low:eqn: line count} yields $10a$ more.
    In both cases, the total is at least $16a$.

    Finally, for~\ref{IV-low:itm: defect - transverse and vacancies}, the energy $10a$ found in~\ref{IV-low:itm: defect - transverse} consists of broken links only, and the two prescribed vacancies add their vacancy terms, $(\mu+4a)/2$ in total, for a total of $\mu/2+12a$.
    In all five cases, the terms we found belong to vertices of the components of $\set{D^{\sigma_l}=0}$ that contain the sites of the defect or to edges incident to them.
\end{proof}

Each type of local defect serves a specific purpose later on.
A defect of type~\ref{IV-low:itm: defect - pair} is an empty rung, or a vacancy next to another one, and its energy $\alpha$ governs the density of empty rungs in Section~\ref{IV-low:sec: pointwise}.
Type~\ref{IV-low:itm: defect - four vacancies} detects tetramers of the wrong parity within a strip, which leave an odd number of vertices on either side of them, and it is also used for pairs of samples in Section~\ref{IV-low:sec: uniqueness}.
Type~\ref{IV-low:itm: defect - transverse} is the basic transverse tetramer of Section~\ref{IV-low:sec: energy scales}, and types~\ref{IV-low:itm: defect - two transverse} and~\ref{IV-low:itm: defect - transverse and vacancies} are the two ways in which a transverse tetramer that is incompatible with a layer can be accommodated (Section~\ref{IV-low:sec: pointwise}).
All energies in~\eqref{IV-low:eqn: energies of local defects} other than $\alpha$ exceed $\alpha$, since $\mu<10a$ and $\mu>-4a$, and the last two exceed $10a$, which is the origin of the quantity $W=\min\set{16a,\mu/2+12a}>10a$ of Section~\ref{IV-low:sec: overview - orientation and strips}.

\subsection{Probability of local defects}
\label{IV-low:sec: probability of local defects}

We now turn the energy bounds of Lemma~\ref{IV-low:lem: energy of local defects} into bounds on probabilities.
The difficulty is that the energy of a defect need not lie close to its sites: a transverse tetramer inside a large island of tetramers of its own orientation, for instance, has its broken links at the boundary of the island, far away from it.
Proposition~\ref{IV-low:prop: three orientations} shows that such islands are rare, and the strategy is to treat separately the case in which the sites of the defect lie in small islands, where the chessboard estimate applies to a bounded region, and the case in which they do not, which the Peierls argument controls.

For a finite set $N\subseteq\Z^3$, we denote by $W_N(\sigma)$ the sum of the terms of~\eqref{IV-low:eqn: shifted Hamiltonian} that belong to the vertices of $N$ and to the edges with both endpoints in $N$, and, for a pair of configurations, the sum of these quantities over the two samples.
This is consistent with the notation $W_Q$ of Section~\ref{IV-low:sec: chessboard} for boxes.
The first ingredient is a version of the chessboard estimate for the energy in several disjoint regions.

\begin{lemma}
    \label{IV-low:lem: energy in disjoint regions}
    For all $\delta,r_1,E_{\max}>0$, there exists a constant $C>0$ such that the following holds for all $\beta>0$ and every measure $\P$ that is either a periodic Gibbs measure or the product of two of them.
    Let $N_1,\dots,N_M\subseteq\Z^3$ be disjoint sets with at most $r_1$ vertices each, and let $0\le E_1,\dots,E_M\le E_{\max}$.
    Then,
    \begin{equation}
        \P\parentheses[\big]{W_{N_r}\ge E_r\text{ for all }r}\le\prod_{r=1}^MCe^{-\beta(E_r-\delta)}.
    \end{equation}
\end{lemma}

\begin{proof}
    Let $n\ge E_{\max}/\delta$ be an integer.
    For a shift $s\in\set{0,\dots,n-1}^3$, consider the partition of $\Z^3$ into the boxes of side $n$ of the grid of $\rect{n\times n\times n}{s-(1/2,1/2,1/2)}$.
    A vertex term of~\eqref{IV-low:eqn: shifted Hamiltonian} is always internal to the box that contains its vertex, whereas the term of an edge parallel to $\vec{e}_j$ is internal to a box for all shifts except those with one particular value of $s_j$, that is, for a fraction $1-1/n$ of the shifts.
    Consequently, on the event in question, the average over shifts of the total energy of the terms in $\bigcup_rN_r$ that are internal to boxes is at least $(1-1/n)\sum_rE_r\ge\sum_r(E_r-\delta)$, and there is a shift $s$ for which this total is at least $\sum_r(E_r-\delta)$.
    For this shift, let $\cQ_s$ be the set of boxes that meet $\bigcup_rN_r$, of which there are at most $Mr_1$.
    Since all terms are nonnegative, we have $\sum_{Q\in\cQ_s}W_Q\ge\sum_r(E_r-\delta)$.

    Each $W_Q$ takes at most $v_n$ different values, where $v_n$ depends only on $n$.
    Hence, the last event is contained in the union, over all choices of values $(u_Q)_{Q\in\cQ_s}$ with $\sum_Qu_Q\ge\sum_r(E_r-\delta)$, of the events $\bigcap_{Q\in\cQ_s}\set{W_Q\ge u_Q}$, and there are at most $v_n^{Mr_1}$ such choices.
    The boxes of $\cQ_s$ are images of one another under reflections, and the reflections preserve the terms of~\eqref{IV-low:eqn: shifted Hamiltonian}.
    Therefore, Proposition~\ref{IV-low:prop: infinite-volume chessboard estimate} and Corollary~\ref{IV-low:cor: elementary chessboard bounds}\ref{IV-low:itm: elementary bounds - energy}, together with its analogue $2^{24n^3}e^{-\beta u}$ for pairs, bound the probability of each of these events by $2^{24n^3Mr_1}e^{-\beta\sum_r(E_r-\delta)}$.
    Summing over the choices of values and over the $n^3$ shifts yields the lemma with $C\coloneqq n^3v_n^{r_1}2^{24n^3r_1}$.
\end{proof}

The bounds of this section use only two properties of the underlying measure.
We formulate them accordingly, because later sections also need them for conditional measures, such as a periodic Gibbs measure conditioned on the labels of its layers.
Let $\mathfrak{M}_\beta$ be the set of probability measures $\mathbb{Q}$ on $\Omega$ or $\Omega^2$ such that the set $B$ of bad cubes is $e^{-d\beta}$-rare under $\mathbb{Q}$, with $d$ as in Proposition~\ref{IV-low:prop: three orientations}, and the conclusion of Lemma~\ref{IV-low:lem: energy in disjoint regions} holds for $\mathbb{Q}$, for all $\delta,r_1,E_{\max}>0$ and with the same constants.
We say that $\mathbb{Q}\in\mathfrak{M}_\beta$ has orientation $x_1x_2$ if, $\mathbb{Q}$-almost surely, $\Z^3\setminus B$ has a unique infinite component $I$ and all cubes of $I$ are good cubes of orientation $x_1x_2$ for every sample.

\begin{lemma}
    \label{IV-low:lem: measures with chessboard bounds}
    Let $\beta\ge\beta_0$, with $\beta_0$ as in Proposition~\ref{IV-low:prop: three orientations}, and let $\P$ be a periodic Gibbs measure of orientation $x_1x_2$, that is, with $\P(O=x_1x_2)=1$, or the product of two such measures.
    Then, $\P\in\mathfrak{M}_\beta$, and $\P$ has orientation $x_1x_2$.
    Moreover, let $L'\ge1$ be such that $\P$ is invariant under the translations by $L'\Z^3$, let $\mathcal{G}$ be the $\sigma$-algebra of events that are invariant under the translations by $L'\Z\times L'\Z\times\set{0}$, and let $(\mathbb{Q}^\omega)_\omega$ be a regular conditional distribution of $\P$ given $\mathcal{G}$.
    Then, for $\P$-almost every $\omega$, the measure $\mathbb{Q}^\omega$ belongs to $\mathfrak{M}_\beta$ and has orientation $x_1x_2$.
    The same holds for $\P(\,\cdot\mid G)$ for every $G\in\mathcal{G}$ with $\P(G)>0$.
\end{lemma}

\begin{proof}
    The first assertion follows from Proposition~\ref{IV-low:prop: three orientations} and Lemma~\ref{IV-low:lem: energy in disjoint regions}.
    For the second, we apply Lemma~\ref{IV-low:lem: conditioning on invariant events} to the events $\set{A\subseteq B}$ for finite $A\subseteq\Z^3$, and to the events $\bigcap_r\set{W_{N_r}\ge E_r}$ for finite families of disjoint finite sets $N_r$ and thresholds $E_r$.
    Only countably many of them matter, since $W_N$ takes finitely many values for each $N$, so a single null set of $\omega$ can be discarded for all of them.
    For events of the first kind, translates by elements of $L'\Z\times L'\Z\times\set{0}$ that are far apart concern disjoint sets of cubes, so their intersection obeys the product bound required by Lemma~\ref{IV-low:lem: conditioning on invariant events}.
    For events of the second kind, such translates form a larger family of disjoint regions, to which Lemma~\ref{IV-low:lem: energy in disjoint regions} applies.
    Hence, both properties defining $\mathfrak{M}_\beta$ hold for $\mathbb{Q}^\omega$ for almost every $\omega$, and so does the almost sure property defining the orientation.
    The last assertion follows by averaging $\mathbb{Q}^\omega$ over $G$.
\end{proof}

We can now bound the probability of a single local defect.

\begin{proposition}
    \label{IV-low:prop: pointwise defect bound}
    For every $\delta>0$, there exist constants $C_\delta,\beta_0>0$ such that, for all $\beta\ge\beta_0$, every $\mathbb{Q}\in\mathfrak{M}_\beta$ of orientation $x_1x_2$, and every local defect $\Delta$ of energy $E$,
    \begin{equation}
        \mathbb{Q}(\Delta)\le C_\delta e^{-\beta(E-\delta)}.
    \end{equation}
\end{proposition}

\begin{proof}
    Let $K\ge1$ be an integer, to be chosen below, and let $N$ be the set of vertices within $\ell^\infty$-distance $K+1$ of the sites of $\Delta$, which has at most $8(2K+3)^3$ vertices.
    Recall that, almost surely, every component of $\Z^3\setminus I$ is finite (Lemma~\ref{IV-low:lem: Peierls argument}), and hence so is every component of $\set{D^{\sigma_l}=0}$, so that the assumption of Lemma~\ref{IV-low:lem: energy of local defects} holds.
    Suppose that $\Delta$ occurs.
    Each site of $\Delta$ has $D^{\sigma_l}=0$ in some sample, because it is a vacancy or a vertex of a transverse tetramer, so it does not belong to $I$, whose cubes are good cubes of orientation $x_1x_2$.
    If every site of $\Delta$ lies in a component of $\Z^3\setminus I$ of diameter at most $K$, then so does every component of $\set{D^{\sigma_l}=0}$ containing a site, because $\set{D^{\sigma_l}=0}\subseteq\Z^3\setminus I$ for each $l$.
    In that case, the terms found in Lemma~\ref{IV-low:lem: energy of local defects} belong to vertices and edges of $N$, so that $W_N\ge E$.
    Otherwise, some site lies in a component of $\Z^3\setminus I$ of diameter greater than $K$.
    Therefore, by Lemma~\ref{IV-low:lem: energy in disjoint regions} and the contour bound~\eqref{IV-low:eqn: contour bound},
    \begin{equation}
        \mathbb{Q}(\Delta)\le\mathbb{Q}(W_N\ge E)+8\parentheses[\big]{C_3e^{-d\beta}}^{K+1}\le Ce^{-\beta(E-\delta)}+8\parentheses[\big]{C_3e^{-d\beta}}^{K+1},
    \end{equation}
    where $C$ depends on $\delta$ and $K$.
    Since $\mu<10a$, all energies in~\eqref{IV-low:eqn: energies of local defects} are smaller than $18a$; choosing $K$ with $(K+1)d>18a$ therefore makes the second term smaller than $e^{-\beta E}$ for large $\beta$, and the proposition follows.
\end{proof}

The second bound concerns many placements of a defect at once.
Let $k,l,\lambda\ge1$ be integers.
For $z\in\Z^3$, let $R_z\coloneqq\rect{k\times l\times1}{(kz_1,lz_2,z_3)-(1/2,1/2,1/2)}$, which is a rectangle of $k\times l$ vertices in the layer at height $z_3$, and let $R^\lambda_z$ be the union of the rectangles $R_{z'}$ with $\abs{z'_1-z_1}\le\lambda$, $\abs{z'_2-z_2}\le\lambda$, and $\abs{z'_3-z_3}\le1$, which is a box with side lengths $(2\lambda+1)k$, $(2\lambda+1)l$, and $3$.
We refer to $R_z$ as a \textbf{cell} of the $k\times l$ grid and to $R^\lambda_z$ as its enlargement.

\begin{proposition}
    \label{IV-low:prop: defects in a grid}
    \label{IV-low:lem:budget}
    For all $\delta,B_*>0$ and all integers $\lambda\ge1$, there exist constants $C,\zeta,\beta_0,k_0>0$ such that the following holds for all $\beta\ge\beta_0$, all integers $k,l\ge k_0$ and $V\ge1$, and every $\mathbb{Q}\in\mathfrak{M}_\beta$ of orientation $x_1x_2$.
    Let $E$ be one of the energies in~\eqref{IV-low:eqn: energies of local defects}, and suppose that, for each $z\in\Z^3$, a set $\mathcal{D}_z$ of at most $V$ local defects of energy $E$ is given, all of whose sites lie in $R^\lambda_z$.
    Then, there is a random set $B'\subseteq\Z^3$ that is $\eps'$-rare under $\mathbb{Q}$, with
    \begin{equation}
        \label{IV-low:eq:budget}
        \eps'\coloneqq C\parentheses[\big]{Ve^{-\beta(E-\delta)}+kle^{-B_*\beta}}^\zeta,
    \end{equation}
    such that, almost surely, no defect of $\mathcal{D}_z$ occurs for any $z$ that belongs to an infinite component of $(\Z^2\times\set{z_3})\setminus B'$.
\end{proposition}

The parameter $B_*$ may be chosen freely: the second term in~\eqref{IV-low:eq:budget} accounts for the islands of the wrong orientation, and choosing $B_*$ large makes it negligible compared with the first.
The conclusion concerns only the infinite components within each layer, whereas the rarity of $B'$ holds in all three dimensions, and later sections use both facts.

\begin{proof}
    Let $K\ge1$ be an integer, to be chosen below depending only on $B_*$ and $d$, and let $B_K\subseteq B$ be the set of bad cubes that belong to a $\boxtimes$-connected set of at least $K$ bad cubes.
    We mark a cell $z$ if $R^\lambda_z$ contains a cube of $B_K$, and we denote by $B'_1$ the set of such cells.
    In addition, for each $\Delta\in\mathcal{D}_z$, let $N_\Delta$ be the set of vertices within $\ell^\infty$-distance $K+1$ of its sites.
    We also mark $z$ if $W_{N_\Delta}\ge E$ for some $\Delta\in\mathcal{D}_z$, we denote by $B'_2$ the set of cells marked in this way, and we let $B'\coloneqq B'_1\cup B'_2$.

    We first show that $B'$ is rare.
    Let $k_0\coloneqq K+2$, and color the cells so that $z$ and $z'$ have the same color if $z-z'\in\kappa_1\Z\times\kappa_1\Z\times\kappa_2\Z$, where $\kappa_1\coloneqq2\lambda+4$ and $\kappa_2\coloneqq2K+8$.
    Then, for $k,l\ge k_0$, the sets of vertices within distance $K+2$ of $R^\lambda_z$ are disjoint for distinct cells of the same color.
    Consider distinct cells $z_1,\dots,z_M$ of one color.
    If they all belong to $B'_1$, then each $R^\lambda_{z_r}$ contains a cube $x_r$ of $B_K$, and hence a $\boxtimes$-connected set of exactly $K$ bad cubes that contains $x_r$; these sets are disjoint because they lie within distance $K$ of $R^\lambda_{z_r}$.
    Since there are at most $3(2\lambda+1)^2kl$ choices of $x_r$ and at most $K_3^K$ choices of such a set for a given $x_r$, where $K_3$ depends only on the dimension, the rarity of $B$ yields
    \begin{equation}
        \mathbb{Q}(z_1,\dots,z_M\in B'_1)\le\parentheses[\big]{3(2\lambda+1)^2kl\,K_3^Ke^{-d\beta K}}^M\le\parentheses[\big]{3(2\lambda+1)^2kl\,e^{-B_*\beta}}^M,
    \end{equation}
    where the last inequality holds for $K\ge2B_*/d$ and $\beta$ large.
    Similarly, if the cells all belong to $B'_2$, then we may choose a defect $\Delta_r\in\mathcal{D}_{z_r}$ with $W_{N_{\Delta_r}}\ge E$ for each $r$, in at most $V^M$ ways; the sets $N_{\Delta_r}$ are disjoint and have at most $8(2K+3)^3$ vertices each.
    Since $\mathbb{Q}\in\mathfrak{M}_\beta$, the conclusion of Lemma~\ref{IV-low:lem: energy in disjoint regions}, with $r_1=8(2K+3)^3$ and $E_{\max}=18a$, yields
    \begin{equation}
        \mathbb{Q}(z_1,\dots,z_M\in B'_2)\le\parentheses[\big]{VCe^{-\beta(E-\delta)}}^M.
    \end{equation}
    With $\kappa\coloneqq\kappa_1^2\kappa_2$ colors, Lemma~\ref{IV-low:lem: operations on rare sets}\ref{IV-low:itm: rare sets - colors} shows that $B'_1$ and $B'_2$ are rare with parameters $\parentheses[\big]{3(2\lambda+1)^2kle^{-B_*\beta}}^{1/\kappa}$ and $\parentheses[\big]{VCe^{-\beta(E-\delta)}}^{1/\kappa}$, respectively, and Lemma~\ref{IV-low:lem: operations on rare sets}\ref{IV-low:itm: rare sets - unions} shows that $B'$ is $\eps'$-rare with $\zeta\coloneqq1/(2\kappa)$ and a suitable constant $C$.

    It remains to show that no defect of $\mathcal{D}_z$ occurs if $z$ belongs to an infinite component $\mathcal{C}$ of $(\Z^2\times\set{z_3})\setminus B'$.
    The enlargements of adjacent cells intersect, since each contains its own cell, so the union $U$ of $R^\lambda_{z'}$ over $z'\in\mathcal{C}$ is a connected, unbounded set of vertices, and it contains no cube of $B_K$, since $\mathcal{C}\cap B'_1=\emptyset$.
    We claim that every component $H$ of $\Z^3\setminus I$ that meets $U$ has diameter at most $K$.
    Indeed, since $U$ is connected and unbounded while $H$ is finite, a path in $U$ that starts in $H$ eventually leaves it, and the last vertex of $H$ on it is adjacent to $I$, that is, belongs to the set $\delta H$ of the proof of Lemma~\ref{IV-low:lem: Peierls argument}.
    There, we saw that $\delta H$ is a $\boxtimes$-connected set of bad cubes with $\abs{\delta H}\ge1+\diam_\infty(H)$.
    If $\diam_\infty(H)>K$, then $\delta H\subseteq B_K$, which contradicts $U\cap B_K=\emptyset$, and the claim follows.
    Now, let $\Delta\in\mathcal{D}_z$.
    Its sites lie in $R^\lambda_z\subseteq U$, and, as in the proof of Proposition~\ref{IV-low:prop: pointwise defect bound}, they do not belong to $I$.
    By the claim, the components of $\set{D^{\sigma_l}=0}$ that contain them have diameter at most $K$, so, if $\Delta$ occurred, Lemma~\ref{IV-low:lem: energy of local defects} would give $W_{N_\Delta}\ge E$, that is, $z\in B'_2$.
    Since $z\notin B'$, the defect $\Delta$ does not occur.
\end{proof}

\section{Strips within a layer}
\label{IV-low:sec: strips}
\label{IV-low:sec:pairing}

With the orientation fixed, we now show that each layer selects a direction and a parity for its strips.
This selection is much more delicate than the choice of orientation.
A ground state may tile each layer by strips of either direction and parity, so no energy argument can distinguish between them, and the selection only emerges on the scale $q^{-1}$ on which the strips slide.
We adapt the approach of Hadas and Peled to the hard-square model~\cite{hadas2026columnar}, with two changes.
First, the layers of our model are not exactly hard-square systems, because transverse tetramers couple them, so we work on rectangles that meet no transverse tetramer; as explained in Section~\ref{IV-low:sec: energy scales}, this forces us to use long, narrow rectangles, which are typically free of transverse tetramers only when $\mu<10a$.
Second, the empty rungs of the strips play the role of the vacancies of the hard-square model, with activity $q$, and we need a version of the estimate of Hadas and Peled that is uniform in this activity.

In Section~\ref{IV-low:sec: sticks}, we introduce the sticks of Hadas and Peled and state the main result of the section, Proposition~\ref{IV-low:prop: one label per layer}, which assigns to every layer a label $(j,p)$ in the sense of Section~\ref{IV-low:sec: model and main result}.
Section~\ref{IV-low:sec: planar estimate} proves the planar estimate, Section~\ref{IV-low:sec: shapes} turns it into a statement about grids of rectangles of various shapes, and Section~\ref{IV-low:sec: proof of one label per layer} proves Proposition~\ref{IV-low:prop: one label per layer}.
Throughout the section, $\P$ denotes a periodic Gibbs measure of orientation $x_1x_2$.

\subsection{Sticks and the main result}
\label{IV-low:sec: sticks}

To state the main result of this section, we need the sticks of Hadas and Peled, which record where the tetramers of a layer change parity.
We view each layer as a copy of $\Z^2$, and the $x_1x_2$-oriented tetramers in it as $2\times2$ plates, as in Section~\ref{IV-low:sec: model and main result}: the plate of a tetramer with vertices $\set{x_1,x_1+1}\times\set{x_2,x_2+1}$ is the square $[x_1-1/2,x_1+3/2]\times[x_2-1/2,x_2+3/2]$.
Following Hadas and Peled~\cite[Section~4]{hadas2026columnar}, a \textbf{stick} of a layer is a maximal line segment that is a union of unit segments, each of which separates two plates whose tetramers differ in their $x_1$-parity or in their $x_2$-parity.
Sticks are horizontal or vertical, and two sticks of different directions never meet~\cite[Section~4.1]{hadas2026columnar}.
The two plates on either side of a unit segment of a vertical stick lie side by side, so they have the same $x_1$-parity, and, since the stick lies on a line of the form $x_1=x_0+1/2$, this $x_1$-parity is the same along the whole stick, and it is the \textbf{parity} of the stick.
The parity of a horizontal stick is defined analogously, with $x_2$ in place of $x_1$.
For instance, in a ground state whose layer at height $h$ consists of strips of the label $(1,p)$, the boundaries between adjacent strips with different sliding offsets are vertical sticks of parity $p$.

Let $S\subseteq R$ be concentric rectangles in a layer, with sides parallel to the axes and corners at half-integer points.
A stick \textbf{crosses} $R$ if it joins two opposite sides of $R$ and lies strictly between the other two sides.
Following Hadas and Peled, we say that $R$ is \textbf{properly divided}, with respect to $S$, if some stick crosses both $R$ and $S$.
Since two sticks of different directions do not meet, the sticks that cross both $R$ and $S$ all have the same direction, the direction of the division.

We work with the grids of cells of Section~\ref{IV-low:sec: probability of local defects}.
For integers $k,l\ge1$, $z\in\Z^3$, and $\lambda'\ge0$, let $R^{(\lambda')}_z$ be the union of the cells $R_{z'}$ of the $k\times l$ grid with $z'_3=z_3$ and $\abs{z'_1-z_1},\abs{z'_2-z_2}\le\lambda'$.
It is a rectangle in the layer at height $z_3$ with side lengths $(2\lambda'+1)k$ and $(2\lambda'+1)l$, concentric with the cell $R_z$.
Fix an integer $\lambda\ge2$, to be chosen in Section~\ref{IV-low:sec: shapes} depending only on $\mu$ and $a$.
A cell $z$ of the $k\times l$ grid is \textbf{good} if $R^{(\lambda+1)}_z$ meets no transverse tetramer and $R^{(\lambda)}_z$ is properly divided with respect to $R^{(\lambda-1)}_z$ (Figure~\ref{IV-low:fig: shapes - proper division}).

\begin{figure}[t]
    \centering
    \begin{subfigure}[b]{0.3\textwidth}
        \centering
        \begin{tikzpicture}[scale=0.45]
            \draw[dashed] (0,0) rectangle (3,9);
            \draw (0.43,1.29) rectangle (2.57,7.71);
            \draw[dotted,thick] (0.86,2.57) rectangle (2.14,6.43);
            \filldraw[fill=blue!15,draw=blue!55!black] (1.29,3.86) rectangle (1.71,5.14);
            \draw[red!75!black,line width=1.6pt] (1.05,1.29)--(1.05,7.71);
        \end{tikzpicture}
        \caption{}
        \label{IV-low:fig: shapes - proper division}
    \end{subfigure}\hfill
    \begin{subfigure}[b]{0.62\textwidth}
        \centering
        \begin{tikzpicture}[scale=0.45]
            \foreach \w/\h/\c in {1/8/80,1.6/5/60,2.8/2.8/45,5/1.6/60,8/1/80}{
                \draw[draw=black!\c,thick] (-\w/2,-\h/2) rectangle (\w/2,\h/2);
            }
        \end{tikzpicture}
        \caption{}
        \label{IV-low:fig: shapes - chain}
    \end{subfigure}
    \caption{\subref{IV-low:fig: shapes - proper division}~The concentric rectangles $R^{(\lambda-1)}_z$ (dotted), $R^{(\lambda)}_z$ (solid), and $R^{(\lambda+1)}_z$ (dashed) around a cell $R_z$ (shaded) of a narrow grid, drawn for $\lambda=2$.
    The vertical stick (red) crosses $R^{(\lambda)}_z$ and $R^{(\lambda-1)}_z$, so $R^{(\lambda)}_z$ is properly divided.
    \subref{IV-low:fig: shapes - chain}~Shapes of comparable area connecting a narrow vertical shape to its transpose, as in Lemma~\ref{IV-low:lem: chain of shapes}; consecutive shapes in the actual chain are much closer to each other than those drawn.}
    \label{IV-low:fig: shapes}
\end{figure}

The cells we use have one of two shapes, long and narrow in one of the two directions.
Let $c_5>0$ be a constant chosen in Section~\ref{IV-low:sec: shapes}, and let
\begin{equation}
    \label{IV-low:eqn: length scale}
    \ell\coloneqq4\floor[\Big]{\frac{c_5}{4q}},
\end{equation}
which is of the order of the correlation length of the strips.
For an integer $W$ divisible by four, we consider the grids of cells of size $W\times\ell$, which are narrow in the direction of $\vec{e}_1$ and long in that of $\vec{e}_2$, and of size $\ell\times W$.
We use two values of $W$: a large constant $w$, fixed in the statement below, and $w_\beta\coloneqq4\ceil{1+\beta a}$, which grows with $\beta$.

\begin{proposition}
    \label{IV-low:prop: one label per layer}
    \label{IV-low:lem:pair}
    There exist constants $w_0,C,c,\zeta>0$ and, for every integer $w\ge w_0$ divisible by four, a constant $\beta_0>0$ such that the following holds for all $\beta\ge\beta_0$.
    For $W\in\set{w,w_\beta}$, there exist random sets $B^{W\times\ell}$ and $B^{\ell\times W}$ of cells of the $W\times\ell$ and $\ell\times W$ grids, respectively, that are $p_W$-rare under $\P$, where
    \begin{equation}
        \label{IV-low:eq:pw}
        p_W\coloneqq Ce^{-cW}+C\parentheses[\big]{W\ell e^{-\beta(10a+\alpha)/2}}^\zeta,
    \end{equation}
    such that, almost surely, every layer has a label $(j_h,p_h)\in\set{1,2}\times\Z/2\Z$, where $h$ is its height, with the following property for both values of $W$.
    \begin{enumerate}[label=(\alph*)]
        \item If $j_h=1$, then every cell of the $W\times\ell$ grid in the layer that belongs to an infinite component of $(\Z^2\times\set{h})\setminus B^{W\times\ell}$ is good and is properly divided by a vertical stick of parity $p_h$.
        \item If $j_h=2$, then the same holds for the $\ell\times W$ grid, the set $B^{\ell\times W}$, and horizontal sticks.
    \end{enumerate}
    Moreover, the same statements hold, with the same random sets and labels, under the conditional distribution $\mathbb{Q}^\omega$ of Lemma~\ref{IV-low:lem: measures with chessboard bounds} for $\P$-almost every $\omega$.
\end{proposition}

Since $\alpha<10a$, the exponent $\beta(10a+\alpha)/2$ in~\eqref{IV-low:eq:pw} exceeds $\beta\alpha$, while $\ell$ is of order $q^{-1}=e^{\beta\alpha}$.
Hence, for fixed $w$, the second term of $p_w$ tends to zero as $\beta\to\infty$, and $p_w$ is then small when $w$ is large.
For $W=w_\beta$, both terms are exponentially small in $\beta$, so $p_{w_\beta}\le e^{-c_4\beta}$ for some constant $c_4>0$ and large $\beta$.
The two widths serve different purposes: Section~\ref{IV-low:sec: pointwise} uses the width $w_\beta$ to locate tetramers of the layer's type near any prescribed vertex, with an error that is exponentially small in $\beta$, whereas Section~\ref{IV-low:sec: uniqueness} uses the fixed width $w$ to build barriers of bounded width for swappable clusters.
The label of a layer is the label of its strips in the sense of Section~\ref{IV-low:sec: model and main result}: for a layer with label $(1,p)$, the long vertical sticks of parity $p$ crossing the narrow vertical cells are boundaries between strips of width two with $x_1$-parity $p$, which run along $\vec{e}_2$.

\subsection{The planar estimate}
\label{IV-low:sec: planar estimate}

The heart of the argument is the following estimate, which is a weighted form of the estimate of Hadas and Peled that mesoscopic rectangles are properly divided~\cite[Section~4]{hadas2026columnar}.
It expresses the fact that a rectangle that is not properly divided forfeits the sliding entropy of its strips.

\begin{lemma}
    \label{IV-low:lem: planar estimate}
    \label{IV-low:lem:hp}
    There exist constants $c_0,c_1>0$ such that the following holds for all sufficiently large $\beta$.
    Let $R$ be a rectangle in a layer whose side lengths lie between $1/c_0$ and $c_0/q$, and let $S\subseteq R$ be a concentric rectangle whose side lengths are at least $1-c_0$ times those of $R$.
    Let $F_{R,S}$ be the event that $R$ meets no transverse tetramer and that no stick crosses both $R$ and $S$.
    Then, viewing $R$ as a box of height one,
    \begin{equation}
        \norm{F_{R,S}}_R\le e^{-c_1q\abs{R}}.
    \end{equation}
\end{lemma}

\begin{proof}
    We first reduce the lemma to a statement about a single layer.
    Let $n$ be large, and consider the disseminated version of $F_{R,S}$ on $\Lambda_n$.
    On it, every vertex belongs to a reflected copy of $R$ that meets no transverse tetramer, so the configuration contains no transverse tetramer at all.
    It is therefore a stack of configurations of the individual layers, each consisting of $x_1x_2$-oriented tetramers, and its weight is the product of their weights.
    The weight of a layer is $e^{-\beta H^{\mathrm{pl}}}$, where the planar energy $H^{\mathrm{pl}}$ is $(\mu+4a)/4$ times the number of vacancies of the layer plus $a/2$ times the number of its edges that join a vacancy to a covered vertex, since~\eqref{IV-low:eqn: shifted Hamiltonian} has no other terms.
    On the other hand, the partition function $Z^\per_{\Lambda_n;\beta}$ is at least the sum over the configurations without transverse tetramers, which is the product over the layers of the planar partition functions.
    Consequently, it suffices to show that, in the planar model on the torus $(\Z/n!\Z)^2$ with energy $H^{\mathrm{pl}}$, the disseminated version of the event that no stick crosses both $R$ and $S$ has probability at most $e^{-(c_1q\abs{R}-o(1))(n!)^2/\abs{R}}$ as $n\to\infty$.
    We bound the planar partition function from below and the constrained one from above.

    For the lower bound, we restrict the planar model to configurations in which every strip $\set{2m,2m+1}\times\Z$, $m\in\Z$, consists of tetramers covering two consecutive rungs and of empty rungs.
    An empty rung costs at most $\alpha$, whatever its neighbors, because adjacent vacancies only shorten the boundary between vacancies and covered vertices.
    The weight of such a configuration is therefore at least $q$ to the number of its empty rungs, the strips contribute independently, and Lemma~\ref{IV-low:lem: one-dimensional systems} bounds the planar partition function from below by $\exp\set{q(n!)^2/6}$, since each of the $n!/2$ strips is a cycle of $n!$ rungs.

    For the upper bound, we follow the proof of Hadas and Peled~\cite[Section~4]{hadas2026columnar}, with an additional weight that penalizes long sticks.
    It is convenient to replace the periodic boundary condition by that of the aligned tiling, in which every tetramer outside a large box has $x_1$-parity and $x_2$-parity zero.
    To do so, we delete the tetramers that cross the boundary of the box; this creates no new stick inside the box and changes the weights and the number of configurations by a factor $e^{O_\beta(n!)}$, which is negligible on the scale $(n!)^2$.
    Given a configuration with the aligned boundary condition, consider the planar graph formed by the unit segments of the sticks and of the boundaries of vacancies, as in~\cite[Section~4.2]{hadas2026columnar}.
    Its components other than isolated points are finite, and the configuration can be reconstructed from the aligned exterior and these components~\cite[Proposition~4.8 and Section~4.2.2]{hadas2026columnar}.

    We estimate the total weight of a single component.
    Deleting its horizontal stick segments splits the component into vertical subcomponents, and deleting its vertical stick segments splits it into horizontal subcomponents, where in both cases isolated points are discarded.
    Let $v$ be the number of vacancies of the component, $s$ the total number of its subcomponents of both kinds, and $g$ the number of distinct pairs of subcomponents that share a vacancy.
    The graph on the subcomponents in which two of them are adjacent if they share a vacancy is connected, so $s-1\le g$.
    Moreover, two subcomponents that share a vacancy share at least two~\cite[Lemma~4.11]{hadas2026columnar}, and two vacancies that share an edge are shared by the same pair.
    Each of the $g$ pairs thus accounts for two vacancies whose boundary has at least six edges, at an energy of at least $\alpha$, and the remaining vacancies cost at least $(\mu+4a)/4$ each, so the energy of the component is at least $\alpha g+\frac{\mu+4a}{4}(v-2g)$.
    If $g\le1$, then the component has at least four vacancies~\cite[Proposition~4.10]{hadas2026columnar}, whose boundary has at least eight edges, and its energy is at least $\mu+8a+\frac{\mu+4a}{4}(v-4)$.

    Next, we give each stick of length $m$ the additional weight $e^{-\nu(m-M_*)_+}$, where $\nu,M_*>0$ are chosen below, and we let $L_*\coloneqq\sum_{m\ge1}e^{-\nu(m-M_*)_+}\le M_*+1/\nu$.
    Compressing each stick of a component into a single segment yields one of at most $C_0^v$ graphs, where $C_0$ is a constant, and, given this graph, the lengths of $s-2$ suitably chosen sticks determine the lengths of all others~\cite[Lemma~4.14 and~(4.6)]{hadas2026columnar}.
    Indeed, the vertical subcomponents can be connected into a tree by adding horizontal sticks, one fewer than the number of vertical subcomponents, and the lengths of these sticks determine all horizontal displacements; symmetrically, the horizontal subcomponents and vertical sticks determine the vertical displacements.
    Summing over the lengths of these $s-2$ sticks, and bounding the penalties of all other sticks by one, shows that the components with a given compressed graph have a total weight of at most $L_*^{s-2}\le L_*^{g-1}$ times the energy factor found above.
    Consequently, if $C_0^2L_*q\le1/2$, then the total weight of the components containing a given vertex is at most
    \begin{equation}
        \frac{C_0^4e^{-\beta(\mu+8a)}+\sum_{g\ge2}C_0^{2g}L_*^{g-1}q^g}{1-C_0e^{-\beta(\mu+4a)/4}}
        \le C\parentheses[\big]{e^{-\beta(\mu+8a)}+L_*q^2}
    \end{equation}
    for a constant $C$, where the denominator accounts for the vacancies beyond those counted in the pairs.
    Since a configuration is determined by its components, summing independently over the choice of a component or of none at each vertex bounds the penalized planar partition function with the aligned boundary condition by $\exp\set[\big]{C(n!)^2\parentheses[\big]{e^{-\beta(\mu+8a)}+L_*q^2}+O(n!)}$.

    It remains to see that, on the disseminated event, the penalties are nearly harmless.
    Suppose that $M_*$ is at least twice the longest side of $R$, and consider a stick, away from the boundary region, whose length exceeds $M_*$.
    It spans a full side length of some reflected copy of $R$ in the direction of its length, so, unless it runs along a side of that copy, it crosses the copy.
    Since the copy is not properly divided with respect to the corresponding copy of $S$, which is concentric with it, the stick does not meet the interior of the copy of $S$.
    Hence, all such sticks lie on lines that meet no interior of a copy of $S$ and are parallel to its sides.
    Since the copies of $R$ form a grid, and the copies of $S$ occupy at least a fraction $1-c_0$ of each side, these lines, together with the lines of the boundary region, have a total length of at most $(6c_0+o(1))(n!)^2$, as in~\cite[Section~4.4]{hadas2026columnar}; here, we used that the sides of $R$ are at least $1/c_0$.
    Maximal sticks have disjoint unit segments, so, on the disseminated event, the penalties of all sticks multiply to at least $e^{-\nu(6c_0+o(1))(n!)^2}$, and the constrained planar partition function is at most $e^{\nu(6c_0+o(1))(n!)^2}$ times the penalized one.

    Finally, we choose the parameters.
    Let $M_*\coloneqq c_6/q$ and $\nu\coloneqq q/c_6$, where $c_6>0$ is so small that $C_0^2L_*q\le2C_0^2c_6\le1/2$ and $CL_*q^2\le2Cc_6q\le q/24$.
    Next, let $c_0\le c_6/144$, so that $6c_0\nu\le q/24$ and $M_*\ge 2c_0/q$ is at least twice the longest side of $R$.
    Since $\mu+8a>\alpha$, we also have $Ce^{-\beta(\mu+8a)}\le q/24$ for large $\beta$.
    Combining the three bounds, the ratio of the constrained planar partition function to the unconstrained one is at most $\exp\set{(q/24+q/24+q/24-q/6+o(1))(n!)^2}=\exp\set{-(q/24-o(1))(n!)^2}$.
    Since the layer contains $(n!)^2/\abs{R}$ copies of $R$, taking the root in the definition of the chessboard seminorm and letting $n\to\infty$ proves the lemma with $c_1\coloneqq1/24$.
\end{proof}

\subsection{Rectangles of different shapes}
\label{IV-low:sec: shapes}

We now fix the parameters of Section~\ref{IV-low:sec: sticks}.
Let $c_0,c_1$ be as in Lemma~\ref{IV-low:lem: planar estimate}, let $\lambda\ge2$ be an integer such that $(2\lambda-1)/(2\lambda+3)\ge1-c_0$, and let $c_5\coloneqq c_0/(2\lambda+3)$.
With these choices, for every grid of cells of size $k\times l$ with $1/c_0\le k,l\le\ell$, the rectangles $R^{(\lambda+1)}_z$ and $R^{(\lambda-1)}_z$ satisfy the assumptions of Lemma~\ref{IV-low:lem: planar estimate} at large $\beta$, since their sides are at most $(2\lambda+3)\ell\le c_0/q$.
The next lemma combines Lemma~\ref{IV-low:lem: planar estimate} with the bound of Proposition~\ref{IV-low:prop: defects in a grid} on transverse tetramers.

\begin{lemma}
    \label{IV-low:lem: bad cells are rare}
    There exist constants $C,c,\zeta,w_1>0$ such that the following holds for all sufficiently large $\beta$ and all integers $k,l$ with $w_1\le k,l\le\ell$.
    There is a random set $B^{k\times l}$ of cells of the $k\times l$ grid that is $p_{k,l}$-rare under $\P$, with
    \begin{equation}
        \label{IV-low:eqn: rarity of bad cells}
        p_{k,l}\coloneqq Ce^{-cqkl}+C\parentheses[\big]{kle^{-\beta(10a+\alpha)/2}}^\zeta,
    \end{equation}
    such that every cell of the $k\times l$ grid that belongs to an infinite component of $(\Z^2\times\set{h})\setminus B^{k\times l}$, for some $h$, is good.
    The same holds under $\mathbb{Q}^\omega$ for $\P$-almost every $\omega$.
\end{lemma}

\begin{proof}
    Let $B_1$ be the set of cells $z$ such that $R^{(\lambda+1)}_z$ meets no transverse tetramer and $R^{(\lambda)}_z$ is not properly divided with respect to $R^{(\lambda-1)}_z$.
    If no stick crosses both $R^{(\lambda)}_z$ and $R^{(\lambda-1)}_z$, then no stick crosses both $R^{(\lambda+1)}_z$ and $R^{(\lambda-1)}_z$, since a stick crossing $R^{(\lambda+1)}_z$ strictly between the sides of $R^{(\lambda-1)}_z$ also crosses $R^{(\lambda)}_z$.
    Thus, $z\in B_1$ implies the event $F_{R,S}$ of Lemma~\ref{IV-low:lem: planar estimate} for $R=R^{(\lambda+1)}_z$ and $S=R^{(\lambda-1)}_z$.
    The rectangles $R^{(\lambda+1)}_z$ of the cells $z$ with $z_1,z_2$ in a fixed class modulo $2\lambda+3$ are reflections of one another, and the event $F_{R,S}$ is preserved by these reflections.
    Therefore, Proposition~\ref{IV-low:prop: infinite-volume chessboard estimate} and Lemma~\ref{IV-low:lem: planar estimate} show that, within each of these $(2\lambda+3)^2$ classes, $\P(A\subseteq B_1)\le e^{-c_1q(2\lambda+3)^2kl\abs{A}}$, and Lemma~\ref{IV-low:lem: operations on rare sets}\ref{IV-low:itm: rare sets - colors} shows that $B_1$ is $e^{-c_1qkl}$-rare.

    Next, we apply Proposition~\ref{IV-low:prop: defects in a grid} with the enlargement $\lambda+2$, $B_*\coloneqq10a$, and $\delta\coloneqq(10a-\alpha)/2$, where we choose $w_1$ at least $1/c_0$ and at least the constant $k_0$ of that proposition.
    We apply it to the defects of type~\ref{IV-low:itm: defect - transverse} given by the transverse tetramers that meet $R^{(\lambda+1)}_z$, of which there are $V\le8(2\lambda+3)^2kl$.
    This yields a random set $B_2$ with the rarity~\eqref{IV-low:eq:budget}, which is at most $C\parentheses[\big]{kle^{-\beta(10a+\alpha)/2}}^{\zeta}$ since $10a-\delta=(10a+\alpha)/2$.
    Let $B^{k\times l}\coloneqq B_1\cup B_2$, which is $p_{k,l}$-rare by Lemma~\ref{IV-low:lem: operations on rare sets}\ref{IV-low:itm: rare sets - unions}, after adjusting the constants.
    If a cell belongs to an infinite component of $(\Z^2\times\set{h})\setminus B^{k\times l}$, then it belongs to an infinite component of $(\Z^2\times\set{h})\setminus B_2$, so no transverse tetramer meets $R^{(\lambda+1)}_z$ by Proposition~\ref{IV-low:prop: defects in a grid}; since it does not belong to $B_1$ either, $R^{(\lambda)}_z$ is properly divided, and the cell is good.

    Finally, the product bounds above hold for any finite family of cells in one class, so they persist under $\mathbb{Q}^\omega$ by Lemma~\ref{IV-low:lem: conditioning on invariant events}, applied to the countably many events $\set{A\subseteq B_1}$, and Proposition~\ref{IV-low:prop: defects in a grid} applies to $\mathbb{Q}^\omega$ directly.
\end{proof}

To compare the directions of division on the grids of size $W\times\ell$ and $\ell\times W$, we connect the two shapes through a chain of shapes of comparable area (Figure~\ref{IV-low:fig: shapes - chain}).

\begin{lemma}
    \label{IV-low:lem: chain of shapes}
    Let $W\ge8$ be divisible by four, with $W\le\ell/4$.
    There is a sequence of pairs $(k_0,l_0)=(W,\ell),(k_1,l_1),\dots,(k_M,l_M)=(\ell,W)$ of multiples of four, each obtained from the previous one by changing one coordinate by four, such that, for all $r$,
    \begin{equation}
        \label{IV-low:eq:area}
        W\ell\le k_rl_r\le3W\ell
        \qquad\text{and}\qquad
        W\le k_r,l_r\le\ell.
    \end{equation}
\end{lemma}

\begin{proof}
    Let $s\coloneqq4\ceil{\sqrt{W\ell}/4}$, which satisfies $W\le s\le\sqrt{W\ell}+4\le\ell$.
    We describe the path from the square shape $(s,s)$ to $(\ell,W)$; the path from $(W,\ell)$ to $(s,s)$ is obtained in the same way, with the roles of the coordinates exchanged and the order reversed.
    Starting at $(s,s)$, we repeatedly increase $k$ by four and then decrease $l$, in steps of four, to $4\ceil{W\ell/(4k)}$, which is at least $W\ell/k$; we stop when $k=\ell$, at which point $l=W$.
    Along the way, $l$ never drops below $4\ceil{W\ell/(4k)}\ge W\ell/k$, so $kl\ge W\ell$; on the other hand, $l\le4\ceil{W\ell/(4(k-4))}\le W\ell/(k-4)+4$, so $kl\le W\ell\cdot k/(k-4)+4k\le2W\ell+4\ell\le3W\ell$, since $k\ge8$ and $W\ge4$.
    The bounds $W\le k,l\le\ell$ are clear.
\end{proof}

\subsection{Proof of the selection of strips}
\label{IV-low:sec: proof of one label per layer}

The proof of Proposition~\ref{IV-low:prop: one label per layer} has three parts.
First, we show that, on the grid of a given shape, the good cells of an infinite component of a layer are all properly divided in the same direction, and that this direction does not depend on the shape.
Second, we show that they are divided by sticks of the same parity.
Third, we compare the two widths $w$ and $w_\beta$.
Throughout, we use the rarity of Lemma~\ref{IV-low:lem: bad cells are rare}: for all shapes $(k,l)$ of Lemma~\ref{IV-low:lem: chain of shapes} with $W\in\set{w,w_\beta}$, and for the shapes $(k,\ell)$ with $w\le k\le w_\beta$, we have $kl\ge w\ell\ge wc_5/(2q)$ and $kl\le3w_\beta\ell$, so that
\begin{equation}
    \label{IV-low:eqn: uniform rarity along the chains}
    p_{k,l}\le Ce^{-cc_5w/2}+C\parentheses[\big]{3w_\beta\ell e^{-\beta(10a+\alpha)/2}}^\zeta,
\end{equation}
which is at most $\min\set{\eps_2,1/(4C_2)}$, with $\eps_2,C_2$ as in Lemma~\ref{IV-low:lem: Peierls argument}, once $w$ is large and then $\beta$ is large.
In particular, by Lemma~\ref{IV-low:lem: Peierls argument}, in every layer and for every such shape, the complement of $B^{k\times l}$ has a unique infinite component, and each cell belongs to it with probability at least $3/4$.

We work under the conditional distribution $\mathbb{Q}^\omega$ for a fixed $\omega$ in the almost sure event of Lemmas~\ref{IV-low:lem: measures with chessboard bounds} and~\ref{IV-low:lem: bad cells are rare}, where $L'$ in Lemma~\ref{IV-low:lem: measures with chessboard bounds} is a common multiple of the period of $\P$ and of the numbers $(2\lambda+3)k$ and $(2\lambda+3)l$ for all the shapes $(k,l)$ above, of which there are finitely many for each $\beta$.
All the random variables defined below, such as the direction of division of the cells in the infinite component of a layer, are invariant under the translations by $L'\Z\times L'\Z\times\set{0}$, so they are almost surely constant under $\mathbb{Q}^\omega$.
This prevents errors from accumulating along the chains of shapes: each comparison below is a deterministic statement about $\mathbb{Q}^\omega$, established by showing that two events of probability at least $3/4$ can occur together.
Once the statements are proved under $\mathbb{Q}^\omega$ for almost every $\omega$, they hold under $\P$ by averaging.

We begin with the direction of division.
Consider first two adjacent good cells $z$ and $z+\vec{e}_1$ of the same grid.
The rectangle $R^{(\lambda-1)}_z$ lies within the horizontal extent of $R^{(\lambda)}_{z+\vec{e}_1}$, and $R^{(\lambda-1)}_{z+\vec{e}_1}$ lies within the vertical extent of $R^{(\lambda)}_z$.
Hence, a vertical stick crossing $R^{(\lambda)}_z$ and $R^{(\lambda-1)}_z$ would meet a horizontal stick crossing $R^{(\lambda)}_{z+\vec{e}_1}$ and $R^{(\lambda-1)}_{z+\vec{e}_1}$, which is impossible; the same argument applies to $z$ and $z+\vec{e}_2$.
Consequently, all cells of the infinite component of a layer are properly divided in the same direction.
Consider next two consecutive shapes $(k,l)$ and $(k',l')$ of a chain, and the cells $R_0$ of the two grids in a given layer, whose centers differ by at most two in each coordinate.
Each of them lies in the infinite component of its grid with probability at least $3/4$, so both do simultaneously with positive probability.
A vertical stick crossing the two inner rectangles $R^{(\lambda)}_0$ and $R^{(\lambda-1)}_0$ of the first cell meets a horizontal stick crossing those of the second as soon as $(2\lambda-1)k+4<(2\lambda+1)k'$ and $(2\lambda-1)l'+4<(2\lambda+1)l$, and the same holds with the roles of the shapes exchanged.
Since $\abs{k-k'}+\abs{l-l'}=4$ and $k,l,k',l'\ge w$, these inequalities hold when $w>8(\lambda+1)$.
Therefore, the directions of division for the two shapes, which are deterministic, agree.
Following the chains of Lemma~\ref{IV-low:lem: chain of shapes}, we conclude that, in each layer, the direction of division is the same for all shapes, including both orientations $W\times\ell$ and $\ell\times W$ and, by the chain of shapes $(k,\ell)$ with $w\le k\le w_\beta$, both values of $W$.
We set $j_h\coloneqq1$ if this direction is vertical and $j_h\coloneqq2$ if it is horizontal.

Next, we turn to the parity.
Suppose that $j_h=1$, the other case being symmetric, and consider the grid of shape $W\times\ell$.
If a good cell $z$ and a good cell $z'\in\set{z,z\pm\vec{e}_1,z\pm\vec{e}_2}$ are properly divided by vertical sticks of different parities, then both sticks cross every row of $R^{(\lambda-1)}_z$ within $R^{(\lambda+1)}_z$.
Along a row, consecutive plates that are not separated by a vertex outside the plates have the same $x_1$-parity, while the plates next to the two sticks have different $x_1$-parities.
Every row of $R^{(\lambda-1)}_z$ therefore contains a vertex of $R^{(\lambda+1)}_z$ that is not covered by an $x_1x_2$-oriented tetramer, and, since $R^{(\lambda+1)}_z$ meets no transverse tetramer, this vertex is a vacancy.
Let $T_z$ be the event that $R^{(\lambda+1)}_z$ meets no transverse tetramer and that each of the $(2\lambda-1)\ell$ rows of $R^{(\lambda-1)}_z$ contains a vacancy in $R^{(\lambda+1)}_z$.
Choosing one vacancy in each row, in at most $(2\lambda+3)W$ ways per row, and applying Proposition~\ref{IV-low:prop: infinite-volume chessboard estimate} and Corollary~\ref{IV-low:cor: elementary chessboard bounds}\ref{IV-low:itm: elementary bounds - vacancy} to the chosen vertices, we find that
\begin{equation}
    \P(T_z)\le\parentheses[\big]{(2\lambda+3)We^{-\beta(\mu+4a)/4}}^{(2\lambda-1)\ell},
\end{equation}
and the same bound multiplies over cells whose rectangles $R^{(\lambda+1)}_z$ are disjoint.
As in the proof of Lemma~\ref{IV-low:lem: bad cells are rare}, the set of cells $z$ at which $T_z$ occurs is therefore rare, with a parameter far smaller than~\eqref{IV-low:eq:pw}, also under $\mathbb{Q}^\omega$.
We now define $B^{W\times\ell}$ as the union of the set of Lemma~\ref{IV-low:lem: bad cells are rare} for the shape $W\times\ell$ and of this set, and we define $B^{\ell\times W}$ symmetrically; both are $p_W$-rare after adjusting the constants in~\eqref{IV-low:eq:pw}.
The infinite component of the complement of $B^{W\times\ell}$ in a layer is contained in that of the complement of the set of Lemma~\ref{IV-low:lem: bad cells are rare}, so its cells are good and divided in the direction $j_h$; by the above, adjacent cells in it are divided by sticks of the same parity, and so are all of its cells.
We let $p_h$ be this parity.

It remains to check that $p_h$ does not depend on $W\in\set{w,w_\beta}$.
Consider the cells $R_0$ of the grids of shapes $w\times\ell$ and $w_\beta\times\ell$ in a given layer.
Both lie in the infinite components with probability at least $3/4$ under $\mathbb{Q}^\omega$.
If their sticks had different parities, then, since the rectangle $R^{(\lambda+1)}_0$ of the second grid contains that of the first and meets no transverse tetramer, every row of the rectangle $R^{(\lambda-1)}_0$ of the first grid would contain a vacancy within $R^{(\lambda+1)}_0$ of the second.
As in the previous paragraph, this event has probability at most $\parentheses[\big]{(2\lambda+3)w_\beta e^{-\beta(\mu+4a)/4}}^{(2\lambda-1)\ell}<1/2$.
Hence, the two parities, which are deterministic, agree, and the proof is complete.
\qed

\section{Estimates at prescribed sites}
\label{IV-low:sec: pointwise}
\label{IV-low:sec:sharp}

Proposition~\ref{IV-low:prop: one label per layer} assigns a label to every layer, but the information it provides is coarse, since it concerns typical cells of mesoscopic grids.
The synchronization argument of Section~\ref{IV-low:sec: synchronization} needs, instead, estimates at prescribed vertices and tetramers, given the labels of the layers.
In this section, we prove three such estimates (Proposition~\ref{IV-low:prop: pointwise estimates}).
First, a prescribed vertex fails to be covered by a tetramer of the type of its layer with probability at most of order $e^{-\beta(\alpha-\delta)}$.
Second, a prescribed transverse tetramer is present and incompatible with a layer, in a sense defined below, with probability at most of order $e^{-\beta(W-\delta)}$, where $W=\min\set{16a,\mu/2+12a}$.
Finally, two coplanar transverse tetramers are joined by a prescribed edge with probability at most of order $e^{-\beta(16a-\delta)}$.
We also show that the label of a layer can be read off from the densities of tetramers of each type (Lemma~\ref{IV-low:lem: labels from densities}), which makes it independent of the grids of Section~\ref{IV-low:sec: strips}.

Throughout this section, $\P$ is a periodic Gibbs measure of orientation $x_1x_2$, and $\mathbb{Q}^\omega$ denotes its conditional distribution given the $\sigma$-algebra $\mathcal{G}$ of Lemma~\ref{IV-low:lem: measures with chessboard bounds}, with $L'$ as in Section~\ref{IV-low:sec: proof of one label per layer}, for $\omega$ in the almost sure event of Proposition~\ref{IV-low:prop: one label per layer}.
Under $\mathbb{Q}^\omega$, the labels $(j_h,p_h)$ of all layers are deterministic, because they are invariant under the translations by $L'\Z\times L'\Z\times\set{0}$.
We state our bounds under $\mathbb{Q}^\omega$; averaging over $\omega$ then yields the same bounds under $\P(\,\cdot\mid G)$ for every $G\in\mathcal{G}$ with $\P(G)>0$, for instance, given the labels of any finite set of layers.
For a layer at height $h$, we write $\pi_h\coloneqq(x_1x_2,j_h,p_h)$ for the corresponding phase label.

A transverse tetramer meets each of the two layers that it touches in two adjacent vertices, which form its \textbf{footprint} in that layer.
The tetramer is \textbf{compatible} with the layer at height $h$ if its footprint there is a rung of the strips of $\pi_h$, and \textbf{incompatible} with it otherwise.
Since a pair of adjacent vertices is a rung of the strips of exactly one of the four labels $(j,p)$, every transverse tetramer is compatible with exactly one label in each layer that it meets.
We first show that tetramers of the type of a layer are typically found close to any prescribed vertex.

\begin{lemma}
    \label{IV-low:lem: tetramers of the right type nearby}
    \label{IV-low:lem:sides}
    For all $H_0>0$ and integers $r_0\ge1$, there exists a constant $C>0$ such that the following holds for all sufficiently large $\beta$.
    Let $h\in\Z$ be such that $j_h=1$, let $v$ be a vertex of the layer at height $h$, and consider at most $r_0$ lines of this layer parallel to $\vec{e}_1$, each at distance at most $r_0$ from $v$.
    Then, with $\mathbb{Q}^\omega$-probability at least $1-Ce^{-H_0\beta}$, each of these lines contains, on each side of $v$, a vertex covered by a tetramer of type $\pi_h$ whose horizontal distance to $v$ lies between $r_0$ and $C(1+\beta a)$.
    The same holds for layers with $j_h=2$, with the coordinates exchanged.
\end{lemma}

\begin{proof}
    We use the grid of shape $w_\beta\times\ell$ of Proposition~\ref{IV-low:prop: one label per layer} in the layer at height $h$, and consider, to the left of $v$, a string of $m$ consecutive cells in the row of cells that contains $v$, starting a fixed number of cells away from $v$, so that the rectangles $R^{(\lambda+1)}$ of these cells lie to the left of $v$, at horizontal distance at least $w_\beta\ge r_0$ from it.
    Since the lines in question lie within distance $r_0$ of $v$, they cross the rectangles $R^{(\lambda-1)}$ of these cells.
    If one of the cells belongs to the infinite component of the complement of $B^{w_\beta\times\ell}$, then it is properly divided by a vertical stick of parity $p_h$, which crosses each of the lines.
    On each line, the plate next to this stick belongs to a tetramer of type $\pi_h$, and it lies at horizontal distance at most $C_\lambda mw_\beta$ from $v$.
    Otherwise, the string of $m$ cells, which is connected, lies in a single component of the complement of the infinite component, of diameter at least $m-1$, and the contour bound~\eqref{IV-low:eqn: contour bound}, together with $p_{w_\beta}\le e^{-c_4\beta}$, bounds the probability of this event by $(C_2e^{-c_4\beta})^m$.
    Choosing $m$ with $mc_4>H_0$, and repeating the argument to the right of $v$, proves the lemma.
\end{proof}

We can now prove the three estimates announced above.

\begin{proposition}
    \label{IV-low:prop: pointwise estimates}
    \label{IV-low:prop:point}
    For every $\delta>0$, there exists a constant $C_\delta>0$ such that the following bounds hold for all sufficiently large $\beta$, with
    \begin{equation}
        \chi_1\coloneqq C_\delta e^{-\beta(\alpha-\delta)},\qquad
        \chi_2\coloneqq C_\delta e^{-\beta(W-\delta)},\qquad
        \chi_3\coloneqq C_\delta e^{-\beta(16a-\delta)}.
    \end{equation}
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-low:itm: pointwise - coverage} For every vertex $v$ of the layer at height $h$,
        \begin{equation}
            \label{IV-low:eq:D}
            \mathbb{Q}^\omega\parentheses[\big]{v\text{ is not covered by a tetramer of type }\pi_h}\le\chi_1.
        \end{equation}
        \item \label{IV-low:itm: pointwise - incompatible} For every transverse tetramer $t$ and every height $h$ such that $t$ meets the layer at height $h$,
        \begin{equation}
            \label{IV-low:eq:B}
            \mathbb{Q}^\omega\parentheses[\big]{t\in\sigma\text{ and }t\text{ is incompatible with the layer at height }h}\le\chi_2.
        \end{equation}
        \item \label{IV-low:itm: pointwise - coplanar pair} For every edge $e$ of $\Z^3$,
        \begin{equation}
            \label{IV-low:eq:J}
            \mathbb{Q}^\omega\parentheses[\big]{e\text{ joins two distinct coplanar transverse tetramers of }\sigma}\le\chi_3.
        \end{equation}
    \end{enumerate}
\end{proposition}

\begin{proof}
    By symmetry, we may assume that $j_h=1$, so that the tetramers of type $\pi_h$ are the $x_1x_2$-oriented tetramers of $x_1$-parity $p_h$, which cover the rungs of strips running along $\vec{e}_2$.
    All three bounds rest on a parity observation along lines of the layer parallel to $\vec{e}_1$.
    An $x_1x_2$-oriented tetramer that covers a vertex of such a line covers exactly two consecutive vertices of it, and two such tetramers that are consecutive along the line without an uncovered vertex between them have the same $x_1$-parity.
    Consequently, if a segment of the line lies between two tetramers of $x_1$-parity $p_h$, then the number of its vertices is even, and if it lies between a tetramer of $x_1$-parity $p_h$ and one of the other $x_1$-parity, then this number is odd and the segment contains a vertex that is not covered by an $x_1x_2$-oriented tetramer.
    We apply Lemma~\ref{IV-low:lem: tetramers of the right type nearby} with $H_0\coloneqq18a$, which exceeds all energies in~\eqref{IV-low:eqn: energies of local defects}, to the lines through the vertices under consideration and their neighbors.
    Except on an event of probability at most $Ce^{-18a\beta}$, this provides tetramers of type $\pi_h$ on both sides, within distance $C(1+\beta a)$, and all defects found below are then located within this distance, so that there are at most $C(1+\beta a)^8$ possible placements of each of them.

    We begin with~\ref{IV-low:itm: pointwise - coverage}.
    Suppose that $v$ is not covered by a tetramer of type $\pi_h$, and let $v'$ be the other vertex of the rung of the strips of $\pi_h$ that contains $v$.
    If $v$ or $v'$ is covered by a transverse tetramer, a local defect of type~\ref{IV-low:itm: defect - transverse} occurs, at energy $10a$.
    If both are vacancies, a defect of type~\ref{IV-low:itm: defect - pair} occurs, at energy $\alpha$.
    Otherwise, one of them is covered by an $x_1x_2$-oriented tetramer $t$ that is not of type $\pi_h$, since a tetramer of type $\pi_h$ covering one of them would cover both.
    On each of the two lines of $t$, the segments between $t$ and the tetramers of type $\pi_h$ found on either side have an odd number of vertices, so each of them contains a vertex that is not covered by an $x_1x_2$-oriented tetramer.
    These four vertices are either all vacancies, which is a defect of type~\ref{IV-low:itm: defect - four vacancies} at energy $\mu+8a$, or one of them is covered by a transverse tetramer, at energy $10a$.
    All these energies are at least $\alpha$, so Proposition~\ref{IV-low:prop: pointwise defect bound}, which applies to $\mathbb{Q}^\omega$ by Lemma~\ref{IV-low:lem: measures with chessboard bounds}, and a union bound over the placements prove~\eqref{IV-low:eq:D}, after absorbing the polynomial factor into $\delta$.

    Next, consider~\ref{IV-low:itm: pointwise - incompatible}, and suppose that $t\in\sigma$ is incompatible with the layer at height $h$.
    If its footprint is parallel to $\vec{e}_1$, then it is a pair of adjacent vertices of one line that is not a rung of the strips of $\pi_h$, so the segments of this line between the footprint and the tetramers of type $\pi_h$ on either side have an odd number of vertices, and each contains a vertex not covered by an $x_1x_2$-oriented tetramer.
    If the footprint is parallel to $\vec{e}_2$, then it consists of one vertex on each of two lines, and on each of them, the segment between the tetramers of type $\pi_h$ on either side has an even number of vertices, so it contains a second vertex not covered by an $x_1x_2$-oriented tetramer.
    In both cases, we find two vertices, not covered by $t$, that are not covered by $x_1x_2$-oriented tetramers.
    If both are vacancies, a defect of type~\ref{IV-low:itm: defect - transverse and vacancies} occurs, at energy $\mu/2+12a$; otherwise, one of them is covered by a second transverse tetramer, and a defect of type~\ref{IV-low:itm: defect - two transverse} occurs, at energy $16a$.
    As before, Proposition~\ref{IV-low:prop: pointwise defect bound} and a union bound prove~\eqref{IV-low:eq:B}.

    Finally, the event in~\ref{IV-low:itm: pointwise - coplanar pair} is contained in the union of boundedly many defects of type~\ref{IV-low:itm: defect - two transverse}, one for each pair of transverse tetramers containing the endpoints of $e$, and Proposition~\ref{IV-low:prop: pointwise defect bound} proves~\eqref{IV-low:eq:J}.
\end{proof}

As a consequence, the label of a layer can be described without reference to any grid.
For a layer at height $h$ and a label $(j,p)$, let $F_h(j,p)$ be the density of vertices of the layer that are covered by tetramers of type $(x_1x_2,j,p)$, that is, the limit as $n\to\infty$ of the fraction of such vertices among the vertices of the layer in $\Lambda_n$.
Since $\P$ is periodic, this limit exists almost surely by the ergodic theorem, and it does not change when the configuration is modified at finitely many tetramers.

\begin{lemma}
    \label{IV-low:lem: labels from densities}
    For all sufficiently large $\beta$, almost surely, the label $(j_h,p_h)$ of every layer is the unique maximizer of $(j,p)\mapsto F_h(j,p)$, and $F_h(j_h,p_h)\ge1-\chi_1$.
    In particular, the labels of the layers depend only on the configuration outside any bounded region, and translations and coordinate permutations act on them as they act on the types of the tetramers.
\end{lemma}

\begin{proof}
    We work under $\mathbb{Q}^\omega$, under which the densities $F_h(j,p)$ are almost surely equal to the averages, over the vertices of a fundamental domain of $L'\Z\times L'\Z$ in the layer, of the probabilities that these vertices are covered by tetramers of type $(x_1x_2,j,p)$.
    Suppose that $j_h=1$, the other case being symmetric.
    By Proposition~\ref{IV-low:prop: pointwise estimates}\ref{IV-low:itm: pointwise - coverage}, we have $F_h(1,p_h)\ge1-\chi_1$, and, since no vertex is covered by tetramers of two types, $F_h(1,1-p_h)\le\chi_1$.
    It remains to bound $F_h(2,p)$ for $p\in\Z/2\Z$, and for this, we use the grid of shape $w\times\ell$ of Proposition~\ref{IV-low:prop: one label per layer}.
    Each cell of this grid is good and properly divided by a vertical stick of parity $p_h$ with probability at least $3/4$, and such a stick, which has length at least $(2\lambda+1)\ell$, separates, at each of its unit segments, two plates of different $x_2$-parities.
    Hence, for each $r\in\Z/2\Z$, it is bordered by at least $(2\lambda+1)\ell$ vertices covered by $x_1x_2$-oriented tetramers of $x_2$-parity $r$.
    Since each vertex of the layer belongs to the rectangles $R^{(\lambda)}$ of at most $(2\lambda+1)^2$ cells, the density of vertices covered by $x_1x_2$-oriented tetramers of $x_2$-parity $r$ is at least $c/w$ for a constant $c>0$, and so $F_h(2,p)\le1-c/w$ for both values of $p$.
    For large $\beta$, we have $1-c/w<1-\chi_1$, which proves the first assertion under $\mathbb{Q}^\omega$, and hence under $\P$.
    The second assertion follows because the densities do not change under finite modifications and transform under translations and coordinate permutations as the types of the tetramers do.
\end{proof}

\section{Synchronization of adjacent layers}
\label{IV-low:sec: synchronization}
\label{IV-low:sec:sync}

Sections~\ref{IV-low:sec: strips} and~\ref{IV-low:sec: pointwise} have assigned a label $(j_h,p_h)$ to every layer, but so far the labels of different layers are unrelated.
In this section, we show that they all agree.

\begin{proposition}
    \label{IV-low:prop: synchronization}
    \label{IV-low:prop:sync}
    For all sufficiently large $\beta$ and every periodic Gibbs measure $\P$ of orientation $x_1x_2$, almost surely, all layers have the same label.
\end{proposition}

Since tetramers in different layers do not interact, the labels of adjacent layers can only be coupled through transverse tetramers, and, as explained in Section~\ref{IV-low:sec: overview - synchronization}, the coupling is entropic.
The interface between the layers at heights $h$ and $h+1$ is \textbf{mismatched} if $(j_h,p_h)\ne(j_{h+1},p_{h+1})$.
A transverse tetramer that meets both layers of an interface has the same footprint in both, and, since this footprint is a rung of the strips of exactly one label, the tetramer is incompatible with at least one of the two layers when the interface is mismatched.
By Proposition~\ref{IV-low:prop: pointwise estimates}\ref{IV-low:itm: pointwise - incompatible}, such tetramers are therefore very rare.
When the interface is not mismatched, on the other hand, a transverse tetramer can occupy a common rung of the two layers at the energy cost $10a$ of Section~\ref{IV-low:sec: energy scales}.
We exploit this difference through a comparison of free energies, following the idea of realigning layers and inserting transverse tetramers used for Model~III~\cite[Section~5.2]{he2026discotic}, which in turn builds on the repair maps of~\cite{duminil2017exponential,galvin2004phase,peled2014odd}.
Starting from a sample, we delete the rare transverse tetramers at the mismatched interfaces, realign the layers so that all of them have the same label, and then insert transverse tetramers, in many possible ways, along the formerly mismatched interfaces.
Section~\ref{IV-low:sec: insertions} constructs these insertions, Section~\ref{IV-low:sec: variational bound} recalls the Gibbs variational principle on finite cylinders, and Section~\ref{IV-low:sec: proof of synchronization} carries out the comparison.
Throughout the section, $\P$ is a periodic Gibbs measure of orientation $x_1x_2$.

\subsection{Insertions of transverse tetramers}
\label{IV-low:sec: insertions}

We begin with the local operation that creates entropy along an interface whose two layers carry the same label, which, after the realignment described above, we may take to be $(1,0)$.
Consider a strip of the label $(1,0)$, that is, a strip $\set{2k',2k'+1}\times\Z$ of the layer at height $h$, together with the strip directly above it in the layer at height $h+1$.
A \textbf{window} of these strips is a set of $L$ consecutive rungs, together with the rungs directly above them.
If every rung of a window is covered by a tetramer of type $(x_1x_2,1,0)$ in a layer, then, viewing the strip as a one-dimensional system as in Section~\ref{IV-low:sec: ground states}, the tetramers cover pairs of consecutive rungs with a common offset along the window, including the tetramers that cover one rung of the window and one outside it.
The offsets in the two layers may be equal or different.

\begin{lemma}
    \label{IV-low:lem: insertions}
    \label{IV-low:lem:switch}
    There exist constants $c_3,L_0>0$ such that the following holds for all even $L\ge L_0$.
    Consider a window of $L$ rungs in which every rung is covered, in both layers, by a tetramer of type $(x_1x_2,1,0)$.
    Then, there is a set $\mathcal{J}$ of at least $c_3L^3$ configurations, the \textbf{insertions} in the window, each obtained by replacing the tetramers that cover the rungs of the window, except those at its two ends, by one transverse tetramer occupying a rung $u$ of the window in both layers, one empty rung of the window in each layer, and tetramers of type $(x_1x_2,1,0)$ covering all other rungs.
    Each insertion raises the energy by at most $10a+2\alpha$, also when insertions are performed in several windows at once.
    Moreover, the configuration after an insertion determines the original configuration of the window and the insertion that was made.
\end{lemma}

\begin{proof}
    Index the rungs of the window by $1,\dots,L$, and choose a rung $u$ in its middle third.
    In each of the two layers separately, consider the tetramer that covers $u$.
    If $u$ is the first of the two rungs covered by this tetramer, choose the empty rung of that layer in the last third of the window, at distance at least two from its end, among the rungs that are the second rung of their tetramer; otherwise, choose it in the first third, at distance at least two from its beginning, among the rungs that are the first rung of their tetramer.
    In either case, the rungs from $u$ to the chosen empty rung form a union of complete tetramers, an even number of rungs in total.
    We place the transverse tetramer at $u$, leave the chosen rung empty, and cover the rungs strictly between them, which are even in number, by tetramers of type $(x_1x_2,1,0)$ shifted by one rung (Figure~\ref{IV-low:fig:switch}).
    All other tetramers, including those at the two ends of the window, are untouched.
    There are at least $L/4$ choices of $u$ and, in each layer, at least $L/8$ choices of the empty rung for large $L$, whatever the offsets are, so there are at least $c_3L^3$ insertions.

    The shifted tetramers cover the same vertices as before, except at $u$ and at the two empty rungs.
    Since the terms of~\eqref{IV-low:eqn: shifted Hamiltonian} depend only on which vertices are covered by tetramers of each orientation, the only terms that can increase are those at these three places.
    The transverse tetramer can create at most twelve broken links of $x_1x_2$-oriented tetramers around its footprints and eight broken links of its own, at a cost of at most $10a$; each empty rung creates two vacancies and at most six broken links, at a cost of at most $\alpha$.
    Since this count concerns only the three places where the insertion acts, it holds whatever the configuration outside the window, so it also holds for each insertion when insertions are performed in several windows one after another.
    Finally, the transverse tetramer and the two empty rungs of an insertion identify the choices made, and, in each layer, the untouched tetramers on either side of the shifted segment determine the original offset, and hence the original tetramers, in the whole window.
\end{proof}

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.42]
        \foreach \xoff/\lab in {0/Before,15/After}{
            \begin{scope}[shift={(\xoff,0)}]
                \node[anchor=south] at (5,2.4) {\small \lab};
                \foreach \x in {0,...,10}{
                    \fill (\x,0) circle (3pt);
                }
                \node[left] at (-0.8,0) {\scriptsize $h$};
                \node[left] at (-0.8,1.8) {\scriptsize $h+1$};
            \end{scope}
        }
        \foreach \a in {0,2,4,6,8}{
            \draw[blue!55!black,line width=2pt] (\a,0)--(\a+1,0);
        }
        \draw[blue!55!black,line width=2pt] (10,0)--(10.6,0);
        \foreach \a in {1,3,5,7,9}{
            \draw[blue!55!black,line width=2pt] (\a,1.8)--(\a+1,1.8);
        }
        \draw[blue!55!black,line width=2pt] (-0.6,1.8)--(0,1.8);
        \foreach \x in {0,...,10}{
            \fill (\x,1.8) circle (3pt);
        }
        \begin{scope}[shift={(15,0)}]
            \foreach \a in {0,2,4,7}{
                \draw[blue!55!black,line width=2pt] (\a,0)--(\a+1,0);
            }
            \draw[blue!55!black,line width=2pt] (10,0)--(10.6,0);
            \foreach \a in {1,4,7,9}{
                \draw[blue!55!black,line width=2pt] (\a,1.8)--(\a+1,1.8);
            }
            \draw[blue!55!black,line width=2pt] (-0.6,1.8)--(0,1.8);
            \draw[red!75!black,line width=2pt] (6,0)--(6,1.8);
            \foreach \x in {0,1,2,4,5,6,7,8,9,10}{
                \fill (\x,1.8) circle (3pt);
            }
            \draw[thick,fill=white] (9,0) circle (4.5pt);
            \draw[thick,fill=white] (3,1.8) circle (4.5pt);
            \node[below] at (6,-0.2) {\scriptsize $u$};
            \node[below] at (9,-0.2) {\scriptsize $v$};
            \node[above] at (3,2.0) {\scriptsize $v'$};
        \end{scope}
    \end{tikzpicture}
    \caption{An insertion in a window in which the two layers have different offsets.
    Each dot is a rung of the strip, in the layer at height $h$ (lower row) or $h+1$ (upper row), and each horizontal segment is a tetramer of type $(x_1x_2,1,0)$ covering two consecutive rungs.
    The insertion places a transverse tetramer (vertical segment) at the rung $u$ in both layers, leaves the rungs $v$ and $v'$ empty (hollow dots), and shifts the tetramers between $u$ and the empty rung of each layer.}
    \label{IV-low:fig:switch}
\end{figure}

In Section~\ref{IV-low:sec: proof of synchronization}, we choose one of these insertions at random, with probability proportional to $e^{-\beta(10a+2\alpha)}$, or no insertion at all, with probability proportional to one.
The resulting gain of entropy, net of the energy cost, is at least $\log\parentheses[\big]{1+c_3L^3e^{-\beta(10a+2\alpha)}}$ per window, and this gain drives the synchronization.

\subsection{A variational bound on finite cylinders}
\label{IV-low:sec: variational bound}

The comparison is carried out on a finite cylinder, periodic in the horizontal directions and with free ends in the vertical direction.
For integers $n$ and $m$, with $n$ even, let $\Lambda^{\mathrm{cyl}}\coloneqq(\Z/n\Z)^2\times\set{1,\dots,m}$.
A configuration on $\Lambda^{\mathrm{cyl}}$ is a set of pairwise disjoint plaquettes with all their vertices in $\Lambda^{\mathrm{cyl}}$, and its energy $H^{\mathrm{cyl}}$ is the sum of the terms of~\eqref{IV-low:eqn: shifted Hamiltonian} that belong to the vertices of $\Lambda^{\mathrm{cyl}}$ and to the edges with both endpoints in it.
We write $Z^{\mathrm{cyl}}$ for the corresponding partition function.
For a random configuration $Y$ on $\Lambda^{\mathrm{cyl}}$, let
\begin{equation}
    \Phi(Y)\coloneqq\mathrm{Ent}(Y)-\beta\E\brackets{H^{\mathrm{cyl}}(Y)},
\end{equation}
where $\mathrm{Ent}$ denotes the Shannon entropy of the law of $Y$.
The Gibbs variational principle, which follows from Jensen's inequality, states that $\Phi(Y)\le\log Z^{\mathrm{cyl}}$, with equality if and only if $Y$ has the Gibbs distribution on $\Lambda^{\mathrm{cyl}}$.

Given $\sigma\in\Omega$, let $X=X(\sigma)$ be the configuration on $\Lambda^{\mathrm{cyl}}$ formed by the tetramers of $\sigma$ that are contained in the box $[0,n-1]^2\times[1,m]$, where we identify this box with $\Lambda^{\mathrm{cyl}}$.
The next lemma shows that, when $\sigma$ is sampled from a Gibbs measure, $X$ comes close to attaining the maximum of $\Phi$.

\begin{lemma}
    \label{IV-low:lem: finite-volume variational bound}
    There is a constant $C_\beta$ such that, for all $n$ and $m$, every Gibbs measure $\P$, and every random configuration $Y$ on $\Lambda^{\mathrm{cyl}}$,
    \begin{equation}
        \label{IV-low:eq:finitevar}
        \Phi(Y)-\Phi(X)\le C_\beta(nm+n^2),
    \end{equation}
    where $X=X(\sigma)$ and $\sigma$ is sampled from $\P$.
\end{lemma}

\begin{proof}
    By the variational principle, it suffices to show that $\Phi(X)\ge\log Z^{\mathrm{cyl}}-C_\beta(nm+n^2)$.
    Let $\xi$ be the restriction of $\sigma$ to the plaquettes that are not contained in the box.
    By the Dobrushin--Lanford--Ruelle equations, given $\xi$, the configuration $X$ has the finite-volume Gibbs distribution in the box with boundary condition $\xi$, which attains equality in the variational principle for this boundary condition.
    Hence, writing $H^\xi$ for the energy of the configurations in the box with this boundary condition and $Z^\xi$ for their partition function, we have $\mathrm{Ent}(X\mid\xi)-\beta\E\brackets{H^\xi(X)\mid\xi}=\log Z^\xi$ almost surely.
    Since conditioning does not increase entropy, it follows that $\mathrm{Ent}(X)-\beta\E\brackets{H^\xi(X)}\ge\E\brackets{\log Z^\xi}$.
    Two comparisons of boundary conditions complete the proof.
    First, $H^\xi(X)$ and $H^{\mathrm{cyl}}(X)$ differ only in the terms of the vertices and edges within distance one of the boundary of the box, of which there are at most $C(nm+n^2)$, so $\abs{H^\xi(X)-H^{\mathrm{cyl}}(X)}\le C(nm+n^2)$.
    Second, removing the tetramers within distance one of the boundary of the box maps every configuration on $\Lambda^{\mathrm{cyl}}$ to a configuration in the box that is compatible with $\xi$; this map changes the energy by at most $C(nm+n^2)$ and is at most $2^{C(nm+n^2)}$-to-one, so $\log Z^\xi\ge\log Z^{\mathrm{cyl}}-C_\beta(nm+n^2)$.
\end{proof}

\subsection{Proof of the synchronization}
\label{IV-low:sec: proof of synchronization}

We now prove Proposition~\ref{IV-low:prop: synchronization} by carrying out the comparison outlined at the beginning of this section.
Let $n$ and $m$ be integers, with $n$ divisible by $2L$, where $L$ is an even integer to be chosen at the end of the proof.
Let $\sigma$ be sampled from $\P$, let $X=X(\sigma)$ be as in Section~\ref{IV-low:sec: variational bound}, and let $S\coloneqq((j_h,p_h))_{h=1}^m$ be the sequence of labels of the layers of $\sigma$ at heights $1,\dots,m$.
Let $\mathrm{Cut}(S)$ be the set of $h\in\set{1,\dots,m-1}$ such that the interface between the heights $h$ and $h+1$ is mismatched, and note that
\begin{equation}
    \label{IV-low:eqn: expected number of mismatched interfaces}
    \E\abs{\mathrm{Cut}(S)}=\sum_{h=1}^{m-1}\P\parentheses[\big]{(j_h,p_h)\ne(j_{h+1},p_{h+1})}.
\end{equation}
All events concerning $S$ are invariant under horizontal translations, so, by Section~\ref{IV-low:sec: pointwise}, the bounds of Proposition~\ref{IV-low:prop: pointwise estimates} hold conditionally on $S$.
We now construct, from $X$ and $S$, a random configuration $Y$ on $\Lambda^{\mathrm{cyl}}$ in three steps.

First, we delete every transverse tetramer of $X$ that meets both layers of a mismatched interface, and we let $\mathcal{R}$ be the set of deleted tetramers.
Second, we realign the layers.
The heights $1,\dots,m$ split into maximal runs of consecutive heights with a common label, and, for a run with label $(j,p)$, we apply to all tetramers in the layers of the run the isometry of $(\Z/n\Z)^2$ given by $(x_1,x_2)\mapsto(x_1-p,x_2)$ if $j=1$ and by $(x_1,x_2)\mapsto(x_2-p,x_1)$ if $j=2$, leaving the vertical coordinate unchanged.
This isometry maps the tetramers of type $(x_1x_2,j,p)$ to those of type $(x_1x_2,1,0)$.
After the first step, every remaining tetramer lies in the layers of a single run, so the result is again a configuration, and all its layers have the label $(1,0)$.
Third, let $r\in\set{0,1}$ be a parity such that at least half of the elements of $\mathrm{Cut}(S)$ have parity $r$, with $r=0$ in case of a tie, and consider the interfaces between the heights $h$ and $h+1$ for $h\in\mathrm{Cut}(S)$ of parity $r$; no two of them share a layer.
At each of them, we divide each strip $\set{2k',2k'+1}\times\Z/n\Z$ of the label $(1,0)$ into $n/L$ windows of $L$ consecutive rungs.
A window is \textbf{available} if all its rungs are covered, in both layers, by tetramers of type $(x_1x_2,1,0)$.
Independently for each available window, and given everything else, we leave the window unchanged with probability proportional to one and perform each of its insertions $\iota\in\mathcal{J}$ of Lemma~\ref{IV-low:lem: insertions} with probability proportional to $e^{-\beta(10a+2\alpha)}$.
We denote the result by $Y$.

We begin with the entropy of $Y$.
The pair consisting of $X$ and of the choices made in the third step can be recovered from $Y$, $S$, and $\mathcal{R}$.
Indeed, $S$ determines the runs, their isometries, the parity $r$, and the windows.
Since the first step removed all transverse tetramers at mismatched interfaces, the transverse tetramers of $Y$ at the interfaces of parity $r$ in $\mathrm{Cut}(S)$ are exactly the inserted ones, so $Y$ and $S$ determine the windows in which an insertion was made, and Lemma~\ref{IV-low:lem: insertions} recovers the configuration before it.
Undoing the isometries and adding back the tetramers of $\mathcal{R}$ then recovers $X$.
Consequently, writing $\mathcal{C}$ for the collection of choices made in the third step,
\begin{equation}
    \label{IV-low:eqn: entropy bookkeeping}
    \mathrm{Ent}(Y)\ge\mathrm{Ent}(X,\mathcal{C})-\mathrm{Ent}(S)-\mathrm{Ent}(\mathcal{R}\mid S)
    \ge\mathrm{Ent}(X)+\mathrm{Ent}(\mathcal{C}\mid X,S)-m\log4-\mathrm{Ent}(\mathcal{R}\mid S),
\end{equation}
where we used that $S$ takes at most $4^m$ values.

Next, we turn to the energy.
Deleting a transverse tetramer changes the energy by at most a constant $C_1$.
Realigning the layers preserves all terms of~\eqref{IV-low:eqn: shifted Hamiltonian} within each run, so only the terms of the vertical edges at mismatched interfaces, which concern broken links of transverse tetramers, can change.
At a mismatched interface, the sum of these terms equals $a/2$ times the number of vertices of the two layers that are covered by transverse tetramers, which the isometries preserve, minus $a$ times the number of vertical edges of the interface whose endpoints are covered by two coplanar transverse tetramers.
Realigning can therefore raise the energy by at most $a$ times the number of edges at mismatched interfaces that join two distinct coplanar transverse tetramers of $X$.
Finally, each insertion raises the energy by at most $10a+2\alpha$, by Lemma~\ref{IV-low:lem: insertions}.
For each available window, the entropy of the random choice minus $\beta$ times the expected energy cost of the insertion is at least $\log Z_{\mathrm{win}}$, where $Z_{\mathrm{win}}\coloneqq1+\abs{\mathcal{J}}e^{-\beta(10a+2\alpha)}$ is the normalization of the choice, and it follows that
\begin{equation}
    \mathrm{Ent}(\mathcal{C}\mid X,S)-\beta\E\brackets{\text{energy cost of the insertions}}\ge\E\brackets{N_{\mathrm{av}}}\log\parentheses[\big]{1+c_3L^3e^{-\beta(10a+2\alpha)}},
\end{equation}
where $N_{\mathrm{av}}$ is the number of available windows.

We now bound the remaining terms using the estimates of Section~\ref{IV-low:sec: pointwise}, conditionally on $S$.
Given $S$, each of the at most $2n^2$ transverse tetramers that meet both layers of a mismatched interface is incompatible with one of them, so it is present with probability at most $2\chi_2$ by~\eqref{IV-low:eq:B}, and each of the $n^2$ vertical edges at such an interface joins two coplanar transverse tetramers with probability at most $\chi_3$ by~\eqref{IV-low:eq:J}.
Writing $h_2(x)\coloneqq-x\log x-(1-x)\log(1-x)$ and using the subadditivity of entropy, we find that
\begin{equation}
    \label{IV-low:eq:loss}
    \mathrm{Ent}(\mathcal{R}\mid S)+\beta\E\brackets{\text{energy cost of the first two steps}}
    \le Cn^2\brackets[\big]{h_2(2\chi_2)+\beta(\chi_2+\chi_3)}\E\abs{\mathrm{Cut}(S)}.
\end{equation}
On the other hand, the first two steps neither remove the tetramers of the type of a layer nor move them out of their layer, so a window is available as soon as, in $\sigma$, all its rungs, transported back by the isometries, are covered by tetramers of the type of their layers and are not too close to the boundary of the box.
By~\eqref{IV-low:eq:D}, applied to one vertex of each rung, a window is therefore not available with probability at most $2L\chi_1$, apart from the $O(nm)$ windows near the boundary.
Since each of the chosen interfaces carries $n^2/(2L)$ windows and at least half of the mismatched interfaces are chosen,
\begin{equation}
    \E\brackets{N_{\mathrm{av}}}\ge\frac{n^2}{4L}(1-2L\chi_1)\E\abs{\mathrm{Cut}(S)}-O(nm).
\end{equation}

We now combine these bounds.
By~\eqref{IV-low:eqn: entropy bookkeeping} and the bounds on the energy,
\begin{multline}
    \Phi(Y)-\Phi(X)\ge n^2\E\abs{\mathrm{Cut}(S)}\brackets[\bigg]{\frac{1-2L\chi_1}{4L}\log\parentheses[\big]{1+c_3L^3e^{-\beta(10a+2\alpha)}}-C\brackets[\big]{h_2(2\chi_2)+\beta(\chi_2+\chi_3)}}
    \\
    -m\log4-O(nm),
\end{multline}
and it remains to choose the parameters so that the bracket is positive.
Recall that $W=\min\set{16a,\mu/2+12a}>10a$ and $\alpha<10a$.
Fix $\eta>0$ with $\eta<\alpha/4$ and $5\eta<W-10a$, apply Proposition~\ref{IV-low:prop: pointwise estimates} with $\delta\coloneqq\eta/2$, and let $L$ be the even integer closest to $e^{\beta(\alpha-\eta)}$.
Then, $L\chi_1\le2C_\delta e^{-\beta\eta/2}\to0$ and $L^3e^{-\beta(10a+2\alpha)}\le2e^{-\beta(10a-\alpha+3\eta)}\to0$ as $\beta\to\infty$, so, using $\log(1+x)\ge x/2$ for small $x$, the first term in the bracket is at least
\begin{equation}
    \frac{c_3}{16}L^2e^{-\beta(10a+2\alpha)}\ge c\,e^{-\beta(10a+2\eta)}
\end{equation}
for a constant $c>0$.
On the other hand, $h_2(2\chi_2)\le C\beta\chi_2$, and $\chi_2,\chi_3\le C_\delta e^{-\beta(W-\eta/2)}$ since $W\le16a$, so the second term is at most $C\beta e^{-\beta(W-\eta/2)}$, which is smaller than half the first for large $\beta$, since $W-\eta/2>10a+2\eta$.
Hence, the bracket is at least $g_\beta\coloneqq\frac{c}{2}e^{-\beta(10a+2\eta)}>0$.

Combining with Lemma~\ref{IV-low:lem: finite-volume variational bound}, we obtain
\begin{equation}
    n^2g_\beta\E\abs{\mathrm{Cut}(S)}\le C_\beta(nm+n^2)+m\log4+O(nm).
\end{equation}
Dividing by $n^2$ and letting $n\to\infty$ with $m$ fixed shows that $g_\beta\E\abs{\mathrm{Cut}(S)}\le C_\beta$, where the right-hand side does not depend on $m$.
By~\eqref{IV-low:eqn: expected number of mismatched interfaces}, the partial sums of the nonnegative sequence $\P\parentheses[\big]{(j_h,p_h)\ne(j_{h+1},p_{h+1})}$ are therefore bounded.
Since $\P$ is periodic, this sequence is periodic in $h$, so all its terms vanish, and all layers have the same label almost surely.
\qed

\section{Cluster swapping and uniqueness}
\label{IV-low:sec: uniqueness}
\label{IV-low:sec:swap}

By Sections~\ref{IV-low:sec: orientation} and~\ref{IV-low:sec: synchronization}, almost every configuration sampled from a periodic Gibbs measure has an orientation, and all its layers of that orientation have a common label.
It remains to show that each of the twelve possible outcomes determines a unique Gibbs measure, with the decay of correlations asserted in Theorem~\ref{IV-low:thm:main}, and to deduce the remaining parts of the theorem.
By symmetry, it suffices to consider the phase label $\pi\coloneqq(x_1x_2,1,0)$, whose tetramers are the $x_1x_2$-oriented tetramers of $x_1$-parity $0$; their strips run along $\vec{e}_2$, so the coordinates $x_3$, $x_1$, and $x_2$ play the roles of $x_i$, $x_j$, and $x_k$ in Theorem~\ref{IV-low:thm:main}.
Throughout the section, $\P$ and $\P'$ are periodic Gibbs measures of orientation $x_1x_2$ under which, almost surely, all layers have the label $(1,0)$, and $\sigma$ and $\sigma'$ are independent samples from $\P$ and $\P'$.

The argument rests on the cluster swapping method of Sheffield~\cite{sheffield2005random}, in the form used for Models~II and~V~\cite[Section~5.1]{he2026nematic}.
In Section~\ref{IV-low:sec: swappable clusters}, we define a graph on the vertices at which $\sigma$ and $\sigma'$ differ, whose components, the swappable clusters, can be swapped between the two samples without changing their joint weight.
The main result of this section is that these clusters are small.

\begin{proposition}
    \label{IV-low:prop: decay of swappable clusters}
    There exist constants $\beta_0,C,c>0$ such that, for all $\beta\ge\beta_0$ and all $\P$ and $\P'$ as above, all swappable clusters of $(\sigma,\sigma')$ are finite almost surely, and, for all finite sets $F,G\subseteq\Z^3$,
    \begin{multline}
        \label{IV-low:eq:connect}
        (\P\otimes\P')\parentheses[\big]{\text{a swappable cluster meets both }F\text{ and }G}
        \\
        \le C\sum_{u\in F}\sup_{v\in G}\exp\set[\big]{-c\parentheses[\big]{\abs{u_3-v_3}+\abs{u_1-v_1}+q\abs{u_2-v_2}}}.
    \end{multline}
\end{proposition}

The mechanism behind Proposition~\ref{IV-low:prop: decay of swappable clusters} is the one described in Section~\ref{IV-low:sec: overview - uniqueness}.
Within a strip in which both samples consist of tetramers of type $\pi$, the samples may differ by sliding, and a swappable cluster can then follow the strip; an empty rung in one of the samples stops it (Section~\ref{IV-low:sec: empty rungs}).
We surround cells of width of order one and length of order $q^{-1}$ by barriers that stop every cluster (Section~\ref{IV-low:sec: sealed cells}), and a Peierls argument shows that the cells without such barriers do not percolate (Section~\ref{IV-low:sec: proof of decay of clusters}).
Finally, Section~\ref{IV-low:sec: proof of main theorem} deduces Theorem~\ref{IV-low:thm:main}.
The way in which we use swappable clusters parallels the disagreement percolation arguments for hard squares~\cite[Section~8]{hadas2026columnar}, for Model~I~\cite[Section~5.1]{he2025extended}, and for Model~III~\cite[Section~6.1]{he2026discotic}.

\subsection{Swappable clusters}
\label{IV-low:sec: swappable clusters}

We first define the swappable clusters and show that swapping them preserves the joint weight of the two samples.
Given a configuration, the \textbf{record} of a vertex $x$ is the tetramer that covers $x$, together with the position of $x$ among the four vertices of that tetramer, or the symbol ``vacancy'' if $x$ is not covered.
Consider the graph $\mathcal{K}(\sigma,\sigma')$ on the set of vertices of $\Z^3$ at which the records of $\sigma$ and $\sigma'$ differ, with the following edges:
\begin{enumerate}
    \item the four edges of every tetramer that belongs to exactly one of $\sigma$ and $\sigma'$;
    \item every edge $\set{x,y}$ of $\Z^3$ such that, for some orientation $o\in\cO$ to which it is parallel,
    \begin{equation}
        \label{IV-low:eq:active}
        \brackets[\big]{D^\sigma_o(x)-D^{\sigma'}_o(x)}\brackets[\big]{D^\sigma_o(y)-D^{\sigma'}_o(y)}\ne0.
    \end{equation}
\end{enumerate}
The vertices of a tetramer that belongs to exactly one sample have different records in the two samples, so these edges are indeed edges of the graph, and, similarly, both endpoints of an edge satisfying~\eqref{IV-low:eq:active} have different records.
The components of $\mathcal{K}(\sigma,\sigma')$ are the \textbf{swappable clusters} of $(\sigma,\sigma')$.

Given a set $U$ of vertices that is a union of swappable clusters, the \textbf{swap} of $(\sigma,\sigma')$ on $U$ is the pair $(\tilde\sigma,\tilde\sigma')$ obtained by exchanging the two samples on $U$: $\tilde\sigma$ consists of the tetramers of $\sigma$ with no vertex in $U$ and of the tetramers of $\sigma'$ with all vertices in $U$, and $\tilde\sigma'$ is defined symmetrically.

\begin{lemma}
    \label{IV-low:lem: swaps}
    Let $U$ be a union of finitely many swappable clusters of $(\sigma,\sigma')$, and let $(\tilde\sigma,\tilde\sigma')$ be the swap on $U$.
    Then, $\tilde\sigma$ and $\tilde\sigma'$ are configurations, the records of the vertices of $U$ are exchanged, all other records are unchanged, $\mathcal{K}(\tilde\sigma,\tilde\sigma')=\mathcal{K}(\sigma,\sigma')$, and the sum of the energies of the two samples is unchanged, in the sense that every finite-volume Hamiltonian~\eqref{IV-low:eqn: finite-volume Hamiltonian} of a region containing $U$ and its neighbors has the same sum for the two pairs.
\end{lemma}

\begin{proof}
    A tetramer that belongs to both samples has the same record at its four vertices in both, so its vertices lie outside $U$; a tetramer that belongs to exactly one sample has its four vertices in a single swappable cluster, by the first kind of edges.
    Hence, every tetramer of $\sigma$ or $\sigma'$ has either all or none of its vertices in $U$, and $\tilde\sigma$ covers the vertices of $U$ as $\sigma'$ does and the others as $\sigma$ does; in particular, it is a configuration, and the assertion on the records follows.
    Next, the set of vertices with different records, the tetramers that belong to exactly one sample, and the left-hand side of~\eqref{IV-low:eq:active} for edges with both endpoints in $U$ or both outside it are unchanged by the swap, since the differences in~\eqref{IV-low:eq:active} at the vertices of $U$ only change sign.
    For an edge $\set{x,y}$ with $x\in U$ and $y\notin U$, the product in~\eqref{IV-low:eq:active} vanishes for every $o$, since otherwise $x$ and $y$ would belong to the same cluster; after the swap, the first factor changes sign and the second does not, so the product still vanishes.
    This shows that $\mathcal{K}(\tilde\sigma,\tilde\sigma')=\mathcal{K}(\sigma,\sigma')$.
    Finally, the vacancy terms of~\eqref{IV-low:eqn: shifted Hamiltonian} and the terms of the edges that do not join $U$ to its complement are exchanged between the two samples.
    For an edge $\set{x,y}$ with $x\in U$ and $y\notin U$ and an orientation $o$ parallel to it, the identity $\abs{s-s'}=s+s'-2ss'$ for $s,s'\in\set{0,1}$ shows that the swap changes the sum, over the two samples, of the terms of this edge for the orientation $o$ by $a$ times the product in~\eqref{IV-low:eq:active}, which vanishes.
\end{proof}

\subsection{Empty rungs in strips}
\label{IV-low:sec: empty rungs}

The next lemma quantifies the observation that a strip cannot remain fully packed over a stretch much longer than $q^{-1}$.
We say that a set of consecutive rungs of a strip of $\pi$ is \textbf{fully packed} if all its rungs are covered and all tetramers that meet it are of type $\pi$.

\begin{lemma}
    \label{IV-low:lem: empty rungs interrupt strips}
    \label{IV-low:lem:cuts}
    Let $I_1,\dots,I_M$ be disjoint sets of consecutive rungs of strips of $\pi$, where $I_r$ consists of $s_r$ rungs, and let $\P''$ be a Gibbs measure.
    Then, for $q\le1$,
    \begin{equation}
        \P''\parentheses[\big]{I_r\text{ is fully packed for all }r}\le\prod_{r=1}^M2e^{-q(s_r-2)/3}.
    \end{equation}
\end{lemma}

\begin{proof}
    We condition on the configuration except for the tetramers of type $\pi$ that are contained in the sets $I_r$, that is, that cover two rungs of the same $I_r$.
    Given this configuration, if the event in question is possible at all, then, for each $r$, the tetramers that cover one rung of $I_r$ and one rung outside it leave a set of $m_r\ge s_r-2$ consecutive rungs, with $m_r$ even, that must be covered by tetramers contained in $I_r$, and there is a unique way to do so.
    Now, consider the configurations in which these $m_r$ rungs are instead covered by tetramers contained in $I_r$ and by empty rungs, in any way.
    Each empty rung raises the energy by at most $\alpha$, whatever its neighbors are, so such a configuration has at least $q^k$ times the weight of the fully covered one, where $k$ is the total number of empty rungs, and this holds jointly for all $r$.
    By the Dobrushin--Lanford--Ruelle equations, the conditional probability of the event is therefore at most $\prod_r Z_{m_r}^{-1}$, where $Z_m$ is the partition function of Lemma~\ref{IV-low:lem: one-dimensional systems}, and that lemma gives $Z_{m_r}\ge\frac12e^{qm_r/3}\ge\frac12e^{q(s_r-2)/3}$.
\end{proof}

The ratio of the two eigenvalues in Lemma~\ref{IV-low:lem: one-dimensional systems} shows that this bound is sharp up to constants: the length $q^{-1}$ is the correlation length of a strip.

\subsection{Sealed cells}
\label{IV-low:sec: sealed cells}

We now construct the barriers.
Let $w$ be a large integer divisible by four, to be chosen in Section~\ref{IV-low:sec: proof of decay of clusters}, and let $\lambda$, $c_5$, and $\ell$ be as in Section~\ref{IV-low:sec: strips}.
Let
\begin{equation}
    A\coloneqq16(2\lambda+3)w
    \qquad\text{and}\qquad
    m_w\coloneqq\ceil{w^2/c_5},
\end{equation}
and consider the grid of cells $R_z$ of size $A\times m_w\ell$, in the sense of Section~\ref{IV-low:sec: probability of local defects}.
These cells are narrow across the strips and long along them: since $\ell\ge c_5/(2q)$ for large $\beta$, the product $qm_w\ell$ is at least $w^2/2$, and it is bounded by a constant depending on $w$.
For a cell $z$, we use coordinates relative to its corner, in which the cell is $[0,A-1]\times[0,m_w\ell-1]$ within its layer, and we consider the following regions of the same layer.
The \textbf{band} of the cell is $[-2,A+1]\times[-m_w\ell-2,2m_w\ell+1]$, which extends the cell by one cell length in both directions along the strips.
Its two \textbf{side bands} are $[-A-2,-3]\times[-m_w\ell-4,2m_w\ell+3]$ and $[A+2,2A+1]\times[-m_w\ell-4,2m_w\ell+3]$.
Finally, for $-m_w\ell-5\le y\le2m_w\ell+3$, the \textbf{double row} $V_y$ is the set of vertices of the two rows $\set{y,y+1}$ with first coordinate in $[-A-4,2A+3]$, which crosses the band and both side bands.
Since $A$ and the first coordinate $Az_1$ of the corner of the cell are even, each strip of $\pi$ that meets the cell has both of its columns in the cell.

\begin{definition}
    \label{IV-low:def: sealed cells}
    A cell is \textbf{sealed} in $(\sigma,\sigma')$ if the following three conditions hold:
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-low:itm: sealed - side bands} in both samples, every row of both side bands contains a vertex of the side band covered by a tetramer of type $\pi$;
        \item \label{IV-low:itm: sealed - windows} no transverse tetramer of either sample contains a vertex within distance one of a double row, and no double row contains four distinct vertices each of which is a vacancy of at least one sample;
        \item \label{IV-low:itm: sealed - empty rungs} for every strip of $\pi$ that meets the cell, $\sigma$ has an empty rung of the strip in each of the ranges $[-m_w\ell,-1]$ and $[m_w\ell,2m_w\ell-1]$ of the second coordinate.
    \end{enumerate}
\end{definition}

The first two conditions force the phase inside the band, and the third provides the empty rungs that stop the clusters (Figure~\ref{IV-low:fig: sealed cell}).

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.5]
        \fill[blue!10] (-4.6,-3.4) rectangle (-0.6,6.4);
        \fill[blue!10] (4.6,-3.4) rectangle (8.6,6.4);
        \draw[blue!55!black] (-4.6,-3.4) rectangle (-0.6,6.4);
        \draw[blue!55!black] (4.6,-3.4) rectangle (8.6,6.4);
        \foreach \x in {1,2,3}{
            \draw[gray!60] (\x,-3.2)--(\x,6.2);
        }
        \draw[dashed] (-0.3,-3.2) rectangle (4.3,6.2);
        \draw[thick] (0,0) rectangle (4,3);
        \draw[dotted,thick] (-4.8,1.55) rectangle (8.8,1.85);
        \node[right] at (8.8,1.7) {\scriptsize $V_y$};
        \foreach \x/\y in {0/-1.6,1/-2.3,2/-0.9,3/-2.7,0/4.1,1/5.3,2/3.6,3/4.8}{
            \draw[fill=white,thick] (\x+0.1,\y) rectangle (\x+0.9,\y+0.18);
        }
        \draw[red!75!black,line width=2pt] (1.5,-2.0)--(1.5,5.1);
        \node[fill=white,inner sep=1pt] at (3.5,0.5) {\scriptsize cell};
        \node at (-2.6,-2.6) {\scriptsize side band};
        \node at (6.6,-2.6) {\scriptsize side band};
        \node[above] at (2,6.2) {\scriptsize band};
    \end{tikzpicture}
    \caption{A sealed cell, not to scale.
    The cell (solid rectangle) lies in a band (dashed) that extends it by one cell length in both directions along the strips, which run vertically.
    In both samples, every row of the two side bands (shaded) meets a tetramer of the type of the phase, and a double row $V_y$ (dotted) crosses the band and both side bands.
    In each strip of the cell, the first sample has an empty rung below and above the cell (hollow marks), and a swappable cluster that contains a vertex of the cell (thick segment) cannot pass them.}
    \label{IV-low:fig: sealed cell}
\end{figure}

\begin{lemma}
    \label{IV-low:lem: side bands force the phase}
    If conditions~\ref{IV-low:itm: sealed - side bands} and~\ref{IV-low:itm: sealed - windows} hold for a cell, then every tetramer of either sample that meets the band of the cell is of type $\pi$.
    In particular, in each sample, the vertices of the band that are not covered are grouped into empty rungs.
\end{lemma}

\begin{proof}
    By condition~\ref{IV-low:itm: sealed - windows}, no transverse tetramer meets the band, so every tetramer meeting it is $x_1x_2$-oriented.
    Suppose that one of them has $x_1$-parity $1$, and consider either of its two rows.
    By condition~\ref{IV-low:itm: sealed - side bands}, the row contains tetramers of type $\pi$ in both side bands, and the segments of the row between these and the given tetramer have an odd number of vertices, so each contains a vertex that is not covered by an $x_1x_2$-oriented tetramer; by condition~\ref{IV-low:itm: sealed - windows}, this vertex is a vacancy.
    The four vacancies obtained in this way lie in a single double row, which contradicts condition~\ref{IV-low:itm: sealed - windows}.
    The last assertion follows because a tetramer of type $\pi$ covers entire rungs.
\end{proof}

\begin{lemma}
    \label{IV-low:lem: sealed cells trap clusters}
    \label{IV-low:lem:trap}
    If a cell is sealed in $(\sigma,\sigma')$, then every swappable cluster that contains a vertex of the cell is contained in its band.
\end{lemma}

\begin{proof}
    We first show that, starting from a vertex of the band, the edges of $\mathcal{K}(\sigma,\sigma')$ with both endpoints in the band stay within a single strip.
    By Lemma~\ref{IV-low:lem: side bands force the phase}, all tetramers that meet the band are $x_1x_2$-oriented, so the edges of the first kind join two rungs of the same strip, and $D_o\equiv0$ on the band for the transverse orientations $o$, so no edge of the second kind involves a transverse orientation.
    In particular, no edge of $\mathcal{K}(\sigma,\sigma')$ leaves the layer from the band.
    An edge of the second kind for the orientation $x_1x_2$ joins two vertices, each of which is covered in one sample and a vacancy in the other.
    If these two vertices belonged to different rungs, then, by Lemma~\ref{IV-low:lem: side bands force the phase}, each of the two rungs would be empty in at least one sample, and their four vertices, which lie in a single double row, would each be a vacancy of at least one sample, contradicting condition~\ref{IV-low:itm: sealed - windows}.
    The edges of the second kind within the band therefore join the two vertices of a rung.

    Consequently, a path in $\mathcal{K}(\sigma,\sigma')$ that starts at a vertex of the cell stays in the strip of its starting point as long as it stays in the band, and it moves from one rung to the next only along a tetramer that covers both rungs and belongs to exactly one of the two samples.
    Consider an empty rung of $\sigma$ in this strip, as provided by condition~\ref{IV-low:itm: sealed - empty rungs}.
    No tetramer of $\sigma$ covers it, and at most one tetramer of $\sigma'$ does, so at most one of its two neighboring rungs is joined to it, and the path cannot pass through it.
    Since condition~\ref{IV-low:itm: sealed - empty rungs} provides such rungs on both sides of the cell within the band, the path never leaves the band, and the lemma follows.
\end{proof}

Next, we show that sealed cells are typical, in the sense of rare sets.
Let $\widehat{B}$ denote, for a random set $B'\subseteq\Z^3$, the set of points $z$ that do not belong to an infinite component of $(\Z^2\times\set{z_3})\setminus B'$.

\begin{lemma}
    \label{IV-low:lem: most cells are sealed}
    \label{IV-low:lem:seal}
    For every $\eps>0$, there exists $w_2$ such that, for every $w\ge w_2$ divisible by four and all sufficiently large $\beta$, there is a random set $B'$ of cells of the grid of size $A\times m_w\ell$ that is $\eps$-rare under $\P\otimes\P'$, uniformly in $\P$ and $\P'$, such that every cell outside $\widehat{B}$ is sealed.
\end{lemma}

\begin{proof}
    We mark cells in three ways, one for each condition of Definition~\ref{IV-low:def: sealed cells}.

    For condition~\ref{IV-low:itm: sealed - side bands}, we use the sets $B^{w\times\ell}$ of Proposition~\ref{IV-low:prop: one label per layer} for the two samples.
    The side bands of a cell have width $A=16(2\lambda+3)w$, so each of them contains a column of cells of the $w\times\ell$ grid whose rectangles $R^{(\lambda+1)}$ lie within the side band horizontally and whose rectangles $R^{(\lambda-1)}$ cover all its rows; this column consists of $O(m_w)$ cells.
    We attach to each cell $z$ a connected set $\mathcal{F}_z$ of $O(m_w)$ cells of the $w\times\ell$ grid that contains both columns and intersects the sets $\mathcal{F}_{z'}$ of the neighboring cells $z'$ in the same layer, and we mark $z$ if $\mathcal{F}_z$ meets the set $B^{w\times\ell}$ of either sample.
    If $z$ belongs to an infinite component of unmarked cells in its layer, then the union of the sets $\mathcal{F}_{z'}$ over this component is an infinite connected set of cells of the $w\times\ell$ grid, which avoids the sets $B^{w\times\ell}$ and is therefore contained in their infinite components.
    Its cells are then good and properly divided by vertical sticks of parity $0$ in both samples, and the tetramers of type $\pi$ next to these sticks verify condition~\ref{IV-low:itm: sealed - side bands}.
    The sets $\mathcal{F}_z$ of the cells of one class of a fixed coloring are disjoint, and Lemma~\ref{IV-low:lem: operations on rare sets} shows that the marked cells form a rare set whose parameter is at most a fixed positive power of $Cm_w^2p_w$.

    For condition~\ref{IV-low:itm: sealed - windows}, we apply Proposition~\ref{IV-low:prop: defects in a grid} to $\P\otimes\P'$ on the grid of cells of size $A\times m_w\ell$, with the enlargement $2$, to two families of local defects: the transverse tetramers of either sample that contain a vertex within distance one of a double row, which are defects of type~\ref{IV-low:itm: defect - transverse} and energy $10a$, and the sets of four distinct vertices of a double row each of which is a vacancy of a prescribed sample, which are defects of type~\ref{IV-low:itm: defect - four vacancies} and energy $\mu+8a$.
    In both cases, there are at most $C_w\ell$ defects per cell, since a double row has at most $C_w$ vertices and there are $O(m_w\ell)$ double rows.
    Since both energies exceed $\alpha$, while $\ell\le c_5e^{\beta\alpha}$, we may choose $\delta$ and $B_*$ in Proposition~\ref{IV-low:prop: defects in a grid} so that the resulting rarity tends to zero as $\beta\to\infty$ for fixed $w$.

    For condition~\ref{IV-low:itm: sealed - empty rungs}, we mark a cell if all tetramers of $\sigma$ that meet its band are of type $\pi$ and condition~\ref{IV-low:itm: sealed - empty rungs} fails.
    In that case, for one of at most $A$ choices of a strip and of one of the two ranges, the corresponding $m_w\ell$ rungs are fully packed in $\sigma$.
    Considering the cells of one class of a fixed coloring, whose bands are disjoint, Lemma~\ref{IV-low:lem: empty rungs interrupt strips} shows that these marked cells form a rare set whose parameter is at most a fixed positive power of $2Ae^{-q(m_w\ell-2)/3}\le2Ae^{-w^2/6+1}$.

    Let $B'$ be the union of the three sets of marked cells.
    By Lemma~\ref{IV-low:lem: operations on rare sets} and the bounds above, together with~\eqref{IV-low:eq:pw}, the rarity of $B'$ is smaller than $\eps$ once $w$ is large and then $\beta$ is large.
    It remains to check that every cell outside $\widehat{B}$ is sealed, so let $z$ be such a cell.
    It belongs to an infinite component of unmarked cells in its layer, so conditions~\ref{IV-low:itm: sealed - side bands} and~\ref{IV-low:itm: sealed - windows} hold by the first two constructions and Proposition~\ref{IV-low:prop: defects in a grid}.
    By Lemma~\ref{IV-low:lem: side bands force the phase}, all tetramers of $\sigma$ that meet the band are then of type $\pi$, and, since $z$ is not marked in the third way, condition~\ref{IV-low:itm: sealed - empty rungs} holds as well.
\end{proof}

\subsection{Proof of the decay estimate}
\label{IV-low:sec: proof of decay of clusters}

We now prove Proposition~\ref{IV-low:prop: decay of swappable clusters}, which rests on the geometry of the cells that are not sealed.
These cells lie in $\widehat{B}$, which consists, in each layer, of the finite islands enclosed by the planar set $B'$.
The islands of different layers may touch one another vertically, so the planar Peierls argument of Lemma~\ref{IV-low:lem: Peierls argument} does not apply directly, and we need the following three-dimensional version of it.

\begin{lemma}
    \label{IV-low:lem: islands do not percolate}
    There exist constants $\eps',C'>0$ such that, if $B'\subseteq\Z^3$ is $\eps$-rare with $\eps\le\eps'$, then, for all $u\in\Z^3$ and $r\ge1$,
    \begin{equation}
        \label{IV-low:eq:filled}
        \P\parentheses[\big]{u\text{ is joined within }\widehat{B}\text{ to a point at }\ell^\infty\text{-distance at least }r\text{ from }u}\le2(C'\eps)^r.
    \end{equation}
\end{lemma}

\begin{proof}
    Almost surely, by Lemma~\ref{IV-low:lem: Peierls argument} applied in each layer, every layer of $\Z^3\setminus B'$ has a unique infinite component, and the intersection of $\widehat{B}$ with the layer is the union of the finite components $H$ of the complement of this infinite component in the layer.
    As in the proof of that lemma, the set $\delta H$ of the points of such a component that are adjacent to the infinite component is a $\boxtimes$-connected subset of $B'$ with $\abs{\delta H}\ge1+\diam_\infty(H)$, and the sets $\delta H$ of distinct components are disjoint.
    A path within $\widehat{B}$ moves between the planar components only by vertical steps, so, after discarding loops, a path from $u$ to distance $r$ visits distinct components $H_1,\dots,H_K$, each vertically adjacent to the next, with $\sum_k\parentheses{1+\diam_\infty(H_k)}\ge r$.
    Hence, $B'$ contains the disjoint sets $\delta H_1,\dots,\delta H_K$, of total size $T\coloneqq\sum_k\abs{\delta H_k}\ge r$.
    Given the sizes $s_k\coloneqq\abs{\delta H_k}$, the set $\delta H_1$ can be chosen in at most $(2s_1+1)^2K_2^{s_1}$ ways, since it lies within distance $s_1$ of $u$; then, $H_2$ contains a point above or below one of the at most $s_1^2$ points of $H_1$, and $\delta H_2$ can be chosen in at most $2s_1^2(2s_2+1)^2K_2^{s_2}$ ways, and so on.
    Altogether, there are at most $C_1^T$ choices for given sizes, and at most $2^T$ choices of the sizes, so the rarity of $B'$ bounds the probability in~\eqref{IV-low:eq:filled} by $\sum_{T\ge r}(2C_1\eps)^T$, which is at most $2(C'\eps)^r$ with $C'\coloneqq2C_1$, provided that $C'\eps\le1/2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{IV-low:prop: decay of swappable clusters}]
    Let $\eps>0$ be so small that $\eps\le\min\set{\eps',\eps_2}$ and $C'\eps\le e^{-1}$, and choose $w$ and $\beta_0$ as in Lemma~\ref{IV-low:lem: most cells are sealed}.
    Each edge of $\mathcal{K}(\sigma,\sigma')$ joins two vertices whose cells are equal or adjacent, so the cells met by a swappable cluster form a connected set.
    If this set contains a sealed cell, then, by Lemma~\ref{IV-low:lem: sealed cells trap clusters}, the cluster lies in the band of that cell, which meets only cells within distance two of it, so the cells met by the cluster are within distance four of one another.
    Otherwise, all cells met by the cluster lie in $\widehat{B}$, by Lemma~\ref{IV-low:lem: most cells are sealed}.
    Consequently, if a swappable cluster meets both $u$ and $v$, where the cells of $u$ and $v$ are at distance $r\ge5$, then the cell of $u$ is joined within $\widehat{B}$ to the cell of $v$, which, by Lemma~\ref{IV-low:lem: islands do not percolate}, has probability at most $2e^{-r}$; for $r\le4$, we use the trivial bound $1\le2e^4e^{-r}$.
    In particular, every swappable cluster is finite almost surely.
    It remains to compare the distance between cells with that in $\Z^3$: since the cells have side lengths $A$, $m_w\ell$, and $1$, and $qm_w\ell$ is bounded above for fixed $w$, the distance between the cells of $u$ and $v$ is at least $c_w\parentheses[\big]{\abs{u_3-v_3}+\abs{u_1-v_1}+q\abs{u_2-v_2}}-1$ for a constant $c_w>0$.
    Summing over $u\in F$ proves~\eqref{IV-low:eq:connect}.
\end{proof}

\subsection{Proof of the main theorem}
\label{IV-low:sec: proof of main theorem}

We now deduce Theorem~\ref{IV-low:thm:main}, in the order in which its items depend on one another.
By Proposition~\ref{IV-low:prop: three orientations} and Lemma~\ref{IV-low:lem: labels from densities}, the orientation of a configuration and the labels of its layers do not change under modifications at finitely many tetramers.
For a phase label $\pi'=(o,j,p)$, let $L_{\pi'}$ be the event that the configuration has orientation $o$ and that all its layers of that orientation have the label $(j,p)$.
The twelve events $L_{\pi'}$ are disjoint tail events, and, by Propositions~\ref{IV-low:prop: three orientations} and~\ref{IV-low:prop: synchronization}, applied after a coordinate permutation, they have total probability one under every periodic Gibbs measure.

We begin with uniqueness.
Let $\P$ and $\P'$ be as in the rest of this section, let $F\subseteq\Z^3$ be finite, and let $\Psi$ be the map that swaps $(\sigma,\sigma')$ on the union of the swappable clusters that meet $F$, which are finite by Proposition~\ref{IV-low:prop: decay of swappable clusters}.
We claim that $\Psi$ preserves $\P\otimes\P'$.
For $n\ge1$, let $\Psi_n$ be the swap on the union of those clusters that meet $F$ and are contained in $\Lambda_n$.
Whether a set of vertices of $\Lambda_n$ is a cluster depends only on the two samples in $\Lambda_n$ and within distance one of it, so, given the two samples outside $\Lambda_n$, the map $\Psi_n$ is a bijection of the possible configurations inside $\Lambda_n$.
By Lemma~\ref{IV-low:lem: swaps}, it is an involution that preserves the sum of the energies of the two samples, so it preserves the product of the finite-volume Gibbs measures in $\Lambda_n$ with the given boundary conditions, and hence, by the Dobrushin--Lanford--Ruelle equations, the measure $\P\otimes\P'$.
As $n\to\infty$, the maps $\Psi_n$ converge to $\Psi$ almost surely, since the clusters that meet $F$ are finite, and the claim follows.
Now, by Lemma~\ref{IV-low:lem: swaps}, $\Psi$ exchanges the records of the two samples at the vertices of $F$, so, for every function $f$ of these records, $\E[f(\sigma)]=\E[f(\tilde\sigma)]=\E[f(\sigma')]$, where $(\tilde\sigma,\tilde\sigma')=\Psi(\sigma,\sigma')$.
Since such functions determine the measures, $\P=\P'$.
Thus, there is at most one periodic Gibbs measure under which all layers have the label $(1,0)$ almost surely, and, by symmetry, the same holds for every phase label.

Next, we show existence.
By compactness, the measures $\P^\per_{\Lambda_n;\beta}$ have a subsequential limit, which is a Gibbs measure (see, for instance,~\cite[Chapter~6]{friedli2017statistical}) and is invariant under all translations and all coordinate permutations, since each of the measures $\P^\per_{\Lambda_n;\beta}$ is.
These symmetries permute the twelve events $L_{\pi'}$ transitively, so each of them has probability $1/12$ under the limit.
We let $\P_{\pi'}$ be the limit conditioned on $L_{\pi'}$.
It is a Gibbs measure, because $L_{\pi'}$ is a tail event~\cite[Chapter~7]{georgii2011gibbs}, and it is invariant under the translations that preserve $L_{\pi'}$, which include $\Gamma_j$; in particular, it is periodic, and all layers have the label $(j,p)$ almost surely.

We now prove the properties of Theorem~\ref{IV-low:thm:main}, for $\pi'=\pi$ and hence, by symmetry, for all phase labels.
For~\ref{IV-low:itm:main - decay of correlations}, let $f$ and $g$ be as in the theorem, with $A$ finite, and let $F$ and $G$ be the sets of vertices of the tetramers in $A$ and $B$.
Then, $f$ and $g$ are functions of the records at the vertices of $F$ and $G$, respectively.
We apply Proposition~\ref{IV-low:prop: decay of swappable clusters} with $\P=\P'=\P_\pi$, and we let $\Psi$ be the swap on the clusters that meet $F$, which preserves $\P_\pi\otimes\P_\pi$ and the event $N$ that no cluster meets both $F$ and $G$.
On $N$, the swap exchanges $f(\sigma)$ and $f(\sigma')$ and leaves $g(\sigma)$ and $g(\sigma')$ unchanged, so the expectation of $\brackets{f(\sigma)-f(\sigma')}\brackets{g(\sigma)-g(\sigma')}\indicator{N}$ equals its own negative and vanishes.
Since the same expression without the indicator has expectation $2\Cov_{\P_\pi}(f,g)$ and is bounded by four in absolute value,
\begin{equation}
    \abs{\Cov_{\P_\pi}(f,g)}\le2(\P_\pi\otimes\P_\pi)(N^c),
\end{equation}
and~\eqref{IV-low:eq:connect} yields~\eqref{IV-low:eqn: main - covariance}, since each tetramer has four vertices at distance at most one from its center.
For infinite $A$, we approximate $f$ in $L^1(\P_\pi)$ by its conditional expectations given the restrictions of $\sigma$ to finite subsets of $A$.

For~\ref{IV-low:itm:main - invariance and extremality}, let $E$ be a tail event.
For every local function $f$, applying~\eqref{IV-low:eqn: main - covariance} to $f$ and to the indicator of $E$, which depends only on the configuration outside arbitrarily large boxes, shows that $\Cov_{\P_\pi}(f,\indicator{E})=0$.
The event $E$ is therefore independent of itself, so $\P_\pi(E)\in\set{0,1}$, and $\P_\pi$ is extremal~\cite[Theorem~7.7]{georgii2011gibbs}; its invariance under $\Gamma_j$ was shown above.
For~\ref{IV-low:itm:main - transformation}, a translation $\eta_z$ followed by a coordinate permutation $\varphi$ maps $\P_{o,j,p}$ to a periodic Gibbs measure under which all layers of orientation $\varphi(o)$ have the label $(\theta(j),p+z_j)$ almost surely, so the uniqueness shown above identifies it with $\P_{\varphi(o),\theta(j),p+z_j}$.
In particular, $\eta_z\P_\pi=\P_\pi$ if $z\in\Gamma_j$, while, if $z_j$ is odd, then $\eta_z\P_\pi$ is concentrated on an event disjoint from $L_\pi$, so $\eta_z\P_\pi\ne\P_\pi$.
For~\ref{IV-low:itm:main - classification of periodic Gibbs measures}, let $\P''$ be a periodic Gibbs measure.
For each $\pi'$ with $\P''(L_{\pi'})>0$, the measure $\P''(\,\cdot\mid L_{\pi'})$ is a Gibbs measure, since $L_{\pi'}$ is a tail event, and it is invariant under the translations by the intersection of the period lattice of $\P''$ with $2\Z^3$, which preserve $L_{\pi'}$; by uniqueness, it equals $\P_{\pi'}$.
Hence, $\P''=\sum_{\pi'}\P''(L_{\pi'})\P_{\pi'}$.

For~\ref{IV-low:itm:main - tetramer probabilities}, let $t$ be a tetramer of type $\pi$ and $v$ one of its vertices.
The tetramers of type $\pi$ that contain $v$ are $t$ and its translate by $\vec{e}_2$ or by $-\vec{e}_2$, which intersect; since $\P_\pi$ is invariant under these translations, both have the probability $\P_\pi(\sigma(t)=1)$, and their probabilities add up to the probability that $v$ is covered by a tetramer of type $\pi$.
By Proposition~\ref{IV-low:prop: pointwise estimates}\ref{IV-low:itm: pointwise - coverage}, the latter lies in $[1-\chi_1,1]$, so $\P_\pi(\sigma(t)=1)\in[\frac12-\frac12\chi_1,\frac12]$.
If $t$ is not of type $\pi$, then its vertices are not covered by tetramers of type $\pi$ when $t\in\sigma$, so $\P_\pi(\sigma(t)=1)\le\chi_1$.
Since $\alpha=\mu/2+5a>3a$, we have $\chi_1\le Ce^{-\beta a/2}$, which proves~\ref{IV-low:itm:main - tetramer probabilities}.

Finally, we verify the uniqueness in the formulation of Theorem~\ref{IV-low:thm:main}.
Let $\P''$ be a Gibbs measure that satisfies~\ref{IV-low:itm:main - invariance and extremality} and~\ref{IV-low:itm:main - tetramer probabilities} for $\pi$.
It is periodic, so, by~\ref{IV-low:itm:main - classification of periodic Gibbs measures}, it is a convex combination of the twelve measures $\P_{\pi'}$, and, since it is extremal, it equals one of them.
For every $\pi'\ne\pi$, there is a tetramer of type $\pi$ that is not of type $\pi'$, and, once $\beta_0$ is so large that $Ce^{-\beta a/2}<1/4$, the two ranges in~\ref{IV-low:itm:main - tetramer probabilities} are disjoint, so this tetramer distinguishes $\P_\pi$ from $\P_{\pi'}$.
We conclude that $\P''=\P_\pi$, and, in particular, that the twelve measures are distinct.
This completes the proof of Theorem~\ref{IV-low:thm:main}.
\qed

\begin{partappendices}

\section{Parameters and terms}
\label{IV-low:appx: parameters}

For the reader's convenience, Tables~\ref{IV-low:tab: parameters} and~\ref{IV-low:tab: terms} collect the parameters and the terms used in this part, together with the places where they are defined.
Constants such as $C$ and $c$, whose values may change from line to line, are not listed.

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}l p{0.52\textwidth} l@{}}
        \toprule
        Symbol & Meaning & Defined in \\
        \midrule
        $\mu$, $a$, $\beta$ & chemical potential, strength of the attraction ($-4a<\mu<10a$), inverse temperature & Section~\ref{IV-low:sec: model and main result} \\
        $(\mu+4a)/4$, $a/2$ & energies of a vacancy and of a broken link & Section~\ref{IV-low:sec: hamiltonian} \\
        $\alpha=\mu/2+5a$ & energy of an empty rung in an otherwise fully packed layer & \eqref{IV-low:eqn: empty rung energy} \\
        $q=e^{-\beta\alpha}$ & activity of an empty rung; inverse correlation length of a strip & \eqref{IV-low:eqn: empty rung energy} \\
        $10a$ & energy of a transverse tetramer occupying a rung in two adjacent layers & Section~\ref{IV-low:sec: energy scales} \\
        $W$ & $\min\set{16a,\mu/2+12a}$, the minimal energy of an incompatible transverse tetramer & Section~\ref{IV-low:sec: overview - orientation and strips} \\
        $\rho$ & largest eigenvalue of the transfer matrix of a strip & Lemma~\ref{IV-low:lem: one-dimensional systems} \\
        $\eps_d$, $C_d$ & constants of the Peierls argument in dimension $d\in\set{2,3}$ & Lemma~\ref{IV-low:lem: Peierls argument} \\
        $d$ & bad cubes are $e^{-d\beta}$-rare & Proposition~\ref{IV-low:prop: three orientations} \\
        $\mathfrak{M}_\beta$ & measures with the chessboard bounds of Section~\ref{IV-low:sec: orientation} & Section~\ref{IV-low:sec: probability of local defects} \\
        $k\times l$, $R_z$, $R^\lambda_z$ & size of the cells of a grid, a cell, and its enlargement & Section~\ref{IV-low:sec: probability of local defects} \\
        $c_0$, $c_1$ & constants of the planar estimate & Lemma~\ref{IV-low:lem: planar estimate} \\
        $\lambda$, $R^{(\lambda')}_z$ & number of cells in the concentric rectangles around a cell & Section~\ref{IV-low:sec: sticks} \\
        $\ell$ & length of the long sides of cells, of order $q^{-1}$ & \eqref{IV-low:eqn: length scale} \\
        $w$, $w_\beta$ & fixed large width and width $4\ceil{1+\beta a}$ of narrow cells & Section~\ref{IV-low:sec: sticks} \\
        $p_W$ & rarity of the cells that are not good & \eqref{IV-low:eq:pw} \\
        $\chi_1$, $\chi_2$, $\chi_3$ & bounds at prescribed sites & Proposition~\ref{IV-low:prop: pointwise estimates} \\
        $L$, $\eta$ & length of the windows of the insertions, of order $e^{\beta(\alpha-\eta)}$ & Section~\ref{IV-low:sec: proof of synchronization} \\
        $A$, $m_w$ & the cells of Section~\ref{IV-low:sec: uniqueness} have size $A\times m_w\ell$ & Section~\ref{IV-low:sec: sealed cells} \\
        \bottomrule
    \end{tabular}
    \caption{Parameters, with the places where they are defined.}
    \label{IV-low:tab: parameters}
\end{table}

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}l p{0.56\textwidth} l@{}}
        \toprule
        Term & Meaning & Defined in \\
        \midrule
        Tetramer, vacancy & plaquette of $\Z^3$; vertex not covered by any tetramer & Section~\ref{IV-low:sec: model and main result} \\
        $o$-oriented, coplanar & parallel to the $o$-plane; lying in a common plane & Section~\ref{IV-low:sec: model and main result} \\
        $x_j$-parity & parity of the smaller $x_j$-coordinate of the vertices of a tetramer & Section~\ref{IV-low:sec: model and main result} \\
        Phase label, type & a triple $\pi=(o,j,p)$; tetramers that are $o$-oriented with $x_j$-parity $p$ & Section~\ref{IV-low:sec: model and main result} \\
        Broken link & edge leaving a tetramer within its plane that does not lead to a coplanar tetramer & Section~\ref{IV-low:sec: hamiltonian} \\
        Layer & set of vertices with a given coordinate normal to an orientation & Section~\ref{IV-low:sec: basic definitions} \\
        Ground state & configuration with neither vacancies nor broken links & Section~\ref{IV-low:sec: ground states} \\
        Strip, rung & width-two strip of a layer associated with a label; its cross-sections & Section~\ref{IV-low:sec: ground states} \\
        Chessboard seminorm & the quantity~\eqref{IV-low:eqn: infinite-volume chessboard seminorm} & Section~\ref{IV-low:sec: chessboard} \\
        $\eps$-rare & random set containing any given $k$ sites with probability at most $\eps^k$ & Section~\ref{IV-low:sec: rare sets} \\
        Good cube, orientation & eight vertices covered by parallel tetramers; orientation $O(\sigma)$ & Section~\ref{IV-low:sec: three orientations} \\
        Transverse & not $x_1x_2$-oriented & Section~\ref{IV-low:sec: three orientations} \\
        Local defect & one of five prescribed configurations of vacancies and transverse tetramers & Section~\ref{IV-low:sec: energy of local defects} \\
        Cell & rectangle of a grid within a layer & Section~\ref{IV-low:sec: probability of local defects} \\
        Stick & maximal segment separating plates of different parities & Section~\ref{IV-low:sec: sticks} \\
        Properly divided & crossed, together with a concentric rectangle, by a stick & Section~\ref{IV-low:sec: sticks} \\
        Good cell & cell whose surroundings meet no transverse tetramer and are properly divided & Section~\ref{IV-low:sec: sticks} \\
        Footprint, compatible & vertices of a transverse tetramer in a layer; footprint is a rung & Section~\ref{IV-low:sec: pointwise} \\
        Mismatched interface & interface between adjacent layers with different labels & Section~\ref{IV-low:sec: synchronization} \\
        Window, insertion & $L$ consecutive rungs in two layers; replacement of Lemma~\ref{IV-low:lem: insertions} & Section~\ref{IV-low:sec: insertions} \\
        Record & tetramer covering a vertex and the position of the vertex in it & Section~\ref{IV-low:sec: swappable clusters} \\
        Swappable cluster & component of the graph $\mathcal{K}(\sigma,\sigma')$ & Section~\ref{IV-low:sec: swappable clusters} \\
        Fully packed & rungs all covered by tetramers of type $\pi$ & Section~\ref{IV-low:sec: empty rungs} \\
        Band, double row, sealed & regions around a cell; conditions that trap clusters & Section~\ref{IV-low:sec: sealed cells} \\
        \bottomrule
    \end{tabular}
    \caption{Terms, with the places where they are defined.}
    \label{IV-low:tab: terms}
\end{table}

\end{partappendices}

\clearpage
\part{Model~IV for \texorpdfstring{$\mu\ge10a$}{mu >= 10a}}
\label{part:IV-high}

\begin{abstract}
    We study Model~IV of Heilmann and Lieb (1979), a lattice model for liquid crystals in which tetramers (plaquettes) on the cubic lattice, at chemical potential $\mu$, interact through a hard-core repulsion and an attraction of strength $a>0$ per lattice edge joining two coplanar tetramers.
    For every fixed $\mu\ge10a$, we prove that, at sufficiently low temperature, the model has exactly twelve extremal periodic Gibbs measures, and that every periodic Gibbs measure is a convex combination of them.
    In each of these phases, the tetramers share a common orientation, and in every layer they occupy pairs of lattice planes with a common direction and parity, while remaining free to slide along the other in-plane direction.
    Translational symmetry is thus broken in exactly one direction, as in a discotic smectic liquid crystal.
    Correlations across a separating slab decay exponentially at every fixed low temperature; however, for $\mu>10a$, the correlation length perpendicular to the layers diverges as the temperature tends to zero.
    The proof rests on an estimate of the logarithm of the partition function on finite tori with an absolute error tending to zero.
    To obtain it, we represent the model as an array of quantum XX rings in a transverse field $\lambda=e^{-\beta(\mu-10a)/2}$, remove the common energy of the number-preserving corrections by unitary conjugations of finite order, and show that each sufficiently long ring has a spectral gap of order at least $\lambda^{4/7}$ by coupling two critical Ising models through the field.
    Reflection positivity then propagates the estimate to all scales and identifies the Gibbs measures.
\end{abstract}

\section{Introduction}
\label{IV-high:sec:intro}

This part concerns Model~IV of Heilmann and Lieb~\cite{heilmann1979lattice}, whose particles are tetramers on the cubic lattice that attract each other through the lattice edges joining coplanar tetramers.
For this model, the expected low-temperature picture is that of a \textbf{discotic smectic} liquid crystal: the disk-like tetramers share a common orientation, and they are positionally ordered in exactly one direction.
This picture is established in Part~\ref{part:IV-low} when the chemical potential $\mu$ is smaller than ten times the strength $a$ of the attraction.
In this part, we establish it throughout the complementary regime $\mu\ge10a$.
Together, the two results cover the whole regime $\mu+4a>0$, in which vacancies carry a positive energy cost.
As we explain in Section~\ref{IV-high:sec:road}, the regime $\mu\ge10a$ requires a different method: the vacancies then become much rarer than the excitations responsible for the ordering, and the volume over which the ordering mechanism has to be followed grows rapidly as the temperature decreases.

\subsection{Model and main results}
\label{IV-high:sec:model}

We now define the model, fix the notation used throughout this part, and state our main results.

Let $\F$ be the set of plaquettes of the cubic lattice $\Z^3$, each identified with its geometric center in $\R^3$.
We refer to the elements of $\F$ as \textbf{tetramers}, since each of them covers four vertices of $\Z^3$.
A \textbf{configuration} is a function $\sigma:\F\to\set{0,1}$ such that $\sigma(t)\sigma(t')=0$ whenever $t,t'\in\F$ are distinct and intersecting; as usual, we identify $\sigma$ with the set $\sigma^{-1}(\set{1})$ of pairwise disjoint tetramers, and we write $\Omega$ for the set of all configurations.
Thus, each vertex of $\Z^3$ is covered by at most one tetramer of a configuration, and we refer to the uncovered vertices as \textbf{vacancies}.

Denote by $\vec e_1,\vec e_2,\vec e_3$ the standard basis vectors of $\R^3$.
A tetramer parallel to the plane spanned by $\vec e_j$ and $\vec e_k$ is called \textbf{$x_jx_k$-oriented}, and, writing $i$ for the remaining index, we call $\vec e_i$ its \textbf{normal}.
It is often helpful to enlarge each tetramer $t$ to the closed set $t+[-1/2,1/2]^3$, which turns it into a $2\times2\times1$ \textit{plate} whose square faces are perpendicular to its normal; in this picture, a configuration is simply a packing of plates with disjoint interiors.
Two distinct tetramers are \textbf{coplanar} if they lie in a common plane, and an edge of $\Z^3$ whose endpoints are covered by two distinct coplanar tetramers of $\sigma$ is called a \textbf{contact} of $\sigma$.
We write $\cC(\sigma)$ for the set of contacts of $\sigma$.
In the picture of plates, two coplanar plates touching along a segment of length one or two have one or two contacts, respectively, whereas plates stacked face to face have none.

Let $\beta>0$ be the inverse temperature, $\mu\in\R$ be the chemical potential, and $a>0$ be the strength of the attraction.
The formal Hamiltonian of Model~IV of Heilmann and Lieb~\cite{heilmann1979lattice} is
\begin{equation}
    \label{IV-high:eq:hamiltonian}
    H(\sigma)=-\mu\abs{\sigma}-a\abs{\cC(\sigma)},
\end{equation}
where $\abs{\cdot}$ denotes cardinality.
As usual, the formal Hamiltonian gives rise to finite-volume Gibbs measures and, through the Dobrushin--Lanford--Ruelle formalism, to infinite-volume Gibbs measures, which we simply call \textbf{Gibbs measures}; see Section~\ref{IV-high:sec:geometry}.
A Gibbs measure is \textbf{periodic} if it is invariant under translations by a full-rank sublattice of $\Z^3$, and it is \textbf{extremal} if it is an extreme point of the convex set of all Gibbs measures.

The low-temperature behavior of the model is best understood after shifting the Hamiltonian by a multiple of the volume.
For a vertex $u$ of $\Z^3$ and $i\in\set{1,2,3}$, let $D_i(u)\in\set{0,1}$ indicate that $u$ is covered by a tetramer with normal $\vec e_i$, and put
\begin{equation}
    \label{IV-high:eq:vacancy-cost}
    \nu\coloneqq a+\frac{\mu}{4}.
\end{equation}
Counting, for each tetramer, the edges that leave it within its own plane yields the formal identity
\begin{equation}
    \label{IV-high:eq:shifted-intro}
    \nu\abs{\Z^3}+H(\sigma)
    =\nu\sum_{u\in\Z^3}\parentheses[\Big]{1-\sum_{i=1}^3D_i(u)}
    +\frac a2\sum_{k=1}^3\,\sum_{\set{u,v}\parallel\vec e_k}\,\sum_{i\ne k}\abs{D_i(u)-D_i(v)},
\end{equation}
where $\set{u,v}$ runs over the edges of $\Z^3$ parallel to $\vec e_k$; its rigorous finite-volume version is~\eqref{IV-high:energy}.
The first sum on the right-hand side counts the vacancies, each of which costs $\nu$.
In the second sum, a term equals one precisely when an edge lying in a plane with normal $\vec e_i$ has exactly one endpoint covered by a tetramer with normal $\vec e_i$, so that a potential contact is missing; each such term costs $a/2$.
Consequently, when $\mu+4a>0$, the configurations with zero shifted energy, which we call \textbf{ground states}, are exactly the configurations without vacancies in which all tetramers have a common normal.

The ground states form a highly degenerate family, as follows.
In a ground state with normal $\vec e_i$, every plane $\set{x\in\R^3: x_i=h}$ with $h\in\Z$, which we call a \textbf{layer}, is tiled by the tetramers it contains.
Such a tiling of a plane by $2\times2$ squares has a rigid structure in one direction only: for one of the two in-plane directions $\vec e_j$ and one parity $p\in\Z/2\Z$, the $j$-coordinates of the vertices of every tetramer in the layer form a pair $\set{2n+p,2n+p+1}$ with $n\in\Z$.
We call these pairs of coordinates the \textbf{selected pairs} of the layer, and we call $(j,p)$ its \textbf{pairing}.
Each selected pair defines a \textbf{column} of width two in the layer, and the tetramers in each column tile it with one of two offsets along the remaining direction $\vec e_k$, independently of the other columns; see Figure~\ref{IV-high:fig:ground}(a).
Since neither the offsets of different columns nor the pairings of different layers affect the energy, the ground states form an uncountable family, and, a priori, it is not clear which of them, if any, survive at positive temperature.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.42]
        \begin{scope}
            \begin{scope}
                \clip (-0.6,-0.55) rectangle (9.6,7.55);
                \foreach \n/\o in {0/0,1/1,2/1,3/0,4/1} {
                    \foreach \m in {-1,...,4} {
                        \pgfmathsetmacro{\y}{2*\m+\o}
                        \filldraw[fill=blue!12,draw=blue!60!black,rounded corners=2pt]
                            (2*\n-0.36,\y-0.36) rectangle (2*\n+1.36,\y+1.36);
                    }
                }
                \foreach \x in {0,...,9} \foreach \y in {0,...,7} \fill (\x,\y) circle (2.2pt);
            \end{scope}
            \draw[->] (-0.6,-1.4) -- (1.4,-1.4) node[right] {\small$\vec e_1$};
            \draw[->] (-1.4,-0.6) -- (-1.4,1.4) node[above] {\small$\vec e_2$};
            \node at (4.5,-2.6) {(a)};
        \end{scope}
        \begin{scope}[xshift=14cm]
            \foreach \n in {0,...,4} \foreach \h in {0,...,4} {
                \ifnum\n=2 \ifnum\h>0 \ifnum\h<3 \else
                    \filldraw[fill=blue!12,draw=blue!60!black,rounded corners=2pt]
                        (2*\n-0.36,\h-0.22) rectangle (2*\n+1.36,\h+0.22);
                \fi \else
                    \filldraw[fill=blue!12,draw=blue!60!black,rounded corners=2pt]
                        (2*\n-0.36,\h-0.22) rectangle (2*\n+1.36,\h+0.22);
                \fi \else
                    \filldraw[fill=blue!12,draw=blue!60!black,rounded corners=2pt]
                        (2*\n-0.36,\h-0.22) rectangle (2*\n+1.36,\h+0.22);
                \fi
            }
            \filldraw[fill=orange!35,draw=orange!70!black,rounded corners=2pt]
                (3.64,0.64) rectangle (5.36,2.36);
            \foreach \x in {0,...,9} \foreach \h in {0,...,4} \fill (\x,\h) circle (2.2pt);
            \draw[->] (-0.6,-1.4) -- (1.4,-1.4) node[right] {\small$\vec e_1$};
            \draw[->] (-1.4,-0.6) -- (-1.4,1.4) node[above] {\small$\vec e_3$};
            \node at (4.5,-2.6) {(b)};
        \end{scope}
    \end{tikzpicture}
    \caption{Ground states with normal $\vec e_3$ and pairing $(1,0)$, and the cheapest transverse excitation.
    (a)~A layer viewed along $\vec e_3$, with vertices drawn as dots: the tetramers occupy the selected pairs $\set{2n,2n+1}$ along $\vec e_1$, and the column of each selected pair is tiled with one of two offsets along $\vec e_2$, independently of the other columns.
    (b)~Five layers viewed along $\vec e_2$: an $x_3x_1$-oriented tetramer (shaded) occupies the same selected pair in two adjacent layers, so it is compatible with both layers only if they have the same pairing.}
    \label{IV-high:fig:ground}
\end{figure}

Our main result shows that, when $\mu\ge10a$, thermal fluctuations select a common pairing for all layers, while the offsets of the columns remain disordered.
To state it precisely, we call a triple $s=(i,j,p)$, with distinct $i,j\in\set{1,2,3}$ and $p\in\Z/2\Z$, a \textbf{label}; there are twelve labels.
A tetramer is \textbf{preferred} for the label $s$ if its normal is $\vec e_i$ and the $j$-coordinates of its vertices form a pair $\set{2n+p,2n+p+1}$ with $n\in\Z$.
Writing $k$ for the index with $\set{i,j,k}=\set{1,2,3}$, we note that every vertex of $\Z^3$ is covered by exactly two tetramers preferred for $s$, which differ by a unit translation along $\vec e_k$.

We also need to read the normal and the pairings off a configuration $\sigma$ that is not a ground state.
A unit cube with vertices in $\Z^3$ is \textbf{good} for $\sigma$ if its eight vertices are covered by tetramers of $\sigma$ with a common normal; two good cubes sharing a face then have the same normal.
If the good cubes have a unique infinite component, where two cubes are adjacent when they share a face, we call the common normal of the cubes in this component the \textbf{normal} of $\sigma$.
Next, consider a layer with normal $\vec e_i$ and, for each of the four pairs $(j,p)$ with $j\ne i$, the fraction of vertices of the layer that are covered by tetramers preferred for $(i,j,p)$, defined as a limit along increasing squares in the layer.
If these four limits exist and one of them is strictly larger than the other three, the corresponding $(j,p)$ is the \textbf{pairing} of the layer in $\sigma$.
Finally, a Gibbs measure has \textbf{label} $s=(i,j,p)$ if, almost surely, the normal of $\sigma$ is $\vec e_i$ and every layer with normal $\vec e_i$ has pairing $(j,p)$.

The symmetries of the model act on the labels, as follows.
For $z\in\Z^3$, let $\eta_z:\R^3\to\R^3$ be the translation $x\mapsto x+z$, and, for a permutation $\pi$ of $\set{1,2,3}$, let $\varphi_\pi:\R^3\to\R^3$ be the linear map with $\varphi_\pi(\vec e_i)=\vec e_{\pi(i)}$ for all $i$; both maps act on configurations and, by push-forward, on measures.
For $j\in\set{1,2,3}$, we also write $\Gamma_j\coloneqq\set{z\in\Z^3:z_j\in2\Z}$ for the group of translations that preserve the pairs $\set{2n+p,2n+p+1}$ along $\vec e_j$.

\begin{theorem}[Discotic smectic order]
    \label{IV-high:th:high}
    Fix $a>0$ and $\mu\ge10a$.
    There exist constants $\beta_0,C,c>0$ such that, for all $\beta\ge\beta_0$, there is exactly one periodic Gibbs measure $\P_s$ with label $s$ for each of the twelve labels $s=(i,j,p)$.
    These measures have the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:high-extremal} $\P_s$ is extremal, and the group of translations leaving $\P_s$ invariant is exactly $\Gamma_j$.
        \item \label{IV-high:itm:high-occupation} For every tetramer $t\in\F$,
        \begin{equation}
            \P_s(\sigma(t)=1)\in
            \begin{cases}
                [\,1/2-Ce^{-\beta a/2},\,1/2\,] & \text{if $t$ is preferred for $s$},\\
                [\,0,\,Ce^{-\beta a/2}\,] & \text{otherwise}.
            \end{cases}
        \end{equation}
        \item \label{IV-high:itm:high-decay} There is a length $M\le e^{C\beta}$ with the following property.
        Let $f,g:\Omega\to\R$ be bounded measurable functions, and suppose that, for some $k\in\set{1,2,3}$, $h\in\R$ and $r>0$, the function $f$ depends only on the tetramers with centers in $\set{x\in\R^3:x_k\le h}$ and $g$ only on those with centers in $\set{x\in\R^3:x_k\ge h+r}$.
        Then,
        \begin{equation}
            \label{IV-high:eq:slab}
            \abs{\Cov_{\P_s}(f,g)}\le Ce^{-cr/M}\sqrt{\operatorname{Var}_{\P_s}(f)\operatorname{Var}_{\P_s}(g)}.
        \end{equation}
        Moreover, if $A,B\subseteq\F$ are finite sets of tetramers whose centers are at sup-distance at least $r$ from each other, $f$ depends only on the tetramers in $A$, and $g$ only on those in $B$, then
        \begin{equation}
            \label{IV-high:eq:slab-interlaced}
            \abs{\Cov_{\P_s}(f,g)}\le C^{\abs{A}+\abs{B}}e^{-cr/M}\norm{f}_\infty\norm{g}_\infty.
        \end{equation}
        \item \label{IV-high:itm:high-symmetry} The twelve measures $\P_s$ are distinct, and, for every permutation $\pi$ of $\set{1,2,3}$ and every $z\in\Z^3$,
        \begin{equation}
            \varphi_\pi\eta_z\P_{i,j,p}=\P_{\pi(i),\pi(j),\,p+z_j}.
        \end{equation}
        \item \label{IV-high:itm:high-classification} Every periodic Gibbs measure is a convex combination of the twelve measures $\P_s$.
    \end{enumerate}
\end{theorem}

Theorem~\ref{IV-high:th:high} shows that the model has exactly twelve periodic phases at low temperature, one for each label.
In the phase $\P_{i,j,p}$, the tetramers are predominantly of normal $\vec e_i$, and in every layer they occupy the selected pairs of parity $p$ along $\vec e_j$.
By item~\ref{IV-high:itm:high-occupation}, however, each of the two preferred tetramers covering a vertex is present with probability close to $1/2$, so that the offsets of the columns remain disordered along $\vec e_k$.
Translational symmetry is therefore broken along $\vec e_j$ only, which is the discotic smectic order announced above.
We stress that, as in the ground states, the attraction never acts between different layers, so the common pairing of all layers is a genuinely entropic effect; we describe the mechanism behind it in Section~\ref{IV-high:sec:road}.

The decay estimate~\eqref{IV-high:eq:slab} is uniform in the extent of the supports of $f$ and $g$ in the directions parallel to the slab, whereas the prefactor in~\eqref{IV-high:eq:slab-interlaced}, which applies to interlaced supports, depends on their total size.
A different kind of estimate, uniform over all bounded observations of the exterior of a growing cube, is given in Proposition~\ref{IV-high:prop:info}.
For $\mu<10a$, a more detailed anisotropic decay estimate for arbitrary supports is obtained in Part~\ref{part:IV-low}.

Although the correlations in each phase decay exponentially at every fixed low temperature, the correlation length perpendicular to the layers is not bounded uniformly in $\beta$ when $\mu>10a$.
To state this precisely, fix the label $s=(3,1,0)$ and, for $h\in\Z$, let $I_h$ be the indicator that $\sigma$ contains the tetramer with vertex set $\set{0,1}\times\set{0,1}\times\set{h}$, which is preferred for $s$.

\begin{theorem}
    \label{IV-high:th:xx}
    Fix $a>0$ and $\mu>10a$, let $s=(3,1,0)$, and put $\delta_\mu\coloneqq\min\set{(\mu-10a)/2,6a}$.
    For every $d\in\Z\setminus\set{0}$,
    \begin{equation}
        \label{IV-high:eq:xx}
        \lim_{\beta\to\infty}\Cov_{\P_s}(I_0,I_d)=-(-1)^d\parentheses[\bigg]{\frac{\sin(\pi d/2)}{\pi d}}^2.
    \end{equation}
    More precisely, for every $0<\gamma<\delta_\mu$, there exists $C_\gamma>0$ such that, for all sufficiently large $\beta$, the covariance $\Cov_{\P_s}(I_0,I_d)$ differs from the right-hand side of~\eqref{IV-high:eq:xx} by at most $C_\gamma e^{-\gamma\beta/2}$, simultaneously for all $d\ne0$.
    In particular, for every $0<\kappa<\delta_\mu/4$ and all sufficiently large $\beta$,
    \begin{equation}
        \label{IV-high:eq:growing}
        \Cov_{\P_s}(I_0,I_d)\ge\frac{1}{2\pi^2d^2}\qquad\text{for all odd $d$ with }1\le d\le e^{\kappa\beta}.
    \end{equation}
\end{theorem}

Consequently, no bound of the form $\abs{\Cov_{\P_s}(I_0,I_d)}\le Ce^{-c\abs{d}}$ holds with constants $C,c>0$ independent of $\beta$, even though such a bound holds at every fixed large $\beta$ by Theorem~\ref{IV-high:th:high}\ref{IV-high:itm:high-decay}.
The limit in~\eqref{IV-high:eq:xx} is, up to a factor and a sign, the density correlation of a Fermi sea of free fermions on $\Z$ at half filling, which emerges from a quantum XX chain in the proof.
The next corollary quantifies how fast the correlation length perpendicular to the layers diverges.

\begin{corollary}
    \label{IV-high:cor:mass}
    In the setting of Theorem~\ref{IV-high:th:xx}, define the inverse correlation length perpendicular to the layers by
    \begin{equation}
        m_{\perp,\beta}\coloneqq-\limsup_{d\to\infty}\frac1d\log\abs{\Cov_{\P_s}(I_0,I_d)},
    \end{equation}
    with the convention $\log0=-\infty$.
    Then, $m_{\perp,\beta}>0$ for all sufficiently large $\beta$, $m_{\perp,\beta}\to0$ as $\beta\to\infty$, and
    \begin{equation}
        \liminf_{\beta\to\infty}\frac1\beta\log\frac1{m_{\perp,\beta}}\ge\frac{\delta_\mu}{4}.
    \end{equation}
\end{corollary}

\subsection{Proof strategy}
\label{IV-high:sec:road}

We now outline the proof of Theorem~\ref{IV-high:th:high}, starting with the mechanism that selects the twelve phases and then turning to the estimates that make this mechanism rigorous; the proofs of Theorem~\ref{IV-high:th:xx} and Corollary~\ref{IV-high:cor:mass} are outlined at the end.
By the symmetries of the model, we may focus on the label $s=(3,1,0)$, in which the tetramers are $x_1x_2$-oriented and the selected pairs along $\vec e_1$ are $\set{2n,2n+1}$, $n\in\Z$.

\subsubsection{Excitations and their costs}

At low temperature, a typical configuration of the phase with label $s$ differs from the ground states with this label only through sparse excitations, and it is the cheapest of these excitations that decide which phases survive.
Two kinds of excitations stand out.
First, a \textbf{vacant pair}, that is, a selected pair in a layer both of whose vertices are vacancies, costs
\begin{equation}
    \alpha\coloneqq2\nu+3a=\frac{\mu}{2}+5a
\end{equation}
in~\eqref{IV-high:eq:shifted-intro}: each of its two vacancies costs $\nu$, and each of the six edges along its boundary in the layer costs $a/2$.
Second, a \textbf{transverse tetramer}, that is, a tetramer whose normal is not $\vec e_3$, costs at least $10a$, with equality for an $x_3x_1$-oriented tetramer that occupies the same selected pair in two adjacent layers, as in Figure~\ref{IV-high:fig:ground}(b).
Indeed, the two selected pairs that such a tetramer takes away from the $x_1x_2$-oriented tetramers have twelve edges along their boundaries, and the tetramer itself has eight edges leaving it within its own plane, for a total cost of $20\cdot a/2=10a$.
All other excitations cost at least $16a$, and at least $\alpha+7a$ if they contain a vacancy (see Lemma~\ref{IV-high:lem:microenergies}).
These costs lead us to the activities
\begin{equation}
    \label{IV-high:eq:activities-intro}
    t\coloneqq e^{-10a\beta},\qquad q\coloneqq e^{-\alpha\beta},\qquad \lambda\coloneqq\frac{q}{t}=e^{-\beta(\mu-10a)/2}.
\end{equation}
At $\mu=10a$, the two kinds of excitations cost the same and $\lambda=1$; when $\mu>10a$, vacant pairs are much rarer than transverse tetramers, and $\lambda\to0$ as $\beta\to\infty$.

\subsubsection{Selection by transverse tetramers}

The cheapest transverse tetramers are responsible for the common pairing of all layers.
Indeed, the attraction never acts between different layers, so at zero temperature the layers are decoupled.
However, an $x_3x_1$-oriented tetramer of cost $10a$ occupies a selected pair in each of two adjacent layers, so it is compatible with both layers only if they have the same pairing.
Between two layers with different pairings, every transverse tetramer is incompatible with one of them, and the resulting excitations cost at least $16a$ (Proposition~\ref{IV-high:prop:geom}).
Aligned layers therefore admit more of the cheapest excitations, and this entropic advantage favors a common pairing; in other words, the selection of the twelve phases is an instance of order by disorder~\cite{villain1980order}.
To quantify the advantage, we show that two adjacent layers whose columns over a common selected pair are fully packed along a window of length $L_w$, with matching offsets, admit at least $cL_w^2$ ways of inserting two transverse tetramers at a total cost of $20a$ (Lemma~\ref{IV-high:lem:switch}).
As a result, a change of pairing between two adjacent layers costs a factor $\exp(-c\,te^{-\eta\beta})$ per unit area in the partition function, for a suitable fixed $\eta\in(0,a)$ (Lemma~\ref{IV-high:lem:microftrepair}).

This advantage is, however, extremely small.
To detect it, we work with partition functions $Z_G$ in which a local test $G$ forces the configuration to follow the label $s$, and we show that, on suitable tori $\Lambda$,
\begin{equation}
    \label{IV-high:eq:goal-intro}
    \abs{\log Z_G-\psi\abs{\Lambda}}\le Ce^{-c\beta},
\end{equation}
where $\psi$ is the pressure of the unrestricted model (Proposition~\ref{IV-high:prop:initial}).
The crucial feature of~\eqref{IV-high:eq:goal-intro} is that the error is \textit{absolute}, rather than relative to the volume.
Reflection positivity turns such an absolute error into estimates on all larger tori, because the failure of $\log Z_G$ to be additive when a period of the torus is doubled improves quadratically from one doubling to the next (see~\eqref{IV-high:eq:rpdoubling}).
An error that is merely small per unit volume would not survive this procedure.

\subsubsection{Reduction to quantum spin rings}

To prove~\eqref{IV-high:eq:goal-intro}, we exploit the structure of the selected pairs.
Fix a selected pair $\set{2n,2n+1}$ and consider all vertices of $\Z^3$ whose first coordinate lies in it; contracting each pair of vertices that differ by $\vec e_1$ to a point turns this set into a copy of $\Z^2$ with coordinates $(x_2,x_3)$, which we call a \textbf{strip}.
Within a strip, the $x_1x_2$-oriented tetramers on the pair become dimers along $\vec e_2$, the cheapest transverse tetramers become dimers along $\vec e_3$, and the vacant pairs become monomers.
Away from rare exceptional defects, each strip therefore carries a monomer-dimer model on $\Z^2$ in which these three objects have weights $1$, $t$ and $q$, and different strips are independent (Lemma~\ref{IV-high:lem:conditional}).
We read this monomer-dimer model with $x_2$ as imaginary time.
Recording, for each site $x_3$ of a row, whether a dimer along $\vec e_2$ enters it from the previous row, and flipping these bits on every second site in a checkerboard pattern, we obtain a configuration of particles that stays constant in time, except that a dimer along $\vec e_3$ moves a particle to a neighboring site and a monomer creates or annihilates a particle.
Consequently, once time is rescaled by $t$, the transfer matrix of a strip becomes the exponential of the Hamiltonian of a quantum XX ring in a transverse field of strength $\lambda$, with one site for each layer.
The rare exceptional defects couple the rings through three perturbations $V_A$, $V_B$ and $V_C$, where $V_A$ preserves the number of occupied sites on each ring, $V_B$ changes this number by an odd amount on some ring, and $V_C$ changes these numbers by even amounts only; relative to the hopping rate, their sizes per site are at most $e^{-6a\beta}$, $\lambda e^{-7a\beta}$ and $\lambda^2e^{-4a\beta}$, respectively, up to factors polynomial in $\beta$ (Proposition~\ref{IV-high:prop:tr-spin}).

\subsubsection{Absolute errors on finite tori}

Without the field, the XX ring is a system of free fermions whose top eigenvector is a Fermi sea at half filling, and its spectral gap is of order $1/L$; the field $\lambda$ opens a gap of order at least $\lambda^{4/7}$ (Theorem~\ref{IV-high:th:qgap}).
For the partition function of a torus to be dominated by the top eigenvalue of every ring, its rings must therefore have length $L$ and rescaled time length $T$ somewhat larger than $\lambda^{-4/7}$; we take $LT\asymp\lambda^{-8/7-4\omega}$ for a small $\omega>0$, with polynomially many rings in $\beta$.
On such a torus, the perturbation $V_A$, of size $g\coloneqq e^{-6a\beta}$ per site, changes $\log Z$ by as much as $gLT$ per ring if it is bounded through its norm.
Since $LT$ grows like $e^{4\beta(\mu-10a)/7}$, this error is not small once $\mu$ is large compared with $a$.
The same obstacle arises in a more direct exchange argument, which compares the activity $e^{-16a\beta}$ of two neighboring transverse tetramers with the activity $q$ of a vacant pair; their ratio $e^{\beta(\mu-22a)/2}$ exceeds one as soon as $\mu>22a$.

We overcome this obstacle by comparing tori after subtracting the \textit{same} energy density on each of them.
Using finitely many unitary conjugations, in the spirit of the Schrieffer--Wolff transformation~\cite{schrieffer1966relation,bravyi2011schrieffer}, we remove from $V_A$ everything except a scalar energy density $\psi_*$, which is common to all the tori, and a residue that is bounded in the sense of quadratic forms by $g$ times the excitation energy of the rings, up to polynomial factors and small additive terms (Proposition~\ref{IV-high:prop:neutral}).
The perturbations changing the parity of the number of occupied sites on a ring cannot be removed in this way, since they connect different sectors of the ring.
Instead, we show that their expectations are small in every state of small excitation density (Proposition~\ref{IV-high:prop:charged}): a change of parity shifts the allowed momenta of the ring by half a mesh, and the overlaps between the two Fermi seas decay like a power of the excitation density, with any exponent smaller than $1/4$, in the manner of Anderson's orthogonality catastrophe~\cite{anderson1967infrared}.
This exponent, through Young's inequality, is the origin of the low-energy scale $\lambda^{1/(2-\vartheta)}$ with $\vartheta<1/4$, which is close to $\lambda^{4/7}$.
Combining these estimates and writing $A=(\mu-10a)/2$, we bound the residual contribution of each ring by
\begin{equation}
    Ce^{-3a\beta}LT\lambda^{8/7-\omega}\le C'e^{-(3a-5A\omega)\beta},
\end{equation}
which is small once $6A\omega<a$; the price is that the order of the conjugations depends on $A$.
At $\mu=10a$, by contrast, the lengths $L$ and $T$ are polynomial in $\beta$, and a direct norm estimate suffices.
Finally, the matching lower bound in~\eqref{IV-high:eq:goal-intro} comes from a large cubic torus on which the reversible insertions of transverse tetramers have already aligned all layers (Corollary~\ref{IV-high:cor:microrp}).

\subsubsection{Spectral gap of a ring}

The gap of order $\lambda^{4/7}$ comes from a representation of the ring by two critical Ising models, which we call sheets.
Under a duality transformation, the difference between the top eigenvalues of the two parity sectors of the ring becomes the free energy of an interface in a spacetime model consisting of two critical quantum Ising sheets, one for each sublattice of the ring, coupled through the field $\lambda$.
In the random-cluster representation, each sheet becomes a critical planar random-cluster model with cluster weight two, and the field becomes a Poisson process of links of intensity $\lambda$ between corresponding points of the two sheets.
A cluster of diameter $R$ in one sheet has volume of order $R^{15/8}$, and each of its points is connected to distance $R$ in the other sheet with probability of order $R^{-1/8}$.
The two sheets therefore overlap on a set of volume of order $R^{7/4}$ at scale $R$, and links join them there as soon as $\lambda R^{7/4}\gtrsim1$.
A renormalization argument on a grid of mesh $R\asymp\lambda^{-4/7}$ then produces cycles of odd winding, whose abundance yields the gap (Theorem~\ref{IV-high:th:qgap}).

\subsubsection{From tori to Gibbs measures}

Once~\eqref{IV-high:eq:goal-intro} holds on the initial tori, reflection positivity propagates it to tori of all sizes, with an error that decays superexponentially in the number of doublings.
On cubic tori whose side is exponentially large in $\beta$, the label can be recognized by local tests that no longer rely on the microscopic restrictions in $G$, and iterating over dyadic scales allows us to read off a label in every periodic Gibbs measure.
A pressure argument applied to several independent copies of a periodic Gibbs measure then shows that the Gibbs measure with a given label is unique and extremal, and the decay of correlations follows from the spectral gap of the transfer matrix in the Hilbert space given by reflection positivity.

\subsubsection{Correlations along the normal direction}

For Theorem~\ref{IV-high:th:xx}, we first delete the rare tetramers that are incompatible with the label, which changes the pressure of the phase by $o(t)$ (Lemma~\ref{IV-high:lem:near}).
The remaining law is compared, through the variational principle, with a reference monomer-dimer model in each strip, to which we add a small source coupled to the product $(2I_0-1)(2I_h-1)$.
After division by $t$, the pressure of the reference model with the source converges to the top energy density of the XX chain with a corresponding source (Lemma~\ref{IV-high:lem:source}).
The maximizing states of the XX chain are Fermi seas at half filling, whose density correlations produce the limit in~\eqref{IV-high:eq:xx}, and a stability estimate for states with slightly smaller energy (Lemma~\ref{IV-high:lem:deficit}) controls the error.
Corollary~\ref{IV-high:cor:mass} then follows because reflection positivity makes the covariances along the normal direction a positive-definite sequence.

\subsection{Organization of this part}
\label{IV-high:sec:organization}

Section~\ref{IV-high:sec:geometry} recalls the Gibbs formalism and derives the chessboard estimate from reflection positivity, and Section~\ref{IV-high:sec:defects} collects the properties of local defects used throughout this part: energy bounds, a planar estimate on sticks within the layers, and the reversible insertion of transverse tetramers between two layers.
Section~\ref{IV-high:sec:microgas} represents the model with a fixed label as a gas of rare polymers in a background of independent monomer-dimer strips and introduces the local test $G$.
Section~\ref{IV-high:sec:microfinite} shows that the layers of a large cubic torus align, which yields the lower bound in~\eqref{IV-high:eq:goal-intro}.
Sections~\ref{IV-high:sec:tr-selected}--\ref{IV-high:sec:compare} carry out the quantum analysis: Section~\ref{IV-high:sec:tr-selected} converts the polymer gas into an array of quantum spin rings, Section~\ref{IV-high:sec:spin} bounds the operators that change the parity of a ring, Section~\ref{IV-high:sec:neutral} removes the number-preserving perturbation by finite-order conjugations, Section~\ref{IV-high:sec:qgap} proves the spectral gap of a single ring, and Section~\ref{IV-high:sec:compare} compares rings of different lengths.
Section~\ref{IV-high:sec:first} combines these results into the estimate~\eqref{IV-high:eq:goal-intro} on the initial tori.
Sections~\ref{IV-high:sec:rpbridge}--\ref{IV-high:sec:removing} pass from tori to Gibbs measures and complete the proof of Theorem~\ref{IV-high:th:high}, and Section~\ref{IV-high:sec:fermi} proves Theorem~\ref{IV-high:th:xx} and Corollary~\ref{IV-high:cor:mass}.
The appendices contain the counting argument behind the planar estimate (Appendix~\ref{IV-high:sec:count}), the stability estimate for the Fermi sea (Appendix~\ref{IV-high:sec:quant}), the bound on observations of the exterior of a cube (Appendix~\ref{IV-high:sec:information}), and an alternative derivation of the critical estimates used in Section~\ref{IV-high:sec:qgap} (Appendix~\ref{IV-high:sec:q-alternative}).
Appendix~\ref{IV-high:sec:notation} lists the main parameters and notation.

Readers interested mainly in the passage from partition functions to Gibbs measures may start with Proposition~\ref{IV-high:prop:initial} and Sections~\ref{IV-high:sec:microfinite} and~\ref{IV-high:sec:rpbridge}--\ref{IV-high:sec:removing}, whereas the quantum analysis in Sections~\ref{IV-high:sec:tr-selected}--\ref{IV-high:sec:first} can be read on its own.
At $\mu=10a$, the field $\lambda$ equals one, and Sections~\ref{IV-high:sec:spin} and~\ref{IV-high:sec:neutral} are not needed.
Section~\ref{IV-high:sec:fermi} concerns the limit $\beta\to\infty$ for $\mu>10a$ and is not used in the proof of Theorem~\ref{IV-high:th:high}.

\section{Preliminaries}
\label{IV-high:sec:geometry}

This section collects the notation and the general tools used throughout this part.
We first write the shifted energy on finite tori and recall the definitions of Gibbs measures and of the pressure.
We then turn to reflection positivity, whose main consequence for us is the chessboard estimate (Lemma~\ref{IV-high:lem:chess}): it bounds the probability of a collection of local events by the product of their chessboard seminorms, both on tori and under every periodic Gibbs measure.
Since every term of the shifted energy is local, the chessboard estimate shows, in turn, that a prescribed collection of positive energy terms is unlikely in proportion to nearly its full energy (Lemma~\ref{IV-high:lem:gridenergy}); this is the form in which reflection positivity enters the next three sections.
Throughout this part, we fix $a>0$ and $\mu\ge10a$, and constants such as $C,c>0$ may depend on $a$ and $\mu$ without further mention.

\subsection{Tori and Gibbs measures}
\label{IV-high:sec:tori}

We work with two kinds of finite volumes: tori, on which reflection positivity is available, and bounded regions with a prescribed exterior, which define the Gibbs measures.
For $v\in(1/2+\Z)^3$ and positive integers $L_1,L_2,L_3$, we call
\begin{equation}
    \rect{L_1\times L_2\times L_3}{v}\coloneqq[v_1,v_1+L_1]\times[v_2,v_2+L_2]\times[v_3,v_3+L_3]\subseteq\R^3
\end{equation}
a \textbf{box}, and we write $\mathrm{R}_{L_1\times L_2\times L_3}\coloneqq\rect{L_1\times L_2\times L_3}{(-1/2,-1/2,-1/2)}$.
The corners of a box $\Lambda$ lie at centers of unit cells of $\Z^3$, so that $\Lambda$ contains $L_1L_2L_3$ vertices of $\Z^3$; we write $\abs{\Lambda}$ for this number and $\Side_i(\Lambda)\coloneqq L_i$ for its side lengths, and we call $\Lambda$ \textbf{even} if its side lengths are even.
Given a set $A\subseteq\R^3$, a function of configurations is \textbf{$A$-local} if it depends only on the tetramers with centers in $A$.
Note that a tetramer crossing a face of a box has its center on that face, so that local functions of a box may depend on it.

Given a box $\Lambda$, a configuration is \textbf{$\Lambda$-periodic} if it is invariant under the translations by $\Side_i(\Lambda)\vec e_i$ for $i=1,2,3$.
We write $\Omega^\per_\Lambda$ for the set of such configurations and think of them as configurations on the torus obtained from $\Lambda$ by identifying opposite faces.
Accordingly, all quantities on the torus are counted per period; for instance, $\abs{\sigma}$ and $\abs{\cC(\sigma)}$ denote the numbers of tetramers and contacts of $\sigma\in\Omega^\per_\Lambda$ modulo the periods, and $H^\per_\Lambda(\sigma)\coloneqq-\mu\abs{\sigma}-a\abs{\cC(\sigma)}$.
With the indicators $D_i$ and the vacancy cost $\nu=a+\mu/4$ of Section~\ref{IV-high:sec:model}, the shifted energy on the torus satisfies
\begin{equation}
    \label{IV-high:energy}
    H^\per_\Lambda(\sigma)+\nu\abs{\Lambda}
    =\nu\sum_{u}\parentheses[\Big]{1-\sum_{i=1}^3D_i(u)}
    +\frac a2\sum_{k=1}^3\,\sum_{\set{u,v}\parallel\vec e_k}\,\sum_{i\ne k}\abs{D_i(u)-D_i(v)},
\end{equation}
where $u$ runs over the vertices and $\set{u,v}$ over the edges of the torus.
Indeed, the first sum on the right-hand side counts the vacancies, whose number is $\abs{\Lambda}-4\abs{\sigma}$ since every tetramer covers four vertices.
In the second sum, fix $i$ and consider the edges lying in planes with normal $\vec e_i$: every tetramer with normal $\vec e_i$ has eight such edges with exactly one endpoint in the tetramer, and such an edge contributes one to the sum unless its other endpoint is covered by another tetramer with normal $\vec e_i$, which then lies in the same plane; in that case, the edge is a contact, and it is counted once from each side.
Hence, the second sum equals $8\abs{\sigma}-2\abs{\cC(\sigma)}$, and~\eqref{IV-high:energy} follows from $4\nu=4a+\mu$.

We call the summands on the right-hand side of~\eqref{IV-high:energy} the \textbf{energy terms} of $\sigma$.
Each \textbf{vertex term} $\nu(1-\sum_iD_i(u))$ equals $\nu$ at a vacancy and zero elsewhere, and each \textbf{edge term} $\frac a2\abs{D_i(u)-D_i(v)}$ equals $a/2$ when exactly one endpoint of the edge is covered by a tetramer with normal $\vec e_i$, so that a potential contact is missing, and zero otherwise.
Every energy term depends only on the finitely many tetramers containing the vertex or an endpoint of the edge, and all energy terms of a ground state vanish.

We use the shifted energy in all partition functions.
Thus, for an even box $\Lambda$, the \textbf{periodic partition function} and the \textbf{periodic Gibbs measure} on the torus of $\Lambda$ are
\begin{equation}
    Z^\per_\Lambda\coloneqq\sum_{\sigma\in\Omega^\per_\Lambda}e^{-\beta(H^\per_\Lambda(\sigma)+\nu\abs{\Lambda})}
    \quad\text{and}\quad
    \P^\per_\Lambda(\sigma)\coloneqq\frac{e^{-\beta(H^\per_\Lambda(\sigma)+\nu\abs{\Lambda})}}{Z^\per_\Lambda}
    \quad\text{for }\sigma\in\Omega^\per_\Lambda,
\end{equation}
where we suppress $\beta$ from the notation, and we write $\E^\per_\Lambda$ for the expectation under $\P^\per_\Lambda$.
For an event $F$ and a nonnegative function $f$, we also write $Z^\per_\Lambda(F)\coloneqq Z^\per_\Lambda\P^\per_\Lambda(F)$ and $Z^\per_\Lambda[f]\coloneqq Z^\per_\Lambda\E^\per_\Lambda[f]$.
Since $\Lambda$ is even, some ground states are $\Lambda$-periodic, for instance the one in which all tetramers are $x_1x_2$-oriented with centers in $(2\Z+1/2)^2\times\Z$; as these have zero shifted energy, $Z^\per_\Lambda\ge1$.

Next, we recall the definition of Gibbs measures; see, for instance,~\cite[Chapter~6]{friedli2017statistical} or~\cite[Chapter~2]{georgii2011gibbs}.
For a bounded set $\Lambda\subseteq\R^3$ and a configuration $\rho$, let $\Omega^\rho_\Lambda$ be the set of configurations that agree with $\rho$ on all tetramers with centers outside $\Lambda$, and, for $\sigma\in\Omega^\rho_\Lambda$, let $H^\rho_\Lambda(\sigma)$ be the sum of those energy terms of $\sigma$ that depend on at least one tetramer with center in $\Lambda$.
The \textbf{finite-volume Gibbs measure} with boundary condition $\rho$ is the probability measure $\P^\rho_\Lambda$ on $\Omega^\rho_\Lambda$ proportional to $e^{-\beta H^\rho_\Lambda}$, and its normalizing constant is the partition function $Z^\rho_\Lambda$.
A probability measure $\P$ on $\Omega$ is then a \textbf{Gibbs measure} if, for every bounded $\Lambda$, the conditional law of $\sigma$ under $\P$, given the tetramers of $\sigma$ with centers outside $\Lambda$, is $\P$-almost surely $\P^\sigma_\Lambda$.
Applying~\eqref{IV-high:energy} on a large torus shows that, for $\sigma,\sigma'\in\Omega^\rho_\Lambda$, the difference $H^\rho_\Lambda(\sigma)-H^\rho_\Lambda(\sigma')$ equals the difference between the formal Hamiltonians~\eqref{IV-high:eq:hamiltonian} of $\sigma$ and $\sigma'$, which is finite; hence, these are precisely the Gibbs measures of Model~IV.

The partition functions with different boundary conditions differ by a factor that is exponential only in the surface area, as follows.
For a box $\Lambda$, we write $\abs{\partial\Lambda}$ for the number of vertices of $\Z^3$ at distance at most $3$ from the boundary of $\Lambda$.

\begin{lemma}
    \label{IV-high:lem:boundary}
    There exists $C>0$ such that, for every box $\Lambda$ and all boundary conditions $\#,\#'$, each of which is either a configuration or the periodic boundary condition,
    \begin{equation}
        \abs{\log Z^\#_\Lambda-\log Z^{\#'}_\Lambda}\le C(1+\beta)\abs{\partial\Lambda}.
    \end{equation}
\end{lemma}

\begin{proof}
    Map each configuration counted in $Z^\#_\Lambda$ to the configuration in $\Lambda$ obtained by erasing all its tetramers with centers at distance less than $3$ from the boundary of $\Lambda$.
    The result is compatible with every boundary condition, and, since the energy terms are local and bounded, its energy with boundary condition $\#'$ differs from the original energy by at most $C\abs{\partial\Lambda}$.
    Moreover, each image has at most $2^{C\abs{\partial\Lambda}}$ preimages, since only tetramers near the boundary have been erased.
    Therefore, $Z^\#_\Lambda\le 2^{C\abs{\partial\Lambda}}e^{C\beta\abs{\partial\Lambda}}Z^{\#'}_\Lambda$, and exchanging the roles of $\#$ and $\#'$ proves the lemma.
\end{proof}

By Lemma~\ref{IV-high:lem:boundary} and the usual tiling argument, in which a large box is tiled by copies of a smaller one whose tetramers near the boundary have been erased, the limit
\begin{equation}
    \psi\coloneqq\lim\frac1{\abs{\Lambda}}\log Z^\per_\Lambda,
\end{equation}
along even boxes $\Lambda$ whose side lengths tend to infinity, exists and coincides with the corresponding limit for any other boundary conditions.
We call $\psi$ the \textbf{pressure} of the model.
By Lemma~\ref{IV-high:lem:chess}\ref{IV-high:itm:chess-monotone} below, it satisfies $Z^\per_\Lambda\ge e^{\psi\abs{\Lambda}}$ for every even box $\Lambda$.

\subsection{Chessboard estimates}
\label{IV-high:sec:reflection positivity}

We now turn to reflection positivity, which Model~IV shares with all the models of Heilmann and Lieb~\cite[Section~3]{heilmann1979lattice}: the periodic Gibbs measures are reflection positive with respect to reflections in planes that bisect edges of $\Z^3$.
From this property, the chessboard estimate follows in the usual way~\cite{frohlich1978phase,biskup2009reflection}; we state it in the notation of~\cite[Section~3]{hadas2026columnar}, which we recall first.

Let $R=\rect{L_1\times L_2\times L_3}{z}$ be a box.
Its \textbf{grid} is $G^R\coloneqq(z_1+L_1\Z)\times(z_2+L_2\Z)\times(z_3+L_3\Z)$, and we write $\cL^R\coloneqq L_1\Z\times L_2\Z\times L_3\Z$.
Let $T^R$ be the group generated by the reflections of $\R^3$ in the planes perpendicular to the coordinate axes that pass through points of $G^R$; for each $v\in G^R$, there is a unique element of $T^R$ that maps $R$ to $\rect{L_1\times L_2\times L_3}{v}$, which we denote by $\tau_{R,v}$.
The group $T^R$ acts on configurations and, for a function $f$ of configurations and $\tau\in T^R$, we write $(\tau f)(\sigma)\coloneqq f(\sigma\circ\tau)$.
If $\Lambda$ is a box such that $2\Side_i(R)$ divides $\Side_i(\Lambda)$ for $i=1,2,3$, we say that $R$ is a \textbf{block} of $\Lambda$, and we write $T^R_\Lambda\coloneqq T^R/\cL^\Lambda$; the elements of $T^R_\Lambda$ act on the torus of $\Lambda$ and map $R$ to each of its $\abs{\Lambda}/\abs{R}$ blocks exactly once.
Given an $R$-local function $f$, the product $\prod_{\tau\in T^R_\Lambda}\tau f$ is called the \textbf{dissemination} of $f$, and the \textbf{chessboard seminorm} of $f$ is
\begin{equation}
    \label{IV-high:eqn:finite-volume chessboard seminorm}
    \norm{f}_{R\mid\Lambda}\coloneqq\E^\per_\Lambda\brackets[\Big]{\prod_{\tau\in T^R_\Lambda}\tau f}^{1/\abs{T^R_\Lambda}}
    \qquad\text{and}\qquad
    \norm{f}_R\coloneqq\limsup_{n\to\infty}\norm{f}_{R\mid\mathrm{R}_{n!\times n!\times n!}}
\end{equation}
in finite and infinite volume, respectively.
For an $R$-local event $A$, we write $\norm{A}_{R\mid\Lambda}\coloneqq\norm{\indicator{A}}_{R\mid\Lambda}$ and $\norm{A}_R\coloneqq\norm{\indicator{A}}_R$, and we call $\bigcap_{\tau\in T^R_\Lambda}\tau A$ the dissemination of $A$.
All these definitions extend verbatim to functions of the joint configuration of finitely many independent copies, with $\P^\per_\Lambda$ replaced by the corresponding product measure.

\begin{lemma}
    \label{IV-high:lem:rp}
    Let $\Lambda$ be an even box, let $\theta$ be a reflection of the torus of $\Lambda$ in a plane perpendicular to $\vec e_k$ that bisects edges of $\Z^3$, and let $\Lambda_-$ be one of the two closed halves into which this plane and its translate by $\frac12\Side_k(\Lambda)\vec e_k$ divide the torus.
    Then, $\E^\per_\Lambda[f\cdot\theta f]\ge0$ for every real $\Lambda_-$-local function $f$.
\end{lemma}

\begin{proof}
    The two planes cut the torus into the halves $\Lambda_-$ and $\Lambda_+=\theta\Lambda_-$, and some tetramers may cross them; each crossing tetramer is mapped to itself by $\theta$.
    We treat the crossing tetramers as data common to both halves: given them, the hard-core constraint and the vertex terms in~\eqref{IV-high:energy} split into constraints and terms that depend on one half only.
    The only remaining interactions between the halves are the edge terms on the edges crossing the two planes, and each of them contributes a factor $e^{-u\abs{d-d'}}$ to the weight, where $u=\beta a/2$ and $d,d'\in\set{0,1}$ are the values of some $D_i$ at the two endpoints.
    Each such factor has the nonnegative Gram decomposition
    \begin{equation}
        e^{-u\abs{d-d'}}=e^{-u}+(1-e^{-u})\sum_{j=0}^1\indicator{\set{d=j}}\indicator{\set{d'=j}}.
    \end{equation}
    Expanding all these factors, we may therefore write the weight as a sum, over the crossing tetramers and over one index in $\set{*,0,1}$ for each crossing edge term, of nonnegative coefficients times products $W(\sigma_-)\,W(\theta\sigma_+)$, where $\sigma_\pm$ denote the restrictions of the configuration to the two halves and $W$ depends on the summation indices.
    Consequently, $Z^\per_\Lambda\E^\per_\Lambda[f\cdot\theta f]$ is a sum of nonnegative coefficients times squares $\big(\sum_{\sigma_-}f(\sigma_-)W(\sigma_-)\big)^2$, which proves the lemma.
\end{proof}

The second ingredient of the chessboard estimate in infinite volume is a comparison between the periodic Gibbs measures and arbitrary Gibbs measures, which we also use in Sections~\ref{IV-high:sec:removing} and~\ref{IV-high:sec:fermi}.

\begin{lemma}
    \label{IV-high:lem:cylinder}
    Let $\Lambda$ be an even box, let $\P$ be a Gibbs measure, and let $\Phi$ be a bounded real function that depends only on the tetramers with centers at distance at least $3$ from the boundary of $\Lambda$.
    Then,
    \begin{equation}
        \label{IV-high:cylinder}
        \log Z^\per_\Lambda[e^\Phi]\ge\log Z^\per_\Lambda+\P(\Phi)-C(1+\beta)\abs{\partial\Lambda}.
    \end{equation}
    The same holds, with the same constant, for Gibbs measures of the product specification of finitely many independent copies, and for functions $\Phi$ of their joint configuration.
\end{lemma}

\begin{proof}
    Let $\cQ$ be the law under $\P$ of the set of tetramers of $\sigma$ with centers at distance at least $3$ from the boundary of $\Lambda$; since none of these tetramers crosses the boundary, we may regard this set as a $\Lambda$-periodic configuration.
    By the Gibbs variational inequality, $\log\E^\per_\Lambda[e^\Phi]\ge \cQ(\Phi)-H(\cQ\mid\P^\per_\Lambda)$, where $H$ denotes relative entropy, and $\cQ(\Phi)=\P(\Phi)$ by the assumption on $\Phi$.
    It therefore suffices to show that the density of $\cQ$ with respect to $\P^\per_\Lambda$ is bounded by $e^{C(1+\beta)\abs{\partial\Lambda}}$, since then $H(\cQ\mid\P^\per_\Lambda)\le C(1+\beta)\abs{\partial\Lambda}$.

    To this end, we condition on all tetramers of $\sigma$ with centers outside $\Lambda$ or at distance less than $3$ from its boundary.
    By the Gibbs property, the conditional law of the remaining tetramers is proportional to $e^{-\beta H}$, where, up to a constant independent of these tetramers, $H$ differs from the periodic shifted energy of the corresponding $\Lambda$-periodic configuration by at most $C\abs{\partial\Lambda}$.
    Moreover, by the argument in the proof of Lemma~\ref{IV-high:lem:boundary}, the normalizing constant of this conditional law is at least $e^{-C(1+\beta)\abs{\partial\Lambda}}Z^\per_\Lambda$, up to the same constant.
    Hence, the conditional density with respect to $\P^\per_\Lambda$ is bounded by $e^{C(1+\beta)\abs{\partial\Lambda}}$, and so is its average $\cQ$.
    The same argument applies verbatim to several independent copies.
\end{proof}

If $\Phi$ is a sum of bounded local functions over a periodic set of translates, the terms near the boundary of $\Lambda$ may be omitted before applying Lemma~\ref{IV-high:lem:cylinder}, at a cost of order $\abs{\partial\Lambda}$ on both sides of~\eqref{IV-high:cylinder}.
We can now state the chessboard estimate.

\begin{lemma}
    \label{IV-high:lem:chess}
    Let $\Lambda$ be an even box, and let $R$ be a block of $\Lambda$.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:chess-finite} For all nonnegative $R$-local functions $(f_\tau)_{\tau\in T^R_\Lambda}$,
        \begin{equation}
            \E^\per_\Lambda\brackets[\Big]{\prod_{\tau\in T^R_\Lambda}\tau f_\tau}\le\prod_{\tau\in T^R_\Lambda}\norm{f_\tau}_{R\mid\Lambda}.
        \end{equation}
        \item \label{IV-high:itm:chess-monotone} For every nonnegative $R$-local function $f$, the quantity $\abs{\Lambda}^{-1}\log Z^\per_\Lambda[\prod_{\tau\in T^R_\Lambda}\tau f]$ is nonincreasing in each of the even numbers $\Side_i(\Lambda)/\Side_i(R)$, $i=1,2,3$.
        In particular, $Z^\per_\Lambda\ge e^{\psi\abs{\Lambda}}$.
        \item \label{IV-high:itm:chess-periodic} For every periodic Gibbs measure $\P$, every finite set $A\subseteq T^R$ and all nonnegative $R$-local functions $(f_\tau)_{\tau\in A}$,
        \begin{equation}
            \P\parentheses[\Big]{\prod_{\tau\in A}\tau f_\tau}\le\prod_{\tau\in A}\norm{f_\tau}_R.
        \end{equation}
        \item \label{IV-high:itm:chess-small} If $R$ is an even cube and $A$ is an $R$-local event, then, for every periodic Gibbs measure $\P$,
        \begin{equation}
            \P(A)\le\norm{A}_R\le\parentheses[\Big]{Z^\per_{2R}\parentheses[\Big]{\bigcap_{\tau\in T^R_{2R}}\tau A}e^{-\psi\abs{2R}}}^{1/8},
        \end{equation}
        where $2R$ denotes the box with the same lower corner as $R$ and doubled side lengths.
        If $A$ is invariant under the reflections of $R$ in its midplanes, the dissemination of $A$ on $2R$ is the event that the corresponding translate of $A$ holds in each of the eight blocks.
    \end{enumerate}
    All four statements hold also for finitely many independent copies, with product measures in place of $\P^\per_\Lambda$ and $\P$.
\end{lemma}

\begin{proof}
    We prove~\ref{IV-high:itm:chess-finite} and~\ref{IV-high:itm:chess-monotone} in one direction, say $\vec e_k$, and then iterate over the three directions.
    Cut the torus of $\Lambda$ along the $2m\coloneqq\Side_k(\Lambda)/\Side_k(R)$ planes perpendicular to $\vec e_k$ that contain faces of blocks.
    As in the proof of Lemma~\ref{IV-high:lem:rp}, we treat the tetramers crossing these planes, together with one index of the Gram decomposition for each crossing edge term, as boundary data of the slabs between consecutive planes.
    Each slab, together with the functions $\tau f_\tau$ of its blocks, then defines a matrix $B_j$ indexed by the boundary data on its two faces, and $Z^\per_\Lambda[\prod_\tau\tau f_\tau]=\operatorname{Tr}(B_1\cdots B_{2m})$; moreover, reflecting a slab replaces its matrix by the transpose.
    By the Hölder inequality for traces,
    \begin{equation}
        \abs{\operatorname{Tr}(B_1\cdots B_{2m})}\le\prod_{j=1}^{2m}\set[\big]{\operatorname{Tr}[(B_jB_j^*)^{m}]}^{1/(2m)},
    \end{equation}
    and $\operatorname{Tr}[(B_jB_j^*)^m]$ is the partition function in which the functions of the $j$th slab are reflected into all the other slabs.
    Repeating this argument along the other two directions yields~\ref{IV-high:itm:chess-finite}.
    If all the functions are reflections of a single function $f$, then $Z^\per_\Lambda[\prod_\tau\tau f]=\operatorname{Tr}[(BB^*)^m]=\norm{B}_{2m}^{2m}$ for the matrix $B$ of one slab, where $\norm{\cdot}_{2m}$ is the Schatten norm.
    Since Schatten norms are nonincreasing in their index, $(2m)^{-1}\log Z^\per_\Lambda[\prod_\tau\tau f]$ is nonincreasing in $m$, which proves~\ref{IV-high:itm:chess-monotone} in the direction $\vec e_k$.
    For $f\equiv1$, the quantity $\abs{\Lambda}^{-1}\log Z^\per_\Lambda$ therefore decreases to its limit $\psi$ as the side lengths of $\Lambda$ are multiplied by increasing even integers, so that $\abs{\Lambda}^{-1}\log Z^\per_\Lambda\ge\psi$.

    We turn to~\ref{IV-high:itm:chess-periodic}, starting with a single $R$-local event $A$.
    Choose a cubic sublattice of the group of periods of $\P$ consisting of translations by even multiples of the side lengths of $R$, so that these translations belong to $T^R$.
    Consider the boxes $\Lambda_n=\mathrm{R}_{n!\times n!\times n!}$, and in $\Lambda_n$ choose $k=k_n$ translates $A_1,\ldots,A_k$ of $A$ by elements of this sublattice, at distance at least $3$ from the boundary of $\Lambda_n$, with $k_n\ge c\abs{\Lambda_n}$.
    For $u>0$, Lemma~\ref{IV-high:lem:cylinder} applied to $\Phi=u\sum_{i=1}^k\indicator{A_i}$ yields, by periodicity,
    \begin{equation}
        uk\,\P(A)-C(1+\beta)\abs{\partial\Lambda_n}\le\log\E^\per_{\Lambda_n}[e^\Phi].
    \end{equation}
    On the other hand, expanding $e^\Phi=\prod_{i=1}^k(1+(e^u-1)\indicator{A_i})$ and applying~\ref{IV-high:itm:chess-finite} to each term, we obtain
    \begin{equation}
        \log\E^\per_{\Lambda_n}[e^\Phi]\le k\log\parentheses[\big]{1+(e^u-1)\norm{A}_{R\mid\Lambda_n}}.
    \end{equation}
    Dividing by $k$, letting $n\to\infty$ and then $u\downarrow0$ gives $\P(A)\le\norm{A}_R$.
    The same argument applies to a nonnegative bounded function $f$ in place of $\indicator{A}$, using $e^{uf}\le1+uf+C_fu^2$.
    For a product $F=\prod_{\tau\in A}\tau f_\tau$, choose a box $R'$ that is a union of blocks of the grid of $R$ and contains all the blocks $\tau R$ with $\tau\in A$; its grid is contained in that of $R$, so that $T^{R'}\subseteq T^R$.
    Then, $F$ is $R'$-local, so $\P(F)\le\norm{F}_{R'}$ by the preceding argument, and disseminating $F$ over the grid of $R'$ and applying~\ref{IV-high:itm:chess-finite} on the grid of $R$ shows that $\norm{F}_{R'}\le\prod_{\tau\in A}\norm{f_\tau}_R$.
    This proves~\ref{IV-high:itm:chess-periodic}.

    Finally,~\ref{IV-high:itm:chess-small} follows from~\ref{IV-high:itm:chess-periodic} and~\ref{IV-high:itm:chess-monotone}: on the torus of $\mathrm{R}_{n!\times n!\times n!}$, the logarithm of the partition function restricted to the dissemination of $A$ is, per unit volume, at most its value on the torus of $2R$, where each block count equals two, whereas the unrestricted partition function is at least $e^{\psi\abs{\Lambda}}$.
    Raising the quotient to the power $\abs{R}/\abs{\Lambda}$ and noting that $\abs{R}/\abs{2R}=1/8$ gives the second inequality.
    For independent copies, the Gram decomposition applies to each copy separately, so the proofs go through unchanged.
\end{proof}

Since every energy term is local, Lemma~\ref{IV-high:lem:chess} bounds the probability of any prescribed collection of positive energy terms, as follows.

\begin{lemma}
    \label{IV-high:lem:gridenergy}
    For every integer $d\ge2$, there exists $C_d>0$ with the following property.
    Let $l\ge1$, and consider $l$ distinct energy terms, in the sense of~\eqref{IV-high:energy}, whose positive values add up to $W$.
    Then, under every periodic Gibbs measure, and under $\P^\per_\Lambda$ for every box $\Lambda$ whose side lengths are divisible by $2d$, the probability that all $l$ terms are positive is at most
    \begin{equation}
        C_d^{\,l}\exp[-\beta(1-1/d)W].
    \end{equation}
    In particular, since $W\ge l\min\set{\nu,a/2}$, for every $\eps>0$ this probability is at most $e^{-\beta(1-\eps)W}$ once $d$ and then $\beta$ are large enough.
\end{lemma}

\begin{proof}
    Consider the grids of cubes of side $d$, that is, the boxes $\rect{d\times d\times d}{v+z}$ with $v\in(d\Z-1/2)^3$, for a fixed shift $z\in\set{0,\ldots,d-1}^3$.
    Every vertex term lies inside a single cube of the grid, whatever the shift, whereas every edge term lies inside a single cube for exactly a fraction $1-1/d$ of the $d^3$ shifts.
    Averaging over the shifts, we may fix one for which the terms lying inside cubes of the grid have total value at least $(1-1/d)W$.
    For each cube $R$ of this grid, let $w_R$ be the total value of the prescribed terms inside it, and let $A_R$ be the event that all these terms are positive, which is $R$-local.
    On the dissemination of $A_R$, every block of the torus contributes energy at least $w_R$, while there are at most $2^{3\abs{\Lambda}}$ configurations on the torus and $Z^\per_\Lambda\ge1$; hence, $\norm{A_R}_{R\mid\Lambda}\le2^{3d^3}e^{-\beta w_R}$.
    Since at most $l$ cubes contain prescribed terms, Lemma~\ref{IV-high:lem:chess}\ref{IV-high:itm:chess-finite} or~\ref{IV-high:itm:chess-periodic} bounds the probability in question by $\prod_R2^{3d^3}e^{-\beta w_R}\le2^{3d^3l}e^{-\beta(1-1/d)W}$.
\end{proof}

\section{Local defects}
\label{IV-high:sec:defects}

We now fix a normal and study the defects of a configuration relative to the ground states with this normal.
Since the shifted energy~\eqref{IV-high:energy} is a sum of local terms, every defect carries a definite energy, and Lemma~\ref{IV-high:lem:gridenergy} converts such energies into probability bounds.
The results of this section are of four kinds, and they are used throughout Sections~\ref{IV-high:sec:microgas} and~\ref{IV-high:sec:microfinite}.
First, under every periodic Gibbs measure, the good cubes almost surely have a unique infinite component, and its complement has only small components (Lemma~\ref{IV-high:lem:normal}).
Second, a transverse tetramer costs at least $10a$, a vacant pair costs at least $\alpha$ (Lemma~\ref{IV-high:lem:energy-groups}), and the defects that are incompatible with the pairings of the layers cost at least $16a$ (Proposition~\ref{IV-high:prop:geom}).
Third, a planar estimate forces sticks, the lines along which neighboring columns of tetramers change their offsets, to divide large rectangles in every layer (Proposition~\ref{IV-high:prop:sticks}).
Fourth, two adjacent layers with matching offsets admit many reversible insertions of transverse tetramers (Lemma~\ref{IV-high:lem:switch}), which quantifies the entropic advantage of aligned layers described in Section~\ref{IV-high:sec:road}.

By symmetry, we fix the normal $\vec e_3$ throughout this section.
Recall that the tetramers with normal $\vec e_1$ or $\vec e_2$ are called \textbf{transverse}, and write
\begin{equation}
    \cU\coloneqq\set{u\in\Z^3:D_3(u)=0}
\end{equation}
for the set of vertices that are not covered by $x_1x_2$-oriented tetramers.
Two vertices, or two unit cubes, are \textbf{adjacent} if they differ by a unit vector, and \textbf{$*$-adjacent} if they are at sup-distance one; components are taken with respect to adjacency unless stated otherwise.

\subsection{Good cubes and the common normal}

We first show that, as in the work of Heilmann and Lieb~\cite[Section~5]{heilmann1979lattice}, a typical configuration has a well-defined normal.
Recall from Section~\ref{IV-high:sec:model} that a unit cube is good for $\sigma$ if its eight vertices are covered by tetramers of $\sigma$ with a common normal; we call it \textbf{bad} otherwise, and we index unit cubes by their lower vertices, so that the set of unit cubes is identified with $\Z^3$.

\begin{lemma}
    \label{IV-high:lem:badcubes}
    There exist $C,c_0>0$ such that, under every periodic Gibbs measure and under $\P^\per_\Lambda$ for every box $\Lambda$ with side lengths divisible by four, the probability that $l$ specified unit cubes are all bad is at most $(Ce^{-c_0\beta})^l$.
\end{lemma}

\begin{proof}
    A bad cube contains either a vacancy or two adjacent vertices covered by tetramers with different normals $\vec e_i$ and $\vec e_{i'}$.
    In the latter case, if the edge joining the two vertices is parallel to $\vec e_k$, then the edge term of this edge for the normal $\vec e_i$ is positive if $k\ne i$, and the one for $\vec e_{i'}$ is positive if $k=i$.
    Hence, every bad cube has a positive energy term among the at most $32$ energy terms of its vertices and internal edges.
    The cubes whose lower vertices lie in a fixed class of $\Z^3/2\Z^3$ are disjoint, so at least $l/8$ of the specified cubes are disjoint, and their internal energy terms are distinct.
    Choosing one positive term in each of these cubes, in at most $32^l$ ways, and applying Lemma~\ref{IV-high:lem:gridenergy} with $d=2$ proves the lemma with $c_0=\min\set{\nu,a/2}/16$.
\end{proof}

To locate the infinite component of good cubes, we use the following deterministic lemma, which encloses the bad cubes in boxes and shows that the good cubes outside these boxes are connected.
For a finite set $F\subseteq\Z^3$, we call the product of the smallest integer intervals containing the three coordinate projections of $F$ the \textbf{enclosing box} of $F$.

\begin{lemma}
    \label{IV-high:lem:directboxes}
    Let $B\subseteq\Z^3$ be a set, whose elements we call bad, such that every $*$-component of $B$ is finite, and suppose that some point $x$ lies outside the enclosing boxes of all these $*$-components.
    Let $I$ be the component of $x$ in $\Z^3\setminus B$.
    Then, every point outside all the enclosing boxes belongs to $I$, and every component of $\Z^3\setminus I$ is contained in the enclosing box of a single $*$-component of $B$.
    The same holds on the torus of a box if every $*$-component of $B$ lifts to bounded sets in the periodic lift that do not wind around the torus, with the enclosing boxes taken in the lift.
\end{lemma}

\begin{proof}
    Consider the edges with one endpoint in $I$ and the other outside $I$; the outer endpoint of such an edge is bad, and we sort these edges according to the $*$-component $F$ of $B$ containing their outer endpoint.
    Every unit square of $\Z^3$ has an even number of edges of this kind, since its boundary is a closed path, and their outer endpoints lie at sup-distance one from each other, hence in a single $*$-component $F$.
    Therefore, for each $F$, every closed path crosses the edges sorted to $F$ an even number of times: this is true for the boundary of a unit square, and every closed path in $\Z^3$ can be reduced to the empty path by adding boundaries of unit squares and removing backtracking steps.
    Consequently, for each $F$, the parity of the number of crossings of the edges sorted to $F$ along a path depends only on the endpoints of the path.
    Two points outside the enclosing box of $F$ can be joined by a path avoiding this box, which crosses none of the edges sorted to $F$, so the parity between them is even.

    Now, a path from $x$ to a point $y\notin I$ crosses the boundary edges of $I$ an odd number of times, so its parity is odd for at least one $F$.
    If $y$ were outside all enclosing boxes, all these parities would be even, as $x$ is also outside; hence, every point outside all enclosing boxes belongs to $I$.
    Moreover, a path within a component of $\Z^3\setminus I$ crosses no boundary edges of $I$, so all points of that component have the same parities relative to $x$; at least one of them is odd, say for $F$, and then the whole component lies in the enclosing box of $F$.
    On a torus, the same argument applies in the periodic lift, since the enclosing boxes there are bounded.
\end{proof}

\begin{lemma}
    \label{IV-high:lem:normal}
    There exist $C,c_1>0$ such that, under every periodic Gibbs measure, almost surely, the good cubes have a unique infinite component $I$, all cubes of $I$ have the same normal, and every component of $\Z^3\setminus I$ is finite.
    Moreover, for every $l\ge0$, the probability that a specified cube belongs to a component of $\Z^3\setminus I$ of sup-diameter at least $l$ is at most $C\exp[-c_1\beta(l+1)]$.
\end{lemma}

\begin{proof}
    The number of $*$-connected sets of $k$ cubes containing a given cube is at most $C^k$, by counting the traversals of a spanning tree.
    Together with Lemma~\ref{IV-high:lem:badcubes}, this shows that, for $\beta$ large, the $*$-components of bad cubes are almost surely finite.
    Moreover, a $*$-component of $k$ bad cubes whose enclosing box contains a given cube has a cube within sup-distance $k$ of it, so the probability that a given cube lies in the enclosing box of some $*$-component of bad cubes is at most
    \begin{equation}
        \label{IV-high:eq:boxprob}
        \sum_{k\ge1}(2k+1)^3C^k(Ce^{-c_0\beta})^k=O(e^{-c_0\beta}).
    \end{equation}

    Next, we show that almost surely infinitely many cubes lie outside all enclosing boxes.
    Otherwise, for some $m$, the event that at most $m$ cubes lie outside all enclosing boxes has positive probability.
    This event is invariant under the periods of the Gibbs measure, so it belongs to the completed tail $\sigma$-algebra, as one sees by approximating it by cylinder events and translating these by periods outside increasing boxes.
    Conditioning on it therefore yields another periodic Gibbs measure, to which~\eqref{IV-high:eq:boxprob} applies as well; but then the expected number of cubes outside all enclosing boxes in a large box $\Lambda$ is at least $(1-O(e^{-c_0\beta}))\abs{\Lambda}>m$, a contradiction.

    By Lemma~\ref{IV-high:lem:directboxes}, all cubes outside the enclosing boxes belong to a single component $I$ of good cubes, which is therefore infinite, and every component of $\Z^3\setminus I$ lies in the enclosing box of a single $*$-component of bad cubes and is therefore finite; in particular, $I$ is the only infinite component of good cubes.
    Adjacent good cubes share four vertices and therefore have the same normal, so all cubes of $I$ have the same normal.
    Finally, a component of $\Z^3\setminus I$ with sup-diameter at least $l$ lies in the enclosing box of a $*$-component of at least $l+1$ bad cubes, so restricting the sum in~\eqref{IV-high:eq:boxprob} to $k\ge l+1$ yields the last assertion.
\end{proof}

\subsection{Energy of defect components}

Next, we compute the energy carried by the vertices of $\cU$.
A \textbf{defect component} of $\sigma$ is a finite component of $\cU$, together with the transverse tetramers of $\sigma$ that cover its vertices; since the four vertices of a transverse tetramer lie in $\cU$ and form a cycle, each transverse tetramer belongs to a single defect component.
For a finite set $\cK$ of defect components, we define its \textbf{energy} $E(\cK)$ as the sum of the energy terms~\eqref{IV-high:energy} evaluated with the indicators $D_i$ of $\sigma$ on the vertices of the components in $\cK$, and with $D_3=1$ and $D_1=D_2=0$ on all other vertices.
In other words, $E(\cK)$ is the energy of the defects in $\cK$ when everything else is replaced by $x_1x_2$-oriented tetramers; this evaluation does not require such a replacement to exist.
The energy is additive: every positive energy term involves a vertex of a single component, since a positive edge term has at least one endpoint in $\cU$ and, if both endpoints lie in $\cU$, they are adjacent and hence belong to the same component.
For the same reason, on a torus on which $\cU$ has only finite components that do not wind around the torus, the shifted energy of $\sigma$ is the sum of the energies of its defect components.

\begin{lemma}
    \label{IV-high:lem:energy-groups}
    Let $\cK$ be a finite set of defect components, which together contain $n_\perp$ transverse tetramers and $n_{\mathrm{vac}}$ vacancies.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:energy-one} If $n_\perp\ge1$, then $E(\cK)\ge10a+\nu n_{\mathrm{vac}}$.
        \item \label{IV-high:itm:energy-two} If $n_\perp\ge2$, then $E(\cK)\ge16a+\nu n_{\mathrm{vac}}$.
        \item \label{IV-high:itm:energy-pair} If $n_{\mathrm{vac}}\ge2$, then $E(\cK)\ge2\nu+3a=\alpha$.
        \item \label{IV-high:itm:energy-four} If $n_{\mathrm{vac}}\ge4$, then $E(\cK)\ge4\nu+4a$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    The vertex terms contribute exactly $\nu n_{\mathrm{vac}}$, so it suffices to bound the number of positive edge terms, each of which contributes $a/2$.
    We use the following elementary fact about a finite nonempty set $S$ of vertices in a plane of $\Z^3$: if $r$ and $s$ denote the numbers of lines in the plane, parallel to its two coordinate directions, that meet $S$, then at least $2(r+s)$ edges of the plane have exactly one endpoint in $S$, since every such line contributes its two extreme edges; moreover, $\abs{S}\le rs\le(r+s)^2/4$, so that this number is at least $4\sqrt{\abs{S}}$.
    The positive edge terms are of two kinds.
    Those with $i=3$ are the edges of each layer with exactly one endpoint in the section $S_h$ of the components in that layer, and we call them \textbf{horizontal boundary terms}.
    Those with $i\in\set{1,2}$ are, in each plane with normal $\vec e_i$, the edges with exactly one endpoint in the union of the tetramers with normal $\vec e_i$ in that plane, and we call them \textbf{transverse boundary terms}.
    A nonempty union of $2\times2$ squares in a plane meets at least two lines in each direction, and two disjoint $2\times2$ squares meet at least six lines in total.

    For~\ref{IV-high:itm:energy-one}, let $t$ be a transverse tetramer.
    In each of the two layers it meets, $t$ covers two adjacent vertices, which meet at least three lines of the layer, so the horizontal boundary terms of these two layers number at least $12$.
    If $t$ is the only transverse tetramer, the union of the tetramers with its normal in its plane is $t$ itself, which gives at least $8$ transverse boundary terms; otherwise,~\ref{IV-high:itm:energy-two} applies.
    Hence, there are at least $20$ positive edge terms, worth $10a$.

    For~\ref{IV-high:itm:energy-two}, let $t$ and $t'$ be two transverse tetramers, and suppose first that they have different normals or lie in different planes.
    Then, the planes containing them contribute at least $8$ transverse boundary terms each.
    As for the horizontal boundary terms, the two tetramers meet four, three or two layers.
    In the first case, every section $S_h$ of these layers contains two adjacent vertices, giving at least $4\cdot6=24$ terms; in the second case, one section contains four vertices and the other two contain two, giving at least $8+6+6=20$ terms; in the last case, both sections contain four vertices, giving at least $16$ terms.
    Suppose now that $t$ and $t'$ have the same normal, say $\vec e_2$, and lie in the same plane $\set{x_2=y}$.
    Their union meets at least six lines of this plane, giving at least $12$ transverse boundary terms.
    Moreover, the eight vertices of $t\cup t'$ have distinct coordinates $(x_1,x_3)$, so they meet eight distinct lines parallel to $\vec e_2$ in the layers, each contributing two horizontal boundary terms, and in each of the at least two layers they meet, they also meet the line parallel to $\vec e_1$ at height $x_2=y$, contributing two more; this gives at least $20$ horizontal boundary terms.
    The case of the normal $\vec e_1$ follows by exchanging the roles of $\vec e_1$ and $\vec e_2$.
    In all cases, there are at least $32$ positive edge terms, worth $16a$.

    For~\ref{IV-high:itm:energy-pair} and~\ref{IV-high:itm:energy-four}, the sections $S_h$ contain the vacancies, so $\sum_h\abs{S_h}\ge n_{\mathrm{vac}}$.
    If $n_{\mathrm{vac}}\ge2$, either some section contains two vertices, which meet at least three lines, or two sections are nonempty, each meeting at least two lines; in both cases, there are at least $6$ horizontal boundary terms, worth $3a$.
    If $n_{\mathrm{vac}}\ge4$, concavity gives $\sum_h4\sqrt{\abs{S_h}}\ge4\sqrt{4}=8$ horizontal boundary terms, worth $4a$.
\end{proof}

In a ground state with pairing $(1,0)$, a vacant selected pair has energy exactly $\alpha$, and the cheapest transverse tetramers, described in Section~\ref{IV-high:sec:road}, have energy exactly $10a$; thus, items~\ref{IV-high:itm:energy-one} and~\ref{IV-high:itm:energy-pair} of Lemma~\ref{IV-high:lem:energy-groups} are sharp.

We also record an exact formula for the shifted energy that separates these two elementary excitations from all the others.
For the rest of this section, we fix the pairing $(1,0)$, so that the \textbf{selected pairs} are the pairs of vertices $\set{(2n,x_2,h),(2n+1,x_2,h)}$ with $n,x_2,h\in\Z$, and we call a selected pair \textbf{vacant} if both its vertices are vacancies.
Expanding each edge term with the identity $\abs{d-d'}=d+d'-2dd'$ for $d,d'\in\set{0,1}$ rewrites the shifted energy as a sum of terms involving a single vertex, minus products of indicators along edges.
Some of these products are present whenever a vacant selected pair or a transverse tetramer is; we call the others residual contacts.
Precisely, a \textbf{residual contact} of $\sigma$ is a pair $(e,i)$ consisting of an edge $e$ and an index $i\in\set{1,2,3}$ such that either
\begin{enumerate}
    \item $i=3$, the edge $e$ lies in a layer, both its endpoints lie in $\cU$, and $e$ is neither the edge of a vacant selected pair nor an edge of a transverse tetramer, or
    \item $i\in\set{1,2}$, the edge $e$ lies in a plane with normal $\vec e_i$, and its endpoints are covered by two distinct tetramers with normal $\vec e_i$.
\end{enumerate}
We write $N_{\mathrm{vac}}$, $N_{\mathrm{vp}}$, $N_\perp$ and $N_{\mathrm{rc}}$ for the numbers of vacancies, vacant selected pairs, transverse tetramers and residual contacts of $\sigma$, respectively.

\begin{lemma}
    \label{IV-high:lem:residual}
    For every even box $\Lambda$ and every $\sigma\in\Omega^\per_\Lambda$, counting per period,
    \begin{equation}
        \label{IV-high:positive}
        H^\per_\Lambda(\sigma)+\nu\abs{\Lambda}=(\nu+2a)N_{\mathrm{vac}}+10aN_\perp-aN_{\mathrm{vp}}-aN_{\mathrm{rc}}.
    \end{equation}
\end{lemma}

\begin{proof}
    Write $U\coloneqq1-D_3$ for the indicator of $\cU$, so that $\abs{D_3(u)-D_3(v)}=U(u)+U(v)-2U(u)U(v)$.
    Every vertex is an endpoint of four edges in its layer and of four edges in each plane with normal $\vec e_1$ or $\vec e_2$ containing it.
    Hence, the linear parts of the edge terms in~\eqref{IV-high:energy} add up to $\frac a2(4\abs{\cU}+4\cdot4N_\perp)=2a\abs{\cU}+8aN_\perp$, and since $\abs{\cU}=N_{\mathrm{vac}}+4N_\perp$, the right-hand side of~\eqref{IV-high:energy} equals $(\nu+2a)N_{\mathrm{vac}}+16aN_\perp$ minus $a$ times the number of products equal to one.
    Each transverse tetramer accounts for six of these products: the edges of its two footprints for $i=3$, and its four edges for its own normal.
    Each vacant selected pair accounts for one more, the product along its edge for $i=3$, and the remaining products are exactly the residual contacts.
    This proves~\eqref{IV-high:positive}.
\end{proof}

Relative to the ground states with pairing $(1,0)$, Lemma~\ref{IV-high:lem:residual} recovers the costs $2(\nu+2a)-a=\alpha$ of a vacant selected pair and $10a$ of a transverse tetramer, and it shows that every residual contact lowers the energy by $a$.
In Section~\ref{IV-high:sec:microgas}, the residual contacts are treated by an expansion of the factors $e^{\beta a}$ that they contribute to the weights.

\subsection{Cuts and local witnesses}

The defects that are incompatible with the pairing of a layer cost more than the elementary excitations, and we now make this precise in a form that is local enough for the chessboard estimate.
The mechanism is a parity argument along the rows of the layers, which requires the following notion.
A \textbf{row} is a line $\set{(x_1,x_2,h):x_1\in\Z}$ in a layer, and a \textbf{cut} of the row is a point $2n-1/2$, with $n\in\Z$, between two consecutive selected pairs of the row, such that no $x_1x_2$-oriented tetramer covers both $(2n-1,x_2,h)$ and $(2n,x_2,h)$.
In particular, an $x_1x_2$-oriented tetramer whose $x_1$-coordinates form a selected pair provides cuts on both sides of it, in each of its two rows.

A transverse tetramer covers two adjacent vertices in each of the two consecutive layers it meets, and we call them its \textbf{footprints}.
A footprint is \textbf{compatible} with the pairing $(1,0)$ of its layer if it is a selected pair; thus, the footprints of an $x_3x_1$-oriented tetramer are compatible if its $x_1$-coordinates form a selected pair, whereas the footprints of $x_2x_3$-oriented tetramers are never compatible with $(1,0)$.
Note that no footprint is compatible with two different pairings.
Finally, an $x_1x_2$-oriented tetramer has the \textbf{wrong parity} if its $x_1$-coordinates do not form a selected pair, and a tetramer is \textbf{preferred} if it is preferred for the label $(3,1,0)$ in the sense of Section~\ref{IV-high:sec:model}.
More generally, when a layer has pairing $(j,p)$, its rows are the lines parallel to $\vec e_j$, its selected pairs are the pairs of adjacent vertices whose $j$-coordinates are $\set{2n+p,2n+p+1}$, and cuts, the compatibility of footprints, the wrong parity and preferred tetramers are defined in the same way, with respect to the label $(3,j,p)$; so are the residual contacts on the edges of the layer, whose definition involves the pairing through the vacant selected pairs.
In the next proposition, the layers may have different pairings, and each of these notions refers to the pairing of the layer in question.

\begin{proposition}
    \label{IV-high:prop:geom}
    Let $d_{\mathrm{cut}},d_{\max}\ge1$, and let $u$ be a vertex in a layer $h$.
    Suppose that each of the layers $h-1$, $h$ and $h+1$ has a pairing, that every row of these layers within distance $3$ of $u$ has cuts on both sides of $u$ within distance $d_{\mathrm{cut}}$, and that every defect component meeting the ball of radius $d_{\mathrm{cut}}+3$ around $u$ has diameter at most $d_{\max}$.
    Then, each of the following occurrences at $u$ is witnessed by a set of at most four defect components meeting the ball of radius $d_{\mathrm{cut}}+3$ around $u$, whose energy is at least the indicated amount.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:geom-missing} The vertex $u$ is not covered by a preferred tetramer: $10a$.
        \item \label{IV-high:itm:geom-violation} The vertex $u$ is covered by an $x_1x_2$-oriented tetramer of the wrong parity, or by a transverse tetramer with an incompatible footprint, or by a transverse tetramer that is adjacent to another transverse tetramer:
        \begin{equation}
            \label{IV-high:Egeom}
            \min\set{16a,\,10a+2\nu,\,4\nu+4a}=16a.
        \end{equation}
        \item \label{IV-high:itm:geom-vacancy} The vertex $u$ is a vacancy: $\min\set{\alpha,16a}$.
        \item \label{IV-high:itm:geom-contact} The vertex $u$ is an endpoint of the edge of a residual contact: $16a$.
    \end{enumerate}
    Moreover, the number of possible witnessing sets is at most $C(1+d_{\mathrm{cut}})^{C}$, where $C$ depends only on $d_{\max}$.
\end{proposition}

\begin{proof}
    The equality in~\eqref{IV-high:Egeom} holds because $2\nu=2a+\mu/2\ge7a$ for $\mu\ge10a$.
    Each of the following arguments involves the pairing of a single layer, and, by symmetry, we may assume that this layer has pairing $(1,0)$.
    We begin with~\ref{IV-high:itm:geom-violation}.
    Suppose first that $u$ is covered by an $x_1x_2$-oriented tetramer $t$ of the wrong parity.
    In each of the two rows of $t$, consider the interval between the nearest cuts on the two sides of $t$; no $x_1x_2$-oriented tetramer crosses its ends, and the parts of the interval on the two sides of $t$ have odd lengths, because the cuts lie between selected pairs whereas $t$ does not.
    Since $x_1x_2$-oriented tetramers cover pairs of consecutive vertices of the row, each of these two parts contains a vertex of $\cU$.
    This yields four vertices of $\cU$ in layer $h$, within distance $d_{\mathrm{cut}}+1$ of $u$.
    A transverse tetramer has only two vertices in each layer, so the defect components containing these four vertices contain either two transverse tetramers, or one transverse tetramer and two vacancies, or four vacancies, and Lemma~\ref{IV-high:lem:energy-groups} bounds their energy by~\eqref{IV-high:Egeom}.
    Suppose next that $u$ is covered by a transverse tetramer $t$ with an incompatible footprint in some layer.
    If $t$ is $x_3x_1$-oriented, its footprint consists of two consecutive vertices of a row that do not form a selected pair, and, as before, the two parts of the interval between the nearest cuts on either side of it have odd lengths and each contain a further vertex of $\cU$.
    If $t$ is $x_2x_3$-oriented, its footprint consists of one vertex in each of two adjacent rows; in each of these rows, the interval between the nearest cuts has even length and contains an even number of vertices of $\cU$, hence a further one besides the footprint.
    In both cases, the defect components involved contain, besides $t$, two further vertices of $\cU$, which are vacancies or vertices of another transverse tetramer, and Lemma~\ref{IV-high:lem:energy-groups} gives the bound $\min\set{16a,10a+2\nu}$.
    Finally, if $t$ is adjacent to another transverse tetramer, both lie in the same defect component, whose energy is at least $16a$ by Lemma~\ref{IV-high:lem:energy-groups}\ref{IV-high:itm:energy-two}.

    For~\ref{IV-high:itm:geom-vacancy}, let $u'$ be the other vertex of the selected pair of $u$.
    If $u'$ is a vacancy, the selected pair is vacant, and its defect component has energy at least $\alpha$ by Lemma~\ref{IV-high:lem:energy-groups}\ref{IV-high:itm:energy-pair}.
    If $u'$ is covered by a transverse tetramer, the footprint of this tetramer contains $u'$ but not $u$, so it is incompatible, and~\ref{IV-high:itm:geom-violation} applies at $u'$.
    Otherwise, $u'$ is covered by an $x_1x_2$-oriented tetramer that does not cover $u$, which therefore has the wrong parity, and~\ref{IV-high:itm:geom-violation} applies again.

    For~\ref{IV-high:itm:geom-missing}, a vertex not covered by a preferred tetramer is either covered by an $x_1x_2$-oriented tetramer of the wrong parity, or covered by a transverse tetramer, or a vacancy; in the first case~\ref{IV-high:itm:geom-violation} applies, in the second Lemma~\ref{IV-high:lem:energy-groups}\ref{IV-high:itm:energy-one} applies, and in the third~\ref{IV-high:itm:geom-vacancy} applies, since $\alpha\ge10a$.

    For~\ref{IV-high:itm:geom-contact}, if a residual contact involves a vertex covered by an $x_1x_2$-oriented tetramer of the wrong parity or by a transverse tetramer with an incompatible footprint, or a vacancy whose selected pair is not vacant, then~\ref{IV-high:itm:geom-violation} applies, directly or through the proof of~\ref{IV-high:itm:geom-vacancy}.
    Otherwise, every vacancy involved belongs to a vacant selected pair and every transverse tetramer involved is compatible, and, by the definition of residual contacts, the edge joins two distinct such objects: two vacant selected pairs, a vacant selected pair and a transverse tetramer, or two transverse tetramers.
    These objects are adjacent, so they lie in a single defect component, whose energy is at least $\min\set{4\nu+4a,10a+2\nu,16a}=16a$ by Lemma~\ref{IV-high:lem:energy-groups}.

    In all cases, the witnessing components contain vertices of $\cU$ within distance $d_{\mathrm{cut}}+3$ of $u$, where the extra unit accounts for the passage from $u$ to $u'$ in the proof of~\ref{IV-high:itm:geom-vacancy}, and they have diameter at most $d_{\max}$.
    Since each of them is determined by one of its vertices and a shape out of a finite list depending only on $d_{\max}$, this gives the bound on the number of witnessing sets.
\end{proof}

\subsection{Sticks within a layer}

The third ingredient is a planar estimate on the layers, which we prove in Appendix~\ref{IV-high:sec:count}; it relies on the planar graphs introduced by Hadas and Peled~\cite{hadas2026columnar} for packings of $2\times2$ squares.
Consider a layer, and regard each of its vertices $(x_1,x_2)$ as the unit square with lower left corner $(x_1,x_2)$.
An $x_1x_2$-oriented tetramer is then a $2\times2$ \textbf{tile}, whose \textbf{parity} is the pair of parities of the coordinates of its lower left corner.
A \textbf{stick edge} is a side of a unit square that separates two unit squares covered by tiles of different parities, and a \textbf{stick} is a maximal straight segment of stick edges.
As we show in Appendix~\ref{IV-high:sec:count}, the tiles on the two sides of a vertical stick have the same first parity and different second parities, and analogously for horizontal sticks; thus, a vertical stick separates two columns of tiles with different offsets.
A stick \textbf{properly divides} a rectangle if it crosses the rectangle from one side to the opposite side through its interior.
Finally, for an integer $K_0\ge1$, a rectangle in a layer is \textbf{$K_0$-dense} if every square of side $K_0$ in it contains a vertex covered by an $x_1x_2$-oriented tetramer.

Heuristically, the cheapest excitations, transverse tetramers and vacant pairs, change the offsets of the columns they meet and therefore create sticks.
A large rectangle that no stick divides must avoid them, and it thus loses a free energy of order $r_0\coloneqq q+t$ per unit area, where $q$ and $t$ are the activities~\eqref{IV-high:eq:activities-intro} of the two excitations.
The following proposition makes this precise.

\begin{proposition}
    \label{IV-high:prop:sticks}
    For every integer $K_0\ge1$, there exist constants $d_0,C>0$ such that the following holds for all sufficiently large $\beta$.
    Let $R$ be a box of height one, that is, a rectangle in a layer, whose two other side lengths lie between $d_0^{-1}$ and $d_0/r_0$, and let $S\subseteq R$ be a concentric rectangle whose side lengths are at least $1-d_0$ times those of $R$.
    Let $A_{R,S}$ be the $R$-local event that $R$ is $K_0$-dense and that no stick properly divides both $R$ and $S$.
    Then, for every box $\Lambda$ of which $R$ is a block and whose side lengths are all at least $N$,
    \begin{equation}
        \label{IV-high:eq:sticks-finite}
        \norm{A_{R,S}}_{R\mid\Lambda}\le\exp\set[\big]{\parentheses[\big]{-r_0/64+C(1+\beta)/N}\abs{R}},
    \end{equation}
    and consequently
    \begin{equation}
        \label{IV-high:HPbasic}
        \norm{A_{R,S}}_R\le e^{-r_0\abs{R}/64}.
    \end{equation}
\end{proposition}

The term $C(1+\beta)/N$ in~\eqref{IV-high:eq:sticks-finite} accounts for opening the torus once along the faces of the blocks, which is needed in the counting argument of Appendix~\ref{IV-high:sec:count}.

\subsection{Switches between two layers}

We conclude with the construction behind the mechanism of order by disorder described in Section~\ref{IV-high:sec:road}: wherever two adjacent layers have matching offsets along a column, two transverse tetramers can be inserted between them, in many ways and reversibly.
Figure~\ref{IV-high:fig:switch} illustrates the construction in the plane spanned by $\vec e_2$ and $\vec e_3$, in which each selected pair of a fixed column is drawn as a dot.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.5]
        \begin{scope}
            \foreach \h in {0,1} {
                \foreach \x in {0,2,...,12} {
                    \filldraw[fill=blue!12,draw=blue!60!black,rounded corners=2pt]
                        (\x-0.32,\h-0.24) rectangle (\x+1.32,\h+0.24);
                }
            }
            \foreach \x in {0,...,13} \foreach \h in {0,1} \fill (\x,\h) circle (2.4pt);
            \draw[->] (-0.6,-1.2) -- (1.4,-1.2) node[right] {\small$\vec e_2$};
            \draw[->] (-1.2,-0.6) -- (-1.2,1.4) node[above] {\small$\vec e_3$};
            \node at (6.5,-2.2) {(a)};
        \end{scope}
        \begin{scope}[xshift=16.5cm]
            \foreach \h in {0,1} {
                \foreach \x in {0,12} {
                    \filldraw[fill=blue!12,draw=blue!60!black,rounded corners=2pt]
                        (\x-0.32,\h-0.24) rectangle (\x+1.32,\h+0.24);
                }
                \foreach \x in {3,5,7,9} {
                    \filldraw[fill=blue!12,draw=blue!60!black,rounded corners=2pt]
                        (\x-0.32,\h-0.24) rectangle (\x+1.32,\h+0.24);
                }
            }
            \foreach \x in {2,11} {
                \filldraw[fill=orange!35,draw=orange!70!black,rounded corners=2pt]
                    (\x-0.24,-0.32) rectangle (\x+0.24,1.32);
            }
            \foreach \x in {0,...,13} \foreach \h in {0,1} \fill (\x,\h) circle (2.4pt);
            \node[below] at (2,-0.4) {\small$u$};
            \node[below] at (11,-0.4) {\small$v$};
            \node at (6.5,-2.2) {(b)};
        \end{scope}
    \end{tikzpicture}
    \caption{A switch between two adjacent layers, drawn in the plane spanned by $\vec e_2$ and $\vec e_3$, in which each dot is a selected pair of a fixed column.
    (a)~In both layers, the column is covered by $x_1x_2$-oriented tetramers with the same offset.
    (b)~The switch inserts two $x_3x_1$-oriented tetramers (shaded), each spanning both layers, in the rows $u$ and $v$, and moves the tetramers between them by one unit.}
    \label{IV-high:fig:switch}
\end{figure}

\begin{lemma}
    \label{IV-high:lem:switch}
    There exist $c>0$ and $L_0\ge1$ such that the following holds for all $L_w\ge L_0$.
    Let $n,h\in\Z$, and let $W\subseteq\Z$ be a set of $L_w$ consecutive integers.
    Suppose that, in each of the layers $h$ and $h+1$, every vertex of $\set{2n,2n+1}\times W$ is covered by an $x_1x_2$-oriented tetramer whose $x_1$-coordinates are $\set{2n,2n+1}$, and that these tetramers have the same offset in both layers, in the sense that their lower $x_2$-coordinates have the same parity; the tetramers at the two ends of $W$ may extend beyond it.
    Then, there are at least $cL_w^2$ configurations obtained by the following operation: choose $u<v$ in $W$, and, in both layers, replace the tetramers covering the rows $u,\ldots,v$ of the column by two $x_3x_1$-oriented tetramers occupying the selected pair $\set{2n,2n+1}$ in the rows $u$ and $v$ of both layers, and by $x_1x_2$-oriented tetramers covering the rows $u+1,\ldots,v-1$.
    Each of these configurations agrees with the original one outside $\set{2n,2n+1}\times W\times\set{h,h+1}$, and its shifted energy exceeds the original one by at most $20a$.
    This bound holds whatever the configuration outside $\set{2n,2n+1}\times W\times\set{h,h+1}$, so that switches in disjoint windows can be combined, with their energy increases adding up.
    Moreover, the original configuration can be recovered from the new one and the positions of the two inserted tetramers.
\end{lemma}

\begin{proof}
    Let $o$ be the common parity of the lower $x_2$-coordinates of the tetramers in the window, so that they cover the pairs of rows $\set{x_2,x_2+1}$ with $x_2\equiv o\pmod2$.
    Choose $u$ in the first half of $W$ with $u\equiv o\pmod 2$, and $v$ in the second half with $v\equiv o+1\pmod 2$, both at distance at least $2$ from the ends of $W$; for $L_w$ large, there are at least $cL_w^2$ such pairs.
    Then, the rows $u,\ldots,v$ are covered by whole tetramers in both layers, and the number $v-u-1$ of rows strictly between $u$ and $v$ is even, so these rows can be covered by $(v-u-1)/2$ tetramers; hence, the operation is well defined, and it creates no vacancy.
    The indicators $D_2$ and $D_3$ change only at the eight vertices of the footprints of the two inserted tetramers.
    Consequently, the only energy terms that can increase are the twelve horizontal edge terms around the two footprints of each inserted tetramer and the eight edge terms around it for its own normal, whose total value is $2\cdot20\cdot a/2=20a$, whatever the configuration outside the window.
    Finally, the two inserted tetramers determine $u$ and $v$, and removing them and covering the rows $u,\ldots,v$ again by tetramers on the pairs of rows $\set{u,u+1},\ldots,\set{v-1,v}$ restores the original configuration in both layers.
\end{proof}

\section{Polymer representation}
\label{IV-high:sec:microgas}

We now represent the model with a fixed label as a gas of rare polymers in a background of independent monomer-dimer strips.
This representation is the starting point of the quantum analysis in Sections~\ref{IV-high:sec:tr-selected}--\ref{IV-high:sec:first}, and the local test $G$ introduced at the end of the section defines the restricted partition functions $Z_G$ that appear in~\eqref{IV-high:eq:goal-intro}.
The main results are the conditional independence of the strips given the rare defects (Lemma~\ref{IV-high:lem:conditional}), the resulting polymer expansion of the partition function (Lemma~\ref{IV-high:lem:micromasks}), lower bounds on the energies of polymers (Lemma~\ref{IV-high:lem:microenergies}), and the fact that the local test confines the configuration to polymers of bounded size, whose activities are small (Lemma~\ref{IV-high:lem:microgood}).

As in Section~\ref{IV-high:sec:defects}, we fix the normal $\vec e_3$ and the pairing $(1,0)$, that is, the label $s=(3,1,0)$; the constructions for the other labels are their images under lattice symmetries.
We identify each selected pair $\set{(2n,x_2,x_3),(2n+1,x_2,x_3)}$ with the point $(n,x_2,x_3)\in\Z^3$, and we call the set of selected pairs with a fixed first index $n$ the \textbf{strip} $n$; it is a copy of $\Z^2$ with coordinates $(x_2,x_3)$.
Throughout the rest of this part, $\poly(\beta)$ denotes a quantity bounded by $C(1+\beta)^C$, where $C$ may depend on $a$, $\mu$ and the fixed cutoffs and may change from line to line; subscripts indicate further dependencies of $C$.

\subsection{Open contacts and independent strips}

By Lemma~\ref{IV-high:lem:residual}, the weight of a configuration consists of the costs $\nu+2a$ of the vacancies and $10a$ of the transverse tetramers, corrected by the factor $e^{\beta a}$ for each vacant selected pair and each residual contact.
The residual contacts are the only interactions beyond the hard-core constraint, and we remove them by an expansion in the spirit of the random-cluster representation.
To describe the outcome, we sort the objects of a configuration as follows.
A \textbf{piece} of $\sigma$ is either a tetramer of $\sigma$, or a vacant selected pair, or a \textbf{single vacancy}, that is, a vacancy whose selected partner is not a vacancy.
The \textbf{ordinary} pieces are the $x_1x_2$-oriented tetramers whose $x_1$-coordinates form a selected pair, the $x_3x_1$-oriented tetramers with compatible footprints, and the vacant selected pairs; in a strip, they are dimers along $\vec e_2$, dimers along $\vec e_3$, and monomers, respectively.
All other pieces are \textbf{exceptional}: the $x_1x_2$-oriented tetramers of the wrong parity, the transverse tetramers with incompatible footprints, and the single vacancies.
By Lemma~\ref{IV-high:lem:residual}, the ordinary pieces have weights $1$, $t$ and $q$, and the exceptional ones have weights $1$, $t$ and $e^{-\beta(\nu+2a)}$, respectively, apart from the factors contributed by the residual contacts.

\begin{lemma}
    \label{IV-high:lem:conditional}
    Let $\P$ be a Gibbs measure or a periodic Gibbs measure on the torus of an even box.
    Given $\sigma$, declare each residual contact of $\sigma$ \textbf{open}, independently, with probability $1-e^{-\beta a}$.
    Condition on the configuration outside a finite region, including the tetramers crossing its boundary, on all exceptional pieces in the region, and on all open residual contacts together with the pieces at their endpoints.
    Then, in each strip, the selected pairs of the region that are not touched by the conditioned pieces carry a monomer-dimer configuration, in which dimers along $\vec e_2$, dimers along $\vec e_3$ and monomers have weights $1$, $t$ and $q$, respectively, subject only to the hard-core constraint; moreover, the configurations of different strips are independent.
\end{lemma}

\begin{proof}
    By Lemma~\ref{IV-high:lem:residual}, the weight of a configuration in the region is, up to a factor independent of it, the product of the weights of its pieces and of a factor $e^{\beta aJ_\xi}$ for each possible residual contact $\xi$, where $J_\xi\in\set{0,1}$ indicates that $\xi$ is present.
    Expanding $e^{\beta aJ_\xi}=1+(e^{\beta a}-1)J_\xi$ and summing over the subsets of residual contacts for which the second term is chosen, we obtain a joint law of $\sigma$ and a set of open residual contacts, in which, given $\sigma$, each present residual contact is open independently with probability $(e^{\beta a}-1)/e^{\beta a}=1-e^{-\beta a}$.
    In this joint law, a residual contact that is not open contributes the factor one, whatever the configuration is.
    Now, condition as in the statement.
    All unconditioned pieces in the region are ordinary, so they cover whole selected pairs.
    Consequently, a selected pair touched by a conditioned piece is covered by conditioned pieces only: any of its vertices not covered by a conditioned piece would have to be a single vacancy, which is itself conditioned.
    The remaining selected pairs are therefore covered by ordinary pieces, with weights $1$, $t$ and $q$ and without any further interaction, since the residual contacts that are not open contribute one; this is the claimed monomer-dimer law.
    Finally, dimers along $\vec e_2$ and $\vec e_3$ lie within a strip, so the hard-core constraint does not couple different strips.
\end{proof}

\subsection{Polymers}

To expand the partition function itself, we group the residual contacts according to the two pieces at their endpoints.
If $J\ge1$ residual contacts join the same two pieces, we expand the corresponding factor as $e^{\beta aJ}=1+(e^{\beta aJ}-1)$, and we say that the two pieces are \textbf{joined} when the second term is chosen; in the coupling of Lemma~\ref{IV-high:lem:conditional}, this is the event that at least one of these $J$ residual contacts is open.
All residual contacts involve vertices of $\cU$, so joined pieces are always vacant selected pairs, single vacancies or transverse tetramers.
A piece is \textbf{retained} if it is exceptional or joined to another piece, and two retained pieces are \textbf{linked} if they touch a common selected pair or are joined.
A \textbf{polymer} $P$ is a finite set of retained pieces that is connected under linking; its \textbf{support} $S(P)$ is the set of selected pairs touched by its pieces, and its \textbf{weight} $w(P)$ is the product of the weights of its pieces and of the factors $e^{\beta aJ}-1$ of its joined pairs of pieces.
As in the proof of Lemma~\ref{IV-high:lem:conditional}, every selected pair in $S(P)$ is covered by pieces of $P$, because a piece using only one vertex of a selected pair forces the other vertex to be covered by an exceptional piece.
Accordingly, an abstract polymer is required to cover its support in this way, to be connected under linking, to contain only ordinary pieces that are joined to other pieces of it, and to contain only single vacancies whose selected partners are covered by tetramers of it.

\begin{lemma}
    \label{IV-high:lem:micromasks}
    For every even box $\Lambda$,
    \begin{equation}
        \label{IV-high:eq:polymer-expansion}
        Z^\per_\Lambda=\sum_{\set{P_1,\ldots,P_l}}\prod_{j=1}^lw(P_j)\prod_n Z_{\mathrm{match}}\parentheses[\Big]{\Gamma_n\setminus\bigcup_{j=1}^lS_n(P_j)},
    \end{equation}
    where the sum runs over the unordered collections of polymers on the torus of $\Lambda$ with pairwise disjoint supports, $\Gamma_n$ is the strip $n$ of the torus, $S_n(P)\coloneqq\set{(x_2,x_3):(n,x_2,x_3)\in S(P)}$, and $Z_{\mathrm{match}}(\Gamma)$ is the partition function of the monomer-dimer model on a subgraph $\Gamma$ of a strip with weights $1$, $t$ and $q$ for dimers along $\vec e_2$, dimers along $\vec e_3$ and monomers.
    The same identity holds for the partition function restricted to configurations whose polymers all belong to a prescribed class of polymers, with the sum restricted to that class, and for the partition functions of a finite region with fixed exterior.
\end{lemma}

\begin{proof}
    Expand the factors of the grouped residual contacts as above.
    Given a configuration and a choice of joined pairs of pieces, the retained pieces decompose uniquely into polymers, whose supports are disjoint since they are not linked.
    All other pieces are ordinary and not joined to any piece, so they form monomer-dimer configurations of the strips on the complement of the supports, and the residual contacts between them or with the polymers contribute the factor one.
    Conversely, a collection of polymers with disjoint supports and monomer-dimer configurations on the complement determine the configuration and the joined pairs, so the map is a bijection; note that two single vacancies of distinct polymers cannot lie in the same selected pair, since that pair would then be vacant.
    Finally, the weights of the vacant selected pairs account for the factors $e^{\beta a}$ in Lemma~\ref{IV-high:lem:residual}, so that the weights agree.
    The restricted and finite-volume versions follow in the same way, fixing the tetramers crossing the boundary of the region and removing the selected pairs they touch.
\end{proof}

For a finite polymer $P$, let $\cU(P)$ be the set of vertices of its pieces that lie in $\cU$, and let $N_{\mathrm{vac}}(P)$ be the number of its vacancies.
As for the defect components of Section~\ref{IV-high:sec:defects}, we define the \textbf{energy} $E(P)$ as the sum of the energy terms~\eqref{IV-high:energy} evaluated with the indicators of the pieces of $P$ on the vertices they cover, and with $D_3=1$ and $D_1=D_2=0$ on all other vertices.
Summing the weight over all choices of joined pairs among fixed pieces, before imposing connectivity, reproduces the factors $e^{\beta aJ}$ and hence the weight $e^{-\beta E(P)}$; therefore, the sum of $w(P)$ over the choices of joined pairs with fixed pieces is at most $e^{-\beta E(P)}$.
The following lemma shows that polymers are much rarer than the cheapest excitations, and it records their effect on the strips, which is what the quantum analysis of Sections~\ref{IV-high:sec:tr-selected}--\ref{IV-high:sec:neutral} keeps track of.
For a polymer $P$ and a strip $n$, the \textbf{strip charge} of $P$ is
\begin{equation}
    m_n(P)\coloneqq\sum_{(x_2,x_3)\in S_n(P)}(-1)^{x_2+x_3}.
\end{equation}

\begin{lemma}
    \label{IV-high:lem:microenergies}
    Every finite polymer $P$ satisfies the following.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:micro-16} $E(P)\ge16a$, and, if $P$ contains a vacancy, $E(P)\ge\alpha+7a$.
        \item \label{IV-high:itm:micro-iso} $E(P)\ge3a\abs{\cU(P)}^{2/3}+(\nu-a)N_{\mathrm{vac}}(P)$; the same bound holds for the energy of every finite set of defect components.
        \item \label{IV-high:itm:micro-charge} For every $n$, the strip charge $m_n(P)$ equals the sum of $(-1)^{x_2+x_3}$ over the vacancies of $P$ in the plane $\set{x_1=2n}$, and also over those in the plane $\set{x_1=2n+1}$.
        In particular, a polymer without vacancies has zero charge in every strip, and $N_{\mathrm{vac}}(P)\ge2\sum_n\abs{m_n(P)}$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    We start with~\ref{IV-high:itm:micro-charge}.
    In each of the planes $\set{x_1=2n}$ and $\set{x_1=2n+1}$, every $x_1x_2$- or $x_3x_1$-oriented tetramer of $P$ covers two adjacent vertices, and every $x_2x_3$-oriented tetramer in that plane covers two pairs of adjacent vertices.
    Hence, the vertices of the plane whose selected pairs lie in $S_n(P)$ are covered by pairs of adjacent vertices, each contributing zero to the alternating sum, and by vacancies, which proves~\ref{IV-high:itm:micro-charge}; it also shows that the number of vacancies of $P$ in each strip is even.

    For~\ref{IV-high:itm:micro-16}, consider a row along $\vec e_1$ meeting $S(P)$, and a maximal interval of selected pairs of $S(P)$ in this row.
    The leftmost vertex of this interval lies in $\cU$: otherwise, it would be covered by an $x_1x_2$-oriented tetramer of $P$, which has the wrong parity since ordinary $x_1x_2$-oriented tetramers are never retained, and which would therefore also touch the selected pair to the left, contradicting maximality.
    By the same argument, the rightmost vertex lies in $\cU$, so every row meeting $S(P)$ contains at least two vertices of $\cU(P)$.
    Suppose first that $P$ has no vacancy.
    Then, these vertices are covered by transverse tetramers, and a single transverse tetramer cannot provide them: an $x_2x_3$-oriented tetramer covers a single vertex in each row it meets, an $x_3x_1$-oriented tetramer of the wrong offset cannot cover the extreme vertex of an interval of selected pairs, and an $x_3x_1$-oriented tetramer with compatible footprints is ordinary and must be joined to another piece.
    Hence, $P$ contains two transverse tetramers, and $E(P)\ge16a$ by Lemma~\ref{IV-high:lem:energy-groups}\ref{IV-high:itm:energy-two}.
    Suppose next that $P$ contains vacancies, whose number is even by~\ref{IV-high:itm:micro-charge}.
    If there are exactly two and no transverse tetramer, then only one row meets $S(P)$, since each row contains two vertices of $\cU(P)$; this excludes tetramers of the wrong parity, which meet two rows, so $P$ consists of a single vacant selected pair, which is ordinary and cannot form a polymer on its own.
    Therefore, $P$ contains either at least four vacancies or a transverse tetramer and at least two vacancies, and Lemma~\ref{IV-high:lem:energy-groups} gives
    \begin{equation}
        E(P)\ge\min\set{4\nu+4a,\,2\nu+10a}=2\nu+10a=\alpha+7a,
    \end{equation}
    where we used $2\nu\ge7a$.

    For~\ref{IV-high:itm:micro-iso}, every edge of $\Z^3$ with exactly one endpoint in $\cU(P)$ carries an energy term equal to $a/2$, except possibly the edges parallel to $\vec e_3$ at a vacancy, of which there are at most two per vacancy.
    By the edge-isoperimetric inequality in $\Z^3$, there are at least $6\abs{\cU(P)}^{2/3}$ such edges, which gives $E(P)\ge3a\abs{\cU(P)}^{2/3}-aN_{\mathrm{vac}}(P)+\nu N_{\mathrm{vac}}(P)$.
    The same argument applies to a finite set of defect components.
\end{proof}

\subsection{The local test}

We now introduce the local test $G$ that selects the label $s$ in the restricted partition functions $Z_G$.
It is designed to be checkable on a single block, so that reflection positivity applies to it, and to force every polymer to be small.
Choose a large constant $E_G$ and then a fixed integer $k_0$ with $3a(k_0+1)^{2/3}>E_G+2$.
Take an even integer $L_{\mathrm{odd}}\asymp(1+\beta)^2$, with a constant large enough for the construction of Section~\ref{IV-high:sec:microfinite}, and put $r_G\coloneqq100(k_0+1)L_{\mathrm{odd}}$.
Let $Q$ be a box with even side lengths larger than $4r_G$, whose faces perpendicular to $\vec e_1$ lie between selected pairs.
The \textbf{local test} $G(Q)$ is the $Q$-local event that the following two conditions hold.
\begin{enumerate}[label=(\roman*)]
    \item \label{IV-high:itm:test-U} Every cube of side $2r_G$ meets at most $k_0$ vertices of $\cU$ in $Q$.
    \item \label{IV-high:itm:test-runs} No row in $Q$ contains more than $L_{\mathrm{odd}}$ consecutive vertices covered by $x_1x_2$-oriented tetramers of the wrong parity.
\end{enumerate}
The test depends only on the configuration, not on the open contacts, and it commutes with the reflections of the grid of $Q$, in the sense that $\tau G(Q)=G(\tau Q)$ for $\tau\in T^Q$, because these reflections map selected pairs to selected pairs.
For a box $\Lambda$ of which $Q$ is a block, we write
\begin{equation}
    Z_G\coloneqq Z^\per_\Lambda\parentheses[\Big]{\bigcap_{\tau\in T^Q_\Lambda}G(\tau Q)}
\end{equation}
for the partition function restricted to the configurations in which every block passes the test.
For the other labels, the test and the grid are transformed by the corresponding lattice symmetry, including a translation by $\vec e_1$ when the parity changes.

\begin{lemma}
    \label{IV-high:lem:microgood}
    Let $\Lambda$ be a box of which $Q$ is a block.
    In every configuration in which all blocks pass the test, and for every choice of joined pairs, every polymer $P$ satisfies
    \begin{equation}
        \label{IV-high:eq:microcut}
        \abs{\cU(P)}\le8k_0,\qquad\text{and every row contains at most $2L_{\mathrm{odd}}$ consecutive vertices of $P$ outside $\cU$.}
    \end{equation}
    Consequently, $Z_G\le Z_{\mathrm{cut}}$, where $Z_{\mathrm{cut}}$ denotes the right-hand side of~\eqref{IV-high:eq:polymer-expansion} restricted to polymers satisfying~\eqref{IV-high:eq:microcut}.
    Such a polymer has extent at most $Ck_0$ along $\vec e_2$ and $\vec e_3$, its extent along $\vec e_1$ and its number of pieces are at most $C_{k_0}L_{\mathrm{odd}}$, and at most $\poly(\beta)$ such polymers touch a given selected pair.
    Moreover, for every $d\ge0$ and every selected pair $v$,
    \begin{align}
        \sum_{P:\,v\in S(P)}(1+\abs{S(P)})^dw(P)
        &\le\poly_{d}(\beta)e^{-16a\beta},\\
        \sum_{P:\,v\in S(P),\ N_{\mathrm{vac}}(P)>0}(1+\abs{S(P)})^dw(P)
        &\le\poly_{d}(\beta)\,qe^{-7a\beta},
    \end{align}
    where the sums run over polymers satisfying~\eqref{IV-high:eq:microcut}.
    Finally, in every strip whose selected pairs contain no vertex of $\cU(P)$, the set $S_n(P)$ is a union of pairs of selected pairs adjacent along $\vec e_2$, so removing it from the strip amounts to imposing dimers along $\vec e_2$ there, with weight one.
\end{lemma}

\begin{proof}
    In a configuration in which all blocks pass the test, a cube of side $2r_G$ meets at most eight blocks, and every row contains at most $2L_{\mathrm{odd}}$ consecutive vertices covered by $x_1x_2$-oriented tetramers of the wrong parity, since such a run meets at most two blocks.
    Consider a polymer $P$.
    By the proof of Lemma~\ref{IV-high:lem:microenergies}, in every row meeting $S(P)$, the vertices of $P$ form intervals whose extreme vertices lie in $\cU$, and the vertices of $P$ outside $\cU$ are covered by $x_1x_2$-oriented tetramers of the wrong parity; hence, every vertex of $P$ lies within distance $2L_{\mathrm{odd}}+1$ of a vertex of $\cU(P)$ in its row.
    This also holds for a row winding around the torus, because a run of tetramers of the wrong parity around the whole torus is excluded.
    Since the vertices of $P$ are connected by nearest-neighbor steps, assigning to each of them a nearby vertex of $\cU(P)$ shows that $\cU(P)$ is connected with respect to steps of length at most $4L_{\mathrm{odd}}+3$.
    If $\abs{\cU(P)}>8k_0$, some connected subset of $8k_0+1$ of its vertices would have diameter at most $8k_0(4L_{\mathrm{odd}}+3)<r_G$ and would therefore lie in a cube of side $2r_G$, which meets at most eight blocks and hence at most $8k_0$ vertices of $\cU$, a contradiction.
    The same argument in the periodic lift excludes polymers winding around the torus, which would contain infinitely many vertices of $\cU$ in the lift.
    This proves~\eqref{IV-high:eq:microcut}, and the inequality $Z_G\le Z_{\mathrm{cut}}$ follows from Lemma~\ref{IV-high:lem:micromasks}.

    The bounds on the extents and on the number of pieces follow from~\eqref{IV-high:eq:microcut}: every row meeting $S(P)$ contains at least two vertices of $\cU(P)$, so at most $4k_0$ rows meet $S(P)$, and the projection of $S(P)$ along $\vec e_1$ is connected.
    To count the polymers touching a given selected pair, note that a polymer is determined by the positions of the vertices of $\cU(P)$, its transverse tetramers, its vacancies and its joined pairs, all of bounded number and within distance $Ck_0L_{\mathrm{odd}}$, together with its $x_1x_2$-oriented tetramers of the wrong parity.
    The latter are determined by the former: in each row, the vertices outside $\cU$ are covered by pairs of consecutive vertices, which are determined on each finite interval between vertices of $\cU(P)$ and, outside $P$, are selected pairs; and, at each boundary between selected pairs, the resulting runs along $\vec e_2$ of tetramers of the wrong parity can be paired into tetramers in at most one way.
    Hence, at most $\poly(\beta)$ polymers touch a given selected pair, and the two sums are bounded by Lemma~\ref{IV-high:lem:microenergies}\ref{IV-high:itm:micro-16} and the bound $e^{-\beta E(P)}$ on the weights summed over the joined pairs.
    Finally, in a strip without vertices of $\cU(P)$, the vertices of $P$ are covered by tetramers of the wrong parity, which cover pairs of selected pairs adjacent along $\vec e_2$.
\end{proof}

\section{Alignment of the layers}
\label{IV-high:sec:microfinite}

We now make the mechanism of order by disorder from Section~\ref{IV-high:sec:road} rigorous on large cubic tori, before any comparison with a quantum spin system.
The main result of this section, Proposition~\ref{IV-high:prop:directcube}, states that, on the torus of a cube whose side is exponentially large in $\beta$, all layers share one label outside an event of probability at most $e^{-R_0\beta}$, and that each of the twelve labels is selected with probability close to $1/12$.
Its consequence, Corollary~\ref{IV-high:cor:microrp}, is the lower bound in~\eqref{IV-high:eq:goal-intro} on all smaller tori.
The proof combines two estimates.
Within each layer, the chessboard estimate and the results of Section~\ref{IV-high:sec:defects} show that the layer has a well-defined pairing and that its defects are as sparse as their energies suggest (Lemma~\ref{IV-high:lem:microftlocal}).
Between layers, the switches of Lemma~\ref{IV-high:lem:switch} show that a change of label between adjacent layers is unlikely, at a rate proportional to the area of the interface (Lemma~\ref{IV-high:lem:microftrepair}).

\subsection{Scales and main results}

The argument involves a hierarchy of parameters, which we fix now.
Let $0<\eps<a/4$ and an error exponent $R_0>0$ be fixed, and let $B_1>B_0>12a$ be rates such that $B_0$ exceeds by at least one the exponential rates of the side lengths of the blocks used in Section~\ref{IV-high:sec:first}.
We use an even length $M$ with
\begin{equation}
    e^{B_0\beta}\le M\le e^{B_1\beta},
\end{equation}
which is divisible, with even quotients, by the side lengths of the blocks and by the lengths of the rectangles used below and in Section~\ref{IV-high:sec:first}; this is possible because all these lengths are powers of two up to fixed factors, which are chosen before $\beta$.
In the local test $G$ of Section~\ref{IV-high:sec:microgas}, we take $E_G>3B_1+R_0+10$, and we choose $k_0$ and the constant in $L_{\mathrm{odd}}\asymp(1+\beta)^2$ large enough for the arguments below.
Finally, we fix an integer $n_*\ge1$ and consider the tori of the boxes with side lengths $n_1M$, $n_2M$ and $n_3M$, where $n_1,n_2,n_3\in\set{1,\ldots,n_*}$; unless stated otherwise, probabilities refer to the periodic Gibbs measures on these tori.
Since such a torus has at most $n_*^3e^{3B_1\beta}$ vertices, a union bound over positions costs at most a factor $e^{3B_1\beta+O(1)}$.

Next, we define the events that express that a cube follows a label.
For a cube $Q$ of side $M$ and a label $s$, let $h_s(Q)$ be the fraction of vertices of $Q$ that are covered by tetramers preferred for $s$, including tetramers crossing the boundary of $Q$, and let
\begin{equation}
    \cH_s(Q)\coloneqq\set[\big]{h_s(Q)\ge1-\beta^{-3}\text{ and }h_s(Q)-h_{s'}(Q)>\beta^{-3}\text{ for every label }s'\ne s};
\end{equation}
these events are mutually exclusive for different labels.
We also keep track of the densities of the different kinds of defects, with the thresholds
\begin{equation}
    \label{IV-high:eq:thresholds}
    d_*\coloneqq e^{-(10a-\eps)\beta},\qquad
    v_*\coloneqq e^{-(\min\set{\alpha,16a}-\eps)\beta},\qquad
    b_*\coloneqq e^{-(16a-\eps)\beta},
\end{equation}
whose exponents are the energies in Proposition~\ref{IV-high:prop:geom}, reduced by $\eps$.
Let $\cD_s(Q)$ be the event that, with respect to the label $s$, the vertices of $Q$ that are not covered by preferred tetramers have density at most $d_*$, the vacancies have density at most $v_*$, the vertices covered by exceptional tetramers have density at most $b_*$, and the residual contacts on edges of $Q$ number at most $b_*\abs{Q}$.
All these events are $Q$-local and invariant under the reflections of $Q$ in its midplanes.

\begin{proposition}
    \label{IV-high:prop:directcube}
    For all sufficiently large $\beta$, the following holds on the torus of a cube of side $M$.
    Outside an event of probability at most $e^{-R_0\beta}$, there is a label $s$ such that
    \begin{enumerate}[label=(\alph*)]
        \item every block of the grid of the local test for $s$ passes the test,
        \item every cube of side $M$, at any position, satisfies $\cH_s\cap\cD_s$, and
        \item for every other label $s'$, some block fails the local test for $s'$, and no cube of side $M$ satisfies $\cH_{s'}$.
    \end{enumerate}
    In addition, the single-layer estimates of Lemma~\ref{IV-high:lem:microftlocal} below hold with the label $s$ in every layer.
    Finally, for every label $s$, the probability that every block passes the local test for $s$ is $1/12+O(e^{-R_0\beta})$.
\end{proposition}

For a label $s$ and a box $\Lambda$ tiled by blocks of the local test for $s$, we write $Z_{G,s}$ for the partition function on the torus of $\Lambda$ restricted to the configurations in which every block passes this test; thus, $Z_{G,s}=Z_G$ of Section~\ref{IV-high:sec:microgas} for $s=(3,1,0)$.

\begin{corollary}
    \label{IV-high:cor:microrp}
    Let $s$ be a label, and let $\Lambda$ be a box with side lengths at most $M$, tiled by an even number of blocks of the local test for $s$ along each axis, such that $M$ divided by each side length of these blocks is even.
    Then, for all sufficiently large $\beta$,
    \begin{equation}
        \label{IV-high:eq:cubefold}
        \log Z_{G,s}\ge\psi\abs{\Lambda}-(\log24)\abs{\Lambda}/M^3.
    \end{equation}
\end{corollary}

\begin{proof}
    By Proposition~\ref{IV-high:prop:directcube}, on the torus of the cube of side $M$, every block passes the local test for $s$ with probability at least $1/12-O(e^{-R_0\beta})\ge1/24$, so the restricted partition function of this torus is at least $e^{\psi M^3}/24$ by Lemma~\ref{IV-high:lem:chess}\ref{IV-high:itm:chess-monotone}.
    The restriction is the dissemination of the test over the grid of its blocks, so, by Lemma~\ref{IV-high:lem:chess}\ref{IV-high:itm:chess-monotone} again, its logarithm per unit volume is nonincreasing in the even block counts.
    The block counts of the cube are at least as large as those of $\Lambda$, and~\eqref{IV-high:eq:cubefold} follows.
\end{proof}

The proof of Corollary~\ref{IV-high:cor:microrp} passes from the unrestricted cube to a restricted and possibly much thinner torus, without assigning any probability to a label on the latter.
A common pressure for the restrictions to different labels on rectangular tori is only established after the quantum analysis, in Section~\ref{IV-high:sec:larger-tori}.

\subsection{Estimates within the layers}

We first show that, outside an event of tiny probability, every layer of one of our tori has a pairing, and that its defects are as sparse as the energies of Proposition~\ref{IV-high:prop:geom} suggest.
The planar estimate of Proposition~\ref{IV-high:prop:sticks} enters here: it forces sticks to divide all thin rectangles of a suitable size, and these sticks provide the cuts that Proposition~\ref{IV-high:prop:geom} requires.
In the following lemma, all notions in a layer refer to the label of that layer, as in Section~\ref{IV-high:sec:defects}.

\begin{lemma}
    \label{IV-high:lem:microftlocal}
    For all sufficiently large $\beta$, on the torus of every box with side lengths $n_1M$, $n_2M$ and $n_3M$, there is an event of probability at least $1-e^{-(R_0+1)\beta}$ on which there are a common normal, say $\vec e_3$, and a label $s_h=(3,j_h,p_h)$ for each layer $h$, with the following properties.
    \begin{enumerate}[label=(\roman*)]
        \item \label{IV-high:itm:ftlocal-test} In each layer $h$, no row parallel to $\vec e_{j_h}$ contains more than $L_{\mathrm{odd}}$ consecutive vertices covered by $x_1x_2$-oriented tetramers of the wrong parity, and every cube of side $2r_G$ contains at most $k_0$ vertices of $\cU$.
        \item \label{IV-high:itm:ftlocal-density} In every square of side $M/2$ in every layer $h$, the fraction of vertices not covered by tetramers preferred for $s_h$ is at most $d_*$.
        Moreover, for every two adjacent layers $h$ and $h+1$ and every square of side $M/2$ in the plane, the transverse tetramers meeting both layers with a footprint incompatible with $s_h$ or $s_{h+1}$, counted with the numbers of vertices of their footprints in the square, number at most $(M/2)^2b_*$, and so do the edges parallel to $\vec e_3$ over the square that join two distinct transverse tetramers.
        \item \label{IV-high:itm:ftlocal-vacancies} In every square of side $M/2$ in every layer $h$, the vacancies and the vertices covered by exceptional tetramers have densities at most $v_*$ and $b_*$, respectively, and the residual contacts on edges incident to vertices of the square number at most $(M/2)^2b_*$.
        \item \label{IV-high:itm:ftlocal-competing} In every square of side $M$ in every layer $h$, every label $s'\ne s_h$ with normal $\vec e_3$ has preferred tetramers covering a fraction at most $1-c/(1+\beta)^2$ of the vertices.
    \end{enumerate}
    The squares in these statements may have any position, and the labels $s_h$ are determined by the configuration; no sequence of labels is prescribed.
\end{lemma}

\begin{proof}
    We first find the common normal and bound the defect components, then use sticks to find the pairing of each layer, then bound the densities of defects through witnesses, and finally compare with the competing labels; each of these four parts of the argument fails on an event of probability at most $e^{-(R_0+3)\beta}$.

    To find the common normal, let $k$ be a fixed integer with $c_0k>3B_1+R_0+4$, where $c_0$ is the constant of Lemma~\ref{IV-high:lem:badcubes}.
    By that lemma and the bound $C^l$ on the number of $*$-connected sets of $l$ cubes containing a given cube, the probability that some $*$-component of bad cubes has at least $k$ cubes is at most $e^{3B_1\beta+O(1)}(Ce^{-c_0\beta})^k\le e^{-(R_0+3)\beta}$.
    By the same lemma and a binomial sum, the probability that at least $\abs{\Lambda}/(2k^3)$ cubes are bad is even smaller.
    Outside these events, every $*$-component of bad cubes has a lift to the periodic cover that does not wind around the torus and an enclosing box of side at most $k$, and these boxes cover at most half of the torus.
    By Lemma~\ref{IV-high:lem:directboxes}, the good cubes outside these boxes form a single component, whose cubes have a common normal, say $\vec e_3$, and every component of its complement lies in one of the boxes.
    A vertex of $\cU$ belongs to no good cube with normal $\vec e_3$, and adjacent vertices of $\cU$ are lower vertices of adjacent cubes; consequently, every component of $\cU$ has diameter at most $d_{\max}\coloneqq k$.
    The argument is the same for each of the three possible normals.

    Next, we use sticks to find the pairing of each layer.
    Let $K_0\coloneqq d_{\max}+2$; since the components of $\cU$ have diameter at most $d_{\max}$, every rectangle in every layer is $K_0$-dense.
    Let $d_0$ and $C$ be the constants of Proposition~\ref{IV-high:prop:sticks} for this $K_0$, take a width $w_0\asymp(1+\beta)^2$ and a length $\ell_0\asymp1/r_0$, both powers of two, with constants such that $d_0^{-1}\le w_0\le\ell_0\le d_0/r_0$, and fix a large power of two $N_1$.
    Consider a finite family of rectangles leading from $w_0\times\ell_0$ to $\ell_0\times w_0$, in which successive rectangles differ in one side only, by a factor at most $1+1/N_1$, and whose areas lie between $w_0\ell_0/2$ and $2w_0\ell_0$; between two consecutive powers of two $2^m$ and $2^{m+1}$, we use the lengths $(N_1+i)2^m/N_1$ with $0\le i\le N_1$, increasing and decreasing the two sides alternately.
    By our choice of $M$, all these lengths divide $M$ with even quotients.
    For each rectangle $R$ of the family, let $S\subseteq R$ be the concentric rectangle whose sides are smaller by a fixed fraction that is allowed in Proposition~\ref{IV-high:prop:sticks} and larger than $2/N_1$.
    By Proposition~\ref{IV-high:prop:sticks} with $N=M$, the chessboard seminorm of the event $A_{R,S}$ on our tori is at most $\exp\set{(-r_0/64+C(1+\beta)/M)\abs{R}}\le e^{-c\beta^2}$, since $(1+\beta)/M=o(r_0)$ and $r_0\abs{R}\asymp w_0$.
    Hence, by Lemma~\ref{IV-high:lem:chess}\ref{IV-high:itm:chess-finite} and a union bound over the rectangles of the family, their positions and the layers, outside an event of probability at most $e^{-(R_0+3)\beta}$, every rectangle of the family, at every position, is properly divided, together with its inner rectangle, by a stick.
    Two such sticks of perpendicular directions, in rectangles of the same shape at neighboring positions or of successive shapes at the same position, would cross in the interiors of the rectangles; this is impossible, since perpendicular sticks never meet (see Appendix~\ref{IV-high:sec:count}).
    Hence, the dividing sticks have a common direction in each layer; to fix ideas, suppose that it is $\vec e_2$ in the layer $h$, and consider the rectangles of width $w_0$ along $\vec e_1$ and length $\ell_0$ along $\vec e_2$, each of which is divided by a stick parallel to $\vec e_2$.

    Suppose that two such sticks, in rectangles at the same or neighboring positions, lie at $x_1$-coordinates of different parities.
    In each of the at least $\ell_0/2$ rows that both sticks cross, no tetramer crosses the two sticks, and the number of vertices between them is odd; since $x_1x_2$-oriented tetramers cover pairs of consecutive vertices of a row, each of these rows contains a vertex of $\cU$ between the two sticks.
    These vertices lie in a rectangle of area $O(w_0\ell_0)$, and, since the components of $\cU$ have diameter at most $d_{\max}$, we can select $c\ell_0$ of them in distinct defect components, each of which has energy at least $3a$ by Lemma~\ref{IV-high:lem:microenergies}\ref{IV-high:itm:micro-iso}.
    There are at most $(Cw_0)^{c\ell_0}$ choices for the positions of the selected vertices and boundedly many defect components through each, so, by Lemma~\ref{IV-high:lem:gridenergy}, such a pair of sticks occurs at given positions with probability at most $e^{-c'\beta\ell_0}$.
    Since $\ell_0$ is exponentially large in $\beta$, a union bound over the positions shows that, outside an event of probability at most $e^{-(R_0+3)\beta}$, the dividing sticks of each layer $h$ lie at $x_1$-coordinates of a single parity $p_h$.
    Since the tiles on the two sides of a stick parallel to $\vec e_2$ have the same first parity, the tiles crossed by the rows near these sticks occupy the pairs $\set{2n+p_h,2n+p_h+1}$, and we set $s_h\coloneqq(3,1,p_h)$.
    Moving the rectangles by $2w_0$ along $\vec e_1$ shows that every row of the layer has cuts, with respect to $s_h$, on both sides of every vertex within distance $Cw_0\le C(1+\beta)^2$.
    A run of consecutive vertices covered by tetramers of the wrong parity lies between two consecutive cuts, so its length is at most $C(1+\beta)^2\le L_{\mathrm{odd}}$ once the constant in $L_{\mathrm{odd}}$ is large enough; this is the first assertion of~\ref{IV-high:itm:ftlocal-test}.

    For the second assertion of~\ref{IV-high:itm:ftlocal-test}, suppose that a cube of side $2r_G$ contains $k_0+1$ vertices of $\cU$, and consider the defect components containing them, each counted once.
    By Lemma~\ref{IV-high:lem:microenergies}\ref{IV-high:itm:micro-iso} and the concavity of $x\mapsto x^{2/3}$, their total energy is at least $3a(k_0+1)^{2/3}>E_G+2$.
    There are at most $\poly(\beta)$ possible sets of such components, and Lemma~\ref{IV-high:lem:gridenergy} with a fine enough grid bounds the probability of each by $e^{-(E_G+1)\beta}$; as $E_G>3B_1+R_0+10$, the union bound over the positions of the cube leaves a probability of at most $e^{-(R_0+3)\beta}$.

    We now prove~\ref{IV-high:itm:ftlocal-density} and~\ref{IV-high:itm:ftlocal-vacancies} with the witnesses of Proposition~\ref{IV-high:prop:geom}, applied with the labels of the layers, with the distance $d_{\mathrm{cut}}=C(1+\beta)^2$ between cuts obtained from the sticks, and with the bound $d_{\max}$ on the diameters of the components of $\cU$.
    By that proposition, each of the following occurrences at a vertex is witnessed by a set of at most four defect components within distance $\poly(\beta)$ of it: a vertex not covered by a preferred tetramer, with energy at least $10a$; a vacancy, with energy at least $\min\set{\alpha,16a}$; a vertex covered by an exceptional tetramer, by a transverse tetramer with an incompatible footprint in one of the two layers it meets, or by a transverse tetramer adjacent to another one, and a residual contact, each with energy at least $16a$.
    For each kind of occurrence, let $E$ be the corresponding energy and $w\coloneqq e^{-(E-\eps)\beta}$ the corresponding threshold among~\eqref{IV-high:eq:thresholds}.
    If a square of side $M/2$ contains more than $(M/2)^2w$ occurrences, we can select, greedily, $l\coloneqq\floor{(M/2)^2w/\poly(\beta)}$ of them whose witnessing sets lie in disjoint neighborhoods, for a large enough polynomial, which also accounts for the bounded number of occurrences attached to each vertex.
    There are at most $(e(M/2)^2/l)^l\poly(\beta)^l$ choices for the positions and the witnessing sets, and, by Lemma~\ref{IV-high:lem:gridenergy}, all the chosen witnessing sets are present with probability at most $e^{-\beta(E-\eps/3)l}$.
    Hence, such a square occurs at a given position with probability at most $(\poly(\beta)e^{-2\eps\beta/3})^l\le e^{-\eps\beta l/3}$.
    Since $E\le16a<2B_0$, the number $l$ is exponentially large in $\beta$, and the union bound over the positions of the square, the layers and the possible labels leaves a probability of at most $e^{-(R_0+3)\beta}$.
    This proves~\ref{IV-high:itm:ftlocal-density} and~\ref{IV-high:itm:ftlocal-vacancies}.

    Finally, we compare with the competing labels.
    Every square of side $M$ in the layer $h$ contains at least $cM^2/(w_0\ell_0)$ disjoint rectangles of width $w_0$ and length $\ell_0$, each properly divided by a stick parallel to $\vec e_2$.
    The tiles on the two sides of such a stick have different second parities, so each of these rectangles contains at least $c'\ell_0$ vertices covered by tiles of each second parity.
    For a label $(3,2,p')$, whose preferred tetramers pair the rows along $\vec e_2$, the tiles of second parity $1-p'$ are not preferred, so this label misses at least $c'\ell_0$ vertices in each rectangle, hence a fraction at least $c/w_0\ge c/(1+\beta)^2$ of the square.
    The tetramers preferred for the remaining label $(3,1,1-p_h)$ are disjoint from those preferred for $s_h$, which cover a fraction at least $1-d_*$ of each of the four squares of side $M/2$ that tile the square, by~\ref{IV-high:itm:ftlocal-density}.
    This proves~\ref{IV-high:itm:ftlocal-competing}, and collecting the exceptional events of the four parts of the argument proves the lemma.
\end{proof}

\subsection{Interfaces between layers}

We now show that adjacent layers share their labels.
The following lemma compares the partition function restricted to a prescribed sequence of labels with changes against the unrestricted one; it is the quantitative form of the entropic advantage of aligned layers described in Section~\ref{IV-high:sec:road}.

\begin{lemma}
    \label{IV-high:lem:microftrepair}
    Fix $\eta$ with $\eps<\eta<a$.
    There exists $c>0$ such that the following holds for all sufficiently large $\beta$.
    Consider the torus of a box with base $M\times M$ and height $nM$, where $1\le n\le n_*$, and a cyclic sequence $S=(s_h)$ of labels with normal $\vec e_3$, indexed by the layers, with $k\ge1$ changes, that is, $k$ indices $h$ with $s_h\ne s_{h+1}$.
    Let $Z_S$ be the partition function restricted to the configurations that satisfy the bounds of Lemma~\ref{IV-high:lem:microftlocal}\ref{IV-high:itm:ftlocal-density} for the labels $s_h$ on the squares of a fixed grid of side $M/2$.
    Then,
    \begin{equation}
        Z_S\le Z^\per\exp[-ckM^2te^{-\eta\beta}],
    \end{equation}
    where $Z^\per$ is the unrestricted partition function of the torus.
\end{lemma}

\begin{proof}
    From each configuration counted in $Z_S$, we construct many configurations counted in $Z^\per$: we decouple the layers at the changes of labels, translate the resulting runs of layers independently, and insert switches wherever two layers that face each other across a former change happen to match.
    Let $L_w$ be a power of two dividing $M$ with $L_w\asymp e^{(10a-\eta)\beta}$, which is the length of the windows below.

    First, delete all tetramers crossing the $k$ interfaces between layers at which the label changes.
    Each of them has a footprint incompatible with one of the two layers, so, by the bounds of Lemma~\ref{IV-high:lem:microftlocal}\ref{IV-high:itm:ftlocal-density}, there are at most $CM^2b_*$ of them per interface; hence, the set of deleted tetramers can be chosen in at most $\exp[C(1+\beta)b_*M^2k]$ ways, and deleting them increases the energy by at most $Cb_*M^2k$.
    Next, apply to each maximal run of consecutive layers with a common label a fixed isometry of the base that maps this label to $(3,1,0)$, and then translate each run independently and uniformly by a translation of the base that preserves the pairing $(1,0)$.
    These operations preserve all energy terms within the runs.
    Across an interface at which the label changed, the only energy terms that can increase are those on the edges parallel to $\vec e_3$ that joined two distinct transverse tetramers with the same normal; by Lemma~\ref{IV-high:lem:microftlocal}\ref{IV-high:itm:ftlocal-density}, there are at most $CM^2b_*$ of them per interface, so the energy increases by at most $Cb_*M^2k$ in total.
    Finally, among the $k$ interfaces, select those at even heights or those at odd heights, whichever are more numerous; the at least $k/2$ selected interfaces have pairwise disjoint pairs of adjacent layers, also across the periodic boundary.

    At each selected interface, divide the column of each selected pair into windows of $L_w$ consecutive values of $x_2$, and fix a configuration counted in $Z_S$.
    In either of the two layers at the interface, a given position is, after the random translation, the lower endpoint of a preferred tetramer with probability at least $(1-d_*)/2$, since at least a fraction $1-d_*$ of the vertices of the layer are covered by preferred tetramers, and deleting transverse tetramers removes none of them.
    The two layers belong to different runs, which are translated independently, so the middle positions of a window are lower endpoints of preferred tetramers in both layers with probability at least $(1-2d_*)/4$.
    On the other hand, some vertex of the window is not covered by a preferred tetramer in one of the two layers with probability at most $2L_wd_*$, which is small since $L_wd_*\asymp e^{-(\eta-\eps)\beta}$.
    Therefore, the expected number of windows that are fully covered by preferred tetramers with the same offset in both layers is at least $ckM^2/L_w$.
    Each such window admits, besides the unchanged configuration, at least $cL_w^2$ switches from Lemma~\ref{IV-high:lem:switch}, each of which increases the energy by at most $20a$ and hence multiplies the weight by at least $t^2$; switches in different windows can be combined.

    For a fixed set of deleted tetramers and fixed translations, the map from configurations and choices of switches to the resulting configurations is injective.
    Indeed, all tetramers crossing the interfaces at which the label changed were deleted, so the inserted transverse tetramers identify the changed windows and the positions of the switches, which can then be undone; the translations and the isometries can be undone next, and the deleted tetramers restored.
    Averaging over the translations and using the convexity of $w\mapsto(1+cL_w^2t^2)^w$ for each configuration, we obtain
    \begin{equation}
        Z_S\exp\set[\big]{ckM^2L_w^{-1}\log(1+cL_w^2t^2)}\le Z^\per\exp\set[\big]{C(1+\beta)b_*M^2k}.
    \end{equation}
    Since $L_w^2t^2=o(1)$, $L_wt^2\asymp te^{-\eta\beta}$ and $(1+\beta)b_*=o(te^{-\eta\beta})$, this proves the lemma.
\end{proof}

\subsection{Selection of one label}

We now combine the two lemmas.
We first show that, outside the exceptional event of Lemma~\ref{IV-high:lem:microftlocal}, at most one label can pass all its local tests; this holds on all tori of this section, whether or not the layers are aligned, and it is also used in Section~\ref{IV-high:sec:larger-tori}.

\begin{lemma}
    \label{IV-high:lem:onelabel}
    On the torus of every box with side lengths $n_1M$, $n_2M$ and $n_3M$, outside the event of probability at most $e^{-(R_0+1)\beta}$ in Lemma~\ref{IV-high:lem:microftlocal}, there is at most one label $s$ such that every block passes the local test for $s$.
\end{lemma}

\begin{proof}
    Suppose that every block passes the local test for a label $s$, which, by symmetry, we may take to be $(3,1,0)$.
    Every cube of side $2r_G$ meets at most eight blocks, so, by the test~\ref{IV-high:itm:test-U}, the density of $\cU$ is at most $8k_0/(2r_G)^3$.
    Moreover, a run of consecutive vertices covered by $x_1x_2$-oriented tetramers of the wrong parity ends at vertices not covered by $x_1x_2$-oriented tetramers, since tetramers covering consecutive pairs of a row cannot change their parity without a gap, and such a run has length at most $2L_{\mathrm{odd}}$ by the test~\ref{IV-high:itm:test-runs}.
    Hence, the fraction of vertices not covered by tetramers preferred for $s$, which we call the deficit of $s$, is $O(k_0L_{\mathrm{odd}}/r_G^3)=O(\beta^{-4})$, since $r_G=100(k_0+1)L_{\mathrm{odd}}$ and $L_{\mathrm{odd}}\asymp(1+\beta)^2$.
    On the event of Lemma~\ref{IV-high:lem:microftlocal}, a label whose normal differs from the common normal has deficit at least $1-d_*$, by~\ref{IV-high:itm:ftlocal-density}.
    For two different labels with the common normal, at most one of them is the label of any given layer, so, by~\ref{IV-high:itm:ftlocal-density} and~\ref{IV-high:itm:ftlocal-competing}, the sum of their deficits in every layer is at least $c/(1+\beta)^2$.
    Averaging over the layers shows that two different labels cannot both have deficit $O(\beta^{-4})$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{IV-high:prop:directcube}]
    For each normal, summing Lemma~\ref{IV-high:lem:microftrepair} over the at most $4^M$ cyclic sequences of labels with at least one change shows that the bounds of Lemma~\ref{IV-high:lem:microftlocal}\ref{IV-high:itm:ftlocal-density} hold for some sequence with a change with probability at most $4^M\exp[-cM^2te^{-\eta\beta}]\le\exp[-c'M^2te^{-\eta\beta}]$, since $Mte^{-\eta\beta}\to\infty$.
    Outside this event and the event of Lemma~\ref{IV-high:lem:microftlocal}, all layers have a common label $s$, and the conclusions of Lemma~\ref{IV-high:lem:microftlocal} hold with this label.
    By Lemma~\ref{IV-high:lem:microftlocal}\ref{IV-high:itm:ftlocal-test}, every block of the grid of the local test for $s$ passes the test, at every position of the grid that is compatible with the torus.
    By~\ref{IV-high:itm:ftlocal-density} and~\ref{IV-high:itm:ftlocal-vacancies}, applied to the four squares of side $M/2$ that tile each section of a cube of side $M$, every such cube satisfies $\cD_s$.
    Moreover, the tetramers preferred for $s$ cover a fraction at least $1-d_*$ of each section, labels with other normals cover at most a fraction $d_*$, and the other labels with the same normal cover at most a fraction $1-c/(1+\beta)^2$, by~\ref{IV-high:itm:ftlocal-competing}; hence, every cube of side $M$ satisfies $\cH_s$, and none satisfies $\cH_{s'}$ for $s'\ne s$.
    By Lemma~\ref{IV-high:lem:onelabel}, no other label passes all its local tests.
    Finally, the events that all blocks pass the local test for $s$ have the same probability for the twelve labels, by the symmetries of the cubic torus, which map the grids of the tests onto each other.
    Outside the exceptional events, exactly one of these events occurs, and at most twelve of them occur everywhere; hence, each of them has probability $1/12+O(e^{-R_0\beta})$.
\end{proof}

\section{Reduction to quantum spin rings}
\label{IV-high:sec:tr-selected}

We now begin the proof of the upper bound in~\eqref{IV-high:eq:goal-intro}.
By Lemma~\ref{IV-high:lem:microgood}, the restricted partition function $Z_G$ is bounded by the partition function $Z_{\mathrm{cut}}$ of the polymer representation with the cutoff~\eqref{IV-high:eq:microcut}, and in this section we express the latter as the trace of the exponential of a quantum spin Hamiltonian, up to a relative error $e^{-C_1\beta}$.
The Hamiltonian consists of one XX ring in a transverse field $\lambda$ for each strip, as anticipated in Section~\ref{IV-high:sec:road}, and of three perturbations, which we sort according to how they change the numbers of particles on the rings (Proposition~\ref{IV-high:prop:tr-spin}).
The reduction proceeds in three steps: a transfer matrix along $\vec e_2$ with a finite memory for the polymers (Section~\ref{IV-high:sec:tr-transfer}), a formal reduction of two consecutive rows to the exponential of a local Hamiltonian (Section~\ref{IV-high:sec:tr-formal}), and a bound on the error made by truncating the formal series (Section~\ref{IV-high:sec:tr-trace}).

\subsection{Polymers and spin operators}

As before, we fix the label $(3,1,0)$, and we consider the torus of a box whose side lengths along $\vec e_2$ and $\vec e_3$ are even, say $L_2$ and $L$.
We index the selected pairs of a layer by $(n,j)$, where $n$ is the strip and $j\in\Z/L\Z$ is the coordinate along $\vec e_3$, and we write $\Lambda_{\mathrm s}$ for the two-dimensional torus of these indices, on which the spins will live; the coordinate along $\vec e_2$ plays the role of imaginary time, and we call the sets of selected pairs with a fixed value of it \textbf{rows}.
In the application, we take
\begin{equation}
    Z_{\mathrm{sel}}\coloneqq Z_{\mathrm{cut}},
\end{equation}
the right-hand side of~\eqref{IV-high:eq:polymer-expansion} restricted to polymers satisfying~\eqref{IV-high:eq:microcut}, in which the monomer-dimer configurations of the strips are summed without further restriction.
By Lemmas~\ref{IV-high:lem:micromasks} and~\ref{IV-high:lem:microgood}, all weights are positive and $Z_G\le Z_{\mathrm{sel}}\le Z^\per$, which are the two inequalities used later; note that the local test $G$ itself need not be expressed through spin operators.

For the transfer matrix, it is convenient to treat the dimers along $\vec e_3$ and the monomers of the strips as polymers occupying a single row, which we call \textbf{ordinary polymers}; after this recoding, only the dimers along $\vec e_2$ remain implicit.
For every polymer $r$, ordinary or not, let $w_r$ be its weight, $d_r$ the number of rows it occupies, $S_r$ its support, viewed as a set of selected pairs, and $N_{\mathrm{vac}}(r)$ its number of vacancies.
For an ordinary dimer along $\vec e_3$, we set $E_r\coloneqq10a$, and for an ordinary monomer $E_r\coloneqq\alpha$, so that $w_r=e^{-\beta E_r}$ and $N_{\mathrm{vac}}(r)\in\set{0,2}$, respectively.
For the other polymers, we group all choices of joined pairs among the same pieces into a single polymer, whose weight is the sum of their weights, and we let $E_r$ be the energy $E(P)$ of these pieces, defined in Section~\ref{IV-high:sec:microgas}; then, by the bound on the weights stated before Lemma~\ref{IV-high:lem:microenergies} and by that lemma,
\begin{equation}
    \label{IV-high:eq:tr-activity}
    w_r\le e^{-\beta E_r},\qquad
    E_r\ge\max\set{16a,\nu N_{\mathrm{vac}}(r)},\qquad
    N_{\mathrm{vac}}(r)>0\ \Longrightarrow\ E_r\ge\alpha+7a.
\end{equation}
We also use the strip charges of Lemma~\ref{IV-high:lem:microenergies}, with the time origin at the first row of the polymer:
\begin{equation}
    m_n(r)\coloneqq\sum_{(n,k,j)\in S_r}(-1)^{k+j},
\end{equation}
where $k$ is the row relative to the first row of $r$.
By Lemma~\ref{IV-high:lem:microenergies}\ref{IV-high:itm:micro-charge}, $2\sum_n\abs{m_n(r)}\le N_{\mathrm{vac}}(r)$, which also holds for the ordinary polymers, and, by the last statement of Lemma~\ref{IV-high:lem:microgood}, on all but a bounded number of strips the support of a polymer is a union of pairs of selected pairs adjacent along $\vec e_2$.
These hypotheses concern individual polymers only.
By Lemma~\ref{IV-high:lem:microgood}, there are a constant $D_{\mathrm{pol}}$ bounding the number $d_r$ of rows and the extent along $\vec e_3$ of every polymer, a polynomial $L_{\mathrm{pol}}=\poly(\beta)$ bounding its extent along the strips and the size of its projection on $\Lambda_{\mathrm s}$, and a polynomial $B_{\mathrm{pol}}=\poly(\beta)$ bounding the number of polymers, with first row zero, whose projections contain a given site; these bounds hold uniformly in the periods, which we assume to exceed twice the extents of the polymers.

We now introduce the spin operators.
On the Hilbert space $\mathcal H\coloneqq(\mathbb C^2)^{\otimes\Lambda_{\mathrm s}}$, let $\sigma^+\coloneqq\ket{1}\bra{0}$, $\sigma^-\coloneqq(\sigma^+)^*$ and $\sigma^x\coloneqq\sigma^++\sigma^-$ act on single sites, and let
\begin{equation}
    H_0\coloneqq\sum_{n,j}\parentheses[\big]{\sigma^+_{n,j}\sigma^-_{n,j+1}+\sigma^-_{n,j}\sigma^+_{n,j+1}}
    \qquad\text{and}\qquad
    \hat N_n\coloneqq\sum_j\ket{1}\bra{1}_{n,j},
\end{equation}
so that $H_0$ is a sum of XX rings, one for each strip, and $\hat N_n$ counts the particles on the ring $n$.
A product of operators $\sigma^\pm$ at sites of $\Lambda_{\mathrm s}$, which we call a \textbf{word}, has \textbf{charges} $m=(m_n)_n$ if $[\hat N_n,O]=m_nO$ for all $n$.
We say that a word is of \textbf{class~A} if $m=0$, of \textbf{class~B} if some $m_n$ is odd, and of \textbf{class~C} if all $m_n$ are even and $m\ne0$.
Finally, for a sum $V=\sum_iv_iO_i$ of words $O_i$ with real coefficients $v_i$ and with assigned supports $S_i\subseteq\Lambda_{\mathrm s}$, which contain the sites where $O_i$ acts and, in our application, the projections of all polymers in the word, we write
\begin{equation}
    \norm{V}_{\mathrm{loc}}\coloneqq\max_{u\in\Lambda_{\mathrm s}}\sum_{i:\,u\in S_i}\abs{v_i}.
\end{equation}

\begin{proposition}
    \label{IV-high:prop:tr-spin}
    Fix $C_0,C_1>0$, and let $J_0\ge1$ be an integer with $(J_0+1)\,10a/D_{\mathrm{pol}}>C_0+C_1$.
    If $L_2>J_0$ and $L_2\abs{\Lambda_{\mathrm s}}\le e^{C_0\beta}$, then
    \begin{equation}
        \label{IV-high:eq:tr-partition}
        Z_{\mathrm{sel}}=\operatorname{Tr}_{\mathcal H}\exp\set[\Big]{\frac{L_2t}{2}\brackets[\Big]{H_0+\lambda\sum_{n,j}\sigma^x_{n,j}+V_A+V_B+V_C}}\parentheses[\big]{1+O(e^{-C_1\beta})},
    \end{equation}
    where $V_A$, $V_B$ and $V_C$ are real Hermitian sums of words of the classes A, B and C, respectively, with the following properties.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:tr-sym} They are invariant under the unit translations and the reflections of the indices $n$ and $j$, and under the simultaneous particle-hole transformation $\prod_{n,j}\sigma^x_{n,j}$.
        \item \label{IV-high:itm:tr-norms} For a polynomial independent of the periods,
        \begin{equation}
            \label{IV-high:eq:tr-V}
            \norm{V_A}_{\mathrm{loc}}\le\poly(\beta)e^{-6a\beta},\qquad
            \norm{V_B}_{\mathrm{loc}}\le\poly(\beta)\lambda e^{-7a\beta},\qquad
            \norm{V_C}_{\mathrm{loc}}\le\poly(\beta)\lambda^2e^{-4a\beta}.
        \end{equation}
        \item \label{IV-high:itm:tr-supports} Every assigned support is a connected union of projections of at most $J_0$ polymers, with extent at most $J_0D_{\mathrm{pol}}$ along $j$ and at most $J_0L_{\mathrm{pol}}$ along $n$; once the periods exceed twice these bounds, the same list of words applies on all tori, by periodization.
        \item \label{IV-high:itm:tr-words} Every word is a tensor product over the strips of operators of norm at most one.
        On all but a bounded number of strips, its factors are products of diagonal projections at single sites or identities, and, on every strip, the factor of a word of class A has bounded degree in the Jordan--Wigner fermions of that strip, where a word crossing the seam of the ring is expressed in the parity sector of the strip.
    \end{enumerate}
\end{proposition}

The bounds~\eqref{IV-high:eq:tr-V} reflect the costs of the cheapest polymers of each class, relative to the cost $10a$ of the ordinary dimers along $\vec e_3$, which set the time scale $t$: a word of class~A costs at least $16a$, a word of class~B contains a vacancy and costs at least $\alpha+7a$, and a word of class~C contains at least four vacancies and costs at least $4\nu=10a+2(\alpha-10a)+4a$.

\subsection{A transfer matrix with memory}
\label{IV-high:sec:tr-transfer}

The polymers extend over several rows, so a transfer matrix acting on the spins alone cannot describe them; we add a finite memory that records the polymers in progress.
For each polymer, consider its translate along $\vec e_2$ whose first row is the row zero; we call these translates \textbf{templates}, and we regard templates at different spatial positions as different.
The time reflection $k\mapsto d_r-1-k$ maps templates to templates, and its orbits, which we simply call \textbf{orbits}, consist of one or two templates with the same spatial support, weight and number of rows.
For each orbit $o$, let $\theta_o\coloneqq w_r^{1/d_r}$ for its templates $r$, so that
\begin{equation}
    \theta_*\coloneqq\max_o\theta_o\le e^{-10a\beta/D_{\mathrm{pol}}},
\end{equation}
since $w_r\le e^{-10a\beta}$ for every polymer, and introduce an independent real indeterminate $y_o$ for each orbit, which is set to one at the end.

For every template $r$ and every $1\le k<d_r$, we use a memory bit $b_{r,k}\in\set{0,1}$, which indicates that a copy of $r$ started $k$ rows earlier.
Let $\cE$ be the isometric inclusion of $\mathcal H$ into the tensor product of $\mathcal H$ with the memory space that sets all memory bits to zero, and put $P_0\coloneqq\cE\cE^*$.
For a row of parity $\iota\in\set{0,1}$ and a site $(n,j)$, let $\ell_{n,j,\iota}\coloneqq\sigma^+_{n,j}$ if $\iota+j$ is even and $\ell_{n,j,\iota}\coloneqq\sigma^-_{n,j}$ otherwise.
For a template $r$ and $0\le k<d_r$, let $S_{r,k}\subseteq\Lambda_{\mathrm s}$ be the projection of the part of $S_r$ in the row $k$, and put $\Xi_{r,k,\iota}\coloneqq\prod_{(n,j)\in S_{r,k}}\ell_{n,j,\iota}$.
The transfer matrix of a row of parity $\iota$ is then
\begin{equation}
    \label{IV-high:eq:tr-row}
    T_\iota\coloneqq\sum_{(b_{r,k})}\prod_{r,\,0\le k<d_r}\parentheses[\big]{y_{o(r)}\theta_{o(r)}\Xi_{r,k,\iota}}^{b_{r,k}}\otimes\bigotimes_{r,\,1\le k<d_r}\ket{b_{r,k-1}}\bra{b_{r,k}},
\end{equation}
where $o(r)$ denotes the orbit of $r$ and the sum runs over all $b_{r,k}\in\set{0,1}$; here $b_{r,0}=1$ means that a copy of $r$ starts in the row.
The spin factors in~\eqref{IV-high:eq:tr-row} commute with each other, and a site occupied twice in the same row gives zero.

The periodic trace of the alternating product of $T_0$ and $T_1$ over the $L_2$ rows reproduces $Z_{\mathrm{sel}}$, as follows.
Consider a site of a strip between two consecutive rows, and let $b_{\mathrm{in}}$ and $b_{\mathrm{out}}$ indicate that a dimer along $\vec e_2$ enters the site from the previous row and leaves it to the next row, respectively.
We define the spin of the site in the row to be $b_{\mathrm{in}}$ if the row parity plus $j$ is even and $1-b_{\mathrm{in}}$ otherwise, and the spin in the next row in the same way with $b_{\mathrm{out}}$, which is the incoming indicator of that row.
A site covered by no template has $b_{\mathrm{out}}=1-b_{\mathrm{in}}$, so its spin is transmitted unchanged, whereas a site covered by a template has $b_{\mathrm{in}}=b_{\mathrm{out}}=0$, which is precisely the action of $\ell_{n,j,\iota}$.
The memory forces every started copy of a template to run through all its $d_r$ rows, also across the periodic boundary in time.
Consequently, the periodic trace is $Z_{\mathrm{sel}}$, without any multiplicity from the memory, and $T_\iota=P_0$ when all indeterminates vanish.

Finally, we record the symmetries of the transfer matrices.
Let $\cR$ be the real permutation involution of the memory space that maps each template to its time reflection and each age $k$ to $d_r-k$, extended by the identity on the spins; it fixes $\cE$.
Writing $T^\sharp\coloneqq\cR T^*\cR$, we have
\begin{equation}
    \label{IV-high:eq:tr-adjoint}
    T_\iota^\sharp=T_{1-\iota},
\end{equation}
because the adjoint reverses the checkerboard sign, and conjugating the adjoint memory transitions by $\cR$ identifies the slice $k$ of a template with the slice $d_r-1-k$ of its time reflection.
Moreover, a unit translation along $j$ and the simultaneous particle-hole transformation each exchange $T_0$ and $T_1$ without taking adjoints, while permuting the templates, and the reflections of the indices that preserve the checkerboard preserve both matrices, whereas those that reverse it exchange them.

\subsection{Formal reduction of two rows}
\label{IV-high:sec:tr-formal}

We now reduce the product of two consecutive rows to the exponential of a Hamiltonian acting on the spins alone, as formal power series in the indeterminates $y_o$ with real coefficients.
All projections, roots and logarithms below are determined by their values at zero, and only finitely many coefficients are ever evaluated, so no radius of convergence uniform in the volume is needed.
For $\iota\in\set{0,1}$, let
\begin{equation}
    \Pi_\iota\coloneqq\frac1{2\pi i}\oint_{\abs{w-1}=1/2}(w-T_{1-\iota}T_\iota)^{-1}\,dw
    \qquad\text{and}\qquad
    F_\iota\coloneqq\Pi_\iota\cE(\cE^*\Pi_\iota\cE)^{-1/2},
\end{equation}
where the resolvent is expanded around $P_0$.
Since $T_{1-\iota}T_\iota$ is self-adjoint with respect to $\sharp$ by~\eqref{IV-high:eq:tr-adjoint}, the projection satisfies $\Pi_\iota^\sharp=\Pi_\iota$, and we also have
\begin{equation}
    \label{IV-high:eq:tr-frame}
    T_\iota\Pi_\iota=\Pi_{1-\iota}T_\iota,\qquad
    F_\iota^*\cR F_\iota=I,\qquad
    F_\iota F_\iota^*\cR=\Pi_\iota.
\end{equation}
The first identity follows by moving $T_\iota$ across the resolvent.
For the other two, we use the identity $\Pi_\iota^2=\Pi_\iota$ and the fact that, for sufficiently small real values of the finitely many indeterminates involved, $\Pi_\iota$ and $P_0$ have the same rank, and then we compare coefficients.

The spin operators $B_\iota\coloneqq F_{1-\iota}^*\cR T_\iota F_\iota$ satisfy $B_1=B_0^*$, $T_\iota F_\iota=F_{1-\iota}B_\iota$ and $B_\iota=I$ when all indeterminates vanish.
We bring them into a symmetric form by a polar decomposition: let
\begin{equation}
    \label{IV-high:eq:tr-polar}
    \Upsilon\coloneqq(B_0B_0^*)^{-1/2}B_0,\qquad
    W_0\coloneqq\Upsilon^{-1/2},\qquad
    W_1\coloneqq\Upsilon^{1/2},\qquad
    H_{\mathrm{eff}}\coloneqq\tfrac12\Upsilon^{-1/2}\log(B_0B_0^*)\,\Upsilon^{1/2}.
\end{equation}
The formal polar factor $\Upsilon$ is unitary, and both parities satisfy $W_{1-\iota}^{-1}B_\iota W_\iota=e^{H_{\mathrm{eff}}}$, so that the \textbf{effective Hamiltonian} $H_{\mathrm{eff}}$ is real and Hermitian.
Exchanging the two parities replaces $\Upsilon$ by $\Upsilon^*$ and leaves $H_{\mathrm{eff}}$ unchanged; in particular, $H_{\mathrm{eff}}$ is invariant under the unit translations along $j$ and under the particle-hole transformation, which exchange the two parities.

The coefficients of these series are local, as follows.
Call two orbits adjacent if their spatial supports intersect.
If the indeterminates outside a union of disjoint connected sets of orbits are set to zero, the matrices $T_\iota$ factor over these sets, with spectator factors equal to the identity on the spins and the projection onto the zero memory.
The projection $\Pi_\iota$ then factors as well, since, for small values of the indeterminates, the eigenvalues of the product near one are exactly the products of the eigenvalues near one of its factors; the invariant subspaces give the claim even in the presence of Jordan blocks.
Consequently, the frames $F_\iota$, the operators $B_\iota$, $\Upsilon$ and $W_\iota$, and hence $H_{\mathrm{eff}}$ and $\log W_\iota$, have only coefficients indexed by connected sets of orbits, which act on the spins of their supports.
The frames can also be written as exponentials with local generators.

\begin{lemma}
    \label{IV-high:lem:tr-extend}
    There are real formal series $A_\iota$ without constant terms such that $A_\iota^\sharp=-A_\iota$ and $e^{A_\iota}\cE=F_\iota$.
    Each coefficient of $A_\iota$ is indexed by a connected set of orbits and acts only on the spins of their supports and on the memory of these orbits.
\end{lemma}

\begin{proof}
    We construct the coefficients of $A_\iota$ by induction on their total degree.
    Suppose that the coefficients of degree less than $k$ have been constructed, and consider a monomial of degree $k$ and its coefficient in $F_\iota-\exp(A_\iota^{(<k)})\cE$.
    If the set of orbits in the monomial is disconnected, this coefficient vanishes, by the factorization above and the agreement in lower degrees.
    Otherwise, it is a local map $D$ on the spins and memory of a connected set of orbits, extended by the spectator inclusion; let $\cE_{\mathrm{loc}}$ and $\cR_{\mathrm{loc}}$ be the inclusion and the reversal on this local space.
    Both $F_\iota$ and $\exp(A_\iota^{(<k)})\cE$ are isometries for the form defined by $\cR$ up to degree $k-1$, so $\cE_{\mathrm{loc}}^*D+D^*\cE_{\mathrm{loc}}=0$.
    Hence, the coefficient
    \begin{equation}
        D\cE_{\mathrm{loc}}^*-\cE_{\mathrm{loc}}D^*\cR_{\mathrm{loc}}-\cE_{\mathrm{loc}}(\cE_{\mathrm{loc}}^*D)\cE_{\mathrm{loc}}^*,
    \end{equation}
    extended by the identity outside the local space, is skew with respect to $\sharp$ and maps $\cE_{\mathrm{loc}}$ to $D$; taking it as the coefficient of $A_\iota$ at this monomial gives exactly the required correction in degree $k$.
\end{proof}

The coefficients of all these series are small in proportion to the weights of the orbits involved, as follows.

\begin{lemma}
    \label{IV-high:lem:tr-coeff}
    For every $k\le J_0$, every coefficient of total degree $k$ of the series $\Pi_\iota$, $F_\iota$, $B_\iota$, $\Upsilon$, $W_\iota$, $H_{\mathrm{eff}}$ and $A_\iota$, with multi-index $(k_o)_o$, has operator norm at most
    \begin{equation}
        \label{IV-high:eq:tr-coeff}
        C_{J_0,D_{\mathrm{pol}}}\prod_o\theta_o^{k_o}.
    \end{equation}
\end{lemma}

\begin{proof}
    Only the at most $J_0$ indeterminates of the monomial matter, and they involve at most $2D_{\mathrm{pol}}J_0$ memory bits.
    After the weights are factored out, each coefficient of a row matrix is a sum of at most $2^{2D_{\mathrm{pol}}J_0}$ terms of norm at most one.
    On the circle of integration, the resolvent of $P_0$ is a linear combination of $I$ and $P_0$ with bounded coefficients, and, up to degree $J_0$, every operation used above involves a bounded number of sums, products and adjoints of such terms.
    This gives~\eqref{IV-high:eq:tr-coeff}, without any dependence on the dimension of the spin space.
\end{proof}

Next, we show that the weights in $H_{\mathrm{eff}}$ come in whole polymers, and we read off the charges of its words.
Indeed, we may write
\begin{equation}
    B_\iota=(\cE^*\Pi_{1-\iota}\cE)^{-1/2}\,\cE^*\Pi_{1-\iota}T_\iota\Pi_\iota\cE\,(\cE^*\Pi_\iota\cE)^{-1/2}.
\end{equation}
After the resolvents and the differences $T_{1-\iota}T_\iota-P_0$ are expanded, its coefficients are sums of products of words in alternating rows, starting and ending with the zero memory, and intermediate factors $P_0$ only impose further returns to the zero memory.
Therefore, every template that starts in a nonvanishing term also finishes, and it contributes the factor $\theta_{o(r)}^{d_r}=w_r$; the same holds for products, adjoints, logarithms and roots in~\eqref{IV-high:eq:tr-polar}.
At every degree up to $J_0$, the number of terms per multi-index and their coefficients, without the weights, are bounded by constants depending only on $J_0$ and $D_{\mathrm{pol}}$.

Consequently, a word in $H_{\mathrm{eff}}$ built from the polymers $r_1,\ldots,r_l$ has the charges $m=\sum_i\pm m(r_i)$, where the signs depend on the starting rows and on adjoints; in particular, $2\sum_n\abs{m_n}\le\sum_iN_{\mathrm{vac}}(r_i)$.
The classes A, B and C are intrinsic, since a matrix element between two spin configurations determines the charges, and they are preserved separately by the symmetries: Hermitian conjugation and the particle-hole transformation replace $m$ by $-m$, and spatial symmetries permute the strips.
In a word of class~B, a strip with an odd charge can be designated from the support of the word, without decomposing the word further.

Every term is a tensor product over the strips of ordered products of operators $\sigma^\pm$.
If a strip contains only pairs of selected pairs adjacent along $\vec e_2$ of the polymers involved, then each site of the strip carries an even number of such factors, and a nonzero product of an even number of operators $\sigma^\pm$ at one site alternates between $\sigma^+$ and $\sigma^-$, so it is a diagonal projection, or the identity if it is empty; interleaving the slices of different polymers does not change this.
For words of class~A, the total number of factors in each strip is even.
Hence, in a Jordan--Wigner ordering of the ring that starts outside the support of the word, the strings of the fermions cancel in pairs, and the factor of the word on the strip is a polynomial in the fermions of at most $J_0D_{\mathrm{pol}}$ sites, of degree at most $2J_0D_{\mathrm{pol}}$, where, for a word crossing the seam of the ring, we use the parity sector of the strip.

Let $H_{J_0}$ be the truncation of $H_{\mathrm{eff}}$ at total degree $J_0$, evaluated at $y_o=1$ for all $o$.
Its part of degree one in the ordinary polymers is $\frac12\parentheses{tH_0+q\sum_{n,j}\sigma^x_{n,j}}$: indeed, the correction of the frames in degree one has zero compression to the zero memory, as one sees by differentiating $\Pi_\iota^2=\Pi_\iota$ at $P_0$, and~\eqref{IV-high:eq:tr-polar} averages the two rows.
Thus, $\frac2tH_{J_0}=H_0+\lambda\sum_{n,j}\sigma^x_{n,j}+V_A+V_B+V_C$, where $V_A$, $V_B$ and $V_C$ collect the remaining words of the three classes.
By~\eqref{IV-high:eq:tr-activity}, every other word of class~A either costs at least $16a$ or contains two ordinary polymers, costing at least $20a$; every remaining word of class~B contains a polymer with a vacancy or an ordinary monomer, together with at least one other polymer, and costs at least $\alpha+7a$; and every word of class~C contains at least four vacancies and costs at least $4\nu$.
Dividing by $t=e^{-10a\beta}$ yields the factors $e^{-6a\beta}$, $\lambda e^{-7a\beta}$ and $\lambda^2e^{-4a\beta}$ in~\eqref{IV-high:eq:tr-V}.
Moreover, at most $B_{\mathrm{pol}}$ orbits meet a given site and each orbit has at most $B_{\mathrm{pol}}L_{\mathrm{pol}}$ adjacent orbits, so, up to degree $J_0$, at most polynomially many connected terms meet a given site, even with multiplicities; with Lemma~\ref{IV-high:lem:tr-coeff}, this proves the bounds~\eqref{IV-high:eq:tr-V} and the statements about supports and words in Proposition~\ref{IV-high:prop:tr-spin}.
Translating a local coefficient translates its whole list of words, so a designated odd strip can be chosen for each word of class~B before translating, and, once the periods are large enough, all connected supports lift to the same local coefficients, independently of the torus.

\subsection{Control of the periodic trace}
\label{IV-high:sec:tr-trace}

It remains to show that truncating the formal series at degree $J_0$ changes the periodic trace only by a factor $1+O(e^{-C_1\beta})$.

\begin{proof}[Proof of Proposition~\ref{IV-high:prop:tr-spin}]
    We keep the indeterminates for the moment and write $H_{\le J_0}$ for the truncation of $H_{\mathrm{eff}}$ at degree $J_0$.
    Extending spin operators by the identity on the memory, we use the exact finite matrices
    \begin{equation}
        U_\iota\coloneqq\exp\parentheses[\big]{A_\iota^{(\le J_0)}}\exp\parentheses[\big]{(\log W_\iota)^{(\le J_0)}}
        \qquad\text{and}\qquad
        R_\iota\coloneqq U_{1-\iota}^{-1}T_\iota U_\iota e^{-H_{\le J_0}}.
    \end{equation}
    The periodic trace of the alternating product of the $T_\iota$ equals that of the alternating product of the $R_\iota e^{H_{\le J_0}}$, since the similarity transformations cancel, and these matrices are entire functions of the indeterminates.
    Up to degree $J_0$, we have
    \begin{equation}
        \label{IV-high:eq:tr-vac}
        R_\iota(0)=P_0,\qquad R_\iota\cE=\cE+O(y^{J_0+1}),\qquad\cE^*R_\iota=\cE^*+O(y^{J_0+1}).
    \end{equation}
    Indeed, the untruncated $U_\iota$ satisfies $U_\iota\cE=F_\iota W_\iota$ and is unitary with respect to $\sharp$; the second identity follows from $T_\iota F_\iota=F_{1-\iota}B_\iota$ and the polar decomposition, and the third from $F_{1-\iota}^*\cR T_\iota=B_\iota F_\iota^*\cR$, which is obtained by taking the adjoint of $T_{1-\iota}F_{1-\iota}=F_\iota B_{1-\iota}$ and using~\eqref{IV-high:eq:tr-adjoint}.
    Truncation preserves these identities up to degree $J_0$.

    Each coefficient of $R_\iota$ factors over the connected sets of orbits involved, with the projection onto the zero memory on the spectator orbits, so every nonempty connected coefficient of degree at most $J_0$ annihilates the zero memory of its own orbits, on both sides, by~\eqref{IV-high:eq:tr-vac}.
    For arbitrary degree $p\ge1$, a given connected coefficient of $R_\iota$ has norm at most
    \begin{equation}
        \label{IV-high:eq:tr-allp}
        \brackets[\big]{C_{J_0,D_{\mathrm{pol}}}(1+B_{\mathrm{pol}}L_{\mathrm{pol}})^{C_{J_0}}\theta_*}^p.
    \end{equation}
    To see this, we first factor out the weights $\theta_o$.
    In the exponential of a truncated connected generator, a term of its $k$th power contributing to a given multi-index of degree $p$ chooses $k$ connected monomials of degree at most $J_0$ among the at most $p$ orbits present; there are at most $pC_{J_0}(1+B_{\mathrm{pol}}L_{\mathrm{pol}})^{C_{J_0}}$ choices for each monomial, by growing it from one orbit with the bound on the number of adjacent orbits.
    Applying Lemma~\ref{IV-high:lem:tr-coeff} and using $k\le p$ and $\sum_{k\le p}p^k/k!\le e^p$, together with the fact that splitting a multi-index among a fixed number of factors costs at most a constant to the power $p$ and that the coefficients of the row matrices are bounded by $2^{2D_{\mathrm{pol}}p}$ without their weights, proves~\eqref{IV-high:eq:tr-allp}.

    Now, set all indeterminates to one and expand the factors $R_\iota$, keeping the factors $e^{H_{J_0}}$ intact.
    Each term of the expansion is described by a graph on the occupied pairs of a row and an orbit, in which two such pairs are adjacent if they lie in the same row and their orbits are adjacent, or if they have the same orbit and consecutive rows, including the periodic boundary; each vertex carries the positive multiplicity of its monomial.
    A connected component of total degree at most $J_0$ misses some row, since $L_2>J_0$.
    In a row of the component immediately following a row that it misses, every orbit involved starts from the zero memory, imposed by the spectator projection of the preceding row, and the connected coefficient of the component in this row annihilates this memory by~\eqref{IV-high:eq:tr-vac}; hence, the whole term vanishes.
    Thus, every component of a surviving term has degree at least $J_0+1$; this includes components that carry memory around the whole time circle.

    For a term of total degree $p$, at most $2^{4D_{\mathrm{pol}}p}$ assignments of memory bits at the boundaries between rows need to be counted, since the spectator projections force all other bits to vanish.
    With the memory bits fixed, the spin operator $D'_\iota$ of each row has norm at most the product of the bounds on its connected coefficients, and the Hölder inequality for Schatten norms gives
    \begin{equation}
        \bars[\Big]{\operatorname{Tr}_{\mathcal H}\prod_{\mathrm{rows}}D'_\iota e^{H_{J_0}}}\le\operatorname{Tr}_{\mathcal H}e^{L_2H_{J_0}}\prod_{\mathrm{rows}}\norm{D'_\iota},
    \end{equation}
    where the $L_2$ factors $e^{H_{J_0}}$ are given the exponent $L_2$ and all other factors the exponent infinity; the empty term equals $\operatorname{Tr}_{\mathcal H}e^{L_2H_{J_0}}$.
    A connected multiset of degree $p$ containing a given vertex of the graph can be chosen in at most $[C(1+B_{\mathrm{pol}}L_{\mathrm{pol}})]^{Cp}$ ways, for instance by choosing a rooted plane spanning tree, a neighbor for each of its edges, and multiplicities with sum $p$, and there are at most $L_2\abs{\Lambda_{\mathrm s}}B_{\mathrm{pol}}$ choices for the root.
    Taking absolute values and dropping the disjointness of the components, we obtain
    \begin{equation}
        \label{IV-high:eq:tr-relerr}
        \bars[\bigg]{\frac{Z_{\mathrm{sel}}}{\operatorname{Tr}_{\mathcal H}e^{L_2H_{J_0}}}-1}
        \le\exp\set[\bigg]{L_2\abs{\Lambda_{\mathrm s}}B_{\mathrm{pol}}\sum_{p\ge J_0+1}\brackets[\big]{C_{J_0,D_{\mathrm{pol}}}(1+B_{\mathrm{pol}}L_{\mathrm{pol}})^{C_{J_0}}\theta_*}^p}-1.
    \end{equation}
    For large $\beta$, the geometric series converges, and, by the choice of $J_0$ and the bound $\theta_*\le e^{-10a\beta/D_{\mathrm{pol}}}$, the right-hand side is $O(e^{-C_1\beta})$.
    Since $L_2H_{J_0}=\frac{L_2t}2[H_0+\lambda\sum\sigma^x+V_A+V_B+V_C]$, this proves~\eqref{IV-high:eq:tr-partition}, with all memory sectors included.
\end{proof}

\section{Odd operators on the rings}
\label{IV-high:sec:spin}

The perturbation $V_B$ of Proposition~\ref{IV-high:prop:tr-spin}, and the field $\lambda\sum\sigma^x$ itself, change the parity of the number of particles on some ring, so they cannot be removed by conjugations that preserve these numbers, as we do for $V_A$ in Section~\ref{IV-high:sec:neutral}.
In this section, we show instead that such operators have small expectations in every state of small excitation density (Proposition~\ref{IV-high:prop:charged}): a change of parity shifts the allowed momenta of a ring by half a mesh, and the overlaps between the two Fermi seas decay like a power of the excitation density, in the manner of Anderson's orthogonality catastrophe~\cite{anderson1967infrared}.
We then draw the consequences for the energies and the traces that are used in Section~\ref{IV-high:sec:first} (Lemmas~\ref{IV-high:lem:spin-energy} and~\ref{IV-high:lem:sandwich}).

We consider $N_{\mathrm s}$ rings of the same even length $L$, together with arbitrary further degrees of freedom, which we call spectators; in our application, the spectators of a ring are the other rings.
The hopping Hamiltonian is $H_0=\sum_{n,j}(\sigma^+_{n,j}\sigma^-_{n,j+1}+\sigma^-_{n,j}\sigma^+_{n,j+1})$, as in Section~\ref{IV-high:sec:tr-selected}.
On each ring, the Jordan--Wigner transformation~\cite{lieb1961two} maps $H_0$, in each of the two sectors where the parity $(-1)^{\hat N_n}$ of the number of particles equals $\pm1$, to a free fermion Hamiltonian with dispersion $2\cos k$, where the allowed momenta $k$ form grids offset from each other by half a mesh.
Let
\begin{equation}
    H_{\mathrm{exc}}\coloneqq\sum_{n,k}\brackets[\big]{(2\cos k)_+(1-n_{n,k})+(-2\cos k)_+n_{n,k}},
\end{equation}
defined in each sector, where $n_{n,k}$ is the occupation of the mode $k$ of the ring $n$; it is the excitation energy relative to the Fermi seas, in which the modes with $\cos k>0$ are filled.
With $e_{\mathrm{XX}}\coloneqq(2\pi)^{-1}\int_{-\pi}^\pi(2\cos k)_+\,dk=2/\pi$, elementary quadrature gives $H_0=e_{\mathrm{XX}}N_{\mathrm s}L-H_{\mathrm{exc}}+O(N_{\mathrm s}/L)$ in operator norm.
For a state $\langle\cdot\rangle$, we write $\Delta\coloneqq\langle H_{\mathrm{exc}}\rangle/(N_{\mathrm s}L)$ for the excitation density.

\subsection{An orthogonality bound}

\begin{proposition}
    \label{IV-high:prop:charged}
    Let $d\ge1$ and $0<\vartheta<1/4$.
    For every ring $n$ and site $j$, let $O_{n,j}$ be an operator of norm at most one that changes the parity of the ring $n$ and that, between each parity sector of this ring and the opposite one, is a polynomial of degree at most $d$ in the fermions of the ring, in the Jordan--Wigner ordering that starts at $j$; its coefficients may be arbitrary operators on the spectators.
    Then, in every state,
    \begin{equation}
        \label{IV-high:eq:charge}
        \frac1{N_{\mathrm s}L}\sum_{n,j}\abs{\langle O_{n,j}\rangle}\le C_{\vartheta,d}\parentheses[\big]{\sqrt\Delta+L^{-1}}^\vartheta.
    \end{equation}
\end{proposition}

The degree condition is imposed ring by ring; it holds, in particular, for $O_{n,j}=\sigma^x_{n,j}$ and for every term of bounded degree in a conjugation of this spin by a unitary that preserves the numbers of particles.
The two sector polynomials may differ, and shifting the starting point of the ordering by a fixed number of sites, independent of $j$, only changes the constant.

\begin{proof}
    We may assume that the state is a vector state, by purifying it, and we fix one of the two directions of the change of parity; we also fix the ring $n$ and first consider a single site $j$, using coordinates on the ring that start at $j$.
    The idea is to test the state against many fermion modes near the Fermi points: in the incoming sector, the modes just below the Fermi points are typically occupied, in the outgoing sector the modes just above them are typically empty, and an operator of bounded degree can change only boundedly many of these occupations, whereas the two families of modes are nearly orthogonal because their momentum grids are shifted by half a mesh.

    We set up the packets first.
    Fix $0<c_0<\pi/4$, a small logarithmic mesh $\delta>0$ and a scale $r\ge C_\delta/L$.
    Cut the distances from the Fermi points in $[r,c_0]$ into bins, starting from $c_0$ and proceeding inward on the logarithmic mesh $\delta$, with $r$ a bin endpoint.
    In each bin and on each side of each Fermi point, take the normalized sum of the plane waves of the ring with momenta in the bin, with phases chosen below; we use, in the incoming sector, the bins on the filled side of both Fermi points, and, in the outgoing sector, those on the empty side.
    Let $\Pi_{\mathrm{in}}$ be the projection onto the states in which all incoming packets are occupied, and $\Pi_{\mathrm{out}}$ the projection onto the states in which all outgoing packets are empty, both tensored with the identity on the spectators and with the projection onto the corresponding parity sector.
    For the matrix $\Theta$ of overlaps between the incoming and outgoing packets and every fixed integer $l\ge1$, we claim that
    \begin{equation}
        \label{IV-high:eq:packet}
        \operatorname{Tr}[(\Theta\Theta^*)^l]\ge(1-\eta)^{2l}\brackets[\bigg]{\frac{2\log(c_0/r)}{2\pi}\int_{\R}\operatorname{sech}^{2l}(\pi\xi)\,d\xi-O_l(1)},
    \end{equation}
    where $\eta>0$ can be made arbitrarily small by choosing first $\delta$ small and then $C_\delta$ large.
    Indeed, pinching $\Theta$ to the two diagonal blocks of the Fermi points decreases all Schatten norms of even order, by convexity.
    In each block, the overlap of two plane waves with momenta $k$ and $k'$ on the two shifted grids is $2/[L(1-e^{i(k-k')})]$; its phase separates into factors depending on $k$ and $k'$, so it can be removed by the choices of phases of the two families, and its modulus is at least $(2\pi/L)/(\pi(u+u'))$, where $u$ and $u'$ are the distances of $k$ and $k'$ from the Fermi point.
    A bin of length $w$ contains $Lw/(2\pi)$ grid points, up to a relative error $O(1/(Lr\delta))$, so the overlap of two packets divided by the square root of the product of their bin lengths is at least $(1-\eta)/(\pi(u+u'))$ throughout the pair of bins.
    Multiplying around the trace and integrating over the bins yields a Carleman kernel, which, in the logarithmic variables, is unitarily equivalent to convolution with $x\mapsto1/(2\pi\cosh(x/2))$ restricted to an interval of length $\log(c_0/r)$, whose Fourier multiplier is $\operatorname{sech}(\pi\xi)$.
    Extending the cyclic integrals to all intermediate points costs $O_l(1)$, because, for fixed $l$, closed convolution paths have exponential tails; this proves~\eqref{IV-high:eq:packet}.

    We now bound the matrix element between the two projections.
    Since $O_{n,j}$ has degree at most $d$, the range of $O_{n,j}\Pi_{\mathrm{in}}$ consists of states with at most $d$ holes among the incoming packets, and, for every $0<x<1$, the projection onto such states is bounded by $x^{-d}x^{N_{\mathrm{holes}}}$, where $N_{\mathrm{holes}}$ counts these holes.
    On the states in which all outgoing packets are empty, the compression of $x^{N_{\mathrm{holes}}}$ has norm $\prod_i[1-(1-x)\varsigma_i^2]$, where $\varsigma_i$ are the singular values of $\Theta$: to see this, write each incoming packet as $\varsigma_iq_i+\sqrt{1-\varsigma_i^2}\,r_i$ in principal pairs, with $r_i$ orthonormal and orthogonal to the outgoing packets; in the vacuum of the outgoing packets, the factors $x+(1-x)n_{p_i}$ compress to $x+(1-x)(1-\varsigma_i^2)n_{r_i}$ and multiply, including the cases of singular values zero and one, and restricting to a given parity can only lower the norm.
    Hence,
    \begin{equation}
        \label{IV-high:eq:hole}
        \norm{\Pi_{\mathrm{out}}O_{n,j}\Pi_{\mathrm{in}}}\le x^{-d/2}\det\parentheses[\big]{1-(1-x)\Theta\Theta^*}^{1/2}.
    \end{equation}
    Expanding the logarithm of the determinant, keeping its first $l_0$ terms and using~\eqref{IV-high:eq:packet}, then choosing $l_0$ large and $x$ and $\eta$ small, we bound the right-hand side of~\eqref{IV-high:eq:hole} by $C_{d,\vartheta}r^\vartheta$ for every $\vartheta<1/4$, because the limiting coefficient of $\log(c_0/r)$ in minus the logarithm of the bound is
    \begin{equation}
        -\frac1{2\pi}\int_\R\log\parentheses[\big]{1-\operatorname{sech}^2(\pi\xi)}\,d\xi=\frac14.
    \end{equation}

    Finally, we remove the projections, adding the bins from the outside inward; the projections $\Pi_{\mathrm{in}}$ and $\Pi_{\mathrm{out}}$ obtained at successive stages are nested.
    For a bin at distance $\rho$ from the Fermi point, the squared norm lost by adding this bin to $\Pi_{\mathrm{in}}$, averaged over $j$, is at most $C_\delta\langle H_{\mathrm{exc},n}\rangle/(L\rho^2)$, where $H_{\mathrm{exc},n}$ is the part of $H_{\mathrm{exc}}$ on the ring $n$.
    Indeed, this loss is bounded by the expected number of holes in the bin, and averaging the projection onto a packet over the translations of $j$ gives the multiplier $1/\#\mathrm{bin}$ on the modes of the bin, each of which costs at least of order $\rho$ in $H_{\mathrm{exc},n}$.
    Translations act by the twisted shift within each sector, also in the orderings that depend on $j$; equivalently, moving the starting point of the ordering through $l$ occupied sites permutes them cyclically with the sign $(-1)^{l-1}$ at the wrap, which is exactly this twist.
    For $\Pi_{\mathrm{out}}$, we argue in the same way with the number of particles in place of the number of holes.
    None of these bounds requires the state to be invariant under translations.
    We now telescope the matrix element $\langle O_{n,j}\rangle$ between the vectors projected at increasing depths, down to the scale $r$.
    For a loss at scale $\rho$, the vectors on both sides still satisfy all the earlier tests, so~\eqref{IV-high:eq:hole} at the scale $\rho$ bounds the corresponding contribution by $C\rho^\vartheta$ times the norm of the lost vector.
    After the Cauchy--Schwarz inequality and averaging over $n$ and $j$, the total is at most
    \begin{equation}
        Cr^\vartheta+C\sqrt\Delta\sum_{\rho\ge r}\rho^{\vartheta-1}\le Cr^\vartheta+C_\delta\sqrt\Delta\,r^{\vartheta-1},
    \end{equation}
    where $\rho$ runs over the bin endpoints.
    Taking $r$ comparable to $\max\set{\sqrt\Delta,C_\delta/L}$, and using the trivial bound when this exceeds $c_0$, and summing the two directions of the change of parity proves~\eqref{IV-high:eq:charge}.
\end{proof}

\subsection{Energies and traces}

We now draw the consequences of Proposition~\ref{IV-high:prop:charged} for the Hamiltonian $H_\lambda\coloneqq H_0+\lambda\sum_{n,j}\sigma^x_{n,j}$, for which we use the convention that the largest eigenvalue is the relevant one, as for transfer matrices.
Fix $0<\vartheta<1/4$, put $m\coloneqq\lambda^{1/(2-\vartheta)}$, which is the low-energy scale of the rings, and assume that $L\ge1/m$.
Let $E_\lambda$ be the largest eigenvalue of $H_\lambda$ and $K_\lambda\coloneqq E_\lambda-H_\lambda\ge0$.

\begin{lemma}
    \label{IV-high:lem:spin-energy}
    Under the assumptions of Proposition~\ref{IV-high:prop:charged}, with $d$ fixed,
    \begin{equation}
        \label{IV-high:eq:spin-energy}
        \lambda\sum_{n,j}\abs{\langle O_{n,j}\rangle}\le C\parentheses[\big]{\langle H_{\mathrm{exc}}\rangle+N_{\mathrm s}Lm^2}
    \end{equation}
    in every state.
    Moreover, $H_\lambda\le e_{\mathrm{XX}}N_{\mathrm s}L-H_{\mathrm{exc}}/2+CN_{\mathrm s}Lm^2$, $E_\lambda\ge e_{\mathrm{XX}}N_{\mathrm s}L-O(N_{\mathrm s}/L)$, and $H_{\mathrm{exc}}\le2K_\lambda+CN_{\mathrm s}Lm^2$.
    Finally, for a single ring, $\log\operatorname{Tr}e^{-K_\lambda/m}\le C(1+Lm)$, and if the largest eigenvalue of $H_\lambda$ on the ring is simple and separated from the rest of the spectrum by a gap $\gamma>0$, then
    \begin{equation}
        \label{IV-high:eq:trace}
        0\le\log\operatorname{Tr}e^{-TK_\lambda}\le\exp\set[\big]{C(1+Lm)-\gamma(T-m^{-1})}\qquad\text{for }T\ge m^{-1};
    \end{equation}
    for $N_{\mathrm s}$ independent rings, the bound is multiplied by $N_{\mathrm s}$.
\end{lemma}

\begin{proof}
    By Young's inequality with the exponents $2/\vartheta$ and $2/(2-\vartheta)$, $\lambda x^\vartheta\le C(x^2+m^2)$ for $x\ge0$, so~\eqref{IV-high:eq:charge} and $L\ge1/m$ give~\eqref{IV-high:eq:spin-energy}.
    Applying the same inequality with a smaller constant in front of $x^2$ to $O_{n,j}=\sigma^x_{n,j}$ shows that $\lambda\sum\sigma^x\le H_{\mathrm{exc}}/2+CN_{\mathrm s}Lm^2$ as quadratic forms, and the first inequality follows from the quadrature formula for $H_0$, since $N_{\mathrm s}/L\le N_{\mathrm s}Lm^2$.
    For the lower bound on $E_\lambda$, we test $H_\lambda$ against a Fermi sea on each ring, adjusted by at most one mode at each Fermi point to have a definite parity; the field term has expectation zero in such a state, since it changes the parity.
    Combining the two bounds gives $H_{\mathrm{exc}}/2\le E_\lambda-H_\lambda+CN_{\mathrm s}Lm^2$.

    For the trace on a single ring, the min--max principle and the last bound show that $\operatorname{Tr}e^{-K_\lambda/m}\le e^{CLm}\operatorname{Tr}e^{-H_{\mathrm{exc}}/(2m)}$, and summing $\log(1+e^{-\abs{2\cos k}/(2m)})$ over the modes of both parity sectors gives the bound $C(1+Lm)$.
    If the largest eigenvalue is simple with gap $\gamma$, then all other eigenvalues of $K_\lambda$ are at least $\gamma$, so the sum of $e^{-TK_\lambda}$ over them is at most $e^{-\gamma(T-m^{-1})}\operatorname{Tr}e^{-K_\lambda/m}$, and~\eqref{IV-high:eq:trace} follows from $\log(1+y)\le y$.
\end{proof}

In Section~\ref{IV-high:sec:first}, the Hamiltonian of Proposition~\ref{IV-high:prop:tr-spin} is conjugated by a unitary that preserves the numbers of particles on the rings, and the following lemma compares its trace with that of $H_\lambda$; note that the field $\lambda$ is kept in $H_\lambda$ rather than treated as a perturbation.

\begin{lemma}
    \label{IV-high:lem:sandwich}
    Let $\varkappa\in(0,1]$ and $\psi_*\in\R$, and let $H'$ be a Hermitian operator such that $H'-H_\lambda-\psi_*N_{\mathrm s}L$ is the sum of the following three terms: a Hermitian operator bounded in both signs by $\varkappa(H_{\mathrm{exc}}+N_{\mathrm s}Lm^2)$ as a quadratic form; the operator $\varkappa\lambda\sum_{n,j}O_{n,j}$, or a sum of finitely many such families with bounded total coefficients, where the operators $O_{n,j}$ are as in Proposition~\ref{IV-high:prop:charged}; and an operator of norm at most $\varkappa N_{\mathrm s}Lm^2$.
    Then, $H'-H_\lambda-\psi_*N_{\mathrm s}L$ is bounded in both signs by $C\varkappa(K_\lambda+N_{\mathrm s}Lm^2)$, and, for every $T>0$, $\log\operatorname{Tr}e^{TH'}$ lies between
    \begin{equation}
        \label{IV-high:eq:sandwich}
        T(E_\lambda+\psi_*N_{\mathrm s}L)\pm C\varkappa N_{\mathrm s}LTm^2+\log\operatorname{Tr}e^{-(1\mp C\varkappa)TK_\lambda},
    \end{equation}
    with the upper signs for the upper bound and the lower signs for the lower bound.
\end{lemma}

\begin{proof}
    By Lemma~\ref{IV-high:lem:spin-energy}, the second term is bounded in both signs by $C\varkappa(H_{\mathrm{exc}}+N_{\mathrm s}Lm^2)$ in every state, hence as a quadratic form, and the bound $H_{\mathrm{exc}}\le2K_\lambda+CN_{\mathrm s}Lm^2$ turns the bounds on the three terms into the first assertion.
    Since $H_\lambda=E_\lambda-K_\lambda$, the operator $TH'$ therefore lies between $T(E_\lambda+\psi_*N_{\mathrm s}L)\mp C\varkappa N_{\mathrm s}LTm^2-(1\pm C\varkappa)TK_\lambda$, and the monotonicity of $A\mapsto\operatorname{Tr}e^A$ with respect to the order of quadratic forms, which follows from the min--max principle, gives~\eqref{IV-high:eq:sandwich}.
\end{proof}

\section{Removal of the neutral perturbation}
\label{IV-high:sec:neutral}

The perturbation $V_A$ of Proposition~\ref{IV-high:prop:tr-spin} preserves the number of particles on every ring, and its size per site, relative to the hopping, is at most $\poly(\beta)g$, where $g\coloneqq e^{-6a\beta}$.
As explained in Section~\ref{IV-high:sec:road}, bounding $V_A$ through its norm would change the logarithm of the partition function by about $g$ per site and unit of time, which is far too large on the tori that we need.
In this section, we show instead that $V_A$ can be removed by a unitary conjugation preserving the numbers of particles, up to a constant energy density $\psi_*$, which is the same on all tori, and a residue that is small compared with the excitation energy of the rings (Proposition~\ref{IV-high:prop:neutral}).
The conjugation is built from generators in the spirit of the Schrieffer--Wolff transformation~\cite{schrieffer1966relation,bravyi2011schrieffer}, constructed scale by scale.

The construction runs through the dyadic energy scales $r=1,1/2,1/4,\ldots$ down to a scale comparable with the low-energy scale $m$ of Section~\ref{IV-high:sec:spin}, and it treats the fermions of the rings, in which the words of $V_A$ are polynomials.
At each scale, we split the current perturbation according to the energies of its legs.
The part whose legs all have energies at most $r$ is passed on to the next scale.
The part that changes the excitation energy by at least a fixed fraction of $r$ is removed by conjugating with a suitable generator $S$, since the commutator $[S,H_0]$ can match it.
The remaining part has a leg of energy of order $r$ but changes the excitation energy only by a smaller amount, so it requires an excitation both before and after it acts; we retain it, since its expectation is bounded by $g$ times the excitation energy (Lemma~\ref{IV-high:lem:sw-ret}).
At the last scale, the operators that have been passed on have all their legs at energies of order $m$, and their norm per site is of order $gm^2$ (Lemma~\ref{IV-high:lem:sw-flow}); this is the gain that makes the method work, and it rests on the fact that the quadratic part of a symmetric neutral operator vanishes at the Fermi points.
The scalar parts, that is, the expectations in a reference Fermi sea, are collected in $\psi_*$, and higher orders in $g$ are treated in the same way up to a fixed order $J$, beyond which the remainder has norm of order $g^{J+1}$ per site.

\begin{proposition}
    \label{IV-high:prop:neutral}
    Let $0<m\le1/8$ with $\log(1/m)\le C_0\beta$ and $L\ge1/m$, and let $V_A$ be as in Proposition~\ref{IV-high:prop:tr-spin}, where the words on the different tori are periodizations of the same list and $L$ exceeds twice their extent along the rings.
    Fix an integer $J\ge1$, and suppose that the number $N_{\mathrm s}$ of rings exceeds $4(J+2)$ times the largest extent of a word along the strips.
    Then, there are a unitary $U$ that preserves the number of particles on every ring and a real number $\psi_*$, independent of $N_{\mathrm s}$, $L$ and the parities of the rings, with $\abs{\psi_*}\le\poly(\beta)g$, such that, in both signs and in the sense of quadratic forms,
    \begin{equation}
        \label{IV-high:eq:sw-main}
        \pm\set[\big]{U(H_0+V_A)U^*-H_0-\psi_*N_{\mathrm s}L}\le\poly(\beta)\set[\big]{g(H_{\mathrm{exc}}+N_{\mathrm s}Lm^2)+g^{J+1}N_{\mathrm s}L};
    \end{equation}
    the same $m$ is used on all tori.
    Moreover, let $O$ be a word of Proposition~\ref{IV-high:prop:tr-spin} without its coefficient, or a single $\sigma^x_{n,j}$, and, for a ring on which $O$ changes the parity, order the fermions of this ring starting at the beginning of the bounded interval where $O$ acts.
    Then,
    \begin{equation}
        \label{IV-high:eq:sw-spin}
        UOU^*=O+F_O+E_O,\qquad\norm{F_O}\le\poly(\beta)g,\qquad\norm{E_O}\le\poly(\beta)g^{J+1},
    \end{equation}
    and the two blocks of $F_O$ between opposite parity sectors of this ring are polynomials in its fermions, of degree bounded in terms of $J$ and the degree bound of Proposition~\ref{IV-high:prop:tr-spin}\ref{IV-high:itm:tr-words}, with arbitrary operators on the spectators as coefficients; this holds separately for every ring on which $O$ changes the parity.
\end{proposition}

Throughout this section, the bounds of the form $\poly(\beta)$ are uniform in the periods, the parities of the rings and the scales, and they may depend on the fixed orders $J_0$ and $J$; in particular, no constant depending exponentially on the number of strips of a word enters.
The strips on which a word acts lie in an interval of polynomial length in $\beta$.
The construction concerns $V_A$ alone; the field $\lambda\sum\sigma^x$ and the perturbations $V_B$ and $V_C$ are only conjugated afterwards, through~\eqref{IV-high:eq:sw-spin}.

\subsection{Densities and their norms}
\label{IV-high:ssec:sw-norms}

We first set up the fermionic calculus in which the construction takes place.
Throughout the calculation, the parity of the number of particles on each ring is fixed.
On each ring, we use the Jordan--Wigner fermions with the full canonical anticommutation relations (CAR) on the corresponding grid of momenta, periodic or antiperiodic according to the parity, and we restrict to the prescribed parity sectors only after the calculation; Klein factors can be used between different strips.
The words of class~A are even on each strip separately.
In the ordering that starts at the site $1$ of a ring, the fermions are $c_j=(\prod_{i<j}(1-2n_i))\sigma^-_j$ with $n_i=\sigma^+_i\sigma^-_i$, so that the hopping across the boundary of the ordering carries the multiplier $-(-1)^{\hat N_n}$; this is the \textbf{twist} of the ring, equal to $+1$ or $-1$ according to its parity.
Moving the starting point of the ordering transports the fields of a neutral word by the twisted shift: moving the first site of an occupied set of $l$ sites cyclically through the others gives the sign $(-1)^{l-1}$ when that site is occupied, which is exactly the twist.
Consequently, the local expressions of neutral words in the different orderings are covariant under translations, in each parity sector.

Next, let $e(k)\coloneqq2\cos k$, and let $\langle\cdot\rangle_0$ be the gauge-invariant quasi-free state with occupation
\begin{equation}
    f_0(k)\coloneqq\indicator{\set{e(k)>0}}+\tfrac12\indicator{\set{e(k)=0}},
\end{equation}
both on the grids and on the line; it is the Fermi sea, with the modes of zero energy half filled for the sake of quadrature and particle-hole symmetry.
Wick ordering and all eliminations below refer to this state.
Thus, the expectation of a product of fields is the signed sum over complete pairings of the two-field expectations in their given order, in particular $\langle c_k^*c_{k'}\rangle_0=f_0(k)\indicator{\set{k=k'}}$ on the grids, and the Wick product subtracts all contractions, so that a product equals the sum over partial pairings of the contractions times the Wick product of the remaining legs.
The form estimates below hold for arbitrary occupations of the modes of zero energy.
We write $\mathfrak d\coloneqq[H_{\mathrm{exc}},\cdot\,]$, which equals $[-H_0,\cdot\,]$ on neutral operators, and $\alpha_t\coloneqq\exp(it\mathfrak d)$; on the line, $\alpha_t$ is defined by the one-body evolution of the fields.
The frequencies of a product of fields are the sums of the signed excitation energies of its legs, and frequency cutoffs are applied by integrating against inverse Fourier transforms.

We organize all perturbations as sums of translates of densities.
A \textbf{density} is an operator attached to a center $(n,u)$, consisting of a ring $n$ and a coordinate $u$ on it; the strips on which it acts, which we call its assigned strips, lie within a polynomial distance of $n$, and it is translated together with its center, including its dependence on the parities of its assigned strips.
A bound on the size of a list of densities means the sum of the bounds over the types of densities at one center, uniformly in the ring of the center, and all counts of strips refer to the assigned strips.
We choose a center in the support of each word of $V_A$, and we symmetrize under the adjoint, the complex conjugation in the occupation basis, and the simultaneous particle-hole transformation, all of which preserve the neutral sum; no sum over the parities of the rings is made.

To measure densities, let $\partial_i$ be the graded derivation that removes the field $i$, where the index $i$ specifies a ring, a site $u_i$, and whether the field creates or annihilates; equivalently, $\partial_iW$ is the graded commutator of $W$ with the dual field, and the derivatives of a Wick product remove the indicated legs with the signs of their positions.
For $0<r\le1$ and integers $k_1,k_2\ge0$, we define
\begin{equation}
    \label{IV-high:eq:sw-norm}
    \abs{W}_{k_1,k_2;r,u}\coloneqq\sum_{l=0}^{k_1}r^{l/2}\sum_{i_1,\ldots,i_l}\parentheses[\Big]{1+r\max_{l'\le l}\abs{u_{i_{l'}}-u}}^{k_2}\norm{\partial_{i_1}\cdots\partial_{i_l}W},
\end{equation}
where the term $l=0$ is the operator norm and distances on the ring are cyclic.
The factor $r^{l/2}$ compensates the size $r^{-1/2}$ of a field spread over a region of length $1/r$, and the weight measures the localization of $W$ around $u$ on the scale $1/r$.
A density $W$ centered at $(n,u)$ is a \textbf{density at scale $r$ of size $A$} if $\abs{W}_{k_1,k_2;r,u}\le\poly_{k_1,k_2}(\beta)A$ for all fixed $k_1$ and $k_2$, if the frequencies of all its legs, including those of its Wick expansion, lie in the band $\abs{e}\le\poly(\beta)r$, where polynomial changes of the width of the band are allowed, and if its degree on each assigned strip is bounded independently of $\beta$, so that its total degree is polynomial in $\beta$.
These bounds apply also to polynomials in the fermions of the line, by norm limits from finite collections of modes, and, at fixed $\beta$ and degree, the weighted bounds on all derivatives give absolutely summable arrays of Wick coefficients, by taking reference expectations.
Every word of $V_A$, without its coefficient, is a density of size one at scale one: this follows from the graded Leibniz rule applied to the factors of the word, including the local parity factors $1-2c_i^*c_i$ of the Jordan--Wigner representation, since each undifferentiated factor has norm at most one and at most $k_1$ factors are differentiated.

Finally, we carry out the calculation on the rings and on the line in parallel.
We lift the finite ring to the interval of $L$ representatives centered at $u$, transporting the twist, and we embed its CAR into that of the line.
To a density $W$ of size $A$ at scale $r$, we attach the comparison estimate
\begin{equation}
    \label{IV-high:eq:sw-comp}
    \abs{W^{(L)}-W^{(\infty)}}_{k_1,k_2;r,u}\le\poly_{k_1,k_2}(\beta)A(Lr)^{-2},
\end{equation}
where $W^{(L)}$ and $W^{(\infty)}$ are its versions on the ring and on the line; it holds for the words of $V_A$, after enlarging the constants for bounded $L$ if necessary.
The coordinates along the strips of a connected product of at most $J+1$ words have an unambiguous common lift, by the assumption on $N_{\mathrm s}$, so they need no comparison.

\subsection{One-body filters}

The splitting according to the energies of the legs is done with smooth one-body multipliers, which act on the fields as functions of their energy $e$.
Fix an even smooth function $\chi:\R\to[0,1]$ equal to one on $[-1/2,1/2]$ and to zero outside $[-1,1]$, and let $\chi_s(e)\coloneqq\chi(e/s)$; we use $\chi_s$ and its smooth enlargements as reproducing multipliers on bands, and, when $s$ times a polynomial exceeds the whole band, we may use the identity instead.
For a one-body multiplier $\phi$, we write $\check\phi$ for its kernel in position space.

\begin{lemma}
    \label{IV-high:lem:sw-filter}
    Let $\phi$ be $\chi_s$ or a smooth multiplier supported in $\abs{e}\le\poly(\beta)s$ whose derivatives of order $l$ are bounded by $\poly_l(\beta)s^{-l}$.
    Then, for every fixed $k$,
    \begin{equation}
        \label{IV-high:eq:sw-kernel}
        \abs{\check\phi(z)}\le\poly_k(\beta)s(1+s\abs{z})^{-k},
    \end{equation}
    and evolving for a time $t$ multiplies this bound by at most $(1+s\abs{t})^{k'}$, with a fixed $k'$.
    Consequently, the weighted $\ell^1$ norms of these kernels are bounded by $\poly(\beta)$ and their weighted $\ell^2$ norms by $\poly_k(\beta)\sqrt s$; these bounds persist under periodization with either twist when $Ls\ge1$, and, for a column of the kernel based within distance $L/4$ of the center and lifted in the chart centered there, the difference between the ring and the line is smaller by any prescribed factor $(Ls)^{-k}$, also with fixed polynomial weights measured from the base of the column.
    Moreover, for $\abs{z}\le L/2$, the Fourier coefficients of $f_0\phi$ on the ring and on the line differ by at most
    \begin{equation}
        \label{IV-high:eq:sw-half}
        \poly(\beta)s(1+s\abs{z})^2(Ls)^{-2},
    \end{equation}
    and, for $\phi=1$, by at most $C\abs{z}/L^2$.
\end{lemma}

\begin{proof}
    The bounds on the kernels follow from the size of the support of $\phi$ and integration by parts, and the same argument applies to the time-evolved multipliers $e^{ite}\phi$ and to their periodizations.
    For~\eqref{IV-high:eq:sw-half}, note that, on the occupied arc, the grid of the ring gives the midpoint rule or the endpoint trapezoidal rule, since $L$ is even and the two Fermi points are either both grid points or both midpoints of cells.
    The error is therefore at most $CL^{-2}$ times the $L^1$ norm on the arc of the second derivative of $\phi(k)e^{ikz}$, which gives~\eqref{IV-high:eq:sw-half}.
    For $\phi=1$, the sum of $e^{ikz}$ over the arc differs from its integral by replacing $1/z$ by $(\pi/L)\cot(\pi z/L)$ or $(\pi/L)\csc(\pi z/L)$ in the formula for the endpoints, with the limiting convention at $z=0$, which gives the sharper bound.
\end{proof}

The sharper bound for $\phi=1$ can be used with $s=r$ in~\eqref{IV-high:eq:sw-half} for a reference contraction without filter.

\subsection{Localization and commutators}

Densities at scale $r$ are localized on the scale $1/r$ around their centers, up to tails that decay faster than any power; as a consequence, commutators of densities with distant centers are small, which is what keeps the construction local.

\begin{lemma}
    \label{IV-high:lem:sw-localize}
    Let $W$ be a density of size $A$ at scale $r$ centered at $(n,u)$, and let $R>0$.
    For every fixed $k$, $k_1$ and $k_2$, one can discard all sites outside the ball of radius $R$ around $u$ at the cost of an error of norm~\eqref{IV-high:eq:sw-norm} at most $\poly_k(\beta)A(1+rR)^{-k}$, where an estimate with arbitrary fixed exponents may use larger fixed exponents on the input.
    If, moreover, $W$ satisfies~\eqref{IV-high:eq:sw-comp} and $R\le L/4$, the same bound holds for the difference $W^{(L)}-W^{(\infty)}$, with the additional factor $(Lr)^{-2}$.
    The same holds for graded polynomials, for polynomials with spectators, and for changing the signs of the fields on a remote set.
\end{lemma}

\begin{proof}
    One map that discards the exterior is the conditional expectation that replaces the CAR of the exterior sites by its tracial state.
    To estimate its effect, rotate the exterior fields through the angle $\pi/2$ into an independent copy of the CAR and then take the state of the copy.
    Along the rotation, the derivative of $W$ is a sum of terms $\sum_{i\ \mathrm{exterior}}b_i'\,\partial_iW$, with the appropriate creation or annihilation operators $b_i'$ of the copy and the signs of the exterior positions.
    Inserting a smooth reproducing multiplier of the original band into the array $\partial_iW$, the field paired with $\partial_jW$ becomes a packet on the copy, whose norm is at most $\poly_k(\beta)\sqrt r$, with the additional factor $(1+rR)^{-k}$ when $\abs{u_j-u}\le R/2$, by Lemma~\ref{IV-high:lem:sw-filter}; the other indices $j$ are paid by the weight in~\eqref{IV-high:eq:sw-norm}.
    This cancels the cost $r^{-1/2}$ of the derivative.
    For the derivatives of the error, the exterior indices already lie in a weighted tail, and, for the interior indices, we apply the same rotation to the differentiated polynomial.

    For a difference satisfying~\eqref{IV-high:eq:sw-comp}, we insert the two reproducing multipliers, on the ring and on the line, before subtracting, and the line multiplier paired with the difference of the derivative arrays gives the assertion.
    For the error from changing the multiplier, the columns based within $L/4$ differ in $\ell^2$ by at most $\poly_k(\beta)\sqrt r(Lr)^{-k}$, by Lemma~\ref{IV-high:lem:sw-filter}, and the columns based elsewhere are paid by the weighted tails of the derivatives.
    This argument applies to every fixed array of derivatives, and it avoids assuming that a lifted difference has an exact Fourier band.
\end{proof}

\begin{lemma}
    \label{IV-high:lem:sw-commute}
    The graded commutator of two densities of sizes $A$ and $A'$, at scales $r$ and $s$ and centered at $u$ and $u'$, has norm at most
    \begin{equation}
        \label{IV-high:eq:sw-loc}
        \poly_k(\beta)AA'\parentheses[\big]{1+\min\set{r,s}\abs{u-u'}}^{-k}
    \end{equation}
    for every fixed $k$, and it vanishes unless their assigned strips overlap.
    If the scales are comparable, that is, if $r/s$ and $s/r$ are bounded by polynomials in $\beta$, the commutator summed over the relative center is a density of size $AA'/r$ at scale $r$, up to polynomial factors, whose band is contained in the union of the two bands and which satisfies~\eqref{IV-high:eq:sw-comp}.
\end{lemma}

\begin{proof}
    By Lemma~\ref{IV-high:lem:sw-localize}, both densities can be localized at the cost of the tails in~\eqref{IV-high:eq:sw-loc}, and the localized parts commute when their supports are disjoint; this gives~\eqref{IV-high:eq:sw-loc}.
    For comparable scales, we apply the graded Leibniz rule to the derivatives of the commutator and the same argument to each differentiated factor; weights around $u$ cost the second factor at most an extra $(1+r\abs{u'-u})^{k_2}$, which is absorbed by taking $k$ larger.
    For~\eqref{IV-high:eq:sw-comp}, if $\abs{u-u'}>L/8$, we use~\eqref{IV-high:eq:sw-loc} with its extra decay; otherwise, we change the lift of the second factor to the chart centered at $u$, paying an arbitrary power of $(Lr)^{-1}$ by localizing outside $L/4$ around its own center, and we apply the localization for differences in Lemma~\ref{IV-high:lem:sw-localize}, keeping the decay in $\abs{u-u'}$ on each side.
\end{proof}

We also need a bound on nested commutators that requires no comparison of the scales, as long as they decrease along the nesting.

\begin{lemma}
    \label{IV-high:lem:sw-sep}
    Let $W_0$ be a density of size $A_0$ at scale $r_0$ centered at $u$, and let $W_1,\ldots,W_k$ be even densities of sizes $A_i$, at scales $r_0\ge r_1\ge\cdots\ge r_k$ and centered at $u_i$, where $k$ is bounded by a fixed truncation order.
    Then, for every fixed $k'$, the nested commutator $[W_k,[\ldots,[W_1,W_0]\ldots]]$ has norm at most
    \begin{equation}
        \label{IV-high:eq:sw-sep}
        \poly_{k'}(\beta)A_0\prod_{i=1}^kA_i\,\parentheses[\Big]{1+\max_ir_i\abs{u_i-u}}^{-k'},
    \end{equation}
    and summing over the centers $u_1,\ldots,u_k$ costs at most a factor $\poly(\beta)\prod_ir_i^{-1}$.
    The same holds when $W_0$ is odd and $W_1,\ldots,W_k$ are even, and when the widths of the bands are changed by polynomial factors.
\end{lemma}

\begin{proof}
    Join every new center $u_i$ to the nearest of $u,u_1,\ldots,u_{i-1}$.
    The path from $u$ to the center $u_{i_*}$ that maximizes $r_i\abs{u_i-u}$ contains an edge, say the one ending at $u_l$, whose length times $r_l$ is at least the maximum divided by $k$; recall that the scales decrease.
    The commutator with $W_l$ differentiates the preceding nested commutator by the Leibniz rule, and each resulting term is bounded by applying~\eqref{IV-high:eq:sw-loc} to one pair of factors at least this far apart and bounding all other norms directly.
    Summing over the centers costs $\poly(\beta)\prod_ir_i^{-1}$, by taking $k'>2k$ and using the overlaps of the assigned strips.
\end{proof}

\subsection{Projection onto lower energies}
\label{IV-high:ssec:sw-pass}

We now show that projecting all legs of a density onto a smaller band gains a factor that is quadratic in the ratio of the scales, which is the source of the factor $m^2$ in~\eqref{IV-high:eq:sw-main}.
The projection is a Gaussian contraction, defined as follows.
For a one-body multiplier $\phi$, that is, a function of the momentum, with $\abs{\phi}\le1$, let $\Phi[\phi]$ be the map that applies $\phi$ to every leg of a Wick product, with the adjoint convention for conjugate fields.
This map is a contraction in operator norm: using the isometric one-particle map $f\mapsto\phi f\oplus(1-\abs{\phi}^2)^{1/2}f$ into the CAR of the rings and of an independent copy, and taking the reference expectation on the copy, leaves the joint covariance of the inputs unchanged, and expanding a Wick product yields the defining rule.
The same argument shows that $\Phi[\phi]\Phi[\phi']=\Phi[\phi\phi']$, and we abbreviate $\Phi_s\coloneqq\Phi[\chi_s]$.

\begin{lemma}
    \label{IV-high:lem:sw-flow}
    Let $W$ be a density of size $A$ at scale $r$ satisfying~\eqref{IV-high:eq:sw-comp}.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:flow-evolution} For every $t\in\R$, the free evolution $\alpha_tW$ satisfies the same bounds as $W$, up to fixed powers of $1+r\abs{t}$ in each seminorm.
        Consequently, a multiplier of $\mathfrak d/r$ whose inverse Fourier transform has all absolute moments bounded by polynomials in $\beta$ preserves these bounds, and so does $\Phi_s$ for $s$ comparable with $r$, up to polynomial factors in the ratio of the scales.
        \item \label{IV-high:itm:flow-gain} Suppose, moreover, that $W$ is neutral on each strip, real, Hermitian and invariant under the simultaneous particle-hole transformation, and let $\overline W\coloneqq(W+\eta W)/2$, where $\eta$ is the twisted translation by one unit along the rings.
        Then, for every $L^{-1}\le s\le r$, the density
        \[
            \Phi_s\parentheses[\big]{\overline W-\langle W\rangle_0}
        \]
        has size $A(s/r)^2$ at scale $s$ and satisfies~\eqref{IV-high:eq:sw-comp} with this size and scale, and the reference expectations $\langle W\rangle_0$ on the ring and on the line differ by at most $\poly(\beta)A(Lr)^{-2}$.
    \end{enumerate}
    Averaging over $\eta$ does not change the sum of the densities over their centers.
\end{lemma}

\begin{proof}
    We first describe the Gaussian contractions in more detail, including their derivatives and their comparison between the ring and the line; we need these details because the number of legs of a word is not fixed.
    On a product of fields, the map $\Phi[\phi]$ replaces each field by the output field with vector $\phi f$, and it contracts each pair of removed fields with the auxiliary covariance, which, in the two possible orders, is given by the matrices
    \begin{equation}
        \Gamma\coloneqq f_0-\phi^*f_0\phi\qquad\text{and}\qquad\Gamma'\coloneqq1-f_0-\phi^*(1-f_0)\phi.
    \end{equation}
    More generally, every pair with $0\le\Gamma\le1-\phi^*\phi$ and $\Gamma'=1-\phi^*\phi-\Gamma$ defines a contractive map by the same dilation, with an auxiliary occupation obtained by factoring $\Gamma$ through $(1-\phi^*\phi)^{1/2}$ on its range and extending by continuity.
    Between two such admissible maps, we interpolate linearly in $\phi$ and $\Gamma$, with the resulting $\Gamma'$; the convexity of the squared norm of vectors shows that the interpolated maps are admissible.

    The derivative of the interpolated map $\Psi$ with respect to the interpolation parameter $v\in[0,1]$, applied to a product $W$ of fields, has two kinds of terms: a differentiated output field placed at the left, in front of the map applied to $\partial_iW$, and a differentiated contraction, which multiplies the map applied to $\partial_i\partial_jW$.
    Moving a differentiated field to the left produces anticommutators, which are terms of the second kind with entries of $\dot\phi^*\phi$ or $\phi^*\dot\phi$.
    Precisely, writing $\tilde c_i$ for the output field of the input field $i$ and $\Gamma_{ij}$ for the auxiliary contraction in the given order,
    \begin{equation}
        \frac{d}{dv}\Psi W=\sum_i\dot{\tilde c}_i\,\Psi(\partial_iW)+\frac12\sum_{i,j}\parentheses[\big]{\dot\Gamma_{ij}+\set{\tilde c_i,\dot{\tilde c}_j}}\Psi(\partial_j\partial_iW),
    \end{equation}
    where the coefficient of the second sum is antisymmetric because $\Gamma_{ij}+\Gamma_{ji}+\set{\tilde c_i,\tilde c_j}$ does not depend on $v$, and the signs for nonadjacent positions are those of the removal of the fields.
    To verify this formula, note that, for the first input field $c_k$ of a product, the auxiliary pairing rule gives $\Psi(c_kW)=\tilde c_k\Psi(W)+\sum_i\Gamma_{ki}\Psi(\partial_iW)$; the displayed formula satisfies the derivative of this recursion, since moving $\dot{\tilde c}_i$ past $\tilde c_k$ cancels the term $\set{\tilde c_k,\dot{\tilde c}_i}$, so the formula follows by induction on the length of the product.
    Finally, a derivative with respect to an output field acts through the array of $\phi$ on the corresponding derivative of the input, by the same product rule.

    We now prove~\ref{IV-high:itm:flow-evolution}.
    On a polynomial in a band, the evolution is the contraction with the one-body evolution times a smooth reproducing multiplier of the band, so the bounds on the arrays of derivatives follow from Lemma~\ref{IV-high:lem:sw-filter} and the contractivity of the maps.
    To compare the ring with the line, we first discard the exteriors of the balls of radius $L/4$ around the center of both inputs by Lemma~\ref{IV-high:lem:sw-localize}, and, on this common interior, we compare the two maps through the admissible interpolation, with the output on the ring lifted to the line.
    The columns of the two multipliers differ in $\ell^2$ by at most $\poly_k(\beta)\sqrt s(Ls)^{-k}$ and in weighted $\ell^1$ by at most $\poly_k(\beta)(Ls)^{-k}$, and the coefficients of the two-field terms in the derivative are bounded by $\poly(\beta)s(1+s\abs{u_i-u_j})^2(Ls)^{-2}$, by~\eqref{IV-high:eq:sw-half}, its version without filter and the Cauchy--Schwarz inequality.
    This proves the comparison, by~\eqref{IV-high:eq:sw-norm} and the comparison of the inputs, with $s$ comparable with $r$; here we regard the inputs on the common interior as polynomials in the fields of that interior, with the output multipliers restricted accordingly.
    Setting $\phi=0$ and using the contraction without filter proves the comparison of the reference expectations, and, throughout, the evolution contributes only fixed powers of $1+r\abs{t}$.

    For~\ref{IV-high:itm:flow-gain}, we first consider the Wick components of degree at least four, for $s\le r$.
    The Taylor expansion at $v=0$ of $\Phi[v\chi_s]W$ has, as its coefficient of order $l$, precisely the Wick component of degree $l$ with the multiplier $\chi_s$ on its legs, and we only need the integral remainder after the degree three.
    In the derivative formula for this map, the factors with one leg have norm $O(\sqrt s)$ and those with two legs are $O(s)$ times $v$.
    Hence, $q$ derivatives of the map form a sum, over $q\le l\le2q$, of input derivatives of order $l$, with coefficients of norm at most $C_qs^{l/2}$, followed by a contractive map, since later derivatives may differentiate the explicit factor $v$ in a two-leg factor at most once; all these constants allow polynomial factors from the bands.
    For $j$ derivatives with respect to output fields, we use first the $j$ columns of $v\chi_s$ and then the Taylor remainder of order $(4-j)_+$ on the differentiated input, where the order zero means that nothing is subtracted.
    Consequently, the weighted norm of the derivatives, including its factor $s^{j/2}$, is bounded by a fixed sum of terms $\poly(\beta)A(s/r)^{(j+l)/2}$ with $j+l\ge4$, where the weights are transported by Lemma~\ref{IV-high:lem:sw-filter}.
    This achieves the gain $(s/r)^2$ without summing an absolute expansion over all the legs.
    For the comparison, the same Taylor formula applies to each input, including the exterior tail before it is discarded, whose cost now carries the additional factor $(s/r)^2$.
    On the common interior, the factors outside the remaining contractive map differ between the ring and the line by at most their majorants above times $(Ls)^{-2}$, with fixed additional weights on the input indices, by the estimates on the columns and~\eqref{IV-high:eq:sw-half} applied to $\chi_sf_0\chi_s$; the differences of the remaining maps are treated through the admissible interpolation, with at most two further derivatives and the factors $\sqrt s$ and $s$, paid by the input at scale $r$; and the difference of the inputs is paid by $(Lr)^{-2}\le(Ls)^{-2}$.
    The orders of the derivatives and the weights used here are fixed for each desired output seminorm.

    It remains to treat the quadratic part.
    Its coefficients are the reference expectations of the second derivatives of $W$, up to signs, so their weighted absolute sum is at most $\poly(\beta)A/r$, and their differences between the ring and the line carry the additional factor $(Lr)^{-2}$, by the argument for the reference expectations applied to the arrays of derivatives.
    The Wick grading respects the symmetries of $W$, since $f_0$ is even and $f_0(k+\pi)=1-f_0(k)$.
    Since $W$ conserves the number of particles on each ring, only terms $:\!c_i^*c_j\!:$ on the same strip occur, and reality and Hermiticity make the kernel real and symmetric.
    The particle-hole transformation maps the fields to $(-1)^{u_i}$ times their adjoints, up to a common sign on each strip, so only pairs of sites of opposite parities occur.
    For one such pair, together with its transpose and the average over the translation $\eta$, the kernel in momentum space contains the factor
    \begin{equation}
        (1+e^{i(k'-k)})\parentheses[\big]{e^{-iku_i+ik'u_j}+e^{-iku_j+ik'u_i}},
    \end{equation}
    up to the common phase of the center.
    At each pair of coinciding Fermi points, the second factor vanishes, and at the two pairs of distinct Fermi points, the first factor vanishes.
    Hence, after multiplication by $\chi_s(k)\chi_s(k')$, the kernel gains a factor $s(1+\abs{u_i-u}+\abs{u_j-u})$, in addition to the two norms $\sqrt s$ of the packets.
    To verify this gain also in the norms of the derivatives, we split the momenta into the neighborhoods of the two Fermi points, subtract the value at the zero, and integrate the first derivatives along a segment in the rescaled variables; equivalently, we subtract each exponential at its Fermi point in the product by telescoping.
    This yields a bounded number of products of one-body kernels as in~\eqref{IV-high:eq:sw-kernel}, with the indicated gain and fixed further powers of $1+s(\abs{u_i-u}+\abs{u_j-u})$ for the moments; when $s$ is bounded below, the gain can be paid by a constant, and the Wick constants obey the same bounds by the Cauchy--Schwarz inequality.
    Multiplying these estimates by $\poly(\beta)A/r$ gives the size $\poly(\beta)A(s/r)^2$.
    The comparison follows by periodizing the two packets and applying~\eqref{IV-high:eq:sw-half} to their Wick constant, with the same gain, where the indices outside the central half of the chart are paid by further moments of the array of coefficients; the twist commutes with this argument, since a translated field on the finite grid is the multiplication by a phase of its momentum.
\end{proof}

\subsection{Retained operators}
\label{IV-high:ssec:sw-keep}

Next, we bound the part of a density that the construction retains at its own scale: the part with a leg of energy of order $r$ whose total frequency is nevertheless small.
Fix an even real smooth function $\chi_{\mathrm{ret}}$, equal to one on $[-1/16,1/16]$ and supported in $[-1/8,1/8]$, and, for a density $W$ of size $A$ at scale $r$ with $Lr\ge1$, let
\begin{equation}
    W_{\mathrm{ret}}\coloneqq\chi_{\mathrm{ret}}(\mathfrak d/r)(1-\Phi_r)W.
\end{equation}
Let $N_{\deg}\ge1$ be a polynomial upper bound on all total degrees in the construction of Section~\ref{IV-high:ssec:sw-algorithm}; for instance, we may take $N_{\deg}$ to be $2J+2$ times the largest degree of the words of $V_A$ and of $H_0$.
The following lemma shows that retained operators are bounded by the excitation energy, also after commutators with operators of lower scales, provided that these operators only involve low energies.

\begin{lemma}
    \label{IV-high:lem:sw-ret}
    In every state and in every sector with fixed parities, the sum of the translates of $W_{\mathrm{ret}}$ has absolute expectation at most $\poly(\beta)Ar^{-2}\langle H_{\mathrm{exc}}\rangle$.
    The same holds, with the additional factor $\prod_{i=1}^k(A_i/r_i)$, for a bounded number $k$ of successive commutators of this sum with sums of translates of even neutral densities of sizes $A_i$ at scales $r\ge r_1\ge\cdots\ge r_k$, provided that every leg of every commuting density satisfies
    \begin{equation}
        \label{IV-high:eq:sw-safe}
        \abs{e}<r/(64N_{\deg}).
    \end{equation}
\end{lemma}

\begin{proof}
    We first isolate a leg of energy of order $r$.
    By the fundamental theorem of calculus applied to the Gaussian contractions with the multipliers $\phi(v)\coloneqq\chi_r+v(1-\chi_r)$, $0\le v\le1$, the operator $(1-\Phi_r)W$ is an integral of terms in which one leg of a Wick product carries the multiplier $1-\chi_r$ and the map $\Phi[\phi(v)]$ acts on the derivative of $W$ with respect to this leg.
    As before, the selected leg may also be given a smooth reproducing multiplier of the original band, so its energy satisfies $\abs{e}\ge r/2$.
    We split it into a part creating an excitation and a part annihilating one, relative to $H_{\mathrm{exc}}$.
    The creating part can be moved to the far left of the remaining Wick product as an ordinary field, since the corresponding contractions vanish, and the annihilating part to the far right, in which case we take the adjoint of the resulting term; no change of sign occurs on the support of the selected leg.
    We can thus work with terms of the form
    \begin{equation}
        \label{IV-high:eq:sw-one}
        b^*(f_{u,i})\,\tilde W_{u,i},
    \end{equation}
    inside integrals with absolute moments bounded by polynomials, where $b^*(f_{u,i})$ creates an excitation in a packet $f_{u,i}$ on one strip, translated together with the center $u$ and with a uniformly bounded Fourier multiplier, and $\tilde W_{u,i}$ comes from $\Phi[\phi(v)]\partial_iW_u$.
    In the Fourier representation of $\chi_{\mathrm{ret}}(\mathfrak d/r)$, both factors are evolved for the same time.
    Since the first factor has frequency at least $r/2$ and the product has frequency in $[-r/8,r/8]$, we may insert on the second factor a smooth spectral multiplier supported in $\mathfrak d/r\le-1/4$ and equal to one on $[-\poly(\beta),-3/8]$, with the lower endpoint beyond all frequencies of the band; by integration by parts, the inverse Fourier transform of such a multiplier has moments bounded by polynomials.
    By Lemma~\ref{IV-high:lem:sw-flow}\ref{IV-high:itm:flow-evolution}, $\tilde W_{u,i}$ is then a density at scale $r$, with sizes $A_i'$ such that
    \begin{equation}
        \label{IV-high:eq:sw-Q}
        \sum_iA_i'\le\poly(\beta)Ar^{-1/2},
    \end{equation}
    where $i$ runs over the offsets from the center and the types of fields, and where, for the finitely many seminorms needed, we take the sum of the majorants of the arrays of derivatives, including the moments needed for the time evolutions.
    In detail, the packets paired with $\partial_iW_u$ are the columns of $1-\chi_r$ times the reproducing multiplier, projected onto one sign of the excitation energy, as one sees by expanding the Wick derivative in position coordinates and using the reproducing identity there; for a fixed type of field and a fixed offset $u_i-u$, they are translates of a single packet, including their free evolution, which makes~\eqref{IV-high:eq:sw-Q} uniform in $u$.
    All integrals in this description are estimated in absolute value after the frequency restriction of the second factor.

    Next, we show that the second factor annihilates states without high excitations, locally.
    We dilate the one-body space into two copies by $f\mapsto\phi_{\mathrm{hi}}f\oplus\phi_{\mathrm{lo}}f$, where $\phi_{\mathrm{hi}}$ and $\phi_{\mathrm{lo}}$ are the sine and the cosine of a smooth angle, so that $\phi_{\mathrm{hi}}^2+\phi_{\mathrm{lo}}^2=1$, with $\phi_{\mathrm{hi}}=0$ on $\abs{e}\le r/(64N_{\deg})$ and $\phi_{\mathrm{hi}}=1$ on $\abs{e}\ge r/(32N_{\deg})$; we call the first copy high and the second one low.
    We embed the state by placing the complementary variables in the vacuum of excitations, treating the modes of zero energy as particles in both copies; the transformation mixes only equal energies, so the joint excitation energy of the embedded state equals the original one, and we suppress the corresponding canonical homomorphism of polynomials from the notation.
    All terms of $\tilde W_{u,i}$ lower the joint excitation energy by at least $r/4$, whereas a product of at most $N_{\deg}$ low legs can lower it by at most $r/32$, whatever the occupations are.
    Hence, with $\Pi_{\mathrm{hv}}$ the projection onto the vacuum of the high copy,
    \begin{equation}
        \label{IV-high:eq:sw-kills}
        \tilde W_{u,i}\Pi_{\mathrm{hv}}=0,
    \end{equation}
    as one can also check on matrix elements in a joint basis of eigenvectors of the energies; this requires no bound on the number of low excitations of the initial state.
    Moreover, in the local coordinates of the high copy given by the Fourier transforms of its annihilators of excitations, with the momenta of the holes reversed so that translations act in the same way on particles and holes, the operator $\tilde W_{u,i}$ has an approximation that is local within the radius $R$ around $u$ on its assigned strips, with error in norm at most $\poly_{k'}(\beta)A_i'(1+rR)^{-k'}$ for every fixed $k'$.
    Indeed, in the proof of Lemma~\ref{IV-high:lem:sw-localize}, the packets on the high copy now carry the additional multipliers $\phi_{\mathrm{hi}}$ times either spectral projection of the sign of the energy, which are smooth after the cut around zero, and, with the reproducing multiplier of the band, they satisfy~\eqref{IV-high:eq:sw-kernel} with polynomial constants; the bound uses only a fixed number of seminorms of $\tilde W_{u,i}$, and the low copy is left unrestricted.
    Since the local approximation omits the exterior high coordinates, it has the same norm on the two vacuum subspaces, and, together with~\eqref{IV-high:eq:sw-kills}, we obtain
    \begin{equation}
        \label{IV-high:eq:sw-ball}
        \norm{\tilde W_{u,i}\Pi_R}\le\poly_{k'}(\beta)A_i'(1+rR)^{-k'},
    \end{equation}
    where $\Pi_R$ requires the vacuum of the high copy only in the ball of radius $R$ around $u$; for odd operators, we put the exterior coordinates last in the ordering of the CAR.

    Under~\eqref{IV-high:eq:sw-safe}, all fields of the commuting densities lie on the low copy, so each subsequent commutator acts only on $\tilde W_{u,i}$ and commutes with $\Pi_R$.
    For fixed subsequent centers, let $\tilde W'$ be the resulting nested commutator of $\tilde W_{u,i}$; its norm obeys~\eqref{IV-high:eq:sw-sep}, and its product with $\Pi_R$ obeys~\eqref{IV-high:eq:sw-ball} times $\poly(\beta)\prod_jA_j$.
    Taking the geometric mean of the two bounds, after starting with twice the decay exponents, gives both decay factors at once; the sums may be restricted to successively overlapping assigned strips, since the commutators vanish otherwise.

    Finally, we estimate the expectation.
    For a unit vector $\Psi$ in the enlarged space, let $\mathcal N_R(u)$ count the high excitations in the ball of radius $R$ around $u$.
    With $R_l\coloneqq2^l/r$, we decompose $\Psi$ using $1-\Pi_{R_0}$ and the successive differences $\Pi_{R_l}-\Pi_{R_{l+1}}$, stopping once the strips are exhausted; the remaining vacuum term is annihilated by~\eqref{IV-high:eq:sw-kills}.
    The squared norm of each difference applied to $\Psi$ is at most $\langle\mathcal N_{R_{l+1}}(u)\rangle$, and every contributing high mode has energy at least $r/(64N_{\deg})$, since the complementary modes are in the vacuum and $\phi_{\mathrm{hi}}$ vanishes below this value.
    Consequently,
    \begin{equation}
        \sum_u\langle\mathcal N_R(u)\rangle\le\poly(\beta)(1+R)r^{-1}\sum_{n'\ \mathrm{assigned}}\langle H_{\mathrm{exc},n'}\rangle,
    \end{equation}
    where $H_{\mathrm{exc},n'}$ is the part of $H_{\mathrm{exc}}$ on the ring $n'$.
    Using the triangle inequality in the direct sum over $u$ and the summable tails obtained above, we get
    \begin{equation}
        \parentheses[\Big]{\sum_u\norm{\tilde W'\Psi}^2}^{1/2}\le\poly_{k'}(\beta)A_i'r^{-1}\prod_{l=1}^kA_l\,\parentheses[\Big]{1+\max_lr_l\abs{u_l-u}}^{-k'}\parentheses[\Big]{\sum_{n'\ \mathrm{assigned}}\langle H_{\mathrm{exc},n'}\rangle}^{1/2}
    \end{equation}
    for fixed offsets $u_l-u$, where the product equals one if $k=0$.
    On the first factor in~\eqref{IV-high:eq:sw-one}, the translations and the bounded Fourier multiplier of the packet give $\sum_u\norm{b(f_{u,i})\Psi}^2\le Cr^{-1}\langle H_{\mathrm{exc},n(i)}\rangle$, by Fourier orthogonality, since this packet is entirely high.
    Applying the Cauchy--Schwarz inequality in $u$ to the expectation of~\eqref{IV-high:eq:sw-one}, then~\eqref{IV-high:eq:sw-Q}, and summing over the subsequent offsets as in Lemma~\ref{IV-high:lem:sw-sep}, where each strip belongs to polynomially many assigned neighborhoods, we obtain the bound $\poly(\beta)Ar^{-2}\prod_l(A_l/r_l)\langle H_{\mathrm{exc}}\rangle$.
\end{proof}

\subsection{Construction of the conjugation}
\label{IV-high:ssec:sw-algorithm}

We now construct the unitary $U$, as a product of exponentials of generators at the successive scales and orders, and prove the first part of Proposition~\ref{IV-high:prop:neutral}.
We keep track of the retained terms throughout, instead of bounding them by quadratic forms as soon as they appear, because discarding a form bound before the conjugations at lower scales could introduce an error proportional to the volume in the vacuum.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.9]
        \fill[green!12] (0,-2.6) rectangle (2.0,2.6);
        \fill[blue!10] (2.6,0.9) rectangle (8.0,2.6);
        \fill[blue!10] (2.6,-2.6) rectangle (8.0,-0.9);
        \fill[gray!22] (2.6,-0.45) rectangle (8.0,0.45);
        \fill[pattern=north east lines,pattern color=gray!60] (2.0,-2.6) rectangle (2.6,2.6);
        \fill[pattern=north east lines,pattern color=gray!60] (2.6,0.45) rectangle (8.0,0.9);
        \fill[pattern=north east lines,pattern color=gray!60] (2.6,-0.9) rectangle (8.0,-0.45);
        \draw[->] (0,0) -- (8.4,0) node[right] {\small largest energy of a leg};
        \draw[->] (0,-2.8) -- (0,2.9) node[above] {\small total frequency};
        \draw (2.0,0.08) -- (2.0,-0.08) node[below left] {\small$r/2$};
        \draw (2.6,0.08) -- (2.6,-0.08) node[below right] {\small$r$};
        \draw (0.08,0.45) -- (-0.08,0.45) node[left] {\small$r/16$};
        \draw (0.08,0.9) -- (-0.08,0.9) node[left] {\small$r/8$};
        \node[align=center] at (1.0,1.6) {\small passed\\\small on};
        \node at (5.3,1.75) {\small removed by the conjugation};
        \node at (5.3,-1.75) {\small removed by the conjugation};
        \node at (5.3,0.22) {\small retained};
    \end{tikzpicture}
    \caption{The splitting of a density at scale $r$ in the construction of Section~\ref{IV-high:ssec:sw-algorithm}, according to the largest energy of its legs and its total frequency.
    The part whose legs all have energies at most of order $r$ is passed on to the next scale; of the remaining part, the components with total frequency of order $r$ are removed by the conjugation with $S_{r,d}$, and those with small total frequency are retained and bounded by Lemma~\ref{IV-high:lem:sw-ret}.
    The cutoffs are smooth, and the hatched zones are shared by two neighboring parts.}
    \label{IV-high:fig:splitting}
\end{figure}

\begin{proof}[Proof of~\eqref{IV-high:eq:sw-main}]
    We treat $V_A$ as a perturbation of order one, keeping the actual factors $g$, and we say that a density formed at scale $r$ has order $d$ if its size is $g^dr^2$.
    Starting at $r=1$, we halve the scale down to the last dyadic value $r_*\in[m,2m)$, and, at each scale, we run through the orders $1,\ldots,J$ in increasing order; the step of order $d$ at scale $r$ receives the new densities of that order, together with the pieces passed on from higher scales.
    When a density is formed, we separate its scalar part.
    The scalar per site on the line is recorded in $\psi_*$, and the difference between the scalars on the ring and on the line is at most $\poly(\beta)g^d/L^2$ per site, by Lemma~\ref{IV-high:lem:sw-flow}; since it is central in each sector with fixed parities, it can be put directly into the error.
    The remaining density is averaged over the translation $\eta$, as in Lemma~\ref{IV-high:lem:sw-flow}, when it is formed.
    All new real Hermitian terms may be symmetrized as the initial ones, and all maps below commute with the particle-hole transformation, since the free generator $[-H_0,\cdot\,]$ commutes with it and the band multipliers are even in $e$; the Hermiticity and reality of the transformed coefficients also follow from the fact that the generators below are real and skew-adjoint.

    Let $W$ be the resulting sum of order $d$ at scale $r$, in the notation of densities, and let
    \begin{equation}
        Y\coloneqq(1-\Phi_r)W,\qquad
        f(\xi)\coloneqq\frac{1-\chi_{\mathrm{ret}}(\xi)}{\xi},\qquad
        S_{r,d}\coloneqq-r^{-1}f(\mathfrak d/r)Y,
    \end{equation}
    with $f(0)\coloneqq0$.
    The function $f$ is real and odd, and its inverse Fourier transform has all absolute moments bounded; for instance, subtracting $\xi/(1+\xi^2)$ from $f$ leaves a smooth integrable function with integrable derivatives of all positive orders, and the subtracted term has a bounded, exponentially decaying inverse transform.
    We conjugate by $\exp S_{r,d}$, where the generator contains the sum over all centers.
    It is skew-adjoint, since $\mathfrak d$ changes its sign under the adjoint, and real in the occupation basis, and, by Lemma~\ref{IV-high:lem:sw-flow}\ref{IV-high:itm:flow-evolution}, each of its densities has size $g^dr$ at scale $r$.
    At order $d$, the conjugation changes the Hamiltonian by
    \begin{equation}
        [S_{r,d},H_0]=\mathfrak dS_{r,d}=-\parentheses[\big]{1-\chi_{\mathrm{ret}}(\mathfrak d/r)}Y,
    \end{equation}
    so that $W$ is replaced by $\Phi_rW+\chi_{\mathrm{ret}}(\mathfrak d/r)Y$, as shown in Figure~\ref{IV-high:fig:splitting}.
    The first term is passed on to the next scale at order $d$, and the second one is retained at the current scale; it has exactly the form of $W_{\mathrm{ret}}$ in Lemma~\ref{IV-high:lem:sw-ret}.
    At the last scale, the pieces passed on are put into the error in norm.
    Passing terms on does not accumulate constants: the composition of the projections from one scale down to $s$ is exactly $\Phi_s$, because of the plateaus of the preceding filters.
    We therefore apply Lemma~\ref{IV-high:lem:sw-flow}\ref{IV-high:itm:flow-gain} directly from the formation of each piece; in particular, a term of order $d$ passed down to the scale $s$ has size $g^ds^2$, up to polynomial factors, and satisfies the comparison estimate at scale $s$.

    The other terms of the conjugations arise from the Taylor expansion of $\exp(\operatorname{ad}S_{r,d})$, collected in orders at most $J$, where a new commutator has as its order the sum of the positive orders of its inputs, and $H_0$ has order zero.
    For nested commutators starting with $H_0$, the innermost bracket is given by the last display and has size $g^dr^2$.
    For brackets of generators with active pieces or other densities at comparable scales, we use Lemma~\ref{IV-high:lem:sw-commute}; for instance, a generator of size $g^ir$ and a density of size $g^jr^2$, together with the cost $1/r$ of the sum over the relative center, give a density of size $g^{i+j}r^2$, and comparability up to a polynomial ratio only changes polynomial factors.
    The resulting term, with its comparison estimate, is processed at the same scale at its new, strictly higher, order; the part of a lower order at the same scale that has already been passed on is among these active pieces.

    The retained terms are treated as follows.
    We keep the original scale $s$ of a retained density as its tag, together with all subsequent nested brackets that satisfy~\eqref{IV-high:eq:sw-safe} at $s$.
    When a new generator is commuted into such a term, we use a uniform upper bound on its band, valid also on the line.
    If~\eqref{IV-high:eq:sw-safe} holds, we append the bracket with the same tag.
    If it fails, then $s/r$ is bounded by a polynomial, where $r$ is the scale of the new generator, and every intervening scale in the bracket lies between $s$ and $r$; we then recompute the whole nested term with Lemma~\ref{IV-high:lem:sw-commute} and treat it as a new active density at scale $r$.
    There is thus no need to apply a frequency cutoff to a mixed list of individual matrix elements, and the decision to append or to reactivate uses the same scales and band bounds in all volumes.

    It remains to check that the bands stay under control.
    At order one, the initial band is unrestricted at scale one, and every piece passed on has band at most $2r$ when it arrives at scale $r$.
    At any higher order, a newly processed term is a commutator of terms of lower positive orders, after the first bracket with $H_0$ has been evaluated, so their band bounds are known polynomials; for a reactivation, the comparability factor depends only on the band of the generator of lower order that causes it and on $64N_{\deg}$, and the unions of the bands at the comparable scales give a new polynomial.
    Explicitly, writing the band bounds as $\omega_dr$, we may take $\omega_1=2$ and $\omega_d=2+64N_{\deg}\max_{i<d}\omega_i^2$: upon a reactivation, the old tagged scale is at most $64N_{\deg}\max_{i<d}\omega_i$ times the new one, and the operations on bands do not enlarge the original support of a leg.
    Hence, the choice of the band constants is not circular.
    Moreover, a term of order $d$ contains at most $d$ words of positive order, the degrees on each strip add up in brackets, and the operations $\Phi_s$, $\alpha_t$ and the spectral multipliers never increase these degrees; the assigned strips remain in connected unions of assigned intervals, since disjoint neutral even words commute; and the number of nested operations along any branch, apart from the collapsed projections, is bounded in terms of $J$.
    Summing over the choices of scales costs a fixed power of $1+\abs{\log m}\le C(1+\beta)$.
    Therefore, all bounds that use larger fixed seminorms of the inputs, and all the polynomial constants, are legitimate uniformly throughout the construction; equivalently, one can list the finitely many bracketing trees together with their scales of formation and processing, using the convergent sums over the relative centers at each internal vertex.

    At the end, Lemma~\ref{IV-high:lem:sw-ret} bounds the retained terms and all their descendants that still carry tags by $\poly(\beta)gH_{\mathrm{exc}}$ in both signs, summed over the scales; the final terms passed on have norm at most $\poly(\beta)gN_{\mathrm s}Lm^2$; and so do the scalar errors, since $L^{-1}\le m$.
    The common parts on the line of the scalars add up to $\psi_*N_{\mathrm s}L$, with $\abs{\psi_*}\le\poly(\beta)g$.

    Finally, these finite polynomials describe exact unitary conjugations up to a controlled remainder.
    At a generator of order $d$ acting on a coefficient of order $i$, we use the integral form of the Taylor remainder with $\floor{(J-i)/d}+1$ brackets, whose norm is bounded, by unitarity, by the norm of the corresponding nested commutator divided by the factorial; earlier remainders are transported unitarily, without further expansion.
    For a new remainder, starting either with a density at its last processing scale or with a tagged term and its subsequent brackets, all later scales of generators are nonincreasing, so Lemma~\ref{IV-high:lem:sw-sep} applies, and a generator of size $g^dr$ costs $\poly(\beta)g^d$ after the sum over its center.
    Since the initial densities have bounded size per site and $H_0$ may be regarded as a nearest-neighbor density of size one, the total norm of the remainders is at most $\poly(\beta)N_{\mathrm s}Lg^{J+1}$; the same argument covers all discarded terms of higher orders, if the list is collected before the truncation.
    This proves~\eqref{IV-high:eq:sw-main}.
\end{proof}

\subsection{Conjugation of a single spin}
\label{IV-high:ssec:sw-cut}

It remains to conjugate the words of the other classes and the field by the unitary $U$ just constructed; the point is to keep track of the Jordan--Wigner ordering on the rings where these operators change the parity, which is needed for Proposition~\ref{IV-high:prop:charged}.

\begin{proof}[Proof of~\eqref{IV-high:eq:sw-spin}]
    We first check that the starting points of the orderings can be moved for this calculation without changing the unitary.
    In a fixed parity sector, changing the starting point of the ordering of a ring is implemented on the Fock space in position coordinates by the second quantization of the signed change of the representatives of the sites, as at the beginning of Section~\ref{IV-high:ssec:sw-norms}; this identification intertwines the local lifts and the one-body operators defining $e$ and $f_0$, and all operations of the construction, including the Gaussian contractions, translations and commutators, are covariant under it.
    Thus, a single unitary $U$ serves for all the words $O$.

    We choose the starting points on all strips at the same ring coordinate $j$, immediately before the bounded interval where $O$ acts, using a common assigned interval for the projections on the strips; a bounded shift of any starting point to the corresponding end of the interval only changes the constants in the estimate~\eqref{IV-high:eq:sw-seam} below.
    In these orderings, $O$ is a polynomial in the fields of this interval, with bounded degree on each strip.
    We use the independent tensor ordering of the strips, or we move the Klein factors to the outside, where they are fixed on the input parity vector; all generators commuted with $O$ are neutral.

    Consider a matrix block $X$ of the word from the parities $\boldsymbol\epsilon$ to the parities $\boldsymbol\epsilon'$ of the rings.
    Its successive commutators with a generator $S$ follow the rule
    \begin{equation}
        \label{IV-high:eq:sw-block}
        X\longmapsto S_{\boldsymbol\epsilon'}X-XS_{\boldsymbol\epsilon}=[S_{\boldsymbol\epsilon'},X]+X(S_{\boldsymbol\epsilon'}-S_{\boldsymbol\epsilon}),
    \end{equation}
    where $S_{\boldsymbol\epsilon}$ and $S_{\boldsymbol\epsilon'}$ are the polynomials representing $S$ in the two sectors, on the same position coordinates and with their respective twists; we use these polynomials on the whole Fock space and restrict to the matrix block only after taking the products.
    If a density of $S$ centered at $u$ has size $A$ at scale $r$, then its difference $\Delta S_u$ between the two sectors satisfies
    \begin{equation}
        \label{IV-high:eq:sw-seam}
        \norm{\Delta S_u}\le\poly_k(\beta)A\set[\big]{(1+r\abs{u-j})^{-k}+(Lr)^{-2}}
    \end{equation}
    for every fixed $k$.
    Indeed, in the ordering centered at $u$, we apply~\eqref{IV-high:eq:sw-comp} in each sector and compare with the same polynomial on the line; changing to the actual starting point $j$ changes signs only beyond the distance to $j$, which gives the first term by Lemma~\ref{IV-high:lem:sw-localize}, and a possible constant sign on a whole strip cancels, by evenness.
    The difference vanishes unless the assigned strips contain a ring whose parity changes, so its sum over the centers is $O(\poly(\beta)A/r)$.

    For nested brackets, this gain is retained as follows.
    Interpolating the localization bounds with~\eqref{IV-high:eq:sw-seam}, with twice the decay exponents, shows that the localization error of $\Delta S_u$ at the radius $R$ is at most $\poly_k(\beta)A(1+rR)^{-k}\set{(1+r\abs{u-j})^{-k}+(Lr)^{-1}}$, and the global factor $(Lr)^{-1}$ still costs only $1/r$ when summed over $u$.
    When~\eqref{IV-high:eq:sw-block} is iterated, the ordinary commutators are expanded by the Leibniz rule, while each multiplication by a new difference $\Delta S_u$ starts a new factor, so each resulting product consists of nested commutators on $O$ and on these new factors.
    To each of these families we apply Lemma~\ref{IV-high:lem:sw-sep}, using the bound just obtained for a root $\Delta S_u$; since Lemma~\ref{IV-high:lem:sw-sep} only requires localization in norm, it holds in the fixed ordering across either seam.
    Thus, every occurrence of a generator of order $d$ and scale $r$ costs $\poly(\beta)g^dr/r=\poly(\beta)g^d$ after the sum over its center, and it can meet only polynomially many strips through earlier supports or through the rings whose parity changes.
    In particular, a single commutator with a generator, across the starting point of an ordering, is bounded uniformly, without any factor of the length of the ring.

    We now use the same finite Taylor expansion and unitary remainder as in the proof of~\eqref{IV-high:eq:sw-main}, starting at order zero with $O$.
    The terms of orders one through $J$ have total norm at most $\poly(\beta)g$, and the remainder has norm at most $\poly(\beta)g^{J+1}$.
    In each retained block, the degree on a chosen strip is bounded by the original degree plus the sum of the degrees of at most $J$ words of positive order; the parity projections on this strip specify the input and output domains and are not counted as insertions of polynomials, and the parity data on the other strips are coefficients on the spectators.
    Different input parity vectors give orthogonal output blocks for a word with fixed changes of parity, so no factor counting the sectors arises.
    This proves~\eqref{IV-high:eq:sw-spin} and completes the proof of Proposition~\ref{IV-high:prop:neutral}.
\end{proof}

\section{The spectral gap of a ring}
\label{IV-high:sec:qgap}

The trace bound~\eqref{IV-high:eq:trace} of Lemma~\ref{IV-high:lem:spin-energy} requires the largest eigenvalue of $H_\lambda$ on a single ring to be simple and separated from the rest of the spectrum by a gap, and the size of this gap sets the lengths of the tori in Section~\ref{IV-high:sec:first}.
In this section, we show that the gap is at least of order $\lambda^{4/7}$ (Theorem~\ref{IV-high:th:qgap}).
We consider a single ring of even length $L$, with the Pauli matrices $\sigma^x_j$, $\sigma^y_j$ and $\sigma^z_j$ at its sites, and
\begin{equation}
    H_{\lambda,L}\coloneqq\frac12\sum_j\parentheses[\big]{\sigma^x_j\sigma^x_{j+1}+\sigma^y_j\sigma^y_{j+1}}+\lambda\sum_j\sigma^x_j,\qquad
    \mathcal P_x\coloneqq\prod_j\sigma^x_j,
\end{equation}
so that $H_{\lambda,L}$ is the Hamiltonian $H_\lambda$ of Section~\ref{IV-high:sec:spin} on one ring, and $\mathcal P_x$ commutes with it.
As before, the largest eigenvalue is the relevant one, and we write $E_+$ and $E_-$ for the largest eigenvalues of $H_{\lambda,L}$ in the sectors where $\mathcal P_x=+1$ and $\mathcal P_x=-1$, respectively.

\begin{theorem}
    \label{IV-high:th:qgap}
    There exist absolute constants $c,C>0$ such that, for $0<\lambda\le1$ and even $L\ge C\lambda^{-4/7}$, the largest eigenvalue of $H_{\lambda,L}$ is simple, and it exceeds the second largest eigenvalue by at least $c\lambda^{4/7}$.
\end{theorem}

The proof has three steps.
First, the two largest eigenvalues are $E_+$ and $E_-$, so the gap is $E_+-E_-$ (Lemma~\ref{IV-high:lem:q-odd}).
Second, a duality transformation expresses $E_+-E_-$ through the probability that two coupled critical planar FK--Ising models, one for each sublattice of the ring, have no cluster winding an odd number of times around the spatial direction (Section~\ref{IV-high:sec:q-dual}).
Third, we bound this probability with the critical exponents of the planar FK--Ising model.
Heuristically, the two models, which we call sheets, interact only through independent links of intensity $\lambda$ between corresponding points.
In a critical sheet, a cluster of diameter $r$ has a volume of order $r^{15/8}$, and each of its points is connected to the distance $r$ in the other sheet with probability of order $r^{-1/8}$, so the two sheets share a volume of order $r^{7/4}$ near such a cluster, and the links join them as soon as $\lambda r^{7/4}\gtrsim1$, that is, on the scale $r\asymp\lambda^{-4/7}$ (Lemma~\ref{IV-high:lem:q-bridge}).
Coarse-graining on this scale shows that the probability of no odd winding decays exponentially in the ratio of the length in time to $\lambda^{-4/7}$, which gives the gap.

\subsection{The sector of the second eigenvalue}

\begin{lemma}
    \label{IV-high:lem:q-odd}
    For every $\lambda>0$, the two largest eigenvalues of $H_{\lambda,L}$, counted with multiplicity, are $E_+$ and $E_-$.
\end{lemma}

\begin{proof}
    The largest eigenvalue is simple and its eigenvector is even under $\mathcal P_x$, by positivity in the basis of $\sigma^z$; it remains to show that the second largest eigenvalue belongs to the odd sector.
    We use an auxiliary matching model on the product of the ring with a periodic interval of time of even length, in which dimers along the ring have weight $\epsilon_0>0$, dimers along the time direction have weight one, and monomers have weight $x\coloneqq\lambda\epsilon_0$.
    In the basis of the incoming and outgoing dimers along the time direction, its transfer matrix for one row is
    \begin{equation}
        T\coloneqq\exp\parentheses[\Big]{x\sum_j\ell_j+\epsilon_0\sum_j\ell_j\ell_{j+1}}\mathcal P_x,\qquad\ell_j\coloneqq\ket{0}\bra{1}_j,
    \end{equation}
    since, when the exponential is expanded, any repeated use of a site gives zero, which is the matching rule.
    This matrix is real, symmetric and invertible, and $T^2$ has strictly positive entries, as one sees by using the empty intermediate row.
    Let $\norm{T}$ be its largest eigenvalue, $\Psi_0$ a normalized positive eigenvector, and $\upsilon\norm{T}$, with $0<\upsilon<1$, the second largest absolute value of an eigenvalue.

    We claim that $-\upsilon\norm{T}$ is an eigenvalue.
    The argument uses the path identity for matchings of Heilmann and Lieb~\cite{heilmann1972theory}.
    For a bipartite graph $\Gamma$ with weights on its edges and vertices, let $I_p$ be the indicator of a monomer at the vertex $p$ and $Z(\Gamma)$ the partition function of matchings.
    For distinct vertices $p$ and $p'$,
    \begin{equation}
        \abs{\operatorname{Cov}(I_p,I_{p'})}=x^2\sum_{\varpi:p\to p'}w(\varpi)\frac{Z(\Gamma-V(\varpi))^2}{Z(\Gamma)^2},
    \end{equation}
    and, when the covariance is nonzero, its sign is $(-1)^{\abs{\varpi}+1}$, where the sum runs over the simple paths $\varpi$ from $p$ to $p'$, $\abs{\varpi}$ is the number of edges of $\varpi$, and $w(\varpi)$ is the product of their weights.
    The identity follows by superposing the two matchings in the difference of the two products of partition functions with deleted vertices: switching on the component of $p$ cancels all terms unless this component is a path ending at $p'$, and all remaining signs agree, since the graph is bipartite.

    Next, let $F$ be a function of the mask at a seam between two rows, with $\abs{F}\le1$, and consider two seams at distance $k>2$ on a sufficiently long torus.
    We claim that
    \begin{equation}
        \label{IV-high:eq:q-dom}
        \abs{\operatorname{Cov}(F_0,F_k)}\le C_{\epsilon_0,x}\sum_{p,p'}\abs{\operatorname{Cov}(I_p,I_{p'})},
    \end{equation}
    where $p$ and $p'$ run over the vertices of the two rows adjacent to the corresponding seams.
    Indeed, we write the covariance with the differences of $F$ in two independent copies.
    Exchanging the alternating components that meet the first seam cancels all contributions unless some component meets both seams, in which case a simple segment of such a component joins two of the indicated vertices.
    For a given segment, its edges alternate between the copies in one of two ways, and, once they are fixed, all its interior vertices are used in both copies, and only its two endpoints can have additional incident edges.
    Deleting these additional edges and putting monomers at their outer endpoints leaves two matchings on $\Gamma-V(\varpi)$, at the cost of a factor bounded in terms of $\epsilon_0$ and $x$ only, which includes the bounded number of choices of the additional edges and of the monomers at the endpoints.
    Thus, a given segment occurs with probability at most $C_{\epsilon_0,x}w(\varpi)Z(\Gamma-V(\varpi))^2/Z(\Gamma)^2$, and summing over the segments proves~\eqref{IV-high:eq:q-dom}, including the case of a closed alternating component.

    Now, we take the limit of infinite time with $L$ fixed.
    A monomer inserted at the site $j$ replaces $T$ by $x\ell_jT$, so, at a positive separation $k$ in time, its covariance with a monomer at the site $i$ equals
    \begin{equation}
        x^2\big\langle\Psi_0,\ell_i\brackets[\big]{(T/\norm{T})^k-\ket{\Psi_0}\bra{\Psi_0}}\ell_j\Psi_0\big\rangle.
    \end{equation}
    Suppose that $-\upsilon\norm{T}$ is not an eigenvalue.
    Then, after division by $\upsilon^k$, this expression has the same limit along both parities of $k$, for all $i$ and $j$, and the constant sign of the covariance, given by the path identity, forces each limit to vanish.
    By~\eqref{IV-high:eq:q-dom}, the covariance between seams is then $o(\upsilon^k)$.
    However, every eigenvector for an eigenvalue of modulus $\upsilon\norm{T}$ has a nonzero overlap with $F\Psi_0$ for some diagonal $F$, since all coordinates of $\Psi_0$ are positive, and the spectral expansion of the covariance between seams at even $k$ contradicts the bound $o(\upsilon^k)$.

    Finally, $T\to\mathcal P_x$ and $T^2=1+\epsilon_0H^{\mathrm{rot}}_{\lambda,L}+O_L(\epsilon_0^2)$ as $\epsilon_0\downarrow0$, where $H^{\mathrm{rot}}_{\lambda,L}$ is obtained from $H_{\lambda,L}$ by complementing every second bit, a conjugation that commutes with $\mathcal P_x$: indeed, the first derivative of $T^2$ consists of the terms $\lambda\sigma^x_j$ and $\ell_j\ell_{j+1}+\ell_j^*\ell_{j+1}^*$.
    Therefore, along a subsequence, the eigenvectors for $-\upsilon\norm{T}$ just constructed, which are odd under $\mathcal P_x$ in the limit, converge to an eigenvector of $H^{\mathrm{rot}}_{\lambda,L}$ for its second largest eigenvalue.
    This proves the claim; note that neither the error in $\epsilon_0$ nor~\eqref{IV-high:eq:q-dom} needs to be uniform in $L$.
\end{proof}

\subsection{A dual Ising model}
\label{IV-high:sec:q-dual}

Next, we express $E_+-E_-$ through a dual model.
In the sector where $\mathcal P_x=\pm1$, we represent a vector of the basis of $\sigma^x$ by spins $\varsigma_j\in\set{\pm1}$ with $\varsigma_{j+L}=\pm\varsigma_j$ and $\sigma^x_j=\varsigma_{j-1}\varsigma_j$; each such vector represents the normalized symmetric combination of the configurations $\varsigma$ and $-\varsigma$.
In these variables, $\sigma^z_j\sigma^z_{j+1}$ flips $\varsigma_j$, so $\sigma^y_j\sigma^y_{j+1}=-\varsigma_{j-1}\varsigma_{j+1}\tilde\sigma^x_j$, where $\tilde\sigma^x_j$ flips $\varsigma_j$.
With $d_j\coloneqq(1-\varsigma_j)/2$, we conjugate by the diagonal sign
\begin{equation}
    (-1)^{\sum_{j=1}^L(d_jd_{j+1}+d_j)+\mathbf 1_-(d_1+d_L)},
\end{equation}
where $\mathbf 1_-$ indicates the sector $\mathcal P_x=-1$ and $d_{L+1}=d_1$ in this sign only.
This sign is unchanged by the simultaneous reversal $\varsigma\mapsto-\varsigma$, and its ratio under a single flip is $-\varsigma_{j-1}\varsigma_{j+1}$, with the twist of the sector.
Thus, on the subspace that is even under reversal, the dual generator is
\begin{equation}
    H^{\mathrm{dual}}_\pm\coloneqq\frac12\sum_{j=1}^L\parentheses[\big]{\varsigma_{j-1}\varsigma_{j+1}+\tilde\sigma^x_j}+\lambda\sum_{j=1}^L\varsigma_{j-1}\varsigma_j.
\end{equation}
On the whole dual space, the largest eigenvalue of $H^{\mathrm{dual}}_\pm$ has a strictly positive eigenvector and is simple, because of the single flips, so this eigenvector is even under reversal.
Consequently,
\begin{equation}
    \label{IV-high:eq:q-twist}
    E_+-E_-=-\lim_{T\to\infty}\frac1T\log\frac{\operatorname{Tr}e^{TH^{\mathrm{dual}}_-}}{\operatorname{Tr}e^{TH^{\mathrm{dual}}_+}},
\end{equation}
with ordinary, unrestricted traces.

To write the ratio of traces in~\eqref{IV-high:eq:q-twist} as a probability, we discretize time with a step $\Delta t\coloneqq T/N_t$ and separate the sites of the two parities into sublattices $\mathsf A$ and $\mathsf B$, each of which is a ring of circumference $L/2$ in units of its own spacing.
For the positive twist, each sublattice carries a planar Ising model with horizontal coupling $\Delta t/2$ and vertical coupling $\frac12\log\coth(\Delta t/2)$, as one sees from the entries of $e^{\Delta t\,\tilde\sigma^x/2}$, and the bonds between the sublattices have coupling $\lambda\Delta t$ and join each site to the two nearest sites of the other parity at the same time, one at the corresponding position and one displaced by one unit.
This is the usual representation of a quantum Ising model as a classical Ising model in one more dimension; see~\cite{ioffe2009stochastic,bjornberg2009phase}.
A negative twist reverses precisely the couplings of the bonds crossing a fixed spatial cut.
For a bond with coupling $K_b$ and sign $\zeta$, we write
\begin{equation}
    e^{K_b\zeta\varsigma_i\varsigma_j}=e^{K_b}\brackets[\big]{e^{-2K_b}+(1-e^{-2K_b})\mathbf 1_{\set{\varsigma_i=\zeta\varsigma_j}}}.
\end{equation}
In the expansion of the product of these factors, a cluster admits two colorings precisely when the prescribed signs are consistent around each of its cycles, and all prefactors cancel between the two twists.
Therefore, the ratio of traces in~\eqref{IV-high:eq:q-twist} is the limit, as $\Delta t\downarrow0$, of the probability that the FK model with positive couplings and cluster weight two has no cycle of odd spatial winding, where windings are counted by the crossings of the cut modulo two.

For this decreasing event, we obtain an upper bound by keeping only two independent critical sheets, one for each sublattice, together with independent links of probability $\tanh(\lambda\Delta t)$ between the corresponding sites of the two sheets.
Indeed, comparison with zero coupling between the sublattices shows that the law of the bonds within the sublattices dominates the product law, and, given all bonds within the sublattices, each remaining bond between them is open with probability at least $\tanh(\lambda\Delta t)$, even conditionally on all other such bonds; this gives the domination, in this order.
In the limit of continuous time, the retained links form a Poisson process of intensity $\lambda$.
We work at a fixed small $\Delta t$, for fixed $L$, $T$ and $\lambda$, and use only bounds that are uniform as $\Delta t\downarrow0$.

\subsection{Critical estimates in one sheet}

We now collect the properties of a single critical sheet that we use, and derive from them that clusters can be followed with a bounded number of short jumps (Lemma~\ref{IV-high:lem:q-jumps}).
In each sheet, we use the Euclidean norm of spacetime, with the spatial grid spacing one.
The FK probabilities are $1-e^{-\Delta t}$ for the spatial bonds and $1-\tanh(\Delta t/2)$ for the temporal ones, so that, in the limit, bridges appear at rate one and cuts at rate $1/2$, before the cluster weighting.
We write $\varsigma_u$ for the Ising spins of a sheet and $S_B\coloneqq\sum_{u\in B}\Delta t\,\varsigma_u$ for the integrated spin of a set $B$.

\begin{lemma}
    \label{IV-high:lem:q-inputs}
    For each of the following estimates, with fixed shapes and sufficiently large sizes, there is a threshold on $\Delta t$, depending on the size, below which the estimate holds uniformly.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:q-free} For free boundary conditions in a fixed simply connected polygon, rescaled by a factor $l\to\infty$, the two-spin function times $l^{1/4}$ converges, uniformly on separated compact subsets of the interior, to a universal positive constant times the continuum free two-spin function, which, for a conformal map $f$ of the polygon onto the unit disk, is proportional to
        \begin{equation}
            \label{IV-high:eq:q-free}
            \parentheses[\bigg]{\frac{\abs{f'(z)f'(w)}}{(1-\abs{f(z)}^2)(1-\abs{f(w)}^2)}}^{1/8}\parentheses[\big]{\xi^{-1/2}-\xi^{1/2}}^{1/2},\qquad
            \xi\coloneqq\bars[\bigg]{\frac{f(z)-f(w)}{1-\overline{f(z)}f(w)}}.
        \end{equation}
        \item \label{IV-high:itm:q-twopoint} Under free boundary conditions in every domain, and in the full plane, $\langle\varsigma_z\varsigma_w\rangle\le C(1+\abs{z-w})^{-1/4}$.
        \item \label{IV-high:itm:q-moment} For a disk $B$ of radius $l\ge1$, $\E[S_B^8]\le Cl^{15}$ under free boundary conditions.
        \item \label{IV-high:itm:q-rsw} For every fixed aspect ratio, in either direction, a rectangle has an open crossing, and a dual crossing, with probability bounded below by a positive constant, uniformly in the boundary conditions outside a fixed relative enlargement of it, which may be any fixed small positive fraction; consequently, annuli of fixed shape contain open circuits with probability bounded below.
        \item \label{IV-high:itm:q-arm} For every vertex $x$ and every $r\ge1$,
        \begin{equation}
            \label{IV-high:eq:q-arm}
            cr^{-1/8}\le\P\parentheses[\big]{x\longleftrightarrow\partial B(x,r)}\le Cr^{-1/8},
        \end{equation}
        uniformly in the boundary conditions outside $B(x,2r)$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    For~\ref{IV-high:itm:q-free}, we use the ratio of the free and plus two-spin functions and the normalization of the plus one-point function in~\cite[Theorems~3.6--3.7 and Eqs.~(5.20)--(5.21)]{li2021conformal}, applied to the rescaled spatial grid: shrinking space and time by the factor $l$ changes the rates of bridges and cuts to $l$ and $l/2$, which matches their normalization~\cite[Eq.~(2.6) and the normalization before Eq.~(4.28)]{li2021conformal}.
    The dual grid that carries the free spins can be translated by half a step, and the uniformity on compact sets also follows by taking convergent subsequences of the test points in the two convergence theorems.
    The continuum formula~\eqref{IV-high:eq:q-free} is~\cite[Eq.~(1.2)]{chelkak2015conformal}.

    For~\ref{IV-high:itm:q-twopoint}, we enclose both points in a square of side ten times their distance, with plus boundary conditions; by ferromagnetic monotonicity, this bounds the free correlations in finite domains and in the full plane, and the theorem for plus boundary conditions on compact sets gives the uniformity in the direction.
    For~\ref{IV-high:itm:q-moment}, the bound~\ref{IV-high:itm:q-twopoint} gives $\E[S_B^2]\le Cl^{15/4}$, and the Griffiths--Hurst--Sherman inequality~\cite{griffiths1970concavity} gives a subgaussian moment bound, by integrating the derivative with respect to a field.

    For~\ref{IV-high:itm:q-rsw}, we use~\ref{IV-high:itm:q-free} for two small disks $A$ and $A'$ in the interior, beyond the short sides of the rectangle, in a larger rectangle extended in the long direction only.
    The conditional expectation of $S_AS_{A'}$ given the edges is the sum, over the open clusters, of the products of the masses of the cluster in $A$ and in $A'$, so it vanishes unless $A$ and $A'$ are connected.
    The lower bound of order $l^{15/4}$ on its expectation and the moment bound~\ref{IV-high:itm:q-moment} give a probability of connection bounded below, and hence a crossing of the middle rectangle; this is the buffered Russo--Seymour--Welsh estimate, the analogue for the quantum model of the bounds of Duminil-Copin, Hongler and Nolin~\cite{duminil2011connection} for the classical FK--Ising model, and gluing finitely many crossings gives circuits and allows any smaller positive buffer.
    For dual crossings, we compare with the fully wired measure on the enlarged rectangle, whose dual has free conditions and the same anisotropic couplings, since $e^{-2K_{\mathrm{time}}}=\tanh K_{\mathrm{space}}$; these buffered crossing estimates are also those of Duminil-Copin, Li and Manolescu~\cite[Theorem~1.5 and Section~5.2]{duminil2018universality}.

    For the upper bound in~\ref{IV-high:itm:q-arm}, we compare with fully wired conditions at the radius $r$: the probability of the arm is then the one-point function with plus boundary conditions, by the coupling of the FK and spin models~\cite{edwards1988generalization}, hence at most $Cr^{-1/8}$ by~\cite[Theorem~3.7]{li2021conformal}.
    For the lower bound, we use free conditions on $B(x,2r)$ and a point $y$ at distance $3r/2$ from $x$, up to rounding.
    By~\ref{IV-high:itm:q-free}, $x$ and $y$ are connected with probability at least $cr^{-1/4}$, and, on this event, $x$ has the required arm and $y$ has an arm of radius $r/4$.
    Conditioning on the edges outside the latter box, which determine the tested arm at $x$, and applying the wired upper bound at $y$ gives the lower bound in~\eqref{IV-high:eq:q-arm}; for bounded radii, we use the elementary positive probability of an uncut vertical segment.

    Finally, all these estimates are used for finitely many shapes only, and they persist, with a fixed slack, for sufficiently small $\Delta t$.
    Indeed, all applications can first be made at $\Delta t=0$, with the sums of spins replaced by integrals over the lines, and then for small $\Delta t$.
    We center the test shapes at vertices and use integer sizes in a fixed finite range, which may be arbitrarily large, so that, up to translations, only finitely many disks and polygons occur, each with Riemann and Trotter convergence as $\Delta t\downarrow0$, also by the Poisson representation in finite domains and the exponential integrability of the total number of cuts.
    For lower bounds on a polygon, we may take the approximating free domain just inside it, that is, a slightly smaller Jordan polygon containing the test disks, followed by the semi-discrete approximation of~\cite{li2021conformal}; by the convergence of the conformal maps and of their derivatives on compact subsets of the interior, the lower bound from the continuum formula is preserved up to a fixed factor if the shrinkage is small enough.
    For the crossing estimates, we round the centers to vertices and the sizes to integers, with a fixed slight reduction of the buffers.
    Moreover, the point processes of bridges and cuts converge to Poisson processes of rates $1$ and $1/2$, the limiting events almost surely occur at distinct times, away from prescribed horizontal cuts, and the FK tilt $2^{\#\mathrm{clusters}}$ is uniformly integrable, since the number of clusters is bounded by the number of lines plus the number of cuts; this gives the free and wired comparisons in the limit, as in~\cite[Proposition~5.1]{duminil2018universality}.
    For arbitrary radii in a bounded interval, it suffices to compare with a fixed geometric sequence of radii, using monotonicity for arms and gluing for rectangles.
    Thus, no convergence in domains of arbitrarily fine geometry is assumed.
\end{proof}

Appendix~\ref{IV-high:sec:q-alternative} gives an alternative derivation of these critical estimates, which uses the convergence of interfaces and a determinant at equal times instead of the scaling limit of the spins.

Next, we show that an open cluster approaching a rough obstacle comes close to it with probability bounded below, uniformly over the geometry of the obstacle.
This is the input of the exploration in Lemma~\ref{IV-high:lem:q-jumps}, which adapts the renormalization near rough boundaries and the exploration of Duminil-Copin and Manolescu~\cite[Sections~3 and~7]{duminil2021planar}; we give the details, because their lattice has equal mesh sizes in the two directions, and because we derive its first-moment input from the correlations of the spins.

\begin{lemma}
    \label{IV-high:lem:q-obstacle}
    Fix $0<\epsilon_1,\epsilon_2<1/20$.
    There exist $\ell_*,p_0>0$ such that the following holds.
    Let $K$ be a compact connected subset of the plane and $x$ a vertex at distance $d\ge\ell_*$ from $K$, and suppose that $K$ contains a disk of radius $\epsilon_1d$.
    Consider the free FK measure $\P^0$ on the vertices outside $K$ within distance $10d$ of $x$, without the edges meeting $K$.
    Then,
    \begin{equation}
        \label{IV-high:eq:q-obstacle}
        \P^0\parentheses[\big]{B(x,\epsilon_2d)\longleftrightarrow\set{v:\operatorname{dist}(v,K)\le\ell_*}}\ge p_0,
    \end{equation}
    uniformly in the geometry of $K$, for $\Delta t$ sufficiently small depending only on an upper bound on $d$ and on $\epsilon_1$ and $\epsilon_2$.
    By monotonicity, the same holds with the edges meeting $K$ restored.
\end{lemma}

\begin{proof}
    We argue by induction over ranges of $d$.
    Let $N$ be a large integer and $r\coloneqq\floor{d/N}$.
    If $\ell_*\le d\le4N\ell_*$, a direct path of crossings along a tube around a segment to a closest point of $K$ proves~\eqref{IV-high:eq:q-obstacle}, with a bound depending on $N$ and $\epsilon_2$, provided that $\ell_*$ is large enough; the tube can be stopped at distance $\ell_*/2$ from $K$, with the width $c\min\set{\epsilon_2d,\ell_*}$.
    Suppose now that $d>4N\ell_*$.

    We first construct a polygon adapted to $K$ on the scale $r$.
    We add to $K$ the outward radial ray from a farthest point of $K$ from $x$ and the exterior of the disk of radius $7d$ around $x$; the resulting set $\tilde K$ is connected.
    We tile the plane by regular hexagons of side $r$, one of which is centered at $x$, delete the cells that meet the closed $40r$-neighborhood of $\tilde K$, and let $X$ be the interior of the union of the cells of the component of the remaining cells that contains $x$, where cells are joined through shared sides.
    The deleted cells form a connected set, since the neighborhood is connected and hexagons incident to a common vertex share a side; therefore, $X$ is a simply connected polygon without pinches.
    Its boundary lies at distance between $40r$ and $43r$ from $\tilde K$, and $X$ contains $B(x,d/2)$; after division by $r$ and translation, there is a finite catalogue of such polygons, depending only on $N$.

    Next, we estimate the harmonic measure of the boundary of $X$.
    Let $f:X\to\mathbb D$ be a conformal map with $f(x)=0$, and, for each boundary edge $e$ of $X$, let $b_e$ be the center of the incident retained hexagon and $\delta_e\coloneqq1-\abs{f(b_e)}$.
    We claim that
    \begin{equation}
        \label{IV-high:eq:q-koebe}
        \max_e\delta_e\le C\sqrt{r/d},\qquad\sum_{e:\,\operatorname{dist}(b_e,K)\le46r}\delta_e\ge c_{\epsilon_1}>0.
    \end{equation}
    For the inverse map, the Koebe distortion theorem gives $\abs{(f^{-1})'(w)}\ge\abs{(f^{-1})'(0)}(1-\abs{w})/(1+\abs{w})^3$, with $\abs{(f^{-1})'(0)}\asymp d$, and the Koebe quarter theorem at $w=f(b_e)$ gives the first inequality.
    For the second, note that the largest distance from $x$ to $K$ is at least $(1+2\epsilon_1)d$, because of the disk contained in $K$.
    A Brownian motion started at $x$ has probability $c_{\epsilon_1}>0$ of tracing a circuit around $x$ in the annulus of radii $(1+\epsilon_1/4)d$ and $(1+\epsilon_1/2)d$ before reaching the radius $(1+\epsilon_1)d$, since one can prescribe successive traversals of finitely many tubes, including two transverse crossings of one square; such a circuit meets $K$, since $K$ is connected.
    For $N$ large in terms of $\epsilon_1$, the first exit from $X$ must then occur through one of the listed edges, since the artificial parts of $\tilde K$ are farther away.
    Moreover, the harmonic measure of each edge $e$ seen from $x$ is at most $C\delta_e$.
    To see this, let $\Gamma_X\coloneqq-\log\abs{f}$ be the Green function of $X$ with pole at $x$.
    Away from the vertices of $e$, its normal derivative on the boundary is at most $C\Gamma_X(b_e)/r$, by the estimate for positive harmonic functions in a half disk and a Harnack chain of bounded length to $b_e$.
    Near a vertex, the domain is, up to the distance $cr$, a sector of angle $\Theta_0\in\set{2\pi/3,4\pi/3}$, which the power $\pi/\Theta_0$ maps to a half disk, and the same estimate there bounds the normal derivative on a side, at distance $l$ from the vertex, by $C\Gamma_X(b_e)r^{-1}(l/r)^{\pi/\Theta_0-1}$.
    In the half disk, the estimate follows by representing a positive harmonic function that vanishes on the diameter through Poisson kernels on the circular arc, and comparing its derivative on the middle half of the diameter with its value at an interior point.
    The bound in the sector is integrable, and integrating the normal derivative and using $\Gamma_X(b_e)\le C\delta_e$, which follows from the first inequality, proves the assertion on the harmonic measure and the second inequality in~\eqref{IV-high:eq:q-koebe}.

    We now obtain a first moment from the correlations of the spins.
    Let $A\coloneqq B(x,\epsilon_2Nr/2)$, $B_e\coloneqq B(b_e,r/10)$ and $E_e\coloneqq\set{A\longleftrightarrow B_e\text{ in }X}$.
    On these disks, $1-\abs{f}$ is of order one and of order $\delta_e$, respectively, by the distortion theorem.
    By the formula~\eqref{IV-high:eq:q-free} and the convergence in the interior,
    \begin{equation}
        \E^0_XS_AS_{B_e}\ge c_{\epsilon_2}(dr)^{15/8}\delta_e^{1/2}
    \end{equation}
    for $r$ sufficiently large in terms of $N$: indeed, the pointwise lower bound is $c(dr)^{-1/8}\delta_e^{1/2}$, the inner radii of the domain at the two points being comparable with $d$ and $r$, and the explicit formula makes the lower constant independent of $N$ once the threshold on $r$ is increased.
    Conditionally on the edges, the expectation vanishes outside $E_e$, so, by Hölder's inequality and Lemma~\ref{IV-high:lem:q-inputs}\ref{IV-high:itm:q-moment}, $\E^0_XS_AS_{B_e}\le C(dr)^{15/8}\P^0_X(E_e)^{3/4}$.
    Summing over the edges in~\eqref{IV-high:eq:q-koebe} therefore gives
    \begin{equation}
        \label{IV-high:eq:q-first}
        \sum_e\P^0_X(E_e)\ge c_{\epsilon_2}\sum_e\delta_e^{2/3}\ge c_{\epsilon_1,\epsilon_2}N^{1/6}.
    \end{equation}

    Finally, we use the induction hypothesis near the obstacle.
    For each edge $e$ in~\eqref{IV-high:eq:q-first}, choose a vertex $u_e$ nearest to the point at distance $2r$ from $K$ on a segment from $b_e$ to a closest point of $K$; then $d_e\coloneqq\operatorname{dist}(u_e,K)\in[1.9r,2.1r]$, and $B(u_e,10d_e)$ is disjoint from $X$.
    Let $U_e\coloneqq B(b_e,80r)\setminus K$ and $A_e\coloneqq B(u_e,\epsilon_2d_e)$.
    We color the candidate edges with a bounded number of colors, so that the sets $U_e$ of each color are separated by a buffer, and keep one color that retains a fixed fraction of~\eqref{IV-high:eq:q-first}.
    For the configuration $\omega_X$ of the edges in $X$, let $p_e(\omega_X)\coloneqq\P^0_{X\cup U_e}(A\leftrightarrow A_e\mid\omega_X)$.
    These functions are increasing, and, under the full free law on the domain of~\eqref{IV-high:eq:q-obstacle},
    \begin{equation}
        \E p_e(\omega_X)\ge\P^0_{X\cup U_e}(A\leftrightarrow A_e)\ge c_{\epsilon_2}\P^0_X(E_e),
    \end{equation}
    by the FKG inequality and Lemma~\ref{IV-high:lem:q-inputs}\ref{IV-high:itm:q-rsw}: a circuit around $B_e$ in the annulus of radii $r/5$ and $r/3$, joined to $A_e$ along a buffered tube around the segment, suffices together with $E_e$, and the tube need only approach $K$ to the distance $1.8r$.
    Assume now~\eqref{IV-high:eq:q-obstacle} for the smaller distances $d_e$, with the same $p_0$; the hypothesis on the disk of radius $\epsilon_1d_e$ still holds, and $d_e>4\ell_*$.
    Given $X$ and all edges outside the local patch, which consists of the edges of $X\cup U_e$ outside the edge set of $X$, the conditional probability that $A$ is connected to the target neighborhood through $X\cup U_e$ is at least $cp_e(\omega_X)p_0$.
    Indeed, we require the two path events and a circuit around $A_e$ between the radii $d_e/4$ and $d_e/3$: the larger path event has conditional probability at least $p_e(\omega_X)$, by comparison with free conditions outside; the smaller one at least $p_0$, by the induction hypothesis in $B(u_e,10d_e)\setminus K$; and the circuit at least $c$, by Lemma~\ref{IV-high:lem:q-inputs}\ref{IV-high:itm:q-rsw}.
    Both paths must cross the circuit, and the conditional FKG inequality joins these events.
    The patches are disjoint and admit successive conditional trials, so the probability in~\eqref{IV-high:eq:q-obstacle} is at least
    \begin{equation}
        \E\brackets[\Big]{1-\exp\parentheses[\Big]{-cp_0\sum_ep_e(\omega_X)}}\ge c'p_0\sum_e\E p_e(\omega_X)\ge c''_{\epsilon_1,\epsilon_2}p_0N^{1/6},
    \end{equation}
    where we take $p_0\le c_1N^{-2}$, since there are at most $CN^2$ cells.
    We first fix $N$ so that the last coefficient is at least one, then $\ell_*$ large enough to apply the tests of the finite catalogue, and finally $p_0$ below the thresholds of the base case and of the size; induction over the ranges of distances then proves~\eqref{IV-high:eq:q-obstacle}.
\end{proof}

With this estimate, an exploration follows a cluster from one disk to another with a bounded number of short jumps; a \textbf{jump} is a straight connection between two vertices, regardless of the states of the edges.

\begin{lemma}
    \label{IV-high:lem:q-jumps}
    Fix $0<\epsilon<1/20$.
    For every $\delta>0$, there are constants $N_{\mathrm j}$, depending on $\epsilon$ and $\delta$, and $\ell_{\mathrm j}$, depending on $\epsilon$, such that, for all sufficiently large $R$, two disks of radius $\epsilon R$ whose centers are at distance $R$ are connected, with probability at least $1-\delta$, inside the disk of radius $15R$ around the second center, by an open path with at most $N_{\mathrm j}$ jumps of length at most $\ell_{\mathrm j}$.
    The bound holds under free boundary conditions, uniformly for $\Delta t$ sufficiently small depending on $R$.
\end{lemma}

\begin{proof}
    We work at a fixed small $\Delta t$ and explore the clusters step by step.
    First, we reveal the open clusters touching the first disk, including the states of all edges incident to them, and we let the reached set $K$ consist of the whole first disk together with the explored open segments.
    At each further step, we add the disks of radius $3\ell_*+4$ around all previously reached vertices, where $\ell_*$ is given by Lemma~\ref{IV-high:lem:q-obstacle} with $\epsilon_1=\epsilon/2$ and $\epsilon_2=\epsilon/4$, expose the open clusters meeting their vertex sets, and include these disks and the new open segments in $K$; the added disks may be clipped at the outer boundary.
    Every vertex reached by the step $k$ has a path to the first disk with at most $k$ jumps of length at most $3\ell_*+4$, counting from the step zero.
    The set $K$ is connected, all its vertices have been reached, and every point of $K$ lies within distance $2$ of a reached vertex.
    Since only edges incident to the reached set have been examined, the unexamined edges with both endpoints unreached have a conditional law that dominates the free one.
    Unless the second disk has been reached, the distance $d$ from $K$ to the center $x$ of the second disk lies between $\epsilon R/2$ and $R$, up to a harmless rounding of the initial centers, and the first disk, which has radius $\epsilon R\ge(\epsilon/2)d$, provides the hypothesis of Lemma~\ref{IV-high:lem:q-obstacle}.
    By that lemma, with conditional probability at least $p_0$, an open cluster meeting the second disk comes within distance $\ell_*$ of $K$, and it is therefore reached at the next step.
    The exploration can be confined to the large disk with free conditions, in which all tests fit, so the number of required jumps has a uniform geometric tail, which proves the lemma with $\ell_{\mathrm j}\coloneqq3\ell_*+4$.
\end{proof}

\subsection{Joining clusters across the sheets}
\label{IV-high:sec:q-bridge}

We now turn to the two sheets $\mathsf A$ and $\mathsf B$ of Section~\ref{IV-high:sec:q-dual}: two independent critical FK--Ising samples on the spacetime lattice, with independent links between the two copies of each time line at rate $\lambda$.
Volume is counting measure in space times Lebesgue measure in time; equivalently, we first work with the time step $\Delta t$, the volume $\Delta t$ per site and independent links of probability $\tanh(\lambda\Delta t)$.
A fixed bounded displacement of the correspondence between the two sheets makes no difference, and only one of the two zigzag couplings is needed.
All boxes below use the maximum norm, $\Delta t$ is chosen sufficiently small after $\lambda$ and the sizes of the boxes are fixed, and the constants in the estimates are independent of these sizes above a fixed minimum.
The following lemma is the key estimate: with high probability, the links join large clusters of the two sheets on the scale $\lambda^{-4/7}$.

\begin{lemma}
    \label{IV-high:lem:q-bridge}
    For every $\delta>0$, there are $\epsilon\in(0,1/16)$ and $C<\infty$ with the following property.
    Let $0<\lambda\le1$, and let $u$ and $v$ be two points at Euclidean distance $R\ge C\lambda^{-4/7}$.
    In every box containing the box of radius $20R$ around $u$, under arbitrary boundary conditions in the two sheets, separately, the process just described has, with probability at least $1-\delta$, open circuits in the sheet $\mathsf A$ around both points, between the radii $2\epsilon R$ and $R/4$, which are connected to each other within distance $20R$ of $u$.
    The two circuits may be chosen by any prescribed rule depending only on the sheet $\mathsf A$, and the outer radius $R/4$ may be replaced by any fixed positive fraction of $R$ smaller than $1/4$, with $\epsilon$ chosen accordingly.
\end{lemma}

The claims involving chosen circuits are conditional estimates for the independent process only; for the global winding event, which is increasing, we use the stochastic domination of Section~\ref{IV-high:sec:q-dual}.
The proof of Lemma~\ref{IV-high:lem:q-bridge} relies on a lower bound on the volume attached to a crossing in one sheet, together with an upper bound on the energy of this volume, which controls the second moments below.

\begin{lemma}
    \label{IV-high:lem:q-thickness}
    Let $Q$ be a rectangle of fixed shape at scale $r$, and $Q^+$ a fixed relative enlargement of it.
    For every $\epsilon>0$, there are $c_{\mathrm v}>0$ and $C_{\mathrm e}<\infty$, depending only on the shapes and on $\epsilon$, such that, for all sufficiently large $r$, with probability at least $1-\epsilon$, every horizontal open crossing of $Q$ belongs, in $Q^+$, to a cluster containing a set $S\subseteq Q^+$ with
    \begin{equation}
        \label{IV-high:eq:q-cap}
        \abs{S}\ge c_{\mathrm v}r^{15/8}\qquad\text{and}\qquad\int_S\int_S(1+\abs{x-y})^{-1/4}\,dx\,dy\le C_{\mathrm e}r^{7/2},
    \end{equation}
    uniformly in the boundary conditions outside a fixed further enlargement.
    The same holds for vertical crossings.
\end{lemma}

\begin{proof}
    For the second inequality, we take for $S$ the set of all points of $Q^+$ with an arm of radius $cr$, for a small fixed $c$, which contains all points of the clusters in question.
    For two points at distance $d'$, the probability that both have such arms is at most $C(1+d')^{-1/4}$, by~\eqref{IV-high:eq:q-arm} applied in disjoint boxes of radius $c'd'$, with $c'$ small, and successive conditioning.
    Hence, the expected integral is at most $Cr^2(1+\int_1^{Cr}y^{1-1/2}\,dy)\le C'r^{7/2}$, and the second inequality holds with probability at least $1-\epsilon/2$ for $C_{\mathrm e}$ large, by Markov's inequality.

    For the first inequality, we explore the crossings, keeping the buffers in the crossing estimates.
    We expose the lowest horizontal open crossing $\gamma$ of $Q$, if there is one; above it, the lowest horizontal dual crossing, if there is one; above that, the next lowest open crossing; and so on, alternately.
    Crossings use the sides of the rectangle itself, with the dual sides on the exterior half edges, and we use simple crossings, truncated at their last contact with the left side before their first hit of the right side.
    Each chosen path can be exposed by looking only on and below it: in the usual construction of the lowest path, this follows by taking the lower envelope, since any competing crossing with a lower segment gives a competitor entirely on or below the proposed path, and ties may be resolved by following the lower boundaries of the faces.
    The construction represents every open crossing up to connectivity in $Q$, since two disconnected horizontal open crossings are separated by a horizontal dual path, obtained by following the upper boundary of the lower open cluster in the region between them.

    The number of open paths in this enumeration has a geometric tail.
    Indeed, after a dual crossing is exposed, the remaining upper domain has free boundary conditions along the dual path.
    We extend this domain vertically past the top of $Q$ by part of the available buffer, keeping the two lateral sides of $Q$; for an upper bound, the three exterior sides may be wired together, and the resulting law is dominated by the restriction of the fully wired FK law of the rectangle with the same lateral sides and with buffers above and below $Q$, because, conditionally on the omitted lower part of the larger rectangle, the induced wiring can only increase the identifications on the boundary.
    A further open crossing would cross horizontally the central subrectangle of $Q$ of half the width, using its full height, and this event has a positive relative buffer on all four sides in the larger rectangle; by Lemma~\ref{IV-high:lem:q-inputs}\ref{IV-high:itm:q-rsw} for dual crossings, its probability is at most $1-c$.
    This proves the tail estimate without any bound on disjoint paths of one cluster.

    Just after an open crossing $\gamma$ is exposed, no edge strictly above it has been inspected.
    Take $k$ disjoint vertical strips of width $40r'$ in the middle half of $Q$, where $r'$ is a small fixed multiple of $r/k$, and, in each strip, let $x_0$ be a highest point of $\gamma$ in the central horizontal interval of width $16r'$.
    The square $B_0$ of radius $4r'$ around $x_0$ lies in $Q^+$, stays away from the lateral sides, and is disjoint from the squares of the other strips.
    Above $x_0$, we take a square $B_1$ of side $r'/4$, whose base lies at height $r'$ above $x_0$ and whose horizontal projection lies within the central interval and within horizontal distance $r'$ of $x_0$, which is possible even when $x_0$ is an endpoint of that interval; then $B_1$ lies entirely in the unexposed upper domain.

    Given the exploration and any further conditioning outside $B_0$, the unexposed upper edges in $B_0$ dominate the restriction to these edges of a fresh free FK sample on $B_0$.
    Indeed, all contacts along the separating path $\gamma$ are already wired together by its open edges, whereas the lower part of the fresh sample can only identify some of them, and, at the outer sides of $B_0$, the fresh sample has free boundary conditions.
    In this fresh sample, let $Y_0$ be the volume of the points of $B_1$ that are connected inside $B_0$ to an open circuit around $x_0$ in the annulus of radii $r'/4$ and $r'/2$.
    Every such point is connected to $\gamma$ by upper edges, since the geometric path along $\gamma$ from $x_0$ to the outside of $B_0$ meets the circuit, and following the fresh connection and the circuit up to the first hit of $\gamma$ uses only upper edges; by the domination just proved, this implication passes to the actual conditional law.
    By~\eqref{IV-high:eq:q-arm} and crossings of rectangles, $\E Y_0\ge cr'^{15/8}$: we use an arm from each tested point to a fixed small fraction of $r'$, a circuit around that point, and a fixed number of crossings of rectangles connecting this circuit to the interior of the circuit around $x_0$, all of which are increasing events.
    The bound for arms in disjoint small boxes, as above, gives $\E Y_0^2\le Cr'^{15/4}$.
    Hence, with conditional probability at least $c_0>0$, a volume of at least $c_1r'^{15/8}$ attaches to $\gamma$ in this square, uniformly given the outcomes in the other squares, and all $k$ attempts fail with probability at most $(1-c_0)^k$.
    We first truncate the enumeration at a fixed number of open paths and then choose $k$ large; at each stage, we bound the probability that the current path exists but lacks the attached volume, without conditioning on any future outcome of the enumeration.
    This proves the first inequality, with $c_{\mathrm v}$ a positive constant times $k^{-15/8}$.
    The vertical case follows by exchanging the axes, and all constructions may be rounded to the grid, with a fixed slack, as $r'$ grows.
\end{proof}

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=0.7]
        \begin{scope}
            \draw[blue!70!black,thick] (0,0) circle (1.6);
            \draw[blue!70!black,thick] (8,0) circle (1.6);
            \fill (0,0) circle (2.5pt) node[below left] {\small$u$};
            \fill (8,0) circle (2.5pt) node[below right] {\small$v$};
            \draw[gray,densely dotted,thick] (0,0) circle (0.5);
            \draw[gray,densely dotted,thick] (8,0) circle (0.5);
            \draw[blue!70!black,thick] (0.35,0.3) .. controls (1.5,1.2) and (2.2,0.2) .. (2.9,0.6);
            \draw[red!75!black,very thick,dashed] (2.9,0.6) -- (3.5,0.9);
            \draw[blue!70!black,thick] (3.5,0.9) .. controls (4.3,1.6) and (4.9,-0.6) .. (5.4,-0.2);
            \draw[red!75!black,very thick,dashed] (5.4,-0.2) -- (5.9,-0.6);
            \draw[blue!70!black,thick] (5.9,-0.6) .. controls (6.6,-1.2) and (7.2,0.1) .. (7.65,-0.25);
            \node at (4,-2.6) {(a)};
        \end{scope}
        \begin{scope}[xshift=15cm]
            \fill (0,0) circle (2.5pt) node[below left] {\small$o$};
            \draw[gray,densely dotted,thick] (0,0) circle (0.5);
            \draw[gray,densely dotted,thick] (0,0) circle (2.9);
            \draw[orange!85!black,thick] (0,0) circle (2.35);
            \draw[blue!70!black,thick] (0.35,0.35) .. controls (0.8,0.6) and (1.1,0.3) .. (1.6,0.7);
            \draw[blue!70!black,thick] (-0.35,-0.35) .. controls (-0.9,-0.4) and (-1.2,-0.9) .. (-1.6,-0.8);
            \fill[blue!20] (1.6,0.7) ellipse (0.45 and 0.3);
            \fill[blue!20] (-1.6,-0.8) ellipse (0.45 and 0.3);
            \draw[orange!85!black,thick] (1.75,0.75) .. controls (2.0,0.9) .. (2.2,0.8);
            \draw[orange!85!black,thick] (-1.75,-0.85) .. controls (-2.0,-1.0) .. (-2.1,-1.05);
            \fill (1.75,0.75) circle (2pt);
            \fill (-1.75,-0.85) circle (2pt);
            \node at (0,-3.6) {(b)};
        \end{scope}
    \end{tikzpicture}
    \caption{The joining argument of Lemma~\ref{IV-high:lem:q-bridge}.
    (a) In the sheet $\mathsf A$, circuits around $u$ and $v$ are connected by an open path with a bounded number of short jumps (red, dashed) between the disks of radius $\epsilon R$ (dotted).
    (b) A jump with midpoint near $o$ is repaired in an annulus around $o$ (dotted): the sets attached to two arms in the sheet $\mathsf A$ (shaded) are joined by links (dots) to paths of the sheet $\mathsf B$, which reach a circuit of $\mathsf B$ (orange) surrounding both arms.}
    \label{IV-high:fig:joining}
\end{figure}

\begin{proof}[Proof of Lemma~\ref{IV-high:lem:q-bridge}]
    Figure~\ref{IV-high:fig:joining} illustrates the argument.
    We first consider a single annulus around a center $o$, and use only the edges between the radii $r$ and $16r$.
    With probability at least $1-\epsilon_{\mathrm{reg}}$, uniformly in the boundary conditions of the sheet $\mathsf A$ outside the annulus, each open arm from the radius $2r$ to the radius $8r$ has a set $S$ satisfying~\eqref{IV-high:eq:q-cap} attached to it between the radii $5r/2$ and $7r$.
    Indeed, a path first reaching the radius $5r$ in a given signed coordinate crosses the rectangle in which this coordinate ranges from $3r$ to $5r$ and the other one from $-5r$ to $5r$, and we apply Lemma~\ref{IV-high:lem:q-thickness} to these four rectangles, with buffers of width less than $r/2$.
    We call this event the \textbf{regularity} of the annulus.

    Next, we condition on the whole sheet $\mathsf A$ and fix two such arms in a regular annulus, with their sets $S$ and $S'$.
    Let $Y$ be the volume of the points of $S$ whose counterparts in the sheet $\mathsf B$ are connected to the radius $12r$ by paths outside the radius $r$, and define $Y'$ in the same way for $S'$.
    Uniformly in the boundary conditions of the sheet $\mathsf B$ outside the annulus,
    \begin{equation}
        \E Y\ge cr^{-1/8}\abs{S}\ge cc_{\mathrm v}r^{7/4},\qquad
        \E Y^2\le C\int_S\int_S(1+\abs{x-y})^{-1/4}\,dx\,dy\le CC_{\mathrm e}r^{7/2},
    \end{equation}
    where the first bound uses~\eqref{IV-high:eq:q-arm}, a circuit around each point and a fixed corridor of crossings away from the center, and the second uses arms in disjoint small boxes.
    The second moment inequality, the positive association of the events for the two sets, and Lemma~\ref{IV-high:lem:q-inputs}\ref{IV-high:itm:q-rsw} for a circuit give a probability at least $p_1(c_{\mathrm v},C_{\mathrm e})>0$ that $Y$ and $Y'$ are both at least $c_2r^{7/4}$ and that the sheet $\mathsf B$ has an open circuit between the radii $10r$ and $11r$, to whose cluster all the points counted in $Y$ and $Y'$ then belong.
    When $\lambda r^{7/4}\ge1$, the independent links connect both arms to this cluster with probability at least $p_2>0$, by the Poisson law, or by $\tanh(\lambda\Delta t)\ge\lambda\Delta t/2$, and by the positive association of the two events for the links.
    The resulting lower bound $\bar p\coloneqq p_1p_2$ holds even after arbitrary conditioning outside this annulus, in the sheet $\mathsf B$ and on the links.

    We now choose the centers after seeing the sheet $\mathsf A$.
    Fix a margin $0<b<1$, and take the radii $r_j\coloneqq bR\varrho^{-j}$, for $1\le j\le k_*$ and a fixed $\varrho\ge64$.
    For each center of a grid of spacing $r_{k_*}/10$ inside the box of radius $17R$ around $u$, the probability that at least $k_*/2$ of the annuli are irregular in the sheet $\mathsf A$ is at most $2^{k_*}\epsilon_{\mathrm{reg}}^{k_*/2}$, by successive conditioning on disjoint annuli, and there are at most $C(b)\varrho^{2k_*}$ grid centers.
    Choosing $\epsilon_{\mathrm{reg}}$ once so that $2\varrho^2\sqrt{\epsilon_{\mathrm{reg}}}<1$, and then $k_*$ as large as needed, we find that, with probability tending to one as $k_*$ increases, every grid center has at least $k_*/2$ regular annuli.
    After exposing the sheet $\mathsf A$, we may therefore select any bounded number of pairs of arms, each pair issuing within distance $r_{k_*}/2$ of a common center and reaching the distance $bR$ from it, where we round the center to the nearest grid point.
    For each selected pair, the conditional probability that all the repairs in the sheet $\mathsf B$ fail is at most $(1-\bar p)^{k_*/2}$, by the uniform conditional estimate on disjoint annuli, and a union bound over the selected pairs suffices; there is no union over the grid centers at this step.
    These bounds hold with arbitrary confidence for $R\ge C\lambda^{-4/7}$, where $C$ is chosen last, so that $r_{k_*}$ exceeds the fixed microscopic thresholds and $\lambda r_{k_*}^{7/4}\ge1$.

    Finally, we pass over short intermediate pieces.
    First, choose $0<\epsilon<1/20$ so small that, except with probability at most $\delta/4$, the sheet $\mathsf A$ has open circuits around both points between the radii $2\epsilon R$ and $R/4$; this follows from disjoint annuli with conditional probabilities of circuits bounded below.
    We pick one such circuit around each point, by any rule depending only on the sheet $\mathsf A$.
    By Lemma~\ref{IV-high:lem:q-jumps}, except with a further probability at most $\delta/4$, a path in the sheet $\mathsf A$ joins the disks of radius $\epsilon R$ around the two points within distance $16R$ of $u$, with a bounded number of jumps of bounded length.
    Viewing the jumps as straight segments, this geometric path crosses the two chosen circuits, and we trim it at the two meetings, replacing a meeting within a jump by a jump from a nearest vertex of the circuit to the corresponding end of the original jump, which increases the length of each jump by at most a fixed constant.
    Thus, there is a path between the clusters of the two circuits with at most $N_{\mathrm j}$ jumps of length at most $\ell'_{\mathrm j}$, for fixed $N_{\mathrm j}$ and $\ell'_{\mathrm j}$, and both clusters at its ends have diameter at least $\epsilon R$.

    To handle intermediate pieces of small diameter, we choose $N_{\mathrm j}^2+2$ disjoint bands of distances $[d_iR,d'_iR]$, starting at a fixed $d'_1<\epsilon/10$.
    For each band, we apply the preceding construction with $b=d'_i/4$, at most $N_{\mathrm j}$ pairs to repair, and the error budget $\delta/(2(N_{\mathrm j}^2+2))$, and we choose $d_i>0$ so small that $4N_{\mathrm j}d_iR<r_{k_*}/2$ for that construction; then we take $d'_{i+1}<d_i/2$.
    These are finitely many choices of fixed constants, and we increase $C$ so that all requirements on the scales hold and $\ell'_{\mathrm j}<d_iR$ for every band.
    Since there are fewer than $N_{\mathrm j}^2+2$ distances between the midpoints of the jumps, some band contains none of them.
    We group the midpoints at distances less than $d_iR$, taking the transitive closure; each group has diameter at most $N_{\mathrm j}d_iR$, and distinct groups are more than $d'_iR$ apart.
    Each open piece going from one group to another gives a long arm at both of its ends, and the first and last pieces can use the circuits at the ends to supply the same long arms.
    Compressing each consecutive visit to the same group into one jump between its entering and exiting arms, both arms start within $r_{k_*}/2$ of a common midpoint of the group and reach the distance $bR$, so the estimate for selected pairs applies.
    Taking the union bound over the bands proves the lemma, since all added connections lie in the allowed box; the same proof applies to any fixed bounded number of pairs of chosen circuits, after dividing the error budgets.
\end{proof}

\subsection{Proof of the spectral gap}

We now combine the joining lemma with a coarse-graining of the spacetime cylinder.

\begin{proof}[Proof of Theorem~\ref{IV-high:th:qgap}]
    We work with the two independent critical sheets and the independent links of Section~\ref{IV-high:sec:q-dual}.
    Let $\bar L\coloneqq L/2$ and $R_{\min}\coloneqq C\lambda^{-4/7}$, with $C$ from Lemma~\ref{IV-high:lem:q-bridge} for a sufficiently small fixed failure probability $\delta$; we may assume that $\bar L\ge200R_{\min}$.
    Let $k_1\coloneqq\floor{\bar L/R_{\min}}$ and $R\coloneqq\bar L/k_1$, so that $R_{\min}\le R\le2R_{\min}$, and take $T>200R$.
    Inside the spacetime cylinder, we draw a square grid with $k_1$ columns at spacing $R$, periodic in space, and rows at spacing $R$ in the time interval $[30R,T-30R]$; its centers need not be vertices.
    At each center, we use one local deterministic choice, in the sheet $\mathsf A$, of a circuit in the annulus of Lemma~\ref{IV-high:lem:q-bridge}, whenever such a circuit exists, and we call an edge of the grid \textbf{successful} if the two selected circuits exist and are joined within the box of radius $20R$ prescribed in that lemma.

    The failure probability $\delta$ bounds the probability that an edge is not successful also conditionally on the outside of a box of radius $22R$ around its first endpoint.
    Indeed, conditioning the product process gives arbitrary boundary conditions in the two sheets separately, together with fresh independent links; in the proof of Lemma~\ref{IV-high:lem:q-bridge}, the estimates for the initial paths and circuits concern increasing events, and the tests of the volumes of arms and of the joining are uniform in the boundary conditions, whereas the chosen circuits are fixed once the sheet $\mathsf A$ is seen.
    This reasoning avoids any monotonicity of the selection of circuits itself.

    A simple circuit of successful edges winding once around the cylinder gives an actual closed walk of odd spatial winding.
    Indeed, we join the paths of consecutive edges along their common selected circuits, and each such path, together with the two short pieces to its endpoints, can be deformed to the grid edge within a box of radius $22R$, which is contractible on the cylinder, so that the winding is unchanged; moreover, a closed walk of odd winding contains a cycle of odd winding.
    If there is no such circuit of the grid, planar duality in the annulus gives a path of dual edges that are not successful, between the two boundaries in time: one can take the boundary of the dual component reached from the bottom through such edges, which, if it misses the top, yields a successful separating circuit.
    A simple dual path between the two boundaries has $k\ge T/R-63$ edges, and there are at most $C_1k_14^k$ such paths of length $k$.
    From each path, a greedy choice selects at least $k/C_3$ edges whose conditional test boxes are disjoint, with an absolute constant $C_3$, since the centers have spacing $R$, and successive conditioning bounds the probability of the path by $\delta^{k/C_3}$.
    Taking $\delta$ so small that $4\delta^{1/C_3}<1/2$, the probability of no odd spatial winding is at most $C_2k_1e^{-cT/R}$, uniformly as $\Delta t\downarrow0$, for fixed $T$, $L$ and $\lambda$.

    By~\eqref{IV-high:eq:q-twist}, this proves $E_+-E_-\ge c/R\ge c'\lambda^{4/7}$ when $\bar L\ge200C\lambda^{-4/7}$, and, by Lemma~\ref{IV-high:lem:q-odd}, this difference is the full spectral gap.
    Increasing the absolute constant in the threshold on $L$ proves the theorem.
\end{proof}

\section{Rings of different lengths}
\label{IV-high:sec:compare}

The tori of Section~\ref{IV-high:sec:first} have rings of different lengths, and we need their energies per site to agree up to errors smaller than any power of $\lambda$, so that the pressures obtained from them can be compared.
In this section, we prove such a comparison between a ring and a longer one, assuming only a lower bound on the gap of the shorter ring (Lemma~\ref{IV-high:lem:compare}).
A monomer-dimer system serves here only as an auxiliary discretization of the unperturbed quantum problem.
For a single ring of length $L$, we write $E(L)$ for the largest eigenvalue of $H_\lambda=\sum_j(\sigma^+_j\sigma^-_{j+1}+\sigma^-_j\sigma^+_{j+1})+\lambda\sum_j\sigma^x_j$, as in Section~\ref{IV-high:sec:spin}.

\begin{lemma}
    \label{IV-high:lem:compare}
    Let $d,\delta>0$ be fixed.
    For all sufficiently small $\lambda>0$, if $L\le L'$ are even and at most a fixed power of $1/\lambda$, and the gap of $H_\lambda$ on the ring of length $L$ is at least $\gamma$, where $c\lambda^d\le\gamma\le1$ and $L\gamma\ge\lambda^{-\delta}$, then, for every fixed $k>0$,
    \begin{equation}
        \bars[\bigg]{\frac{E(L)}L-\frac{E(L')}{L'}}\le C_k\lambda^k.
    \end{equation}
\end{lemma}

\begin{proof}
    We discretize imaginary time with a step $\epsilon_0\coloneqq\lambda^{N_0}$, where $N_0$ is a large fixed integer.
    On each ring of length $l\in\set{L,L'}$, consider the matching model on the cylinder formed by the ring and the time direction, in which dimers along the time direction have weight one, dimers along the ring have weight $\epsilon_0$, and monomers have weight $x\coloneqq\epsilon_0\lambda$.
    Its symmetric transfer matrix is
    \begin{equation}
        T_l=e^{\epsilon_0 A_l}\mathcal P_x,\qquad
        A_l\coloneqq\sum_i(\ell_i\ell_{i+1}+\lambda\ell_i),\qquad
        \mathcal P_x\coloneqq\prod_i\sigma^x_i,
    \end{equation}
    where $\ell_i$ lowers the bit at the site $i$, and we write $v_l$ for its Perron vector.
    Up to conjugating every other spin by $\sigma^x$, the operator
    \begin{equation}
        \tilde H_l\coloneqq\epsilon_0^{-1}\log T_l^2=\epsilon_0^{-1}\log\parentheses[\big]{e^{\epsilon_0 A_l}e^{\epsilon_0 A_l^*}}
    \end{equation}
    differs from $H_\lambda$ by $O(\epsilon_0 l^2)$ in norm, by the convergent power series for $\epsilon_0 l\ll1$; we choose $N_0$ so large that this is much smaller than $\gamma$, so that the gap of $\tilde H_L$ is at least $\gamma/2$.
    Moreover, the interaction norm of $\tilde H_l$ with exponential weights, for any fixed small enough exponent, is bounded independently of $l$ and $\epsilon_0$.
    Indeed, at order $q$ in the unscaled logarithm, disjoint families of summands cancel, because the product factorizes over the components of the supports.
    Giving every local summand its own variable, expanding both exponentials and then the logarithm, and using the scalar majorant $-\log(2-e^{Cl\abs{\epsilon_0}})$ for the sum of the norms of the coefficients, we find that the surviving terms are supported on connected intervals of at most $q+1$ sites, so that their sizes and exponential weights, including a fixed exponential in the number of sites, cost at most $C^q$; the first order has bounded local norm, and the higher orders cost $O(\epsilon_0 l^2)$ even with this global majorant.

    Next, we show that monomers decorrelate on the scale set by the gap.
    Let $I_u$ be the indicator that the vertex $u$ carries a monomer.
    In the stationary cylinder of length $L$, the absolute covariance of two distinct such indicators, at separation $b$ along the time direction and cyclic separation $d_0$ along the ring, is at most
    \begin{equation}
        \label{IV-high:eq:msc}
        Cx^2(1+\gamma^{-1/2})\exp[-c\gamma(\epsilon_0 b+d_0)].
    \end{equation}
    To see this, let $S\coloneqq T_L/\norm{T_L}$ and $P_v\coloneqq\ket{v_L}\bra{v_L}$.
    A monomer inserted at a site $i$ of a row replaces $T_L$ by $x\ell_iT_L$, and such insertions at distinct sites of the same row multiply, so the covariance equals $x^2\abs{\langle v_L,\ell_i(S^b-P_v)\ell_jv_L\rangle}$, also for $b=0$ and distinct sites.
    For $b=2q$, we apply the clustering theorem in imaginary time of Nachtergaele and Sims~\cite[Theorem~2]{nachtergaele2006lieb} to the centered right operator, with time $q\epsilon_0$ and Hamiltonian $\lambda_{\max}(\tilde H_L)-\tilde H_L$.
    For $b=2q+1$, we first replace the right operator by $S\ell_jS^{-1}=e^{\epsilon_0 A_L}\ell_j^*e^{-\epsilon_0 A_L}$, which is supported on $j$ and its two neighbors and has uniformly bounded norm, since only the three incident commuting summands matter.
    In detail, let $g_0\ge\gamma/2$ be the gap of $\tilde H_L$, $\kappa_0>0$ a fixed exponent of spatial decay in the interaction norm, and $D_0$ the distance between the supports of the two operators.
    Equations~(10)--(12) of~\cite{nachtergaele2006lieb} use the rate $\xi=\kappa_0g_0/(4\norm{\Phi}_{\kappa_0}+g_0)\ge c\gamma$, where $\Phi$ is the interaction of $-\tilde H_L$.
    At a time $y=q\epsilon_0$ with $g_0y\le2\xi D_0$ and $D_0\ge1$, their bound is at most $C(1+\gamma^{-1/2})e^{-\xi D_0}\le C(1+\gamma^{-1/2})e^{-\xi D_0/2-g_0y/4}$; otherwise, the gap alone gives the bound $Ce^{-g_0y}$, which suffices since then $g_0y\ge2\xi D_0$.
    For both parities of $b$, we have $D_0\ge d_0-1$, which proves~\eqref{IV-high:eq:msc}.

    We now compare the statistics of single sites in the two cylinders by an exchange argument.
    We start with long, finite, even time circles and take the stationary limit.
    The two graphs coincide on a rectangle around the test vertex $u$, with half-sides $\floor{L/8}$ along the ring and $\floor{L/(8\epsilon_0)}$ along the time.
    In two independent samples, one on each graph, we exchange the two samples on the component of their superposition that contains $u$, provided that this component stays in the common interior; since the weights are invariant under this exchange, the probabilities of a monomer, or of a given incident edge, at $u$ in the two cylinders differ by at most the probability that the component reaches the boundary of the rectangle.
    In that event, there is a simple alternating path $\varpi$ from $u$ to a boundary vertex $w$, and, on each graph $\Gamma$, the internal vertices of $\varpi$ are used by both samples and each endpoint by one of them.
    Deleting an additional edge at an endpoint from a residual matching costs at most a factor $x+4/x$, by the recursion at a vertex.
    Thus, for a given $w$, the sum over the paths costs at most
    \begin{equation}
        2(x+4/x)^2\sqrt{\Sigma_\Gamma(u,w)\Sigma_{\Gamma'}(u,w)},
    \end{equation}
    where
    \begin{equation}
        \Sigma_\Gamma(u,w)\coloneqq\sum_{\varpi:u\to w}w(\varpi)\frac{Z(\Gamma-V(\varpi))^2}{Z(\Gamma)^2}=x^{-2}\abs{\operatorname{Cov}_\Gamma(I_u,I_w)},
    \end{equation}
    $w(\varpi)$ is the product of the weights of the edges of $\varpi$, and $Z$ is the partition function of matchings; the inequality follows from the Cauchy--Schwarz inequality.
    The identity is the path identity for matchings of Heilmann and Lieb~\cite{heilmann1972theory}: superposing pairs of matchings in $Z(\Gamma)Z(\Gamma-u-w)-Z(\Gamma-u)Z(\Gamma-w)$ and switching the component of $u$ cancels all terms unless this component is a path ending at $w$, and all surviving paths have the same parity, since the graph is bipartite.
    Bounding $\Sigma_{\Gamma'}$ by $x^{-2}$ and $\Sigma_\Gamma$ by~\eqref{IV-high:eq:msc}, after passing to the stationary limit, shows that the stationary probabilities differ by $O(\poly(1/\lambda)e^{-c\gamma L})$, since $N_0$ is fixed; this is smaller than any fixed power of $\lambda$, since $\gamma L\ge\lambda^{-\delta}$.

    Finally, inserting a dimer along the ring at the sites $i$ and $i+1$ replaces $T_l$ by $\epsilon_0\ell_i\ell_{i+1}T_l$, so, by spatial averaging, the stationary sum per site of the probabilities of a dimer along the ring and of a monomer, divided by $\epsilon_0$, equals $l^{-1}\langle v_l,A_lv_l\rangle$.
    Since $v_l$ is real, twice this quantity equals $E(l)/l+O(\epsilon_0 l)$, by the comparison of $\tilde H_l$ with $A_l+A_l^*$.
    Increasing $N_0$ absorbs this last error, which proves the lemma; note that no uniform bound on the gap of the longer ring was used.
\end{proof}

The same argument applies at $\lambda=1$, with $\beta$ as the large parameter.

\begin{corollary}
    \label{IV-high:cor:comparison-endpoint}
    Let $\lambda=1$, let $B>0$ be fixed, and let $L\asymp(1+\beta)^4$ and $L\le L'\le e^{B\beta}$ be even.
    Then, for every fixed $k>0$, $\abs{E(L)/L-E(L')/L'}=O_k(e^{-k\beta})$.
\end{corollary}

\begin{proof}
    By Theorem~\ref{IV-high:th:qgap}, the shorter ring has a fixed positive gap.
    We repeat the proof of Lemma~\ref{IV-high:lem:compare} with $\epsilon_0\coloneqq e^{-N_0\beta}$, choosing $N_0$ large relative to $B$ and $k$: the factor $e^{-cL}$ then dominates every polynomial in $e^\beta$ arising from the comparison of the matchings, and the approximation in norm is $O(e^{-(N_0-2B)\beta})$.
\end{proof}

\section{The initial tori}
\label{IV-high:sec:first}

We now combine the results of Sections~\ref{IV-high:sec:microfinite}--\ref{IV-high:sec:compare} into the estimate~\eqref{IV-high:eq:goal-intro} on the initial tori, whose blocks define the local test.
In contrast with Section~\ref{IV-high:sec:microfinite}, where the estimates concern probabilities, the quantum calculation controls the logarithm of the partition function with an error that tends to zero before division by the volume.
We first fix the scales.
Let
\begin{equation}
    A\coloneqq\alpha-10a=(\mu-10a)/2\ge0\qquad\text{and}\qquad\lambda=e^{-A\beta},
\end{equation}
as in Section~\ref{IV-high:sec:road}.
If $A>0$, we fix $\omega>0$ so small that $6A\omega<a$, and we choose $0<\vartheta<1/4$ so close to $1/4$ that $0<4/7-1/(2-\vartheta)<\omega/4$; then $m=\lambda^{1/(2-\vartheta)}$, as in Section~\ref{IV-high:sec:spin}.
The initial block $Q$ has side lengths $\ell_1$, $\ell_2$ and $\ell_3$ along $\vec e_1$, $\vec e_2$ and $\vec e_3$, which are powers of two comparable to
\begin{equation}
    \label{IV-high:eq:sizes}
    \ell_1\asymp(1+\beta)^4,\qquad
    \ell_2\asymp t^{-1}\lambda^{-4/7-3\omega},\qquad
    \ell_3\asymp\lambda^{-4/7-\omega}.
\end{equation}
If $A=0$, we take $m=1$ and instead
\begin{equation}
    \label{IV-high:eq:sizes-end}
    \ell_1,\ell_3\asymp(1+\beta)^4,\qquad\ell_2\asymp t^{-1}(1+\beta)^6.
\end{equation}
All fixed multiplicative constants below are independent of $\beta$.
The initial tori are those whose side lengths are two or four times the corresponding block lengths.
Such a torus has $N_{\mathrm s}$ strips, rings of length $L$ and the length $L_2$ along $\vec e_2$, so that its volume is $\abs{\Lambda}=2N_{\mathrm s}LL_2$, and we write $T\coloneqq L_2t/2$ for its length in the rescaled time of Proposition~\ref{IV-high:prop:tr-spin}.

\begin{proposition}
    \label{IV-high:prop:initial}
    Let $G$ be the local test of Section~\ref{IV-high:sec:microgas}, with a sufficiently large fixed constant $E_G$.
    For all sufficiently large $\beta$, every initial torus $\Lambda$ and every label $s$, with the test for $s$ on the correspondingly rotated and translated grid,
    \begin{equation}
        \abs{\log Z_{G,s}-\psi\abs{\Lambda}}\le Ce^{-c\beta},
    \end{equation}
    where $\psi$ is the pressure of Section~\ref{IV-high:sec:geometry}.
\end{proposition}

\begin{proof}
    By symmetry, we may take $s=(3,1,0)$.
    We first fix the parameters of the earlier sections.
    We choose the rates $B_0$ and $B_1$ of Section~\ref{IV-high:sec:microfinite} above all the exponential rates in~\eqref{IV-high:eq:sizes} and~\eqref{IV-high:eq:sizes-end}, the error exponent $R_0$ as large as needed in Section~\ref{IV-high:sec:packing}, and $E_G>3B_1+R_0+10$; we use the resulting list of allowed polymers for $Z_{\mathrm{sel}}$ throughout.
    The lower bound on $Z_{G,s}$ follows from Corollary~\ref{IV-high:cor:microrp}, since $\abs{\Lambda}/M^3\le Ce^{-3\beta}$ for the side $M$ of Section~\ref{IV-high:sec:microfinite}.
    For the upper bound, we have $Z_{G,s}\le Z_{\mathrm{sel}}$ by the positive representation of Section~\ref{IV-high:sec:tr-selected}, and no test for a label is imposed on the latter partition function.

    To compare with the pressure, we also use an auxiliary torus whose three side lengths are even integers comparable to $e^{B_2\beta}$, where the rate $B_2$ is so large that $\beta\abs{\Lambda}e^{-B_2\beta}\le e^{-a\beta}$ for every initial torus, and we denote the quantities on the auxiliary torus by primes.
    We choose $C_0>3B_2+1$ and $C_1>a+1$ in Proposition~\ref{IV-high:prop:tr-spin}, which fixes its order $J_0$, and we let $\varkappa\coloneqq e^{-3a\beta}$.
    Suppose first that $A>0$, and take $J$ in Proposition~\ref{IV-high:prop:neutral} so large that $g^{J+1}\le e^{-6a\beta}m^2$, where $g=e^{-6a\beta}$; these orders are fixed, even when the chemical potential is very large.
    All extents along the strips required in Propositions~\ref{IV-high:prop:tr-spin} and~\ref{IV-high:prop:neutral} are $O((1+\beta)^2)$ times fixed constants, so they are smaller than $N_{\mathrm s}$ and $N_{\mathrm s}'$ by the required factors; in particular, the same constant $\psi_*$ of Proposition~\ref{IV-high:prop:neutral} applies on all these tori.

    We apply the unitary of Proposition~\ref{IV-high:prop:neutral} to the Hamiltonian in~\eqref{IV-high:eq:tr-partition} and verify the hypotheses of Lemma~\ref{IV-high:lem:sandwich} with the coefficient $\varkappa$.
    By~\eqref{IV-high:eq:sw-main}, the conjugated neutral part is a term of the first type in that lemma.
    By~\eqref{IV-high:eq:sw-spin}, the conjugated field $\lambda\sum\sigma^x$ differs from the original one by a term of the second type and a term of the third type, and the same holds for the whole conjugated $V_B$: we index its words by one designated strip with an odd charge and the first site of a bounded interval on it, and, at fixed indices, the sum of the absolute values of the coefficients is at most $\poly(\beta)\lambda e^{-7a\beta}$ by~\eqref{IV-high:eq:tr-V}, where the support may be enlarged by a bounded interval if needed; after normalizing the norms, the sum at these indices satisfies the conditions on the sectors and degrees in Proposition~\ref{IV-high:prop:charged}.
    The perturbation $V_C$ can be bounded in norm without expansion, since $\lambda^2\le m^2$, and all polynomial losses are absorbed by the choice of $\varkappa$.

    By Theorem~\ref{IV-high:th:qgap}, the gap $\gamma$ of a single ring of the initial tori is at least $c\lambda^{4/7+\omega/4}$.
    With $\zeta\coloneqq4/7-1/(2-\vartheta)\in(0,\omega/4)$, we have $Lm\asymp\lambda^{-\omega-\zeta}$, $T\gamma\ge c\lambda^{-11\omega/4}$ and $L\gamma\ge c\lambda^{-3\omega/4}$.
    Thus, $T\gamma$ exceeds $1+Lm$ by a positive power of $1/\lambda$, and Lemma~\ref{IV-high:lem:compare} applies with $\delta=\omega/2$.
    If $A=0$, then Proposition~\ref{IV-high:prop:tr-spin} already bounds the whole perturbation by $\varkappa N_{\mathrm s}L$ in norm, so we take $\psi_*=0$ and omit the conjugation.
    Then, $T\asymp(1+\beta)^6$ and $L\asymp(1+\beta)^4$, and a single ring has a fixed positive gap by Theorem~\ref{IV-high:th:qgap}, so even the bound on the dimension of the space of a ring shows that the levels below the top one change the trace by a relative error at most $2^Le^{-cT}$, before the perturbation is included; the perturbation changes the logarithm of the trace by at most $T\varkappa N_{\mathrm s}L$, by the variational principle.
    If $A>0$, then~\eqref{IV-high:eq:trace} and~\eqref{IV-high:eq:sandwich} give the same comparison.

    In both cases, we obtain
    \begin{align}
        \log Z_{\mathrm{sel}}&\le N_{\mathrm s}LT\parentheses[\big]{\psi_*+E(L)/L+C\varkappa m^2}+O(e^{-c\beta}),\\
        \log Z'_{\mathrm{sel}}&\ge N'_{\mathrm s}L'T'\parentheses[\big]{\psi_*+E(L')/L'-C\varkappa m^2}-O(e^{-C_1\beta}),
    \end{align}
    where, on the auxiliary torus, we kept only the largest eigenvalue.
    By Lemma~\ref{IV-high:lem:compare} and Corollary~\ref{IV-high:cor:comparison-endpoint}, the energies per site $E(L)/L$ and $E(L')/L'$ of the two rings differ by $O_k(e^{-k\beta})$ for every fixed $k$.
    Note that $N_{\mathrm s}LT=t\abs{\Lambda}/4$, and that $N_{\mathrm s}LTm^2\le\poly(\beta)\lambda^{-5\omega}$ if $A>0$, whereas it is polynomial in $\beta$ if $A=0$; since $6A\omega<a$, the terms with $\varkappa m^2$ contribute $O(e^{-c\beta})$.

    Finally, we compare the auxiliary torus with the pressure:
    \begin{equation}
        \psi\ge\frac1{\abs{\Lambda'}}\log Z'_{\mathrm{sel}}-C(1+\beta)e^{-B_2\beta}.
    \end{equation}
    Indeed, the unrestricted partition function of the auxiliary torus dominates $Z'_{\mathrm{sel}}$, and removing the tetramers in a collar of fixed width costs at most $C(1+\beta)$ per site of the boundary, in weight and in lost entropy, by the finite range of the interactions and the finite number of local states; tiling arbitrarily large boxes by independent copies of the torus with these empty collars gives the inequality.
    Multiplying it by $\abs{\Lambda}$ and combining the estimates proves the proposition.
\end{proof}

\section{A finite-size criterion}
\label{IV-high:sec:rpbridge}

Proposition~\ref{IV-high:prop:initial} controls restricted partition functions on tori of fixed shapes only, up to an error that is small but not proportional to the volume.
In this section, we show how reflection positivity propagates such estimates to arbitrarily large tori (Proposition~\ref{IV-high:prop:doubling} and Corollary~\ref{IV-high:cor:isotropic}), and how it controls the laws of slabs in total variation (Lemma~\ref{IV-high:lem:slab}).
These results are used in the next sections, together with an argument on pressures, to identify the laws in large boxes with those of the extremal Gibbs measures.

Throughout this section, the tori are tiled by identical blocks with even side lengths $\ell_1$, $\ell_2$ and $\ell_3$, and $\cA$ is an event on one block, which may depend on the tetramers crossing the boundary of the block, and which is invariant under the reflections of the block in its three midplanes; we impose $\cA$ on every block.
For an even vector $n=(n_1,n_2,n_3)$ of block counts, let $Z_{\cA}(n)$ be the restricted partition function of the torus with $n_i$ blocks along $\vec e_i$, and let
\begin{equation}
    V(n)\coloneqq\prod_in_i\ell_i,\qquad F_{\cA}(n)\coloneqq\log Z_{\cA}(n),\qquad\Delta_i(n)\coloneqq2F_{\cA}(n)-F_{\cA}(2_in),
\end{equation}
where $2_in$ is obtained from $n$ by doubling its $i$th coordinate; we call $\Delta_i(n)$ the \textbf{doubling defect}.
We assume that the partition functions of the initial tori are positive.
In each direction, at fixed transverse sizes, $Z_{\cA}(n)=\operatorname{Tr}T_i^{n_i}$ for a real symmetric matrix $T_i$, by Lemma~\ref{IV-high:lem:rp}: the indices of the seam kernels, together with the common trace of the crossing tetramers, are the boundary indices of a layer of blocks, and reflection exchanges these two indices.
Hence, all even moments are nonnegative, and strictly positive as soon as one of them is, so the larger tori needed below also have positive partition functions, as one sees by extending one direction at a time.
In particular, $\Delta_i\ge0$, and $F_{\cA}$ is convex in each even length.
For even $N$, let
\begin{equation}
    e_{\cA}(N)\coloneqq\max\set[\big]{\Delta_i(n):\ n_i=N,\ n_j\in\set{N,2N}\text{ for }j\ne i,\ i=1,2,3}.
\end{equation}

\begin{proposition}
    \label{IV-high:prop:doubling}
    There are absolute constants $C,c>0$ such that, if $e_{\cA}(N)$ is sufficiently small, then
    \begin{equation}
        \label{IV-high:eq:rpdoubling}
        e_{\cA}(2N)\le Ce_{\cA}(N)^2\qquad\text{and}\qquad0\le F_{\cA}(n)-V(n)\psi_{\cA}\le Ce_{\cA}(N)\quad\text{for }n_j\in\set{N,2N},
    \end{equation}
    where $\psi_{\cA}$ is the pressure of the repeated restriction, that is, the limit of $F_{\cA}/V$ along the common dyadic dilations of the initial block counts.
    This limit is the same along all shapes, and $\psi_{\cA}\le\psi$.
\end{proposition}

\begin{proof}
    All shapes have the same limiting pressure, by the monotonicity of $F_{\cA}/V$ in each even length and cofinality; this monotonicity is the inequality between the norms of the vector of absolute values of the eigenvalues of the transfer matrix.
    In particular, $\psi_{\cA}\le\psi$.
    To prove the estimates, let $\varrho_k$ be the eigenvalues of $T_i$ and $w_k\coloneqq\abs{\varrho_k}^{n_i}/Z_{\cA}(n)$.
    These numbers sum to one, and $\max_kw_k\ge\sum_kw_k^2=e^{-\Delta_i(n)}$, so the sum of the weights other than the leading one, relative to the leading weight, is at most $e^{\Delta_i(n)}-1$.
    After doubling $n_i$, the new relative sum is at most the square of this bound; consequently, $\Delta_i(2_in)\le2(e^{\Delta_i(n)}-1)^2$.
    The same argument bounds the relative trace norm of the error of the approximation of $T_i^{n_i}$ by a projection of rank one by $e^{\Delta_i(n)}-1$.

    For the transverse directions, we write $n=(n_1,n_2)$, suppressing the third coordinate.
    Convexity gives $F_{\cA}(2n_1,4n_2)\ge3F_{\cA}(2n_1,2n_2)-2F_{\cA}(2n_1,n_2)$, and, together with $F_{\cA}(n_1,4n_2)\le2F_{\cA}(n_1,2n_2)$ and $F_{\cA}(2n_1,n_2)\le2F_{\cA}(n_1,n_2)$, this yields
    \begin{equation}
        \label{IV-high:eq:rpext}
        \Delta_1(n_1,4n_2)\le3\Delta_1(n_1,2n_2)+2\Delta_2(n_1,n_2).
    \end{equation}
    Applying~\eqref{IV-high:eq:rpext} first with at most one length $4N$ and then with two, we find that all doubling defects $\Delta_i$ with $n_i=N$ and transverse lengths in $\set{N,2N,4N}$ are at most $25e_{\cA}(N)$.
    Squaring in the direction of the transfer then proves the first assertion of~\eqref{IV-high:eq:rpdoubling}.
    For the second, we double the three coordinates in succession and sum the decrements of the pressure, each of which is $\Delta_i(n)/(2V(n))$; for the counts $N$ and $2N$, the first three decrements are bounded by $25e_{\cA}(N)$ and its square, and the subsequent ones are summable, by the first assertion.
\end{proof}

We record two consequences.
The first passes to large cubes, whose sides are nearly independent of the initial block lengths.

\begin{corollary}
    \label{IV-high:cor:isotropic}
    Suppose that $e_{\cA}(2)\le e^{-c\beta}$ and that the lengths $\ell_i$ are at most $e^{B\beta}$, and let $M$ be a common length divisible by every $2\ell_i$, with $M/\max_i\ell_i\ge e^\beta$ and $M\le e^{B'\beta}$.
    Then, on tori whose side lengths are $M$ times members of a fixed finite list of positive integers,
    \begin{equation}
        \label{IV-high:eq:rpisotropic}
        F_{\cA}(n)=V(n)\psi_{\cA}+O\parentheses[\big]{\exp(-c'e^\beta)}.
    \end{equation}
\end{corollary}

\begin{proof}
    We take the largest power of two $N$ with $N\le\min_in_i$ in the iteration of Proposition~\ref{IV-high:prop:doubling}, starting from $N=2$, so that $e_{\cA}(N)\le\exp(-c'e^\beta)$.
    Under further increases of even lengths, the excess $F_{\cA}-V\psi_{\cA}$ can increase by at most the ratio of the volumes, which, starting from the cube with block counts $N$, $N$ and $N$, is at most $\exp(O(\beta))$.
    This argument allows very different initial lengths.
\end{proof}

The second consequence compares the laws of slabs on tori that differ in one direction.
Here, a \textbf{slab} is a union of consecutive layers of blocks perpendicular to $\vec e_i$, and its gaps are the two complementary sets of layers.

\begin{lemma}
    \label{IV-high:lem:slab}
    Let $N$ be even, and consider two tori that differ by doubling the count $n_i$, all other counts being equal, and such that $\Delta_i$, evaluated at the count $N$ with these transverse sizes, is sufficiently small.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:slab-one} The laws of a slab that lies away from the added layers and whose gaps in the smaller torus have at least $N$ layers each differ in total variation by $O(\Delta_i)$.
        \item \label{IV-high:itm:slab-two} For two slabs separated by gaps of at least $N$ layers on both sides, the covariance of two bounded tests on them is $O(\Delta_i)$, and the joint law of the two slabs differs from the product of its marginals by $O(\Delta_i)$ in total variation.
    \end{enumerate}
    These bounds contain no factor depending on the transverse area or on the number of values of the tests.
\end{lemma}

\begin{proof}
    We may take the transfer matrix entrywise nonnegative, since the seam factors $e^{-u\abs{d-d'}}$ in the proof of Lemma~\ref{IV-high:lem:rp} have nonnegative Gram factorizations, and products and common indices preserve this property.
    For a test of modulus at most one on $k$ successive layers, the inserted matrix $X$ satisfies $\abs{X}\le T_i^k$ entrywise, so that $\norm{X}_{\mathrm{op}}\le\norm{T_i}_{\mathrm{op}}^k$.
    We divide the transfer matrix by its Perron eigenvalue; on either gap, its power is then the Perron projection $\Pi_0$ plus a matrix of trace norm at most $e^{\Delta_i}-1$, by the proof of Proposition~\ref{IV-high:prop:doubling}.
    The trace formula, including the denominator, gives~\ref{IV-high:itm:slab-one}, and replacing both gaps by the same projection gives the bound on covariances in~\ref{IV-high:itm:slab-two}.

    For the comparison with the product, we split the inserted matrices according to the configurations $\xi$ and $\zeta$ of the two slabs into nonnegative summands $X_\xi$ and $Y_\zeta$ of $T^{k_1}$ and $T^{k_2}$, respectively, where $T$ is the normalized transfer matrix, and we write $T^l=\Pi_0+R_l$.
    For gaps of lengths $l_1,l_2\ge N$, the sum of the absolute errors made by replacing the two powers in $\operatorname{Tr}(X_\xi T^{l_1}Y_\zeta T^{l_2})$ by $\Pi_0$ is at most
    \begin{equation}
        \operatorname{Tr}\parentheses[\big]{T^{k_1}\abs{R_{l_1}}T^{k_2}T^{l_2}}+\operatorname{Tr}\parentheses[\big]{T^{k_1}\Pi_0T^{k_2}\abs{R_{l_2}}},
    \end{equation}
    where the absolute values are taken entrywise.
    The Hilbert--Schmidt norm is unchanged by these absolute values, so both terms are $O(\Delta_i)$, by the Cauchy--Schwarz inequality.
    The projected expression factorizes and sums to one, and normalizing costs $O(\Delta_i)$ more; taking marginals gives the comparison with the product.
\end{proof}

\section{One label on larger tori}
\label{IV-high:sec:larger-tori}

Proposition~\ref{IV-high:prop:initial} controls the restricted partition functions on the initial tori, and, by Section~\ref{IV-high:sec:rpbridge}, this control extends to the large tori of Section~\ref{IV-high:sec:microfinite}.
In this section, we use these estimates to show that large tori are dominated by a single label, first on the tori of Section~\ref{IV-high:sec:microfinite} (Proposition~\ref{IV-high:prop:microfinite}) and then on tori of all dyadic sizes, with failure probabilities that decay exponentially in the size (Proposition~\ref{IV-high:prop:microlarge}); the latter is the input of the iteration in Section~\ref{IV-high:sec:removing}.

Let $G$ be the local test of Section~\ref{IV-high:sec:microgas}, with $E_G$ as in Section~\ref{IV-high:sec:first}.
By Proposition~\ref{IV-high:prop:initial}, applied at the block counts two and four, the doubling defects of the test for every label satisfy $e_G(2)\le e^{-c\beta}$; hence, by Corollary~\ref{IV-high:cor:isotropic},~\eqref{IV-high:eq:rpisotropic} holds on the tori of Section~\ref{IV-high:sec:microfinite}, whose common side $M$ we choose within the bounds of both sections and with all the stated divisibilities.
By symmetry, the pressure $\psi_G$ of the repeated restriction does not depend on the label, and $\psi_G\le\psi$ by Proposition~\ref{IV-high:prop:doubling}.
In particular, the hypothesis~\eqref{IV-high:eq:microcommon} of the following proposition holds with an error $\delta_\beta$ smaller than any fixed exponential in $\beta$.

\begin{proposition}
    \label{IV-high:prop:microfinite}
    Suppose that there is $\psi_G\le\psi$ such that, on the tori of Section~\ref{IV-high:sec:microfinite},
    \begin{equation}
        \label{IV-high:eq:microcommon}
        \abs{\log Z_{G,s}-\psi_G\abs{\Lambda}}\le\delta_\beta,\qquad\delta_\beta=o(1),
    \end{equation}
    for every label $s$, with the test on its own grid.
    Then, on all these tori, $Z^\per=(12+O(\delta_\beta+e^{-R_0\beta}))e^{\psi_G\abs{\Lambda}}$.
    Moreover, outside an event of probability at most $e^{-R_0\beta}$, there is a label $s$ such that the conclusions of Lemma~\ref{IV-high:lem:microftlocal} hold with the label $s$ in every layer, every block passes the local test for $s$, and every cube of side $M$, at any position, satisfies $\cH_s\cap\cD_s$, whereas no other label $s'$ passes all its local tests or satisfies $\cH_{s'}$ on any cube of side $M$.
\end{proposition}

\begin{proof}
    On the cube of side $M$, Proposition~\ref{IV-high:prop:directcube} gives $\abs{Z^\per-\sum_sZ_{G,s}}\le Ce^{-R_0\beta}Z^\per$, since the events that all blocks pass the test for $s$ occur for exactly one label outside an event of probability at most $e^{-R_0\beta}$, and for at most twelve labels everywhere; thus,~\eqref{IV-high:eq:microcommon} gives the asserted estimate of $Z^\per$ on the cube.
    On each of the other tori, Lemma~\ref{IV-high:lem:onelabel} gives $\sum_sZ_{G,s}\le(1+Ce^{-R_0\beta})Z^\per$, before any alignment is known, so $Z^\per$ is at least a fixed positive multiple of $e^{\psi_G\abs{\Lambda}}$.

    Next, we show that the layers align.
    Fix a normal, say $\vec e_3$, and a cyclic sequence $S$ of labels with this normal and $k\ge1$ changes, and impose only the bounds of Lemma~\ref{IV-high:lem:microftlocal}\ref{IV-high:itm:ftlocal-density} for these labels on the squares of a common grid of side $M/2$, as for $Z_S$ in Lemma~\ref{IV-high:lem:microftrepair}.
    This restriction is the dissemination, by reflections in the two base directions, of a restriction on a box with base $M\times M$: the reflections preserve the parities, and the counts of incompatible crossing tetramers and of contacts on edges parallel to $\vec e_3$ above each square are read with the crossing tetramers shared by adjacent boxes.
    Writing the side lengths of the tori as arguments, the monotonicity of the even Schatten norms, as in Lemma~\ref{IV-high:lem:chess}\ref{IV-high:itm:chess-monotone}, gives, after folding the two base directions,
    \begin{equation}
        Z_S(n_1M,n_2M,n_3M)\le Z_S(M,M,n_3M)^{n_1n_2}.
    \end{equation}
    We apply Lemma~\ref{IV-high:lem:microftrepair} to the torus with the square base, and we fold the last direction for the unrestricted partition function, which gives $Z^\per(M,M,n_3M)\le Z^\per(M,M,M)^{n_3}$, since the lengths are even.
    Together with the estimate on the cube and the lower bound on the other tori, we obtain
    \begin{equation}
        \frac{Z_S(n_1M,n_2M,n_3M)}{Z^\per(n_1M,n_2M,n_3M)}\le C_{n_*}\exp[-ckM^2te^{-\eta\beta}],
    \end{equation}
    and summing over the sequences and the normals costs less than $e^{-(R_0+1)\beta}$.
    Outside this event and the event of Lemma~\ref{IV-high:lem:microftlocal}, all layers have a common label, and the rest of the proof of Proposition~\ref{IV-high:prop:directcube} applies verbatim, with Lemma~\ref{IV-high:lem:onelabel} for the exclusion of the other labels.
\end{proof}

\subsection{Larger cubes}
\label{IV-high:sec:microlarge}

We now extend the selection of one label to tori of all dyadic sizes, with failure probabilities that decay exponentially in the size; this is the form in which the selection enters the iteration of Section~\ref{IV-high:sec:removing}.
For $k\ge0$, let $M_k\coloneqq2^kM$, and let $\cH_{s,k}$ be the event, on a cube of side $M_k$, that at least $4/5$ of the $2^{3k}$ cubes of side $M$ in its aligned subdivision satisfy $\cH_s$; in particular, $\cH_{s,0}=\cH_s$.
We use the grid of the given label at every scale, and these events are invariant under the reflections of the cube in its midplanes.

\begin{proposition}
    \label{IV-high:prop:microlarge}
    Fix $R_1>0$ and a power of two $n_{\max}\ge2$, suppose that~\eqref{IV-high:eq:microcommon} holds, and let $R_0\ge10^6(1+R_1)$ and $n_*\ge\max\set{n_{\max},4}$ in Proposition~\ref{IV-high:prop:microfinite}.
    Then, for every $k\ge0$, on every torus with side lengths $n_iM_k$, where $n_i\in\set{2,4,\ldots,n_{\max}}$, there is, outside an event of probability at most $e^{-R_1\beta2^k}$, a label $s$ with the following property: in every cube of side $M_k$ or $M_{k+1}$, at any position, at least $9/10$ of the cubes of side $M$ satisfy $\cH_s\cap\cD_s$, and at most $1/10$ of them satisfy $\cH_{s'}$ for any other label $s'$, both among the cubes of the aligned subdivision and among all contained cubes of side $M$.
    In particular, $\cH_{s,k}$ and $\cH_{s,k+1}$ hold on all cubes of sides $M_k$ and $M_{k+1}$, and every other label fails all its tests at these levels.
\end{proposition}

\begin{proof}
    For $k=0$, we use Proposition~\ref{IV-high:prop:microfinite} directly, so let $k\ge1$; then every side of the torus is divisible by $4M$.
    On a common base grid indexed by $j\in\Z^3$, we attach to $j$ the cube with lower corner $Mj$ and side $2M$, and we call the index $j$ \textbf{bad} if there is no single label $s$ for which all contained cubes of side $M$ satisfy $\cH_s\cap\cD_s$.
    Neighboring indices that are not bad carry the same label, since the intersection of their cubes contains a cube of side $M$; note that the test at $j$ includes every cube of side $M$ with lower corner in the base cell $j$, also for grids translated relative to the base grid.

    We claim that, for any $l$ given indices, the probability that all of them are bad is at most $\varrho^l$, with $\varrho\coloneqq e^{-R_0\beta/128}$.
    Indeed, we select the largest of the eight parity classes of the given indices and apply Lemma~\ref{IV-high:lem:chess} on its grid of side $2M$, since the event that an index is bad is local and invariant under the reflections in the midplanes.
    The monotonicity for repeated reflected tests bounds the root of its disseminated probability by $(Z_{\mathrm{bad}}(4M,4M,4M)/\exp[\psi(4M)^3])^{1/8}$, where $Z_{\mathrm{bad}}$ imposes the event on all eight blocks, and the denominator is the lower bound of Lemma~\ref{IV-high:lem:chess}\ref{IV-high:itm:chess-monotone} on the unrestricted partition function of the larger torus.
    By Proposition~\ref{IV-high:prop:microfinite}, the numerator is at most $Ce^{-R_0\beta}\exp[\psi_G(4M)^3]$, and, since $\psi_G\le\psi$, taking the eighth root and retaining at least $l/8$ tests proves the claim.

    Now, let $N\coloneqq2^k$, $V_0\coloneqq N^3\prod_in_i$, which is the number of base indices, and $\zeta\coloneqq1/200$.
    The probability that some $*$-cluster of bad indices has at least $N/10$ elements is at most $V_0$ times the sum of $(C\varrho)^m$ over $m\ge N/10$.
    Each smaller cluster $\mathcal C$ has a lift to the periodic cover that does not wind around the torus, and whose enclosing box has volume at most $\abs{\mathcal C}^3$.
    With $x\coloneqq\log(1/\varrho)/(2N^2)$, expanding the product of the factors $1+(e^{x\abs{\mathcal C}^3}-1)$ over the actual small clusters, and using their disjointness and the bound on every prescribed family of bad indices, we obtain
    \begin{equation}
        \E\exp\parentheses[\Big]{x\sum_{\mathcal C:\,\abs{\mathcal C}<N/10}\abs{\mathcal C}^3}\le\exp\brackets[\Big]{V_0\sum_{m<N/10}(C\varrho)^m(e^{xm^3}-1)}\le\exp\brackets[\big]{C'V_0x\sqrt\varrho},
    \end{equation}
    where the last inequality uses $e^y-1\le ye^y$ and $xm^3\le(m/2)\log(1/\varrho)$.
    Since $V_0\le n_{\max}^3N^3$, Markov's inequality bounds the probability that the sum exceeds $\zeta N^3$ by $\exp[-\zeta N\log(1/\varrho)/4]$, for all sufficiently large $\beta$, uniformly in $k$, and, since $R_0\ge10^6(1+R_1)$, this bound and the bound on large clusters add up to at most $e^{-R_1\beta N}$.

    Outside these events, the enclosing boxes of the bad clusters have total volume at most $\zeta N^3$, so, by Lemma~\ref{IV-high:lem:directboxes}, all but at most $\zeta N^3$ base indices belong to one component of indices that are not bad, and hence carry one label $s$.
    Each grid of cubes of side $M$ has one lower corner in each base cell, so every aligned subdivision at either scale, with arbitrary origin, contains at most $\zeta N^3$ failures.
    Counting all contained cubes of side $M$ instead, we find at most $\zeta N^3M^3$ failures among at least $((N-1)M+1)^3$ cubes, a fraction at most $8\zeta$, since $N\ge2$.
    Since the events $\cH_s$ for different labels are mutually exclusive, this proves the proposition.
\end{proof}

\section{Removal of the local tests}
\label{IV-high:sec:removing}

We now complete the proof of Theorem~\ref{IV-high:th:high}.
So far, our estimates concern partition functions on finite tori, restricted by local tests.
In this section, we remove these restrictions scale by scale: the tests $\cH_{s,k}$ on cubes of side $M_k=2^kM$ become exponentially more reliable as $k$ grows (Lemma~\ref{IV-high:lem:iteration}), which allows us to read off a label in every periodic Gibbs measure (Lemma~\ref{IV-high:lem:label}), to show that each label carries exactly one periodic Gibbs measure, which is extremal (Proposition~\ref{IV-high:prop:classification}), and to compare its local laws with those of the restricted tori, which yields the decay of correlations (Propositions~\ref{IV-high:prop:decay} and~\ref{IV-high:prop:interlaced}).
Finally, we identify this label with the one defined in Section~\ref{IV-high:sec:model} (Lemma~\ref{IV-high:lem:identification}).

For each label $s$, the first restriction is the local test $G_s$ for $s$ on its anisotropic grid.
The grids for the different labels are images of one grid under the lattice symmetries, including a shift of the origin when the parity of the pairing changes, so the pressures of these restrictions all equal $\psi_G$.
By Proposition~\ref{IV-high:prop:initial}, $e_{G_s}(2)\le e^{-c\beta}$, since the volume terms cancel in the doubling defects.
For $k\ge0$, we use the tests $\cH_{s,k}$ of Section~\ref{IV-high:sec:microlarge}, with origins related by the symmetries, and, for an event $B$ on a block, we write $[B]$ for the restriction that imposes $B$ on every block of the torus.
By Propositions~\ref{IV-high:prop:microfinite} and~\ref{IV-high:prop:microlarge}, the unrestricted tori satisfy the following two estimates:
\begin{enumerate}[label=(\roman*)]
    \item \label{IV-high:itm:remove-first} on tori whose sides are $2M$ or $4M$ in each coordinate, outside an event of probability $\delta_{-1}=o(1)$, there is a unique label $s$ for which $[G_s]$ holds, and $[\cH_{s,0}]$ holds for the same label and no other;
    \item \label{IV-high:itm:remove-next} on tori whose sides are $4M_k$ or $8M_k$ in each coordinate, or, when we compare local laws, any fixed dyadic multiples of $M_k$ up to $256M_k$, outside an event of probability $\delta_k\le e^{-R_1\beta2^k}$, the labels $s$ for which $[\cH_{s,k}]$ holds and those for which $[\cH_{s,k+1}]$ holds form the same singleton.
\end{enumerate}
A fixed small prefactor and a fixed positive exponential rate would also suffice in~\ref{IV-high:itm:remove-next}.

For $k\ge0$, let $e_k\coloneqq\max_se_{\cH_{s,k}}(2)$ be the largest doubling defect at the block counts two of the restrictions at scale $k$, let $Z_{s,k}(n)$ be the partition function with $[\cH_{s,k}]$ at the block counts $n$, and let $\psi_k$ be the pressure of $[\cH_{s,k}]$, which does not depend on $s$.

\begin{lemma}
    \label{IV-high:lem:iteration}
    The partition functions $Z_{s,k}(n)$ are positive, $\psi_k\le\psi$, and, for all sufficiently large $\beta$, $e_0=O(\delta_{-1}+\exp(-c'e^\beta))$ and
    \begin{equation}
        \label{IV-high:eq:rprecur}
        e_{k+1}\le C(e_k^2+\delta_k)\qquad\text{for all }k\ge0,
    \end{equation}
    so that $e_k\le Ce^{-c2^k}$.
    Moreover, the unrestricted partition function of the torus with block counts two at scale $k$ is at most $Ce^{\psi\abs{\Lambda}}$.
\end{lemma}

\begin{proof}
    By~\ref{IV-high:itm:remove-first}, the restricted partition functions with $[G_s]$ and with $[\cH_{s,0}]$ differ by at most $\delta_{-1}Z^\per$ for each label, and $Z^\per\le(1-\delta_{-1})^{-1}\sum_sZ_{G_s}$, where the twelve terms of the sum are comparable, by their common pressure and~\eqref{IV-high:eq:rpisotropic}; this gives the bound on $e_0$ and the positivity of the new partition functions.
    Suppose now that $e_k$ is small.
    At the block counts $n_i\in\set{2,4}$, the logarithms of the partition functions $Z_{s,k}(2n)$ differ from $\psi_k\abs{\Lambda}$ by $O(e_k^2)$, by~\eqref{IV-high:eq:rpdoubling} at the counts $4$ and $8$, where $\abs{\Lambda}=\prod_in_iM_{k+1}$.
    By~\ref{IV-high:itm:remove-next}, moreover,
    \begin{equation}
        \abs{Z_{s,k+1}(n)-Z_{s,k}(2n)}\le\delta_kZ^\per\qquad\text{and}\qquad(1-\delta_k)Z^\per\le\sum_sZ_{s,k}(2n),
    \end{equation}
    and~\eqref{IV-high:eq:rprecur} follows.
    Multiplying~\eqref{IV-high:eq:rprecur} by $2C$ and arguing by induction with a sufficiently small positive exponential rate gives $e_k\le Ce^{-c2^k}$, after increasing the initial threshold if necessary.
    Finally, $\psi_k\le\psi$ by Proposition~\ref{IV-high:prop:doubling}, and the same union bound over the labels at the preceding scale, or over the tests $[G_s]$ at the first scale, bounds the unrestricted partition function at the block counts two by $Ce^{\psi\abs{\Lambda}}$.
\end{proof}

\subsection{Labels of periodic Gibbs measures}
\label{IV-high:sec:read-label}

We now read off a label in every periodic Gibbs measure.
At scale $k$, we call a cube of side $4M_k$ \textbf{exceptional} if there is no label $s$ such that all cubes of sides $M_k$ and $2M_k$ contained in it, at every position, satisfy $\cH_{s,k}$ and $\cH_{s,k+1}$, respectively; this event is invariant under the reflections of the cube in its midplanes.

\begin{lemma}
    \label{IV-high:lem:label}
    For every periodic Gibbs measure $\P$, a given cube of side $4M_k$ is exceptional with probability at most $Ce^{-c\beta2^k/8}$.
    Consequently, there is a random label $S_\infty$, defined $\P$-almost surely, such that, at every fixed position, the cubes of side $4M_k$ centered there are eventually not exceptional and carry the label $S_\infty$.
    Each event $\set{S_\infty=s}$ is measurable with respect to the completed tail $\sigma$-algebra and invariant, up to null sets, under the translations by the even periods of $\P$, and conditioning $\P$ on it preserves the specification and the periodicity.
    If $S_\infty=s$ almost surely, then $\P(\cH_{s,k})\to1$ at every position as $k\to\infty$, uniformly over the positions modulo the periods.
    Finally, $S_\infty$ transforms like the labels under the lattice symmetries, and, for every label $s=(i,j,p)$, there is a periodic Gibbs measure, invariant under $\Gamma_j$, with $S_\infty=s$ almost surely.
\end{lemma}

\begin{proof}
    On a torus of side $8M_k$, the absence of a common label has probability at most $e^{-c\beta2^k}$, by Proposition~\ref{IV-high:prop:microlarge}, and the logarithm of the unrestricted partition function is at most $\psi\abs{\Lambda}+O(1)$, by Lemma~\ref{IV-high:lem:iteration}.
    Thus, by Lemma~\ref{IV-high:lem:chess}, the probability of an exceptional cube under any periodic Gibbs measure is at most $Ce^{-c\beta2^k/8}$, since the complete dissemination of the event requires, in particular, an exception in the original cube.

    Now, consider nested cubes of side $4M_k$ around the origin; by summability, eventually none of them is exceptional.
    Two different labels cannot both pass on one cube, since their fractions of successful cubes of side $M$ would add up to more than one, and consecutive scales share a cube of side $2M_k$, so the label stabilizes.
    The same holds simultaneously at every fixed position, the eventual labels at different positions agree, by overlap, and transforming the configuration by a lattice symmetry transforms this label accordingly; this defines $S_\infty$.
    If $S_\infty=s$ almost surely, then, since a cube anchored at a fixed position is among the tested subcubes of the concentric larger cube, the tests $\cH_{s,k}$ have probability tending to one at each position, uniformly over the finitely many positions modulo the periods.

    The event $\set{S_\infty=s}$ is invariant up to null sets under the even translations that preserve $\P$, and it belongs to the completed tail $\sigma$-algebra: approximating it in measure by cylinder events and translating each approximant by such a period outside an increasing box, a subsequence converging almost surely gives a representative in the tail.
    Consequently, conditioning on the label preserves the specification and the periodicity.
    Conversely, a symmetric limit of periodic Gibbs measures along even cubic tori is a Gibbs measure, by locality, and the full group of lattice symmetries acts transitively on the labels, so each event $\set{S_\infty=s}$ has probability $1/12$ under this limit.
    Conditioning on this event yields a Gibbs measure invariant under $\Gamma_j$ with $S_\infty=s$ almost surely, whereas a translation by an odd amount along $\vec e_j$ changes the label.
\end{proof}

\subsection{Classification of periodic Gibbs measures}

We now show that each label carries exactly one periodic Gibbs measure, which is extremal.
For $k\ge0$, let $\P^{(k)}_s$ be the normalized law on the torus formed by two by two by two blocks of side $M_k$, restricted by $[\cH_{s,k}]$.
The comparison of periodic Gibbs measures with these restricted laws rests on the following bound on partition functions with sources, which uses reflection positivity of the tori only.

\begin{lemma}
    \label{IV-high:lem:rp-source}
    Let $\Lambda$ be a large dyadic torus partitioned into blocks $Q$ of side $M_k$, and, for each block $Q$, let $f_Q$ be a function of the configuration in $Q$ with $\abs{f_Q}\le1$.
    For $0<u\le1$ and $\bar K>0$, let $\phi_Q\coloneqq uf_Q-\bar K\mathbf 1_{\cH_{s,k}(Q)^c}$, and let $Z(\set{\phi_Q})$ be the partition function of $\Lambda$ with the additional weight $e^{\sum_Q\phi_Q}$.
    Then,
    \begin{equation}
        \label{IV-high:eq:rpsource}
        \log Z(\set{\phi_Q})\le\psi\abs{\Lambda}+\sum_Q\set[\big]{u\,\P^{(k)}_s(f_Q)+C(u^2+e_k+e^{-\bar K})},
    \end{equation}
    where each test $f_Q$ on the right-hand side is placed in the corresponding block of the small torus.
\end{lemma}

\begin{proof}
    By the chessboard estimate on $\Lambda$, the logarithm of $Z(\set{\phi_Q})$ is bounded by the average over the blocks of the logarithms of the partition functions in which a single source is disseminated, up to the normalization by the number of blocks.
    For one disseminated source, we group every two successive reflected layers in each direction; their transfer matrix is a matrix times its transpose, so the pressure does not increase under doubling, and it suffices to bound one eighth of the logarithm of the partition function on the small torus of two by two by two blocks.
    There, the configurations in which all eight tests $\cH_{s,k}$ hold contribute at most $\exp(\psi\abs{\Lambda_8}+O(e_k))$ times the expectation under $\P^{(k)}_s$ of the eight reflected factors of the source, where $\Lambda_8$ is the small torus, by Proposition~\ref{IV-high:prop:doubling} and $\psi_k\le\psi$; the logarithm of this expectation is $8u\,\P^{(k)}_s(f_Q)+O(u^2)$, by reflection symmetry and boundedness.
    The remaining configurations contribute at most $Ce^{\psi\abs{\Lambda_8}+8-\bar K}$, by the bound on the unrestricted partition function in Lemma~\ref{IV-high:lem:iteration}.
    This proves~\eqref{IV-high:eq:rpsource}, without assuming reflection positivity of any individual Gibbs measure.
\end{proof}

\begin{proposition}
    \label{IV-high:prop:classification}
    For every label $s=(i,j,p)$, there is exactly one periodic Gibbs measure $\P_s$ with $S_\infty=s$ almost surely.
    It is extremal and invariant under $\Gamma_j$, and, on every block $Q$ of side $M_k$, its law differs from that of $\P^{(k)}_s$ by $o(1)$ in total variation as $k\to\infty$.
    Moreover, every periodic Gibbs measure is a convex combination of the twelve measures $\P_s$.
\end{proposition}

\begin{proof}
    Let $\P$ be a periodic Gibbs measure with $S_\infty=s$ almost surely, and let $\P=\int\tilde\P\,\fm(d\tilde\P)$ be its decomposition into extremal Gibbs measures, which we construct by conditioning on the completed tail $\sigma$-algebra $\mathcal T$, as in~\cite[Theorems~(7.7) and~(7.26)]{georgii2011gibbs}.
    Taking simultaneous versions of the conditional probabilities of the countably many cylinder events gives random probability measures $\tilde\P$, by consistency on the finite sets of local states, and the DLR equations persist for almost every $\tilde\P$, as one sees by testing them against tail events.
    For an increasing sequence of boxes $\Lambda_l$ exhausting $\Z^3$, with specification kernels $\gamma_{\Lambda_l}$, the reverse martingale convergence theorem gives, simultaneously for all cylinder indicators $f$,
    \begin{equation}
        \gamma_{\Lambda_l}f(\sigma)\longrightarrow\P(f\mid\mathcal T)(\sigma)=\tilde\P_\sigma(f)\qquad\text{$\P$-almost surely}.
    \end{equation}
    Under almost every conditional measure, this limit is constant and equal to its own mean, since the countable family of conditional probabilities is measurable with respect to the tail.
    This implies extremality: the two parts of a nontrivial decomposition of $\tilde\P$ into Gibbs measures would be absolutely continuous with respect to $\tilde\P$, so they would integrate the same limits, which, by their own DLR equations, are their probabilities of cylinder events.
    Moreover, conditioning on the tail commutes almost surely with every translation preserving $\P$, by the covariance of conditional expectations, so the mixing measure $\fm$ is invariant under the periods of $\P$.

    We claim that, for a block $Q$ of side $M_k$,
    \begin{equation}
        \label{IV-high:eq:rptv}
        \lim_{k\to\infty}\int\norm{\tilde\P|_Q-\P^{(k)}_s|_Q}_{\mathrm{TV}}\,\fm(d\tilde\P)=0.
    \end{equation}
    To prove this, we take $n+1$ conditionally independent copies in the same extremal component; their joint law $\int\tilde\P^{\otimes(n+1)}\fm(d\tilde\P)$ is periodic and Gibbs for the uncoupled copies.
    We let $f_Q$ depend on the last $n$ copies through their empirical law on $Q$: for each configuration of the block, its value is the sign of the difference between this empirical probability and the corresponding probability under $\P^{(k)}_s$.
    Conditionally on these copies, we apply~\eqref{IV-high:eq:rpsource} to the first copy, after subtracting $u\,\P^{(k)}_s(f_Q)$ in each block and before summing over the other copies; for fixed $k$ and $n$, this perturbation is local and periodic.
    The lower bound on pressures in Lemma~\ref{IV-high:lem:cylinder}, applied to the joint law with the number of copies fixed first, followed by the limit $n\to\infty$ and the conditional law of large numbers, yields
    \begin{equation}
        2u\,\operatorname*{mean}_Q\int\norm{\tilde\P|_Q-\P^{(k)}_s|_Q}_{\mathrm{TV}}\,\fm(d\tilde\P)\le\bar K\,\operatorname*{mean}_Q\P(\cH_{s,k}(Q)^c)+C(u^2+e_k+e^{-\bar K}),
    \end{equation}
    where the mean is over the blocks of one period.
    The number of residues modulo the period is bounded in terms of the period of $\P$ only, so, by nonnegativity, the same vanishing conclusion holds for each residue.
    Letting $k\to\infty$, by Lemmas~\ref{IV-high:lem:iteration} and~\ref{IV-high:lem:label}, then $\bar K\to\infty$, and finally $u\to0$ proves~\eqref{IV-high:eq:rptv}.

    Now, a fixed cylinder event can be placed well inside a block $Q$ by a translation by an even period of $\P$, which does not change the distribution of its component mean under $\fm$, and~\eqref{IV-high:eq:rptv} forces the variance of this component mean to vanish.
    Since there are only countably many cylinder events, $\P$ is extremal.
    Applying this conclusion to the half sum of two periodic Gibbs measures with the label $s$ shows that they are equal, so $\P_s\coloneqq\P$ is unique; its existence and its invariance under $\Gamma_j$ follow from Lemma~\ref{IV-high:lem:label}, and~\eqref{IV-high:eq:rptv} with the trivial mixing measure gives the comparison in total variation.
    Finally, since the label is a tail random variable, every periodic Gibbs measure is a convex combination of the twelve measures $\P_s$.
\end{proof}

\subsection{Local comparison and decay of correlations}
\label{IV-high:sec:local}

We now quantify the comparison of local laws and deduce the exponential decay of correlations stated in Theorem~\ref{IV-high:th:high}\ref{IV-high:itm:high-decay}.

\begin{lemma}
    \label{IV-high:lem:local-comparison}
    For every set contained in a single block of side $M_k$ of the grid, the laws of the configuration in this set under $\P^{(k)}_s$ and under $\P_s$ differ by $O(\exp(-c2^k))$ in total variation.
\end{lemma}

\begin{proof}
    We enlarge the torus one coordinate at a time to the block counts four, four and four, keeping the restriction $[\cH_{s,k}]$; this requires a gap of one block, since the set lies in one of the two blocks.
    The bound on the transfer matrix of two blocks implies an error $O(\sqrt{e_k})$ in the Hilbert--Schmidt norm on one block, and, in the comparison of traces, the inserted matrix of the other block has Hilbert--Schmidt norm at most that of its unperturbed transfer matrix, which is $1+O(e_k)$ after the Perron normalization; thus, each enlargement costs $O(\sqrt{e_k})$.
    Replacing the old restriction by $[\cH_{s,k+1}]$ then costs $O(\delta_k)$, by the comparison of the restricted partition functions and the symmetric difference of their events.
    Iterating on nested blocks, the errors add up to $O(\exp(-c'2^k))$, and the limit is the law under $\P_s$, by Proposition~\ref{IV-high:prop:classification}.
    For other positions relative to the grid, we translate the whole construction by an even vector, under which $\P_s$ is invariant.
\end{proof}

\begin{proposition}
    \label{IV-high:prop:decay}
    Let $k\in\set{1,2,3}$, $h\in\R$ and $r>0$, and let $f$ and $g$ be bounded functions that depend only on the tetramers with centers in $\set{x:x_k\le h}$ and in $\set{x:x_k\ge h+r}$, respectively.
    Then,
    \begin{equation}
        \abs{\Cov_{\P_s}(f,g)}\le Ce^{-cr/M}\sqrt{\operatorname{Var}_{\P_s}(f)\operatorname{Var}_{\P_s}(g)},
    \end{equation}
    where $M\le e^{C\beta}$ is the length of Section~\ref{IV-high:sec:microfinite}.
\end{proposition}

\begin{proof}
    We first consider two bounded functions whose supports lie in a box of side at most $2r$, with a separating gap of length $r$ along one coordinate.
    We choose $k$ so that $M_k$ lies between $r/32$ and $r/16$, use Lemma~\ref{IV-high:lem:local-comparison} on a cube whose side is a larger fixed dyadic multiple of $M_k$, and return to the restriction $[\cH_{s,k}]$ there.
    The estimates on the transfer matrices apply for any fixed dyadic list of block counts, since the doubling defects of the restriction $[\cH_{s,k}]$ satisfy $\Delta_i(n)\le2(\log Z_{s,k}(n)-V(n)\psi_k)$, and the excess at bounded even counts is $O(e_k)$, by the monotonicity of the pressures, and the successive changes of the restrictions at these larger counts use~\ref{IV-high:itm:remove-next} for the corresponding fixed multiples.
    Both gaps now have at least two layers of blocks, and Lemma~\ref{IV-high:lem:slab}\ref{IV-high:itm:slab-two} bounds the covariance by $Ce^{-cr/M}$, including the error of the local comparison.

    The same rate holds for all functions separated by a slab, uniformly in the extent of their supports.
    To see this, we first note that $\P_s$ is reflection positive with respect to the reflections in planes through bonds, in each direction, since it is the conditioning, on its label, of the symmetric limit of periodic Gibbs measures on tori.
    Indeed, take a cube of side $M_k$ in the lower half-space and its mirror image in the upper one; on each of them, the indicator of $\cH_{s,k}$ converges in probability to the indicator of the label $s$ under the symmetric limit, by Lemma~\ref{IV-high:lem:label} applied to each of the twelve components and by the mutual exclusion of the labels on a common cube, so multiplying a cylinder function in the lower half-space by the indicator for its cube and passing to the limit in the inequality of reflection positivity proves the claim.

    On centered cylinder functions in the lower half-space, we then use the positive form $[f,g]\coloneqq\P_s(\overline f\,\theta g)$, where $\theta$ is the reflection in a plane through bonds.
    Translating a cylinder function by two units further into the lower half-space defines an operator $T$ that is symmetric for this form, by the period two.
    For a fixed centered cylinder function $f$, the sequence $a_n\coloneqq[T^nf,T^nf]$ satisfies $a_n^2\le a_{n-1}a_{n+1}$, by the Cauchy--Schwarz inequality; it is bounded by $\P_s(\abs{f}^2)$, and it is at most $C_f\exp(-cn/M)$ for all sufficiently large $n$, by the first part of the proof.
    Thus, $a_n\le a_0\exp(-cn/M)$, by log-convexity, where the cases with vanishing terms follow from the same inequalities.
    For two functions on opposite sides of an empty slab of width $r$, we place the reflection plane near the middle of the slab, move the reflected upper function and the lower function toward the plane in even steps, to within a bounded distance of it, and apply the Cauchy--Schwarz inequality to the original functions and the bound on $a_n$; this proves the proposition for cylinder functions.
    Approximation by cylinder functions in $L^2(\P_s)$ extends the estimate to all bounded functions of the half-spaces; in particular, the connected correlations of every fixed pair of local functions are absolutely summable.
    The constants can be chosen uniformly when the initial smallness and the geometric estimates are uniform.
\end{proof}

\subsection{Supports without a separating slab}
\label{IV-high:sec:interlaced}

We now prove the second bound in Theorem~\ref{IV-high:th:high}\ref{IV-high:itm:high-decay}, for supports that need not be separated by a slab.

\begin{proposition}
    \label{IV-high:prop:interlaced}
    Let $A,B\subseteq\F$ be finite sets with a total of $n$ tetramers, whose centers are at sup-distance at least $r$ from each other, and let $f$ and $g$ be functions of modulus at most one that depend only on the tetramers in $A$ and in $B$, respectively.
    Then,
    \begin{equation}
        \label{IV-high:eq:interlaced}
        \abs{\Cov_{\P_s}(f,g)}\le C^ne^{-cr/M};
    \end{equation}
    in particular, the exponential rate does not depend on $n$.
\end{proposition}

\begin{proof}
    We first bound the norm of the insertion of an observable in the Hilbert space of reflection positivity.
    In a chosen coordinate direction, we use the reflection $\theta$ in the plane between the layers $0$ and $1$, include the constants in the space, and write $[F,G]\coloneqq\P_s(\overline F\,\theta G)$ for cylinder functions $F$ and $G$ in the lower half-space, where the quotient by the null space and the completion are understood.
    For a function $w$ of modulus at most one on the layers $1$ and $2$, including the common traces on their two outer seams, let $S_wF\coloneqq\eta_{-2}(Fw)$, where $\eta_{-2}$ translates supports by two layers downward.
    We claim that $S_w$ has norm at most one.

    To see this, we first work with the symmetric limit of the unconditioned measures along cubes of sides $N=4M_k$.
    At fixed transverse size, we normalize the transfer matrix $T_1$ of one layer by its Perron eigenvalue, so that $T_1$ is symmetric, entrywise nonnegative and of operator norm one, and we write $y_j\coloneqq\operatorname{Tr}T_1^j$ for even $j$.
    The bounds on the unrestricted partition functions at the lengths $N/2$ and $N$ give $1\le y_{N/2}\le y_{N/2}^2/y_N=O(1)$: indeed, for the two shapes with the block counts $(2,4,4)$ and $(4,4,4)$ at scale $k$, the unrestricted partition function lies between $e^{\psi\abs{\Lambda}}$ and $Ce^{\psi\abs{\Lambda}}$, by the union bound over the labels, \eqref{IV-high:eq:rpdoubling} and $\psi_k\le\psi$, and the terms with the common volume cancel.
    By log-convexity and monotonicity, $y_{N-l}-y_N=O_l(1/N)$ for every fixed even $l$.
    Let $X_F$ be the transfer matrix through $d$ layers with $F$ inserted and $X_w$ that through two layers with $w$ inserted, in the same normalization; then $\norm{X_F}\le\norm{F}_\infty$ and $\norm{X_w}\le1$, by entrywise domination.
    By reflection, the squared norm of $S_wF$ on the torus is
    \begin{equation}
        y_N^{-1}\operatorname{Tr}\parentheses[\big]{T_1^{N-2d-4}X_FX_wX_w^*X_F^*}\le y_N^{-1}\operatorname{Tr}\parentheses[\big]{T_1^{N-2d-4}X_FX_F^*},
    \end{equation}
    and replacing the last power by $T_1^{N-2d}$ costs $o(1)$, since the difference of the even powers is positive semidefinite with trace $o(1)$.
    This gives the claim for the symmetric limit, where we take the limit of the tori first, with a fixed test of the label in the lower half-space, so that $d$ is fixed, and then increase the size of this test.
    Localizing to the label, as in the proof of Proposition~\ref{IV-high:prop:decay}, gives the claim for $\P_s$, since the representatives of the label in the lower half-space converge in probability to the same event after a translation by two layers.
    The same proof works for two independent copies, with the product of the transfer matrices and separate conditioning on the labels.

    Now, let $T\coloneqq S_1$, let $\Pi_0$ be the projection onto the constants, and let $\Pi_0^\perp\coloneqq1-\Pi_0$.
    The bound on centered cylinder functions in the proof of Proposition~\ref{IV-high:prop:decay} gives $\norm{T^n\Pi_0^\perp}\le e^{-cn/M}$, by density and after adjusting $c$; for the law of two copies, one may also tensor the spaces of the two copies and their powers.
    We group any product of tests of single tetramers, of modulus at most one, according to the cells of two layers along this axis, assigning each tetramer to the cell of its lower anchor.
    Let $w_1,\ldots,w_l$ be the nonempty products in the cells, in increasing order and translated to the standard cell, and let $d_j$ be the number of empty cells between the products $j$ and $j+1$.
    The moment of the product is then
    \begin{equation}
        \big[1,S_{w_l}T^{d_{l-1}}S_{w_{l-1}}\cdots T^{d_1}S_{w_1}1\big].
    \end{equation}
    Expanding each intervening power as $\Pi_0+T^{d_j}\Pi_0^\perp$ writes the moment as a sum, over the partitions of the ordered cells into intervals, of products of one factor $\Gamma(I)$ for each interval $I$, where $\Gamma(I)$ is the same expression within $I$ with $\Pi_0^\perp$ at every internal gap; consequently,
    \begin{equation}
        \abs{\Gamma(I)}\le\exp\parentheses[\Big]{-\frac cM\sum_{j,j+1\in I}d_j}.
    \end{equation}
    Moreover, expanding $\Pi_0^\perp=1-\Pi_0$ shows that $\Gamma(I)$ equals the alternating sum, over the partitions of $I$ into $k$ intervals, of the products of the ordinary moments, with the sign $(-1)^{k-1}$.

    We now compare the moment under $\P_s$ with the moment under $\P_s\otimes\P_s$ in which all factors from $A$ act on the first copy and all factors from $B$ on the second.
    Suppose that every pair of anchors from the two sets differs by at least $r$ in at least one coordinate among $j$ specified axes; we show by induction on $j$ that the two moments differ by at most $C_j^ne^{-c'r/M}$.
    We expand along one of these axes and telescope the difference of the products of the factors $\Gamma(I)$ over each partition into intervals.
    Intervals containing tetramers from only one of the two sets give identical factors.
    A mixed interval whose anchors span a length at least $r$ has at least $r/2-n-1$ empty cells in its gaps, so each of its two factors satisfies the required bound.
    In a shorter mixed interval, every pair of anchors from the two sets is separated by at least $r$ along one of the remaining $j-1$ axes, so we expand its alternating formula in both laws and telescope each difference of products; every mixed difference of submoments satisfies the required bound by the induction hypothesis, and, for $j=1$, there is no shorter mixed interval.
    All other factors have modulus at most one, and the two expansions into intervals and the choices of a telescoping index cost at most $4^nn^2$; this proves the induction for $j\le3$, after increasing $C_j$.
    Finally, we expand $f$ and $g$ on the indicators of the configurations of $A$ and $B$, at a cost of at most $2^n$; since this argument bounds the sum over all pairs of such configurations, the same estimate holds for the total variation distance between the joint law and the product of the marginals.
    Distances between anchors and between centers differ by at most one, which is absorbed into $C$, and this proves~\eqref{IV-high:eq:interlaced}.
\end{proof}

\subsection{Identification of the label}
\label{IV-high:sec:packing}

It remains to identify the random label $S_\infty$ with the label defined in Section~\ref{IV-high:sec:model}, and to prove the bounds on occupations in Theorem~\ref{IV-high:th:high}\ref{IV-high:itm:high-occupation}.
We first record the precision of the estimates.
In the geometric estimates in finite volume, we may prescribe any large fixed rate $R_1$ for the errors $e^{-R_1\beta}$ and $e^{-R_1\beta2^k}$, by increasing the fixed microscopic cutoffs, and no arithmetic condition on $\mu/a$ enters this choice.
The error of the quantum calculation only needs to be $e^{-c\beta}$ for some $c>0$, because~\eqref{IV-high:eq:rpisotropic} improves it beyond every fixed exponential before the first change of tests.
Consequently, choosing the geometric rate large enough in~\eqref{IV-high:eq:rprecur} makes $e_k\le e^{-R'\beta2^k}$ for all large $\beta$, with any prescribed fixed $R'>0$; for instance, one can use $2Ce_k$ in the iteration and keep a factor two in the exponents of the initial and additive errors.
Thus, the total variation distance to $\P^{(0)}_s$ on one cube of side $M$ is $O(e^{-R''\beta})$, with any prescribed fixed $R''$, and, for finer estimates, one can repeat the comparison with larger cutoffs; the identification below also shows that the resulting measures do not depend on the cutoffs.

\begin{lemma}
    \label{IV-high:lem:local-densities}
    Let $s=(3,1,0)$ and $\epsilon>0$.
    For every vertex $u$, every exceptional tetramer $t$, and every two distinct transverse tetramers $t'$ and $t''$ that are in contact,
    \begin{align}
        \P_s(\text{$u$ is not covered by a preferred tetramer})&\le C_\epsilon e^{-(10a-\epsilon)\beta},\label{IV-high:eq:locmiss}\\
        \P_s(t\in\sigma)+\P_s(t',t''\in\sigma)&\le C_\epsilon e^{-(16a-\epsilon)\beta},\label{IV-high:eq:locviol}\\
        \P_s(\text{$u$ is a vacancy})&\le C_\epsilon e^{-(\min\set{\alpha,16a}-\epsilon)\beta}.\label{IV-high:eq:locvac}
    \end{align}
    Moreover, in every layer, the expected fraction of the vertices of a square of side $M$ covered by tetramers preferred for another label with normal $\vec e_3$ is at most $1-c/(1+\beta)^2$.
\end{lemma}

\begin{proof}
    On the torus of two by two by two cubes of side $M$, the denominator of the restriction defining $\P^{(0)}_s$ is a fraction bounded below of the unrestricted partition function, by Proposition~\ref{IV-high:prop:microfinite}, and, outside events of the probabilities just discussed, every layer has the label $s$ and all density bounds of Lemma~\ref{IV-high:lem:microftlocal} hold.
    The choice of the grid of cubes for this statement is immaterial, since the density bounds can be applied on squares aligned with the chosen cube.
    We transfer the expected fractions to $\P_s$ by the comparison in total variation; for an observable that needs a fixed collar, we use its average over the middle half of the cube, paying a bounded factor.
    The invariance under $\Gamma_1$ then gives the bounds at each vertex and at each position of a tetramer, since there are only two residues modulo $\Gamma_1$, and an average bound on a nonnegative indicator implies each individual bound up to a fixed factor.
    The bound for the other labels follows in the same way from Lemma~\ref{IV-high:lem:microftlocal}\ref{IV-high:itm:ftlocal-competing}, applied on the whole cube of side $M$, whose data include the crossing tetramers.
\end{proof}

\begin{lemma}
    \label{IV-high:lem:identification}
    For every label $s=(i,j,p)$, almost surely under $\P_s$, the normal of $\sigma$ is $\vec e_i$ and every layer with normal $\vec e_i$ has pairing $(j,p)$; that is, $\P_s$ has the label $s$ in the sense of Section~\ref{IV-high:sec:model}.
\end{lemma}

\begin{proof}
    By symmetry, we may take $s=(3,1,0)$.
    By Proposition~\ref{IV-high:prop:decay}, the translations by the even planar subgroup are ergodic in each layer, by the mixing of cylinder events and approximation, so the spatial fractions in the definition of the pairing exist almost surely and equal their means, after averaging over the residues of the translations.
    By Lemma~\ref{IV-high:lem:local-densities}, the unique maximizer in every layer is the pairing $(1,0)$.
    Moreover, the infinite component of good cubes has normal $\vec e_3$ almost surely: by Lemma~\ref{IV-high:lem:normal} and the count of bad clusters in its proof, a given cube belongs to this component with probability $1-O(e^{-c\beta})$; the probability that all its vertices are covered by $x_1x_2$-oriented tetramers tends to one, by~\eqref{IV-high:eq:locmiss}; and ergodicity makes the normal deterministic.
    These assertions hold for all layers simultaneously, by countability, and they identify $S_\infty$ with the label of Section~\ref{IV-high:sec:model}, also under every mixture of the measures $\P_s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IV-high:th:high}]
    By Proposition~\ref{IV-high:prop:classification} and Lemma~\ref{IV-high:lem:identification}, there is exactly one periodic Gibbs measure $\P_s$ with each label $s$, it is extremal, and every periodic Gibbs measure is a convex combination of these twelve measures, which proves~\ref{IV-high:itm:high-classification}.
    The action of the symmetries in~\ref{IV-high:itm:high-symmetry} follows from the uniqueness and from the transformation of $S_\infty$ under the lattice symmetries in Lemma~\ref{IV-high:lem:label}; in particular, the twelve measures are distinct, and, since $\P_s$ is invariant under $\Gamma_j$ and a translation by an odd amount along $\vec e_j$ changes the label, the group of translations leaving $\P_s$ invariant is exactly $\Gamma_j$, which proves~\ref{IV-high:itm:high-extremal}.
    For~\ref{IV-high:itm:high-occupation}, let $s=(3,1,0)$.
    The two preferred tetramers covering a given vertex are disjoint alternatives and translates of each other along $\vec e_2$, so their probabilities are equal, by the invariance under $\Gamma_1$, and, by~\eqref{IV-high:eq:locmiss}, their sum is at least $1-C_\epsilon e^{-(10a-\epsilon)\beta}$; moreover, the presence of any tetramer that is not preferred requires a vertex without preferred coverage.
    This gives the bounds on occupations, with room in the exponent.
    Finally,~\ref{IV-high:itm:high-decay} is the content of Propositions~\ref{IV-high:prop:decay} and~\ref{IV-high:prop:interlaced}.
\end{proof}

\section{Correlations perpendicular to the layers}
\label{IV-high:sec:fermi}

In this section, we prove Theorem~\ref{IV-high:th:xx} and Corollary~\ref{IV-high:cor:mass}, which concern the label $s=(3,1,0)$ for $\mu>10a$.
We write $C_\beta(h)\coloneqq\Cov_{\P_s}(I_0,I_h)$ for $h\in\Z$, where $I_h$ is the indicator of Section~\ref{IV-high:sec:model}; by the invariance under translations along $\vec e_3$, $C_\beta(-h)=C_\beta(h)$, so we may take $h>0$.
Since $\mu>10a$, we have $\alpha>10a$ and $q=o(t)$, and the energy in~\eqref{IV-high:Egeom} is $16a$.
The proof has two steps.
First, we delete the rare tetramers that violate the pairing, at a small cost in pressure, which leaves a law on monomer-dimer configurations of the strips with a simple reference energy (Lemma~\ref{IV-high:lem:near}).
Second, we compute, through the transfer matrix of a strip, what this law says about the two preferred tetramers: in the limit $\beta\to\infty$, the strip becomes the XX chain, whose Fermi sea at half filling gives the limit in~\eqref{IV-high:eq:xx} (Lemmas~\ref{IV-high:lem:source}, \ref{IV-high:lem:fermi} and~\ref{IV-high:lem:deficit}).

\subsection{Deletion of exceptional tetramers}

We use one selected pair, two consecutive rows along $\vec e_2$ and one site along $\vec e_3$ as a cell of normalization.
On each strip, the \textbf{reference model} assigns the cost $\alpha$ to an empty selected pair, $10a$ to a dimer along $\vec e_3$, and zero to a dimer along $\vec e_2$, and we write $\psi^{\mathrm{ref}}_\beta$ for its pressure, that is, its logarithm of the partition function per cell in the thermodynamic limit, without the factor $\beta$ in the normalization of energies; specific entropies and energies below use the same normalization.

\begin{lemma}
    \label{IV-high:lem:near}
    Delete every exceptional tetramer from the configuration under $\P_s$, and let $\P^{\mathrm{del}}$ be the resulting law of the monomer-dimer configurations of the strips, with specific entropy $\operatorname{Ent}(\P^{\mathrm{del}})$ and mean reference energy $e^{\mathrm{ref}}(\P^{\mathrm{del}})$ per cell.
    Then, for every fixed $0<\gamma<\delta_\mu$,
    \begin{equation}
        \label{IV-high:eq:near}
        \psi^{\mathrm{ref}}_\beta-t\epsilon_\beta\le\operatorname{Ent}(\P^{\mathrm{del}})-\beta e^{\mathrm{ref}}(\P^{\mathrm{del}})\le\psi^{\mathrm{ref}}_\beta,\qquad
        \epsilon_\beta+q/t+t\le C_\gamma e^{-\gamma\beta}.
    \end{equation}
    The deletion does not change the indicators of the preferred tetramers.
\end{lemma}

\begin{proof}
    By~\eqref{IV-high:eq:locviol} and~\eqref{IV-high:eq:locvac}, the densities of vacancies, of exceptional tetramers and of contacts between distinct transverse tetramers are at most $v_\beta\le C_\epsilon e^{-\beta(\min\set{\alpha,16a}-\epsilon)}$ for every fixed $\epsilon>0$, where a slight reduction of the exponent absorbs the fixed polynomial factors.
    Recording the deleted tetramers recovers the original configuration, at a cost in entropy of at most $C\operatorname{ent}(Cv_\beta)$ per cell, where $\operatorname{ent}(v)\coloneqq-v\log v-(1-v)\log(1-v)$.
    If $N_{\mathrm{del}}$ tetramers are deleted, the new number of vacant selected pairs is $(N_{\mathrm{vac}}+4N_{\mathrm{del}})/2$, so, using $N_{\mathrm{vp}}\le N_{\mathrm{vac}}/2$ in~\eqref{IV-high:positive}, the reference energy after the deletion exceeds the energy of the model before it by at most $2\alpha N_{\mathrm{del}}+aN_{\mathrm{rc}}$.
    Each remaining residual contact involves a vacancy or joins distinct transverse tetramers, so the expected increase is at most $Cv_\beta$ per cell.

    Conversely, for every configuration of the strips, the energy of the model equals the reference energy minus $a$ times the number of residual contacts, by~\eqref{IV-high:positive}, so the pressure of the model, in the normalization per cell, is at least $\psi^{\mathrm{ref}}_\beta$.
    The Gibbs measure $\P_s$ attains this pressure: this follows from the bounded relative entropy per boundary site, as in Lemma~\ref{IV-high:lem:cylinder}, after division by the volume and letting all dimensions tend to infinity at fixed $\beta$, together with the variational principle of Ruelle~\cite{ruelle1967variational}.
    The estimates on the deletion then give the lower bound in~\eqref{IV-high:eq:near}, with $t\epsilon_\beta=C[\beta v_\beta+\operatorname{ent}(Cv_\beta)]$, and the upper bound is the variational bound for the reference model, which also applies to laws that correlate different strips.
    Dividing the error of the deletion by $t$ costs the exponent $10a$, which leaves $\min\set{\alpha-10a,6a}=\delta_\mu$ before the arbitrarily small discount, and $q/t=e^{-\beta(\alpha-10a)}$; this proves~\eqref{IV-high:eq:near}.
\end{proof}

Next, we perturb the reference model by a source coupled to the two preferred tetramers.
Let $F_h\coloneqq(2I_0-1)(2I_h-1)$, and, for $y\in\R$, add $ytF_h$ to the logarithm of the weight of each cell, always at the bond between successive cells of two rows.
The perturbed pressure $\psi^{\mathrm{ref}}_{\beta,h}(y)$ still factorizes over the strips, it satisfies $\psi^{\mathrm{ref}}_{\beta,h}(0)=\psi^{\mathrm{ref}}_\beta$, and testing its variational principle with $\P^{\mathrm{del}}$ yields
\begin{equation}
    \label{IV-high:slope}
    yt\,\P^{\mathrm{del}}(F_h)\le\psi^{\mathrm{ref}}_{\beta,h}(y)-\psi^{\mathrm{ref}}_\beta+t\epsilon_\beta.
\end{equation}

\subsection{The transfer matrix of a strip}

We now compute $\psi^{\mathrm{ref}}_{\beta,h}(y)$ through the transfer matrix of a strip along $\vec e_2$.
On an open interval of $n>h$ sites along $\vec e_3$, one bit per site records whether an incoming dimer along $\vec e_2$ occupies it.
With $\ell\coloneqq\ket0\bra1$, $\sigma^z\coloneqq2\ket1\bra1-1$ and $\mathcal P_x$ the flip of all the bits, let
\begin{equation}
    X_n\coloneqq q\sum_{j=1}^n\ell_j+t\sum_{j=1}^{n-1}\ell_j\ell_{j+1},\qquad
    W_{n,h}\coloneqq\sum_{j=1}^{n-h}\sigma^z_j\sigma^z_{j+h},\qquad
    H_n\coloneqq\sum_{j=1}^{n-1}(\ell_j^*\ell_{j+1}+\ell_{j+1}^*\ell_j).
\end{equation}
The operator $H_n$ moves a particle to a neighboring empty site, so it is the open XX chain.
The following product estimate is uniform in the number of sites.

\begin{lemma}
    \label{IV-high:lem:uniformprod}
    Let $O_1$ and $O_2$ be operators on $n$ sites, each of which is a sum of terms of norm at most $c_1t$ supported on at most $k_1$ sites, such that at most $N_1$ terms of either sum meet any site.
    For $t$ sufficiently small, $e^{O_1}e^{O_2}=Ye^{O_1+O_2}$ with $\norm{Y},\norm{Y^{-1}}\le e^{Cnt^2}$, where $C$ depends only on $c_1$, $k_1$ and $N_1$.
\end{lemma}

\begin{proof}
    Let $Y(v)\coloneqq e^{vO_1}e^{vO_2}e^{-v(O_1+O_2)}$ and $\operatorname{Ad}_UW\coloneqq UWU^{-1}$.
    Differentiating the three factors gives
    \begin{equation}
        Y'(v)Y(v)^{-1}=-\int_0^v\operatorname{Ad}_{e^{vO_1}}\operatorname{Ad}_{e^{uO_2}}[O_2,O_1]\,du.
    \end{equation}
    Only overlapping supports contribute to $[O_2,O_1]$, which is therefore a sum of $O(n)$ terms of norm $O(t^2)$, each supported on at most $2k_1$ sites.
    After $l$ further commutators with individual terms of $O_1$ or $O_2$, the support of such a term has at most $(l+2)k_1$ sites, so, at the next step, there are at most $N_1(l+2)k_1$ nonzero choices, each costing a factor $2c_1t$ in norm; thus, $j$ successive commutators with $O_1$ following $k$ with $O_2$ have total norm at most $Ct^2(C_1t)^{j+k}(j+k+1)!$ per term.
    In the two series of conjugations, we divide by $j!k!$ and sum first over $j+k=l$; the resulting factor $\sum_{l\ge0}(l+1)[C_1t(v+u)]^l$ is uniformly bounded for $0\le u,v\le1$.
    Hence, $\norm{Y'(v)Y(v)^{-1}}\le Cnvt^2$, and integrating the differential inequalities for $Y(v)$ and its inverse, both starting at the identity, proves the lemma; none of the intermediate generators need be self-adjoint.
\end{proof}

\begin{lemma}
    \label{IV-high:lem:source}
    Let $e_h(y)\coloneqq\lim_{n\to\infty}n^{-1}\lambda_{\max}(H_n+y(-1)^hW_{n,h})$.
    For $\abs{y}\le1$ and all sufficiently large $\beta$,
    \begin{equation}
        \label{IV-high:cut}
        \abs{\psi^{\mathrm{ref}}_{\beta,h}(y)/t-e_h(y)}\le C(t+q/t)\qquad\text{for all }h\ge1,
    \end{equation}
    with $C$ independent of $h$.
\end{lemma}

\begin{proof}
    Let $B_n\coloneqq e^{X_n}$.
    The commuting factors $\prod_j(1+q\ell_j)\prod_{j<n}(1+t\ell_j\ell_{j+1})=B_n$ place monomers and disjoint dimers along $\vec e_3$ on the available sites, and the flip $\mathcal P_x$ makes available each site that is not occupied from the preceding row.
    The transfer matrix of one row is therefore $T=B_n\mathcal P_x$, and, since $\mathcal P_xB_n\mathcal P_x=B_n^*$, it is symmetric, with $T^2=B_nB_n^*$.
    The source on the incoming bits at every second row gives, with $Y_n\coloneqq ytW_{n,h}/2$, the pressure per cell
    \begin{equation}
        n^{-1}\log\norm{e^{Y_n}B_n}^2=n^{-1}\log\norm{e^{Y_n}e^{X_n}e^{X_n^*}e^{Y_n}}.
    \end{equation}
    We apply Lemma~\ref{IV-high:lem:uniformprod} three times, combining the factors from the left; all three errors multiply on the left, and their norms and the norms of their inverses multiply.
    Each site belongs to at most two terms of $W_{n,h}$, independently of $h$, and $q\le t$.
    Thus, $\log\norm{e^{Y_n}e^{X_n}e^{X_n^*}e^{Y_n}}$ differs from $\lambda_{\max}(2Y_n+X_n+X_n^*)$ by at most $Cnt^2$, since both operators at the ends are positive.
    After division by $nt$, the monomer term costs at most $q/t$, and flipping every other bit turns the remaining generator into $H_n+y(-1)^hW_{n,h}$.

    For fixed $h$, we cut a long chain into open blocks of width $n>h$.
    At each cut, one omitted factor with $t$ commutes to the right of $B_n$, and at most $h$ omitted terms of the source commute to the left of $e^{Y_n}$; their norms and the norms of their inverses bound the change of the scaled classical pressure per site by $C(1+\abs{y}h)/n$, and deleting the same interactions changes the quantum energy per site by at most the same amount.
    Thus, both limits exist, and letting $n\to\infty$ at fixed $h$ gives~\eqref{IV-high:cut}, whose constant does not depend on $h$.
\end{proof}

\subsection{The limiting XX chain}

The largest energy per site $e_h(y)$ equals the largest energy per site of translation-invariant states of the infinite chain: restricting such a state to finite intervals gives one inequality, and, for the other, we repeat a maximizing state of a finite interval on disjoint intervals and average its translates, the lost boundary terms having vanishing density.

\begin{lemma}
    \label{IV-high:lem:fermi}
    At $y=0$, all translation-invariant maximizing states give $(-1)^h\sigma^z_0\sigma^z_h$ the same expectation
    \begin{equation}
        b_h\coloneqq-4(-1)^h\parentheses[\bigg]{\frac{\sin(\pi h/2)}{\pi h}}^2,
    \end{equation}
    which the state filling the modes of positive energy attains.
\end{lemma}

\begin{proof}
    We average a maximizing state under the rotations about the $z$ axis, which preserves both the energy and the source.
    The Jordan--Wigner transformation~\cite{lieb1961two} maps the hopping terms to $c_j^*c_{j+1}+c_{j+1}^*c_j$ and $\sigma^z_j$ to $2n_j-1$, where $n_j\coloneqq c_j^*c_j$ and $c_j$ and $c_j^*$ are fermion annihilation and creation operators; on products preserving the number of particles, this map is local and respects translations, since the strings to the left of the support cancel.
    Averaging a fermion observable over the rotations of the phase extends the resulting state to the whole algebra of the canonical anticommutation relations.
    Its one-particle density operator $0\le S\le1$ commutes with translations, so, in Fourier space, it is the multiplication by a function $0\le f(k)\le1$, and the hopping energy per site is $\int2\cos(k)f(k)\,dk/(2\pi)$.
    Filling exactly the half circle $\cos k>0$ attains the maximum, and equality forces $f$ to be this indicator almost everywhere, so $S$ is the projection onto these modes.
    The state is then the corresponding Slater state: the annihilators in the kernel of $S$ and the creators in its range annihilate its cyclic vector, and normal ordering by the anticommutation relations gives Wick's rule.
    In particular, $\langle n_0\rangle=1/2$, $\Cov(n_0,n_h)=-\abs{S_{0h}}^2$ and $S_{0h}=\sin(\pi h/2)/(\pi h)$, which gives $b_h$.
\end{proof}

Near the maximum, the expectation of the source is stable.

\begin{lemma}
    \label{IV-high:lem:deficit}
    If a translation-invariant state $\omega$ of the chain has an energy per site $\Delta$ below the maximum, then $\abs{\omega((-1)^h\sigma^z_0\sigma^z_h)-b_h}\le C\sqrt\Delta$ for all $h\ge1$.
\end{lemma}

We prove Lemma~\ref{IV-high:lem:deficit} in Appendix~\ref{IV-high:sec:quant}, using intervals of momenta at the two Fermi points.

\begin{proof}[Proof of Theorem~\ref{IV-high:th:xx}]
    By Lemma~\ref{IV-high:lem:fermi}, the Fermi sea gives $e_h(y)\ge e_h(0)+yb_h$.
    For the reverse bound, we apply Lemma~\ref{IV-high:lem:deficit} and maximize $-\Delta+C\abs{y}\sqrt\Delta$ over $\Delta\ge0$, which gives $0\le e_h(y)-e_h(0)-yb_h\le C'y^2$, uniformly in $h$.
    Using both signs of $y$ in~\eqref{IV-high:slope}, together with~\eqref{IV-high:eq:near} and~\eqref{IV-high:cut}, we obtain
    \begin{equation}
        \abs{\P^{\mathrm{del}}(F_h)-b_h}\le C\abs{y}+C_\gamma e^{-\gamma\beta}/\abs{y}\qquad\text{for }0<\abs{y}\le1\text{ and }0<\gamma<\delta_\mu,
    \end{equation}
    and we take $\abs{y}=e^{-\gamma\beta/2}$.
    The deletion did not change $I_0$ and $I_h$, and, by~\eqref{IV-high:eq:locmiss} and the invariance under unit translations along $\vec e_2$, $\abs{2\E[I_h]-1}\le C_\epsilon e^{-\beta(10a-\epsilon)}$.
    Subtracting the product of the means of $2I_0-1$ and $2I_h-1$ and dividing by four proves the uniform estimate of the covariance in Theorem~\ref{IV-high:th:xx}, and hence~\eqref{IV-high:eq:xx}.
    For $4\kappa<\gamma<\delta_\mu$, the error times $h^2$ tends to zero uniformly for $h\le e^{\kappa\beta}$, and, for odd $h$, $b_h/4=1/(\pi^2h^2)$, which gives~\eqref{IV-high:eq:growing}.
\end{proof}

\subsection{The perpendicular correlation length}

Finally, reflection positivity turns the covariances along $\vec e_3$ into a log-convex sequence, which controls their decay rate.

\begin{proof}[Proof of Corollary~\ref{IV-high:cor:mass}]
    Let $\theta$ be the reflection in the plane $x_3=1/2$.
    The measure $\P_s$ is reflection positive with respect to $\theta$, by the argument in the proof of Proposition~\ref{IV-high:prop:decay}.
    We center $I_j$ by its common mean and apply the inequality of reflection positivity to linear combinations of the centered indicators $I_{-j}$, $j\ge0$; by translation invariance, the matrix $(C_\beta(1+j+k))_{j,k\ge0}$ is positive semidefinite.
    Writing $w_j\coloneqq C_\beta(2j+1)$, its diagonal entries and its minors of size two give
    \begin{equation}
        w_j\ge0,\qquad w_{j+1}^2\le w_jw_{j+2},\qquad\abs{C_\beta(2j)}^2\le w_{j-1}w_j\quad(j\ge1),
    \end{equation}
    where the middle inequality also holds for $j=0$.
    By~\eqref{IV-high:eq:xx}, $w_0,w_1>0$ for all sufficiently large $\beta$, and induction gives $w_j>0$ for all $j$.
    The ratios $w_{j+1}/w_j$ therefore increase to a limit $\varrho_\beta\le1$, since $w_j\le1/4$, and their logarithmic averages converge to $\log\varrho_\beta$.
    The odd covariances and the bound on the even ones give
    \begin{equation}
        m_{\perp,\beta}=-\tfrac12\log\varrho_\beta\qquad\text{and}\qquad\abs{C_\beta(h)}\le w_0e^{-m_{\perp,\beta}(h-1)}\quad(h\ge1).
    \end{equation}
    Already~\eqref{IV-high:eq:xx} implies $\limsup_{\beta\to\infty}m_{\perp,\beta}\le\log[(2j+3)/(2j+1)]$ for every fixed $j$, so $m_{\perp,\beta}\to0$.
    For the quantitative claim, we take an odd $h$ within distance two of $e^{\kappa\beta}$ in~\eqref{IV-high:eq:growing}; the last envelope and $w_0\le1/4$ give $m_{\perp,\beta}\le C(1+\log h)/(h-1)$, and we let $\kappa\uparrow\delta_\mu/4$.
    Finally, Theorem~\ref{IV-high:th:high}\ref{IV-high:itm:high-decay} gives $m_{\perp,\beta}>0$ at each fixed, sufficiently large $\beta$.
\end{proof}

\begin{partappendices}
\section{Proof of the stick estimate}
\label{IV-high:sec:count}

In this appendix, we prove Proposition~\ref{IV-high:prop:sticks}, using the planar graphs introduced by Hadas and Peled~\cite{hadas2026columnar} for packings of $2\times2$ squares.
The proof compares the configurations in which no stick divides a rectangle with a soft model in which long sticks are penalized.
In the soft model, the holes of the layers, connected by sticks, form finite clusters, and we show that the cost of these clusters exceeds the entropy of their placements (Sections~\ref{IV-high:sec:count-geometry}--\ref{IV-high:sec:count-decoding}); the comparison with the unrestricted model and a lower bound on its pressure then complete the proof (Section~\ref{IV-high:sec:count-proof}).
Throughout, we work with a finite packing, extended by a prescribed tiling of the exterior that does not cross the sides of the box; Section~\ref{IV-high:sec:count-proof} explains how such a packing is obtained from a torus.

\subsection{Geometry of sticks}
\label{IV-high:sec:count-geometry}

As in Section~\ref{IV-high:sec:defects}, we represent each vertex $(x_1,x_2)$ of a layer by the unit square with lower left corner $(x_1,x_2)$, so that the $x_1x_2$-oriented tetramers are $2\times2$ tiles, whose parities are the coordinates of their lower left corners modulo two.
A \textbf{hole} is the unit square of a vertex of $\cU$, that is, of a vacancy or of a vertex covered by a transverse tetramer.
In each layer, we draw the four edges of each hole and all stick edges, and we disregard isolated vertices.

\begin{lemma}
    \label{IV-high:lem:stick-geometry}
    In every layer, the following hold.
    \begin{enumerate}[label=(\alph*)]
        \item \label{IV-high:itm:stick-parity} Across a vertical stick edge, only the second parity of the tiles changes, and, across a horizontal one, only the first.
        \item \label{IV-high:itm:stick-straight} Perpendicular stick edges do not meet, and each stick is straight and ends at a hole at each of its two ends.
        \item \label{IV-high:itm:stick-four} Every connected component of the graph just drawn that contains a hole contains at least four holes.
    \end{enumerate}
\end{lemma}

\begin{proof}
    For~\ref{IV-high:itm:stick-parity}, note that the two tiles on the two sides of a vertical edge between the columns $x_1=c-1$ and $x_1=c$ cover $\set{c-2,c-1}$ and $\set{c,c+1}$ in the first coordinate, so their first parities agree; the horizontal case is analogous.

    For~\ref{IV-high:itm:stick-straight}, suppose that a vertical and a horizontal stick edge meet at a vertex and both bound the unit square southwest of it.
    Then, the tile covering this square has the vertex as its upper right corner, and the different offsets across the two edges force the tiles covering the squares southeast and northwest of the vertex both to cover the square northeast of it, which is impossible; the other relative positions are analogous.
    At a vertex whose four squares are covered, the changes of parity around the vertex add up to zero modulo two, so an incident stick edge continues straight there.
    At a vertex incident to a hole, two opposite stick edges are impossible, since stick edges separate covered squares.
    Consequently, each stick is straight and ends at a hole at each of its ends, since the prescribed exterior has no sticks away from the boundary.

    For~\ref{IV-high:itm:stick-four}, which is~\cite[Proposition~4.10]{hadas2026columnar}, we give the short argument.
    Suppose that a hole is alone in the leftmost column of holes of its component.
    Its neighbors to the west, northwest, southwest, north and south are covered by tiles, since a hole there would share a corner with it.
    The tile covering the west neighbor extends either upward or downward.
    In the first case, it covers the northwest neighbor, so the tile covering the north neighbor begins just above the hole and cannot extend to the left; this gives a vertical stick going up from the upper left corner of the hole, whose far end must meet a second hole in the same column or farther left, a contradiction.
    The downward case follows by reflection.
    Applying the same argument to each extreme column and row shows that there are at least two columns of holes, each extreme one containing at least two holes, which gives at least four holes.
\end{proof}

\subsection{Groups, wires and crossings}
\label{IV-high:sec:count-wires}

We now connect the planar pictures of the different layers.
We glue the graphs of all layers by identifying the holes that belong to one $*$-component of $\cU$ in $\Z^3$, and we call these components \textbf{groups}.
A group with a single vertex is a vacancy, since a transverse tetramer covers four vertices of $\cU$, and we call it a \textbf{singleton}.
In a finite connected component of the glued graph, let $N_2$ be the number of groups that are not singletons, $N_{\mathrm v}$ their total number of vertices, and $N_1$ the number of singletons.

The four neighbors of a singleton along the axes are covered by distinct tiles, each of which also covers one of the four diagonal neighbors, so there are exactly two cyclic arrangements of these tiles, one of which is shown in Figure~\ref{IV-high:fig:singleton}.
In either arrangement, one stick leaves each corner of the singleton, in the four different directions.
We join the western stick to the eastern one, and the southern stick to the northern one, by the two diagonals of the singleton; these two connections cross once, and we keep them separate.
Following the sticks through these passages gives paths that are monotone in their principal coordinate, with a signed transverse shift by one unit at each passage, which we call \textbf{wires}.
Every wire has two endpoints on groups that are not singletons, which we call its \textbf{ports}, since, without such endpoints, it would continue indefinitely; in particular, $N_2\ge1$.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[scale=1.0]
        \fill[blue!15] (-2,0) rectangle (0,2);
        \fill[orange!20] (0,1) rectangle (2,3);
        \fill[green!15] (1,-1) rectangle (3,1);
        \fill[red!12] (-1,-2) rectangle (1,0);
        \draw[gray!60] (-2,0) rectangle (0,2);
        \draw[gray!60] (0,1) rectangle (2,3);
        \draw[gray!60] (1,-1) rectangle (3,1);
        \draw[gray!60] (-1,-2) rectangle (1,0);
        \draw[dashed,thick] (0,0) rectangle (1,1);
        \draw[line width=1.6pt] (0,1) -- (0,2);
        \draw[line width=1.6pt] (1,1) -- (2,1);
        \draw[line width=1.6pt] (1,0) -- (1,-1);
        \draw[line width=1.6pt] (0,0) -- (-1,0);
        \draw[red!70!black,dashed,thick] (0,0) -- (1,1);
        \draw[red!70!black,dashed,thick] (1,0) -- (0,1);
        \node at (-1,1) {\small $(0,0)$};
        \node at (1,2) {\small $(0,1)$};
        \node at (2,0) {\small $(1,1)$};
        \node at (0,-1) {\small $(1,0)$};
    \end{tikzpicture}
    \caption{A singleton (dashed square) and the four tiles around it, in one of the two cyclic arrangements, labeled by their parities.
    One stick (thick) leaves each corner of the singleton, in the four directions, and the two diagonals of the singleton (dashed) join the two horizontal sticks and the two vertical sticks into two wires, which cross at the singleton.}
    \label{IV-high:fig:singleton}
\end{figure}

\begin{lemma}
    \label{IV-high:lem:stick-crossings}
    If separating the crossings at the singletons divides a component of the glued graph into $j+1$ connected pieces, then $2j\le N_1$.
\end{lemma}

\begin{proof}
    In each layer, we thicken each $*$-component of holes by a distance less than $1/4$; the resulting regions are disjoint, and their boundary curves meet exactly the incident sticks, once near each end that meets the region.
    Along each boundary curve, the two parities of the tiles return to their initial values, so each region has an even number of ports of each kind.
    All ports of a group that is not a singleton belong to the same piece, and we join them in pairs within each of its planar regions; this completes the trace of each piece into finite cycles modulo two in each plane.
    Distinct pieces can intersect only at the crossings at singletons, and two finite cycles in the plane have an even intersection number modulo two, so each pair of adjacent pieces needs at least two such crossings.
    Taking a spanning tree on the pieces proves the lemma.
\end{proof}

\subsection{Encoding of the clusters}
\label{IV-high:sec:count-encoding}

Next, we encode a component of the glued graph by a rooted tree of groups and bound the number of codes.
Inside each piece, we choose a spanning tree of its groups, with wires as edges, and we connect the pieces by a tree of their crossings; for every such crossing, we choose an endpoint group on each of its two wires and join these groups by an auxiliary edge.
This gives a tree on the $N_2$ groups, with $N_2-1-j$ ordinary edges and $j$ auxiliary edges, which we root at the group containing the lexicographically first vertex, among the vertices of the component in groups that are not singletons; this vertex is the absolute position of the root.

We record the shapes of the rooted groups, their transverse tetramers and vacancies, and the positions and directions of their ports.
A rooted group of size $l$ is a $*$-connected set with at most $C^l$ possibilities, including these finite decorations, by a traversal of a spanning tree, and there are at most $4N_{\mathrm v}$ ports.
At each port, we record the word of the signed transverse shifts along its wire, in outward order; the total length of these words is $4N_1$, since both wires through a singleton have two ports each.
A port whose word has $k$ shifts has $k$ positions for crossings and one further position for the far endpoint of its wire.
We mark the outgoing positions of the tree at each parent and the incoming position at each child: both ends of an ordinary edge use the positions of the endpoints, and both ends of an auxiliary edge use the positions of the corresponding crossing, so no position is used twice.
We order the children by a fixed local order of the ports and then by position, which avoids any list of the names of the partner groups.
The ordered tree has at most $4^{N_2}$ shapes, the compositions of the sizes of the groups and of the lengths of the words have at most $2^{N_{\mathrm v}+4N_1+4N_{\mathrm v}}$ possibilities, and the signs and the marks cost at most an exponential in $N_{\mathrm v}+N_1$; thus, all these discrete data cost at most $C^{N_{\mathrm v}+N_1}$.

The positions of the groups require scalar coordinates.
For an ordinary edge, we record only the longitudinal distance from the port of the parent to the port of the child, since the word fixes the transverse displacement.
For each auxiliary edge, we record two longitudinal distances, one from each marked port to the entering corner of the designated singleton: in each direction, the preceding shifts and the shift at that position fix the position of the singleton relative to the port, given the distance, and equating its two positions locates the child.
In both cases, the ports specify the common layer.
Decoding outward therefore places all groups with $N_2-1+j$ scalar coordinates, and the recorded distances at one port are positive and strictly increasing integers, since each passage advances by one unit and the final stick has positive length.

\begin{lemma}
    \label{IV-high:lem:stick-count}
    Give each maximal stick $J$ the factor $e^{-\xi(\abs{J}-\ell_{\mathrm s})_+}$, where $\ell_{\mathrm s}\ge1$ and $\xi>0$, and let $L_{\mathrm s}\coloneqq\ell_{\mathrm s}+1/\xi$.
    Then, for fixed discrete data, the sum over the scalar coordinates of the product of these factors is at most $C^{N_{\mathrm v}+N_1}L_{\mathrm s}^{N_2-1+j}$.
\end{lemma}

\begin{proof}
    A wire with principal span $l_w$ and $k$ passages consists of $k+1$ sticks, so it pays a total excess length of at least $[l_w-(k+1)(\ell_{\mathrm s}+2)]_+$; we divide this penalty equally between its two ports.
    At each port, we replace $l_w$ by the largest recorded distance, or by zero if none is recorded, which gives an upper bound on the weight that no longer involves the pairing of the ports by the wires.
    For $d\le k+1$ recorded distances at a port, let $x_0\coloneqq(k+1)(\ell_{\mathrm s}+2)$; summing over the strictly increasing lists of distances gives
    \begin{equation}
        \int_{x_0}^\infty\frac\xi2e^{-\xi(u-x_0)/2}\binom{\floor u}d\,du\le\frac{(x_0+2d/\xi)^d}{d!}\le C^{k+1}L_{\mathrm s}^d.
    \end{equation}
    The first inequality follows by integrating $u^d/d!$ termwise in powers of $u-x_0$, and, for the second, we use $d!\ge(d/e)^d$ and $((k+1)/d)^d\le e^{(k+1)/e}$ when $d\ge1$, whereas the case $d=0$ has sum one.
    Multiplying over the ports costs at most $C^{N_{\mathrm v}+N_1}L_{\mathrm s}^{N_2-1+j}$.
\end{proof}

\subsection{Decoding of the packing}
\label{IV-high:sec:count-decoding}

Finally, the whole packing is determined by the positions of the groups and a small number of additional bits.

\begin{lemma}
    \label{IV-high:lem:stick-decoding}
    Given the positions of all groups, with their decorations, and the prescribed exterior, the packing is determined by at most $N_1^{\mathrm{tot}}$ additional bits, where $N_1^{\mathrm{tot}}$ is the total number of singletons.
\end{lemma}

\begin{proof}
    We mark every hole of a group that is not a singleton and every transverse tetramer.
    In each plane, we scan the antidiagonals $x_1+x_2=\mathrm{const}$ in increasing order, including a buffer of the fixed exterior, wider than the diameter of a tile, whose known lower left corners are processed on their own antidiagonals.
    A vertex that is not marked as a hole and not covered by an earlier tile is a candidate; it must be the lower left corner of a tile or a singleton, since every other possible lower left corner of a tile covering it lies on an earlier antidiagonal.
    Two consecutive candidates $(x_1,x_2)$ and $(x_1+1,x_2-1)$ cannot both be lower left corners, since their tiles would overlap, and they cannot both be singletons, since singletons are not $*$-adjacent.
    Moreover, an isolated candidate cannot be a singleton: the tile covering its east neighbor has its lower left corner at $(x_1+1,x_2-1)$ or $(x_1+1,x_2)$, and, in the latter case, the tile covering its north neighbor must have its lower left corner at $(x_1-1,x_2+1)$ to avoid overlap; either case gives an adjacent candidate.
    Thus, only runs of at least two candidates require a decision, namely one bit for the type of the first candidate of the alternating run, and every such run contains a singleton.
    The total number of bits is therefore at most $N_1^{\mathrm{tot}}$, and we allocate them in the order of the roots, in segments of capacity $N_1$ per root, padding at the end; this recovers the whole packing, without specifying the pairings of the wires.
\end{proof}

\subsection{Conclusion of the proof}
\label{IV-high:sec:count-proof}

We first record the costs of the clusters.
Each group that is not a singleton costs at least $E_2\coloneqq10a$, since it contains a transverse tetramer or at least two vacancies with at least six horizontal boundary terms, and each singleton costs $E_1\coloneqq\nu+2a\ge E_2/2+a/2$.
A component of the glued graph with one group that is not a singleton and no singletons costs at least $E_2'\coloneqq\min\set{4\nu+4a,16a}>E_2$: without transverse tetramers, it contains at least four vacancies, by Lemma~\ref{IV-high:lem:stick-geometry}\ref{IV-high:itm:stick-four}, and a single transverse tetramer would require at least two further vacancies in each of its layers, by the same lemma; in these cases, and when there are at least two transverse tetramers, we apply Lemma~\ref{IV-high:lem:energy-groups}.

\begin{proof}[Proof of Proposition~\ref{IV-high:prop:sticks}]
    Let $\Lambda$ be a torus of which $R$ is a block, with shortest side at least $N$, on which the event $A_{R,S}$ is disseminated completely.
    We open the torus once along three outer faces of blocks, deleting only the tetramers crossing them, and adjoin a prescribed packed exterior; this costs at most $C(1+\beta)\abs{\Lambda}/N$ in the logarithm of the weight and in lost multiplicity.
    Before the opening, every vertex sees a vertex covered by an $x_1x_2$-oriented tetramer in its plane at distance $O(K_0)$, by the density condition in $A_{R,S}$; after the opening, a lost witness was near one of the two lateral pairs of faces, where the new exterior supplies one at bounded distance.
    From each hole, we follow a shortest planar path to such a covered vertex: its final edge contributes $a/2$ to the boundary terms, its earlier vertices are holes of the same group, and at most $CK_0^2$ holes can use the same final edge.
    Thus, every group of size $l$ costs at least $\delta l$, with $\delta\coloneqq a/(2CK_0^2)>0$.

    For $l>2E_2/\delta$, this linear bound pays $E_2+\delta l/2$, which sums the $C^l$ choices of a rooted group that is not a singleton at a cost of at most $C_{K_0}e^{-\beta E_2}$, with the full exponent; for the exceptional components with a single group, we use $E_2'$ instead of $E_2$.
    By Lemmas~\ref{IV-high:lem:stick-crossings} and~\ref{IV-high:lem:stick-count}, the sum over the scalar coordinates is at most $C^{N_{\mathrm v}+N_1}L_{\mathrm s}^{N_2-1+N_1/2}$.
    Summing over the records, including the bits of Lemma~\ref{IV-high:lem:stick-decoding}, in the three cases $N_2\ge2$; $N_2=1$ and $N_1\ge1$; and $N_2=1$ and $N_1=0$, yields the bound
    \begin{equation}
        W\le C_{K_0}\parentheses[\big]{L_{\mathrm s}r_0^2+r_0\sqrt{L_{\mathrm s}}e^{-\beta E_1}+e^{-\beta E_2'}}
    \end{equation}
    on the weight of the clusters with a given root, provided that $C_{K_0}L_{\mathrm s}r_0$ and $C_{K_0}\sqrt{L_{\mathrm s}}e^{-\beta E_1}$ are both at most $1/2$, by geometric series.
    Taking as root the lexicographically first vertex in a group that is not a singleton, the injection of whole configurations bounds the partition function of the soft model by $(1+W)^{\abs{\Lambda}}$.

    We now choose $L_{\mathrm s}\coloneqq c_L/r_0$, $\ell_{\mathrm s}\coloneqq L_{\mathrm s}/2$ and $\xi\coloneqq2/L_{\mathrm s}$, so that $L_{\mathrm s}=\ell_{\mathrm s}+1/\xi$; for $c_L>0$ sufficiently small, $W\le r_0/128$ for all large $\beta$.
    We choose the constant $d_0$ of the proposition with $d_0<c_L/4$, $d_0^{-1}\ge4K_0$ and $12d_0/c_L\le1/128$, so that $\ell_{\mathrm s}$ is at least twice each outer side of the rectangles.
    A stick longer than $\ell_{\mathrm s}$ lies on a line that misses the interiors of all reflected inner rectangles in its row or column, or on an outer boundary line: the deletion creates no new stick edge in the interior, and such a long stick spans an entire reflected outer rectangle in its longitudinal direction, so a line through the inner interval would give a proper division, which the event excludes.
    The exceptional horizontal and vertical lines have total length at most $(6d_0+C/N)\abs{\Lambda}$ over all layers, by counting the trimmed margins and one grid line per side of a rectangle, and distinct sticks share no edges; thus, removing the soft factors costs at most $\xi(6d_0+C/N)\abs{\Lambda}$ in the logarithm.

    It remains to bound the unrestricted pressure from below.
    We pair the $x_1$-coordinates into selected pairs and the layers into consecutive pairs, and, in each resulting tube along $\vec e_2$, we allow either a single transverse tetramer with normal $\vec e_2$, of weight $t$, or two $x_1x_2$-oriented tetramers covering consecutive positions along $\vec e_2$, of weight one; by~\eqref{IV-high:positive}, these product weights are lower bounds.
    A cycle of even length $n_2$ along $\vec e_2$ then has weight $\varrho(t)^{n_2}+\varrho(t)^{-n_2}$, where $\varrho(t)\coloneqq(t+\sqrt{4+t^2})/2$, so the unrestricted pressure on this torus is at least $\frac14\log\varrho(t)\ge t/(4\sqrt5)\ge r_0/32$, since $q\le t$.
    Combining these bounds and taking the root of the reflected partition functions proves~\eqref{IV-high:eq:sticks-finite}, and its limit as $N\to\infty$ proves~\eqref{IV-high:HPbasic}.
\end{proof}

\section{Density response near the Fermi sea}
\label{IV-high:sec:quant}

In this appendix, we prove Lemma~\ref{IV-high:lem:deficit}, which bounds the change of the density correlation of the XX chain in a translation-invariant state whose energy is close to the maximum.

\begin{proof}[Proof of Lemma~\ref{IV-high:lem:deficit}]
    We use the rotation average and the fermion representation of the proof of Lemma~\ref{IV-high:lem:fermi}.
    Let $e(k)\coloneqq2\cos k$ and let $\Pi_{\mathrm F}$ be the projection with Fourier symbol $f_0\coloneqq\mathbf 1_{\set{e>0}}$, the Fermi sea.
    The energy deficit and the density $\bar n$ of the particles and holes by which the state differs from this sea satisfy
    \begin{equation}
        \Delta=\int\abs{e}\,\abs{f-f_0}\,\frac{dk}{2\pi}\qquad\text{and}\qquad\bar n\coloneqq\int\abs{f-f_0}\,\frac{dk}{2\pi}\le C\sqrt\Delta,
    \end{equation}
    where $f$ is the Fourier symbol of the one-particle density of the state.
    Indeed, the set where $\abs{e}\le y$ has measure $O(y)$, and its complement contributes at most $\Delta/y$ to $\bar n$; for $\Delta>0$, we choose $y=\sqrt\Delta$, whereas the case $\Delta=0$ is Lemma~\ref{IV-high:lem:fermi}.

    The operators that annihilate the Fermi sea are $c((1-\Pi_{\mathrm F})v)$ and $c^*(\Pi_{\mathrm F}v)$, and their adjoints create excitations.
    For the site vector $v=e_j$, either annihilator applied to the cyclic vector $\Psi_\omega$ of the state $\omega$ has norm at most $\sqrt{\bar n}$, by the form of the one-particle density $f$.
    We expand $\sigma^z_0\sigma^z_h$ in these operators and move the annihilators to the right by the anticommutation relations.
    The scalar term is the expectation in the Fermi sea.
    A word containing both types of operators has a creator at its left and an annihilator at its right, so the Cauchy--Schwarz inequality bounds its expectation by $\bar n$.
    A word of two creators or two annihilators has zero expectation, because either it changes the number of particles, or it contains a matrix element between $\Pi_{\mathrm F}$ and $1-\Pi_{\mathrm F}$ of the Fourier multiplier $f$ or $1-f$.

    It remains to bound the words of four creators or four annihilators.
    In all four site vectors, we keep only the modes with $\abs{e}\le u$, and we compare this product with the same product cut off at $u/2$.
    Telescoping over the four factors gives four terms, each with one vector in the shell $u/2<\abs{e}\le u$ and three in $\abs{e}\le u$.
    We move the factor in the shell to the left for creators, or to the right for annihilators; operators of the same type anticommute, so no scalar appears.
    Against $\Psi_\omega$, this factor or its adjoint has norm at most $\sqrt{2\Delta/u}$, by the formula for $\Delta$ and $\abs{\hat e_j}=1$, whereas the operator norms of the three remaining factors are at most $C\sqrt u$, the square root of the measure of their region of momenta.
    The difference is therefore at most $Cu\sqrt\Delta$, and we sum over $u=2,1,1/2,\ldots$; the fully truncated product tends to zero in norm.
    Since the number and the coefficients of the original words are bounded independently of $h$, this proves the lemma.
\end{proof}

\section{Observation of the exterior}
\label{IV-high:sec:information}

In this appendix, we prove Proposition~\ref{IV-high:prop:info}, which bounds the information that an arbitrary observation of a distant region carries about a local one, uniformly over the observation; here the test on the exterior may read the entire configuration there, including all faces of a surrounding shell.
Extremality alone implies that the covariance with a fixed local function tends to zero, uniformly over such bounded observations, by the reverse martingale theorem for the tail; the estimates on finite volumes give a quantitative version.
For a set $A$ of positions of tetramers, let $X_A$ be the list of their occupations, and let $I(X_A;X_B)$ be the mutual information in nats, where, for infinite $B$, we take the supremum over the finite subsets of $B$.

\begin{proposition}
    \label{IV-high:prop:info}
    Let $\beta$ be fixed and sufficiently large, and let $s$ be a label.
    Let $A$ have sup-diameter $d$ and $B$ be at sup-distance $r$ from $A$, and let $\ell_r\coloneqq KM\log(2+r)$, with a sufficiently large constant $K$.
    If $r\ge C(d+\ell_r+1)$, then, under $\P_s$,
    \begin{equation}
        I(X_A;X_B)\le C\frac{\ell_r(1+d+\ell_r)^3}{r^2}.
    \end{equation}
    In particular, the covariance of a function on $A$ and a function on $B$, both bounded by one, is $O_{\beta,d}(\log^2(2+r)/(1+r))$, uniformly over the functions on $B$.
\end{proposition}

\begin{proof}
    We first compare two regions inside one cube of side $M_j$, where $r\le M_j<2r$.
    Suppose that they are separated along some coordinate by at least $4M_i$, with $0\le i\le j$, allowing a fixed additional collar to accommodate the positions of the tetramers.
    We claim that their joint law differs in total variation from the product of its marginals by at most $C(M_j/M_i)^3\exp(-c2^i)$.
    Indeed, on the unrestricted torus of side $8M_j$, a given cube at level $l$, with $i\le l\le j$, is exceptional in the sense of Section~\ref{IV-high:sec:read-label} with probability at most $Ce^{-c2^l}$: we disseminate the test, reduce the numerator to the side $8M_l$ by Lemma~\ref{IV-high:lem:chess}, and use the lower bound by the unrestricted pressure for the denominator.
    Using a grid of spacing $M_l$ at each of these levels, all the tested cubes have a common label outside an event of probability at most $C(M_j/M_i)^3e^{-c2^i}$, and, by overlap, the same label works on every grid, since neighboring cubes that are not exceptional share a tested subcube, and consecutive levels can use the same cube of the intermediate size.
    Hence, the restrictions $[\cH_{s,i}]$ and $[\cH_{s,j}]$ differ on an event of at most this probability, and the latter has probability bounded below, by symmetry and the consensus at level $j$; so the two restricted laws differ by at most the indicated error in total variation, where we use the trivial bound when this error is large.
    At level $i$ and block counts $(2,N,N)$ with $N=8M_j/M_i$, the doubling defect in the short coordinate is at most $CN^2e^{-c2^i}$, by the monotonicity of the pressure from the counts $(2,2,2)$ and~\eqref{IV-high:eq:rpdoubling}.
    We then apply Lemma~\ref{IV-high:lem:slab}\ref{IV-high:itm:slab-two}, with at least two whole blocks in both gaps and an extra fixed collar as above, and compare back to level $j$ and then to $\P_s$.
    Using eight blocks at level $j$ instead of two costs $O(\sqrt{e_j})$ on one block, by the comparison of lengths in the proof of Lemma~\ref{IV-high:lem:local-comparison}, applied twice in each direction, since the doubling defects at all the required bounded block counts are $O(e_j)$, by the monotonicity of the pressures; this proves the claim.

    For the argument on entropies, we round $\ell_r$ up to an even integer.
    In a cube $W$ of side about $r/10$, we place $n\ge c(r/(1+d+\ell_r))^3$ translates $A_1,\ldots,A_n$ of $A$, on a grid of even spacing between $d+2\ell_r$ and $d+3\ell_r$, with translations in the group of periods of $\P_s$.
    We split their joint law between the slices of the grid along one axis, then within each slice along the second axis, and then along the third, taking $\ell_r/16\le M_i\le\ell_r/8$; each split uses the preceding comparison, so the total variation distance from the product is at most $r^{-7}$ for $K$ large enough.
    Thus,
    \begin{equation}
        \operatorname{Ent}((X_{A_i})_i)\ge n\operatorname{Ent}(X_A)-1,
    \end{equation}
    where $\operatorname{Ent}$ is the Shannon entropy: there are at most $Cr^3$ bits, and a coupling with the product that fails with probability $u$ changes the entropy by at most $Cr^3u+\operatorname{ent}(u)$, by first recording the failure, where $\operatorname{ent}$ is the binary entropy of Section~\ref{IV-high:sec:fermi}.

    Next, we use a collar $Y$ of fixed width around the boundary of a concentric cube of side about $r/2$, wide enough to separate $W$ from all the corresponding translates of $B$ in the graph of interactions of the tetramers, and we include in it all tetramers, indexed by their centers.
    The Gibbs specification gives conditional independence across the collar, so, by the inequality on entropies above and conditional subadditivity,
    \begin{equation}
        nI(X_A;X_B)\le\sum_iI(X_{A_i};X_Y)\le I((X_{A_i})_i;X_Y)+1.
    \end{equation}
    We trim each of the six faces of the collar at distance $2\ell_r$ from its edges; the omitted part has at most $Cr\ell_r$ bits.
    The interiors of the faces and $W$ are split by six successive coordinate gaps of width at least $\ell_r$, up to a fixed collar, so their joint law is again within $r^{-7}$ of the product, and the information about the interiors of the faces in $X_W$ is at most a constant.
    The omitted variables increase this information by at most their entropy $Cr\ell_r$, and dividing by $n$ gives the bound on $I(X_A;X_B)$.
    Finally, Pinsker's inequality and approximation by cylinder functions on finite parts of $B$ prove the assertion on covariances.
\end{proof}

\section{Alternative derivation of critical estimates}
\label{IV-high:sec:q-alternative}

In this appendix, we derive the critical inputs of the proof of Theorem~\ref{IV-high:th:qgap} without the scaling limits of the spin correlations of~\cite{li2021conformal}, by replacing three of them.
We obtain the crossing estimates of Lemma~\ref{IV-high:lem:q-inputs}\ref{IV-high:itm:q-rsw} from estimates for the quantum FK model, the one-arm estimate~\eqref{IV-high:eq:q-arm} from a determinant at equal times (Lemma~\ref{IV-high:lem:q-determinant}), and the first-moment input~\eqref{IV-high:eq:q-first} of Lemma~\ref{IV-high:lem:q-obstacle} from the convergence of an interface with one wired arc, whose wiring we then remove with an open circuit (Lemma~\ref{IV-high:lem:q-arc}).

\subsection{Crossings and circuits}

We use the crossing estimates for the quantum FK model of Duminil-Copin, Li and Manolescu~\cite[Theorem~1.5 and Section~5.2]{duminil2018universality} at cluster weight two, with bridge rate $1$ and cut rate $1/2$.
The gluing argument of their Lemma~3.4, applied in their Section~5.2, gives crossings in both directions, and self-duality gives the dual estimates; as in Section~\ref{IV-high:sec:q-bridge}, gluing gives any fixed relative buffer, and the estimates pass to sufficiently small time steps $\Delta t$ at fixed scales.

We also use the following convention for explorations at a positive time step.
Among the open circuits in an annulus surrounding its inner disk, the outermost one can be exposed using only the edges on and outside it, and the innermost one from the inside.
Indeed, two surrounding circuits admit outer and inner envelopes made of their edges, obtained by following the boundaries facing the exterior and the inner disk, respectively, and erasing detours; thus, a competitor outside a proposed outermost circuit gives a competitor using only the edges on and outside it, and conversely for the innermost circuit.
The unexposed side then has the conditional FK law with all contacts on the circuit wired.

\subsection{Correlations at equal times}

Consider a single sheet on a torus with spatial length $L$ and length $T$ in time.
For two points at the same time with spatial distance $n$, the FK probability of their connection tends, first as $\Delta t\downarrow0$ and then as $T\to\infty$, to the expectation of $\sigma^z_1\sigma^z_{n+1}$ in the state of the largest eigenvalue of the quantum Ising chain
\begin{equation}
    H^{\mathrm{Is}}_L\coloneqq\frac12\sum_{j=1}^L\parentheses[\big]{\sigma^x_j+\sigma^z_j\sigma^z_{j+1}},
\end{equation}
by the coupling of the FK and spin models and the discretization of time in Section~\ref{IV-high:sec:q-dual}; this state is simple and even under $\prod_j\sigma^x_j$, by positivity.
We compute its limit as $L\to\infty$ at fixed $n$.

\begin{lemma}
    \label{IV-high:lem:q-determinant}
    As $L\to\infty$, the expectation of $\sigma^z_1\sigma^z_{n+1}$ in the state of the largest eigenvalue of $H^{\mathrm{Is}}_L$ tends to
    \begin{equation}
        \Theta_n\coloneqq\det\brackets[\bigg]{\frac1{\pi(k-j+1/2)}}_{j,k=1}^n=\parentheses[\Big]{\frac2\pi}^n\prod_{l=1}^{n-1}\parentheses[\Big]{1-\frac1{4l^2}}^{l-n}\asymp n^{-1/4}.
    \end{equation}
\end{lemma}

\begin{proof}
    Let $\mathfrak a_j\coloneqq(\prod_{k<j}\sigma^x_k)\sigma^z_j$ and $\mathfrak b_j\coloneqq(\prod_{k<j}\sigma^x_k)\sigma^y_j$.
    These Majorana operators square to one, and any two distinct ones anticommute; moreover, $i\mathfrak a_j\mathfrak b_j=\sigma^x_j$ and $i\mathfrak b_j\mathfrak a_{j+1}=\sigma^z_j\sigma^z_{j+1}$, where the last bond is interpreted on the even sector with $\mathfrak a_{L+1}=-\mathfrak a_1$.
    Let $S$ be the antiperiodic forward shift $(S\mathfrak a)_j=\mathfrak a_{j+1}$, and, on the whole space, consider
    \begin{equation}
        F(v)\coloneqq\frac i2\mathfrak b^{\mathsf T}(vS-I)\mathfrak a,\qquad0\le v\le1.
    \end{equation}
    All singular values of $vS-I$ are positive, and, in a real singular value decomposition $O_1\Sigma O_2^{\mathsf T}$, the commuting involutions $i(O_1^{\mathsf T}\mathfrak b)_j(O_2^{\mathsf T}\mathfrak a)_j$ have a joint eigenspace for the eigenvalue $+1$ of dimension one, since all nonempty products of them have trace zero.
    Since $F(v)$ is one half of the sum of these involutions weighted by the singular values, this is the unique state of the largest eigenvalue of $F(v)$, and its parity stays even, by continuity from $v=0$; at $v=1$, where $F(1)=H^{\mathrm{Is}}_L$, it is therefore the required state.

    The expectation of $\sigma^z_1\sigma^z_{n+1}=\prod_{j=1}^n(i\mathfrak b_j\mathfrak a_{j+1})$ is the determinant of the submatrix of $O_1O_2^{\mathsf T}$ with rows $1,\ldots,n$ and columns $2,\ldots,n+1$.
    Indeed, after grouping the two species, the products of orthogonally transformed Majorana operators expand by minors; unmatched sets of indices give zero, by anticommutation with one of the involutions, and matched sets give one after restoring the alternating order, and the Cauchy--Binet formula then gives the determinant.
    At $v=1$, the polar factor $O_1O_2^{\mathsf T}$ has the symbol $(e^{i\xi}-1)/\abs{e^{i\xi}-1}=ie^{i\xi/2}$ for $0<\xi<2\pi$, and its entry in row $j$ and column $k+1$ converges, by Fourier summation over $\xi=(2k'+1)\pi/L$ with $0\le k'<L$, to $1/[\pi(k-j+1/2)]$.
    The formula for Cauchy determinants then gives the product formula for $\Theta_n$.
    Finally, $\prod_{l\ge1}(1-1/(4l^2))=2/\pi$, by Euler's product for the sine; the logarithm of the tail of this product from $n$ on contributes $O(1)$ after multiplication by $n$, and the remaining logarithm is $-\frac14\log n+O(1)$.
\end{proof}

\subsection{The one-arm estimate}

Let $\varpi_{\Delta t}(r)$ be the probability that the center of a square of radius $r$, with wired boundary conditions, is connected to its boundary by actual edges.
Take a large integer $r$ and $y\coloneqq x+(6r,0)$ on a torus with $L,T>20r$.
Then,
\begin{equation}
    c\,\varpi_{\Delta t}(r)^2\le\P_{\Delta t}(x\leftrightarrow y)\le\varpi_{\Delta t}(r)^2.
\end{equation}
Conditioning successively on the exteriors of the two disjoint squares around $x$ and $y$ proves the upper bound.
For the lower bound, we require, in each square, an open circuit between the radii $r/2$ and $3r/4$ and its connection to the center, and we expose the outermost such circuit: its conditional probability of being connected to the center is at least $\varpi_{\Delta t}(r)$, since, even in the wired square, a path to the boundary must hit this fixed circuit, and wiring the circuit maximizes the probability in its interior.
Each circuit exists with probability at least $c$, and intersecting the two increasing events of connection to such circuits with an open crossing joining the two squares of radius $r/3$, the FKG inequality and the buffered crossing estimates give the lower bound.

Taking the preceding limits, Lemma~\ref{IV-high:lem:q-determinant} gives $(\lim_{\Delta t\downarrow0}\varpi_{\Delta t}(r))^2\asymp\Theta_{6r}\asymp r^{-1/4}$, where the limit for a fixed square exists by the convergence of Poisson processes with the cluster weight, as in Section~\ref{IV-high:sec:q-bridge}.
Under free boundary conditions at the radius $2r$, the outermost open circuit between the radii $5r/4$ and $3r/2$ similarly gives an arm to the radius $r$ with probability at least $c\varpi_{\Delta t}(2r)$.
Comparison, rounding with a fixed slack, and the uncut vertical segment at bounded radii prove~\eqref{IV-high:eq:q-arm}.

\subsection{The obstacle estimate}

We use the polygon $X$, the disks $A$ and $A_e$, and the sets $U_e$ of the proof of Lemma~\ref{IV-high:lem:q-obstacle}, and we let $\mathcal E$ be the set of boundary edges $e$ of $X$ with $\operatorname{dist}(b_e,K)\le46r$.
Let $\operatorname{hm}(e)$ be the harmonic measure of $e$ in $X$ seen from $x$; the proof of~\eqref{IV-high:eq:q-koebe} gives
\begin{equation}
    \max_e\operatorname{hm}(e)\le CN^{-1/2}\qquad\text{and}\qquad\sum_{e\in\mathcal E}\operatorname{hm}(e)\ge c_{\epsilon_1}.
\end{equation}

\begin{lemma}
    \label{IV-high:lem:q-arc}
    For every $e\in\mathcal E$, with free boundary conditions,
    \begin{equation}
        \label{IV-high:eq:q-arc}
        \P^0_{X\cup U_e}(A\leftrightarrow A_e)\ge c_{\epsilon_2}\sqrt{\operatorname{hm}(e)}.
    \end{equation}
\end{lemma}

\begin{proof}
    We first consider the chordal $\mathrm{SLE}_{16/3}$ in $X$ between the endpoints of $e$.
    Let $R$ be the conformal radius of $X$ at $x$, and $R'$ the conformal radius at $x$ of the component of $x$ after the curve.
    By~\cite[Lemma~2.10]{lawler2013multipoint}, for $y>0$ sufficiently small,
    \begin{equation}
        \P(R'\le yR)=c_*y^{1/3}\brackets[\big]{\sin(\pi\operatorname{hm}(e))}^{1/2}(1+O(y^u))\qquad\text{for some }u>0,
    \end{equation}
    with a uniform error; indeed, after mapping $X$ to the upper half-plane with the endpoints of $e$ at $0$ and $\infty$, the argument of the image of $x$ is $\pi\operatorname{hm}(e)$ or its supplement.
    Since $B(x,d/2)\subseteq X\subseteq B(x,7d)$, we have $R\le7d$, and the distance from $x$ to the new boundary is at most $R'$.
    We take $y$ a sufficiently small fixed multiple of $\epsilon_2$, so that the event forces the curve into the open disk concentric with $A$ of half its radius, since $Nr\ge d/2$; its probability is at least $c_{\epsilon_2}\sqrt{\operatorname{hm}(e)}$ for large $N$.

    After scaling by $1/r$, we use the semi-discretization in the interior of Li~\cite[Sections~2.2 and~4.1 and Theorem~2.1]{li2019conformal}, with the wired arc $e$ and the free complementary arc; the primal spacing is $1/r$, and the geometric mean of the two Poisson rates is $r/\sqrt2$, as required.
    The interface converges weakly to the chordal curve above.
    Entering the smaller open disk is an open condition, and, at such a visit, a primal point connected to the wired arc is within one spacing of the interface; consequently, an actual path from $A$ to the arc exists with probability at least $c'_{\epsilon_2}\sqrt{\operatorname{hm}(e)}$ for large $r$, where the threshold may depend on $N$, since the scaled polygons with marked edges form a finite list.
    The same bound, with a fixed loss, holds for sufficiently small $\Delta t$ on an approximating subgraph of $X$, with the wired arc inside $B(b_e,2r)$, since all of $e$ lies within $r$ of $b_e$.
    Indeed, at fixed $r$, the finitely many vertical intervals and boundary segments can be rounded inside $X$, and the limiting Poisson marks occur almost surely at distinct times, away from all prescribed endpoints, so their order and the prescribed boundary identifications stabilize under the approximation, with the margin in $A$ absorbing the rounding, and the number of clusters is bounded by the number of intervals plus the number of cuts.

    Now, in $X\cup U_e$ with free boundary conditions, we expose the innermost open circuit around $b_e$ between the radii $3r$ and $4r$, which exists with probability at least $c$.
    Given this circuit and its interior, the edges outside it dominate the restriction of the preceding law with the wired arc to the part of its subgraph outside the circuit: the arc lies entirely inside, and conditioning on the omitted interior of the subgraph can at most identify contacts with the circuit, which are already all wired.
    A path from $A$ to the arc must first meet the circuit, and $A$ lies outside the circuit, so we obtain a free connection from $A$ to $B(b_e,5r)$ with probability at least $c''_{\epsilon_2}\sqrt{\operatorname{hm}(e)}$.
    Intersecting this event with a circuit between the radii $6r$ and $7r$ and with a buffered path from $B(b_e,2r)$ to $A_e$ along the segment used in the proof of Lemma~\ref{IV-high:lem:q-obstacle}, where the annuli lie in $U_e$ and $A_e$ lies outside both of them, the FKG inequality and the crossing estimates give~\eqref{IV-high:eq:q-arc}.
\end{proof}

Finally, $\sum_{e\in\mathcal E}\sqrt{\operatorname{hm}(e)}\ge c_{\epsilon_1}N^{1/4}$, by the two bounds on the harmonic measure.
Keeping a separated class of edges that carries a fixed fraction of this sum, the conditional comparison for $p_e(\omega_X)$ in the proof of Lemma~\ref{IV-high:lem:q-obstacle} shows that the sum of their expectations is at least $c_{\epsilon_1,\epsilon_2}N^{1/4}$.
This replaces~\eqref{IV-high:eq:q-first} in the induction that proves~\eqref{IV-high:eq:q-obstacle}, and the subsequent explorations and the winding argument are unchanged.

\section{Parameters and notation}
\label{IV-high:sec:notation}

Tables~\ref{IV-high:tab:notation-model}--\ref{IV-high:tab:notation-spin} list the main parameters and notation of this part, with the places where they are defined; symbols used only within one proof are not listed.

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{0.46\textwidth}l@{}}
        \toprule
        Symbol & Meaning & Defined in \\
        \midrule
        $a$, $\mu$ & strength of the attraction, chemical potential & Sect.~\ref{IV-high:sec:model} \\
        $\nu$ & $a+\mu/4$, energy of a vacancy in the shifted Hamiltonian & Sect.~\ref{IV-high:sec:model} \\
        $D_i(u)$ & indicator that $u$ is covered by a tetramer with normal $\vec e_i$ & Sect.~\ref{IV-high:sec:model} \\
        $s=(i,j,p)$ & label: normal $\vec e_i$, selected pairs $\set{2n+p,2n+p+1}$ along $\vec e_j$ & Sect.~\ref{IV-high:sec:model} \\
        $\Gamma_j$, $\eta_z$, $\varphi_\pi$ & translations preserving the selected pairs along $\vec e_j$; translation by $z$; permutation of the axes & Sect.~\ref{IV-high:sec:model} \\
        $\P_s$ & periodic Gibbs measure with label $s$ & Thm.~\ref{IV-high:th:high} \\
        $I_h$ & indicator of the preferred tetramer with vertex set $\set{0,1}^2\times\set{h}$ & Sect.~\ref{IV-high:sec:model} \\
        $\delta_\mu$ & $\min\set{(\mu-10a)/2,6a}$ & Thm.~\ref{IV-high:th:xx} \\
        $\alpha$ & $2\nu+3a=\mu/2+5a$, energy of a vacant selected pair & Sect.~\ref{IV-high:sec:road} \\
        $t$, $q$, $\lambda$ & $e^{-10a\beta}$, $e^{-\alpha\beta}$, $q/t=e^{-\beta(\mu-10a)/2}$ & Sect.~\ref{IV-high:sec:road} \\
        $g$ & $e^{-6a\beta}$, relative size of the perturbation $V_A$ & Sect.~\ref{IV-high:sec:road} \\
        $r_0$ & $q+t$ & Sect.~\ref{IV-high:sec:defects} \\
        $\cU$ & vertices not covered by $x_1x_2$-oriented tetramers & Sect.~\ref{IV-high:sec:defects} \\
        $N_{\mathrm{vac}}$, $N_{\mathrm{vp}}$, $N_\perp$, $N_{\mathrm{rc}}$ & numbers of vacancies, vacant selected pairs, transverse tetramers and residual contacts & Sect.~\ref{IV-high:sec:defects} \\
        \bottomrule
    \end{tabular}
    \caption{The model and its parameters.}
    \label{IV-high:tab:notation-model}
\end{table}

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{0.46\textwidth}l@{}}
        \toprule
        Symbol & Meaning & Defined in \\
        \midrule
        $G$, $G_s$ & local test for the label $(3,1,0)$, and for the label $s$ & Sects.~\ref{IV-high:sec:microgas}, \ref{IV-high:sec:microfinite} \\
        $E_G$, $k_0$, $L_{\mathrm{odd}}$, $r_G$ & constants of the local test & Sect.~\ref{IV-high:sec:microgas} \\
        $M$, $M_k$ & side of the large cubes, with $e^{B_0\beta}\le M\le e^{B_1\beta}$; $M_k=2^kM$ & Sects.~\ref{IV-high:sec:microfinite}, \ref{IV-high:sec:microlarge} \\
        $\epsilon$, $R_0$ & small constant and error exponent in the alignment of the layers & Sect.~\ref{IV-high:sec:microfinite} \\
        $d_*$, $v_*$, $b_*$ & thresholds for the densities of defects & Sect.~\ref{IV-high:sec:microfinite} \\
        $\cH_s$, $\cD_s$, $\cH_{s,k}$ & events that a cube follows the label $s$ & Sects.~\ref{IV-high:sec:microfinite}, \ref{IV-high:sec:microlarge} \\
        $\ell_1$, $\ell_2$, $\ell_3$, $\omega$ & side lengths of the initial blocks, and their exponent & Sect.~\ref{IV-high:sec:first} \\
        $\psi$ & pressure of the model & Sect.~\ref{IV-high:sec:geometry} \\
        $\psi_{\cA}$, $\psi_G$, $\psi_k$ & pressures of restricted models & Sects.~\ref{IV-high:sec:rpbridge}, \ref{IV-high:sec:larger-tori}, \ref{IV-high:sec:removing} \\
        $\Delta_i(n)$, $e_{\cA}(N)$, $e_k$ & doubling defects & Sects.~\ref{IV-high:sec:rpbridge}, \ref{IV-high:sec:removing} \\
        $\P^{(k)}_s$, $S_\infty$ & restricted laws on tori of two by two by two blocks; the random label & Sect.~\ref{IV-high:sec:removing} \\
        \bottomrule
    \end{tabular}
    \caption{Tests, scales and pressures.}
    \label{IV-high:tab:notation-tests}
\end{table}

\begin{table}[t]
    \centering
    \small
    \begin{tabular}{@{}lp{0.46\textwidth}l@{}}
        \toprule
        Symbol & Meaning & Defined in \\
        \midrule
        $N_{\mathrm s}$, $L$, $L_2$, $T$ & number of strips, length of the rings, length along $\vec e_2$, rescaled time $L_2t/2$ & Sects.~\ref{IV-high:sec:tr-selected}, \ref{IV-high:sec:first} \\
        $\sigma^\pm$, $\sigma^x$, $\sigma^y$, $\sigma^z$ & Pauli matrices, with $\sigma^+=\ket1\bra0$ & Sect.~\ref{IV-high:sec:tr-selected} \\
        $H_0$, $H_\lambda$ & sum of XX rings; $H_0+\lambda\sum\sigma^x$ & Sects.~\ref{IV-high:sec:tr-selected}, \ref{IV-high:sec:spin} \\
        $V_A$, $V_B$, $V_C$ & perturbations of the classes A, B and C & Prop.~\ref{IV-high:prop:tr-spin} \\
        $J_0$, $J$ & orders of the transfer reduction and of the conjugation & Props.~\ref{IV-high:prop:tr-spin}, \ref{IV-high:prop:neutral} \\
        $H_{\mathrm{exc}}$, $\Delta$ & excitation energy relative to the Fermi seas, and its density & Sect.~\ref{IV-high:sec:spin} \\
        $E_\lambda$, $K_\lambda$ & largest eigenvalue of $H_\lambda$; $E_\lambda-H_\lambda$ & Sect.~\ref{IV-high:sec:spin} \\
        $\vartheta$, $m$ & exponent in $(0,1/4)$; low-energy scale $\lambda^{1/(2-\vartheta)}$ & Sect.~\ref{IV-high:sec:spin} \\
        $\psi_*$ & energy per site removed together with $V_A$ & Prop.~\ref{IV-high:prop:neutral} \\
        $\mathcal P_x$ & $\prod_j\sigma^x_j$ & Sect.~\ref{IV-high:sec:qgap} \\
        $E(L)$ & largest eigenvalue of $H_\lambda$ on one ring of length $L$ & Sect.~\ref{IV-high:sec:compare} \\
        \bottomrule
    \end{tabular}
    \caption{The quantum analysis.}
    \label{IV-high:tab:notation-spin}
\end{table}

\end{partappendices}

\clearpage
\bibliographystyle{plain}
\bibliography{heilmann_lieb}

\end{document}